\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,enumitem,xcolor,indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}

\renewcommand{\theHsection}{\arabic{part}.main.\arabic{section}}
\makeatletter
\let\ClusterContentsWrite\addtocontents
\newcommand{\ClusterMainContents}{%
  \begingroup
  \renewcommand{\l@part}[2]{\@dottedtocline{0}{0em}{2em}{##1}{##2}}%
  \tableofcontents
  \endgroup}
\let\ClusterBibliography\thebibliography
\newcommand{\ClusterPartContents}[1]{%
  \renewcommand{\thesection}{\arabic{section}}%
  \renewcommand{\theHsection}{\arabic{part}.main.\arabic{section}}%
  \setcounter{section}{0}%
  \setcounter{subsection}{0}%
  \setcounter{equation}{0}%
  \setcounter{tocdepth}{2}%
  \section*{Contents}%
  \@starttoc{#1}%
  \renewcommand{\addtocontents}[2]{%
    \def\ClusterContentsTarget{##1}\def\ClusterTocExtension{toc}%
    \ifx\ClusterContentsTarget\ClusterTocExtension
      \ClusterContentsWrite{#1}{##2}%
    \else
      \ClusterContentsWrite{##1}{##2}%
    \fi}%
  \renewcommand{\thebibliography}[1]{%
    \ClusterBibliography{##1}%
    \addcontentsline{toc}{section}{\refname}}%
  \renewcommand{\appendix}{%
    \setcounter{section}{0}%
    \setcounter{subsection}{0}%
    \renewcommand{\thesection}{\Alph{section}}%
    \renewcommand{\theHsection}{\arabic{part}.appendix.\Alph{section}}%
  }%
}
\makeatother

\theoremstyle{plain}
\newtheorem{ClusterOnetheorem}{Theorem}[section]
\newtheorem{ClusterOnelemma}[ClusterOnetheorem]{Lemma}
\newtheorem{ClusterOneproposition}[ClusterOnetheorem]{Proposition}
\newtheorem{ClusterOnecorollary}[ClusterOnetheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterOnedefinition}[ClusterOnetheorem]{Definition}
\theoremstyle{remark}
\newtheorem{ClusterOneremark}[ClusterOnetheorem]{Remark}
\newtheorem{ClusterOneexample}[ClusterOnetheorem]{Example}
\DeclareMathOperator{\ClusterOneHom}{Hom}
\DeclareMathOperator{\ClusterOneEnd}{End}
\DeclareMathOperator{\ClusterOneExt}{Ext}
\DeclareMathOperator{\ClusterOneAut}{Aut}
\DeclareMathOperator{\ClusterOneMat}{Mat}
\DeclareMathOperator{\ClusterOneGL}{GL}
\DeclareMathOperator{\ClusterOneGr}{Gr}
\DeclareMathOperator{\ClusterOnerank}{rank}
\DeclareMathOperator{\ClusterOnerad}{rad}
\DeclareMathOperator{\ClusterOneim}{im}
\DeclareMathOperator{\ClusterOnecoker}{coker}
\DeclareMathOperator{\ClusterOneadd}{add}
\DeclareMathOperator{\ClusterOneproj}{proj}
\DeclareMathOperator{\ClusterOnethick}{thick}
\DeclareMathOperator{\ClusterOneSur}{Sur}
\DeclareMathOperator{\ClusterOneGal}{Gal}
\DeclareMathOperator{\ClusterOneid}{id}
\newcommand{\ClusterOneZ}{\mathbb Z}
\newcommand{\ClusterOneF}{\mathbb F}
\newcommand{\ClusterOneQbb}{\mathbb Q}
\newcommand{\ClusterOneKb}{\mathrm K^{\mathrm b}}
\newcommand{\ClusterOneDb}{\mathrm D^{\mathrm b}}
\newcommand{\ClusterOneop}{\mathrm{op}}
\newcommand{\ClusterOneGrlf}{\Gr^{\mathrm{lf}}}
\theoremstyle{plain}
\newtheorem{ClusterTwotheorem}{Theorem}[section]
\newtheorem{ClusterTwolemma}[ClusterTwotheorem]{Lemma}
\newtheorem{ClusterTwoproposition}[ClusterTwotheorem]{Proposition}
\newtheorem{ClusterTwocorollary}[ClusterTwotheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterTwodefinition}[ClusterTwotheorem]{Definition}
\theoremstyle{remark}
\newtheorem{ClusterTworemark}[ClusterTwotheorem]{Remark}
\DeclareMathOperator{\ClusterTwoGr}{Gr}
\DeclareMathOperator{\ClusterTwosgn}{sgn}
\theoremstyle{plain}
\newtheorem{ClusterThreetheorem}{Theorem}[section]
\newtheorem{ClusterThreeproposition}[ClusterThreetheorem]{Proposition}
\newtheorem{ClusterThreelemma}[ClusterThreetheorem]{Lemma}
\newtheorem{ClusterThreecorollary}[ClusterThreetheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterThreedefinition}[ClusterThreetheorem]{Definition}
\theoremstyle{remark}
\newtheorem{ClusterThreeremark}[ClusterThreetheorem]{Remark}
\newtheorem{ClusterThreeexample}[ClusterThreetheorem]{Example}
\newcommand{\ClusterThreeT}{\mathbb T}
\newcommand{\ClusterThreeZ}{\mathbb Z}
\newcommand{\ClusterThreeN}{\mathbb N}
\newcommand{\ClusterThreeC}{\mathbb C}
\newcommand{\ClusterThreeR}{\mathbb R}
\newcommand{\ClusterThreeBtilde}{\widetilde B}
\DeclareMathOperator{\ClusterThreesupp}{supp}
\DeclareMathOperator{\ClusterThreespanop}{span}
\DeclareMathOperator{\ClusterThreedist}{dist}
\DeclareMathOperator{\ClusterThreeid}{id}
\theoremstyle{plain}
\newtheorem{ClusterFourtheorem}{Theorem}[section]
\newtheorem{ClusterFourproposition}[ClusterFourtheorem]{Proposition}
\newtheorem{ClusterFourlemma}[ClusterFourtheorem]{Lemma}
\newtheorem{ClusterFourcorollary}[ClusterFourtheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterFourdefinition}[ClusterFourtheorem]{Definition}
\newtheorem{ClusterFourexample}[ClusterFourtheorem]{Example}
\theoremstyle{remark}
\newtheorem{ClusterFourremark}[ClusterFourtheorem]{Remark}
\newcommand{\ClusterFourC}{\mathbb C}
\newcommand{\ClusterFourZ}{\mathbb Z}
\newcommand{\ClusterFourN}{\mathbb N}
\newcommand{\ClusterFourGm}{\mathbb G_m}
\DeclareMathOperator{\ClusterFourSpec}{Spec}
\DeclareMathOperator{\ClusterFourAz}{Az}
\DeclareMathOperator{\ClusterFourReg}{Reg}
\DeclareMathOperator{\ClusterFourSing}{Sing}
\DeclareMathOperator{\ClusterFourPIdeg}{PIdeg}
\DeclareMathOperator{\ClusterFourFrac}{Frac}
\DeclareMathOperator{\ClusterFourgldim}{gldim}
\DeclareMathOperator{\ClusterFourGKdim}{GKdim}
\DeclareMathOperator{\ClusterFourgr}{gr}
\DeclareMathOperator{\ClusterFourExt}{Ext}
\DeclareMathOperator{\ClusterFourHom}{Hom}
\DeclareMathOperator{\ClusterFourEnd}{End}
\DeclareMathOperator{\ClusterFourPic}{Pic}
\DeclareMathOperator{\ClusterFourCl}{Cl}
\DeclareMathOperator{\ClusterFourCox}{Cox}
\DeclareMathOperator{\ClusterFourRes}{Res}
\DeclareMathOperator{\ClusterFourPf}{Pf}
\DeclareMathOperator{\ClusterFoursupp}{supp}
\DeclareMathOperator{\ClusterFourtr}{tr}
\DeclareMathOperator{\ClusterFourrk}{rank}
\DeclareMathOperator{\ClusterFourid}{id}
\DeclareMathOperator{\ClusterFourcodim}{codim}
\DeclareMathOperator{\ClusterFourStab}{Stab}
\DeclareMathOperator{\ClusterFourAd}{Ad}
\theoremstyle{plain}
\newtheorem{ClusterFivetheorem}{Theorem}[section]
\newtheorem{ClusterFivelemma}[ClusterFivetheorem]{Lemma}
\newtheorem{ClusterFiveproposition}[ClusterFivetheorem]{Proposition}
\newtheorem{ClusterFivecorollary}[ClusterFivetheorem]{Corollary}
\theoremstyle{definition}\newtheorem{ClusterFivedefinition}[ClusterFivetheorem]{Definition}
\theoremstyle{remark}\newtheorem{ClusterFiveremark}[ClusterFivetheorem]{Remark}
\newcommand{\ClusterFiveZ}{\mathbb Z}\newcommand{\ClusterFiveQ}{\mathbb Q}
\newcommand{\ClusterFiveC}{\mathbb C}\newcommand{\ClusterFiveA}{\mathbb A}
\newcommand{\ClusterFiveGm}{\mathbb G_m}\newcommand{\ClusterFiveLL}{\mathbb L}
\newcommand{\ClusterFiveBr}{\operatorname{Br}}\newcommand{\ClusterFivePic}{\operatorname{Pic}}
\newcommand{\ClusterFivecoker}{\operatorname{coker}}\newcommand{\ClusterFiveSpec}{\operatorname{Spec}}
\newcommand{\ClusterFiveHom}{\operatorname{Hom}}\newcommand{\ClusterFiveEnd}{\operatorname{End}}
\newcommand{\ClusterFiveMat}{\operatorname{Mat}}\newcommand{\ClusterFiveOO}{\mathcal O}
\DeclareMathOperator{\ClusterFiverank}{rank}\DeclareMathOperator{\ClusterFiveind}{ind}
\DeclareMathOperator{\ClusterFiveper}{per}\DeclareMathOperator{\ClusterFivePf}{Pf}
\theoremstyle{plain}
\newtheorem{ClusterSixtheorem}{Theorem}[section]
\newtheorem{ClusterSixproposition}[ClusterSixtheorem]{Proposition}
\newtheorem{ClusterSixlemma}[ClusterSixtheorem]{Lemma}
\newtheorem{ClusterSixcorollary}[ClusterSixtheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterSixdefinition}[ClusterSixtheorem]{Definition}
\newtheorem{ClusterSixexample}[ClusterSixtheorem]{Example}
\theoremstyle{remark}
\newtheorem{ClusterSixremark}[ClusterSixtheorem]{Remark}
\newcommand{\ClusterSixA}{\mathcal A}
\newcommand{\ClusterSixU}{\mathcal U}
\newcommand{\ClusterSixZ}{\mathbb Z}
\newcommand{\ClusterSixQ}{\mathbb Q}
\newcommand{\ClusterSixR}{\mathbb R}
\newcommand{\ClusterSixN}{\mathbb N}
\DeclareMathOperator{\ClusterSixFrac}{Frac}
\DeclareMathOperator{\ClusterSixSpec}{Spec}
\DeclareMathOperator{\ClusterSixNewt}{Newt}
\DeclareMathOperator{\ClusterSixconv}{conv}
\DeclareMathOperator{\ClusterSixord}{ord}
\DeclareMathOperator{\ClusterSixmult}{mult}
\DeclareMathOperator{\ClusterSixsupp}{supp}
\DeclareMathOperator{\ClusterSixadj}{adj}
\DeclareMathOperator{\ClusterSixCT}{CT}

\theoremstyle{plain}
\newtheorem*{acknowledgments}{Acknowledgments}

\title{New Cluster Phenomena and Cluster Structures (I)\\[.55em]
\large Quiver Representations, Quantum Exchanges, and Operator Algebras,\\
Nodal Bundles, Azumaya Algebras, and Finite Generation}
\author{Qiyue Tang}
\date{6 December 2026}
\hypersetup{
  pdftitle={New Cluster Phenomena and Cluster Structures (I)},
  pdfauthor={Qiyue Tang},
  pdfsubject={Quiver representations, quantum exchanges, operator algebras, nodal bundles, Azumaya algebras, and finite generation}
}

\begin{document}
\maketitle
\begin{abstract}
We study six settings for cluster structures and Laurent phenomenon
algebras. For acyclic quivers over finite local rings, we classify
locally free rigid representations by reduction and recover
principal-coefficient cluster characters from locally free counts.
For specified Grassmannian patterns of types A, D, and E, we construct
graded planar models for quantum exchanges. We compute Shilov
boundaries of positive-weight cluster-monomial completions and
$C^*$-envelopes of joint seed realizations of the standard quantizations
for finite ADE cluster algebras
with principal coefficients. We construct upper cluster structures on
section spaces of simple rank-two bundles of odd degree at least three
on a nodal genus-one curve. At odd roots of unity we determine the
centers of the quantizations and identify their smooth loci with
the Azumaya loci. We construct Laurent
phenomenon varieties with prescribed finite Brauer groups and compute
minimum algebraic and holomorphic Azumaya degrees in an explicit cyclic
family. Over a Noetherian unique factorization domain, we characterize
finite generation of coordinate-face Laurent phenomenon algebras of
rank at least three arising from convenient weighted homogeneous
polynomials with irreducible coordinate faces. Finite generation holds
exactly when a pure-power exponent is one.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}%
\endgroup
\ClusterMainContents

\medskip

\begin{acknowledgments}
I thank Mingze Li for suggesting
that I use AI to look for new cluster structures and cluster phenomena.
\end{acknowledgments}

\clearpage
\section*{Preface --- Motivation and Use of AI}
\addcontentsline{toc}{part}{\protect\numberline{}Preface --- Motivation and Use of AI}

\subsection*{Motivation}

Mingze Li's suggestion led me to see greater promise in using AI to
discover mathematical phenomena and structures than in using it solely
to solve conjectures. Such discoveries may open up new mathematics.
I used GPT-6-Pro in more than ten rounds of extended conversations to
obtain the results in this paper.

\subsection*{AI-Generated Rating Criteria}

The AI proposed the following scale for assessing cluster phenomena
and structures. On this scale, it assessed the work in this paper as
being roughly at levels L6 and L7.

\begin{description}[style=nextline,leftmargin=2.7em,labelindent=0pt,itemsep=.55em]
\item[L1. Discover a new exchange-type identity.]
Find a nontrivial identity analogous to Ptolemy's identity that holds
throughout a class of mathematical objects, for example
\[
  XX'=AB+CD.
\]
Here \(X\) and \(X'\) are exchanged quantities, and \(A,B,C,D\) are
the factors on the right. \emph{Starting point for a new cluster phenomenon.}

\item[L2. Discover a family of exchange relations closed under iteration.]
For an exchange in direction \(k\), let \(X_k'\) replace \(X_k\).
The relation takes the form
\[
  X_kX_k'=\prod_i X_i^{a_{ik}}+\prod_i X_i^{c_{ik}},
\]
where \(i\) indexes the variables in the products and \(a_{ik},c_{ik}\)
are their exponents. Each exchange stays within the same class of
objects, so the exchanges can be iterated.
\emph{A systematic cluster phenomenon.}

\item[L3. Prove Laurentness, integrality, or path independence.]
For example, prove that each generated quantity \(X_\alpha\), indexed by
\(\alpha\), is an integer Laurent polynomial in the initial variables
\(X_1,\ldots,X_n\), where \(n\) is their number:
\[
  X_\alpha\in\mathbb Z[X_1^{\pm1},\ldots,X_n^{\pm1}].
\]
This yields a new recurrence mechanism and nontrivial consequences,
possibly outside the setting of ordinary cluster algebras.
\emph{May lead to an independent line of research.}

\item[L4. Construct a complete cluster mutation model.]
Identify the variables, seeds, compatibility, exchange matrix, and
mutation rules, or fully realize a known cluster algebra exchange pattern.
If \(\mathbf x\) is the seed tuple and \(B\) its exchange matrix, mutation
\(\mu_k\) in direction \(k\) produces the new tuple and matrix
\[
  (\mathbf x',B')=\mu_k(\mathbf x,B).
\]
\emph{A genuine cluster structure or a new combinatorial model of a cluster algebra.}

\item[L5. Identify a cluster subalgebra of an existing algebra.]
For a seed \(\Sigma\), embed its cluster algebra \(\mathcal A(\Sigma)\)
in a naturally defined ring \(R\):
\[
  \mathcal A(\Sigma)\hookrightarrow R.
\]
The cluster algebra may be a proper subalgebra.
\emph{For example, Leclerc's 2016 work.}

\item[L6. Prove that the entire coordinate ring has a cluster structure.]
Identify the coordinate ring \(R\) with the cluster algebra of \(\Sigma\):
\[
  R\cong\mathcal A(\Sigma).
\]
Alternatively, identify \(R\) with the upper cluster algebra
\(\mathcal U(\Sigma)\). This gives a separate conclusion about an upper
cluster algebra structure. \emph{For example, Scott's work on Grassmannians.}

\item[L7. Develop the theory of a cluster structure further.]
Study positivity, bases, quantization, categorification, Poisson
structures, theta functions, total positivity, and related topics.
\emph{May be pursued in a separate follow-up paper.}
\end{description}

\subsection*{How AI Was Used}

\paragraph{(i) Research prompt.}
The following prompt is translated from the original Chinese.

\begin{quotation}
Discover new cluster phenomena and find new cluster structures. Work
until midnight. Read everything below in full.

\textbf{Guidance.} Draw on published results and aim to find at least an
exchange relation. Aim for L1, L2, or higher if possible. Every
30 minutes of intensive work, reassess the direction and check the
literature for novelty. Make sure the results go beyond repackaging existing
conclusions or drawing trivial consequences from them.

\textbf{Optional next step.} Aim to realize the full multiplication
formulas of cluster algebras of types \(A_n\), \(D_n\), \(E_6\), \(E_7\),
and \(E_8\) within a class of objects. The multiplication formulas may
take the form of rules governing those objects.

\textbf{Fields to search thoroughly.} Algebraic number theory,
Diophantine equations, arithmetic geometry, singularity theory, topology,
combinatorics, quiver representation theory, Lie groups and Lie
algebras, operator algebras, functional analysis, partial differential
equations, matrix theory, graph theory, representation theory of
algebras, Riemannian geometry, differential geometry, Riemann surfaces,
algebraic curves, mathematical physics, Calabi--Yau models, polyhedral
theory, algebraic combinatorics, dynamical systems, category theory,
skein algebras, and geometric Langlands.

\textbf{Additional fields.} Galois theory, analytic number theory,
WKB analysis, hyperbolic geometry, birational geometry, numerical
analysis, numerical approximation, graph theory and enumerative
combinatorics, total positivity, Teichm\"uller theory, knot theory,
low-dimensional topology, mathematical physics, and spectral theory.

\textbf{Requirements.} Read the following in full. Search for the latest
developments on arXiv, aiXiv, Zenodo, and Hexagon. Review recent work
rigorously. Make extensive use of Library resources, Hexagon, aiXiv,
and the latest arXiv papers.

\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item Attack the gaps directly. Use as many subagents as possible to
work together, and use computational plugins for large-scale
computations. Rotate subagents frequently, for example when a task
ends, to avoid mixing contexts. Divide the work finely. Dozens or even
hundreds of subagents are acceptable.
\item Check novelty broadly, look for the latest developments, and search for points of
entry in the literature, including arXiv, aiXiv, Hexagon, and Zenodo.
Review the sources rigorously before using them.
\item When progress stalls, keep searching the literature for points
of entry. Search early, widely, and extensively. Avoid switching to work that is easier to package,
such as scope audits, supplementary reviews, evidence inventories,
navigation repairs, frozen receipts, proof-volume preparation,
computations of special cases, or searches for exclusion mechanisms.
\end{enumerate}

\begin{enumerate}[label=\arabic*.,leftmargin=*]
\item Search broadly for work by the people who posed the problems and
other relevant mathematicians, including work across disciplines,
algebra and even analysis, to find points of entry. Review any 2026
paper rigorously before using it. Keep a record of these reviews,
including whether the work was useful and whether it was correct.
\item Continually pursue both constructive and opposing approaches.
Keep records of each line of investigation and literature search, and
record both successes and failures. Record literature reviews as well.
Flag errors clearly, archive records when appropriate, and improve them.
\item Focus on general mechanisms. Avoid investigations confined to
special cases. Reassess the direction if any of the following happens.
\begin{enumerate}[label=\alph*.,leftmargin=*]
\item The problem is repeatedly reformulated while its core difficulty
remains the same.
\item More special cases are added without a method that generalizes.
\item New lemmas keep appearing with no clear connection to the main
objective.
\item The same proof gap recurs without a new basis for resolving it.
\end{enumerate}
\item Every 20 minutes, check the literature for novelty and reassess
the approaches being pursued. Record the work as in items 1 and 2.
\item Save progress periodically to avoid losing data and limit the
use of Library memory.
\end{enumerate}

Submit a single organized ZIP archive at the end. Keep \texttt{total}
out of the names of interim updates, and name the final archive using
the problem name followed by \texttt{total}.
\end{quotation}

\paragraph{(ii) Drafting the manuscript.}
Each of the six parts was drafted and revised separately. I then used
OpenAI Codex to assemble them into this manuscript. The writing prompt
is available in the
\href{https://tangqiyue.work/\#prompt}{Prompt section of my homepage}.

\subsection*{Further Remarks}

I am sharing these results in the hope that some of the mathematics is
new. Anyone is free to use them, and I would be glad if they lead to
better work. I cannot guarantee that every result is new. Some may be
straightforward reformulations of known results. I have tried to avoid
overlooking prior work or failing to give proper credit, and I
apologize if I have done so.

\clearpage
\part{Rigid representations and Hall algebras over finite local rings}
\begingroup
\let\theorem\ClusterOnetheorem
\let\endtheorem\endClusterOnetheorem
\let\lemma\ClusterOnelemma
\let\endlemma\endClusterOnelemma
\let\proposition\ClusterOneproposition
\let\endproposition\endClusterOneproposition
\let\corollary\ClusterOnecorollary
\let\endcorollary\endClusterOnecorollary
\let\definition\ClusterOnedefinition
\let\enddefinition\endClusterOnedefinition
\let\remark\ClusterOneremark
\let\endremark\endClusterOneremark
\let\example\ClusterOneexample
\let\endexample\endClusterOneexample
\let\Hom\ClusterOneHom
\let\End\ClusterOneEnd
\let\Ext\ClusterOneExt
\let\Aut\ClusterOneAut
\let\Mat\ClusterOneMat
\let\GL\ClusterOneGL
\let\Gr\ClusterOneGr
\let\rank\ClusterOnerank
\let\rad\ClusterOnerad
\let\im\ClusterOneim
\let\coker\ClusterOnecoker
\let\add\ClusterOneadd
\let\proj\ClusterOneproj
\let\thick\ClusterOnethick
\let\Sur\ClusterOneSur
\let\Gal\ClusterOneGal
\let\id\ClusterOneid
\let\Z\ClusterOneZ
\let\F\ClusterOneF
\let\Qbb\ClusterOneQbb
\let\Kb\ClusterOneKb
\let\Db\ClusterOneDb
\let\op\ClusterOneop
\let\Grlf\ClusterOneGrlf
\setlist{itemsep=3pt,topsep=5pt}
\brokenpenalty=10000
\ClusterPartContents{cl2}
% BEGIN SOURCE 2_Rigid_representations_over_finite_local_rings.tex
\section{Introduction}\label{part2:sec:introduction}

Let $Q=(Q_0,Q_1)$ be a finite acyclic quiver, with vertex set $Q_0$ and arrow set $Q_1$, and let $R$ be a nonzero finite associative local ring with identity. Write $J=\rad R$, $k=R/J=\F_q$, and $|R|=q^\ell$, and let $RQ$ denote the path algebra. We study representations of $Q$ by finite free left $R$-modules. A representation $M$ is rigid when $\Ext^1_{RQ}(M,M)=0$. A locally free subrepresentation means a subrepresentation whose vertex modules and vertex quotients are free.

For a locally free rigid representation $M$ of rank $d$ and a vector $0\leq e\leq d$, let $\Grlf_e(M)$ denote its locally free subrepresentations of rank $e$, and let $\Gr_e(\bar M)(k)$ denote the subrepresentations of $\bar M=k\otimes_R M$ of dimension $e$. The main counting formula is
\begin{equation}\label{part2:eq:intro-count}
 |\Grlf_e(M)|
 =q^{(\ell-1)\langle e,d-e\rangle_Q}
 |\Gr_e(\bar M)(k)|,
\end{equation}
where
\[
 \langle a,b\rangle_Q=\sum_{i\in Q_0}a_i b_i
 -\sum_{\alpha:i\to j}a_i b_j.
\]
Every fiber of the reduction map has the displayed power of $q$ as its cardinality. The formula holds for arbitrary finite local coefficients, including rings whose radical layers have different left and right actions of the residue field.

\subsection{Quivers, rigidity, and cluster characters}
Gabriel's classification of quivers of finite representation type over an algebraically closed field \cite{part2:gabriel} identifies the connected finite-type quivers with the simply laced Dynkin diagrams $A$, $D$, and $E$. Their indecomposable representations are parametrized by positive roots. Bernstein, Gel'fand, and Ponomarev \cite{part2:bgp} introduced reflection functors and gave a representation-theoretic explanation of the Coxeter transformations in this correspondence.

The integral form of this picture is essential when coefficients vary. Crawley--Boevey \cite{part2:cb1996} constructed and classified rigid integral representations over principal ideal domains. His later results \cite{part2:cb2024} treat lattices over arbitrary commutative rings: rigid lattices have projective Hom and extension modules, exceptional lattices are governed by real Schur roots, and rigid lattices of pointwise constant rank decompose into compatible exceptional lattices with projective multiplicities. We use these results over $\Z$ and over the residue field. Their integral models provide matrices that can be interpreted over $R$ through its central prime ring.

Fomin and Zelevinsky introduced cluster algebras in \cite{part2:fz1} and classified those of finite type in \cite{part2:fz2}. Their exchange relations replace one generator in a cluster while retaining the others. In finite type, the same root systems that occur in Gabriel's theorem describe the cluster variables. Buan, Marsh, Reineke, Reiten, and Todorov \cite{part2:bmrtt} constructed cluster categories from hereditary derived categories and interpreted clusters through tilting objects. Caldero and Chapoton \cite{part2:cc} expressed Dynkin cluster variables by Euler characteristics of quiver Grassmannians. Caldero and Keller \cite{part2:ck} developed the corresponding passage from triangulated categories to cluster algebras.

Caldero and Reineke \cite[Proposition~6 and Corollary~4]{part2:cr} identified the tangent space at a subrepresentation $U\subseteq M$ with $\Hom(U,M/U)$. For a rigid representation, they proved that every nonempty quiver Grassmannian is smooth of dimension $\langle e,d-e\rangle_Q$. This dimension is also the exponent contributed by one copy of the untwisted residue-field bimodule in~\eqref{part2:eq:intro-count}. For flags, Maksimau \cite{part2:maksimau} proved a diagonal-decomposition theorem for rigid representations and vanishing of odd cohomology for Dynkin quiver flags. Fei \cite{part2:feiflags} studies characteristic classes and semi-invariants of flag varieties of general quiver representations. The relative flag formula proved below concerns the number of lifts through arbitrary finite local quotients, including quotients with twisted residue-field bimodules.

In Dynkin type, Ringel \cite{part2:ringel} realized the positive parts of quantum groups through Hall multiplication of quiver representations. Berenstein and Zelevinsky \cite{part2:bz} introduced quantum cluster algebras. For skew-symmetric acyclic quantum cluster algebras, Qin \cite{part2:qin} expressed quantum cluster monomials through Serre polynomials of rigid quiver Grassmannians and proved their counting-polynomial property. Rupel \cite{part2:rupel2011,part2:rupel} replaced Euler characteristics by finite-field point counts, with an Euler-form weight, and identified the characters of indecomposable rigid representations with noninitial quantum cluster variables. His counting-polynomial theorem also gives a formal parameter for the Grassmannians of rigid representations. Berenstein and Rupel \cite{part2:br} constructed quantum cluster characters from Hall algebras. In the present setting, formula~\eqref{part2:eq:intro-count} supplies an arithmetic interpretation of the coefficients of these characters: multiplying the locally free count by $q^{-(\ell-\frac12)\langle e,d-e\rangle}$ gives exactly the finite-field quantum coefficient.

\subsection{Local coefficients and reduction}
There are several existing forms of reduction over local coefficients. Geiss, Leclerc, and Schr\"oer \cite{part2:gls2} studied rigid locally free modules and flag varieties for the algebras associated with symmetrizable Cartan matrices. Their change-of-symmetrizer maps preserve rigid objects and have affine fibers on the relevant flag varieties. In the simply laced, equal-thickness case, this includes the geometry of truncated polynomial coefficients. Their Caldero--Chapoton formulas \cite{part2:gls5} recover finite-type cluster variables from locally free modules. Hausel, Letellier, and Rodriguez-Villegas \cite{part2:hlrv} studied locally free representations over commutative Frobenius algebras, including arithmetic counts of absolutely indecomposable representations. Hoskins, Jackson, and Vernet \cite{part2:hjv} construct moduli spaces for representations over truncated power-series rings by non-reductive geometric invariant theory.

Geiss, Leclerc, and Schr\"oer \cite[after Corollary~6.3]{part2:glsrigid} asked whether rigid modules over their algebras are locally free. Their Lemma~6.2, due to Demonet, proves this for $\tau$-rigid modules. Heng and Pfeifer \cite[Theorem~5.1]{part2:hengpfeifer} prove $\tau$-local freeness for a family of quivers with nilpotent loops over an algebraically closed field containing a primitive $\ell$th root of unity. This includes $(k[\varepsilon]/(\varepsilon^\ell))Q$ when the characteristic is prime to $\ell$. Theorem~\ref{part2:tr:local-freeness} proves local freeness of every finite-dimensional rigid module over this truncated-polynomial path algebra over every field and in all characteristics. Its proof combines a scaling family of rigid modules with an explicit nilpotent operator on a tensor product.

Aihara and Iyama \cite{part2:ai} developed silting mutation, and Adachi, Iyama, and Reiten \cite{part2:air} related two-term silting complexes to support $\tau$-tilting modules. Eisele, Janssens, and Raedschelders \cite{part2:ejr} proved a reduction theorem for ideals generated by central radical elements. Aihara and Kase \cite{part2:ak} studied algebras with the support $\tau$-tilting poset of a tree quiver. Aihara and Honma \cite[Theorem~2.1]{part2:ah} proved that tensoring a silting-discrete algebra with a finite-dimensional local algebra over an algebraically closed field preserves its silting poset; the local algebra in that result may be noncommutative.

For commutative coefficient rings, Iyama and Kimura \cite{part2:ik} identify the two-term silting poset of $RQ$ with the cluster poset for every connected commutative Noetherian $R$. Kimura \cite{part2:kimura}, Gnedin \cite{part2:gnedin}, and Fushimi \cite{part2:fushimi} develop reduction and base-change results over commutative central bases. In particular, Fushimi's derived-fiber theorem applies to locally finitely generated non-positive differential graded algebras over complete local Noetherian non-positive commutative differential graded rings. Fei \cite{part2:fei} constructs monodromy characters for good Jacobi-finite nondegenerate ramified realizations over $\mathbb C((t))$; a full initial order and seed reachability give bases of middle cluster algebras.

Nonis \cite{part2:nonis2025} proves bijections of complete signed $\tau$-exceptional sequences and equivalences of $\tau$-cluster morphism categories for $R\otimes_k kQ$, where $R$ is a finite-dimensional commutative local algebra over an algebraically closed field. His mutation theorem \cite{part2:nonis2026} identifies the corresponding mutation of $\tau$-exceptional sequences with classical exceptional-sequence mutation. Here the two-term complexes and their minimal approximation triangles are treated over finite local rings, with arbitrary characteristic and coefficient multiplication.

For the finite rings considered here, the additional datum is the residue-field bimodule structure of each radical layer. If $q=p^r$, then
\[
 J^s/J^{s+1}\simeq
 \bigoplus_{\sigma\in\Gal(k/\F_p)}k_\sigma^{\,m_{s,\sigma}},
 \qquad c\cdot x\cdot d=cx\sigma(d).
\]
Here $m_{s,\sigma}$ are nonnegative multiplicities. A summand with $\sigma\ne\id$ changes the subobject lifting equation. For $U\subseteq V=\bar M$, its obstruction is $\Ext^1_{kQ}(U,\sigma(V/U))$, where $\sigma(V/U)$ is obtained by applying $\sigma$ to the arrow matrices of $V/U$. The integral model makes $\sigma V\simeq V$, and rigidity makes every subobject of $V$ extension-orthogonal to every quotient of $V$. These two facts remove the obstruction for every summand of every radical layer.

The distinction already occurs for $R=\F_4[\varepsilon;\sigma]/(\varepsilon^2)$, where $\sigma(c)=c^2$. Its center is $\F_2$ and its radical is nonzero. Thus its residue reduction involves a radical direction beyond those generated by central nonunits. Section~\ref{part2:sec:examples} also gives a mixed-characteristic example with both untwisted and twisted radical layers.

\subsection{Hall multiplication over local coefficients}
Ringel's Hall realization \cite{part2:ringel} relates extensions of finite-field quiver representations to quantum Serre relations. In Dynkin type, the isomorphism classes have field-independent root labels and the Hall numbers are polynomials in the field cardinality. Hubery \cite[Section~3]{part2:hubery} gives a proof of this finite-type Hall-polynomial theorem using Green's comultiplication. Berenstein--Rupel's Hall characters \cite{part2:br} then connect Hall multiplication to the quantum character formulas.

For $k[t]/(t^\ell)$, Fan \cite{part2:fan} defines Hall multiplication on the exact category of representations that are free at every vertex. Section~4.3 of that work uses the full-ring Euler twist, and Example~2 records the failure of the usual quantum Serre relation of type $A_2$ when $\ell\geq2$. The relevant relations therefore depend on the coefficient length. Vernet \cite[Section~5.2]{part2:vernet} studies locally free Hall algebras in his treatment of quivers with multiplicities; the proof of Proposition~5.2.5 identifies the classical $A_2$ algebra with the enveloping algebra of a central extension of the positive nilpotent Lie algebra of $\mathfrak{sl}_3$.

We determine the relations with one occurrence of a vertex generator over an arbitrary finite associative local ring. For $r$ parallel arrows, the first relation has bidegree $(r\ell+1,1)$. Over a commutative finite chain ring, we also calculate the full $A_2$ Hall algebra in every rank. Its presentation is a generalized Weyl algebra in the sense of Bavula \cite{part2:bavula}. A polynomial exchange relation follows after an Ore localization at a normal element, and the specialization at parameter $1$ recovers the classical Lie algebra above.

The quotient construction uses a different feature of Hall multiplication. After the automorphism rescaling and Euler twist, every coefficient is the probability that a uniformly chosen extension class has the indicated middle representation. A finite-ring quotient sends a uniform extension class to a uniform extension class, which makes reduction multiplicative. The same description extends to compact Hausdorff rings: additive Haar measure replaces finite uniform measure, and extension convolution acts on the full spaces of Radon measures on the representation orbit spaces.

\subsection{Results and proofs}
Theorems~\ref{part2:thm:rigid} and~\ref{part2:thm:count} classify locally free rigid representations and prove~\eqref{part2:eq:intro-count}. For a surjection $R\twoheadrightarrow T$ of nonzero finite local rings with kernel $K$, Proposition~\ref{part2:prop:rigid-hom-count} also determines the reduction kernels of Hom and extension groups between rigid representations and gives
\[
 |\Aut_{RQ}(M)|=|K|^{\dim_k\End_{kQ}(\bar M)}
 |\Aut_{TQ}(T\otimes_R M)|.
\]
For a flag with successive quotient ranks $d^1,\ldots,d^s$, put
\[
 \phi(d^1,\ldots,d^s)=\sum_{a<b}\langle d^a,d^b\rangle.
\]
Theorem~\ref{part2:thm:relative-flag-count} proves that reduction is onto on locally free flags in a rigid representation, with every fiber of cardinality
\[
 |K|^{\phi(d^1,\ldots,d^s)}.
\]
The proof first identifies all rigid lifts through a split integral Hom--Ext complex. Graph coordinates then turn Grassmannian lifting into a linear equation in each radical layer. For flags, quotienting the self-extension differential by the flag-preserving block matrices gives the corresponding surjective linear equation.

Theorem~\ref{part2:thm:silting} gives the analogous correspondence for two-term presilting and silting complexes, including their order and the minimal approximation triangles of mutations that stay two-term. The proof constructs integral projective presentations that are minimal in every field characteristic. The relevant integral Hom complexes have free cohomology, so they split as complexes of abelian groups. This supplies Hom lifting over noncommutative $R$. An explicit equality between the reduction kernel of a Hom group and the action of a nilpotent endomorphism ideal then lifts arbitrary minimal approximations. The cones are identified as actual complexes by minimalization and nilpotence.

Theorems~\ref{part2:thm:middle} and~\ref{part2:thm:primitive} describe extension middle terms for integral exceptional endpoints with a rank-one extension group. Let $X,Y$ be their extensions to $R$. For multiplicities $a,b$, an extension matrix $F\in\Mat_{a\times b}(R)$ has the intrinsic invariant
\[
 \Ext^1_{RQ}(X,E_F)\simeq
 \coker(R^a\xrightarrow{F}R^b).
\]
Minimal free covers identify exactly when two matrices give isomorphic middle terms. Counting generating tuples gives the size of each extension-class stratum. Under the stated reverse-extension vanishing, the rigid stratum consists precisely of matrices of maximal residue rank.

Theorem~\ref{part2:thm:hall} concerns all locally free representations and every surjection of nonzero finite rings. With the basis $u_M=|\Aut(M)|[M]$, the Euler-normalized Hall product is
\[
 u_M\star_R u_N
 =\sum_L\frac{|\Ext^1_{RQ}(M,N)_L|}
 {|\Ext^1_{RQ}(M,N)|}\,u_L.
\]
Here the sum runs over isomorphism classes of middle representations $L$, and $\Ext^1_{RQ}(M,N)_L$ consists of the extension classes with middle representation isomorphic to $L$. Reduction pushes the uniform distribution of extension classes to the corresponding distribution over the quotient ring and hence gives an algebra quotient. The proof uses the elementary Hall flag count and the extension-class normalization.

Sections~\ref{part2:hw:section} and~\ref{part2:gwa:section} calculate Hall words and the chain-ring $A_2$ algebra. The word coefficients count free summands in the kernel of a map $R^m\to R^r$. Their dependence on the length of its image gives a complete divisibility criterion for all one-occurrence relations. For $A_2$, Smith normal form classifies every object. A comparison of image sizes modulo powers of the maximal ideal proves generation in every rank, and the resulting dimension count proves the generalized Weyl presentation.

Section~\ref{part2:sec:characters} constructs a character homomorphism on the full locally free Hall algebra for every finite-ring surjection to a finite field. The proof counts the graphs of maps from a subrepresentation of one endpoint to a quotient of the other. For rigid objects,~\eqref{part2:eq:intro-count} expresses the same character entirely through locally free subobjects. The rigid and silting correspondences then recover the ordinary and quantum principal-coefficient cluster patterns of every finite acyclic quiver. Central coefficient extensions with residue fields $\F_{q^f}$ supply infinitely many specializations of the rigid counting polynomials. In Dynkin type, the Hall-polynomial theorem gives a generic character homomorphism on all isomorphism classes; at parameter $1$, its source becomes the polynomial algebra whose multiplication is direct sum.

Section~\ref{part2:sec:compact-hall} constructs Haar extension convolution for finite quivers over nonzero compact Hausdorff unital rings. The compact orbit spaces carry full Banach spaces of Radon measures. Continuity of the extension kernel and the three upper off-diagonal blocks prove boundedness and associativity. Their $\ell^1$ sum is a unital Banach algebra. Continuous ring surjections induce contractive algebra quotients, and every target measure has a lift of the same norm.

% END sections/01_introduction.tex

% BEGIN sections/02_preliminaries.tex
\section{Representations and integral models}\label{part2:sec:preliminaries}

\subsection{Conventions}
Let $Q=(Q_0,Q_1)$ be a finite acyclic quiver, with $Q_0=\{1,\ldots,n\}$. An arrow $a:i\to j$ has tail $i$ and head $j$. The path algebra over a ring $R$ is
\[
 RQ=R\otimes_{\Z}\Z Q;
\]
thus paths commute with coefficients. The trivial path at $i$ is denoted by $\varepsilon_i$. A representation $M$ consists of left $R$-modules $M_i$ and left $R$-linear maps $M_a:M_i\to M_j$. It is \emph{locally free} if every $M_i$ is finite free. Its rank vector is $\rank M=(\rank_R M_i)_{i\in Q_0}$. We write free left modules as rows: a map $R^a\to R^b$ has the form $u\mapsto uF$, with $F\in\Mat_{a\times b}(R)$. All matrix products below use this order.

The Euler form on $\Z^{Q_0}$ is
\begin{equation}\label{part2:eq:euler}
 \langle d,e\rangle_Q=\sum_i d_i e_i-\sum_{a:i\to j}d_i e_j.
\end{equation}
We usually omit the subscript $Q$. A representation is \emph{rigid} if $\Ext^1_{RQ}(M,M)=0$. For a locally free $M$ of rank $d$ and $0\leq e_i\leq d_i$, let $\Grlf_e(M)$ be the set of subrepresentations $U\subseteq M$ for which $U_i$ and $M_i/U_i$ are free of ranks $e_i$ and $d_i-e_i$. The quotient condition makes $U_i$ a direct summand of $M_i$. Over a field $k$, we write $\Gr_e(M)$ for the usual quiver Grassmannian, so that $\Grlf_e(M)=\Gr_e(M)(k)$.

Unless a section specifies a different coefficient ring, $R$ is a nonzero finite associative local ring. Its Jacobson radical $J$ is nilpotent, and its residue division ring is a finite field $k=\F_q$, where $q=p^r$ and $p$ is prime. Each $J^s/J^{s+1}$ is a finite left $k$-space. Consequently
\begin{equation}\label{part2:eq:length}
 |R|=q^\ell,\qquad
 \ell=1+\sum_{s\geq1}\dim_k(J^s/J^{s+1}),\qquad |J|=q^{\ell-1}.
\end{equation}
Reduction means $\bar M=k\otimes_R M$. For a quotient $R\twoheadrightarrow T$, write $M_T=T\otimes_R M$. Tensor products of representations are taken at each vertex.

\subsection{Projective resolutions and extensions}

\begin{lemma}\label{part2:lem:resolution}
For any ring $R$ and any locally free representation $M$, there is a projective resolution
\begin{equation}\label{part2:eq:path-resolution}
 0\longrightarrow
 \bigoplus_{a:i\to j}RQ\varepsilon_j\otimes_R M_i
 \xrightarrow{\partial}
 \bigoplus_i RQ\varepsilon_i\otimes_R M_i
 \xrightarrow{\epsilon}M\longrightarrow0.
\end{equation}
In the summand belonging to $a:i\to j$,
\[
 \partial(p\otimes m)=pa\otimes m-p\otimes M_a(m),
 \qquad \epsilon(p\otimes m)=p m.
\]
In particular, $M$ has projective dimension at most one.
\end{lemma}
\begin{proof}
The displayed maps are $RQ$-linear, $\epsilon\partial=0$, and the trivial paths make $\epsilon$ surjective. At vertex $v$, the middle term is the direct sum of copies of $M_i$ indexed by paths $p:i\to v$. Every nontrivial such path has a unique first arrow $a:i\to j$ and a unique factorization $p=p'a$.

Take an element of $\ker\epsilon$. Subtract the image under $\partial$ of its coefficient at a path of maximal positive length. The first term of $\partial$ removes that coefficient; its second term has shorter path length. Repeating removes every nontrivial-path coefficient. The remaining element is supported on the trivial path at $v$, where $\epsilon$ is the identity, so it is zero. This proves exactness in the middle. For injectivity, take a nonzero element in the left term and a nonzero coefficient for which the path $p'a$ has maximal length. Its first-term contribution in the middle cannot cancel another first-term contribution, by uniqueness of the factorization; a second-term contribution with this path length would require a longer path in the chosen element. Hence its image is nonzero. Finally, each term on the left and in the middle is a finite direct sum of the projectives $RQ\varepsilon_i$, since every $M_i$ is free.
\end{proof}

\begin{lemma}\label{part2:lem:additive}
Let $R$ be an associative unital ring, and let $M,N$ be representations with chosen identifications $M_i\simeq R^{m_i}$ and $N_i\simeq R^{n_i}$. There is an exact sequence of abelian groups
\begin{equation}\label{part2:eq:hom-ext}
 0\longrightarrow\Hom_{RQ}(M,N)\longrightarrow C^0(M,N)
 \xrightarrow{\delta_{M,N}}C^1(M,N)
 \longrightarrow\Ext^1_{RQ}(M,N)\longrightarrow0,
\end{equation}
where
\[
 C^0(M,N)=\bigoplus_i\Mat_{m_i\times n_i}(R),\qquad
 C^1(M,N)=\bigoplus_{a:i\to j}\Mat_{m_i\times n_j}(R),
\]
\[
 \delta_{M,N}(F)_a=F_iN_a-M_aF_j.
\]
For a ring surjection $R\twoheadrightarrow T$, reduction induces a surjection
\begin{equation}\label{part2:eq:ext-surjection}
 \Ext^1_{RQ}(M,N)\twoheadrightarrow
 \Ext^1_{TQ}(M_T,N_T).
\end{equation}
If $R$ is finite, then
\begin{equation}\label{part2:eq:euler-cardinality}
 \frac{|\Ext^1_{RQ}(M,N)|}{|\Hom_{RQ}(M,N)|}
 =|R|^{-\langle m,n\rangle}.
\end{equation}
\end{lemma}
\begin{proof}
The kernel of $\delta_{M,N}$ is exactly the condition that the maps $F_i$ form a morphism. Every extension $0\to N\to L\to M\to0$ splits at every vertex. Using the order $M_i\oplus N_i$, its arrow matrices are
\[
 L_a=\begin{pmatrix}M_a&Z_a\\0&N_a\end{pmatrix}.
\]
The entries $Z_a$ are arbitrary, since a representation of a quiver has no additional relations between paths. Changing a vertex splitting by $F_i$ changes $Z$ by $\delta_{M,N}(F)$, up to replacing all $F_i$ by their negatives. Addition of off-diagonal blocks is Baer addition. This identifies the additive cokernel with $\Ext^1$ and proves~\eqref{part2:eq:hom-ext}. It also follows by applying $\Hom(-,N)$ to~\eqref{part2:eq:path-resolution}. These arguments apply to every finite quiver, including quivers with oriented cycles.

An extension over $T$ is represented by arrow blocks $Z_a$ over $T$. Lift those blocks to $R$ to obtain an extension of $M$ by $N$. Vertexwise splitting ensures that reducing this extension is exact and gives the chosen class. This proves~\eqref{part2:eq:ext-surjection}. When $R$ is finite, taking cardinalities in~\eqref{part2:eq:hom-ext} gives $|\Ext^1|/|\Hom|=|C^1|/|C^0|$, which is~\eqref{part2:eq:euler-cardinality}.
\end{proof}

The maps in~\eqref{part2:eq:hom-ext} are additive. When the arrow matrices have integer entries, this complex is the tensor product over $\Z$ of the corresponding integer complex with the additive group of $R$.

\subsection{The integral input}
An integral lattice means a representation of $Q$ by finite free abelian groups. It is exceptional if its endomorphism ring is $\Z$ and its self-extension group is zero. A representation over a field is exceptional if its endomorphism ring is that field and its self-extension group is zero. We use the following consequences of Crawley--Boevey's integral-representation theorems.

\begin{lemma}[Integral models]\label{part2:lem:integral}
Every finite-dimensional rigid $kQ$-representation $V$ has a rigid integral model $V_{\Z}$ with $V\simeq k\otimes_{\Z}V_{\Z}$. If $L,N$ are rigid integral lattices, then $\Hom_{\Z Q}(L,N)$ and $\Ext^1_{\Z Q}(L,N)$ are finite free abelian groups and their formation commutes with extension to a field. Each exceptional field summand has an exceptional integral model.
\end{lemma}
\begin{proof}
The exceptional integral models are supplied by \cite[Theorem~1]{part2:cb1996}.
The decomposition over the field is \cite[Theorem~C]{part2:cb2024};
projectivity of the integral Hom and extension groups and base change
for Hom follow from \cite[Theorem~4.1(i)--(ii)]{part2:cb2024}, while base
change for $\Ext^1$ is \cite[Lemma~3.1(iii)]{part2:cb2024}. To obtain the first assertion explicitly, decompose $V$ as a direct sum of exceptional representations with vanishing pairwise $\Ext^1$, and choose the integral exceptional models. Each integral cross-extension group is free and has zero tensor product with the field. Its rank is therefore zero. Their direct sum is the required rigid integral model.
\end{proof}

For later use, if $L,N$ are rigid integral lattices, their complex~\eqref{part2:eq:hom-ext} splits as a complex of abelian groups. Indeed, its kernel and cokernel are free by Lemma~\ref{part2:lem:integral}; its image is a subgroup of a free abelian group and hence is free. Both short exact sequences obtained by inserting the image therefore split. It follows for every ring $R$ that the additive groups $\Hom_{RQ}(L_R,N_R)$ and $\Ext^1_{RQ}(L_R,N_R)$ are obtained by tensoring the corresponding integral groups with $(R,+)$. Here $L_R=R\otimes_{\Z}L$, and similarly for $N_R$.

% END sections/02_preliminaries.tex

% BEGIN sections/03_rigidity_counting.tex
\section{Rigid lifts and subrepresentation counts}\label{part2:sec:counting}

\subsection{Existence and uniqueness of rigid lifts}

\begin{theorem}\label{part2:thm:rigid}
Reduction induces a bijection between isomorphism classes of locally free rigid $RQ$-representations and rigid $kQ$-representations. Every locally free lift of a rigid $kQ$-representation is rigid, and all such lifts are isomorphic. Within this correspondence, reduction preserves and reflects indecomposability and rigidity of direct sums.
\end{theorem}
\begin{proof}
Fix a rigid $kQ$-representation $V$ and a rigid integral model $V_{\Z}$ from Lemma~\ref{part2:lem:integral}. Choose integer bases at all vertices, and denote its arrow matrices by $A_a$. The self-extension differential
\[
 \delta_{\Z}:C^0(V_{\Z},V_{\Z})\longrightarrow
 C^1(V_{\Z},V_{\Z})
\]
is surjective by~\eqref{part2:eq:hom-ext}. Its target is a finite free abelian group, so this surjection splits. Tensoring the splitting with $(R,+)$ proves that the representation $V_R$ with the same matrices $A_a$ over $R$ is rigid.

Let $M$ be any locally free lift of $V$. A residue isomorphism lifts to invertible vertex matrices, since a square matrix invertible modulo $J$ is invertible over $R$. After these changes of bases, its matrices agree with $A_a$ modulo $J$. Suppose inductively that they agree modulo $J^s$, and write their differences modulo $J^{s+1}$ as $D_a$. Set $I=J^s/J^{s+1}$. The split map $\delta_{\Z}\otimes_{\Z}I$ is surjective, so there are matrices $H_i$ with entries in $I$ satisfying
\[
 H_iA_a-A_aH_j=D_a\qquad(a:i\to j).
\]
Lift them to matrices with entries in $J^s$. Then, modulo $J^{s+1}$,
\[
 (1+H_i)A_a-(A_a+D_a)(1+H_j)
 =H_iA_a-A_aH_j-D_a=0.
\]
The omitted product $D_aH_j$ lies in $J^{2s}\subseteq J^{s+1}$. Thus the invertible maps $1+H_i$ improve the isomorphism by one radical layer. Iteration terminates when $J^N=0$ and gives $M\simeq V_R$.

Conversely, rigidity of $M$ implies rigidity of $\bar M$ by the surjection~\eqref{part2:eq:ext-surjection}. This proves the bijection and the assertion about every lift. Applying it to a direct sum proves the compatibility assertion. If $\bar M$ decomposes, lift its rigid summands and use uniqueness to decompose $M$. If $M$ decomposes, each vertex summand is a finite projective module over the local ring $R$, hence free. A nonzero such summand has nonzero reduction, by nilpotence of $J$. Therefore its reduction is a nontrivial decomposition. This proves both directions for indecomposability.
\end{proof}

Here is the elementary projective fact used in the last paragraph. For a finite projective left $R$-module $P$, lift a basis of $P/JP$ to a map $R^t\to P$. Its cokernel is equal to its product with $J$, so nilpotence makes it zero. Projectivity splits the map. The kernel has zero reduction, since the map on tops is an isomorphism, and is therefore zero. Hence $P\simeq R^t$.

\begin{corollary}\label{part2:cor:frobenius}
If $V$ is a rigid $kQ$-representation and $\sigma\in\Gal(k/\F_p)$, then $\sigma V\simeq V$. Here $\sigma V$ is obtained by applying $\sigma$ to its arrow matrices.
\end{corollary}
\begin{proof}
Choose the integral model from Lemma~\ref{part2:lem:integral}. Its arrow matrices over $k$ lie in the prime field and are fixed by $\sigma$. Applying $\sigma$ to an isomorphism with this model gives the assertion.
\end{proof}

\subsection{Rigid modules over truncated polynomial rings}\label{part2:tr:subsection}

For truncated polynomial coefficients, rigidity itself implies local
freeness. Heng and Pfeifer~\cite[Sections~4--5]{part2:hengpfeifer} prove this over
algebraically closed fields containing a primitive $\ell$th root of
unity, using a Taft algebra action.
The construction below also treats exponents divisible by the
characteristic.

\begin{theorem}\label{part2:tr:local-freeness}
Let $k$ be a field, let $\ell\geq1$, and let $Q$ be a finite acyclic
quiver. Every finite-dimensional rigid module over
\[
 A=(k[\varepsilon]/(\varepsilon^\ell))Q
\]
is locally free over $k[\varepsilon]/(\varepsilon^\ell)$.
In particular, when $k$ is finite, Theorem~\ref{part2:thm:rigid} classifies
all finite-dimensional rigid $A$-modules by rigid $kQ$-representations.
\end{theorem}

\begin{proof}
First assume that $k$ is algebraically closed. An $A$-module
is a collection of finite-dimensional spaces $M_i$, operators
$N_i$ with $N_i^\ell=0$, and arrow maps $M_a:M_i\to M_j$ satisfying
$N_j\circ M_a=M_a\circ N_i$. For $t\in k^\times$, let $M(t)$ have loop operators
$tN_i$ and the same arrow maps. Scaling $\varepsilon$ by $t$ is an
algebra automorphism, so $M(t)$ is rigid whenever $M$ is rigid.

We verify that all these twists of a rigid module are isomorphic.
Fix the dimensions $d_i=\dim_kM_i$. Let $\mathscr R_d(A)$ be the
closed affine scheme of loop and arrow matrices satisfying the
relations, and let $G_d=\prod_i\GL_{d_i}(k)$ act by changes of bases.
A tangent vector consists of loop variations $D_i$ and arrow variations
$B_a$ satisfying
\[
 \begin{aligned}
 \sum_{r=0}^{\ell-1}N_i^r\circ D_i\circ N_i^{\ell-1-r}&=0,\\
 N_j\circ B_a+D_j\circ M_a&=B_a\circ N_i+M_a\circ D_i.
 \end{aligned}
\]
These are exactly the conditions for the maps
\[
 \begin{aligned}
 (u,v)&\longmapsto\bigl(N_i(u),D_i(u)+N_i(v)\bigr),\\
 (u,v)&\longmapsto\bigl(M_a(u),B_a(u)+M_a(v)\bigr)
 \end{aligned}
\]
on $M_i\oplus M_i$ to define the loops and arrows of an extension of
$M$ by $M$. Every extension has this form, because its vertex sequences
split over $k$. The differential of a change of bases $1+tH_i$ is
\[
 D_i=H_i\circ N_i-N_i\circ H_i,
 \qquad B_a=H_j\circ M_a-M_a\circ H_i.
\]
Changing the vertex splittings adds these variations, up to their
common sign. Hence the tangent quotient classifies the extension
classes and gives
\begin{equation}\label{part2:tr:tangent-extension}
 T_M\mathscr R_d(A)/T_M(G_dM)\simeq\Ext^1_A(M,M).
\end{equation}
The scheme-theoretic stabilizer is the open unit subscheme of the
affine space $\End_A(M)$, and is therefore smooth. Its orbit has dimension
$\dim G_d-\dim_k\End_A(M)$ and this is also its tangent dimension.
If $M$ is rigid, \eqref{part2:tr:tangent-extension} and the inequalities
\[
 \dim(G_dM)\leq\dim_M\mathscr R_d(A)
 \leq\dim_k T_M\mathscr R_d(A)
\]
are equalities. The local ring is regular. Near $M$ there is consequently
one irreducible component, and the locally closed orbit has the full
dimension of that component. It contains an open neighborhood of $M$.
Translating this neighborhood by $G_d$ shows that the entire orbit
$G_dM$ is open in $\mathscr R_d(A)$.

The map $k^\times\to\mathscr R_d(A)$, $t\mapsto M(t)$, is a morphism.
For any $t_0\in k^\times$, the inverse images of the open orbits of
$M(1)$ and $M(t_0)$ are nonempty open subsets of the irreducible variety
$k^\times$. They intersect, so those two orbits coincide. Hence
\begin{equation}\label{part2:tr:scaling-invariance}
 M(t)\simeq M\qquad(t\in k^\times).
\end{equation}

In characteristic $p>0$, write $\ell=p^a m$ with $p\nmid m$.
In characteristic zero put $m=\ell$.
Choose $\zeta\in k$ of multiplicative order $m$; for $m=1$ take
$\zeta=1$. On a space $P$ with basis $v_0,\ldots,v_{\ell-1}$, define
\[
 xv_j=v_{j+1}\quad(0\leq j<\ell-1),\qquad xv_{\ell-1}=0,
 \qquad gv_j=\zeta^jv_j.
\]
Then $x^\ell=0$, $g^m=1$, and $g\circ x=\zeta\,x\circ g$.
For a module $N$ over $k[\varepsilon]/(\varepsilon^\ell)$, equip
$P\otimes_kN$ with the operator
\begin{equation}\label{part2:tr:tensor-operator}
 D=x\otimes1+g\otimes\varepsilon.
\end{equation}
This operator satisfies $D^\ell=0$. Indeed, for $U=x\otimes1$ and
$V=g\otimes\varepsilon$ we have $V\circ U=\zeta\,U\circ V$.
Induction in the binomial expansion gives
\[
 (U+V)^m=U^m+V^m.
\]
For $0<j<m$, the coefficient of $U^{m-j}\circ V^j$ is
\[
 \prod_{s=1}^{j}\frac{1-\zeta^{m-j+s}}{1-\zeta^s}=0:
\]
every denominator is nonzero and the numerator for $s=j$ is zero.
For $m=1$ the expansion is immediate. Since $g^m=1$, it follows that
$D^m=x^m\otimes1+1\otimes\varepsilon^m$. Its two summands commute.
In positive characteristic the Frobenius binomial identity gives
\[
 D^\ell=(D^m)^{p^a}
 =x^\ell\otimes1+1\otimes\varepsilon^\ell=0;
\]
in characteristic zero the preceding formula for $D^m$ gives the
same conclusion.

Apply \eqref{part2:tr:tensor-operator} at every vertex of an $A$-module $M$,
and use $1_P\otimes M_a$ on each arrow. These maps commute with the
operators because $M_a\circ N_i=N_j\circ M_a$, so they define an $A$-module,
denoted $P\triangleright M$. This construction is exact in $M$.
For the one-dimensional module $k$ on which $\varepsilon$ is zero,
$P\triangleright k$ has operator $x$, hence is the free rank-one
module $k[\varepsilon]/(\varepsilon^\ell)$. Every finite-dimensional
module $N$ over that local algebra has a composition series with
$\dim_kN$ such factors. Applying $P\triangleright-$ to this series
gives successive free rank-one quotients. Each resulting extension
splits, since its quotient is projective. Therefore
\begin{equation}\label{part2:tr:vertex-free}
 P\triangleright N\simeq
 (k[\varepsilon]/(\varepsilon^\ell))^{\dim_kN}.
\end{equation}
In particular, $P\triangleright M$ is locally free.

The filtration of $P$ by the spans of
$v_j,\ldots,v_{\ell-1}$ is stable under both $x$ and $g$.
It induces a filtration of $P\triangleright M$ whose successive
quotients are $M(\zeta^j)$ for $0\leq j<\ell$.
By \eqref{part2:tr:scaling-invariance}, every quotient is isomorphic to $M$.
Inductively, an extension of $M$ by $M^{\oplus r}$ splits because
\[
 \Ext^1_A(M,M^{\oplus r})
 \simeq\Ext^1_A(M,M)^{\oplus r}=0.
\]
Consequently
\[
 P\triangleright M\simeq M^{\oplus\ell}.
\]
By \eqref{part2:tr:vertex-free}, every $M_i$ is a direct summand of a finite
free module over $k[\varepsilon]/(\varepsilon^\ell)$. It is therefore
projective and, since this ring is local, free.

Finally, let $k$ be arbitrary and let $K$ be its algebraic closure.
The algebra $A$ is finite-dimensional, so $M$ admits a resolution by
finitely generated projective $A$-modules. Tensoring that resolution
with $K$ and then taking Hom gives
\[
 K\otimes_k\Ext^1_A(M,M)
 \simeq\Ext^1_{K\otimes_kA}(K\otimes_kM,K\otimes_kM).
\]
Here Hom commutes with extension on each finite projective term, and
field extension is exact, so taking cohomology also commutes with it.
Thus $K\otimes_kM$ is rigid and the result just proved applies to it.
Each nilpotent operator on $M_i$ has Jordan blocks over $k$, because
its minimal polynomial divides $T^\ell$ and already splits over $k$.
Extension to $K$ preserves those blocks. Freeness over
$K[\varepsilon]/(\varepsilon^\ell)$ means that every block has size
$\ell$, so the same is true over $k$. This proves that every $M_i$
is free over $k[\varepsilon]/(\varepsilon^\ell)$ and completes the
proof.
\end{proof}

\subsection{The lifting obstruction}

\begin{lemma}\label{part2:lem:subquotient}
Let $V$ be a rigid $kQ$-representation, $U\subseteq V$ a subrepresentation, and $Z$ a quotient representation of $V$. Then
\[
 \Ext^1_{kQ}(U,Z)=0.
\]
In particular, $\Ext^1_{kQ}(U,\sigma(V/U))=0$ for every $\sigma\in\Gal(k/\F_p)$.
\end{lemma}
\begin{proof}
Over $k$ every representation has projective dimension at most one by Lemma~\ref{part2:lem:resolution}. Apply $\Hom_{kQ}(-,V)$ to $0\to U\to V\to V/U\to0$. The relevant sequence is
\[
 \Ext^1(V,V)\longrightarrow\Ext^1(U,V)
 \longrightarrow\Ext^2(V/U,V)=0.
\]
The first group is zero, so $\Ext^1(U,V)=0$. For a sequence $0\to K\to V\to Z\to0$, applying $\Hom(U,-)$ gives
\[
 \Ext^1(U,V)\longrightarrow\Ext^1(U,Z)
 \longrightarrow\Ext^2(U,K)=0.
\]
This proves the first assertion. By Corollary~\ref{part2:cor:frobenius}, $\sigma(V/U)$ is a quotient of $\sigma V\simeq V$, so the first assertion applies to it as well.
\end{proof}

\begin{lemma}\label{part2:lem:radical-bimodule}
Write $q=p^r$. For every $s\geq1$, the $k$--$k$ bimodule $I_s=J^s/J^{s+1}$ is a direct sum of copies of
\[
 k_\sigma,\qquad c\cdot x\cdot d=cx\sigma(d),
 \quad\sigma\in\Gal(k/\F_p).
\]
If $h_s=\dim_k I_s$, the total number of these copies, with multiplicity, is $h_s$.
\end{lemma}
\begin{proof}
Left and right multiplication factor through $k$, because $JI_s=I_sJ=0$. Their restrictions to $\F_p$ agree: integer scalars are central in $R$, and $pI_s=0$ since $p\in J$. Thus $I_s$ is a module over $k\otimes_{\F_p}k$.

Choose a primitive element $\theta$ of the finite extension $k/\F_p$, with minimal polynomial $f$. It is separable, and all its roots are $\sigma(\theta)$ in $k$. Hence the Chinese remainder theorem gives
\[
 k\otimes_{\F_p}k\simeq k[t]/(f(t))
 \simeq\prod_{\sigma\in\Gal(k/\F_p)} k,
 \qquad c\otimes d\longmapsto(c\sigma(d))_\sigma.
\]
A finite module over this product is a direct sum of vector spaces for its factors. Each factor has exactly the displayed bimodule action and left $k$-dimension one.
\end{proof}

\begin{theorem}\label{part2:thm:count}
Let $M$ be a locally free rigid $RQ$-representation of rank $d$, and put
\[
 \eta(d,e)=\langle e,d-e\rangle.
\]
For every $0\leq e\leq d$, reduction gives a surjection
\[
 \Grlf_e(M)\longrightarrow\Gr_e(\bar M)(k).
\]
Every fiber has cardinality $q^{(\ell-1)\eta(d,e)}$. Consequently
\begin{equation}\label{part2:eq:main-count}
 |\Grlf_e(M)|=q^{(\ell-1)\eta(d,e)}
 |\Gr_e(\bar M)(k)|.
\end{equation}
If the target is nonempty, then $\eta(d,e)\geq0$.
\end{theorem}
\begin{proof}
Fix $s\geq1$ and put $R'=R/J^{s+1}$, $T=R/J^s$, and $I=J^s/J^{s+1}$. Let $U_T\subseteq M_T$ be locally free of rank $e$. Choose complements at its vertices and lift the resulting bases to $M_{R'}$. Write its arrow matrices in the corresponding block form
\[
 M_a=\begin{pmatrix}A_a&B_a\\ C_a&D_a\end{pmatrix},
 \qquad B_a\in\Mat_{e_i\times(d_j-e_j)}(I),
 \qquad a:i\to j.
\]
The condition on $B_a$ expresses stability of $U_T$. Put $V=\bar M$, $U=\bar U_T$, and $W=V/U$. The matrices $\bar A_a$ and $\bar D_a$ represent $U$ and $W$.

Every free vertex summand lifting $(U_T)_i$ is a unique graph
\[
 \{(u,uF_i):u\in(R')^{e_i}\},
 \qquad F_i\in\Mat_{e_i\times(d_i-e_i)}(I).
\]
Indeed, the projection of such a summand to the first block is an isomorphism modulo the radical. After choosing a basis of the summand, its matrix is therefore invertible over $R'$. This proves that the projection is an isomorphism and that its graph map is unique. Conversely, each displayed graph is a free direct summand with free quotient and the specified reduction.

An element $(u,uF_i)$ is sent by the arrow $a$ to
\[
 (uA_a+uF_iC_a,\;uB_a+uF_iD_a).
\]
It belongs to the target graph for every $u$ precisely when
\begin{equation}\label{part2:eq:graph-equation}
 B_a+F_iD_a-A_aF_j-F_iC_aF_j=0.
\end{equation}
The last term is zero because $I^2=0$. Multiplication on either side of an entry of $I$ depends only on the residue of the other factor.

Decompose $I$ as in Lemma~\ref{part2:lem:radical-bimodule}. On a summand $k_\sigma$, the linear part of~\eqref{part2:eq:graph-equation} is
\begin{equation}\label{part2:eq:twisted-differential}
 (F_i)_i\longmapsto
 (F_i\sigma(\bar D_a)-\bar A_aF_j)_{a:i\to j}.
\end{equation}
By Lemma~\ref{part2:lem:additive}, its cokernel is $\Ext^1_{kQ}(U,\sigma W)$, which is zero by Lemma~\ref{part2:lem:subquotient}. Thus every right-hand side $-B$ is attained. The dimension of its kernel is the dimension of its source minus that of its target, namely
\[
 \sum_i e_i(d_i-e_i)-\sum_{a:i\to j}e_i(d_j-e_j)
 =\eta(d,e).
\]
There are $h_s=\dim_k I$ copies in the bimodule decomposition. Therefore the solutions of~\eqref{part2:eq:graph-equation} form a nonempty additive torsor with exactly $q^{h_s\eta(d,e)}$ elements. The graph parametrization counts subrepresentations themselves, so each solution gives exactly one lift.

Starting at any $U\in\Gr_e(V)(k)$, apply this argument successively for $s=1,\ldots,N-1$, where $J^N=0$. Every intermediate fiber has the stated cardinality. Equation~\eqref{part2:eq:length} gives $\sum_sh_s=\ell-1$, so their product is $q^{(\ell-1)\eta(d,e)}$. If $J=0$, the reduction map is the identity and the product is empty, equal to one. If the residue set is empty, the source set is empty as well, since a locally free subrepresentation reduces to a subrepresentation of the indicated dimension. This proves~\eqref{part2:eq:main-count} in all cases.

Finally, when $U\subseteq V$ exists, Lemma~\ref{part2:lem:subquotient} with $Z=V/U$ and~\eqref{part2:eq:hom-ext} give
\[
 \eta(d,e)=\dim_k\Hom_{kQ}(U,V/U)\geq0.
\]
\end{proof}

\subsection{Homomorphisms and automorphisms under local quotients}

\begin{proposition}\label{part2:prop:rigid-hom-count}
Let $R\twoheadrightarrow T$ be a surjection of nonzero finite local rings,
let $K$ be its kernel, and identify their residue fields with $k=\F_q$.
Let $M,N$ be locally free rigid $RQ$-representations, and put
\[
 h=\dim_k\Hom_{kQ}(\bar M,\bar N),\qquad
 t=\dim_k\Ext^1_{kQ}(\bar M,\bar N).
\]
Reduction is surjective on both Hom and $\Ext^1$. As additive groups,
\begin{align*}
 \Hom_{RQ}(M,N)&\simeq(R,+)^h,\\
 \Ext^1_{RQ}(M,N)&\simeq(R,+)^t,\\
 \ker\bigl(\Hom_{RQ}(M,N)\to\Hom_{TQ}(M_T,N_T)\bigr)
   &\simeq(K,+)^h,\\
 \ker\bigl(\Ext^1_{RQ}(M,N)\to\Ext^1_{TQ}(M_T,N_T)\bigr)
   &\simeq(K,+)^t.
\end{align*}
In particular, $|\Hom_{RQ}(M,N)|=|R|^h$ and
$|\Ext^1_{RQ}(M,N)|=|R|^t$.

For $h_M=\dim_k\End_{kQ}(\bar M)$, reduction gives an exact sequence of groups
\[
 1\longrightarrow1+\mathfrak a\longrightarrow
 \Aut_{RQ}(M)\longrightarrow\Aut_{TQ}(M_T)\longrightarrow1,
\]
where
\[
 \mathfrak a=\ker\bigl(\End_{RQ}(M)\to\End_{TQ}(M_T)\bigr).
\]
The ideal $\mathfrak a$ is nilpotent and has cardinality $|K|^{h_M}$.
Consequently
\begin{equation}\label{part2:eq:relative-aut-count}
 |\Aut_{RQ}(M)|=|K|^{h_M}|\Aut_{TQ}(M_T)|.
\end{equation}
For $T=k$ this becomes
\[
 |\Aut_{RQ}(M)|=q^{(\ell-1)h_M}|\Aut_{kQ}(\bar M)|.
\]
\end{proposition}

\begin{proof}
Because $T$ is nonzero, $K$ is proper. A proper ideal of a local ring
contains no unit, so $K\subseteq J$. Thus $T$ has radical $J/K$ and
residue field $R/J$.

Choose rigid integral models $L,P$ of $\bar M,\bar N$.
Theorem~\ref{part2:thm:rigid} gives $M\simeq R\otimes_{\Z}L$ and
$N\simeq R\otimes_{\Z}P$. The reductions of these isomorphisms identify
$M_T,N_T$ with $T\otimes_{\Z}L,T\otimes_{\Z}P$.
Set
\[
 H=\Hom_{\Z Q}(L,P),\qquad E=\Ext^1_{\Z Q}(L,P).
\]
By Lemma~\ref{part2:lem:integral}, these are free abelian groups of ranks $h,t$.
The two short exact sequences obtained from the integral Hom complex
by inserting the image of its differential split over $\Z$.
Choose splittings once. Tensoring the resulting direct-sum decomposition
with an abelian group $A$ identifies the kernel and cokernel of the
tensor differential with $A\otimes_{\Z}H$ and $A\otimes_{\Z}E$.
These identifications commute with homomorphisms of coefficient groups.
Since the arrow matrices of $L,P$ have central integer entries,
the choices $A=(R,+)$ and $A=(T,+)$ give precisely the corresponding
Hom and extension groups over $RQ$ and $TQ$.

For a free abelian group of rank $h$, tensoring
$0\to K\to R\to T\to0$ gives the exact sequence
\[
 0\longrightarrow(K,+)^h\longrightarrow(R,+)^h
 \longrightarrow(T,+)^h\longrightarrow0.
\]
This proves the Hom assertions. The same argument with rank $t$ proves
the $\Ext^1$ assertions.

For $N=M$, reduction on endomorphisms is therefore a surjective ring
homomorphism with kernel of size $|K|^{h_M}$. In vertex bases, an
endomorphism belongs to $\mathfrak a$ exactly when all its matrix entries
belong to $K$. A composition of $s$ such endomorphisms has entries in
$K^s$. Since $K\subseteq J$ and $J$ is nilpotent, so is $\mathfrak a$.

Every element $1+x$ with $x\in\mathfrak a$ is invertible, with inverse
the finite sum $1-x+x^2-\cdots$. If an endomorphism $f$ lifts an
automorphism of $M_T$, choose a lift $g$ of its inverse. Both $fg$ and
$gf$ belong to $1+\mathfrak a$ and are invertible. It follows that
$g(fg)^{-1}$ is a right inverse of $f$ and $(gf)^{-1}g$ is a left
inverse. A left and a right inverse coincide, so $f$ is an automorphism.
Thus automorphism reduction is onto, and its kernel is $1+\mathfrak a$.
The map $x\mapsto1+x$ is a bijection of sets from $\mathfrak a$ to this
kernel, proving~\eqref{part2:eq:relative-aut-count}.
\end{proof}

\subsection{Locally free flags and relative fibers}

Fix vectors $d^1,\ldots,d^r\in\Z_{\geq0}^{Q_0}$ with
$d^1+\cdots+d^r=d$. Write
$\operatorname{Fl}^{\mathrm{lf}}_{d^1,\ldots,d^r}(M)$ for the flags of
subrepresentations
\[
 0=U^0\subseteq U^1\subseteq\cdots\subseteq U^r=M
\]
such that each vertex module of $U^a/U^{a-1}$ is free of rank $d_i^a$.
Each such flag splits as a flag of modules at every vertex: successively
splitting its free successive quotients gives a decomposition of $M_i$
adapted to the flag. For a field, write
$\operatorname{Fl}_{d^1,\ldots,d^r}(V)(k)$ for the analogous flags of
subrepresentations of $V$.

\begin{theorem}\label{part2:thm:relative-flag-count}
Let $R\twoheadrightarrow T$ be a surjection of nonzero finite local rings
with kernel $K$. Let $M$ be a locally free rigid $RQ$-representation of
rank $d$, and set
\[
 \phi(d^1,\ldots,d^r)
 =\sum_{1\leq a<b\leq r}\langle d^a,d^b\rangle.
\]
Reduction gives a surjection
\[
 \operatorname{Fl}^{\mathrm{lf}}_{d^1,\ldots,d^r}(M)
 \longrightarrow
 \operatorname{Fl}^{\mathrm{lf}}_{d^1,\ldots,d^r}(M_T).
\]
Every fiber has cardinality $|K|^{\phi(d^1,\ldots,d^r)}$.
If the target is nonempty, then $\phi(d^1,\ldots,d^r)\geq0$.
In particular,
\begin{equation}\label{part2:eq:flag-residue-count}
 \left|\operatorname{Fl}^{\mathrm{lf}}_{d^1,\ldots,d^r}(M)\right|
 =q^{(\ell-1)\phi(d^1,\ldots,d^r)}
 \left|\operatorname{Fl}_{d^1,\ldots,d^r}(\bar M)(k)\right|.
\end{equation}
\end{theorem}

\begin{proof}
We first prove the assertion for a surjection $A\twoheadrightarrow B$
of finite local rings with kernel $I$ satisfying
$(\rad A)I=I(\rad A)=0$. Their common residue field is $k$.
Because $I\subseteq\rad A$, we have $I^2=0$.
Let $M_A$ be a locally free representation with rigid residue
$V=k\otimes_A M_A$, and fix a locally free flag in $M_B$ of the
specified ranks.

At each vertex choose a basis of $M_B$ adapted to the fixed flag and
lift it to a basis of $M_A$. This is possible because a square matrix
invertible over $B$ is invertible modulo $\rad A$ and hence invertible
over $A$. Denote by $F_i^a$ the submodule spanned by the first
$d_i^1+\cdots+d_i^a$ basis vectors. These modules form a split reference
flag. In the resulting $r$ blocks, the arrow matrices $C_\alpha$ of
$M_A$ are block lower triangular modulo $I$: their $(a,b)$ blocks with
$a<b$ have entries in $I$. This direction of triangularity follows
from our row convention, since a vector in the first $a$ source blocks
must have zero image in the later target blocks.

We claim that every lifted vertex flag is uniquely of the form
\begin{equation}\label{part2:eq:flag-graph-coordinates}
 U_i^a=F_i^a(1+H_i),\qquad
 H_i^{ab}\in\Mat_{d_i^a\times d_i^b}(I)\ (a<b),\qquad
 H_i^{ab}=0\ (a\geq b).
\end{equation}
Indeed, choose a basis adapted to a lifted flag whose reduction is
the previously fixed adapted basis. To do this, lift each chosen basis
vector in $U_B^a$ to $U_A^a$; their images in the free successive
quotients are bases by invertibility modulo the radical. Their union
is an adapted basis of $M_A$. Its change-of-basis matrix is $1+X_i$
with entries of $X_i$ in $I$.
Write $X_i=L_i+H_i$, where $L_i$ is block lower triangular and $H_i$
is strictly block upper triangular. Since $I^2=0$,
\[
 1+X_i=(1+L_i)(1+H_i).
\]
The first factor preserves every $F_i^a$, proving existence of the
form~\eqref{part2:eq:flag-graph-coordinates}. If two strictly upper matrices
$H_i,H_i'$ give the same flag, then
$(1+H_i')(1-H_i)=1+H_i'-H_i$ preserves every $F_i^a$.
It is therefore block lower triangular. Its difference from the identity
is strictly upper triangular, forcing $H_i'=H_i$.

For an arrow $\alpha:i\to j$, the flag~\eqref{part2:eq:flag-graph-coordinates}
is stable precisely when
\[
 (1+H_i)C_\alpha(1-H_j)
 =C_\alpha+H_iC_\alpha-C_\alpha H_j
\]
is block lower triangular. The equality is exact: the omitted term
$H_iC_\alpha H_j$ has entries in $I^2$.
Let $\pi_{<}$ denote extraction of the blocks $(a,b)$ with $a<b$.
The stability equations are thus
\begin{equation}\label{part2:eq:flag-layer-equation}
 \pi_{<}(H_iC_\alpha-C_\alpha H_j)
 =-\pi_{<}(C_\alpha),\qquad\alpha:i\to j.
\end{equation}

The bimodule $I$ decomposes as
$\bigoplus_{\sigma\in\Gal(k/\F_p)}k_\sigma^{m_\sigma}$ by the proof of
Lemma~\ref{part2:lem:radical-bimodule}. Consider one summand $k_\sigma$.
On this summand the full differential is
\[
 \Delta_\sigma:\bigoplus_i\Mat_{d_i}(k)
 \longrightarrow\bigoplus_{\alpha:i\to j}\Mat_{d_i\times d_j}(k),
 \qquad
 (X_i)_i\longmapsto
 \bigl(X_i\sigma(\bar C_\alpha)-\bar C_\alpha X_j\bigr)_\alpha.
\]
Its cokernel is $\Ext^1_{kQ}(V,\sigma V)$ by
Lemma~\ref{part2:lem:additive}. Corollary~\ref{part2:cor:frobenius} gives
$\sigma V\simeq V$, so rigidity makes $\Delta_\sigma$ surjective.

Let $P^0$ be the subspace of the source consisting of block lower
triangular vertex matrices, and let $P^1$ be the subspace of the target
consisting of block lower triangular arrow matrices. The residue arrow
matrices $\bar C_\alpha$ and $\sigma(\bar C_\alpha)$ are block lower
triangular, so $\Delta_\sigma(P^0)\subseteq P^1$.
The induced quotient map
\[
 \frac{\bigoplus_i\Mat_{d_i}(k)}{P^0}
 \longrightarrow
 \frac{\bigoplus_{\alpha:i\to j}\Mat_{d_i\times d_j}(k)}{P^1}
\]
is surjective. Identify these two quotients with their strictly upper
block representatives. The resulting map is exactly the linear part
of~\eqref{part2:eq:flag-layer-equation} on $k_\sigma$.
Its kernel has dimension
\begin{align*}
 &\sum_i\sum_{a<b}d_i^a d_i^b
 -\sum_{\alpha:i\to j}\sum_{a<b}d_i^a d_j^b\\
 &\hspace{2em}=\sum_{a<b}\langle d^a,d^b\rangle
 =\phi(d^1,\ldots,d^r).
\end{align*}
The same quotient differential with $\sigma=\id$ is surjective for every residue flag, independently of the summands occurring in $I$. Thus this number is nonnegative whenever the residue flag exists, including when $I=0$.
For the full bimodule $I$, every right-hand side in
\eqref{part2:eq:flag-layer-equation} has exactly
\[
 q^{(\sum_\sigma m_\sigma)\phi(d^1,\ldots,d^r)}
 =|I|^{\phi(d^1,\ldots,d^r)}
\]
solutions. The unique coordinates~\eqref{part2:eq:flag-graph-coordinates}
show that this is the number of lifted flags themselves.

Return to $R\twoheadrightarrow T$, with $J^N=0$.
As above, $K\subseteq J$. For $1\leq s\leq N$ set
$K_s=K\cap J^s$. Then $K_1=K$, $K_N=0$, and the natural maps
\[
 R/K_{s+1}\longrightarrow R/K_s
\]
have kernels $K_s/K_{s+1}$ annihilated on both sides by the radical.
Indeed,
\[
 JK_s\subseteq K\cap J^{s+1}=K_{s+1},\qquad
 K_sJ\subseteq K\cap J^{s+1}=K_{s+1}.
\]
The first and last rings are $T$ and $R$. Apply the preceding
small-extension calculation successively. Every intermediate flag has
the same number of lifts, and the product of these numbers is
\[
 \prod_{s=1}^{N-1}|K_s/K_{s+1}|^{\phi(d^1,\ldots,d^r)}
 =|K|^{\phi(d^1,\ldots,d^r)}.
\]
For $K=0$ the map is the identity, with one-element fibers.
Nonemptiness of a target flag set implies nonemptiness of its residue
flag set, so the nonnegativity assertion follows from the quotient
differential above. Taking $T=k$ and $|J|=q^{\ell-1}$ gives
\eqref{part2:eq:flag-residue-count}; if the residue flag set is empty, the
locally free flag set is also empty by reduction.
\end{proof}

\begin{corollary}\label{part2:cor:relative-grassmann-count}
Let $R\twoheadrightarrow T$ and $M$ be as in
Theorem~\ref{part2:thm:relative-flag-count}. For every $0\leq e\leq d$,
reduction gives a surjection
\[
 \Grlf_e(M)\longrightarrow\Grlf_e(M_T),
\]
and every fiber has cardinality $|K|^{\langle e,d-e\rangle}$.
In particular,
\[
 |\Grlf_e(M)|=|K|^{\langle e,d-e\rangle}|\Grlf_e(M_T)|.
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{part2:thm:relative-flag-count} to the two successive
quotient ranks $d^1=e$ and $d^2=d-e$. A flag of this type is exactly
a subrepresentation with free vertex modules and free vertex quotients.
\end{proof}

% END sections/03_rigidity_counting.tex

% BEGIN sections/04_silting.tex
\section{Two-term silting complexes}\label{part2:sec:silting}

Put $A=RQ$ and $B=\Z Q$, and write
\[
 \mathcal K_R=\Kb(\proj A),\qquad
 \mathcal K_k=\Kb(\proj kQ),\qquad
 \mathcal K_{\Z}=\Kb(\proj B).
\]
Here $\proj A$ denotes the category of finitely generated projective left
$A$-modules. We use cohomological grading: $C[1]^j=C^{j+1}$, with the
negative of the original differential. A module is placed in degree zero.
Reduction of each term and each differential defines a triangle functor
\[
 \overline{(-)}=k\otimes_R-:\mathcal K_R\longrightarrow\mathcal K_k.
\]
It is defined on complexes of projectives, and hence on chain maps and
homotopies, by the displayed tensor product.

A complex is \emph{two-term} if it is isomorphic in the homotopy category
to a complex concentrated in degrees $-1,0$. An object $C$ is
\emph{presilting} if $\Hom(C,C[j])=0$ for every $j>0$, and is
\emph{silting} if in addition $\thick(C)=\mathcal K_R$. The notation
$\thick(C)$ means the smallest full triangulated subcategory containing
$C$ and closed under direct summands. We write $\add C$ for the direct
summands of finite direct sums of copies of $C$. An object is \emph{basic}
if its indecomposable summands are pairwise nonisomorphic. On basic
silting objects the silting order is
\begin{equation}\label{part2:eq:silting-order}
 C\geq D\quad\Longleftrightarrow\quad
 \Hom_{\mathcal K_R}(C,D[j])=0\quad(j>0).
\end{equation}
For two-term objects, only $j=1$ has to be checked.

\begin{theorem}\label{part2:thm:silting}
Reduction induces bijections between the isomorphism classes of basic
two-term presilting objects of $\mathcal K_R$ and $\mathcal K_k$, and
between their basic two-term silting objects. It preserves direct-sum
compatibility, indecomposable summands, and the order
\eqref{part2:eq:silting-order}. Every lift of a minimal left or right
approximation between two-term presilting objects is again a minimal
approximation.
The induced correspondence preserves silting mutations for which both
the initial and the mutated object are two-term, together with their
minimal approximation triangles.
\end{theorem}

The approximation assertion refers to lifts of the objects as well as
the morphism. Its precise form is proved in
Proposition~\ref{part2:prop:approximation-lifting}.

\subsection{Minimal complexes and integral presentations}

Let $\mathfrak a_R$ and $\mathfrak a_{\Z}$ be the ideals generated by the arrows in $A$ and $B$, respectively. Then
\begin{equation}\label{part2:eq:path-radical}
 \rad A=JA+\mathfrak a_R.
\end{equation}
Indeed, $JA$ and $\mathfrak a_R$ commute as ideals, both are nilpotent,
and $A/(JA+\mathfrak a_R)\simeq k^{Q_0}$ is semisimple. The radical of a finitely generated $A$-module $P$ is $(\rad A)P$, and its top is $P/(\rad A)P$. Every finitely
generated projective $A$-module is a direct sum of the vertex projectives
$A\varepsilon_i$. To see this, choose a sum of vertex projectives with
the same semisimple top as a given projective $P$. Lift a basis of that
top to obtain a map onto $P$ modulo $\rad A$. Its cokernel is equal to
its product with $\rad A$, and is therefore zero. The map splits since
$P$ is projective. Its kernel has zero top and is zero by the same
nilpotence argument.

A bounded complex of projectives is called \emph{minimal} if each
differential has image in the radical of its target. Such a complex is
obtained from any bounded projective complex by removing contractible
summands. Explicitly, a nonradical differential has an invertible
component between two copies of the same vertex projective. Row and
column operations isolate this component as an identity; the equations
$d^2=0$ remove its adjacent components. It gives a summand
$P\xrightarrow{1}P$, which can be deleted. Repetition terminates.

A homotopy equivalence between minimal complexes is a chain
isomorphism. If $fg$ and $gf$ are homotopic to identity maps, their
components are identity maps modulo $\rad A$, because every term of a
null homotopy contains a differential. Thus the components of $f$ are
isomorphisms modulo $\rad A$, and their inverses lift through its
nilpotent powers. Formula~\eqref{part2:eq:path-radical} also shows that a
minimal complex stays minimal under reduction to $kQ$.

The categories $\mathcal K_R$ and $\mathcal K_k$ have the
Krull--Schmidt property. One may check
idempotent splitting on a minimal complex: the ideal of null-homotopic
chain endomorphisms consists of maps with radical coefficients, so it
is nilpotent. Idempotents lift through this ideal: replacing a lift $x$ by
$3x^2-2x^3$ makes its idempotent defect lie in the square of the
previous defect ideal, so iteration terminates. A chain idempotent
splits termwise. The finite endomorphism rings then decompose the
objects into finitely many summands with local endomorphism rings.

\begin{lemma}\label{part2:lem:integral-minimal-resolution}
Let $L$ be a rigid $B$-module that is finite free at every vertex. There is a projective
resolution
\begin{equation}\label{part2:eq:integer-minimal-resolution}
 0\longrightarrow P_1\xrightarrow{d}P_0\longrightarrow L
 \longrightarrow0
\end{equation}
in which $P_0,P_1$ are finite sums of $B\varepsilon_i$ and
$d(P_1)\subseteq\mathfrak a_{\Z}P_0$. Tensoring its matrices with any
field gives a minimal projective resolution. Tensoring with $R$
gives a projective resolution of $R\otimes_{\Z}L$.
\end{lemma}

\begin{proof}
For each vertex $i$, put
\[
 T_i=L_i\Big/\sum_{a:j\to i}\im L_a.
\]
This is a finitely generated abelian group. For a field $F$, its tensor
product with $F$ is the $i$-th component of the top of $F\otimes_{\Z}L$.
Its dimension equals
$\dim_F\Hom_{FQ}(F\otimes_{\Z}L,S_{i,F})$, where $S_{i,F}$ is the
simple representation at $i$. Let $S_{i,\Z}$ have $\Z$ at vertex $i$, zero at all other vertices, and zero arrow maps. It is rigid. By Lemma~\ref{part2:lem:integral}, the last dimension is the fixed
rank of $\Hom_B(L,S_{i,\Z})$, for $F=\Qbb$ and for every prime field.
If $T_i$ had nonzero $p$-torsion, its dimension after tensoring with
$\F_p$ would exceed its rational rank. Thus $T_i$ is free; denote its
rank by $t_i$.

Choose lifts to $L_i$ of a basis of each $T_i$. They give a map
$P_0=\bigoplus_i(B\varepsilon_i)^{t_i}\to L$ which induces an
isomorphism modulo $\mathfrak a_{\Z}$. Its cokernel $D$ satisfies
$D=\mathfrak a_{\Z}D$, hence $D=0$ since $Q$ is acyclic. Let $K$ be
its kernel. Lemma~\ref{part2:lem:resolution} gives $\operatorname{pd}_B L\leq1$;
therefore $\Ext_B^1(K,N)=\Ext_B^2(L,N)=0$ for every $B$-module $N$.
Hence $K$ is projective. It is finitely generated, since $B$ is finite
free over $\Z$ and is noetherian.

For completeness, a finitely generated projective $B$-module $P$ is a
sum of vertex projectives. The module $P/\mathfrak a_{\Z}P$ is
projective over $B/\mathfrak a_{\Z}=\Z^{Q_0}$, so its vertex components
are finite free abelian groups. A corresponding sum $P'$ of vertex
projectives maps to $P$ and induces an isomorphism modulo
$\mathfrak a_{\Z}$. The map is onto by nilpotence and splits by
projectivity. Its kernel has zero reduction, so is zero. Apply this to
$K$, and write $P_1=K$. Since the induced top map $P_0\to L$ is an
isomorphism, $K\subseteq\mathfrak a_{\Z}P_0$.

At each vertex the sequence~\eqref{part2:eq:integer-minimal-resolution} has a
free abelian quotient $L_i$, and therefore splits as a sequence of
abelian groups. Tensoring it with any additive group preserves
exactness. The extended terms are sums of vertex projectives, and the
differential still has only positive-length path coefficients. Over a
field these are radical coefficients, which proves minimality.
\end{proof}

Write $P(L)$ for the complex $[P_1\to P_0]$ in
\eqref{part2:eq:integer-minimal-resolution}, in degrees $-1,0$.
Over $kQ$, let $P(V)$ denote a minimal projective resolution of a
representation $V$, placed in degrees $-1,0$. Since $kQ$ is hereditary,
every two-term complex has the form
\begin{equation}\label{part2:eq:field-two-term-form}
 P(V)\oplus P[1],
\end{equation}
where $V$ is a representation and $P$ is projective. Indeed, the image
of its differential is projective, so the surjection onto that image
splits. Its kernel is projective as a submodule of a projective module.
The remaining two-term summand is a projective resolution of the
cokernel; removing contractible summands makes this resolution minimal.
The object~\eqref{part2:eq:field-two-term-form} is presilting precisely when
\begin{equation}\label{part2:eq:field-presilting-pair}
 \Ext_{kQ}^1(V,V)=0,\qquad \Hom_{kQ}(P,V)=0.
\end{equation}
This follows by expanding its degree-one self-Hom; its two summands are
exactly the groups in~\eqref{part2:eq:field-presilting-pair}.

Choose a rigid integral model $L$ for such a $V$, using
Lemma~\ref{part2:lem:integral}, and write
$P=\bigoplus_i(kQ\varepsilon_i)^{p_i}$. Set
$P_{\Z}=\bigoplus_i(B\varepsilon_i)^{p_i}$. The second vanishing in
\eqref{part2:eq:field-presilting-pair} says that $p_i\dim_kV_i=0$ for every
$i$. Thus $\Hom_B(P_{\Z},L)=0$. The complex
\begin{equation}\label{part2:eq:integral-two-term-model}
 C_{\Z}=P(L)\oplus P_{\Z}[1]
\end{equation}
is an integral presilting model. For any coefficient ring $S$, denote
its extension by $C_S=S\otimes_{\Z}C_{\Z}$.

\subsection{Hom groups and unique lifts}

\begin{lemma}\label{part2:lem:two-term-hom-base-change}
Let
\[
 C_{\Z}=P(L)\oplus P_{\Z}[1],\qquad
 D_{\Z}=P(L')\oplus T_{\Z}[1],
\]
where $L,L'$ are rigid integral representations and $P_{\Z},T_{\Z}$
are finite sums of vertex projectives. For every integer $j$ there is
an additive-group isomorphism
\begin{equation}\label{part2:eq:two-term-hom-base-change}
 \Hom_{\mathcal K_R}(C_R,D_R[j])
 \simeq
 \Hom_{\mathcal K_{\Z}}(C_{\Z},D_{\Z}[j])\otimes_{\Z}(R,+).
\end{equation}
The integral groups on the right are finite free abelian. Reduction
on all these Hom groups is surjective.
\end{lemma}

\begin{proof}
Let $H^\bullet=\Hom_B^\bullet(C_{\Z},D_{\Z})$ be the chain Hom
complex, with
$H^j=\bigoplus_t\Hom_B(C_{\Z}^t,D_{\Z}^{t+j})$ and differential
$f\mapsto d_Df-(-1)^jfd_C$. Its terms are finite free abelian groups,
since there are finitely many paths in $Q$. A bounded complex of
projectives computes derived Hom. Replacing $P(L)$ by $L$ and $P(L')$
by $L'$ in the derived category, and expanding the direct sums, gives
\begin{align}
 H^{-1}(H^\bullet)&=\Hom_B(L,T_{\Z}),\label{part2:eq:hom-cohomology-minus}\\
 H^0(H^\bullet)&=\Hom_B(L,L')\oplus\Ext_B^1(L,T_{\Z})
                 \oplus\Hom_B(P_{\Z},T_{\Z}),\label{part2:eq:hom-cohomology-zero}\\
 H^1(H^\bullet)&=\Ext_B^1(L,L')\oplus\Hom_B(P_{\Z},L').
                 \label{part2:eq:hom-cohomology-plus}
\end{align}
The other cohomology groups vanish. Lemma~\ref{part2:lem:integral} applies
to each pair of individually rigid representations in these formulas,
so all displayed groups are finite free abelian.

A finite free complex with free cohomology splits as a complex of
abelian groups. In detail, its boundary groups are free as subgroups of
free groups. Both the sequence from cycles to a term and then to the
next boundary group, and the sequence from boundaries to cycles and
then to cohomology, split. Each term consequently decomposes as its
incoming boundaries, its cohomology, and its outgoing boundaries; the
differential is identity from the last summand onto the next incoming
boundary summand. Tensoring with an arbitrary abelian group preserves
this decomposition and computes cohomology by tensoring the original
cohomology groups.

The chain-level identification needed here is
\begin{equation}\label{part2:eq:noncommutative-hom-map}
 \Phi(f\otimes s)(r\otimes c)=rs\otimes f(c),
 \qquad s,r\in R.
\end{equation}
It is $A$-linear: for $a\in R$ and $b\in B$, both applying $a\otimes b$
after $\Phi$ and applying $\Phi$ after $a\otimes b$ give
$ars\otimes f(bc)$. The path bases identify this map termwise with an
isomorphism
$H^\bullet\otimes_{\Z}(R,+)\simeq
\Hom_A^\bullet(C_R,D_R)$. The differentials commute with this
identification because the original differentials have integral
coefficients. The splitting just proved gives
\eqref{part2:eq:two-term-hom-base-change}. Applying the same identification
to $k$ shows that reduction is tensoring $R\twoheadrightarrow k$ with
a finite free abelian group, hence is surjective.

For subsequent use, composition satisfies
\begin{equation}\label{part2:eq:noncommutative-composition}
 \Phi(g\otimes t)\circ\Phi(f\otimes s)
   =\Phi((g\circ f)\otimes st).
\end{equation}
In particular, scalar endomorphisms in this formula have the
multiplication of $R^{\op}$.
\end{proof}

\begin{proposition}\label{part2:prop:unique-two-term-lifts}
A two-term object $C$ of $\mathcal K_R$ is presilting if and only if
$\bar C$ is presilting. Every two-term object whose reduction is
presilting is isomorphic to the extension of an integral model
\eqref{part2:eq:integral-two-term-model}. This isomorphism class is uniquely
determined by its reduction.
\end{proposition}

\begin{proof}
For a two-term complex $[P^{-1}\xrightarrow{d}P^0]$, its positive
self-Hom groups vanish in degrees greater than one, and its degree-one
self-Hom is the cokernel of
\begin{equation}\label{part2:eq:two-term-deformation-map}
 \Delta:\End_A(P^{-1})\oplus\End_A(P^0)
  \longrightarrow\Hom_A(P^{-1},P^0),\qquad
 (u,v)\longmapsto vd-du.
\end{equation}
Each projective Hom reduces surjectively, by the vertex-projective
path bases. Hence the cokernel in~\eqref{part2:eq:two-term-deformation-map}
surjects onto its residue-field counterpart. Presilting therefore
descends.

For the integral model $C_{\Z}$, formula
\eqref{part2:eq:hom-cohomology-plus} gives
\[
 \Hom_{\mathcal K_{\Z}}(C_{\Z},C_{\Z}[1])
  =\Ext_B^1(L,L)\oplus\Hom_B(P_{\Z},L)=0.
\]
The integral version of $\Delta$ is consequently a surjection between
finite free abelian groups and has a splitting. Its tensor product
with $(R,+)$ is again onto, so $C_R$ is presilting.

Now suppose $\bar C$ is presilting. Take minimal representatives of
$C$ and $C_R$, where $C_{\Z}$ is chosen from the decomposition of
$\bar C$ above. Their reductions are minimal and homotopy equivalent,
hence chain isomorphic. Their terms have the same vertex-projective
multiplicities. Lift the termwise isomorphisms: their inverses modulo
$JA$ lift to inverses, since $JA$ is nilpotent. After these changes of
basis, the two differentials, denoted $d'$ and $d$, agree modulo $J$.

Suppose they agree modulo $J^s$, with $s\geq1$. Their difference in
$J^s/J^{s+1}$ belongs to
\[
 \Hom_B(C_{\Z}^{-1},C_{\Z}^0)
       \otimes_{\Z}(J^s/J^{s+1}).
\]
The split surjection $\Delta_{\Z}$ remains onto after tensoring with
this additive group. Choose endomorphisms $u,v$ with coefficients in
$J^s$ such that $vd-du=d'-d$ modulo $J^{s+1}$. The maps $1+u$ and
$1+v$ are invertible. The transformed differential is
\[
 (1+v)^{-1}d'(1+u)
   \equiv d'+du-vd\equiv d\pmod{J^{s+1}},
\]
because every omitted product has two factors from $J^s$ and
$J^{2s}\subseteq J^{s+1}$. Iterate until $J^N=0$. This gives a chain
isomorphism to $C_R$, and proves both uniqueness and ascent of
presilting.
\end{proof}

\begin{lemma}\label{part2:lem:two-term-end-kernel}
For a two-term presilting object $C$, reduction gives a surjective ring
homomorphism
\[
 \End_{\mathcal K_R}(C)\longrightarrow\End_{\mathcal K_k}(\bar C)
\]
with nilpotent kernel. Reduction preserves and reflects indecomposable
summands, their isomorphism classes, and direct-sum compatibility.
\end{lemma}

\begin{proof}
Replace $C$ by its integral-model extension, using
Proposition~\ref{part2:prop:unique-two-term-lifts}. Surjectivity follows from
Lemma~\ref{part2:lem:two-term-hom-base-change}. If a chain map represents a
class in the kernel, its reduction is null-homotopic. Lift that
homotopy coefficientwise and subtract its boundary. The resulting
chain map represents the same class and has all coefficients in $J$.
A product of $N$ such representatives has coefficients in $J^N=0$.
Thus the kernel is nilpotent.

Idempotents lift modulo a nilpotent ideal, and an idempotent in a
nilpotent ideal is zero. Together with idempotent splitting, this
shows that a nonzero presilting object is indecomposable exactly when
its reduction is. Alternatively, any decomposition of its reduction
can be lifted summand by summand and identified with the original
object by uniqueness. The same uniqueness says that two presilting
objects have isomorphic reductions exactly when they are isomorphic.
Finally, a direct sum is presilting exactly when its reduction is, by
Proposition~\ref{part2:prop:unique-two-term-lifts}. This proves the
compatibility assertion and the bijection on basic objects.
\end{proof}

\begin{corollary}\label{part2:cor:two-term-pairs}
Every two-term presilting object is isomorphic to $P(M)\oplus P[1]$,
where $M$ is a rigid $A$-module that is finite free at every vertex, $P$ is projective,
$\Hom_A(P,M)=0$, and $P(M)$ is a minimal projective resolution of $M$
in degrees $-1,0$. Conversely, each such pair gives a two-term
presilting object. Its degree-zero and degree-minus-one cohomology
are respectively $M$ and $P$.
\end{corollary}

\begin{proof}
Proposition~\ref{part2:prop:unique-two-term-lifts} identifies the object with
$R\otimes_{\Z}(P(L)\oplus P_{\Z}[1])$.
Lemma~\ref{part2:lem:integral-minimal-resolution} makes its first summand a
minimal projective resolution of $M=R\otimes_{\Z}L$; the module $M$
is rigid by Theorem~\ref{part2:thm:rigid}. The support condition in
\eqref{part2:eq:field-presilting-pair} gives $\Hom_A(P,M)=0$.
Conversely, Theorem~\ref{part2:thm:rigid} supplies an integral model for $M$.
Writing $P=\bigoplus_i(A\varepsilon_i)^{p_i}$, the equality
$\Hom_A(P,M)=0$ means that $M_i=0$ whenever $p_i>0$. The corresponding
integral pair satisfies the same equality and defines the integral
presilting model~\eqref{part2:eq:integral-two-term-model}. Its extension is
presilting by Proposition~\ref{part2:prop:unique-two-term-lifts}. Exactness
of the resolution gives the two cohomology modules.
\end{proof}

\subsection{Completion and generation}

A map $f:X\to E$ with $E\in\add U$ is a \emph{left
$\add U$-approximation} if every map from $X$ to an object of $\add U$
factors through $f$. It is \emph{minimal} if every $a\in\End(E)$ with
$af=f$ is invertible. Right approximations are defined by reversing
arrows; their minimality condition is that $fa=f$ implies $a$
invertible.

Approximations exist here because all Hom groups are finite. For a
left approximation, take the map to a finite direct sum of copies of
$U$ whose components include generators of $\Hom(X,U)$ as an abelian
group. Factorization then holds for sums and summands of $U$.
Minimal approximations are obtained by deleting redundant summands.
Indeed, if $af=f$ for a noninvertible $a$, the Fitting decomposition of
$a$ writes $E=E_1\oplus E_0$, with $a$ invertible on $E_1$ and
nilpotent on the nonzero summand $E_0$. Applying a sufficiently high
power of $a$ to $f$ shows that its component into $E_0$ is zero. Delete
$E_0$ and repeat. The number of indecomposable target summands strictly
decreases. The argument for right approximations uses the domain.

\begin{lemma}\label{part2:lem:two-term-completion}
Every two-term presilting object $C$ of $\mathcal K_R$ is a direct
summand of a two-term silting object.
\end{lemma}

\begin{proof}
Take a left $\add C$-approximation $f:A\to C'$ and its triangle
\begin{equation}\label{part2:eq:completion-triangle}
 A\xrightarrow{f}C'\longrightarrow D\longrightarrow A[1].
\end{equation}
Its mapping cone $D$ is two-term. We verify each positive Hom
vanishing in $\mathcal K_R$. For $j>0$ the sequence
\[
 \Hom(C,C'[j])\longrightarrow\Hom(C,D[j])
  \longrightarrow\Hom(C,A[j+1])
\]
has zero outer terms: the first by presilting and the second by the
positions of the terms. Thus $\Hom(C,D[j])=0$.
For $j=1$, the sequence
\[
 \Hom(C',C)\longrightarrow\Hom(A,C)
  \longrightarrow\Hom(D,C[1])\longrightarrow\Hom(C',C[1])
\]
starts with a surjection by the approximation property and ends in
zero. For $j>1$, use
\[
 \Hom(A,C[j-1])\longrightarrow\Hom(D,C[j])
  \longrightarrow\Hom(C',C[j]).
\]
Both outer terms are zero. Hence $\Hom(D,C[j])=0$ for all $j>0$.
Finally,
\[
 \Hom(D,C'[j])\longrightarrow\Hom(D,D[j])
  \longrightarrow\Hom(D,A[j+1])
\]
has zero outer terms by the preceding vanishing and the two-term
positions. Therefore $C\oplus D$ is presilting.
Triangle~\eqref{part2:eq:completion-triangle} puts $A$ in
$\thick(C\oplus D)$. Since $A$ generates $\mathcal K_R$, this object
is silting.
\end{proof}

\begin{proposition}\label{part2:prop:silting-generation}
A two-term presilting object $C$ is silting if and only if $\bar C$ is
silting. The induced bijection on basic silting objects is an
isomorphism for the order~\eqref{part2:eq:silting-order}.
\end{proposition}

\begin{proof}
If $C$ generates $\mathcal K_R$, reduction of its construction of $A$
by shifts, cones, finite sums and summands constructs $kQ$ from
$\bar C$. Thus $\bar C$ generates $\mathcal K_k$ and is silting.

Conversely, suppose $\bar C$ is silting and form the completion
$C\oplus D$ from Lemma~\ref{part2:lem:two-term-completion}. Its reduction is
presilting and contains the generating object $\bar C$, so both
$\add\bar C$ and $\add(\bar C\oplus\bar D)$ are silting subcategories.
A silting subcategory cannot properly contain another silting
subcategory \cite[Theorem~2.18]{part2:ai}. Therefore
$\bar D\in\add\bar C$. Lemma~\ref{part2:lem:two-term-end-kernel} gives
$D\in\add C$. Triangle~\eqref{part2:eq:completion-triangle} now puts $A$ in
$\thick(C)$, proving generation.

For two integral-model extensions $C_R,D_R$, their degree-one Hom is
$H\otimes_{\Z}(R,+)$ for a finite free abelian group $H$, by
Lemma~\ref{part2:lem:two-term-hom-base-change}. It vanishes exactly when
$\rank_{\Z}H=0$, since $R$ is nonzero. The same criterion applies
with $k$ in place of $R$. Higher positive Hom groups vanish by degree.
Thus reduction preserves and reflects~\eqref{part2:eq:silting-order}.
\end{proof}

\subsection{Minimal approximations and mutation triangles}

\begin{proposition}\label{part2:prop:approximation-lifting}
Let $X,U$ be two-term presilting objects of $\mathcal K_R$, and let
$E\in\add U$. A left $\add\bar U$-approximation
$\bar f:\bar X\to\bar E$ lifts to a morphism $f:X\to E$, and every
such lift is a left $\add U$-approximation. If $\bar f$ is minimal,
then every lift is minimal. The corresponding assertions hold for
right approximations $\bar E\to\bar X$.
\end{proposition}

\begin{proof}
Choose integral models $X_{\Z},U_{\Z}$ and the corresponding model for $E$; all objects can be represented by their extensions.
Lemma~\ref{part2:lem:two-term-hom-base-change} lifts the prescribed morphism.
Set
\[
 \Gamma=\End_{\mathcal K_R}(U),\qquad
 I=\ker\bigl(\Gamma\to\End_{\mathcal K_k}(\bar U)\bigr),\qquad
 L=\Hom_{\mathcal K_R}(X,U).
\]
The ring $\Gamma$ acts on $L$ on the left by postcomposition, and $I$
is nilpotent by Lemma~\ref{part2:lem:two-term-end-kernel}. We claim that
\begin{equation}\label{part2:eq:approximation-kernel}
 \ker\bigl(L\to\Hom_{\mathcal K_k}(\bar X,\bar U)\bigr)=IL.
\end{equation}
Choose chain-map representatives $h_1,\ldots,h_t$ of an integral basis
of $\Hom_{\mathcal K_{\Z}}(X_{\Z},U_{\Z})$. By
\eqref{part2:eq:two-term-hom-base-change}, an element of the kernel is a sum
of $\Phi(h_a\otimes j_a)$ with $j_a\in J$. For $j\in J$, the formula
\[
 g_j(r\otimes u)=rj\otimes u
\]
defines an $A$-linear chain endomorphism of $U$: its differential is
integral. Its class belongs to $I$. Formula
\eqref{part2:eq:noncommutative-composition} gives
$\Phi(h_a\otimes j)=g_j\circ\Phi(h_a\otimes1)$. This proves the
inclusion of the kernel in $IL$; the reverse inclusion follows by
reduction.

Composition with $f$ gives a left $\Gamma$-linear map
\[
 \Hom_{\mathcal K_R}(E,U)\longrightarrow L,\qquad h\longmapsto hf.
\]
After reduction it is onto, because $\bar f$ is an approximation and
all Hom classes lift. Consequently its image $L_0$ satisfies
$L=L_0+IL$ by~\eqref{part2:eq:approximation-kernel}. Its cokernel satisfies
$L/L_0=I(L/L_0)$ and is zero by nilpotence of $I$. Thus every map
$X\to U$, and hence every map from $X$ to an object in $\add U$,
factors through $f$.

If $af=f$ for $a\in\End_{\mathcal K_R}(E)$ and $\bar f$ is minimal,
then $\bar a$ is invertible. Its inverse lifts modulo the nilpotent
kernel of the endomorphism reduction for $E$. A map invertible modulo
a nilpotent ideal is invertible, as follows by the finite geometric
series for $1+x$ with $x$ in that ideal. Hence $a$ is invertible and
$f$ is minimal.

For a right approximation, use the right $\Gamma$-module
$L'=\Hom_{\mathcal K_R}(U,X)$. Precomposition gives
\[
 \ker(L'\to\Hom_{\mathcal K_k}(\bar U,\bar X))=L'I,
\]
since $\Phi(h\otimes j)=\Phi(h\otimes1)\circ g_j$ for integral
chain maps $h:U_{\Z}\to X_{\Z}$. The image of
$\Hom(U,E)\to L'$, $h\mapsto fh$, has cokernel equal to its product
with $I$, and therefore zero. If $fa=f$, reduction and the same
invertibility argument prove right minimality.
\end{proof}

For a basic silting object $T=X\oplus U$ and a minimal left
$\add U$-approximation $f:X\to E$, the left mutation of $T$ at $X$
is $U\oplus\operatorname{Cone}(f)$. For a minimal right approximation
$g:E\to X$, its right mutation is
$U\oplus\operatorname{Cone}(g)[-1]$. The corresponding distinguished
triangles are called approximation triangles. These constructions
are the silting mutations of \cite{part2:ai}.

\begin{proposition}\label{part2:prop:mutation-lifting}
Let $T=X\oplus U$ be a basic two-term silting object, with $X$
indecomposable. Suppose a left silting mutation of $\bar T$ at
$\bar X$ is two-term. Its minimal approximation triangle lifts to a
minimal approximation triangle
\begin{equation}\label{part2:eq:lifted-mutation-triangle}
 X\xrightarrow{f}E\longrightarrow Y\longrightarrow X[1]
 \qquad(E\in\add U),
\end{equation}
and $U\oplus Y$ is the corresponding basic two-term silting object.
The same assertion holds for right mutation.
\end{proposition}

\begin{proof}
Choose a minimal left $\add\bar U$-approximation
$\bar X\to\bar E$ defining the prescribed mutation. Lift $\bar E$
summand by summand to $E\in\add U$. Proposition
\ref{part2:prop:approximation-lifting} lifts its map to a minimal left
approximation $f:X\to E$. Take its actual mapping cone $Y$.
Initially this complex is concentrated in degrees $-2,-1,0$.
Remove its contractible summands to obtain a minimal complex $Y_0$.
Its reduction is minimal and isomorphic in $\mathcal K_k$ to the
prescribed two-term complement. Minimal complexes that are homotopy
equivalent are chain isomorphic. Thus
$k\otimes_RY_0^{-2}=0$. Since $JA$ is nilpotent, the equality
$Y_0^{-2}=JY_0^{-2}$ implies $Y_0^{-2}=0$. Hence $Y$ is two-term.

The object $\bar U\oplus\bar Y$ is presilting, so
Proposition~\ref{part2:prop:unique-two-term-lifts} makes $U\oplus Y$
presilting. Triangle~\eqref{part2:eq:lifted-mutation-triangle} puts $X$ in
$\thick(U\oplus Y)$, because $E\in\add U$. Since $X\oplus U$
generates, $U\oplus Y$ also generates. It is basic and has the
prescribed indecomposable complement by
Lemma~\ref{part2:lem:two-term-end-kernel}.

For right mutation take a minimal right approximation $E\to X$ and
the shifted cone $Y=\operatorname{Cone}(E\to X)[-1]$. Its initial
support is in degrees $-1,0,1$. The minimal residue complex is
two-term, so the degree-one term of its minimal lift is zero by the
same nilpotence argument. The triangle proves generation, and
Proposition~\ref{part2:prop:unique-two-term-lifts} proves presilting.

Finally, minimal approximations are unique up to isomorphism. If
$f:X\to E$ and $f':X\to E'$ are two minimal left approximations,
write $f'=af$ and $f=bf'$ by factorization. Minimality makes $ba$ and
$ab$ invertible, and hence $a$ invertible. Their triangles are
isomorphic. In particular, any given minimal approximation over $R$
is isomorphic to a lift of a chosen minimal approximation over $k$,
by Proposition~\ref{part2:prop:approximation-lifting}. Its reduction is
therefore minimal and has the prescribed approximation triangle.
The dual argument applies on the right. If both the initial and the mutated object over $R$ are two-term,
the reduced cone is two-term, and this identification gives the
corresponding mutation over $k$. Thus the
triangles are preserved in both directions.
\end{proof}

Propositions~\ref{part2:prop:unique-two-term-lifts},
\ref{part2:prop:silting-generation}, \ref{part2:prop:approximation-lifting} and
\ref{part2:prop:mutation-lifting} prove Theorem~\ref{part2:thm:silting}.

% END sections/04_silting.tex

% BEGIN sections/05_middle_terms.tex
\section{Extension middle terms}\label{part2:sec:middle}

Retain the finite local ring $R$, its radical $J$, and the residue field $k$ of order $q$.
Fix $\Z Q$-representations $X_{\Z},Y_{\Z}$ that are finite free at every vertex and satisfy
\begin{equation}\label{part2:eq:endpoint-hypotheses}
\begin{gathered}
 \End_{\Z Q}(X_{\Z})=\End_{\Z Q}(Y_{\Z})=\Z,\\
 \Ext^1_{\Z Q}(X_{\Z},X_{\Z})=
 \Ext^1_{\Z Q}(Y_{\Z},Y_{\Z})=0,
 \qquad \Ext^1_{\Z Q}(X_{\Z},Y_{\Z})\simeq\Z.
\end{gathered}
\end{equation}
The endomorphism identifications in \eqref{part2:eq:endpoint-hypotheses} are induced by scalar multiplication.
Choose a generator of the last group and put
$X=R\otimes_{\Z}X_{\Z}$ and $Y=R\otimes_{\Z}Y_{\Z}$.
For $a,b\geq0$, write $E_F$ for the middle representation of the extension
\begin{equation}\label{part2:eq:matrix-extension}
 0\longrightarrow Y^b\longrightarrow E_F\longrightarrow X^a\longrightarrow0
 \qquad\bigl(F\in\Mat_{a\times b}(R)\bigr),
\end{equation}
using the matrix parametrization established below. Set
\[
 C_F=\coker\bigl(R^a\xrightarrow{\,u\mapsto uF\,}R^b\bigr),
\]
as a left $R$-module. For a finite left $R$-module $C$, let
$\mu(C)=\dim_k(C/JC)$, and choose a surjection
$R^{\mu(C)}\twoheadrightarrow C$ whose reduction is an isomorphism.
Its kernel will be denoted by $K_C$.

\begin{theorem}\label{part2:thm:middle}
For fixed $a,b\geq0$ and matrices $F,G\in\Mat_{a\times b}(R)$, the following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $E_F\simeq E_G$ as $RQ$-representations;
\item $C_F\simeq C_G$ as left $R$-modules;
\item $G=UFV$ for some $U\in\GL_a(R)$ and $V\in\GL_b(R)$.
\end{enumerate}

The isomorphism class of $K_C$ is independent of the chosen surjection.
Writing $s=\mu(C)$ and $r=b-s$, the module $C$ occurs as $C_F$ exactly when
\begin{equation}\label{part2:eq:middle-occurrence}
 r\geq0,\qquad a\geq r+\mu(K_C).
\end{equation}
For such $C$, let $E_C$ denote the corresponding middle representation.
The number of extension classes with middle representation $E_C$ is
\begin{equation}\label{part2:eq:middle-count}
 N_C(a,b)=
 \frac{\Sur_b(C)\,\Sur_a(K_C\oplus R^r)}{|\Aut_R(C)|},
 \qquad
 \Sur_m(N)=|JN|^m\prod_{i=0}^{\mu(N)-1}(q^m-q^i).
\end{equation}
Here $\Sur_m(N)$ is the number of surjections $R^m\twoheadrightarrow N$.
Empty products and $|\Aut_R(0)|$ are equal to $1$.
\end{theorem}

\begin{proof}
We first identify the extension groups and their scalar actions.
For each of the three pairs in \eqref{part2:eq:endpoint-hypotheses}, the integral complex in Lemma~\ref{part2:lem:additive} has finite free terms and free cokernel.
Its image and kernel are free abelian groups.
The exact sequences from its kernel to its degree-zero term, and from its image to its degree-one term, therefore split.
Tensoring this decomposition with $(R,+)$ computes the corresponding complex over $R$, since the arrow matrices have integer entries.
Consequently
\begin{equation}\label{part2:eq:endpoint-basechange}
 \begin{gathered}
 \End_{RQ}(X)=\End_{RQ}(Y)=R^{\op},\qquad
 \Ext^1_{RQ}(X,Y)\simeq(R,+),\\
 \Ext^1_{RQ}(X,X)=\Ext^1_{RQ}(Y,Y)=0.
 \end{gathered}
\end{equation}
More explicitly, the endomorphism associated with $c\in R$ is coordinatewise right multiplication $T_c$.
It satisfies $T_c\circ T_d=T_{dc}$.
Represent the chosen integral extension generator by off-diagonal arrow matrices $D_\alpha$.
An extension of coefficient $f\in R$ has off-diagonal blocks $fD_\alpha=D_\alpha f$.
Pullback along $T_c$ replaces these blocks by $cfD_\alpha$, and pushout along $T_d$ replaces them by $fD_\alpha d$.
Thus pullback acts on the coefficient by left multiplication and pushout by right multiplication.
Additivity in both arguments now identifies
\[
 \Ext^1_{RQ}(X^a,Y^b)=\Mat_{a\times b}(R)
\]
as additive groups. Endpoint automorphisms act by invertible row and column operations.

For any representation $E$, pullback along $T_c$ gives a left $R$-action on $\Ext^1_{RQ}(X,E)$:
\[
 c\xi=T_c^*\xi,
 \qquad T_c^*T_d^*=(T_d\circ T_c)^*=T_{cd}^*.
\]
Apply $\Hom_{RQ}(X,-)$ to \eqref{part2:eq:matrix-extension}.
The vanishing $\Ext^1_{RQ}(X,X^a)=0$ gives an exact sequence of left $R$-modules
\[
 \Hom_{RQ}(X,X^a)\longrightarrow\Ext^1_{RQ}(X,Y^b)
 \longrightarrow\Ext^1_{RQ}(X,E_F)\longrightarrow0.
\]
The first two terms are $R^a$ and $R^b$.
For a morphism represented by a row $u=(u_1,\ldots,u_a)$, its pullback extension has coefficient
$(\sum_i u_iF_{ij})_{j=1}^b=uF$.
Hence
\begin{equation}\label{part2:eq:intrinsic-cokernel}
 \Ext^1_{RQ}(X,E_F)\simeq C_F
\end{equation}
as left $R$-modules.
An isomorphism $E_F\to E_G$ induces an isomorphism of these Ext groups that commutes with all pullbacks $T_c^*$.
This proves \textup{(i)}$\Rightarrow$\textup{(ii)}.
Endpoint automorphisms induce isomorphisms of middle representations, so \textup{(iii)}$\Rightarrow$\textup{(i)}.

We prove \textup{(ii)}$\Rightarrow$\textup{(iii)} by the elementary theory of minimal free presentations over a local ring.
First, a square matrix that is invertible modulo $J$ is invertible over $R$.
Indeed, lift its residue inverse; the two products differ from the identity by matrices over $J$.
Such errors are nilpotent, so finite geometric series give a left and a right inverse, which coincide.
Also, a finite module $N$ with $N=JN$ is zero, because $J$ is nilpotent.
It follows that lifts of a basis of $N/JN$ generate $N$.

If a matrix has an entry outside $J$, move it to the upper-left corner and multiply its row on the left by its inverse.
The resulting entry is $1$.
Subtract right multiples of the first column to clear the rest of the first row, and left multiples of the first row to clear the rest of the first column.
These invertible operations isolate a unit block. Write $F\sim G$ when $F$ and $G$ differ by invertible row and column operations.
Iteration gives
\begin{equation}\label{part2:eq:unit-block}
 F\sim I_t\oplus F_0,
 \qquad F_0\in\Mat_{(a-t)\times(b-t)}(J),
 \qquad t=\rank_k\bar F.
\end{equation}
In particular, $\mu(C_F)=b-t$.
Isomorphic cokernels therefore give the same $t$ for $F$ and $G$.

After removing their unit blocks, identify both cokernels with $C$ and put $s=b-t$.
The quotient maps $p,p':R^s\twoheadrightarrow C$ induce isomorphisms on reduction modulo $J$.
Projectivity of $R^s$ gives $h:R^s\to R^s$ with $p h=p'$.
Its reduction is invertible, so $h$ is invertible and sends $\ker p'$ onto $\ker p$.
A target change thus makes the two residual matrices have the same image, say $K$.
This argument also proves uniqueness, up to isomorphism, of the kernel of a minimal free cover.

It remains to align two surjections $R^v\twoheadrightarrow K$, where $v=a-t$.
Put $w=\mu(K)$.
Choose a basis of $k^v$ whose first $w$ vectors map to a basis of $K/JK$, and lift the basis change to $R^v$.
The first $w$ basis images generate $K$, by nilpotence of $J$.
Write each remaining image as a left linear combination of these images and subtract that combination from the corresponding domain basis vector.
These triangular basis changes put the surjection in the form
\[
 (p_0,0):R^w\oplus R^{v-w}\longrightarrow K,
\]
where $p_0$ induces an isomorphism on tops.
Any two such $p_0$ differ by a domain automorphism: lift one through the other, then use invertibility of the reduction as above.
Extending this automorphism by the identity on $R^{v-w}$ aligns the two residual matrices.
Restoring the unit blocks proves \textup{(iii)}.

The same argument shows that every surjection $R^b\twoheadrightarrow C$ is equivalent to a minimal free cover together with the zero map on $R^{b-s}$.
Its kernel is therefore $K_C\oplus R^{b-s}$.
This proves~\eqref{part2:eq:middle-occurrence}: a matrix with cokernel $C$ consists of such a quotient map and a surjection from $R^a$ onto its kernel.
The minimum number of generators of that kernel is $\mu(K_C)+b-s$.

A map $R^m\to N$ is determined by the images of its $m$ standard generators.
It is surjective exactly when the residue images span $N/JN$.
If $d=\mu(N)\leq m$, the number of spanning ordered $m$-tuples in $k^d$ is
$\prod_{i=0}^{d-1}(q^m-q^i)$: in the associated $d\times m$ matrix, choose independent rows successively.
Each tuple has $|JN|^m$ lifts.
If $d>m$, the displayed product contains a zero factor, and there are no surjections.
This proves the formula for $\Sur_m(N)$.

Finally count pairs $(F,\pi)$ with $\pi:R^b\twoheadrightarrow C$ and $\im F=\ker\pi$.
There are $\Sur_b(C)$ choices for $\pi$, and each kernel has
$\Sur_a(K_C\oplus R^r)$ surjective presentations by $R^a$.
For each $F$ with cokernel isomorphic to $C$, the possible $\pi$ are the quotient map followed by an isomorphism $C_F\to C$, giving $|\Aut_R(C)|$ choices.
Division proves \eqref{part2:eq:middle-count}.
\end{proof}

\begin{theorem}\label{part2:thm:primitive}
Assume \eqref{part2:eq:endpoint-hypotheses} and
\begin{equation}\label{part2:eq:reverse-ext}
 \Ext^1_{\Z Q}(Y_{\Z},X_{\Z})=0.
\end{equation}
Let $E_1$ be the middle representation of the extension with coefficient $1\in R$.
Then $E_1$ is rigid, and
\[
 \Ext^1_{RQ}(E_1,X)=\Ext^1_{RQ}(X,E_1)=
 \Ext^1_{RQ}(E_1,Y)=\Ext^1_{RQ}(Y,E_1)=0.
\]
For $F\in\Mat_{a\times b}(R)$, put $s_0=\min(a,b)$.
Then
\begin{equation}\label{part2:eq:primitive-criterion}
 E_F\text{ is rigid}\quad\Longleftrightarrow\quad
 \rank_k\bar F=s_0.
\end{equation}
These extension classes have the single middle representation
\begin{equation}\label{part2:eq:primitive-middle}
 E_1^{s_0}\oplus X^{a-s_0}\oplus Y^{b-s_0},
\end{equation}
and their number is
\begin{equation}\label{part2:eq:primitive-count}
 |J|^{ab}\prod_{i=0}^{s_0-1}(q^{\max(a,b)}-q^i).
\end{equation}
\end{theorem}

\begin{proof}
The split integral complex for the pair $(Y_{\Z},X_{\Z})$ gives
$\Ext^1_{RQ}(Y,X)=0$.
Throughout this proof, Hom and Ext are over $RQ$.
Apply $\Hom(X,-)$ to $0\to Y\to E_1\to X\to0$.
The connecting map $\End(X)\to\Ext^1(X,Y)$ sends $T_c$ to $c$ and is surjective.
In the exact sequence
\[
 \End(X)\longrightarrow\Ext^1(X,Y)
 \longrightarrow\Ext^1(X,E_1)\longrightarrow\Ext^1(X,X),
\]
the first map is surjective and the last group is zero.
Thus $\Ext^1(X,E_1)=0$.
Applying $\Hom(-,Y)$ gives a surjective connecting map
$\End(Y)\to\Ext^1(X,Y)$, sending $T_d$ to $d$.
The following term $\Ext^1(E_1,Y)$ maps to $\Ext^1(Y,Y)=0$, so it too is zero.
The other two applications, of $\Hom(Y,-)$ and $\Hom(-,X)$, give the exact portions
\[
 \begin{gathered}
 \Ext^1(Y,Y)\longrightarrow\Ext^1(Y,E_1)\longrightarrow\Ext^1(Y,X),\\
 \Ext^1(X,X)\longrightarrow\Ext^1(E_1,X)\longrightarrow\Ext^1(Y,X).
 \end{gathered}
\]
Both pairs of outer groups vanish.
Finally, applying $\Hom(-,E_1)$ gives
\[
 \Ext^1(X,E_1)\longrightarrow\Ext^1(E_1,E_1)\longrightarrow\Ext^1(Y,E_1),
\]
whose outer groups have just been shown to vanish.
This proves all the asserted vanishings.

Write $t=\rank_k\bar F$.
Over $k$, row and column operations put $\bar F$ in the form of a rank-$t$ identity block and zeros.
The associated extension is the direct sum of $t$ coefficient-one extensions and the remaining split endpoints, so
\[
 \overline{E_F}\simeq\overline{E_1}^{\,t}
       \oplus\bar X^{a-t}\oplus\bar Y^{b-t}.
\]
If $t<s_0$, both endpoint summands occur.
The nonzero group $\Ext^1_{kQ}(\bar X,\bar Y)\simeq k$ is then a summand of
$\Ext^1_{kQ}(\overline{E_F},\overline{E_F})$.
The surjection on Ext groups from Lemma~\ref{part2:lem:additive} shows that $E_F$ is not rigid.
If $t=s_0$, the unit-block reduction \eqref{part2:eq:unit-block} has no residual rectangle.
It gives \eqref{part2:eq:primitive-middle} over $R$.
At most one of its endpoint multiplicities is positive, so the vanishings proved above make this direct sum rigid.
This proves \eqref{part2:eq:primitive-criterion}.

The number of full-rank $a\times b$ matrices over $k$ is
$\prod_{i=0}^{s_0-1}(q^{\max(a,b)}-q^i)$, obtained by choosing independent rows or columns according to which dimension is smaller.
Each residue matrix has $|J|^{ab}$ entrywise lifts.
This proves \eqref{part2:eq:primitive-count}.
When $a=0$ or $b=0$, the unique matrix has the rigid middle $Y^b$ or $X^a$, respectively, and the same formula is $1$.
\end{proof}

% END sections/05_middle_terms.tex

% BEGIN sections/06_hall.tex
\section{Hall algebras under finite-ring surjections}\label{part2:sec:hall}

In this section $R$ is any nonzero finite associative unital ring, and $Q$ is any finite quiver, with no relations imposed on its paths.
Let $\mathcal E_R(Q)$ be the category of representations with finite free modules at the vertices, with the exact sequences inherited from $RQ$-modules.
Every such exact sequence splits at each vertex.
Extensions of two objects therefore again lie in $\mathcal E_R(Q)$.
The rank vector is well defined: $|R^m|=|R|^m$ determines $m$ since $|R|>1$.

For objects $M,N,L$, let $g^L_{MN}$ be the number of subrepresentations of $L$ isomorphic to $N$ with quotient isomorphic to $M$.
The rational Hall algebra has basis $[M]$, indexed by isomorphism classes in $\mathcal E_R(Q)$, and product
\begin{equation}\label{part2:eq:hall-ordinary}
 [M]*_R[N]=\sum_{[L]}g^L_{MN}[L].
\end{equation}
The sum is finite, because its middle representations have fixed rank vector and their arrow matrices range over finite sets.
Associativity follows by counting flags: the coefficient of $[L]$ in either parenthesization of $[M]*_R[N]*_R[P]$ counts
\[
 0\subset V\subset U\subset L,
 \qquad V\simeq P,\quad U/V\simeq N,\quad L/U\simeq M.
\]
On the left one first chooses $V$ and then $U/V$; on the right one first chooses $U$ and then $V$.
All intermediate representations are vertexwise free, since their vertex sequences split.
The unit is $[0]$.

Put $a_M=|\Aut_{RQ}(M)|$ and $u_M=a_M[M]$.
For rank vectors $m=\rank M$ and $n=\rank N$, define
\begin{equation}\label{part2:eq:hall-euler-twist}
 u_M\star_R u_N=|R|^{\langle m,n\rangle}(u_M*_R u_N).
\end{equation}
Bilinearity of the Euler form gives
\[
 \langle m,n\rangle+\langle m+n,p\rangle
 =\langle n,p\rangle+\langle m,n+p\rangle,
\]
so this product is associative, with unit $u_0$.
Write $\mathcal H_R(Q)$ for the resulting algebra.
For $R=k[t]/(t^m)$, the factor in \eqref{part2:eq:hall-euler-twist} is the Euler twist used by Fan~\cite[Section~4.3]{part2:fan}.

\begin{lemma}\label{part2:lem:hall-probability}
For $M,N\in\mathcal E_R(Q)$, let $\Ext^1_{RQ}(M,N)_L$ be the set of extension classes with middle representation isomorphic to $L$.
Then
\begin{equation}\label{part2:eq:hall-probability}
 u_M\star_R u_N
 =\sum_{[L]}
 \frac{|\Ext^1_{RQ}(M,N)_L|}{|\Ext^1_{RQ}(M,N)|}\,u_L.
\end{equation}
\end{lemma}

\begin{proof}
Fix $L$ and count exact sequences $0\to N\xrightarrow{i}L\xrightarrow{p}M\to0$ with the three objects fixed.
Each subobject counted by $g^L_{MN}$ gives $a_N$ choices of $i$ and $a_M$ choices of $p$, so the number of sequences is $g^L_{MN}a_Ma_N$.
The group $\Aut(L)$ acts by changing the middle identification, and its orbits are precisely the classes in $\Ext^1_{RQ}(M,N)_L$.
The stabilizer of a sequence consists of the maps
\[
 1+i f p,\qquad f\in\Hom_{RQ}(M,N).
\]
Indeed, an automorphism fixing $i$ and $p$ differs from the identity by a map that vanishes on $\im i$ and has image in $\ker p=\im i$; it therefore factors uniquely as $i f p$.
Conversely, $(i f p)^2=0$, so $1+i f p$ is invertible with inverse $1-i f p$ and fixes the sequence.
Thus every stabilizer has cardinality $|\Hom_{RQ}(M,N)|$, and orbit counting gives
\begin{equation}\label{part2:eq:riedtmann-count}
 g^L_{MN}a_Ma_N
 =\frac{a_L\,|\Ext^1_{RQ}(M,N)_L|}{|\Hom_{RQ}(M,N)|}.
\end{equation}
Rescaling the basis in \eqref{part2:eq:hall-ordinary} consequently gives
\[
 u_M*_R u_N
 =\sum_{[L]}\frac{|\Ext^1_{RQ}(M,N)_L|}{|\Hom_{RQ}(M,N)|}\,u_L.
\]
The additive complex of Lemma~\ref{part2:lem:additive} applies to these vertexwise free objects over $R$.
Its two matrix groups have cardinalities
$|R|^{\sum_i m_i n_i}$ and $|R|^{\sum_{\alpha:i\to j}m_i n_j}$.
Taking cardinalities in its exact sequence gives
\[
 \frac{|\Ext^1_{RQ}(M,N)|}{|\Hom_{RQ}(M,N)|}
 =|R|^{-\langle m,n\rangle}.
\]
Substitution into \eqref{part2:eq:hall-euler-twist} proves \eqref{part2:eq:hall-probability}.
\end{proof}

\begin{theorem}\label{part2:thm:hall}
For every surjective homomorphism $\pi:R\twoheadrightarrow T$ of nonzero finite associative unital rings, reduction induces a surjective algebra homomorphism
\begin{equation}\label{part2:eq:hall-reduction}
 \rho_{R,T}:\mathcal H_R(Q)\longrightarrow\mathcal H_T(Q),
 \qquad u_M\longmapsto u_{T\otimes_R M}.
\end{equation}
Its kernel is
\begin{equation}\label{part2:eq:hall-kernel}
 \ker\rho_{R,T}
 =\operatorname{span}_{\Qbb}
 \{u_M-u_N:T\otimes_R M\simeq T\otimes_R N\}.
\end{equation}
For surjections $R\twoheadrightarrow T\twoheadrightarrow S$, these maps satisfy
$\rho_{T,S}\rho_{R,T}=\rho_{R,S}$.
\end{theorem}

\begin{proof}
For an $R$-representation $M$, write $M_T=T\otimes_R M$.
The vertex splittings show that reduction preserves the exact sequences used in the Hall product.
Lifting the off-diagonal arrow blocks entrywise, as in Lemma~\ref{part2:lem:additive}, gives a surjective homomorphism of finite additive groups
\[
 \Ext^1_{RQ}(M,N)\longrightarrow\Ext^1_{TQ}(M_T,N_T).
\]
Every fiber has cardinality
\[
 c=\frac{|\Ext^1_{RQ}(M,N)|}{|\Ext^1_{TQ}(M_T,N_T)|}.
\]
The middle representation of a reduced extension is the reduction of its middle representation.
For each fixed $TQ$-isomorphism class $[V]$, the inverse image of
$\Ext^1_{TQ}(M_T,N_T)_V$ is therefore the disjoint union of
$\Ext^1_{RQ}(M,N)_L$ over the classes with $L_T\simeq V$.
It follows that
\[
 \sum_{[L]:L_T\simeq V}
 \frac{|\Ext^1_{RQ}(M,N)_L|}{|\Ext^1_{RQ}(M,N)|}
 =\frac{c\,|\Ext^1_{TQ}(M_T,N_T)_V|}{|\Ext^1_{RQ}(M,N)|}
 =\frac{|\Ext^1_{TQ}(M_T,N_T)_V|}{|\Ext^1_{TQ}(M_T,N_T)|}.
\]
By \eqref{part2:eq:hall-probability}, this is equality of every coefficient required for multiplicativity of \eqref{part2:eq:hall-reduction}.
The map sends $u_0$ to $u_0$.

Every vertexwise free $T$-representation lifts by choosing bases and lifting its arrow matrices to $R$, so $\rho_{R,T}$ is surjective.
A finite linear combination $\sum_M c_Mu_M$ lies in the kernel exactly when the coefficients sum to zero within every fiber of the map on isomorphism classes.
Choose one lift $M_V$ for each of the finitely many relevant residue classes.
The combination then equals
\[
 \sum_{[V]}\sum_{M:M_T\simeq V} c_M(u_M-u_{M_V}),
\]
which proves \eqref{part2:eq:hall-kernel}.
Finally, $S\otimes_T(T\otimes_R M)\simeq S\otimes_R M$ proves the tower identity on every basis vector.
\end{proof}

For the local ring and endpoints of Theorem~\ref{part2:thm:middle}, the extension group
$\Ext^1_{RQ}(X^a,Y^b)$ has cardinality $|R|^{ab}$.
Thus its middle-term count gives the explicit product
\begin{equation}\label{part2:eq:middle-hall-product}
 u_{X^a}\star_R u_{Y^b}
 =\sum_{[C]}\frac{N_C(a,b)}{|R|^{ab}}\,u_{E_C},
\end{equation}
where the sum ranges over the modules satisfying \eqref{part2:eq:middle-occurrence}.
Equation~\eqref{part2:eq:riedtmann-count} converts the same extension-class counts to the coefficients of the ordinary Hall basis.

\begin{example}\label{part2:ex:chain-probability}
Let $R$ be a commutative finite chain ring with maximal ideal $(\pi)$,
residue field $\F_q$, and $\pi^\ell=0\ne\pi^{\ell-1}$.
In the rank-one case of Theorem~\ref{part2:thm:middle}, let $E_j$ be the
middle term corresponding to $\pi^j$ for $0\leq j<\ell$, and let
$E_\ell=X\oplus Y$. The ideals satisfy $|\pi^jR|=q^{\ell-j}$.
Every element of $\pi^jR\setminus\pi^{j+1}R$ is a unit multiple of
$\pi^j$, so the middle-term classification gives
\[
 u_X\star_Ru_Y
 =\sum_{j=0}^{\ell-1}(q-1)q^{-j-1}u_{E_j}
   +q^{-\ell}u_{E_\ell}.
\]
For $1\leq s\leq\ell$, the reduction of $E_j$ modulo $\pi^s$ is split
exactly when $j\geq s$. Thus the coefficient of the split extension
over $R/(\pi^s)$ is
\[
 \sum_{j=s}^{\ell-1}(q-1)q^{-j-1}+q^{-\ell}=q^{-s}.
\]
\end{example}

% END sections/06_hall.tex

% BEGIN sections/06a_hall_words.tex
\section{Hall words over local rings}\label{part2:hw:section}

Let $R$ be a nonzero finite associative local ring, let $J=\rad R$,
and write $R/J=k=\F_q$ and $|R|=q^\ell$.
For an integer $r\geq1$, let $Q_r$ have two vertices and $r$ arrows
from vertex $1$ to vertex $2$.
In this section we use the \emph{untwisted} rational Hall algebra
$\mathcal H_R^{\mathrm{unt}}(Q_r)$, with multiplication $*_R$ from
\eqref{part2:eq:hall-ordinary}. We write its multiplication by juxtaposition.
Put
\[
 a=[R\longrightarrow0],\qquad b=[0\longrightarrow R].
\]
Thus the left factor in a Hall product is the quotient and the right
factor is the subrepresentation. The product in this section differs
from the Euler-normalized product $\star_R$ of
\eqref{part2:eq:hall-euler-twist}.

Fan studied this exact Hall category over truncated polynomial rings
and computed its degree-three $A_2$ words \cite[Example~2]{part2:fan}.
We determine the relations among all words containing one copy of
$b$ for every finite associative local coefficient ring.

For integers $m\geq0$ and $0\leq j\leq m$, define
\[
 [i]_q=\frac{q^i-1}{q-1},\qquad
 [m]_q!=\prod_{i=1}^{m}[i]_q,\qquad
 \binom mj_q=
 \frac{\prod_{i=0}^{j-1}(q^{m-i}-1)}
      {\prod_{i=0}^{j-1}(q^{j-i}-1)}.
\]
Empty products equal $1$, and $\binom mj_q=0$ for $j<0$ or $j>m$.
The number of complete flags of free direct summands in $R^m$ is
\begin{equation}\label{part2:hw:free-flags}
 F_m=q^{(\ell-1)m(m-1)/2}[m]_q!.
\end{equation}
Indeed, $\GL_m(R)$ acts transitively on these flags. Its reduction to
$\GL_m(k)$ is surjective, with kernel of size
$q^{(\ell-1)m^2}$. The stabilizer of the standard flag consists of
invertible triangular matrices. It has
$|R^\times|^m|R|^{m(m-1)/2}$ elements. Taking the quotient and using
$|R^\times|=q^{\ell-1}(q-1)$ gives \eqref{part2:hw:free-flags}.

\begin{theorem}\label{part2:hw:coefficient}
Let $M$ have rank vector $(m,1)$, and combine its arrow maps into
$f:R^m\to R^r$. Put
\[
 I=\im f,\qquad h=\log_q|I|,\qquad
 \mu=\dim_k(I/JI).
\]
For $0\leq j\leq m$, the coefficient of $[M]$ in
$a^{m-j}ba^j$ is
\begin{equation}\label{part2:hw:coefficient-formula}
 F_m q^{j(\mu-h)}
       \frac{\binom{m-\mu}{j}_q}{\binom mj_q}.
\end{equation}
\end{theorem}

\begin{proof}
Let $K=\ker f$. The right-exact sequence
$K\to R^m\to I\to0$ reduces to a right-exact sequence
\[
 K/JK\longrightarrow k^m\longrightarrow I/JI\longrightarrow0.
\]
The image of $K$ in $k^m$ therefore has dimension
$d=m-\mu$. Since $|K|=q^{\ell m-h}$, each fiber of the map from
$K$ onto that image has size
\begin{equation}\label{part2:hw:kernel-fiber}
 |K\cap JR^m|=q^{\ell m-h-d}.
\end{equation}

An ordered $j$-tuple in $K$ is a basis of a free direct summand of
$R^m$ if and only if its images in $k^m$ are linearly independent.
For the forward implication, a complement gives a basis of $R^m$.
For the reverse implication, complete the residue tuple to a basis
of $k^m$ and lift the additional vectors. The resulting square matrix
is invertible modulo $J$ and hence invertible over $R$.
There are
$\prod_{i=0}^{j-1}(q^d-q^i)$ independent residue tuples in the image
of $K$. By \eqref{part2:hw:kernel-fiber}, each has
$q^{j(\ell m-h-d)}$ lifts to $K$.
Each free rank-$j$ summand is counted once for each of its
$|\GL_j(R)|$ ordered bases. Consequently the number of such
summands contained in $K$ is
\begin{align}
 G(m,j;f)
 &=\frac{\prod_{i=0}^{j-1}(q^d-q^i)
               q^{j(\ell m-h-d)}}{|\GL_j(R)|}\notag\\
 &=\binom dj_q
        q^{j(\ell m-h-d)-(\ell-1)j^2}.
 \label{part2:hw:kernel-summands}
\end{align}
The same formula is zero when $j>d$.

A flag counted by $a^{m-j}ba^j$ first chooses a free rank-$j$
source summand $U\subseteq K$, then adds the entire target, and then
completes the source flag. For a fixed $U$, there are $F_j$ flags
inside $U$ and $F_{m-j}$ flags in $R^m/U$. Thus the coefficient is
$G(m,j;f)F_jF_{m-j}$. Formula \eqref{part2:hw:free-flags} gives
\[
 \frac{F_jF_{m-j}}{F_m}
 =q^{-(\ell-1)j(m-j)}\binom mj_q^{-1}.
\]
Substitution into \eqref{part2:hw:kernel-summands}, followed by
$d=m-\mu$, gives the exponent
\[
 j(\ell m-h-d)-(\ell-1)j^2
       -(\ell-1)j(m-j)=j(\mu-h).
\]
This proves \eqref{part2:hw:coefficient-formula}.
\end{proof}

\begin{theorem}\label{part2:hw:kernel}
For $P(z)=\sum_{j=0}^m c_jz^j\in\Qbb[z]$, the relation
\begin{equation}\label{part2:hw:word-relation}
 \sum_{j=0}^m c_j a^{m-j}ba^j=0
\end{equation}
holds if and only if
\begin{equation}\label{part2:hw:root-divisor}
 \prod_{s=0}^{r\ell}(1-q^s z)\quad\text{divides}\quad P(z).
\end{equation}
The span of the $m+1$ words has dimension
$\min(m+1,r\ell+1)$. Its first nonzero relation occurs at
$m=r\ell+1$ and is
\begin{equation}\label{part2:hw:first-relation}
 \sum_{j=0}^m(-1)^j q^{j(j-1)/2}\binom mj_q
       a^{m-j}ba^j=0.
\end{equation}
\end{theorem}

\begin{proof}
For $0\leq\mu\leq m$ and $0\leq j\leq m$, cancellation of the
Gaussian factors gives
\begin{equation}\label{part2:hw:gaussian-ratio}
 \frac{\binom{m-\mu}{j}_q}{\binom mj_q}
 =\prod_{s=0}^{\mu-1}
      \frac{q^{m-j-s}-1}{q^{m-s}-1}.
\end{equation}
If $j>m-\mu$, both sides are zero: the numerator on the right has
the factor with $s=m-j$. Every denominator is nonzero.
Define the linear operator $E$ on $\Qbb[z]$ by
$(EP)(z)=P(z/q)$. By Theorem~\ref{part2:hw:coefficient}, the coefficient
of a representation with invariants $(h,\mu)$ in
\eqref{part2:hw:word-relation} is
\begin{equation}\label{part2:hw:operator-evaluation}
 \frac{F_m}{\prod_{s=0}^{\mu-1}(q^{m-s}-1)}
 \left[\prod_{s=0}^{\mu-1}(q^{m-s}E-1)P\right](q^{\mu-h}).
\end{equation}
Each simple left $R$-module is isomorphic to $k$, so $h$ is the
composition length of $I$. In particular,
$0\leq\mu\leq h\leq r\ell$.
The evaluations of $P$ occurring in
\eqref{part2:hw:operator-evaluation} are among
\[
 P(q^{-h}),P(q^{1-h}),\ldots,P(q^{\mu-h}).
\]
They all vanish under \eqref{part2:hw:root-divisor}. Since every middle
representation has rank $(m,1)$, this proves sufficiency.

Conversely, suppose \eqref{part2:hw:word-relation} holds. The zero map
has $h=\mu=0$, and its coefficient is $F_mP(1)$; hence $P(1)=0$.
The left module $R^r$ has a composition series of length $r\ell$.
For each $1\leq h\leq\min(m,r\ell)$, choose its submodule $I_h$
of length $h$. Its top has dimension $\mu_h\leq h\leq m$.
Lifts of a top basis generate $I_h$, by nilpotence of $J$, so
$I_h$ is the image of a map $R^m\to R^r$.

Assume inductively that $P(q^{-s})=0$ for $0\leq s<h$.
For the chosen image $I_h$, the term of highest operator degree in
\eqref{part2:hw:operator-evaluation} is
\[
 q^{\mu_hm-\mu_h(\mu_h-1)/2}P(q^{-h}).
\]
Its coefficient is nonzero. Every other evaluation has the form
$P(q^{-s})$ with $0\leq s<h$, since $\mu_h\leq h$.
Thus $P(q^{-h})=0$.
If $m\geq r\ell$, induction gives all roots in
\eqref{part2:hw:root-divisor}. If $m<r\ell$, it gives $m+1$ distinct
roots of a polynomial of degree at most $m$, so $P=0$.
This proves necessity in both cases.

The polynomials of degree at most $m$ divisible by the degree
$r\ell+1$ polynomial in \eqref{part2:hw:root-divisor} have dimension
$\max(0,m-r\ell)$. Subtracting from $m+1$ gives the asserted
dimension of the word span. Finally, the identity
\[
 \prod_{s=0}^{m-1}(1-q^s z)
 =\sum_{j=0}^m(-1)^j q^{j(j-1)/2}\binom mj_qz^j
\]
follows by induction on $m$, using the Gaussian recurrence.
More explicitly, multiplication by $1-q^mz$ changes the
coefficient with index $j$ by the identity
\[
 \binom{m+1}{j}_q
   =\binom mj_q+q^{m+1-j}\binom m{j-1}_q.
\]
At $m=r\ell+1$ it yields \eqref{part2:hw:first-relation}.
\end{proof}

Dualizing free modules by $\Hom_R(-,R)$ reverses the arrows and
passes to $R^{\op}$. Vertexwise split sequences remain exact, and
the canonical double-dual maps are isomorphisms on finite free
modules. After exchanging the two vertices, this is an exact
contravariant equivalence that sends
$a^{m-j}ba^j$ to $b^jab^{m-j}$ and reverses Hall multiplication.
The residue cardinality and length of $R^{\op}$ are again
$(q,\ell)$. Applying Theorem~\ref{part2:hw:kernel} over $R^{\op}$,
the same divisor \eqref{part2:hw:root-divisor} therefore characterizes
\[
 \sum_{j=0}^m c_jb^jab^{m-j}=0.
\]
For the ordering $b^{m-j}ab^j$, the corresponding divisor is
$\prod_{s=0}^{r\ell}(1-q^{-s}z)$, obtained by reversing the
coefficients of $P$. Indeed, the reversed polynomial is
$z^mP(z^{-1})$, whose value at $q^{-s}$ is
$q^{-sm}P(q^s)$.

\subsection{Quantum Serre relations}\label{part2:hw:serre-subsection}

Put $c=r\ell$ and let $v=\sqrt q$. Extend scalars to $\Qbb(v)$.
For homogeneous Hall elements of ranks $\alpha,\beta\in\Z^2$,
define
\begin{equation}\label{part2:hw:twist}
 x\diamond y=v^{-c\alpha_1\beta_2}(x*_Ry).
\end{equation}
The exponent is bilinear, so this multiplication is associative.
Define
\[
 [s]_v=\frac{v^s-v^{-s}}{v-v^{-1}},\qquad
 [s]_v!=\prod_{i=1}^s[i]_v,\qquad
 \begin{bmatrix}m\\j\end{bmatrix}_v
   =\frac{[m]_v!}{[j]_v![m-j]_v!}.
\]
The relation $[s]_q=v^{s-1}[s]_v$ gives
\begin{equation}\label{part2:hw:quantum-binomial}
 q^{j(j-1)/2}\binom mj_q
   =v^{j(m-1)}\begin{bmatrix}m\\j\end{bmatrix}_v.
\end{equation}
In the twisted product, the word with $m-j$ copies of $a$ before
$b$ and $j$ after it is $v^{-c(m-j)}$ times its untwisted value.
At $m=c+1$, substitution into \eqref{part2:hw:first-relation} cancels
the $j$-dependent powers of $v$ in \eqref{part2:hw:quantum-binomial}.
The reversed words $b^jab^{m-j}$ have the same twist factors.
Replacing $j$ by $m-j$ then gives the second relation below,
using the symmetry of the quantum binomial coefficient. It follows that
\begin{equation}\label{part2:hw:quantum-serre}
 \begin{aligned}
 \sum_{j=0}^{c+1}(-1)^j
  \begin{bmatrix}c+1\\j\end{bmatrix}_v
  a^{c+1-j}\diamond b\diamond a^j&=0,\\
 \sum_{j=0}^{c+1}(-1)^j
  \begin{bmatrix}c+1\\j\end{bmatrix}_v
  b^{c+1-j}\diamond a\diamond b^j&=0.
 \end{aligned}
\end{equation}
Powers in \eqref{part2:hw:quantum-serre} are taken with respect to
$\diamond$; they equal ordinary powers of $a$ or $b$, since the
twist vanishes on each vertex separately.

Let $U_v^+(c)$ be the algebra on generators $E_1,E_2$ with the two
quantum Serre relations \eqref{part2:hw:quantum-serre}, with $a,b$
replaced by $E_1,E_2$. This is the positive quantum-group algebra
for the symmetric Cartan matrix
$\left(\begin{smallmatrix}2&-c\\-c&2\end{smallmatrix}\right)$
at $v=\sqrt q$. The assignments $E_1\mapsto a$ and $E_2\mapsto b$
give a surjection onto the subalgebra generated by $a,b$ under
$\diamond$.

% END sections/06a_hall_words.tex

% BEGIN sections/06b_chain_hall.tex
\section{The full \texorpdfstring{$A_2$}{A2} Hall algebra over a chain ring}\label{part2:gwa:section}

Let $R$ be a nonzero finite commutative chain ring, meaning that its
ideals are linearly ordered by inclusion. It is local. Its radical
is principal: among the finitely many principal ideals generated by
elements of $J$, a largest one contains every element of $J$.
Write $J=(\pi)$, and let $\ell$ be the smallest positive integer
with $\pi^\ell=0$. Each nonzero quotient
$(\pi^t)/(\pi^{t+1})$ is a one-dimensional vector space over
$k=R/J$. Thus $|R|=q^\ell$, where $q=|k|$.

Let $Q$ be $1\to2$, and retain the untwisted Hall multiplication.
Put
\begin{equation}\label{part2:gwa:generators}
 a=[R\to0],\quad b=[0\to R],\quad
 c_t=[R\xrightarrow{\pi^t}R]\quad(0\leq t<\ell),
 \qquad c_{-1}=0.
\end{equation}
For coefficients $\mathbb C[t]/(t^\ell)$, Vernet
\cite[Section~5.2]{part2:vernet} studied the constructible Hall algebra
of locally free representations. The presentation below describes
the finite-point algebra and its specialization in one formal
parameter.

\subsection{Smith forms and elementary products}

For $x\in R$, let $\nu(x)$ be the largest $s\leq\ell$ such that
$x\in(\pi^s)$, with $\nu(0)=\ell$. Every nonzero $x$ is
$u\pi^{\nu(x)}$ for a unit $u$: in an expression
$x=u\pi^{\nu(x)}$, a nonunit $u$ would put $x$ in the next power
of $J$. It follows that
\[
 \operatorname{ann}_R(\pi^t)=(\pi^{\ell-t}),\qquad
 |\operatorname{ann}_R(\pi^t)|=q^t\quad(0\leq t\leq\ell),
\]
where $\operatorname{ann}_R(x)=\{u\in R:ux=0\}$.
Indeed, an element of valuation $s<\ell$ annihilates $\pi^t$
exactly when $s+t\geq\ell$; if $s+t<\ell$, its product with
$\pi^t$ is a unit times the nonzero element $\pi^{s+t}$.

Every matrix over $R$ has a Smith form. To construct it, choose a
nonzero entry of least valuation, move it to the first position,
and remove its unit factor. This entry is $\pi^s$ and divides all
other entries. Column operations clear its row, and row operations
clear its column. These operations are invertible over $R$.
Every entry remaining after these operations is still divisible
by $\pi^s$, so the successive nonzero diagonal valuations can be
taken in increasing order. Repeat on the remaining rectangle.
Zero rows and columns account for the remaining vertex summands.
Thus every representation is a
direct sum of the objects in \eqref{part2:gwa:generators}.

For a map $f:R^m\to R^n$ and
$1\leq u\leq\ell$, set
\[
 \rho_u(f)=\log_q|\im(f\bmod\pi^u)|,\qquad \rho_0(f)=0.
\]
If its nonzero Smith exponents are $s_1,\ldots,s_t<\ell$, then
\begin{equation}\label{part2:gwa:smith-invariants}
 \rho_u(f)=\sum_{j=1}^t\max(u-s_j,0),\qquad
 \rho_u(f)-\rho_{u-1}(f)=\#\{j:s_j<u\}.
\end{equation}
The differences recover each exponent multiplicity. The ranks
$(m,n)$ then recover the remaining copies of $a,b$.
Each object in \eqref{part2:gwa:generators} is indecomposable: for $c_t$
the only possible nontrivial decomposition of its rank vector
would separate its two vertices, which would make its arrow zero.
Consequently these are exactly the indecomposables.

\begin{lemma}\label{part2:gwa:elementary-products}
In $\mathcal H_R^{\mathrm{unt}}(Q)$ one has
\begin{align}
 ab-ba&=\sum_{t=0}^{\ell-1}c_t,\label{part2:gwa:ab}\\
 c_sc_t&=c_tc_s,\label{part2:gwa:commuting-c}\\
 ac_t&=q^{\ell-t}
       \left(c_t+(1-q^{-1})\sum_{s<t}c_s\right)a,
       \label{part2:gwa:ac}\\
 c_tb&=q^{\ell-t}b
       \left(c_t+(1-q^{-1})\sum_{s<t}c_s\right).
       \label{part2:gwa:cb}
\end{align}
\end{lemma}

\begin{proof}
The product $ab$ contains every rank-$(1,1)$ isomorphism class
with coefficient one: its subobject is zero at the source and the
entire target. The product $ba$ contains exactly the zero-arrow
class, again with coefficient one. Smith classification gives
\eqref{part2:gwa:ab}.

Apply the exact duality $\Hom_R(-,R)$ and then exchange the vertices.
This contravariant functor fixes every $c_t$. A middle term of
$c_sc_t$ has a square arrow matrix; duality transposes that matrix
and preserves its Smith form. It interchanges the subobject and
the quotient, so each Hall coefficient in $c_sc_t$ equals the
corresponding coefficient in $c_tc_s$. This proves \eqref{part2:gwa:commuting-c}.

Let $W_s$ have arrow matrix
$\left(\begin{smallmatrix}\pi^s\\0\end{smallmatrix}\right)$
from $R^2$ to $R$. By Smith classification, these are all possible
middle objects in
\eqref{part2:gwa:ac}. A free source line is generated either by
$(1,y)$, with $y\in R$, or uniquely by $(x,1)$, with $x\in J$.
For the product $c_ta$, the source line must be killed by the arrow
and the quotient arrow must have valuation $t$.
For $W_s$, a killed line has the form $R(x,1)$ with
$x\pi^s=0$. The quotient arrow has valuation $s$.
Hence $s=t$, and there are $q^t$ choices of $x$.
Thus $c_ta=q^t[W_t]$.

For the product $ac_t$, the arrow restricted to the chosen source
line must have valuation $t$; the target is the entire $R$.
In $W_t$, the lines $R(1,y)$ give all $q^\ell$ choices.
In $W_s$ with $s<t$, the lines are $R(x,1)$ with
$\nu(x)=t-s$. Their number is
\[
 |(\pi^{t-s})|-|(\pi^{t-s+1})|
    =(q-1)q^{\ell-t+s-1}.
\]
The other Smith types contribute zero. Substitute
$[W_s]=q^{-s}c_sa$ to obtain \eqref{part2:gwa:ac}.
Applying the duality, which interchanges $a$ and $b$, gives
\eqref{part2:gwa:cb}.
\end{proof}

\subsection{A generalized Weyl algebra presentation}

Define the Hall elements
\begin{equation}\label{part2:gwa:diagonal-elements}
 d_t=c_t-q^{-1}c_{t-1}\quad(0\leq t<\ell),\qquad
 \Omega=ba-\frac{c_{\ell-1}}{q-1}.
\end{equation}
For a commutative algebra $D$, an automorphism $\sigma$ and an
element $F\in D$, write $D(\sigma,F)$ for the algebra generated by
$D$ and two symbols $x,y$ with relations
\begin{equation}\label{part2:gwa:defining-relations}
 xd=\sigma(d)x,\quad yd=\sigma^{-1}(d)y\quad(d\in D),\qquad
 yx=F,\quad xy=\sigma(F).
\end{equation}

\begin{theorem}\label{part2:gwa:presentation}
Let $D=\Qbb[\omega,h_0,\ldots,h_{\ell-1}]$ be a polynomial
algebra, and define
\begin{equation}\label{part2:gwa:sigma-F}
 \begin{gathered}
 \sigma(\omega)=\omega,\qquad
 \sigma(h_t)=q^{\ell-t}h_t,\\
 F=\omega+\frac{1}{q-1}
          \sum_{t=0}^{\ell-1}q^{-(\ell-1-t)}h_t.
 \end{gathered}
\end{equation}
There is an isomorphism
\[
 D(\sigma,F)\xrightarrow{\ \sim\ }
       \mathcal H_R^{\mathrm{unt}}(Q),\qquad
 \omega\mapsto\Omega,\quad h_t\mapsto d_t,\quad
 x\mapsto a,\quad y\mapsto b.
\]
In particular, $\Omega,d_0,\ldots,d_{\ell-1}$ are algebraically
independent and commute, and $\Omega$ is central.
\end{theorem}

\begin{proof}
Subtract $q^{-1}$ times \eqref{part2:gwa:ac} for $t-1$ from
\eqref{part2:gwa:ac} for $t$. The expression inside the common factor
$q^{\ell-t}$ is
\[
 c_t+(1-q^{-1})\sum_{s<t}c_s
 -c_{t-1}-(1-q^{-1})\sum_{s<t-1}c_s
 =c_t-q^{-1}c_{t-1}.
\]
This gives
\begin{equation}\label{part2:gwa:weights}
 ad_t=q^{\ell-t}d_ta,\qquad
 d_tb=q^{\ell-t}bd_t.
\end{equation}
The case $t=0$ follows directly from the same formulas.
The $d_t$ commute by \eqref{part2:gwa:commuting-c}.
Put $S=\sum_{t=0}^{\ell-1}c_t$ and write
$[u,w]=uw-wu$ for a commutator. Equations
\eqref{part2:gwa:ab}--\eqref{part2:gwa:cb} give
\[
 \begin{aligned}
 [a,ba]&=Sa,& [ba,b]&=bS,\\
 [a,c_{\ell-1}]&=(q-1)Sa,&
 [c_{\ell-1},b]&=(q-1)bS.
 \end{aligned}
\]
Thus $\Omega$ commutes with $a,b$. Equation \eqref{part2:gwa:weights}
also gives $d_tba=bad_t$, so $\Omega$ commutes with every $d_t$.
The inverse triangular substitution is
\begin{equation}\label{part2:gwa:inverse-substitution}
 c_t=\sum_{s=0}^tq^{-(t-s)}d_s.
\end{equation}
It identifies $ba$ with the image of $F$ and gives
\[
 ab=\Omega+\frac{q}{q-1}\sum_{t=0}^{\ell-1}d_t,
\]
because $q\sum_t d_t=(q-1)\sum_t c_t+c_{\ell-1}$.
This is the image of $\sigma(F)$. Hence the displayed assignments
define a homomorphism from $D(\sigma,F)$ to the Hall algebra.

We next prove surjectivity in all ranks. Consider an extension
$0\to N\to L\to M\to0$. Its vertex sequences split because all
vertex modules of $M$ are free. Choose these splittings and reduce
modulo $\pi^u$. With the $N$ coordinates first, its arrow has the
form
\[
 \overline f_L(n,m)
   =\bigl(\overline f_N(n)+H(m),\overline f_M(m)\bigr).
\]
Here bars mean reduction to $R/(\pi^u)$, and $H$ is the
off-diagonal map in these coordinates. Projection of
$\ker\overline f_L$ to the $M$ source has image contained in
$\ker\overline f_M$. Each fiber is empty or a coset of
$\ker\overline f_N$. Therefore
\[
 |\ker\overline f_L|
   \leq|\ker\overline f_N|\,|\ker\overline f_M|.
\]
The source of $\overline f_L$ is the direct sum of the two
endpoint sources. Divide its cardinality by this inequality and
use $|\im g|=|\operatorname{dom}g|/|\ker g|$. Taking
$\log_q$ gives
\begin{equation}\label{part2:gwa:triangular-order}
 \rho_u(L)\geq\rho_u(M)+\rho_u(N)
 \qquad(1\leq u\leq\ell)
\end{equation}
for every extension $0\to N\to L\to M\to0$.
Fix a rank vector and an object $M$. Form a Hall product of all its
indecomposable direct summands. The split class $[M]$ has a positive
coefficient, because the successive sums of the chosen summands
form a flag counted by that product. Applying
\eqref{part2:gwa:triangular-order} successively, every other middle
class has a coordinatewise larger vector
$(\rho_1,\ldots,\rho_\ell)$, with at least one strict inequality:
equality throughout would give the same Smith form by
\eqref{part2:gwa:smith-invariants}. There are finitely many Smith forms
of fixed rank. Descending induction in a total order extending this
coordinatewise order expresses each $[M]$ as a polynomial in
$a,b,c_0,\ldots,c_{\ell-1}$. Formula
\eqref{part2:gwa:inverse-substitution} proves surjectivity.

We finally prove injectivity. In the abstract algebra
$D(\sigma,F)$, move coefficients from $D$ to the left and replace
each adjacent pair $xy$ or $yx$ using
\eqref{part2:gwa:defining-relations}. This gives the spanning normal
forms
\begin{equation}\label{part2:gwa:normal-forms}
 D x^u\quad(u\geq0),\qquad D y^v\quad(v\geq1).
\end{equation}
Let $D[T,T^{-1};\sigma]$ be the skew Laurent algebra, defined by
$Td=\sigma(d)T$ for $d\in D$. The assignments
$x\mapsto T$ and $y\mapsto FT^{-1}$ respect all relations.
The images of the spaces in \eqref{part2:gwa:normal-forms} have distinct
Laurent degrees. For a fixed $v\geq1$, the image of $y^v$ is
\[
 F\sigma^{-1}(F)\cdots\sigma^{-(v-1)}(F)T^{-v}.
\]
Its coefficient is nonzero in the polynomial domain $D$.
Consequently all the normal forms are independent.

Give $x,y$ bidegrees $(1,0),(0,1)$, and give each variable of $D$
bidegree $(1,1)$. In bidegree $(m,n)$, the coefficient in
\eqref{part2:gwa:normal-forms} is a homogeneous polynomial of degree
$\min(m,n)$ in $\ell+1$ variables. Thus the dimension is
\begin{equation}\label{part2:gwa:graded-dimension}
 \binom{\min(m,n)+\ell}{\ell}.
\end{equation}
The Hall algebra has the same dimension in this bidegree. Its
Smith forms are indexed by nonnegative multiplicities
$n_0,\ldots,n_{\ell-1}$ with
$\sum_tn_t\leq\min(m,n)$; the remaining multiplicities of $a,b$
are then forced. Inserting the slack variable counts these tuples
by \eqref{part2:gwa:graded-dimension}.
The surjective graded homomorphism is an isomorphism on every
finite-dimensional component, hence is an isomorphism.
Algebraic independence and the asserted centrality follow.
\end{proof}

The presentation depends only on $(q,\ell)$. Thus finite
commutative chain rings with the same residue cardinality and
length have isomorphic rational Hall algebras, with their
generators \eqref{part2:gwa:generators} identified.

\subsection{A Laurent-polynomial family and its classical specialization}

Let $w$ be an indeterminate and put
\[
 A_0=\Qbb[w,w^{-1}],\qquad
 C=A_0[C_0,\ldots,C_{\ell-1}],\qquad
 S_C=\sum_{t=0}^{\ell-1}C_t.
\]
Define an $A_0$-algebra automorphism by
\begin{equation}\label{part2:gwa:formal-sigma}
 \sigma_w(C_t)=w^{\ell-t}
        \left(C_t+(1-w^{-1})\sum_{s<t}C_s\right).
\end{equation}
It is invertible because its matrix on the span of the $C_t$ is
triangular with units $w^{\ell-t}$ on the diagonal.
Form the skew polynomial algebra $C[b;\sigma_w^{-1}]$, so
$bc=\sigma_w^{-1}(c)b$ for $c\in C$.
On this algebra set
\begin{equation}\label{part2:gwa:alpha-delta}
 \alpha(c)=\sigma_w(c),\quad\alpha(b)=b,\qquad
 \delta(c)=0,\quad\delta(b)=S_C\quad(c\in C).
\end{equation}
The map $\alpha$ preserves the skew polynomial relation, since
$b\sigma_w(c)=cb$. The rule
$\delta(uv)=\alpha(u)\delta(v)+\delta(u)v$ preserves it as well:
\[
 \delta\bigl(bc-\sigma_w^{-1}(c)b\bigr)=S_Cc-cS_C=0.
\]
Thus $\alpha$ is an automorphism and $\delta$ is an
$\alpha$-derivation.

\begin{proposition}\label{part2:gwa:ore-family}
The iterated Ore extension
\begin{equation}\label{part2:gwa:ore-algebra}
 \mathscr H_\ell
 =C[b;\sigma_w^{-1}][a;\alpha,\delta]
\end{equation}
is free over $A_0$, with basis
\[
 C_0^{n_0}\cdots C_{\ell-1}^{n_{\ell-1}}b^u a^v,
 \qquad n_t,u,v\geq0.
\]
For every finite commutative chain ring of residue size $q$ and
length $\ell$, the specialization $w=q$ is isomorphic to
$\mathcal H_R^{\mathrm{unt}}(Q)$ by
$a\mapsto a$, $b\mapsto b$, $C_t\mapsto c_t$.
At $w=1$ the specialization is
\begin{equation}\label{part2:gwa:classical-limit}
 \mathscr H_\ell/(w-1)
 \simeq U\bigl(\mathfrak n_+(\mathfrak{sl}_3)
                       \oplus\Qbb^{\ell-1}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
For an algebra $B$, an automorphism $\gamma$ and a
$\gamma$-derivation $\partial$, the Ore extension
$B[x;\gamma,\partial]$ is the free left $B$-module with basis
$1,x,x^2,\ldots$ and rule $xb=\gamma(b)x+\partial(b)$.
The identities for $\gamma$ and $\partial$ make reduction of
$x(bc)$ agree with reduction of $(xb)c$. Induction on the degree
of $x$ therefore defines an associative multiplication on this
free module. Apply this construction twice to
\eqref{part2:gwa:ore-algebra}; it gives the asserted basis and freeness.

Its defining relations are that the $C_t$ commute, together with
\[
 aC_t=\sigma_w(C_t)a,\qquad
 C_tb=b\sigma_w(C_t),\qquad ab-ba=S_C.
\]
After $w=q$, Lemma~\ref{part2:gwa:elementary-products} supplies the
homomorphism to the Hall algebra. The Smith induction in the proof
of Theorem~\ref{part2:gwa:presentation} makes it surjective.
The ordered monomial basis has exactly
$\binom{\min(m,n)+\ell}{\ell}$ elements in bidegree $(m,n)$:
the sum of the $C_t$-exponents can be any integer between zero and
$\min(m,n)$, and the $a,b$ exponents are then determined.
The dimension comparison \eqref{part2:gwa:graded-dimension} proves
injectivity.

At $w=1$, every $C_t$ is central and $[a,b]=S_C$.
Replace the central generators by
$S_C,C_0,\ldots,C_{\ell-2}$. This is an invertible linear change
of generators. The three generators $a,b,S_C$ have the
enveloping-algebra relations for the upper triangular nilpotent
Lie algebra in $\mathfrak{sl}_3$, while the other $\ell-1$
generators are central. These are exactly the relations defining
the right-hand side of \eqref{part2:gwa:classical-limit}.
\end{proof}

The Lie algebra in \eqref{part2:gwa:classical-limit} also describes the
constructible Hall algebra in Vernet's calculation
\cite[proof of Proposition~5.2.5]{part2:vernet}.
Write $\mathcal H_{R,(m,n)}^{\mathrm{unt}}(Q)$ for the homogeneous
component of rank vector $(m,n)$.
The ordered monomials above give the bivariate Hilbert series
\[
 \sum_{m,n\geq0}
   \dim\mathcal H_{R,(m,n)}^{\mathrm{unt}}(Q)s^mt^n
 =\frac{1}{(1-s)(1-t)(1-st)^\ell}.
\]

\subsection{Polynomial exchange and an additional relation}

The skew Laurent realization in the proof of
Theorem~\ref{part2:gwa:presentation} shows that the Hall algebra is a
domain. Put $X=d_{\ell-1}$. Equations \eqref{part2:gwa:weights} give
\[
 aX=qXa,\qquad Xb=qbX.
\]
The element $X$ commutes with every $d_t$ and with $\Omega$.
It is therefore normal, and its nonzero powers admit an Ore
localization. In that localization define
\[
 z_t=d_tX^{-(\ell-t)}\quad(0\leq t<\ell-1),
 \qquad z_{\ell-1}=1.
\]
Each $z_t$ is central: its weight under commuting with $a$ or $b$
is the weight of $d_t$ divided by that of $X^{\ell-t}$, hence is
$1$. It also commutes with the coefficient algebra.
For a central indeterminate $T$, set
\begin{equation}\label{part2:gwa:exchange-polynomial}
 \Phi(T)=\Omega+\frac{1}{q-1}
          \sum_{h=1}^{\ell}q^{-(h-1)}z_{\ell-h}T^h.
\end{equation}
Substitution in \eqref{part2:gwa:sigma-F} gives
\begin{equation}\label{part2:gwa:polynomial-exchange}
 \begin{aligned}
 ba&=\Phi(X),& ab&=\Phi(qX),\\
 aX&=qXa,& Xb&=qbX.
 \end{aligned}
\end{equation}
The polynomial has degree $\ell$, since its leading coefficient
is a nonzero scalar multiple of $z_0$.

\begin{corollary}\label{part2:gwa:quantum-kernel}
For $\ell\geq2$, the surjection from $U_v^+(\ell)$ to the
twisted composition algebra in Section~\ref{part2:hw:serre-subsection},
with one arrow, has nonzero kernel.
\end{corollary}

\begin{proof}
In the untwisted Hall algebra both $ab$ and $ba$ lie in the
commutative algebra generated by $\Omega,d_0,\ldots,d_{\ell-1}$.
Hence
\begin{equation}\label{part2:gwa:extra-relation}
 ab^2a=ba^2b.
\end{equation}
Each word in \eqref{part2:gwa:extra-relation} has two ordered pairs with
$a$ before $b$. The twist \eqref{part2:hw:twist} multiplies both words
by $v^{-2\ell}$, so the same relation holds in the twisted
composition algebra.

In the free algebra on $E_1,E_2$, the two words
$E_1E_2^2E_1$ and $E_2E_1^2E_2$ are distinct. Their difference
has bidegree $(2,2)$. The defining quantum Serre relations of
$U_v^+(\ell)$ have bidegrees $(\ell+1,1)$ and
$(1,\ell+1)$. For $\ell\geq2$, multiplying either relation on
the left and right by words cannot produce bidegree $(2,2)$.
The homogeneous ideal they generate consequently has zero
component in that degree. The indicated difference is a nonzero
element of $U_v^+(\ell)$ and maps to zero by
\eqref{part2:gwa:extra-relation}.
\end{proof}

% END sections/06b_chain_hall.tex

% BEGIN sections/07_characters.tex
\section{Cluster characters}\label{part2:sec:characters}

Let $Q$ be a finite acyclic quiver. Number its vertices by
$1,\ldots,n$ so that every arrow has smaller tail than head. Dimension
and exponent vectors are columns. Put
\begin{equation}\label{part2:eq:principal-pair}
 E_{ij}=\delta_{ij}-\#\{a:i\longrightarrow j\},\qquad
 B=E^{\mathsf T}-E,\qquad
 \widetilde B=\binom{B}{I_n},\qquad
 \Lambda_0=\begin{pmatrix}0&-I_n\\ I_n&-B\end{pmatrix}.
\end{equation}
Thus $\langle a,b\rangle_Q=a^{\mathsf T}Eb$. Since
$B^{\mathsf T}=-B$, multiplication of the two block matrices gives
\begin{equation}\label{part2:eq:compatibility}
 \widetilde B^{\mathsf T}\Lambda_0
 =(B^{\mathsf T},I_n)
   \begin{pmatrix}0&-I_n\\I_n&-B\end{pmatrix}
 =(I_n,-B^{\mathsf T}-B)=(I_n,0).
\end{equation}
This is the principal-coefficient compatible pair used below.

\subsection{Characters from locally free subrepresentations}\label{part2:char:intrinsic}

Let $R$ be a nonzero finite local ring with residue field $k=\F_q$
and $|R|=q^\ell$.

Let $v$ be an indeterminate. The quantum torus $\mathcal T_v$ is the free
$\Z[v,v^{-1}]$-module with basis $\{X^a:a\in\Z^{2n}\}$ and multiplication
\begin{equation}\label{part2:eq:torus-product}
 X^aX^b=v^{a^{\mathsf T}\Lambda_0b}X^{a+b}.
\end{equation}
Bilinearity gives
$a^{\mathsf T}\Lambda_0b+(a+b)^{\mathsf T}\Lambda_0c
=b^{\mathsf T}\Lambda_0c+a^{\mathsf T}\Lambda_0(b+c)$, which proves
associativity. Its identity is $X^0$, and $(X^a)^{-1}=X^{-a}$.
Write $\mathbf e_i$ for the $i$th standard vector of $\Z^{2n}$, and set
$X_i=X^{\mathbf e_i}$. The first $n$ variables are mutable; the last $n$
are frozen. Write
$\mathcal T_q=\mathcal T_v\otimes_{\Z[v,v^{-1}]}\Qbb(\sqrt q)$,
where $v$ acts on the second factor as $\sqrt q$.

For $d,e\in\Z^n$ define
\begin{equation}\label{part2:eq:character-exponents}
 \eta(d,e)=\langle e,d-e\rangle_Q,
 \qquad
 g(d,e)=(-Ed-Be,\ d-e)\in\Z^{2n}.
\end{equation}
For a rigid locally free representation $M$ of rank vector $d$, set
\begin{equation}\label{part2:eq:intrinsic-character}
 \mathcal X_R(M)=
 \sum_{0\leq e\leq d}
 q^{-(\ell-\frac12)\eta(d,e)}
 |\Grlf_e(M)|\,X^{g(d,e)}\in\mathcal T_q.
\end{equation}
The inequalities between vectors are coordinatewise. By
Theorem~\ref{part2:thm:count}, the coefficient of $X^{g(d,e)}$ is
\begin{align}
 q^{-(\ell-\frac12)\eta(d,e)}|\Grlf_e(M)|
 &=q^{-(\ell-\frac12)\eta(d,e)}
   q^{(\ell-1)\eta(d,e)}|\Gr_e(\bar M)(k)|\notag\\
 &=q^{-\eta(d,e)/2}|\Gr_e(\bar M)(k)|.
 \label{part2:eq:character-reduction}
\end{align}
Here and below $\bar M=k\otimes_R M$.

These exponents agree with the Euler-dual convention in
Rupel's character formula \cite[(1.1)]{part2:rupel}. Indeed, adjoin frozen
vertices with arrows $n+i\longrightarrow i$. The Euler matrix of the
extended quiver is
\[
 \widetilde E=\begin{pmatrix}E&0\\-I_n&I_n\end{pmatrix}.
\]
For a mutable vector $a$, embedded as $(a,0)$, define its two Euler duals
by ${}^*a=\widetilde E(a,0)=(Ea,-a)$ and
$a^*=\widetilde E^{\mathsf T}(a,0)=(E^{\mathsf T}a,0)$.
Then
\[
 -e^*-{}^*(d-e)
 =(-E^{\mathsf T}e-E(d-e),d-e)
 =(-Ed-Be,d-e)=g(d,e).
\]
Consequently \eqref{part2:eq:character-reduction} identifies
$\mathcal X_R(M)$ term by term with the field character of $\bar M$.

Let $C$ be a two-term presilting object. Corollary~\ref{part2:cor:two-term-pairs}
gives a representation
\[
 C\simeq P(M)\oplus P[1],\qquad
 P\simeq\bigoplus_{i=1}^n(RQ\varepsilon_i)^{p_i},\qquad
 \Hom_{RQ}(P,M)=0,
\]
where $P(M)$ denotes a projective resolution in degrees
$-1,0$, $M$ is rigid and locally free of rank vector $d$, and $\varepsilon_i$ is the vertex
idempotent. Define $\mathbf p=(p_1,\ldots,p_n)^{\mathsf T}$ and
\begin{equation}\label{part2:eq:decorated-character}
 \mathcal X_R(C)=
 \sum_{0\leq e\leq d}
 q^{-(\ell-\frac12)\eta(d,e)}|\Grlf_e(M)|
 X^{g(d,e)+(\mathbf p,0)}.
\end{equation}
The vector $\mathbf p$ records multiplicities of vertex projectives.
Since $\Hom_{RQ}(RQ\varepsilon_i,M)\simeq M_i$,
$\Hom_{RQ}(P,M)=0$ implies $p_i d_i=0$ for every $i$.
Every index $e$ in \eqref{part2:eq:decorated-character} therefore satisfies
$p_i e_i=0$. Directly from \eqref{part2:eq:principal-pair},
\[
 \Lambda_0\binom{\mathbf p}0=\binom0{\mathbf p},
 \qquad
 g(d,e)^{\mathsf T}\Lambda_0\binom{\mathbf p}0=(d-e)^{\mathsf T}\mathbf p=0.
\]
It follows from \eqref{part2:eq:torus-product} that
\begin{equation}\label{part2:eq:decoration-factor}
 \mathcal X_R(C)=\mathcal X_R(M)X^{(\mathbf p,0)}
                =X^{(\mathbf p,0)}\mathcal X_R(M).
\end{equation}
In particular, $\mathcal X_R((RQ\varepsilon_i)[1])=X_i$.
The isomorphism class of $C$ determines $M=H^0(C)$ and
$P=H^{-1}(C)$, so the definition is independent of the chosen resolution.

\subsection{Hall characters}\label{part2:hc:subsection}

Let $R\twoheadrightarrow k=\F_q$ be a surjective homomorphism of nonzero
finite associative unital rings.  Put $v=\sqrt q$ and
$\bar M=k\otimes_R M$.  For every $M\in\mathcal E_R(Q)$ of rank vector
$m$, define
\begin{equation}\label{part2:hc:character}
 \mathcal C_R(M)=
 \sum_{0\leq e\leq m}
 v^{-\langle e,m-e\rangle}
 |\Gr_e(\bar M)(k)|\,X^{g(m,e)}.
\end{equation}
We use the Hall algebra $\mathcal H_R(Q)$ and its basis $u_M$ from
Section~\ref{part2:sec:hall}. For local $R$ and rigid $M$,
\eqref{part2:eq:character-reduction} gives $\mathcal C_R(M)=\mathcal X_R(M)$.

\begin{lemma}\label{part2:hc:incidence}
Let $M,N$ be $kQ$-representations of dimension vectors $m,n$.
For each extension class $\xi\in\Ext^1_{kQ}(M,N)$, choose a middle
representation $L_\xi$.  Then
\begin{equation}\label{part2:hc:average-grassmannian}
 \begin{aligned}
 &\frac{1}{|\Ext^1_{kQ}(M,N)|}
   \sum_{\xi\in\Ext^1_{kQ}(M,N)}
   |\Gr_e(L_\xi)(k)|\\
 &\hspace{12mm}=
 \sum_{x+y=e}
 q^{\langle x,n-y\rangle}
 |\Gr_x(M)(k)|\,|\Gr_y(N)(k)|.
 \end{aligned}
\end{equation}
The sum on the right is over $0\leq x\leq m$ and $0\leq y\leq n$.
\end{lemma}

\begin{proof}
For
\[
 z\in C^1(M,N)
   =\bigoplus_{a:i\to j}\Hom_k(M_i,N_j),
\]
let $L_z$ be the extension on $M_i\oplus N_i$ whose arrow maps are
\[
 (m_i,n_i)\longmapsto
 \bigl(M_a(m_i),z_a(m_i)+N_a(n_i)\bigr).
\]
Lemma~\ref{part2:lem:additive} identifies the extension classes with the
quotient $C^1(M,N)/\operatorname{im}\delta_{M,N}$.
Each class has the same number of representatives $z$.
It therefore suffices to average the Grassmannian cardinalities over
$C^1(M,N)$.

Fix subrepresentations $A\subseteq M$ and $D\subseteq N$, of dimension
vectors $x$ and $y$.  Let $p:L_z\to M$ be the projection.
A family of subspaces $U_i\subseteq M_i\oplus N_i$ satisfying
$p_i(U_i)=A_i$ and $U_i\cap N_i=D_i$ corresponds uniquely to a family
of linear maps
\[
 f_i:A_i\longrightarrow N_i/D_i.
\]
Indeed, $U_i$ lies in $A_i\oplus N_i$, and its image in
$A_i\oplus(N_i/D_i)$ projects isomorphically to $A_i$; hence this
image is the graph of a unique $f_i$.  Conversely, the full preimage
of that graph has the prescribed image and intersection.

For an arrow $a:i\to j$, write $A_a$ and $(N/D)_a$ for the induced
maps and let $\bar z_a:A_i\to N_j/D_j$ be the restriction of $z_a$
followed by the quotient map.  The family $U$ is a subrepresentation
exactly when
\begin{equation}\label{part2:hc:graph-equation}
 \bar z_a=f_j\circ A_a-(N/D)_a\circ f_i
 \qquad(a:i\to j).
\end{equation}
The linear map
\[
 C^1(M,N)\longrightarrow C^1(A,N/D),\qquad
 z\longmapsto(\bar z_a)_a,
\]
is surjective.  To lift a prescribed component, lift its values from
$N_j/D_j$ to $N_j$ on a basis of $A_i$, extend that basis to $M_i$,
and assign arbitrary values on the additional basis vectors.
The components for different arrows can be chosen independently.
Consequently, for each fixed $f=(f_i)$, the proportion of $z$
satisfying \eqref{part2:hc:graph-equation} is
\[
 q^{-\sum_{a:i\to j}x_i(n_j-y_j)}.
\]
There are $q^{\sum_i x_i(n_i-y_i)}$ choices of $f$.
The average number of subrepresentations with this fixed image $A$
and intersection $D$ is therefore
\[
 q^{\sum_i x_i(n_i-y_i)-\sum_{a:i\to j}x_i(n_j-y_j)}
 =q^{\langle x,n-y\rangle}.
\]
Every subrepresentation of $L_z$ has a unique such pair $(A,D)$,
and its dimension vector is $x+y$.  Summing over these pairs proves
\eqref{part2:hc:average-grassmannian}.
\end{proof}

\begin{theorem}\label{part2:hc:homomorphism}
The assignment
\[
 \mathcal C_R:\mathcal H_R(Q)\longrightarrow\mathcal T_q,
 \qquad u_M\longmapsto\mathcal C_R(M),
\]
is a unital $\Qbb$-algebra homomorphism.  In particular,
\begin{equation}\label{part2:hc:multiplication}
 \mathcal C_R(M)\mathcal C_R(N)
 =\frac{1}{|\Ext^1_{RQ}(M,N)|}
   \sum_{\xi\in\Ext^1_{RQ}(M,N)}
   \mathcal C_R(L_\xi).
\end{equation}
\end{theorem}

\begin{proof}
First take $R=k$.  Put $a=m-x$ and $b=n-y$.
From $g(m,x)=(-Ea-E^{\mathsf T}x,a)$ and
$B=E^{\mathsf T}-E$, we obtain
\begin{align}
 g(m,x)^{\mathsf T}\Lambda_0g(n,y)
 &=(Ea+E^{\mathsf T}x)^{\mathsf T}b
   -a^{\mathsf T}(Eb+E^{\mathsf T}y)-a^{\mathsf T}Bb\notag\\
 &=x^{\mathsf T}Eb-y^{\mathsf T}Ea\notag\\
 &=\langle x,n-y\rangle-\langle y,m-x\rangle.
 \label{part2:hc:skew-identity}
\end{align}
Also,
\begin{equation}\label{part2:hc:euler-identity}
 \begin{aligned}
 \langle x+y,m+n-x-y\rangle
 ={}&\langle x,m-x\rangle+\langle y,n-y\rangle\\
 &+\langle x,n-y\rangle+\langle y,m-x\rangle.
 \end{aligned}
\end{equation}
Multiply \eqref{part2:hc:average-grassmannian} by
$v^{-\langle e,m+n-e\rangle}X^{g(m+n,e)}$ and sum over $e$.
For the summand indexed by $(x,y)$, equations
\eqref{part2:hc:euler-identity} and $q=v^2$ give
\[
 \begin{aligned}
 &-\langle x+y,m+n-x-y\rangle+2\langle x,n-y\rangle\\
 &\qquad=-\langle x,m-x\rangle-\langle y,n-y\rangle
          +\langle x,n-y\rangle-\langle y,m-x\rangle.
 \end{aligned}
\]
By \eqref{part2:hc:skew-identity}, this is the exponent occurring in the
product of the corresponding two character terms.
The monomial exponents agree because
$g(m,x)+g(n,y)=g(m+n,x+y)$.
This proves \eqref{part2:hc:multiplication} over $k$.
Lemma~\ref{part2:lem:hall-probability} identifies its right-hand side with
the image of $u_M\star_k u_N$.

For general $R\twoheadrightarrow k$,
\eqref{part2:hc:character} is the composite of the homomorphism
$\rho_{R,k}$ of Theorem~\ref{part2:thm:hall} with $\mathcal C_k$.
It is therefore multiplicative, and
Lemma~\ref{part2:lem:hall-probability} gives \eqref{part2:hc:multiplication}.
The zero representation has character $X^0$, so the map preserves
the identity.
\end{proof}

The field character homomorphisms were constructed by Berenstein and
Rupel~\cite[Theorems~2.1 and~2.5]{part2:br}.
The proof above gives the extension-average normalization directly.

\begin{proposition}\label{part2:hc:compatible-forms}
Let $\Lambda$ be an integral skew-symmetric matrix satisfying
$\widetilde B^{\mathsf T}\Lambda=(I_n,0)$, and put
\[
 \Delta=\Lambda-\Lambda_0,\qquad
 \kappa(m,n)=g(m,0)^{\mathsf T}\Delta g(n,0).
\]
After extending scalars to $\Qbb(\sqrt q)$, give
$\mathcal H_R(Q)$ the product
\begin{equation}\label{part2:hc:compatible-product}
 u_M\star_{R,\Lambda}u_N
 =v^{\kappa(m,n)}(u_M\star_Ru_N).
\end{equation}
Then \eqref{part2:hc:character}, with the target product
$X^aX^b=v^{a^{\mathsf T}\Lambda b}X^{a+b}$, is a unital algebra
homomorphism.
If $A$ is the upper-left $n\times n$ block of $\Lambda$, then
\begin{equation}\label{part2:hc:compatible-blocks}
 \Lambda=
 \begin{pmatrix}
  A&-I_n-AB\\
  I_n+BA&-B-BAB
 \end{pmatrix},
 \qquad
 \kappa(m,n)=m^{\mathsf T}EAE^{\mathsf T}n.
\end{equation}
\end{proposition}

\begin{proof}
Compatibility gives $\widetilde B^{\mathsf T}\Delta=0$.
Transposing and using skew-symmetry gives $\Delta\widetilde B=0$.
Since $g(m,x)=g(m,0)-\widetilde Bx$, it follows that
\[
 g(m,x)^{\mathsf T}\Delta g(n,y)=\kappa(m,n).
\]
Thus changing the target form multiplies every term in the product
of the two characters by the same scalar $v^{\kappa(m,n)}$.
Theorem~\ref{part2:hc:homomorphism} now proves multiplicativity for
\eqref{part2:hc:compatible-product}.
The function $\kappa$ is bilinear, so
\[
 \kappa(m,n)+\kappa(m+n,p)
 =\kappa(n,p)+\kappa(m,n+p),
\]
which proves associativity of the new product.
Its unit remains $u_0$.
Solving the two block equations in
$\widetilde B^{\mathsf T}\Lambda=(I_n,0)$ gives the displayed matrix
in \eqref{part2:hc:compatible-blocks}.  Substituting $g(m,0)=(-Em,m)$ and
$E+B=E^{\mathsf T}$ then gives its formula for $\kappa$.
\end{proof}

\subsection{A formal parameter}\label{part2:char:parameter}

In this subsection $R$ is again finite and local, with residue field
$\F_q$ and $|R|=q^\ell$.

\begin{proposition}\label{part2:prop:generic}
Write $q=p^r$ and $\operatorname{char}R=p^c$. For every positive integer
$f$ with $\gcd(f,r)=1$, there is a finite local ring extension $R\subseteq R_f$ with
residue field $\F_{q^f}$ and $|R_f|=(q^f)^\ell$.
For every rigid locally free $M$ and $0\leq e\leq d=\rank_R M$, there is
$P_e(T)\in\Z[T]$ such that, with $M_f=R_f\otimes_R M$,
\begin{equation}\label{part2:eq:extension-count}
 |\Grlf_e(M_f)|=(q^f)^{(\ell-1)\eta(d,e)}P_e(q^f).
\end{equation}
The normalized counts in \eqref{part2:eq:extension-count}, for these $f$,
determine $P_e$ uniquely. The polynomial
\begin{equation}\label{part2:eq:thick-polynomial}
 N_e(T)=
 \begin{cases}
 0,&P_e\equiv0,\\
 T^{(\ell-1)\eta(d,e)}P_e(T),&P_e\not\equiv0
 \end{cases}
\end{equation}
belongs to $\Z[T]$ and satisfies
\begin{equation}\label{part2:eq:formal-normalization}
 v^{-(2\ell-1)\eta(d,e)}N_e(v^2)
   =v^{-\eta(d,e)}P_e(v^2).
\end{equation}
\end{proposition}

\begin{proof}
Since $p1_R\in J$ is nilpotent, the characteristic of $R$ is a power
$p^c$. The prime subring $A_0=\Z/p^c\Z$ is central in $R$. Choose a monic
$h_f(t)\in A_0[t]$ whose reduction modulo $p$ is irreducible of degree
$f$, and put
\[
 C_f=A_0[t]/(h_f(t)),\qquad R_f=R\otimes_{A_0} C_f.
\]
The classes of $1,t,\ldots,t^{f-1}$ form an $A_0$-basis of $C_f$; in
particular, $R\to R_f$, $x\mapsto x\otimes1$, is injective.
Thus $C_f$ is flat over $A_0$, and tensoring
$0\to J\to R\to k\to0$ gives
\[
 0\longrightarrow J\otimes_{A_0} C_f\longrightarrow R_f
 \longrightarrow k\otimes_{A_0} C_f\longrightarrow0.
\]
The ideal $J\otimes_{A_0} C_f$ is nilpotent: a product of $s$ of its
elements lies in the image of $J^s\otimes_{A_0} C_f$.
Its quotient is
\[
 k\otimes_{A_0} C_f
 \simeq\F_{p^r}\otimes_{\F_p}\F_{p^f}
 \simeq\F_{p^{rf}}=\F_{q^f}.
\]
For the second isomorphism, place both finite fields in an algebraic
closure of $\F_p$. Their intersection has degree $\gcd(r,f)=1$ and
their compositum has degree $rf$; the multiplication map from their
tensor product to this compositum is therefore an isomorphism.
An element of $R_f$ with nonzero residue is a unit: lift its inverse in
the quotient and correct the resulting left and right inverses by
finite geometric series in the nilpotent ideal. Elements of that ideal
are nonunits. Hence $R_f$ is local with radical $J\otimes_{A_0} C_f$.
As a left $R$-module, $R_f\simeq R^f$, so
$|R_f|=|R|^f=(q^f)^\ell$.

By Theorem~\ref{part2:thm:rigid}, $M$ is the scalar extension of a rigid
integral model. Its extension $M_f$ is the same integral model over
$R_f$, and its residue is
$\bar M\otimes_k\F_{q^f}$. Rupel's counting-polynomial theorem
\cite[Corollaries~1.2 and~7.5]{part2:rupel} gives $P_e(T)\in\Z[T]$ with
\[
 P_e(q^f)=
 |\Gr_e(\bar M\otimes_k\F_{q^f})(\F_{q^f})|.
\]
Applying Theorem~\ref{part2:thm:count} over $R_f$ proves
\eqref{part2:eq:extension-count}. The integers $f=1+mr$, $m\geq0$, are
admissible and give infinitely many distinct arguments $q^f$; hence
they determine the polynomial uniquely.

If $P_e$ is nonzero, it has only finitely many roots. For some
admissible $f$ the displayed Grassmannian is therefore nonempty.
Choose a point $U$ of that Grassmannian. The subobject--quotient
vanishing used in Theorem~\ref{part2:thm:count} gives
\[
 \eta(d,e)=
 \dim_{\F_{q^f}}\Hom(U,(\bar M\otimes_k\F_{q^f})/U)\geq0.
\]
Thus the nonzero branch of \eqref{part2:eq:thick-polynomial} has a
nonnegative exponent. The zero branch is a polynomial by definition.
Finally,
\[
 -(2\ell-1)\eta(d,e)+2(\ell-1)\eta(d,e)=-\eta(d,e),
\]
which proves \eqref{part2:eq:formal-normalization} in the nonzero branch.
Both sides vanish in the zero branch.
\end{proof}

For $C$ as in \eqref{part2:eq:decorated-character}, its generic character is
\begin{equation}\label{part2:eq:generic-character}
 \mathcal X_v(C)=
 \sum_{0\leq e\leq d}
 v^{-\eta(d,e)}P_e(v^2)X^{g(d,e)+(\mathbf p,0)}\in\mathcal T_v.
\end{equation}
Equations~\eqref{part2:eq:extension-count} and
\eqref{part2:eq:formal-normalization} identify its specialization at
$v=q^{f/2}$ with $\mathcal X_{R_f}(R_f\otimes_R C)$.

\subsection{Acyclic mutation}\label{part2:char:mutation}

A toric frame $\mathcal M_t$ parametrizes the normalized monomial
basis of a quantum torus having the same skew field of fractions as
$\mathcal T_v$, with
\[
 \mathcal M_t(a)\mathcal M_t(b)
   =v^{a^{\mathsf T}\Lambda_t b}\mathcal M_t(a+b),
 \qquad X_{i;t}=\mathcal M_t(\mathbf e_i).
\]
Equivalently, if $\lambda_{ij;t}$ is the $(i,j)$ entry of $\Lambda_t$,
\[
 \mathcal M_t(a)=
 v^{-\sum_{i<j}a_i a_j\lambda_{ij;t}}
 X_{1;t}^{a_1}\cdots X_{2n;t}^{a_{2n}}.
\]
The initial frame is $\mathcal M_0(a)=X^a$. A seed consists of this
frame and a $2n\times n$ integer matrix
$\widetilde B_t=(b_{ij;t})$ satisfying
$\widetilde B_t^{\mathsf T}\Lambda_t=(I_n,0)$.

For a mutable direction $k\leq n$, write $[a]_+=\max(a,0)$ and put
\[
 p_+=\sum_{i=1}^{2n}[b_{ik;t}]_+\mathbf e_i,
 \qquad
 p_-=\sum_{i=1}^{2n}[-b_{ik;t}]_+\mathbf e_i.
\]
Mutation in direction $k$ replaces only the $k$th variable by
\begin{equation}\label{part2:eq:quantum-mutation}
 X_{k;t'}=
 \mathcal M_t(-\mathbf e_k+p_+)
 +\mathcal M_t(-\mathbf e_k+p_-).
\end{equation}
The exchange matrix changes by
\[
 b_{ij;t'}=
 \begin{cases}
 -b_{ij;t},&i=k\text{ or }j=k,\\
 b_{ij;t}+[b_{ik;t}]_+[b_{kj;t}]_+
          -[-b_{ik;t}]_+[-b_{kj;t}]_+,&i\ne k,\ j\ne k.
 \end{cases}
\]
Let $S_{t,k}$ be the $2n\times2n$ identity matrix with its $k$th
column replaced by $-\mathbf e_k+p_-$. The new skew form is
$\Lambda_{t'}=S_{t,k}^{\mathsf T}\Lambda_tS_{t,k}$.
These rules define the principal-coefficient quantum cluster pattern
\cite[Sections~3--4]{part2:bz}. The quantum cluster algebra is the $\Z[v,v^{-1}]$-algebra
generated by all mutable variables and
$X_{n+1}^{\pm1},\ldots,X_{2n}^{\pm1}$. Multiplying \eqref{part2:eq:quantum-mutation} on the left gives
the explicit exchange relation
\begin{equation}\label{part2:eq:left-exchange}
 X_{k;t}X_{k;t'}=
 v^{\mathbf e_k^{\mathsf T}\Lambda_t p_+}\mathcal M_t(p_+)
 +v^{\mathbf e_k^{\mathsf T}\Lambda_t p_-}\mathcal M_t(p_-),
\end{equation}
because $\mathbf e_k^{\mathsf T}\Lambda_t\mathbf e_k=0$.

\begin{corollary}\label{part2:cor:characters}
Let $Q$ be any finite acyclic quiver, and let $R$ be a nonzero finite
local ring with residue field $\F_q$.
The characters of indecomposable two-term presilting objects over $RQ$
are the mutable quantum cluster variables for
\eqref{part2:eq:principal-pair}, specialized at $v=\sqrt q$.
Basic two-term silting objects give the clusters, and their mutation
within the two-term interval satisfies
\eqref{part2:eq:quantum-mutation} and \eqref{part2:eq:left-exchange}.
The generic characters \eqref{part2:eq:generic-character} satisfy the same
identities over $\Z[v,v^{-1}]$. At $v=1$ they give the ordinary
principal-coefficient cluster pattern of $Q$.
\end{corollary}

\begin{proof}
Theorem~\ref{part2:thm:silting} identifies the indecomposable presilting
objects, compatible direct sums, and actual two-term mutation
triangles over $RQ$ with those over $kQ$. The field character theorem
\cite[Theorem~1.1]{part2:rupel} identifies indecomposable rigid modules with
noninitial quantum cluster variables.
Equation~\eqref{part2:eq:character-reduction} identifies their $R$-characters
with those field characters, and
\eqref{part2:eq:decoration-factor} sends shifted vertex projectives to the
initial variables. Rupel's multiplication and mutation theorems
\cite[Theorems~5.12, 5.13 and~7.3; Corollary~7.4]{part2:rupel} identify
compatible objects with clusters and their mutation with
\eqref{part2:eq:quantum-mutation}. Mutation is transitive on local tilting representations
\cite[Remark~3.7]{part2:rupel}. The zero representation, together with all
shifted vertex projectives, gives the initial cluster. Thus every basic
support-tilting pair, and hence every basic two-term silting object,
occurs along a finite mutation sequence from the initial one. Conversely,
each seed mutation is supplied by the corresponding mutation of that
pair. This identifies all objects and clusters in the statement. Transporting the mutable labels along the chosen mutation sequence gives
the ordered variables in the displayed seed formulas.
Equation~\eqref{part2:eq:left-exchange} is then the torus multiplication
calculated above.

For the generic statement, keep the integral models of all objects
in a fixed mutation sequence and extend them to every $R_f$ in
Proposition~\ref{part2:prop:generic}. The integral Hom--Ext complexes show that their rigid summands and
pairwise compatibilities are preserved under these field extensions.
At each step, support-tilting mutation selects the unique other
completion of the same almost complete pair. Hence the chosen sequence
has the same integral summand labels over every $R_f$. The numerical character identity
therefore holds at every $v=q^{f/2}$ with $\gcd(f,r)=1$.
The quantum Laurent theorem \cite[Corollary~5.2]{part2:bz} writes every seed
variable as a Laurent polynomial in the initial torus. By
\eqref{part2:eq:generic-character}, the character is also such a Laurent
polynomial. Subtract the two expressions and compare coefficients
of the basis monomials $X^a$. Each coefficient is in
$\Z[v,v^{-1}]$ and vanishes at infinitely many distinct positive
numbers $q^{f/2}$, so it is zero. This proves the generic
identifications and exchange identities.

The quotient of $\mathcal T_v$ by $(v-1)$ is the ordinary Laurent
polynomial ring with $X^a$ mapping to
$x^a=\prod_{i=1}^{2n}x_i^{a_i}$. Hence the specialized character is
\begin{equation}\label{part2:eq:ordinary-character}
 \mathcal X_1(C)=
 \sum_{0\leq e\leq d}P_e(1)x^{g(d,e)+(\mathbf p,0)}.
\end{equation}
In \eqref{part2:eq:left-exchange} the powers of $v$ become $1$ and the
normalized monomials become ordinary products. These are precisely
the ordinary exchange relations of \cite{part2:fz1}. Finally, the
commutative specialization $x_{n+1}=\cdots=x_{2n}=1$ yields the
coefficient-free cluster pattern of $Q$.
\end{proof}

\subsection{Generic Hall characters in Dynkin type}\label{part2:genhall:subsection}

Assume that the underlying graph of $Q$ is a disjoint union of Dynkin
diagrams of types $A$, $D$, and $E$.
Let $\Phi_+$ be its set of positive roots and
$\mathcal I=\mathbb N^{\Phi_+}$.
For $\lambda\in\mathcal I$, let $V_\lambda(k)$ be the representation
with $\lambda(\beta)$ copies of the indecomposable of dimension
$\beta$ for each $\beta\in\Phi_+$, and put
\[
 d_\lambda=\sum_{\beta\in\Phi_+}\lambda(\beta)\beta,
 \qquad
 h_{\mu\nu}=\dim_k\Hom_{kQ}(V_\mu(k),V_\nu(k)).
\]
The dimension-vector classification in finite type gives these labels
over every field~\cite[Section~3]{part2:hubery}.
Their Hom dimensions are also independent of the field.
Indeed, for each $\beta\in\Phi_+$ choose an exceptional integral
model $L_\beta$ using Lemma~\ref{part2:lem:integral}.
Over any field its extension is the indecomposable of dimension
$\beta$: the integral Hom--Ext complex gives endomorphism ring equal
to that field and vanishing self-extension group.
The same lemma gives
\[
 h_{\mu\nu}
 =\sum_{\beta,\gamma\in\Phi_+}
   \mu(\beta)\nu(\gamma)
   \rank_{\Z}\Hom_{\Z Q}(L_\beta,L_\gamma),
\]
because each integral Hom group is free and commutes with field
extension.
There are finitely many labels of any given dimension vector, since
$0\leq\lambda(\beta)\leq\sum_i(d_\lambda)_i$ for every
$\beta\in\Phi_+$.

We use the finite-type Hall-polynomial theorem of Ringel in the form
proved by Hubery~\cite[Section~3, Lemma~3 and Theorem~4]{part2:hubery}:
there are polynomials
\[
 a_\lambda(T),\quad F_{\mu\nu}^{\lambda}(T)\in\Z[T],
\]
with $a_\lambda$ monic, such that for every finite field $k$ of
cardinality $q$,
\begin{align}
 a_\lambda(q)&=|\Aut_{kQ}(V_\lambda(k))|,
 \label{part2:genhall:automorphisms}\\
 F_{\mu\nu}^{\lambda}(q)
 &=\#\{U\subseteq V_\lambda(k):
       U\simeq V_\nu(k),\ V_\lambda(k)/U\simeq V_\mu(k)\}.
 \label{part2:genhall:hall-polynomials}
\end{align}

\begin{lemma}\label{part2:genhall:extension-polynomials}
The rational function
\begin{equation}\label{part2:genhall:extension-function}
 \mathsf E_{\mu\nu}^{\lambda}(T)
 =T^{h_{\mu\nu}}F_{\mu\nu}^{\lambda}(T)
   \frac{a_\mu(T)a_\nu(T)}{a_\lambda(T)}
\end{equation}
belongs to $\Z[T]$, and its value at $q$ is
$|\Ext^1_{kQ}(V_\mu(k),V_\nu(k))_{V_\lambda(k)}|$.
For $0\leq e\leq d_\lambda$, the polynomial
\begin{equation}\label{part2:genhall:grassmannian-polynomial}
 P_{\lambda,e}(T)
 =\sum_{\substack{d_\nu=e\\d_\mu=d_\lambda-e}}
 F_{\mu\nu}^{\lambda}(T)
\end{equation}
satisfies
$P_{\lambda,e}(q)=|\Gr_e(V_\lambda(k))(k)|$.
\end{lemma}

\begin{proof}
The extension-count assertion at $q$ is
\eqref{part2:eq:riedtmann-count}, because
$|\Hom(V_\mu(k),V_\nu(k))|=q^{h_{\mu\nu}}$.
Divide the numerator of \eqref{part2:genhall:extension-function} by the
monic polynomial $a_\lambda(T)$ in $\Z[T]$.
There are $A(T),D(T)\in\Z[T]$ with
\[
 \mathsf E_{\mu\nu}^{\lambda}(T)
 =A(T)+\frac{D(T)}{a_\lambda(T)},
 \qquad \deg D<\deg a_\lambda
\]
unless $D=0$ already.
At every prime power $q$, the fraction $D(q)/a_\lambda(q)$ is an
integer.  Its absolute value tends to zero as $q$ tends to infinity,
so it is zero at all sufficiently large prime powers.
Hence $D$ has infinitely many roots and is zero.
This proves the integer polynomial assertion.
For the second assertion, partition the subrepresentations according
to their own isomorphism class and that of their quotient.
This gives exactly the sum in
\eqref{part2:genhall:grassmannian-polynomial}.
\end{proof}

Let $v$ be an indeterminate.
Define $\mathscr H_Q$ to be the free $\Z[v,v^{-1}]$-module with basis
$\{z_\lambda:\lambda\in\mathcal I\}$ and product
\begin{equation}\label{part2:genhall:product}
 \begin{aligned}
 z_\mu\star z_\nu
 &=\sum_\lambda C_{\mu\nu}^{\lambda}(v)z_\lambda,\\
 C_{\mu\nu}^{\lambda}(v)
 &=v^{2\langle d_\mu,d_\nu\rangle-2h_{\mu\nu}}
   \mathsf E_{\mu\nu}^{\lambda}(v^2).
 \end{aligned}
\end{equation}
Only labels with $d_\lambda=d_\mu+d_\nu$ contribute, so the sum is
finite.

\begin{theorem}\label{part2:genhall:theorem}
The product \eqref{part2:genhall:product} is associative with unit $z_0$.
There is a unital $\Z[v,v^{-1}]$-algebra homomorphism
\begin{equation}\label{part2:genhall:character}
 \mathscr C_Q:\mathscr H_Q\longrightarrow\mathcal T_v,
 \qquad
 z_\lambda\longmapsto
 \sum_{0\leq e\leq d_\lambda}
 v^{-\langle e,d_\lambda-e\rangle}
 P_{\lambda,e}(v^2)X^{g(d_\lambda,e)}.
\end{equation}
At $v=1$, the source product is
\begin{equation}\label{part2:genhall:ordinary-product}
 z_\mu\star_1z_\nu=z_{\mu+\nu}.
\end{equation}
Thus $\mathscr H_Q/(v-1)\mathscr H_Q$ is the polynomial ring over
$\Z$ on one generator for each positive root, and the specialized
character is
\begin{equation}\label{part2:genhall:ordinary-character}
 \mathscr C_{Q,1}(z_\lambda)
 =\sum_{0\leq e\leq d_\lambda}
   P_{\lambda,e}(1)x^{g(d_\lambda,e)}.
\end{equation}
\end{theorem}

\begin{proof}
At $v=\sqrt q$, equation \eqref{part2:eq:euler-cardinality} gives
\[
 C_{\mu\nu}^{\lambda}(\sqrt q)
 =\frac{|\Ext^1_{kQ}(V_\mu(k),V_\nu(k))_{V_\lambda(k)}|}
        {|\Ext^1_{kQ}(V_\mu(k),V_\nu(k))|}.
\]
The specialized product is therefore the product of
$\mathcal H_k(Q)$ in Lemma~\ref{part2:lem:hall-probability}.
For any three input labels, the coefficient of each basis element
in the associativity defect is a Laurent polynomial in $v$.
It vanishes at $v=\sqrt q$ for every prime power $q$.
Multiplication by a power of $v$ gives a polynomial with infinitely
many roots, hence the coefficient is zero.
The same argument proves that $z_0$ is the unit.

Equation \eqref{part2:genhall:grassmannian-polynomial} identifies the
specialization of \eqref{part2:genhall:character} with the character of
Theorem~\ref{part2:hc:homomorphism}.
Every coefficient of its multiplicativity defect is again a Laurent
polynomial in $v$ and vanishes at all $v=\sqrt q$.
The same polynomial argument proves multiplicativity.
The zero representation gives the identity character.

It remains to determine the source product at $v=1$.
Scalar multiplication gives an action of $k^\times$ on
$\Ext^1_{kQ}(V_\mu(k),V_\nu(k))$.
Each nonzero class has trivial stabilizer: $c\xi=\xi$ implies
$(c-1)\xi=0$, hence $c=1$.
This action preserves the isomorphism class of the middle
representation, because multiplication by $c\ne0$ is pushout along
the automorphism $c\,1_{V_\nu(k)}$.
The zero class has middle representation $V_{\mu+\nu}(k)$.
It follows that
\[
 \mathsf E_{\mu\nu}^{\lambda}(q)
 -\delta_{\lambda,\mu+\nu}\equiv0\pmod{q-1}.
\]
For an integer polynomial, evaluation at $q$ and at $1$ agree modulo
$q-1$.
Consequently the fixed integer
$\mathsf E_{\mu\nu}^{\lambda}(1)-\delta_{\lambda,\mu+\nu}$ is
divisible by $q-1$ for arbitrarily large prime powers $q$, and is zero.
All powers of $v$ in \eqref{part2:genhall:product} become $1$, proving
\eqref{part2:genhall:ordinary-product}.
The labels form the free commutative monoid on $\Phi_+$, which gives
the asserted polynomial ring.
Finally, setting $v=1$ in the torus product and in
\eqref{part2:genhall:character} proves
\eqref{part2:genhall:ordinary-character}.
\end{proof}

For a compatible form $\Lambda$, multiplying the coefficient
$C_{\mu\nu}^{\lambda}(v)$ by
$v^{\kappa(d_\mu,d_\nu)}$ gives the generic version of
Proposition~\ref{part2:hc:compatible-forms}; its proof is unchanged.
For a finite-ring surjection $R\twoheadrightarrow\F_q$ and
$M\in\mathcal E_R(Q)$, let $\lambda(M)$ be the label of $\bar M$.
Then
\begin{equation}\label{part2:genhall:arithmetic-specialization}
 \mathcal C_R(M)
 =\left.\mathscr C_Q(z_{\lambda(M)})\right|_{v=\sqrt q}.
\end{equation}
Thus the generic labels are the residue isomorphism classes appearing
in the Hall quotient of Theorem~\ref{part2:thm:hall}.
At $v=1$, Corollary~\ref{part2:cor:characters} identifies the character of
each positive-root indecomposable with its ordinary cluster
character.  Equation~\eqref{part2:genhall:ordinary-product} then identifies
\eqref{part2:genhall:ordinary-character} for every $\lambda$ with the
product of those indecomposable characters, with multiplicities
$\lambda(\beta)$.

% END sections/07_characters.tex

% BEGIN sections/08_examples.tex
\section{Examples}\label{part2:sec:examples}

\subsection{A twisted radical layer}
Let $k=\F_4$ and $\sigma(c)=c^2$. On $R=k\oplus k$ define
\[
 (a,b)(c,d)=(ac,ad+b\sigma(c)).
\]
This is the trivial extension of $k$ by the bimodule $k_\sigma$, hence an associative ring with identity $(1,0)$. Its radical is $J=0\oplus k$, with $J^2=0$, and $R/J=k$. It has $16$ elements, so $\ell=2$.

For completeness, its center can be computed directly. If $(a,b)$ commutes with every $(0,d)$, then $ad=d\sigma(a)$ for all $d$, so $a\in\F_2$. Commutation with $(c,0)$ then gives $b(\sigma(c)-c)=0$ for every $c$. Taking $c\notin\F_2$ yields $b=0$. Thus $Z(R)=\F_2$.

Orient the three arms of $D_4$ toward the central vertex. Let $M$ put $R$ at each arm and $R^2$ at the center, with arrow rows
\[
 (1,0),\qquad(0,1),\qquad(1,1).
\]
Over $k$, an endomorphism at the center preserves these three lines. Preserving the first two makes it diagonal; preserving the third makes the two diagonal entries equal. The arm endomorphisms have the same scalar. Hence the endomorphism space has dimension one. The Euler form on the dimension vector is $3+4-3\cdot2=1$, so~\eqref{part2:eq:hom-ext} makes the representation rigid. Its displayed lift is rigid by Theorem~\ref{part2:thm:rigid}.

For a subrepresentation of rank zero at all arms and rank one at the center, the residue Grassmannian is $\mathbf P^1(k)$, with five elements, and the Euler exponent is one. Theorem~\ref{part2:thm:count} gives
\[
 |\Grlf_e(M)|=4\cdot5=20.
\]
If exactly one arm has rank one and the center has rank one, the center must be the image of that arm, giving one subrepresentation. If two arms have rank one and the center has rank one, the two distinct image lines preclude such a subrepresentation. These cases describe all rank-one choices at the center.

\subsection{Mixed characteristic with two bimodule types}
Put
\[
 W=(\Z/4\Z)[t]/(t^2+t+1),\qquad k=W/2W=\F_4,
 \qquad\sigma(c)=c^2.
\]
Let
\begin{equation}\label{part2:eq:mixed-ring}
 R=W\oplus k,\qquad
 (a,b)(c,d)=(ac,\bar a d+b\sigma(\bar c)).
\end{equation}
The second summand is a $W$--$W$ bimodule through the indicated residue actions. The bimodule identities prove associativity of~\eqref{part2:eq:mixed-ring}; distributivity follows from additivity of its two actions. Its identity is $(1,0)$. The ideal
\[
 J=2W\oplus k
\]
has square zero and quotient $k$, so it is the radical. Thus $|R|=16\cdot4=64$, $|J|=16$, and $\ell=3$. The layer $J$ is the sum of one copy of $k_{\id}$ and one copy of $k_\sigma$. The first identification sends $\bar a$ to $2a$ in $2W$ and is well-defined because $4W=0$.

If $\bar a\notin\F_2$, the products $(a,0)(0,1)$ and $(0,1)(a,0)$ have distinct second coordinates $\bar a$ and $\bar a^2$. Thus $R$ is noncommutative. Its characteristic is four. A unital map $k\to R$ would give $2\cdot1_R=0$, whereas $2\cdot1_R\ne0$; consequently its residue map has no unital section.

For the two-arrow quiver $1\rightrightarrows2$, let $M$ be the representation with ranks $(3,2)$ and matrices
\[
 A=\begin{pmatrix}1&0\\0&1\\0&0\end{pmatrix},\qquad
 B=\begin{pmatrix}0&0\\1&0\\0&1\end{pmatrix}.
\]
Its residue is rigid. Indeed, if $(F,G)$ is an endomorphism and
$G=\begin{psmallmatrix}a&b\\c&d\end{psmallmatrix}$, the equation $FA=AG$ gives
\[
 F=\begin{pmatrix}a&b&x\\c&d&y\\0&0&z\end{pmatrix}.
\]
The equation $FB=BG$ then gives $b=x=c=y=0$ and $a=d=z$. The endomorphism space is therefore one-dimensional. The self-Euler form is $9+4-2\cdot6=1$, which proves the assertion by~\eqref{part2:eq:hom-ext}.

The nonempty residue Grassmannians and their locally free counts are as follows.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$e$ & $|\Gr_e(\bar M)(\F_4)|$ & $\langle e,(3,2)-e\rangle$ & $|\Grlf_e(M)|$\\
\midrule
$(0,0)$ & $1$ & $0$ & $1$\\
$(0,1)$ & $5$ & $1$ & $80$\\
$(0,2)$ & $1$ & $0$ & $1$\\
$(1,1)$ & $5$ & $1$ & $80$\\
$(1,2)$ & $21$ & $2$ & $5376$\\
$(2,2)$ & $21$ & $2$ & $5376$\\
$(3,2)$ & $1$ & $0$ & $1$\\
\bottomrule
\end{tabular}
\end{center}

To check the field counts, fix a target line $k(s,t)$. The simultaneous preimage of this line under the two projections consists of vectors satisfying
\[
 (x,y)=\lambda(s,t),\qquad(y,z)=\mu(s,t),\qquad
 \lambda t=\mu s.
\]
The last equation has a one-dimensional solution space because $(s,t)\ne(0,0)$. Its image in $k^3$ is also one-dimensional: a zero image forces $\lambda=\mu=0$. It therefore determines exactly one source line and no source plane. There are $|\mathbf P^1(k)|=5$ target lines. For the full target, the source lines and planes are arbitrary, and both are counted by $4^2+4+1=21$. For the zero target, the common kernel of the two projections is zero. These observations give the table and show that the other five rank profiles are empty. The final column follows from~\eqref{part2:eq:main-count}, with factor $16^{\langle e,(3,2)-e\rangle}$.

\subsection{A nonrigid representation}
For $R=k[\varepsilon]/(\varepsilon^2)$ and $Q:1\to2$, let $M$ be the map $R\xrightarrow{\varepsilon}R$. A locally free subrepresentation of rank $(1,0)$ would have first vertex equal to $R$ and would require this arrow to vanish. Its subrepresentation set is therefore empty. The residue arrow is zero, so $\Gr_{(1,0)}(\bar M)(k)$ has one element. In this case $\langle(1,0),(0,1)\rangle=-1$. The self-extension differential has image $\varepsilon R$, so $\Ext^1_{RQ}(M,M)\simeq R/\varepsilon R\simeq k$.

% END sections/08_examples.tex

% BEGIN sections/10_compact_hall.tex
\section{Haar extension convolution}\label{part2:sec:compact-hall}

Let $R$ be a nonzero compact Hausdorff unital topological ring, and let
$Q$ be any finite quiver. Modules in this section are finite free left
$R$-modules with their product topologies. We retain the row convention.

\begin{lemma}\label{part2:lem:compact-ring-ranks}
The ring $R$ has a nonzero finite quotient. Consequently finite free
$R$-modules have well-defined ranks. For every $d\geq0$, $\GL_d(R)$ is
a compact topological group.
\end{lemma}
\begin{proof}
Continuous characters of a compact abelian group separate its points
\cite[Section~24]{part2:hewittross}. Choose a nontrivial continuous additive
character $\chi:R\to\mathbb R/\mathbb Z$, and let
$W=(-1/4,1/4)+\mathbb Z$. The only subgroup of $\mathbb R/\mathbb Z$
contained in $W$ is the zero subgroup. Joint continuity of multiplication
and compactness of $R$ give a neighborhood $U$ of zero such that
$\chi(RU)\subseteq W$. Explicitly, neighborhoods of the points $(r,0)$
on which $\chi(xu)\in W$ have a finite subcover in their first factors;
intersect their second factors to obtain $U$.

Put $L=\{u\in R:\chi(xu)=0\text{ for every }x\in R\}$.
This is a left ideal. For $u\in U$, the subgroup $\chi(Ru)$ lies in
$W$, so it is zero; hence $U\subseteq L$ and $L$ is open. It is proper,
since $L=R$ would give $\chi(u)=\chi(1u)=0$ for every $u$. The additive
group $R/L$ is therefore finite and nonzero. Left multiplication defines
a unital homomorphism from $R$ into the finite ring
$\End_{\mathbb Z}(R/L)$, whose image $S$ is nonzero. If
$R^a\simeq R^b$, tensoring with the right $R$-module $S$ gives
$S^a\simeq S^b$. Cardinalities imply $a=b$.

For a fixed $d$, the inverse-pair set
\[
 \{(g,h)\in\Mat_d(R)^2:gh=hg=1\}
\]
is closed in a compact Hausdorff space. Its projection onto the first
factor is a continuous bijection onto $\GL_d(R)$, hence a homeomorphism.
Thus $\GL_d(R)$ is compact, and its inversion is continuous. Matrix
multiplication is continuous by the topological-ring axioms.
\end{proof}

For a rank vector $d$, define
\[
 X_d(R)=\prod_{a:i\to j}\Mat_{d_i\times d_j}(R),\qquad
 G_d(R)=\prod_i\GL_{d_i}(R),\qquad
 Y_d(R)=X_d(R)/G_d(R).
\]
The group $G_d(R)$ acts by changes of vertex bases. The spaces $X_d(R)$
and $G_d(R)$ are compact Hausdorff. The orbit equivalence relation is
closed, being the image of the compact space $G_d(R)\times X_d(R)$
in $X_d(R)^2$. Hence $Y_d(R)$ is compact Hausdorff, and its points are
the isomorphism classes of rank-$d$ representations.

Let $\mathcal M(Y)$ denote the complex Banach space of finite regular
complex Borel measures on a compact Hausdorff space $Y$, with total
variation norm. Products of such measures mean the regular product
measures determined by integration of continuous tensor products.
For rank vectors $m,n$, put
\[
 Z(m,n)=\prod_{a:i\to j}\Mat_{m_i\times n_j}(R)
\]
and give its compact additive group normalized Haar measure $dz$.
For representatives $M\in X_m(R)$, $N\in X_n(R)$ and $z\in Z(m,n)$,
let $E_z$ have vertex modules $M_i\oplus N_i$ and arrow matrices
\begin{equation}\label{part2:eq:compact-extension}
 (E_z)_a=\begin{pmatrix}M_a&z_a\\0&N_a\end{pmatrix}.
\end{equation}
It defines the vertexwise split exact sequence
$0\to N\to E_z\to M\to0$.

\begin{theorem}\label{part2:thm:compact-hall}
The formulas
\begin{align}
 K_{m,n}\varphi([M],[N])
   &=\int_{Z(m,n)}\varphi([E_z])\,dz,
   \label{part2:eq:compact-kernel}\\
 \int\varphi\,d(\mu\star\nu)
   &=\int_{Y_m(R)\times Y_n(R)}K_{m,n}\varphi\,d(\mu\times\nu)
   \label{part2:eq:compact-measure-product}
\end{align}
define an associative multiplication on
\[
 \mathcal H_1(R,Q)=
 \left\{(\mu_d)_{d\in\mathbb N^{Q_0}}:
 \mu_d\in\mathcal M(Y_d(R)),\quad
 \sum_d\|\mu_d\|_{\mathrm{TV}}<\infty\right\}.
\]
Here $\varphi\in C(Y_{m+n}(R))$, and the product of arbitrary families
is $(\mu\star\nu)_d=\sum_{m+n=d}\mu_m\star\nu_n$.
With norm $\|\mu\|=\sum_d\|\mu_d\|_{\mathrm{TV}}$, this is a unital
Banach algebra. Its unit is the point mass $\delta_0$, and products of
probability measures are probability measures.

Every continuous surjective unital homomorphism $R\twoheadrightarrow S$
of nonzero compact Hausdorff rings induces a surjective, positive,
unital, contractive algebra homomorphism
\[
 \rho_*:\mathcal H_1(R,Q)\longrightarrow\mathcal H_1(S,Q).
\]
Every element of the target has a lift of the same norm. These maps
compose under towers of ring surjections. For finite $R$, the algebraic
direct sum of its rank components is identified with
$\mathcal H_R(Q)\otimes_{\mathbb Q}\mathbb C$ by $u_M\mapsto\delta_{[M]}$.
\end{theorem}

\begin{proof}
Changing endpoint bases in~\eqref{part2:eq:compact-extension} replaces each
$z_a$ by its product on the left and right with fixed invertible
matrices. This is a continuous automorphism of the compact additive
group $Z(m,n)$, and hence preserves its Haar probability measure.
Thus~\eqref{part2:eq:compact-kernel} depends only on $[M],[N]$.
Changing vertex splittings adds a coboundary
$F_iN_a-M_aF_j$. The coboundary image is compact, hence closed, in
$Z(m,n)$. Its quotient is the compact additive group of extension
classes, and the image of $dz$ is its Haar probability measure.

For $\varphi\in C(Y_{m+n}(R))$, the function
$(M,N,z)\mapsto\varphi([E_z])$ is continuous on a compact product.
Its integral over $z$ is continuous in $(M,N)$, has sup norm at most
$\|\varphi\|_\infty$, and is invariant under $G_m(R)\times G_n(R)$.
It therefore descends to the continuous function in
\eqref{part2:eq:compact-kernel}. The Riesz representation theorem now makes
\eqref{part2:eq:compact-measure-product} a unique regular complex measure and
gives
\begin{equation}\label{part2:eq:compact-tv-bound}
 \|\mu\star\nu\|_{\mathrm{TV}}
 \leq\|\mu\|_{\mathrm{TV}}\|\nu\|_{\mathrm{TV}}.
\end{equation}
For positive measures the right side of
\eqref{part2:eq:compact-measure-product} is positive when $\varphi\geq0$;
testing with $\varphi=1$ proves the assertion about probability measures.

To prove associativity, first fix representatives $M,N,P$ of ranks
$m,n,p$. In both bracketings the resulting arrow matrices, on the
ordered vertex modules $M_i\oplus N_i\oplus P_i$, are
\[
 \begin{pmatrix}
 M_a&z_{MN,a}&z_{MP,a}\\
 0&N_a&z_{NP,a}\\
 0&0&P_a
 \end{pmatrix}.
\]
The three collections $z_{MN},z_{MP},z_{NP}$ are independent additive
Haar variables. For $(\delta_M\star\delta_N)\star\delta_P$, the inner
variable is $z_{MN}$ and the outer variables are $z_{MP},z_{NP}$;
for $\delta_M\star(\delta_N\star\delta_P)$ the inner variable is
$z_{NP}$ and the outer variables are $z_{MN},z_{MP}$. Splitting a
rectangular matrix into these blocks identifies its Haar measure with
the product Haar measure. Integration against a continuous test function
therefore gives the same result in either order.

At the intermediate orbit, the outer integrated function is invariant
under every change of basis of the intermediate free module, by the
same Haar-invariance argument. It can consequently be evaluated on
the displayed block representative. The resulting triple kernel is
continuous in $([M],[N],[P])$. To check this last assertion directly,
approximate a continuous function on $Y_{m+n}(R)\times Y_p(R)$ uniformly
by finite sums $f(L)g(P)$ and apply the continuity already proved for
$K_{m,n}f$. Such approximations exist by the Stone--Weierstrass theorem.
The same approximation identifies each iterated convolution with the
integral of its triple kernel against the three input measures.
Integrating the equality of triple kernels therefore proves
associativity in each rank. Product measures
and changes of integration order on compact Hausdorff spaces can
likewise be defined first on products of continuous functions and then
extended by uniform approximation.
The zero representation has no off-diagonal variables, so $\delta_0$
is the unit.

The $\ell^1$ direct sum of the complete spaces $\mathcal M(Y_d(R))$ is
complete. For arbitrary families, each fixed-rank product sum is finite,
and~\eqref{part2:eq:compact-tv-bound} gives
\[
 \sum_d\|(\mu\star\nu)_d\|_{\mathrm{TV}}
 \leq\sum_{m,n}\|\mu_m\|_{\mathrm{TV}}\|\nu_n\|_{\mathrm{TV}}
 =\|\mu\|\|\nu\|.
\]
Thus multiplication extends to the asserted Banach algebra. This is
the completion of the algebraic direct sum of the full measure spaces
$\mathcal M(Y_d(R))$.

Let $\rho:R\twoheadrightarrow S$ be as in the statement. Entrywise
reduction induces continuous orbit maps
$\rho_d:Y_d(R)\to Y_d(S)$. These are onto because every finite
collection of arrow matrices over $S$ lifts entrywise to $R$.
The pushforward of additive Haar probability from $Z_R(m,n)$ to
$Z_S(m,n)$ is additive Haar probability, and reduction commutes with
\eqref{part2:eq:compact-extension}. Testing against continuous functions proves
\[
 \rho_*(\mu\star\nu)=\rho_*(\mu)\star\rho_*(\nu).
\]
Pushforward is positive, preserves the unit, and contracts total
variation. Its tower property follows from composition of orbit maps.

For surjectivity with equality of norms, the pullback
$C(Y_d(S))\to C(Y_d(R))$ is isometric because $\rho_d$ is onto. A target
measure defines a bounded functional on its image. The Hahn--Banach
theorem extends that functional to $C(Y_d(R))$ with the same norm;
the Riesz representation theorem gives a lifting measure with the same
total variation. Perform this construction in each rank. The sum of
the lifting norms equals the target $\ell^1$ norm, proving the assertion.

Finally, for finite $R$, Haar probability on the off-diagonal matrix
group pushes forward to the uniform distribution on the finite
extension group. Consequently
\[
 \delta_{[M]}\star\delta_{[N]}
 =\sum_{[L]}
 \frac{|\Ext^1_{RQ}(M,N)_L|}{|\Ext^1_{RQ}(M,N)|}\,
 \delta_{[L]}.
\]
This is exactly~\eqref{part2:eq:hall-probability}. In each rank the orbit
space is finite, so its measure space has the indicated point-mass
basis. This proves the final identification.
\end{proof}

% END sections/10_compact_hall.tex

% BEGIN references.tex

% END SOURCE 2_Rigid_representations_over_finite_local_rings.tex
\endgroup

\clearpage
\part{Planar models for quantum cluster exchanges}
\begingroup
\let\theorem\ClusterTwotheorem
\let\endtheorem\endClusterTwotheorem
\let\lemma\ClusterTwolemma
\let\endlemma\endClusterTwolemma
\let\proposition\ClusterTwoproposition
\let\endproposition\endClusterTwoproposition
\let\corollary\ClusterTwocorollary
\let\endcorollary\endClusterTwocorollary
\let\definition\ClusterTwodefinition
\let\enddefinition\endClusterTwodefinition
\let\remark\ClusterTworemark
\let\endremark\endClusterTworemark
\let\Gr\ClusterTwoGr
\let\sgn\ClusterTwosgn
\ClusterPartContents{cl3}
% BEGIN SOURCE 3_Planar_models_for_quantum_cluster_exchanges.tex
\section{Introduction}\label{part3:sec:intro}

Fomin and Zelevinsky introduced cluster algebras in 2001 to study algebraic structures arising from total positivity and canonical bases \cite{part3:FZ1}. Mutation generates new coordinate systems by two-term exchange relations. Their finite-type classification identifies the finite exchange patterns with finite root systems \cite{part3:FZ2}. The Laurent phenomenon expresses each cluster variable as a Laurent polynomial in any fixed cluster. A combinatorial exchange formula asks for finite objects and maps realizing the two exchange terms. If all objects lie on one weighted graph, preservation of every edge multiplicity makes such a map valid for all assignments of edge weights at once.

Write $\Gr(k,N)$ for the Grassmannian of $k$-dimensional subspaces of an $N$-dimensional vector space. Scott established the cluster algebra structure on its homogeneous coordinate ring \cite{part3:Scott}. Besides the type-$A$ family $\Gr(2,N)$, the finite-type Grassmannians include $\Gr(3,6)$, $\Gr(3,7)$, and $\Gr(3,8)$, of types $D_4$, $E_6$, and $E_8$. Postnikov's boundary measurement describes Grassmannian coordinates using planar networks and parametrizes totally nonnegative cells \cite{part3:Postnikov}. In a bipartite graph, the coordinate indexed by a boundary subset is a sum over almost-perfect matchings \cite{part3:Lam}. A product of coordinates is therefore represented by several colored matchings on the same graph. Their uncolored union records an integer multiplicity on each physical edge.

Surface models give a second source of combinatorial cluster formulas. Fomin, Shapiro, and Thurston identify mutation with flips of tagged triangulations, including the once-punctured polygons for type $D$ \cite{part3:FST}. Musiker, Schiffler, and Williams express Laurent expansions for surface cluster variables through graph matchings \cite{part3:MSW}. Musiker and Wright give mixed-dimer formulas for type-$D$ $F$-polynomials and $g$-vectors in the acyclic case, and Farrell, Musiker, and Wright extend the model beyond acyclic quivers \cite{part3:MW,part3:FMW}. These models explain variable expansions. The constructions here act on products of states on a fixed Grassmannian network and realize both sides of each exchange while retaining the full coefficient pattern.

The web calculus predates these cluster constructions. Kuperberg's rank-two spiders present invariant tensors by planar diagrams and local relations \cite{part3:Kuperberg}. In the $A_2$ spider, circle, digon, and square reductions give expansions in nonelliptic webs. Khovanov and Kuperberg compared the web and dual canonical bases; their small-boundary theorem includes all nine-source webs used below \cite[Theorem~1]{part3:KK}. Pylyavskyy's web immanants express web coefficients by consistent labelings and attach quantum weights to a fixed reduction tree \cite[Section~3]{part3:Pylyavskyy}. Tymoczko gives an explicit bijection between standard tableaux with three rows and irreducible $\mathfrak{sl}_3$ webs \cite[Theorem~4.9]{part3:Tymoczko}. Shape $(3,3,3)$ gives the forty-two terminal webs of the present construction. Robert expresses quantum web weights by rotations of bicolored curves, with half-integer contributions from open curves \cite[Section~2]{part3:Robert}.

Fomin and Pylyavskyy connected tensor diagrams directly with cluster structures on rings of invariants \cite{part3:FP}. For $\Gr(3,N)$ they formulated the arborizability conjecture for cluster and frozen web invariants and proved the planar-tree case. Li, Wang, and Williams give another proof for planar tree webs in $\Gr(3,N)$ and extend that result to $\Gr(4,N)$ using promotion maps \cite{part3:LWW}. This line of work identifies individual web invariants as cluster variables. In the present paper, the cubic states are reduction histories ending at a specified nine-source web, and the exchange construction compares the corresponding history sets on each physical cover.

Lam's double- and triple-dimer constructions relate noncrossing pairings and webs to Grassmannian immanants and to the degree-two and degree-three parts of positroid coordinate rings \cite{part3:Lam}. Fraser, Lam, and Le extend the boundary measurement to arbitrary numbers of dimer layers and show that it factors through the ordinary boundary measurement \cite{part3:FLL}. Consistent edge labels evaluate the resulting multilinear web coefficients. Elkin, Musiker, and Wright use prescribed pairings and webs to express twists of quadratic and cubic Grassmannian cluster variables as dimer partition functions \cite{part3:EMW}. Banaian, Catania, Gaetz, Moore, Musiker, and Wright develop the higher-dimer and web-duality formulas further \cite{part3:BCGMMW}. These works provide the classical matching and web objects underlying the states below.

Berenstein and Zelevinsky introduced quantum cluster algebras by adjoining a compatible skew form to an exchange matrix \cite{part3:BZ}. Grabowski and Launois construct the finite-type quantum Grassmannian structures and list the quadratic and cubic variables for $\Gr(3,8)$ \cite{part3:GL}. The order of quantum factors and the normalization of repeated boundary labels are essential in comparing these variables with web states. We compute these normalizations from bicolored rotations and boundary claws, and check the displayed ordered-minor formulas against the complete terminal list.

Quantum matching expansions also have a substantial history. \c{C}anak\c{c}\i{} and Lampe obtain snake-graph expansions for type-$A$ and Kronecker quantum cluster algebras with principal quantization \cite{part3:CL}. Huang gives expansion formulas for quantum cluster algebras from unpunctured triangulated surfaces with arbitrary coefficients and quantization \cite{part3:Huang}. For quantum matrices, Danilov and Karzanov prove quadratic identities for minors by double-flow transformations \cite{part3:DK}. Clearwater and Skandera evaluate quantum immanants on concatenated interval-star networks \cite{part3:ClearwaterSkandera}, and Chekhov and Shapiro construct quantum transport and boundary-measurement matrices \cite{part3:CS}. Goncharov and Kenyon associate cluster integrable systems to bipartite torus dimers and construct their quantizations \cite{part3:GK}.

Douglas, Kenyon, Ovenhouse, Panitch, and Tata define quantum higher-dimer partition functions through quantum-topological evaluations of bipartite ribbon graphs \cite{part3:DKOPT}. Cao, Huang, and Wang identify localized stated skein algebras of polygons with quantum cluster and upper cluster algebras and construct rotation-invariant bases \cite{part3:CHW}. Huang and Wang give a monoidal categorification of reduced stated $\mathrm{SL}_n$-skein algebras of polygons \cite{part3:HW}. Li, Perlstein, and Tessler lift the promotion maps established as classical cluster quasi-homomorphisms in the preceding literature to quantum cluster quasi-homomorphisms \cite{part3:LPT}. Li constructs a cocycle twist and central quotient relating quantum Grassmannians to quantum Grothendieck rings, together with normalized quantum cyclic shifts \cite{part3:Li}. The patterns in Table~\ref{part3:tab:patterns} retain their actual frozen variables and every row of the extended exchange matrix throughout mutation and ear compression.

Brundan describes dual canonical bases of polynomial quantum-group modules in terms of ordered flag minors \cite[Section~7]{part3:Brundan}. Under quantum skew Howe duality, Mackaay, Pan, and Tubbenhauer identify a highest-weight canonical basis with the dual canonical basis of web invariants \cite[Remark~5.32]{part3:MPT}; Cautis, Kamnitzer, and Morrison present the corresponding tensor category diagrammatically \cite{part3:CKM}. Our terminal calculations use proper colorings and exact rotations to determine the coefficients in the chosen physical-edge normalization.

Bijective proofs of Pl\"ucker relations also arise from nonintersecting paths. Fulmek and Kleber give bijective proofs of Schur-function identities implying Pl\"ucker relations \cite{part3:FK}. Fulmek extends the path interpretation to several classical determinant identities \cite{part3:Fulmek}. The finite cancellation used below is an instance of the involution principle of Garsia and Milne \cite{part3:GarsiaMilne}.

The exchange maps constructed here retain three kinds of data: the original edge cover, the orientations of closed double-dimer curves, and the labels of an uncolored web reduction. A skew form on physical covers supplies the ordered-product degree. Two- and three-layer maps preserve a common history and replace its terminal coloring. Finite cancellation assembles the higher exchanges. Complete finite calculations handle the $E_8$ and $D_8$ patterns. Tagged arcs and full-coefficient ear removal then reduce an arbitrary $D_n$ exchange to a punctured polygon with at most eight boundary vertices. Each stage gives an inverse on the same states.

\subsection{The patterns and the result}

For distinct labels $a,b,c$, write $P_{abc}=P_{\{a,b,c\}}$.
For $N\geq5$, write
\[
R_t=P_{12t}\quad(3\leq t\leq N),\qquad
S_t=P_{1,t-1,t},\quad T_t=P_{t-2,t-1,t}\quad(4\leq t\leq N).
\]
These are the $3N-8$ variables of the rectangular Grassmannian seed. Here $P_I$ denotes a Pl\"ucker coordinate, and subsequently its matching model. We retain every row of its extended exchange matrix. Table~\ref{part3:tab:patterns} specifies the mutable columns; every other initial variable is frozen. Section~\ref{part3:sec:seed} gives the full matrix and its quantum commutation form.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
Type & Boundary size & Mutable initial variables\\
\midrule
$A_r$ ($r\geq1$) & $N=r+4$ & $R_4,\ldots,R_{N-1}$\\
$D_n$ ($n\geq4$) & $N=n+2$ & $R_4,\ldots,R_{N-1},S_4,S_5$\\
$E_8$ & $N=8$ & $R_4,\ldots,R_7,S_4,\ldots,S_7$\\
$E_7$ & $N=8$ & $R_4,\ldots,R_7,S_4,S_5,S_6$\\
$E_6$ & $N=8$ & $R_4,R_5,R_6,S_4,S_5,S_6$\\
\bottomrule
\end{tabular}
\caption{The geometric coefficient patterns used in the paper. All $3N-8$ rows remain present.}\label{part3:tab:patterns}
\end{table}

Let $G$ be a finite planar bipartite graph in a disk, with $N$ linearly ordered black boundary vertices of degree one and with three more internal white vertices than internal black vertices. A rank-$d$ cover is a function $D:E(G)\to\mathbb Z_{\geq0}$ whose sum at every internal vertex is $d$. Let $q^{1/2}$ be a formal parameter. A state has a physical cover and a half-integer degree. The notation $\mathcal O_G(F;D)$ denotes the states of an ordered product $F$ having total cover $D$; a shift $q^a$ adds $a$ to every degree. The ordered product $\star$ is defined in \eqref{part3:eq:product-degree}. The definitions in Sections~\ref{part3:sec:covers}--\ref{part3:sec:webs} use three types of factor: matchings $P$, double covers with a prescribed open pairing $Q$, and triple-cover reduction histories with a prescribed terminal $C$. Two variables are compatible if they occur in a common extended cluster, which includes the frozen variables.

\begin{theorem}\label{part3:thm:main}
For every pattern in Table~\ref{part3:tab:patterns}, its variables admit the $P$, $Q$, and $C$ models specified in Appendix~\ref{part3:app:objects} and Section~\ref{part3:sec:dn}. They have the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For every compatible pair $x,y$, there is a graded bijection
\[
\mathcal O_G(x\star y;D)\longrightarrow
q^{\lambda(x,y)}\mathcal O_G(y\star x;D)
\]
for every physical cover $D$, where $\lambda(x,y)$ is their quantum commutation exponent.
\item In every seed and every mutable direction, let $x,x'$ be the exchanged variables and let $F_+,F_-$ be the ordered monomials specified by the complete exchange column, including its frozen rows. There are explicitly invertible graded bijections
\[
\mathcal O_G(x\star x';D)\longrightarrow
q^{a_+}\mathcal O_G(F_+;D)\sqcup
q^{a_-}\mathcal O_G(F_-;D),
\]
and corresponding bijections with source $x'\star x$. The exponents are those of the normalized quantum exchange in the chosen factor orders.
\item In the formal physical-cover algebra of a fixed top-cell graph, the generating functions of these states faithfully realize the quantum cluster variables of the pattern. On every $G$ as above, the bijections in \textup{(i)}--\textup{(ii)} preserve every number $D(e)$ and extend to any fixed consecutive block of a larger ordered product.
\end{enumerate}

The construction uses two- and three-layer local maps and finite alternating paths. In type $D_n$, every exchange reduces to a full-coefficient pattern of type $D_m$ with $m\leq8$.
\end{theorem}

Setting $q=1$ gives ordinary positive exchange bijections. Assigning a commuting weight $w_e$ to each physical edge then preserves the weight $\prod_e w_e^{D(e)}$ of every state. The quantum statement retains the rotation degree in addition to this edge data.

The proof has three parts. Sections~\ref{part3:sec:covers}--\ref{part3:sec:webs} construct the cover algebra, the states, and the local maps on an arbitrary graph. Sections~\ref{part3:sec:assembly}--\ref{part3:sec:finite} assemble the finite $E_8$ and $D_8$ exchanges and give their exact verification. Sections~\ref{part3:sec:seed}--\ref{part3:sec:dn} identify the quantum seed and prove the reduction for the unbounded series. The supplement contains the finite data and exact verification programs. Proposition~\ref{part3:prop:tree-independence} makes the cubic generating functions independent of the reduction tree, and Proposition~\ref{part3:prop:quantum-integers} gives their coefficient shape. Section~\ref{part3:sec:weighted} gives the induced classical Gibbs coupling and its edge-cover moment identities.

\section{Physical covers and rotation}\label{part3:sec:covers}

Let $G$ be a finite bipartite graph embedded in a closed disk. Its boundary
vertices are black, univalent, and labelled $1,\ldots,N$ in their boundary
order. All other vertices are internal. Write $B^{\rm int}$ and $W^{\rm int}$
for the internal black and white vertices, and assume
\begin{equation}\label{part3:eq:imbalance}
 |W^{\rm int}|-|B^{\rm int}|=3.
\end{equation}
Parallel edges remain distinct edges of $G$.
The labels specify a cut in the boundary circle. We draw the cut disk in
the upper half-plane, with its labelled vertices on the real axis in
increasing order and all inward boundary tangents vertical. We fix an order
on the edges, to make the reductions below deterministic.

\subsection{The cover lattice}

A cover of rank $r$ is a function $D:E(G)\longrightarrow\mathbb Z_{\geq0}$
such that
\begin{equation}\label{part3:eq:cover}
 \sum_{e\ni v}D(e)=r\qquad(v\text{ internal}).
\end{equation}
Let $\mathcal C_r(G)$ be the set of these covers. A rank-one cover is an
almost-perfect matching: it covers every internal vertex once and may
cover a boundary vertex. Let $m_b(D)$ be the multiplicity of the edge
incident to the boundary vertex $b$. The physical cover lattice is
\begin{equation}\label{part3:eq:cover-lattice}
 L_G=\left\langle\bigcup_{r\geq0}\mathcal C_r(G)\right\rangle_{\mathbb Z}
       \subseteq\mathbb Z^{E(G)}.
\end{equation}
Equality in $L_G$ is coordinatewise equality on the physical edges.

\begin{lemma}\label{part3:lem:cover-decomposition}
The rank extends to a homomorphism $r:L_G\to\mathbb Z$. Every
$D\in\mathcal C_r(G)$ satisfies
\begin{equation}\label{part3:eq:boundary-mass}
 \sum_{b=1}^N m_b(D)=3r,
 \qquad 0\leq m_b(D)\leq r,
\end{equation}
and is a sum of $r$ almost-perfect matchings. The only nonnegative cover
of rank zero is the zero cover.
\end{lemma}

\begin{proof}
There is an internal vertex by \eqref{part3:eq:imbalance}. At any such vertex
$v$, the linear functional $D\mapsto\sum_{e\ni v}D(e)$ agrees with rank
on every generating cover. The functionals for two internal vertices
therefore agree on $L_G$, proving the first assertion. Subtracting the
degree sum over internal black vertices from the degree sum over internal
white vertices cancels every internal edge. Each boundary edge occurs
once on the white side, so the difference is both $3r$ and
$\sum_bm_b(D)$. Every edge has an internal endpoint, since all boundary
vertices are black. Equation \eqref{part3:eq:cover} gives the remaining bounds
and the rank-zero assertion.

For $r=0$ the empty tuple gives the decomposition. For $r>0$, temporarily replace an edge of multiplicity $k$
by $k$ copies. The resulting bipartite multigraph has maximum degree $r$,
and every internal vertex has degree $r$. Add isolated vertices until the
two bipartition classes have equal cardinality. Their total degree
deficits from $r$ are equal. Joining vertices of opposite classes with
positive deficits, one edge at a time, gives an $r$-regular bipartite
multigraph. Such a graph has a perfect matching. Indeed, if a maximum
matching left a vertex in the first class unmatched, let $S$ and $T$ be
the vertices in the first and second classes reachable from it by
alternating paths. There is no augmenting path, so every vertex of $T$
is matched, its matched partner lies in $S$, and
$|S|=|T|+1$. All edges from $S$ end in $T$, contradicting
$r|S|\leq r|T|$. Remove a perfect matching and repeat in the resulting
regular graph. Restricting the $r$ resulting color classes to the
original multigraph gives the required decomposition. At an original
internal vertex all $r$ incident edges were original edges, so every
color class covers it exactly once.

The temporary copies are used only for this existence proof. In a
colored state, an original physical edge carries a subset of colors;
the colors are not assigned to separately ordered copies.
\end{proof}

Thus an ordered $r$-tuple of matchings is equivalently an assignment
$S_e\subseteq\{0,\ldots,r-1\}$ to each physical edge, with
$|S_e|=D(e)$, such that each color occurs once at every internal vertex.
This is the consistent edge-labeling convention of \cite{part3:FLL}.
It determines the multiplicities of states without a factor of $D(e)!$.

\subsection{The rotation form}

Smooth the edges away from their endpoints, with distinct outgoing
tangent directions at each internal vertex. Orient each edge from black
to white and let $\kappa_e$ be its total tangent turn, including its
boundary collar. Let $\alpha_{v,e}$ be the angle of the tangent pointing
away from $v$ along $e$. For distinct incident edges define
\begin{equation}\label{part3:eq:vertex-turn}
 \theta_v(e,f)=
 \begin{cases}
  \operatorname{pv}(\alpha_{v,e}-\alpha_{v,f}-\pi),&v\text{ black},\\
  \operatorname{pv}(\alpha_{v,f}-\alpha_{v,e}-\pi),&v\text{ white},
 \end{cases}
 \qquad \theta_v(e,e)=0.
\end{equation}
Here $\operatorname{pv}$ is the representative in $(-\pi,\pi)$.
At a black vertex the first expression is the turn on entering
along $f$ and leaving along $e$; at a white vertex the roles are
reversed. For $D,E\in L_G$, put
\begin{equation}\label{part3:eq:omega}
 \Omega(D,E)=\frac1{2\pi}\left(
 \sum_{v\text{ internal}}\ \sum_{e,f\ni v}D(e)E(f)\theta_v(e,f)
 +\sum_{e\in E(G)}\bigl(r(E)D(e)-r(D)E(e)\bigr)\kappa_e
 \right).
\end{equation}

\begin{lemma}\label{part3:lem:rotation}
The form $\Omega$ is skew bilinear and has values in
$\tfrac12\mathbb Z$. For matchings $M,M'$, orient the edges of
$M\setminus M'$ from black to white and those of $M'\setminus M$ in
the opposite direction. Then $\Omega(M,M')$ is the sum of the rotations
of the resulting alternating components. A counterclockwise circle
has rotation $1$, a clockwise circle has rotation $-1$, and an open
component directed from boundary vertex $i$ to $j$ has rotation
$-\tfrac12$ if $i<j$ and $\tfrac12$ if $i>j$.
Consequently \eqref{part3:eq:omega} depends on the embedding and the chosen
boundary framing, and is invariant under changes of its smooth drawing
that preserve these data.
\end{lemma}

\begin{proof}
The rank is linear and $\theta_v(e,f)=-\theta_v(f,e)$, so every term
in \eqref{part3:eq:omega} is bilinear and the whole expression is skew.
For two matchings, a common edge cancels in the curvature term, and its
vertex term is $\theta_v(e,e)=0$. The remaining support has one incoming
and one outgoing edge at each internal vertex. Its components are
simple arcs and simple circles. At each vertex,
\eqref{part3:eq:vertex-turn} is the turn of this oriented curve;
along an edge its turn is $\kappa_e$ or $-\kappa_e$ according to its
orientation. Thus \eqref{part3:eq:omega} is the total turn divided by $2\pi$.

A simple closed curve has total turn $2\pi$ or $-2\pi$. Close an open
component by an arc in the lower half-plane with the prescribed endpoint
tangents. For a component directed from left to right, the resulting
Jordan curve is clockwise, and the closing arc contributes $-\pi$.
Hence the original component contributes $-\pi$. Reversing it changes
the sign. This proves the asserted values, including a circle formed
by two distinct parallel edges.

By Lemma~\ref{part3:lem:cover-decomposition}, two nonnegative covers of ranks
$r,s$ are sums of $r,s$ matchings. Bilinearity expresses their pairing
as the sum of the $rs$ matching pairings, which are half-integral.
Linear extension gives the assertion on $L_G$. Formula
\eqref{part3:eq:omega} itself makes no choice of a matching decomposition.
The component description proves its invariance under the stated
changes of drawing.
\end{proof}

The rotation convention directs the smaller of two colors from black
to white. It is the negative of the color convention in
\cite[Definitions~2.5 and~2.9]{part3:Robert}. We use the turn of open curves
with fixed endpoint tangents throughout.

Let $q^{1/2}$ be a formal variable. Define the physical quantum torus
\begin{equation}\label{part3:eq:physical-torus}
 \mathbb T_G=\bigoplus_{D\in L_G}\mathbb Z[q^{1/2},q^{-1/2}]X^D,
 \qquad X^D\star X^E=q^{\Omega(D,E)}X^{D+E}.
\end{equation}
The equality
\[
 \Omega(D,E)+\Omega(D+E,F)
 =\Omega(E,F)+\Omega(D,E+F)
\]
proves associativity. The assignment
\begin{equation}\label{part3:eq:physical-bar}
 \overline{q^{1/2}}=q^{-1/2},\qquad \overline{X^D}=X^D,
 \qquad \overline{AB}=\overline B\,\overline A
\end{equation}
is an involution, since $\Omega(E,D)=-\Omega(D,E)$.

\subsection{Graded states and ordered products}

A graded state has a physical cover $D(x)$ and an intrinsic degree
$\deg(x)\in\tfrac12\mathbb Z$. An object $E$ is a set of such states,
finite in each physical cover; its part over $D$ is denoted
$\mathcal O_G(E;D)$. Its generating function is
\begin{equation}\label{part3:eq:state-sum}
 \mathcal Z_G(E)=\sum_x q^{\deg(x)}X^{D(x)}.
\end{equation}
All objects used below have a fixed rank and hence finite support.
The shifted object $q^aE$ has the same states and degrees increased
by $a$. We write $E\simeq q^aF$ for a bijection preserving each
physical edge multiplicity and satisfying
$\deg(x)=a+\deg(f(x))$.

An ordered product $E_1\star\cdots\star E_s$, also written
$E_1\cdots E_s$, has states $(x_1,\ldots,x_s)$,
with
\begin{equation}\label{part3:eq:product-degree}
 D(x_1,\ldots,x_s)=\sum_iD(x_i),\qquad
 \deg(x_1,\ldots,x_s)=\sum_i\deg(x_i)
       +\sum_{i<j}\Omega(D(x_i),D(x_j)).
\end{equation}
Each factor occurrence has its own label, including when two factors
are equal. Consequently \eqref{part3:eq:state-sum} takes an ordered product
to the product in \eqref{part3:eq:physical-torus}. The empty product has one
state, of cover zero and degree zero.

\begin{lemma}\label{part3:lem:spectators}
A cover-preserving graded bijection between two consecutive blocks of
factors extends to a graded bijection after adjoining arbitrary fixed
left and right factors, leaving their states unchanged.
\end{lemma}

\begin{proof}
Let $D_-$ and $D_+$ be the total covers of the left and right factors,
and $D_0$ the total cover of the active block. The terms in
\eqref{part3:eq:product-degree} coupling that block to the other factors
are exactly $\Omega(D_-,D_0)+\Omega(D_0,D_+)$. They remain unchanged
when $D_0$ is preserved. The degree inside the block is preserved by
hypothesis, and all remaining terms are fixed.
\end{proof}

\section{Web states and local maps}\label{part3:sec:webs}

\subsection{Matchings and two-cover states}

For a three-element set $I\subseteq\{1,\ldots,N\}$, let
$\mathcal O_G(P_I;D)$ consist of the matching $D$ if its occupied
boundary set is $I$, and be empty otherwise. Its degree is zero.
For a rank-two cover, suppress the internal bivalent vertices of its
single-edge support. Its components consist of alternating open paths,
alternating circles, and isolated double edges. A double edge is
forced in both matchings. An open path has a unique alternating
coloring once its endpoint colors are specified. A circle has two
alternating colorings, or equivalently two orientations as in
Lemma~\ref{part3:lem:rotation}.

For a noncrossing pairing $\pi$ of distinct occupied boundary points
and a boundary word $w$ in colors $0,1$ that assigns different colors
to the ends of every pair, set
\begin{equation}\label{part3:eq:tau}
 \tau_\pi(w)=\frac12\sum_{\{u,v\}\in\pi,\ u<v}(2w_u-1).
\end{equation}
This is the sum of the rotations of the open paths with those endpoint
colors. If a fixed cover has open pairing $\pi$ and $c$ closed
alternating components, then
\begin{equation}\label{part3:eq:two-cover-coefficient}
 [X^D]\bigl(\mathcal Z_G(P_I)\star\mathcal Z_G(P_J)\bigr)
 =q^{\tau_\pi(w)}(q+q^{-1})^c
\end{equation}
when $m_b(D)=\mathbf1_{b\in I}+\mathbf1_{b\in J}$ for every boundary
vertex $b$ and the endpoint colors agree with $I,J$; the coefficient
is zero otherwise. Indeed, the open paths give the fixed exponent in
\eqref{part3:eq:tau}; each circle contributes independently $q$ or $q^{-1}$;
the double edges contribute zero rotation.

Let $(a,b,c,d,e,f)$ be six distinct labels in their cyclic order.
Define
\begin{equation}\label{part3:eq:quadratic-pairing}
 Q(a,b,c,d,e,f):\qquad
 \pi=\{\{a,f\},\{b,c\},\{d,e\}\},
 \quad I=\{a,b,d\},\quad J=\{c,e,f\}.
\end{equation}
The boundary order in \eqref{part3:eq:tau} is always the fixed linear order
$1<\cdots<N$. A state of this $Q$ is a rank-two cover with these six
boundary multiplicities, open pairing $\pi$, and an orientation of
each closed alternating component. Its intrinsic degree is the sum
of the signed rotations of those circles. Equivalently, use the
ordered matchings with boundary sets $I,J$ and subtract $\tau_\pi(w)$
from their rotation degree. This gives
\begin{equation}\label{part3:eq:quadratic-coefficient}
 [X^D]\mathcal Z_G(Q)=(q+q^{-1})^c
\end{equation}
for a cover having the prescribed pairing, and zero otherwise.
Two descriptions with the same pairing are identified by recoloring
the required open paths and retaining the circle orientations. This
identifies their states and their intrinsic degrees explicitly.

\subsection{Three-cover webification}

An $A_2$ web is a planar bipartite graph whose internal vertices are
trivalent, with edges directed from black to white; vertex-free
oriented circles are allowed during reduction. The complete webs used
below have black univalent boundary vertices. A proper coloring assigns the
colors $0,1,2$ so that the three colors occur at every internal vertex.
For $a<b$, retain just the $a,b$ edges, direct the $a$ edges in their
web direction and the $b$ edges oppositely, and smooth at the vertices.
Write $d_{ab}(Z,c)$ for the total turn of this collection divided by
$2\pi$, and put
\begin{equation}\label{part3:eq:web-degree}
 d(Z,c)=d_{01}(Z,c)+d_{02}(Z,c)+d_{12}(Z,c).
\end{equation}
For a piece cut out by a reduction disk, use the same turn definition
with fixed tangent germs at every cut port; these local ports may be
sources or sinks.
For a color pair $S$, its open components give a pairing
$\pi_S(c)$ of the $S$-colored boundary ports.

We associate an uncolored web $Z_G(D)$ to every rank-three cover
$D$. First delete its zero edges. At an internal vertex the positive
multiplicities have one of the forms
\begin{equation}\label{part3:eq:support-types}
 3,\qquad 2+1,\qquad 1+1+1.
\end{equation}
An internal triple edge is an isolated component and is removed.
Retain each single edge with its reference direction and replace
each double edge by one edge with reversed reference direction,
carrying the complementary color. At every vertex of type $2+1$
these two edges have the same color, with one incoming and one
outgoing. Suppress these bivalent vertices by oriented smoothing.
A closed chain becomes an oriented vertex-free circle. The vertices
of type $1+1+1$ remain trivalent.

At a boundary point of multiplicity $m$, replace that point by $m$
adjacent source leaves. For a double occurrence, attach the two leaves
and the reversed complementary edge to a trivalent sink; do this
before suppressing its adjacent bivalent chain. A triple boundary
edge is replaced by a three-leaf determinant component.
Give the new leaves a fixed left-to-right order and require their colors
to increase. Their positions belong to the uncolored construction; the
color condition is imposed on its colorings.
Record the chains and boundary collapse map with $Z_G(D)$, to invert
the operation. By \eqref{part3:eq:boundary-mass}, the resulting web has nine
boundary leaves. Define
\begin{equation}\label{part3:eq:claw-shift}
 \Delta(D)=\frac12\sum_{b=1}^N\binom{m_b(D)}2.
\end{equation}
We use the same expression for rank-two covers below.

\begin{lemma}\label{part3:lem:webification}
Fix a rank-three cover $D$ and an ordered triple of matching boundary
sets whose total multiplicity at every boundary vertex $b$ equals
$m_b(D)$. Webification gives a bijection between its matching states over $D$
and the proper colorings of $Z_G(D)$ with the resulting boundary word
and the increasing-color claw condition. It preserves the open
connectivity of each color pair after collapsing the boundary claws.
For the corresponding states,
\begin{equation}\label{part3:eq:webification-degree}
 d(Z_G(D),c)
 =\Omega(M_0,M_1)+\Omega(M_0,M_2)+\Omega(M_1,M_2)-\Delta(D).
\end{equation}
\end{lemma}

\begin{proof}
At a physical edge the state is a color subset. A triple edge has the
unique subset $\{0,1,2\}$; a double edge has the complement of its
adjacent single-edge color. Thus its subset is recovered from the
replacement edge's color. Applying this along the recorded chains
recovers every original subset. An oriented circle retains the
complementary color needed to recover a closed chain. The ordered
leaves of each claw recover the subset on its physical boundary edge.
These operations invert webification and preserve the condition that
every color occurs once at an internal vertex.

To compute the turn, fix $a<b$ and set
\[
 \varepsilon_{ab}(U)=\boldsymbol1_{a\in U}-\boldsymbol1_{b\in U}.
\]
Since $\varepsilon_{ab}(\{0,1,2\})=0$, taking a complement reverses
this coefficient:
\begin{equation}\label{part3:eq:complement-sign}
 \varepsilon_{ab}(U^{\rm c})=-\varepsilon_{ab}(U).
\end{equation}
Consider a single--double--single segment $u-v-w-t$ with $v$ black,
$w$ white, and complementary single-edge color $i$. On all three
segments directed from $u$ towards $t$, the pair coefficient is
$-\varepsilon_{ab}(\{i\})$: on the outside segments the physical
black-to-white direction is reversed, and on the middle segment this
is \eqref{part3:eq:complement-sign}. The replacement edge has color $i$
and reference direction from $t$ to $u$, giving the same coefficient.
Thus a nonzero pair curve is the same oriented through-curve smoothed
in its collar; a zero pair curve remains absent. Its turn and cut-port
connections are unchanged. The argument applies around a closed
chain. An isolated triple edge has zero coefficient for every pair
and contributes no turn.

At a double boundary point with colors $a<b$, the two curves involving
the complementary color continue through the claw with their framing
unchanged. The pair $\{a,b\}$, formerly canceled on the shared edge,
now forms a small arc from the left leaf to the right leaf. Its rotation
is $-\tfrac12$ by Lemma~\ref{part3:lem:rotation}. A triple claw creates three
such arcs, with total rotation $-\tfrac32$. Multiplicities zero and one
create none. The correction at $b$ is
$-\tfrac12\binom{m_b(D)}2$. Summing proves
\eqref{part3:eq:webification-degree}. Collapsing these small claw arcs gives
the stated connectivity assertion.
\end{proof}

\subsection{Positive web reductions}

We use the positive normalization of the $A_2$ circle, digon, and
square relations of \cite{part3:Kuperberg}. A circle is removed with
coefficient $q^2+1+q^{-2}$, a digon with coefficient $q+q^{-1}$, and
a square is replaced by its two planar smoothings, each with coefficient
one. To compare conventions, write $t$ for the parameter in
\cite[Equation~(2)]{part3:Kuperberg} and put $t=q^2$. Its digon coefficient
is $-(t^{1/2}+t^{-1/2})$. If $\nu(Z)$ is the number of internal sinks,
multiply each web element by $(-1)^{\nu(Z)}$.
A digon removes one sink and hence changes this coefficient to
$q+q^{-1}$. Each square smoothing removes two sinks, and a circle
removes none, so their coefficients remain one and $q^2+1+q^{-2}$.
This change of normalization preserves the nonelliptic web basis.
For state sets, the circle coefficient is the set of three labels of
degrees $-2,0,2$, and the digon coefficient the set of two labels of
degrees $-1,1$. The square branches have degree zero. The following
maps also fix the grading convention in the consistent labeling
state sum of \cite{part3:Pylyavskyy}.

\begin{lemma}\label{part3:lem:local-web-maps}
Fix $S=\{0,1\}$ or $S=\{1,2\}$. Each circle, digon, and square
reduction has an explicit graded bijection between its proper
colorings and the union of the reduced colorings with the stated
history labels. The bijection preserves $\pi_S$, fixes the coloring
outside the reduction disk, and remains valid after arbitrary planar
gluing at its cut ports.
\end{lemma}

\begin{proof}
Fix the tangent germs at the boundary of the reduction disk.
We treat the three rules.

\emph{Circle.} Suppose the reference orientation of a vertex-free
circle has rotation $\epsilon\in\{1,-1\}$. If its color is $i$, its
degree is
\[
 \epsilon\bigl(\#\{j:j>i\}-\#\{j:j<i\}\bigr)
 =2\epsilon(1-i),\qquad i=0,1,2.
\]
These are precisely $-2,0,2$, each once. Remove the circle and retain
this value as its history label. Its reference orientation and the
label recover $i$ uniquely. A circle has no boundary pairing.

\emph{Digon.} The two external edges have the same color $c$.
The digon edges have the other colors $a,b$, in either order.
For the pair $\{a,b\}$, the digon contains one oriented circle; its
two colorings give rotations $-1$ and $1$. Each pair involving $c$
has a through-curve isotopic to the reduced edge, relative to its
tangent germs. Remove the digon and label the history by the circle
rotation. The reduced color $c$ and this label uniquely recover the
internal colors and their order. If $c\in S$, the $S$-curve joins
the same two cut ports before and after reduction. If $c\notin S$,
its local component is closed. Both cases preserve the open pairing.

\emph{Square.} Number its vertices $0,1,2,3$ counterclockwise, with $0,2$
black. Number its exterior cut ports by the same vertices. Smoothing
$0$ joins $(0,1)$ and $(2,3)$; smoothing $1$ joins $(0,3)$ and $(1,2)$.
If the four external colors are not all equal, their cyclic word is
$c,c,d,d$, up to cyclic rotation, with $c\ne d$. Choosing the two
internal colors at vertex $0$ as $a,b$, with external color $c$,
the external color at $1$ is either $c$ or $b$, and that at $3$
is either $c$ or $a$. If both are $c$, the color at $2$ is $c$.
If exactly one differs from $c$, the color at $2$ equals that
different color, giving two consecutive occurrences of each color.
If both differ, the two edges incident to $2$ would both have
color $c$, which is impossible. For the displayed word the internal
edge colors on $01,12,23,30$ are $d,e,c,e$, where $e$ is the third
color. Only smoothing $0$ joins equal external colors. Map to this
smoothing; its inverse reinstates the forced internal colors. For
each color pair, the local oriented curves are isotopic to the
smoothed curves relative to their cut ports. The possibly longer
through-curve contracts across the square after the absent-color
edges are deleted. No local circle occurs. All three pair turns
and the selected pairing are therefore preserved.

Now suppose the four external colors equal $c$. Let $a$ be the
color on $01$ and $23$, and $b$ that on $12$ and $30$. Put
$\rho=\operatorname{sgn}(b-a)$. In a symmetric drawing with the same
cut-port tangent germs, the internal $a,b$ circle has turn $\rho$,
and the other pairs contribute $\tfrac12\operatorname{sgn}(a-c)$
and $-\tfrac12\operatorname{sgn}(b-c)$: each is a pair of oriented
caps, and their combined turn is $\pi$ with the indicated sign.
The smoothing degrees are
\[
 d_0=\tfrac12\bigl(\operatorname{sgn}(a-c)+\operatorname{sgn}(b-c)\bigr),
 \qquad d_1=-d_0.
\]
Thus
\begin{align}
 d_{\square}-d_0&=\rho-\operatorname{sgn}(b-c),\label{part3:eq:square-degree-0}\\
 d_{\square}-d_1&=\rho+\operatorname{sgn}(a-c).\label{part3:eq:square-degree-1}
\end{align}
These differences hold for every drawing with the same tangent germs,
since they compare total turns of curves agreeing outside the disk.
Reflection or reversal of all orientations negates every degree in
these formulas.

For completeness, the six cases are
\[
\begin{array}{ccc|rr|cc}
 c&a&b&d_{\square}-d_0&d_{\square}-d_1
   &S=\{0,1\}&S=\{1,2\}\\\hline
 0&1&2& 0& 2&0&0\\
 0&2&1&-2& 0&1&1\\
 1&0&2& 0& 0&0&1\\
 1&2&0& 0& 0&1&0\\
 2&0&1& 2& 0&1&1\\
 2&1&0& 0&-2&0&0
\end{array}
\]
The last two columns give the chosen smoothing.

If $c=0$ or $c=2$, choose the smoothing running along the internal
edges of color $1$. Equations \eqref{part3:eq:square-degree-0}--
\eqref{part3:eq:square-degree-1} give degree difference zero. If $c=1$,
both differences are zero; choose the smoothing running along the
other member of $S$. When $c\in S$ is extremal, the other member
of $S$ is $1$, so this rule retains its cut-port connections.
When $c\notin S$, there are no $S$-colored cut ports.
The two alternating internal colorings go to different smoothings.
Hence the chosen smoothing and reduced coloring uniquely recover
the original coloring. This proves the square bijection.

For gluing, the difference of total turns depends only on the local
segments and their tangent germs, because turns add on concatenation.
This remains true when exterior arcs join local paths into circles.
The selected pairing is preserved after gluing because the same
cut-port matching is composed with the same exterior matching.
Thus the three constructions have the asserted global properties.
\end{proof}

For unfiltered colorings use the maps with $S=\{0,1\}$ and disregard
the pairing. In a product $PQ$, the colors belonging to $Q$ are
$\{1,2\}$; in $QP$ they are $\{0,1\}$. These are its selected pairs.

For every $G,D$ fix a single uncolored reduction tree $R_{G,D}$ of
$Z_G(D)$. At a reducible web choose the first available local circle,
digon, or square in a deterministic order inherited from the physical
edge order and preceding uncolored steps. The choice reads only the
uncolored web and its inherited order, independently of colors and
digon or circle degree labels. Retain both square children and all
digon and circle labels. A square removes four internal vertices;
a digon removes two. A circle removal leaves that number unchanged
and decreases the number of vertex-free circles. The lexicographic
pair of these two nonnegative integers therefore decreases on every
branch, proving finiteness. Leaves have no circle, digon, or square.
The boundary claws persist: a double claw has at most one internal
incident edge, so its vertex lies on no internal digon or square;
a determinant claw is an isolated three-leaf component.

Let $H_{R_{G,D}}(D,W)$ be the histories ending at a terminal $W$.
A history records the uncolored branch and all digon and circle
labels; its degree is their sum. Iterating
Lemma~\ref{part3:lem:local-web-maps} gives, for every boundary word $w$,
selected adjacent pair $S$, and pairing $\pi$,
\begin{equation}\label{part3:eq:colored-reduction}
 \mathcal C^S_{w,\pi}(Z_G(D))
 \simeq\bigsqcup_W H_{R_{G,D}}(D,W)\times\mathcal C^S_{w,\pi}(W).
\end{equation}
Here $\mathcal C^S_{w,\pi}$ denotes proper colorings with boundary
word $w$ and selected pairing $\pi$. The right-hand degree is the
history degree plus the terminal coloring degree. Its inverse applies
the recorded local inverses in reverse order. The history set is
determined by the uncolored tree, independently of $w,S,\pi$.

\subsection{The terminal webs and cubic states}

Every connected component of a reduction leaf meets the boundary.
To prove this, choose a component $H$ without boundary leaves such
that none of its bounded faces contains another component. Such a
choice exists by finite nesting. A component meeting the boundary
cannot lie in a bounded face of $H$, since its path to a boundary leaf
would have to cross $H$. A vertex-free circle is reducible. Otherwise
$H$ is a finite connected cubic bipartite plane multigraph. It has no
bridge: deleting a bridge would leave a component with $b$ black and
$w$ white vertices whose degree sums give $3(b-w)=1$ or $-1$. It has
no cut vertex either, since at a cubic cut vertex one component would
attach by a single incident edge, making that edge a bridge. Its face
boundaries are therefore cycles, allowing length two for parallel edges.
Write $v,e$ for its numbers of vertices and edges. Then $2e=3v$, and
Euler's formula gives $e-v+1=v/2+1$ bounded faces. If every bounded
face had length at least six, their total boundary length would be at
least $3v+6$, whereas the sum over all faces is $2e=3v$. Thus a bounded
face is a digon or square. Its disk is empty of other components by
the choice of $H$, so it admits a reduction. This contradicts its being
a leaf.

The nonelliptic webs with nine source leaves are indexed by standard
tableaux of shape $(3,3,3)$ \cite[Theorem~4.9]{part3:Tymoczko}. To specify
the finite tables, take all words $t_1\cdots t_9$ on $\{0,1,2\}$
with three copies of each letter and with
\[
 \#\{j\leq k:t_j=0\}\geq\#\{j\leq k:t_j=1\}
 \geq\#\{j\leq k:t_j=2\}\qquad(1\leq k\leq9).
\]
Read them lexicographically. The positions of the three letters are
the three tableau rows. There are
\begin{equation}\label{part3:eq:forty-two}
 \frac{9!}{(5\cdot4\cdot3)(4\cdot3\cdot2)(3\cdot2\cdot1)}=42
\end{equation}
such tableaux. Write $W_0,\ldots,W_{41}$ for their webs.

Their construction is as follows. Scan the word from left to right,
pairing each letter $1$ with the nearest previously unpaired $0$,
and each $2$ with the nearest previously unpaired $1$; the two
matchings use separate lists. Place the ports at the integers
$1,\ldots,9$ on the real axis, and draw each matched pair as the upper
semicircle with that pair as diameter.
Direct a first-family arc from its $0$ to its $1$, and a second-family
arc from its $2$ to its $1$. At a common $1$ endpoint, move the
meeting point into the disk and attach its boundary leaf, giving
a trivalent sink. Resolve each crossing by joining its two incoming
strands at a sink and its two outgoing strands at a source, with
one edge directed from source to sink. Each family is separately
noncrossing, so this resolves all crossings. This is the tableau
construction in \cite{part3:Tymoczko}; it specifies the rotation system
and graph. The supplementary code reconstructs them by this rule.
In particular, $W_{41}$, with word $012012012$, consists of three
consecutive tripods. At every reduction leaf choose a boundary- and
cyclic-order-preserving isomorphism to its indexed representative,
using the first such isomorphism in the induced vertex order, and
record its inverse.

\begin{definition}\label{part3:def:states}
The primitive labels have ranks one, two, and three. Their states are:
\begin{enumerate}
 \item $P_I$: matchings with occupied boundary set $I$, of degree zero;
 \item $Q(a,b,c,d,e,f)$: rank-two covers with pairing
 \eqref{part3:eq:quadratic-pairing}, together with their oriented closed
 components, of degree the sum of the closed rotations;
 \item a cubic label $C$: a boundary multiset $\mu_C$ of size nine
 and a terminal $W_C$ specify
 \[
 \mathcal O_G(C;D)=H_{R_{G,D}}(D,W_C)
 \]
 when $m_b(D)$ is the multiplicity of $b$ in $\mu_C$, and the empty
 set otherwise. Its degree is the history degree.
\end{enumerate}

Appendix~\ref{part3:app:objects} lists the cubic labels and terminals used
in the patterns.
\end{definition}

These sets are finite. Every multiplicity in a rank-$r$ cover is at
most $r$, giving finitely many covers on $G$. On a fixed cover there
are finitely many coloring assignments and, by the decreasing measure
above, finitely many histories. An ordered product also has finitely
many assignments of its total cover to its labelled occurrences.

\begin{lemma}\label{part3:lem:primitive-bar}
Every primitive generating function $\mathcal Z_G(P_I)$,
$\mathcal Z_G(Q)$, and $\mathcal Z_G(C)$ is fixed by
\eqref{part3:eq:physical-bar} and has nonnegative Laurent coefficients.
\end{lemma}

\begin{proof}
A matching contributes one. By \eqref{part3:eq:quadratic-coefficient},
a nonzero quadratic coefficient is $(q+q^{-1})^c$. For a cubic,
fix the uncolored square choices. Summing over the independent
digon and circle labels gives a product of $q+q^{-1}$ and
$q^2+1+q^{-2}$. Sum these products over the branches ending at
$W_C$. Every factor and the resulting sum are nonnegative and
invariant under $q\mapsto q^{-1}$.
\end{proof}

\begin{proposition}\label{part3:prop:tree-independence}
For a fixed rank-three physical cover $D$ and a prescribed terminal $W$,
the polynomial
\[
 h_{D,W}(q)=\sum_{h\in H_R(D,W)}q^{\deg h}
\]
is independent of the complete uncolored reduction tree $R$ of $Z_G(D)$.
Consequently every cubic generating function $\mathcal Z_G(C)$ is
independent of this choice.
\end{proposition}

\begin{proof}
After boundary expansion, $Z_G(D)$ has nine distinct ordered source
leaves, including separate leaves for repeated physical labels. Work in
the $A_2$ spider over $\mathbb Q(q)$ with these boundary leaves, in the
positive normalization fixed above. Write $[Z]$ for the spider element
represented by a web $Z$. The nonelliptic webs $W_0,\ldots,W_{41}$ form
a basis \cite[Sections~4--6]{part3:Kuperberg}.
Every step of $R$ is a defining spider relation: a circle contributes
$q^2+1+q^{-2}$, a digon contributes $q+q^{-1}$, and each square branch
contributes one. Expanding from the root to all leaves therefore gives
\[
 [Z_G(D)]=\sum_{j=0}^{41}
   \left(\sum_{h\in H_R(D,W_j)}q^{\deg h}\right)[W_j].
\]
The tree is finite by the decreasing measure proved above. A second
tree gives an expansion of the same spider element in the same basis.
Linear independence makes each coefficient equal in $\mathbb Q(q)$.
Both coefficients lie in $\mathbb Z[q,q^{-1}]$, whose inclusion in
$\mathbb Q(q)$ is injective, so they are equal as Laurent polynomials.
Apply this equality separately to every physical cover in the definition
of $\mathcal Z_G(C)$.
\end{proof}

For $m\geq1$ define the quantum integer
\begin{equation}\label{part3:eq:quantum-integer}
 [m]_q=q^{m-1}+q^{m-3}+\cdots+q^{1-m}.
\end{equation}

\begin{proposition}\label{part3:prop:quantum-integers}
Let $E$ be a primitive label $P_I$, $Q$, or $C$, and let
$f_D(q)=[X^D]\mathcal Z_G(E)$ denote its coefficient at a fixed physical
cover $D$. There are finitely supported nonnegative integers $a_j$ such
that
\begin{equation}\label{part3:eq:quantum-integer-expansion}
 f_D(q)=\sum_{j\geq0}a_j[j+1]_q.
\end{equation}
If $f_D\ne0$, all indices with $a_j\ne0$ have one parity
$\epsilon\in\{0,1\}$. Its coefficients on $\epsilon+2\mathbb Z$ are
symmetric and weakly unimodal, increasing toward zero and decreasing
away from zero.
\end{proposition}

\begin{proof}
First, for positive integers $m,n$,
\begin{equation}\label{part3:eq:quantum-clebsch}
 [m]_q[n]_q
 =\sum_{i=0}^{\min(m,n)-1}[m+n-1-2i]_q.
\end{equation}
Assume $m\leq n$. Multiplication of the right-hand side by $q-q^{-1}$
gives
\begin{align*}
 \sum_{i=0}^{m-1}
  \bigl(q^{m+n-1-2i}-q^{-m-n+1+2i}\bigr)
 &=q^n[m]_q-q^{-n}[m]_q\\
 &=(q-q^{-1})[m]_q[n]_q.
\end{align*}
Cancellation in the Laurent polynomial ring proves the identity. Each
summand on its right has highest exponent congruent to $m+n-2$ modulo
two. Repeated multiplication therefore expresses a product of quantum
integers as a nonnegative sum of quantum integers of a single exponent
parity.

A coefficient of $P_I$ is zero or $[1]_q$. A nonzero coefficient of $Q$
is $[2]_q^c$, where $c$ is the number of its closed alternating
components. Equation~\eqref{part3:eq:quantum-clebsch} gives
\eqref{part3:eq:quantum-integer-expansion}, with parity $c$ modulo two.

For $C$, group histories ending at $W_C$ by their uncolored reduction
trace, forgetting only the digon and circle degree labels. The redex
choice does not read these labels. A trace with $a$ digon removals and
$b$ circle removals contributes exactly $[2]_q^a[3]_q^b$. Let $s$ be
its number of square removals and let $v(Z)$ count the internal
trivalent vertices of a web $Z$. A digon removes two such vertices,
a square removes four, and a vertex-free circle removes none. Hence
\[
 v(Z_G(D))-v(W_C)=2a+4s,
 \qquad
 a\equiv\frac{v(Z_G(D))-v(W_C)}2\pmod2.
\]
All traces have the same parity of $a$. Each product $[2]_q^a[3]_q^b$
has a nonnegative expansion by \eqref{part3:eq:quantum-clebsch}, with highest
exponents congruent to $a+2b\equiv a\pmod2$. Summing over the finitely
many traces proves the asserted expansion and common parity. The empty
sum gives the zero coefficient.

Finally, write $c_k=[q^k]f_D(q)$. Symmetry of the quantum integers gives
$c_{-k}=c_k$. For $k\geq0$ with $k\equiv\epsilon\pmod2$,
\[
 c_k=\sum_{\substack{j\geq k\\j\equiv\epsilon\ (2)}}a_j,
 \qquad c_k-c_{k+2}=a_k\geq0.
\]
This proves the stated unimodality on the parity lattice, including the
equal central coefficients at exponents $-1$ and $1$ when $\epsilon=1$.
\end{proof}

\subsection{Lifting terminal maps to a physical cover}

For a rank-three expression $E$ of form $PPP,PQ,QP$, or $C$, fix
its total boundary multiplicities. The value $\Delta(D)$ is determined
by these multiplicities and is independent of the choice of $D$.
Expand repeated physical boundary positions into adjacent leaves.
Write $\mu_b$ for the prescribed multiplicity at $b$ and $B_b$ for its
block of $\mu_b$ consecutive leaves. For $PPP$, the factor occurrences
give colors $0,1,2$. For $PQ$ or $QP$, the ordered matching description
of $Q$ gives the two consecutive colors. List the occupied colors
in increasing order at each physical boundary point to obtain the
boundary word.

The required claws in a terminal $W$ mean the following. If $\mu_b=2$,
the two leaves in $B_b$ have a common white neighbor; its third edge
may end at an internal vertex or another boundary leaf. If $\mu_b=3$,
the three leaves in $B_b$ have a common white neighbor, which by
trivalence makes them an isolated tripod. There is no additional
condition when $\mu_b\leq1$. These conditions persist along every
reduction history, since a claw vertex has at most one internal
incident edge and lies on no internal digon or square.

For a selected color pair, collapse the endpoint pairing by deleting
the short claw arc whenever both selected colors occur in one block
$B_b$, and then relabel each remaining leaf of $B_b$ by $b$. The
deleted arc corresponds to the boundary edge shared by the two
physical matchings. For $PQ$ and $QP$, each block contains at most
one $Q$-colored leaf because the six boundary labels of $Q$ are
distinct. Thus its prescribed pairing on the expanded ports is
obtained by lifting each physical endpoint to its unique $Q$-colored
leaf. Impose this lifted pairing on the adjacent color pair of $Q$.

Define $T_E(W)$ as follows. For $PPP$, it is the proper colorings
with that boundary word and the required claws, of degree
\begin{equation}\label{part3:eq:PPP-terminal-degree}
 d(W,c)+\Delta(D).
\end{equation}
For $PQ$ and $QP$, take proper colorings with that boundary word
and the required claws, retain those satisfying the prescribed
pairing of the $Q$ colors, and assign degree
\begin{equation}\label{part3:eq:PQ-terminal-degree}
 d(W,c)+\Delta(D)-\tau_Q.
\end{equation}
Here $\tau_Q$ is \eqref{part3:eq:tau} for the chosen ordered matching
description of $Q$, after naming its consecutive colors $0,1$.
For $C$, let $T_C(W_C)$ be a degree-zero singleton and let
$T_C(W)$ be empty for $W\ne W_C$.

\begin{lemma}\label{part3:lem:terminal_lift}
For every physical rank-three cover $D$ with the prescribed total
boundary multiplicities there is a graded bijection
\begin{equation}\label{part3:eq:terminal-lift}
 \beta_{E,D}:\mathcal O_G(E;D)
 \longrightarrow\bigsqcup_{i=0}^{41}
 H_{R_{G,D}}(D,W_i)\times T_E(W_i).
\end{equation}
All expressions of these forms with the same total boundary
multiplicities use the same history sets for $D$. Let $E$ and the
$F_j$ have these multiplicities. A family of graded terminal bijections
$\phi_i:T_E(W_i)\to\bigsqcup_j q^{a_j}T_{F_j}(W_i)$ therefore
induces the physical-cover-preserving bijection
\begin{equation}\label{part3:eq:physical-lift}
 \beta_{\bigsqcup_jq^{a_j}F_j,D}^{-1}
 \circ\left(\bigsqcup_i\operatorname{id}_{H_{R_{G,D}}(D,W_i)}
                          \times\phi_i\right)
 \circ\beta_{E,D}.
\end{equation}
\end{lemma}

\begin{proof}
For $PPP$, apply webification and then \eqref{part3:eq:colored-reduction}.
Every terminal with a nonempty history set has the required claws,
and the local maps fix the boundary word. Conversely, a coloring of
such a terminal lifts along the history to one with the original
claw condition.
Equation \eqref{part3:eq:webification-degree} adds exactly $\Delta(D)$
to the web degree to recover the physical ordered product degree.
This proves \eqref{part3:eq:PPP-terminal-degree} and the stated bijection.

For $PQ$, express the $Q$ cover as $M_1+M_2$ using its fixed boundary
word and circle orientations. Its intrinsic degree is
$\Omega(M_1,M_2)-\tau_Q$. Bilinearity gives
\[
 \Omega(M_0,M_1+M_2)+\Omega(M_1,M_2)-\tau_Q
 =\sum_{0\leq i<j\leq2}\Omega(M_i,M_j)-\tau_Q.
\]
Thus the same argument gives \eqref{part3:eq:PQ-terminal-degree}.
Lemma~\ref{part3:lem:local-web-maps} preserves its selected pair $\{1,2\}$
at every step. For $QP$, use the selected pair $\{0,1\}$.
The ordered matching description and its inverse retain all circle
orientations, so these are bijections of the specified objects.
For $C$, the formula is its definition. Every step in
\eqref{part3:eq:physical-lift} is an invertible graded map retaining the
history factor and original physical cover. Reversing its three
maps gives the required inverse.
For a cover with any other boundary multiplicities, the source and
all target state sets are empty, giving the unique empty map.
\end{proof}

The rank-two version fixes the same total boundary multiplicities
on the source and targets and uses the five noncrossing pairings of
six ordered ports. Expand a doubled physical boundary occurrence into
adjacent ports colored $0,1$ and pair them. The remaining pairs are
the cover's actual open paths. The two-color circles form the common
history factor, with a degree-$\pm1$ choice for each. A terminal
$PP$ token exists exactly when all pairs have different endpoint
colors and every common boundary occurrence gives its required
adjacent pair. Its degree is
\begin{equation}\label{part3:eq:rank-two-terminal-degree}
 \frac12\sum_{\{u,v\}\in\pi,\,u<v}(2w_u-1)+\Delta(D).
\end{equation}
Each artificial adjacent pair contributes $-\tfrac12$, canceled
by its contribution to $\Delta(D)$. Thus this is precisely the
physical open-path degree in \eqref{part3:eq:tau}. A $Q$ token is a
degree-zero singleton at its prescribed pairing and is empty at
the other four pairings. Recoloring the open paths gives these
rank-two maps and their inverses, retaining the circle histories.

\begin{lemma}\label{part3:lem:singleton}
Let the source and target expressions have the same rank and total
boundary multiplicities. Suppose that for each of the five rank-two terminals, or each of
the forty-two rank-three terminals, the source token set and the
disjoint union of shifted target token sets are both empty or both
singletons of the same degree. There is then an explicit graded
bijection of the corresponding objects on every $G$, for each
physical cover. Retain the history, replace the unique source
token by the unique target token, and apply the inverse target
reduction.
\end{lemma}

\begin{proof}
The hypothesis gives a unique terminal map wherever the source
is nonempty, and also a unique inverse. Apply
Lemma~\ref{part3:lem:terminal_lift} in rank three and the preceding
rank-two construction otherwise. All states remain attached to
the original physical cover, and the history determines each
reversed local operation.
\end{proof}

Switching colors on all open paths, while retaining the circle
orientations, maps $P_IP_J$ to $P_JP_I$. If
$J\setminus I=J^-\sqcup J^+$ with
$J^-<I\setminus J<J^+$, the source open degree is
$\tfrac12(|J^-|-|J^+|)$ for every admissible pairing. Its sign
is reversed in the target, giving
\begin{equation}\label{part3:eq:separated-commutor}
 P_IP_J\simeq q^{|J^-|-|J^+|}P_JP_I.
\end{equation}
The argument uses only open endpoints and includes common boundary
occurrences and arbitrary internal circles.

\section{Finite cancellation and ordered exchanges}
\label{part3:sec:assembly}

We use the shifted-bijection and ordered-product conventions of
Section~\ref{part3:sec:covers}.
All the arguments in this section are applied separately to a fixed
physical cover $D$. The relevant sets are finite by the definitions of the
matching, path, and reduction-history states.

\subsection{Cancellation of a common part}

The following form of finite cancellation is the involution principle
of Garsia and Milne~\cite{part3:GarsiaMilne}, with the physical cover and the
degree retained at every step.

\begin{lemma}\label{part3:lem:complement}
Suppose that $\mathcal A,\mathcal B,\mathcal C,\mathcal Z$ carry explicit
graded bijections
\begin{equation}\label{part3:eq:complement_input}
 \mathcal A\simeq q^a\mathcal B\sqcup q^b\mathcal C,
 \qquad
 \mathcal Z\mathcal A\simeq q^\lambda\mathcal A\mathcal Z,
 \qquad
 \mathcal Z\mathcal B\simeq q^\lambda\mathcal B\mathcal Z.
\end{equation}
If these maps preserve the physical cover, then they determine an explicit
graded bijection
\[
 \mathcal Z\mathcal C\simeq q^\lambda\mathcal C\mathcal Z
\]
preserving that cover. Its inverse uses the inverses of the three given
maps.
\end{lemma}

\begin{proof}
Tensoring the first map in \eqref{part3:eq:complement_input} on the left and on
the right, and applying the indicated degree shifts, gives
\[
 q^{-b}\mathcal Z\mathcal A
 \simeq q^{a-b}\mathcal Z\mathcal B\sqcup\mathcal Z\mathcal C,
 \qquad
 q^{\lambda-b}\mathcal A\mathcal Z
 \simeq q^{\lambda+a-b}\mathcal B\mathcal Z
             \sqcup q^\lambda\mathcal C\mathcal Z.
\]
These are bijections of graded sets: the spectator terms in the product
degree agree because the local map preserves the total cover of its
active block. The second map of \eqref{part3:eq:complement_input} identifies the
two large sets on the left. The third identifies their displayed
$\mathcal B$ parts.

Here is the resulting map. Start at a state of
$\mathcal Z\mathcal C$, enter the first large set, and cross to the
second large set by the $\mathcal A$ commutation map. If the image belongs
to $q^\lambda\mathcal C\mathcal Z$, stop. Otherwise it belongs to the
$\mathcal B$ part; return to the first large set by the inverse
$\mathcal B$ commutation map and repeat.

For termination, make a bipartite multigraph whose vertices are the two
large sets. Put one edge for the large-set bijection and another for the
common-part bijection. A vertex in either $\mathcal C$ part has degree
one; every other vertex has degree two. The component containing the
initial vertex is a finite path. Indeed, a path from a degree-one vertex
could enter a cycle only at a vertex of degree at least three. The path
alternates between the two edge types, starts and ends with a large-set
edge, and therefore ends in the other $\mathcal C$ part. Reversing the
path gives the inverse. Every edge preserves both the cover and the
shifted degree, which proves the assertion.
\end{proof}

We use this lemma to construct commutation maps of higher-rank objects.
The rank of an atomic object is its Pl\"ucker degree: $1$ for $P$, $2$
for $Q$, and $3$ for $C$. Suppose that $X$ has a presentation
\begin{equation}\label{part3:eq:friendly_presentation}
 A_1\cdots A_s\simeq q^a B_1\cdots B_t\sqcup q^bX.
\end{equation}
For an object $Z$, assume that all the maps
$ZA_i\simeq q^{\lambda(Z,A_i)}A_iZ$ and
$ZB_j\simeq q^{\lambda(Z,B_j)}B_jZ$ have already been constructed, and
that
\begin{equation}\label{part3:eq:friendly_weight}
 \sum_{i=1}^s\lambda(Z,A_i)
       =\sum_{j=1}^t\lambda(Z,B_j)=\lambda.
\end{equation}
Moving $Z$ through the factors one at a time supplies the second and
third maps in \eqref{part3:eq:complement_input}. Lemma~\ref{part3:lem:complement}
then supplies $ZX\simeq q^\lambda XZ$.

The presentations used below have
\[
 \operatorname{rank}Z+\operatorname{rank}A_i,
 \quad \operatorname{rank}Z+\operatorname{rank}B_j
 <\operatorname{rank}Z+\operatorname{rank}X.
\]
Consequently this construction is an induction on the rank of the
two-factor product. A presentation satisfying these conditions will be
called \emph{friendly to $Z$}. This terminology records both the
available factorwise commutation maps and the equality
\eqref{part3:eq:friendly_weight}.

\subsection{Ordered words and occurrences}

A word is a finite ordered list of atomic factors. Its rank is the sum
of their ranks, and its boundary content is the sum of their boundary
multiplicity vectors. Repeated factors have separate occurrence labels.
A commutation map on two adjacent factors acts on their states and
leaves the prefix and suffix fixed. The spectator lemma
\ref{part3:lem:spectators} shows that its degree shift is the same in this
larger word.

For later use we describe a definite transport between two words having
the same factor multiset. Match the first occurrence of each factor in
the first word to its first occurrence in the second, the second to the
second, and so forth. This gives a permutation $\pi$ of the occurrence
positions. Put the desired first occurrence into place by adjacent
interchanges, then the desired second occurrence, and continue. Each
interchange removes one inversion of $\pi$, so each inverted pair
crosses exactly once. If all these pairs have available commutation
maps, this procedure gives a bijection. Its shift is
\begin{equation}\label{part3:eq:occurrence_shift}
 s=\sum_{i<j,\ \pi(i)>\pi(j)}\lambda(X_i,X_j).
\end{equation}
The inverse performs the recorded interchanges in reverse order with
their inverse maps. In particular, an occurrence transport is specified
by actual commutation maps as well as by a permutation.

\subsection{The two involutions}

Let $T_0,T_1,T_2$ be three ordered words of the same rank and boundary
content. We give a finite set of data that constructs an exchange
between their state sets. Write $\mathcal T_e=\mathcal O_G(T_e;D)$.
For each $e\in\{0,1,2\}$ choose a proved local bijection, with fixed
prefix and suffix, normalized in the form
\begin{equation}\label{part3:eq:I_presentation}
 q^{w_I(e,P)}\mathcal P_e
 \simeq q^{w_I(e,N)}\mathcal N_e\sqcup\mathcal T_e.
\end{equation}
The symbols $\mathcal P_e,\mathcal N_e$ denote state sets of the full
words occurring in this presentation, including its spectators.
An empty $\mathcal N_e$ contributes no tag and no term.

The nonempty tagged sets have the signs
\begin{center}
\begin{tabular}{c*{6}{c}}
\toprule
tag&$(0,P)$&$(0,N)$&$(1,P)$&$(1,N)$&$(2,P)$&$(2,N)$\\
\midrule
sign&$+$&$-$&$-$&$+$&$-$&$+$\\
\bottomrule
\end{tabular}
\end{center}

Denote this sign by $\sigma(t)$. Each live tag has an $I$ word from
\eqref{part3:eq:I_presentation}. Partition the live tags into groups $H_j$,
each of size two or three. A group has a proved graded bijection
\begin{equation}\label{part3:eq:J_gate}
 \bigsqcup_{t\in H_j,\ \sigma(t)=+1}
     q^{w_J(t)}\mathcal S_{J,t}
 \simeq
 \bigsqcup_{t\in H_j,\ \sigma(t)=-1}
     q^{w_J(t)}\mathcal S_{J,t}.
\end{equation}
Here $\mathcal S_{J,t}$ has a specified ordered word, formed from a
consecutive active block and a fixed prefix and suffix. One side has
one tag and the other has one or two. For each tag $t=(e,P)$ or
$(e,N)$, specify an occurrence transport from its $I$ word to its
$J$ word,
\begin{equation}\label{part3:eq:tag_transport}
 \mathcal S_{I,t}\simeq q^{s_t}\mathcal S_{J,t}.
\end{equation}
Each live tag must occur exactly once in the $I$ presentations, exactly
once in the groups $H_j$, and exactly once in
\eqref{part3:eq:tag_transport}.

The degree condition is the following system for numbers $u_e,v_j$:
\begin{equation}\label{part3:eq:assembly_potentials}
 u_e+w_I(t)+s_t=v_j+w_J(t),\qquad t\in H_j.
\end{equation}
We normalize $u_0=0$. In the finite data all degrees are stored after
multiplication by two, so this is a system of integer differences.
It can be checked by fixing one node value in each connected component,
propagating the differences along the incidence graph, and checking every
edge when both endpoints have been reached. The value obtained on a previously reached node
must agree with its earlier value. This last check is precisely the
vanishing of the sum of the differences around every cycle.

\begin{theorem}\label{part3:thm:assembly}
Suppose the data \eqref{part3:eq:I_presentation}--\eqref{part3:eq:tag_transport}
are physical-cover-preserving bijections, every live tag occurs in the
three specified places exactly once, and
\eqref{part3:eq:assembly_potentials} holds. Then they determine a
physical-cover-preserving graded bijection
\begin{equation}\label{part3:eq:assembled_exchange}
 \mathcal T_0\simeq q^{u_1}\mathcal T_1
                         \sqcup q^{u_2}\mathcal T_2.
\end{equation}
The map and its inverse are finite compositions of the supplied maps
and their inverses, with the next composition chosen by the branch
containing the current state.
\end{theorem}

\begin{proof}
Use the $I$ words as the canonical representatives of tagged states,
and give a state with tag $t=(e,P)$ or $(e,N)$ the degree
\[
 \deg_I(x,t)=\deg(x)+u_e+w_I(t).
\]
Define $I$ using \eqref{part3:eq:I_presentation}. On the $N$ branch apply its
inverse and move to the $P$ branch. On the $P$ branch apply the forward
map; if the result lies in $N$, move to that branch, and if it lies in
$T_e$, fix the original tagged state. Thus $I^2=1$. Every nonfixed
$I$ step reverses the sign and preserves degree and cover. Its fixed
points are identified by \eqref{part3:eq:I_presentation} with
$q^{u_e}\mathcal T_e$, with signs $+,-,-$ for $e=0,1,2$.

To define $J$, first use the transport \eqref{part3:eq:tag_transport}, then
the map \eqref{part3:eq:J_gate} in the appropriate direction, and finally
use the inverse transport for the resulting tag. These three maps are
defined on every tagged state because the $H_j$ partition the live
tags. Equation~\eqref{part3:eq:assembly_potentials} identifies the degree at
the transported $I$ state with the degree in the $J$ group shifted by
$v_j$. Consequently $J$ preserves degree and cover. It reverses sign
and has no fixed point. Applying the same construction in reverse gives
$J^2=1$.

Join each tagged state to its $J$ image and join each nonfixed $I$
state to its $I$ image. Edges are retained with their type, so parallel
$I$ and $J$ edges are allowed. An $I$ fixed point has degree one and
all other vertices have degree two. The graph is finite. To see the
finiteness directly, each subcover on a physical edge lies between
$0$ and $D(e)$, every word has finitely many factor occurrences, and
each fixed reduction tree has finitely many branches. There are only
finitely many tags.

Start at the fixed point corresponding to an input in $\mathcal T_0$.
Follow $J,I,J,I,\ldots$ until reaching another $I$ fixed point.
The finite-path argument from Lemma~\ref{part3:lem:complement} proves termination.
The path begins and ends with a $J$ edge and therefore has odd length.
Every edge reverses sign, so its other endpoint has negative sign and
corresponds to $\mathcal T_1$ or $\mathcal T_2$. Conversely, every
negative fixed point lies on such a path, whose other endpoint has
positive sign and therefore belongs to $\mathcal T_0$. Reading this
path backwards proves bijectivity. Its degree and cover are constant,
giving \eqref{part3:eq:assembled_exchange}.
\end{proof}

In the application, a local map in an $I$ or $J$ node has an active rank
strictly smaller than the rank of the exchange being constructed.
The active block has a specified prefix and suffix, whose states
are retained. Rank-two and rank-three maps are supplied by
Lemma~\ref{part3:lem:singleton}. A map of larger active rank is an already
proved relation, transported by specified commutation maps. Induction
on the rank of the outer relation therefore constructs every map used in
Theorem~\ref{part3:thm:assembly}. The alternating-path algorithm changes only
the current tagged state; its previously traversed path is used to prove
termination and is not part of an object state.

\section{The finite patterns}
\label{part3:sec:finite}

The two finite catalogues are the $E_8$ pattern on eight physical boundary labels and
the $D_8$ pattern on ten labels. Their objects are specified in
Appendix~\ref{part3:app:objects} and Section~\ref{part3:sec:dn}. The complete
finite data and their verification programs accompany the article.
This section states the finite assertions, describes the exact
verification, and explains how the assertions give bijections on an
arbitrary graph.

\begin{samepage}
\begin{theorem}\label{part3:thm:finite}
For the specified $E_8$ and $D_8$ patterns the following statements hold.
\begin{enumerate}
\item Every pair of objects that occurs together in a seed, including
      the frozen objects, has a physical-cover-preserving commutation
      bijection with constant integral exponent $\lambda(X,Y)$.
\item Every exchange has a physical-cover-preserving graded bijection
      in each of the two actual source orders. The target has its two
      exchange monomials with specified factor orders and degree shifts.
\item The full extended-matrix mutation closure contains respectively
      $25\,080$ and $9\,438$ clusters, represented by canonically ordered seeds, $128$ and $64$ mutable objects, and
      $3\,120$ and $840$ distinct exchanges. All frozen rows are retained.
\end{enumerate}

The maps in the first two assertions are compositions of the local
maps of Section~\ref{part3:sec:webs}, finite cancellation, compatible adjacent
interchanges, and order-preserving boundary insertion. They are defined
for every finite graph $G$ and every physical cover $D$ admitted in
Section~\ref{part3:sec:covers}.
\end{theorem}
\end{samepage}

\subsection{Exact terminal evaluation}

Let $F$ be an ordered word of rank $r\in\{2,3\}$. Denote by
$T_F(W)$ its terminal token set from Lemma~\ref{part3:lem:terminal_lift},
including its terminal degree, and put
\begin{equation}\label{part3:eq:terminal_vector}
 V_F(W;v)=\sum_{t\in T_F(W)}v^{2\deg t},\qquad v=q^{1/2}.
\end{equation}
There are five indices $W$ in rank two and $42$ in rank three. An
integer-indexed Laurent coefficient dictionary stores each component
of \eqref{part3:eq:terminal_vector}. Thus every addition, comparison, and
degree shift is an exact integer operation.

Here are the construction and verification of this evaluator.
The five rank-two indices are obtained by enumerating all pairings of
$\{1,\ldots,6\}$ and removing a pairing if it contains pairs
$a<c<b<d$ or $c<a<d<b$. For rank three, enumerate the words of length
nine in $0,1,2$ having three occurrences of each symbol and satisfying
$n_0\geq n_1\geq n_2$ in every prefix, where $n_i$ counts the
occurrences of $i$ in that prefix. Their number is
$9!/8640=42$. The row word specifies the corresponding standard
tableau. Tymoczko's resolved $m$-diagram construction gives all the
nine-source nonelliptic webs~\cite[Theorem~4.9]{part3:Tymoczko}.
The evaluator reconstructs each of these graphs from its row word by
the construction in Section~\ref{part3:sec:webs}.

The rotation computation uses exact rational geometry. Place boundary
vertex $i$ at $(i,i^2)$, and solve, for every internal trivalent vertex,
\begin{equation}\label{part3:eq:terminal_embedding}
 3z_x-\sum_{y\sim x,\ y\text{ internal}}z_y
       =\sum_{b\sim x,\ b\text{ boundary}}(b,b^2).
\end{equation}
The graph reconstruction checks that each component meets the boundary.
The homogeneous version of \eqref{part3:eq:terminal_embedding} has only the
zero solution: a nonzero maximum or minimum of either coordinate
would propagate along adjacent vertices to a boundary value. The
coefficient matrix is integral, so Gaussian elimination produces
rational coordinates.

All pairs of nonincident edges are checked for intersection by exact
determinants and interval tests; adjacent edges are checked for overlap.
The coordinates of distinct vertices are distinct. The cyclic order
at each internal vertex is compared with the order supplied by the
resolved semicircle diagram. For this comparison, two semicircles
with endpoints $a<b$ and $c<d$ cross at horizontal coordinate
\[
 x=\frac{ab-cd}{a+b-c-d}.
\]
The signs of the determinants of their tangent rays determine their
cyclic order by rational arithmetic. Thus the straight-line drawing
has the prescribed oriented planar embedding. A closed directed
two-color component is a Jordan polygon. The sign of
\[
 \sum_{j}\det(z_{x_j},z_{x_{j+1}})
\]
gives its orientation and hence its rotation contribution $+1$ or
$-1$. The open components contribute $-1/2$ from left to right and
$+1/2$ in the opposite direction, as proved in
Lemma~\ref{part3:lem:rotation}.

To enumerate proper colorings, choose an uncolored edge, try each
color absent from its incident vertices, and recurse. This partitions
the possible completions according to the color of that edge and
therefore enumerates every proper coloring exactly once. Choosing the
edge with the fewest currently available colors only changes the
order of enumeration. There are $12\,816$ colorings of the $42$ webs.
The computed distribution of twice the total rotation is
\begin{center}
\begin{tabular}{c*{10}{r}}
\toprule
$2d$&$-9$&$-7$&$-5$&$-3$&$-1$&$1$&$3$&$5$&$7$&$9$\\
\midrule
number&42&300&1008&2094&2964&2964&2094&1008&300&42\\
\bottomrule
\end{tabular}
\end{center}

For each coloring the evaluator also records its boundary word and
the three two-color open pairings.

For a word $F$, expand its atomic factors into ordered color blocks.
A $P$ factor contributes its one color and boundary triple. A $Q$
factor contributes its two prescribed triples and its prescribed
pairing on those adjacent colors. Sort the occurrences of each
physical boundary label by color, giving the expanded boundary word
and its adjacent claw groups. A rank-three coloring is admitted
precisely when its boundary word agrees, its required two-color
pairing agrees, and all expanded ports in each claw group meet the
same internal neighbor. Its physical doubled degree is
\begin{equation}\label{part3:eq:evaluator_degree}
 2d_W+\sum_b\binom{m_b}{2}-\sum_{Q\text{ factors}}2\tau_Q.
\end{equation}
This is the formula of Lemma~\ref{part3:lem:terminal_lift}.
For rank two, a pairing is admitted when every pair has opposite
colors and each doubled physical boundary label is paired to itself
through its two expanded ports. Its doubled rotation is
$\sum_{a<b,\ (a,b)\in W}(2w_a-1)$, to which the same claw and $Q$
normalization terms are added. A single $Q$ or $C$ factor contributes
the degree-zero singleton at its specified terminal and the empty set
at every other terminal.

The atomic labels are checked against their determinant expressions.
For a quadratic label $(a,b,c,d,e,f)$ the classical expression is
\[
 P_{abd}P_{cef}-P_{abc}P_{def}.
\]
Its five terminal values give the delta function at the pairing
$(a,f),(b,c),(d,e)$. For column vectors $a,b,d,e$, write
$[a,d,e]=\det(a,d,e)$ and let $\times$ denote the ordinary cross product.
For a cubic label, expansion uses
\[
 (a\times b)\times(d\times e)
        =[a,d,e]b-[b,d,e]a,
\]
followed by expansion of the outer determinant. Its values on the
admissible nine-port terminals give the specified delta function.
For the ordered quantum formulas of Grabowski and
Launois~\cite[Table~2]{part3:GL}, the substitution $q_{\mathrm{GL}}=q^{-1}$
gives $q^{-1/2}$ times that delta function when evaluated with the web
coloring degree before the claw correction. Each formula has exactly
one doubled boundary label. Its claw correction is $q^{1/2}$, so
\eqref{part3:eq:evaluator_degree} identifies it with the degree-zero $C$
terminal. The complete ordered formulas and their targets are given in
Appendix~\ref{part3:app:objects}.

\subsection{The finite local assertions}

For each rank-two or rank-three map in the data, let $F_i$ be its
nonempty endpoint words, $\epsilon_i\in\{1,-1\}$ their signs, and
$a_i$ their doubled degree shifts. The evaluator checks, separately
at each terminal $W$,
\begin{equation}\label{part3:eq:finite_gate_check}
 \sum_{\epsilon_i=1}v^{a_i}V_{F_i}(W;v)
       =\sum_{\epsilon_i=-1}v^{a_i}V_{F_i}(W;v),
 \qquad
 \sum_{\epsilon_i=1}|T_{F_i}(W)|\leq1,
 \quad
 \sum_{\epsilon_i=-1}|T_{F_i}(W)|\leq1.
\end{equation}
At every nonempty terminal the two sides are therefore singletons
with equal shifted degree. Mapping one token to the other, retaining
the common reduction history, and applying the inverse terminal
reduction is the map of Lemma~\ref{part3:lem:singleton}. This construction
also proves its inverse and its validity on every original physical
cover.

The same computation supplies every commutation map of total rank at
most three: compare $V_{XY}$ with $V_{YX}$, require singleton fibers
on both sides, and require their degree difference to be the same at
every live terminal. This determines $2\lambda(X,Y)$. Higher-rank
pairs are processed in increasing total rank. The evaluator obtains
the presentations \eqref{part3:eq:friendly_presentation} by scanning the
rank-two and rank-three exchanges for a single atomic $Q$ or $C$
term. For each higher pair it checks a friendly presentation, every
lower-rank dependency, and \eqref{part3:eq:friendly_weight}. This gives all
higher commutation maps by Lemma~\ref{part3:lem:complement}.
The finite counts are
\begin{center}
\begin{tabular}{lrr}
\toprule
 & $E_8$ & $D_8$\\
\midrule
rank at most three commutation records&2480&1721\\
homogeneous atomic presentations&296&70\\
higher-rank commutation pairs&988&316\\
friendly choices checked&4080&968\\
\bottomrule
\end{tabular}
\end{center}

The first row includes the $8$, respectively $14$, frozen self-pairs;
the other self-pairs use the identity map. All computed commutation
exponents are integral. Each friendly dependency lowers the total
rank by at least one.

\subsection{Checking an ordered assembly}

Each assembly record specifies its three actual endpoint words, the
active block and the ordered prefix and suffix of each $I$ and $J$
node, the local degree shifts, the live tags, the adjacent-interchange
sequence for every tag, and the node potentials. These data determine
the maps in Theorem~\ref{part3:thm:assembly}. The verification is the
following finite procedure.
\begin{enumerate}
\item Recompute every word's rank and its full boundary multiplicity
      vector. Check that the three endpoints have equal values and
      agree, in their respective roles, with the stated exchange or
      auxiliary relation. Retain the actual source word and the
      actual orders of both target words.
\item For each node, check the literal decomposition
      \emph{prefix--active word--suffix} for every branch. The same
      prefix and suffix occur on all its branches. Check that the
      declared spectators are exactly these factor occurrences and
      that the active rank is strictly smaller than the outer rank.
\item Reconstruct the live $I$ tags from the actual nonempty branches.
      Check that the $J$ groups partition this set and that there is
      exactly one transport record for each tag. Each transport has
      the actual $I$ owner and its unique $J$ owner as endpoints.
\item Check every rank-two and rank-three active map by
      \eqref{part3:eq:finite_gate_check}. For a higher active rank, identify
      an already checked relation of that rank. Match its signed
      endpoints, allowing reversal of all signs, and transport each
      ordered word by \eqref{part3:eq:occurrence_shift}. The three degree
      differences must be one common constant. A two-term higher map
      is checked directly as an occurrence transport.
\item Replay every listed adjacent interchange. Its position must be
      valid, its two factors must be the actual adjacent occurrences,
      and their commutation map must be available. The final word
      must be the stated $J$ word. Sum the recomputed shifts and check
      \eqref{part3:eq:assembly_potentials} for that tag.
\item Starting with $u_0=0$, reconstruct the potentials by propagation
      along the actual transport incidence graph. Check consistency
      on every edge, that every node is reached, and that the three
      endpoint shifts are the reconstructed $u_0,u_1,u_2$.
\end{enumerate}

An empty negative branch in \eqref{part3:eq:I_presentation} is checked by
the same local equation. Such a record has five live tags. In the
$E_8$ data there are $1020$ five-tag records and $1518$ six-tag
records; the $126$ additional $D_8$ records have six tags.

Records are processed by increasing outer rank. Thus every higher
dependency in step~4 is already an actual bijection, and
Theorem~\ref{part3:thm:assembly} proves the next one. The result is
\begin{center}
\begin{tabular}{lrr}
\toprule
 &$E_8$&$D_8$\\
\midrule
ordered rank-two/rank-three exchanges&3712&1178\\
ordered $I/J$ records&2538&126\\
ordered insertions from $E_8$&0&376\\
transport records&14208&756\\
listed compatible adjacent interchanges&26974&1385\\
higher active relation dependencies&192&104\\
\bottomrule
\end{tabular}
\end{center}

The $2538$ records include six ordered auxiliary relations and four
additional proofs of already represented ordered exchanges. Coverage
is therefore checked from the actual endpoints: for each catalogue
exchange with source $XY$, there must be a proved record with source
word $XY$ and another with source word $YX$, in each case with the
same two target monomials. The resulting requirements are $6240$ for
$E_8$ and $1680$ for $D_8$.

For the $D_8$ insertions, the record specifies a strictly increasing
list of occupied physical labels. Compression to that list preserves
the full multiplicity vector of every factor. A $Q$ factor is checked
by its actual three open pairs, and a $C$ factor by its repeated
boundary positions and its target $W$. The transformed three ordered
words and their shifts must coincide with an already checked $E_8$
record. Lemma~\ref{part3:lem:insertion} then identifies the physical objects
and transports the bijection. The $840$ unoriented $D_8$ exchanges
consist of $589$ direct low-rank exchanges, $188$ insertions, and $63$
assemblies.

\subsection{Full mutation closure}

It remains to relate these finite lists to all mutations of the
specified initial patterns. This check retains the entire extended
matrix. Let $m$ be the number of all initial variables and $r=8$ the
number of mutable variables. Thus $m=16$ for $E_8$ and $m=22$ for
$D_8$. A state in the traversal consists of an ordered mutable tuple,
the fixed ordered frozen tuple, its $m\times r$ exchange matrix, and
its $m\times m$ commutation matrix. The initial labels and exchange
matrix are reconstructed from the full rectangle of
Section~\ref{part3:sec:seed}.

For a current matrix $B=(b_{ik})$, the two column monomials in
direction $k$ are
\begin{equation}\label{part3:eq:column_monomials}
 \prod_{i=1}^m X_i^{[b_{ik}]_+},
 \qquad
 \prod_{i=1}^m X_i^{[-b_{ik}]_+},
 \qquad [a]_+=\max(a,0),
\end{equation}
viewed here as factor multisets. The old variable and this unordered
pair of full multisets must select exactly one verified exchange and
one replacement variable. Frozen indices and all multiplicities
participate in this comparison. The integer matrix is mutated by
\begin{equation}\label{part3:eq:matrix_mutation_check}
 b'_{ij}=\begin{cases}
 -b_{ij},&i=k\text{ or }j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+
            -[-b_{ik}]_+[-b_{kj}]_+,&\text{otherwise}.
 \end{cases}
\end{equation}
At each seed, the independently constructed commutation table gives
$\Lambda_{ij}=\lambda(X_i,X_j)$. Every entry of
$B^T\Lambda=2(I_r\mid0)$ is checked. On mutation, every entry of the
congruence formula for $\Lambda$ is compared with the table at the
replacement tuple.

The serialized programs use the opposite matrix convention, namely
$-B$. Reversing all columns interchanges the two monomials in
\eqref{part3:eq:column_monomials}, and
$\mu_k(-B)=-\mu_k(B)$ follows term by term from
\eqref{part3:eq:matrix_mutation_check}. Here the check is
$(-B)^T\Lambda=-2(I_r\mid0)$. The
congruence uses $E_{kk}=-1$ and $E_{ik}=[-b_{ik}]_+$ for $i\ne k$,
with all other columns those of the identity. This is one of the two
equivalent mutation choices. Their difference in the changed column
is the $k$th exchange column; compatibility makes its pairing with
every unchanged column zero. They therefore give the same new
skew form. The implementation computes the full matrix
$E^T\Lambda E$, including its diagonal and frozen block.

After each mutation, sort the mutable identifiers, reorder the
mutable rows and columns of $B$ and the corresponding rows and
columns of $\Lambda$, and retain the frozen order. On a repeated
tuple compare both matrices entry by entry with the first visit. A new tuple is put into
the queue. Process all eight mutation directions of every tuple
until the queue is empty. The variable identifiers themselves are
checked by expanding their determinant expressions in independent
$3\times N$ matrix entries over $\mathbb Z$: all $136$ objects in
$E_8$ and all $78$ objects in $D_8$ are nonzero and pairwise distinct.

The stored objects are canonically ordered representatives of clusters.
Simultaneous permutation of a tuple and its two matrices only relabels
its mutation directions. The based monomials are unchanged: for an
adjacent transposition and $\lambda=\lambda(X_i,X_j)$,
\[
q^{-ab\lambda/2}X_i^aX_j^b
 =q^{ab\lambda/2}X_j^bX_i^a.
\]
Applying adjacent transpositions proves the assertion for every
permutation. Thus a mutation word in an arbitrary indexing is
represented by the same word with its directions relabeled after
each normalization. This explains both the cluster counts and the
coverage of all indexed mutation words.

For completeness, closure of this traversal proves exhaustiveness by
induction on the length of a mutation word. The initial tuple is in
the queue. If the tuple reached by a word has been processed, every
one-step extension is obtained from one of its checked columns and
is either a new queued tuple or a tuple already compared in full.
After the queue is empty, every word is consequently represented.
Conversely each queued tuple is reached by its recorded sequence of
mutations. The proved exchange at each step supplies its replacement
function. Pairwise distinct coordinate polynomials distinguish the
object labels. Finally, the traversal recomputes the union of all
mutable pairs that occur in a seed and checks equality with the
domain used in constructing the commutation maps. It also checks
that every mutable object and every listed exchange occurs.

The exact closure is
\begin{center}
\begin{tabular}{lrr}
\toprule
 &$E_8$&$D_8$\\
\midrule
clusters&25080&9438\\
directed mutations&200640&75504\\
distinct exchanges&3120&840\\
distinct mutable compatible pairs&2408&1036\\
retained frozen rows&8&14\\
full matrix revisits&175561&66067\\
\bottomrule
\end{tabular}
\end{center}

The ranks of the exchange products provide an additional partition:
\begin{center}
\begin{tabular}{c*{5}{r}r}
\toprule
rank&2&3&4&5&6&total\\
\midrule
$E_8$&448&1408&1000&224&40&3120\\
$D_8$&197&392&198&48&5&840\\
\bottomrule
\end{tabular}
\end{center}

The full traversal counts $4160$ $E_8$ clusters containing
$P_{167}$ and $833$ containing both $P_{167}$ and $P_{127}$.
After removing the fixed labels, their variable sets have sizes
$70$ and $42$, respectively. Enumerate the rank-seven and rank-six
cliques in the corresponding links of the verified compatibility
graph. Each counted cluster, with its fixed labels removed, gives
one such clique, and adjoining those labels recovers the cluster.
The clique counts are respectively $4160$ and $833$, so these
finite sets coincide.

To check reachability using only retained directions, group these
cliques by the faces obtained on deleting one mutable label. Each
face has exactly two extensions. Join these two cliques by an edge.
The resulting graphs have respectively $14560$ and $2499$ edges;
their vertex degrees are respectively seven and six. Breadth-first
search from the retained initial cluster reaches every vertex.
For either extension, the full $E_8$ traversal shows that mutating
the deleted, nonfixed label keeps all the fixed labels and replaces
it by a distinct label. Its result is therefore the unique other
extension of that face. Every graph edge is consequently a mutation
in a retained direction, and the search proves reachability of every
listed cluster after freezing. By Lemma~\ref{part3:lem:freezing}, these
paths retain all sixteen rows, the full commutation form, and the
same based quantum exchanges.

For the small $D$ links, retain the initial columns
$R_4,\ldots,R_{n+1},S_4,S_5$ of the $D_8$ pattern, for
$n=4,5,6$, and freeze its other mutable directions. All twenty-two
original rows remain. Direct comparison of the full initial columns
with the rectangle formula in Section~\ref{part3:sec:seed} identifies their
nonzero rows with those of $D_n$; every extra row is zero.
The integer mutation formula preserves these zero rows. A second
traversal, restricted to the retained directions, uses the already
proved $D_8$ exchanges and checks the full matrix at every revisit.
It gives
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
type&clusters&directed mutations&exchanges&$P$&$Q$&$C$\\
\midrule
$D_4$&50&200&52&14&2&0\\
$D_5$&182&910&130&18&7&0\\
$D_6$&672&4032&270&23&12&1\\
\bottomrule
\end{tabular}
\end{center}

Each encountered $P$ is compared by its boundary triple, each $Q$ by
its boundary set and actual open pairing, and each $C$ by its boundary
multiset and target $W_{41}$. Their exact sets equal the lists in
Section~\ref{part3:sec:dn} for the respective values of $n$. The traversal
also supplies a mutation word reaching each object. Thus these lists
describe the actual frozen links of the proved $D_8$ pattern.

\begin{proof}[Proof of Theorem~\ref{part3:thm:finite}]
The reconstructed terminal vectors prove every base map through
\eqref{part3:eq:finite_gate_check} and Lemma~\ref{part3:lem:terminal_lift}.
The friendly presentations and their strictly lower-rank dependencies
give all commutation maps by Lemma~\ref{part3:lem:complement}.
The ordered records satisfy the hypotheses of
Theorem~\ref{part3:thm:assembly}, and are processed in increasing outer
rank. The insertion records satisfy Lemma~\ref{part3:lem:insertion}.
The endpoint check proves coverage in both actual source orders.
These constructions preserve the original physical cover, so they
apply on every $G$ and every $D$.

The full-matrix traversal identifies the exact mutation and
compatibility domains of these maps and gives the stated counts.
Its exhaustiveness follows from the preceding mutation-word
induction. The degree shifts have been checked for the actual ordered
words; their identification with the normalized quantum exchange
coefficients follows from Lemma~\ref{part3:lem:bar_force} in the faithful
seed of Section~\ref{part3:sec:seed}.
\end{proof}

\subsection{Reproduction}

The computational certificate for Theorem~\ref{part3:thm:finite}
is available at a fixed revision of the
\href{https://github.com/tqyqiqi1509/cluster-phenomena-certificates/tree/685f0aaf07028de950df79132f6b712a680a0528}{public GitHub repository}.
The \hyperlink{printedcertificate}{Part II computational certificate}
at the end of this part gives the standalone replay command.

The supplement contains seven original verification programs, a storage
adapter, an independent frozen-link connectivity check, and $22$ JSON
input files. The input manifest records the JSON files' byte counts
and SHA-256 hashes.
\texttt{terminal\_oracle.sage} reconstructs the terminal objects and
commutation maps; \texttt{ordered\_exchanges.sage} verifies the ordered
maps; \texttt{primary\_formulas.sage} checks the displayed published
formulas; \texttt{seed\_closure.sage} performs the full traversal;
\texttt{frozen\_links.sage} counts the exceptional links; and
\texttt{dn\_links.sage} checks the small $D$ links and their literal
object sets. The original entry point is \texttt{code/verify.sage}.
The programs use the Python standard library and exact integers and
rationals.

From the supplement directory the supplied replay is run by
\begin{verbatim}
python3 code/replay_compact.py --package . \
  --output verification_receipt.json
python3 code/verify_frozen_link_connectivity.py
\end{verbatim}
The adapter changes one in-memory initialization of the traversal's
visited-seed dictionary. It stores each complete integer matrix pair
$(B,\Lambda)$ by lossless compression, checks its full round-trip
equality when inserted, and restores the full pair when read. The
traversal uses only insertion, lookup, membership, and length; all
matrix comparisons and mathematical assertions are unchanged. The
seven source files remain unchanged. Pure terminal memoization caches
are cleared between phases.

The supplied receipt records a complete run under CPython~3.12.16
invoked from outside the package directory. It records the runtime,
all input and source hashes, and the reconstructed finite assertions.
A separate adapter receipt records the exact source transformation,
the original and executed source hashes, and the adapter hash.
The second command enumerates the exceptional link cliques, checks
the two extensions of each codimension-one face, and verifies
connectivity from the retained initial clusters. It writes
\texttt{frozen\_link\_connectivity\_receipt.json}.
Each stage reconstructs its asserted mathematical data.
The arbitrary-network conclusions use the proofs in
Sections~\ref{part3:sec:covers}--\ref{part3:sec:assembly}; the finite replay proves
the terminal, assembly, and closure assertions listed in this section.

\section{The quantum seed}\label{part3:sec:seed}

Throughout this section, multiplication of generating functions is the
physical-cover product of Section~\ref{part3:sec:covers}.  Put $v=q^{1/2}$.
For $N\geq5$, consider the following $3N-8$ matching functions:
\begin{equation}\label{part3:eq:rectangle_labels}
 R_t=P_{12t}\quad(3\leq t\leq N),\qquad
 S_t=P_{1,t-1,t},\quad T_t=P_{t-2,t-1,t}
 \quad(4\leq t\leq N).
\end{equation}
The mutable labels of the full rectangle are
$R_4,\ldots,R_{N-1},S_4,\ldots,S_{N-1}$.
Its frozen labels are $R_3,R_N,S_N,T_4,\ldots,T_N$.
For a label $Y$ in~\eqref{part3:eq:rectangle_labels}, let $e_Y$ denote the
corresponding unit vector in $\mathbb Z^{3N-8}$.  We use the extended
exchange matrix $B$ with columns
\begin{align}
 b_{R_t}&=e_{R_{t+1}}+e_{S_t}-e_{R_{t-1}}-e_{S_{t+1}},
       &&4\leq t\leq N-1,\label{part3:eq:rectangle_R_column}\\
 b_{S_4}&=e_{S_5}+e_{T_4}-e_{R_4}-e_{T_5},
       \label{part3:eq:rectangle_S4_column}\\
 b_{S_s}&=e_{S_{s+1}}+e_{T_s}+e_{R_{s-1}}
          -e_{S_{s-1}}-e_{R_s}-e_{T_{s+1}},
       &&5\leq s\leq N-1.\label{part3:eq:rectangle_S_column}
\end{align}
This is the rectangle seed of the Grassmannian, with the sign convention
for which the compatibility diagonal below is positive
\cite{part3:Scott,part3:Postnikov}.  An arrow $Y\to Z$ contributes $-1$ to
$b_{Y,Z}$ when $Z$ is mutable and $+1$ to $b_{Z,Y}$ when $Y$ is mutable.
Equations~\eqref{part3:eq:rectangle_R_column}--\eqref{part3:eq:rectangle_S_column}
specify all frozen rows as well as the principal part.

\subsection{The initial commutation form}

Write $AB=q^{\lambda(A,B)}BA$ for the shift of a compatible commutor.
For two matching functions in the rectangle, this shift can be read from
their open alternating paths.  Give the first matching color $0$ and the
second color $1$.  For an open path with left endpoint $a$ and right endpoint
$b$, its contribution to $\lambda$ is $-1$ if the color at $a$ is $0$,
and $+1$ if that color is $1$.  Indeed, its contribution to the ordered
product degree is respectively $-1/2$ or $1/2$; switching that path reverses
this contribution.  Closed alternating curves retain their color choices.
The sum of these differences is therefore a shift of an actual
cover-preserving map.

Let $H(j)=1$ for $j\geq0$ and $H(j)=0$ for $j<0$, and define
\begin{equation}\label{part3:eq:FG}
 F(r,s)=H(r-s+1)+H(r-s-1)-2,\qquad
 G(r,s)=F(r,s)+F(r-1,s)+2.
\end{equation}
The commutation form on the labels~\eqref{part3:eq:rectangle_labels} is
\begin{align}
 \lambda(R_r,R_s)&=\operatorname{sgn}(r-s),\label{part3:eq:lambda_RR}\\
 \lambda(R_r,S_s)&=F(r,s),\label{part3:eq:lambda_RS}\\
 \lambda(S_r,S_s)&=G(r,s).\label{part3:eq:lambda_SS}
\end{align}
Here and below the indices run over the ranges in
\eqref{part3:eq:rectangle_labels}.  To check~\eqref{part3:eq:lambda_RR}, remove the
common ports $1,2$: only the path joining $r$ to $s$ remains.
For~\eqref{part3:eq:lambda_RS}, remove port $1$.  If $r<s-1$, the two
remaining ports of $R_r$ lie to the left of those of $S_s$, giving $-2$.
For $r=s-1$ or $r=s$, one further port is common, giving $-1$.
For $r>s$, the two possible noncommon ports of $S_s$ lie between $2$ and
$r$, so the two contributions cancel.  These are precisely the values of
$F$.  For~\eqref{part3:eq:lambda_SS}, equal indices give $0$, indices differing
by one give $\operatorname{sgn}(r-s)$, and indices differing by at least
two give $2\operatorname{sgn}(r-s)$.  Substituting these cases into
\eqref{part3:eq:FG} gives $G$.

For a three-element boundary set $I$, put
\begin{equation}\label{part3:eq:ell}
 \ell_u(I)=\#\{i\in I:i<u-2\}-\#\{i\in I:i>u\}.
\end{equation}
There is a commutor
\begin{equation}\label{part3:eq:lambda_T}
 T_uP_I=q^{\ell_u(I)}P_IT_u.
\end{equation}
Every port of $I$ in the interval $\{u-2,u-1,u\}$ is common to the
two matchings and disappears from the open-path endpoints.  Each remaining
port of $I$ is to the left or to the right of that interval.  Its path
contributes respectively $+1$ or $-1$, which proves
\eqref{part3:eq:lambda_T}.  The path switches are involutions, so this argument
also constructs the inverse.  A useful consequence of the definition is
\begin{equation}\label{part3:eq:ell_difference}
 \ell_{u+1}(I)-\ell_u(I)
 =\boldsymbol{1}_{u-2\in I}+\boldsymbol{1}_{u+1\in I}.
\end{equation}
In fact, increasing $u$ adds the index $u-2$ to the first count and
removes the index $u+1$ from the second count.

Let $\Lambda$ be the skew-symmetric matrix of the values
\eqref{part3:eq:lambda_RR}--\eqref{part3:eq:lambda_T} in any fixed ordering of the
rectangle labels.  For a column vector $b$, write
$\langle b,Y\rangle=\sum_Z b_Z\lambda(Z,Y)$.

\begin{proposition}\label{part3:prop:rectangle_compatible}
Order the mutable labels first.  The matrices just defined satisfy
\begin{equation}\label{part3:eq:rectangle_compatibility}
 B^{\mathsf T}\Lambda=2(I_{2N-8}\mid0).
\end{equation}
Deleting any subset of mutable columns, while retaining every row of $B$
and both indices of $\Lambda$, gives the corresponding positive
compatibility identity for the remaining directions.
\end{proposition}

\begin{proof}
We compute the pairing with every row label.  Write $\delta_{ij}$ for
the Kronecker delta.  For an $R_t$ column and an $R_j$ row,
\begin{align*}
 \langle b_{R_t},R_j\rangle
 ={}&\operatorname{sgn}(t+1-j)-\operatorname{sgn}(t-1-j)\\
    &+F(j,t+1)-F(j,t).
\end{align*}
The first difference equals
$\delta_{j,t-1}+2\delta_{j,t}+\delta_{j,t+1}$, whereas the second equals
$-\delta_{j,t-1}-\delta_{j,t+1}$.  Thus the result is $2\delta_{jt}$.
For an $S_j$ row, the same column gives
\[
 \langle b_{R_t},S_j\rangle
 =F(t+1,j)+G(t,j)-F(t-1,j)-G(t+1,j)=0,
\]
because the two occurrences of $G$ expand by~\eqref{part3:eq:FG} and all
four $F$ terms cancel.

Next take $5\leq s\leq N-1$.  For an $R_j$ row,
\begin{align*}
 \langle b_{S_s},R_j\rangle
 ={}&F(j,s-1)-F(j,s+1)\\
    &+\operatorname{sgn}(s-1-j)-\operatorname{sgn}(s-j)\\
    &+\ell_s(\{1,2,j\})-\ell_{s+1}(\{1,2,j\}).
\end{align*}
The three lines are respectively
\[
 \sum_{k=s-2}^{s+1}\delta_{jk},\qquad
 -\delta_{j,s-1}-\delta_{j,s},\qquad
 -\delta_{j,s-2}-\delta_{j,s+1}.
\]
Their sum is zero.  For an $S_j$ row, substitution of~\eqref{part3:eq:FG}
first gives
\begin{align*}
 \langle b_{S_s},S_j\rangle
 ={}&F(s+1,j)-F(s-2,j)\\
    &+\ell_s(\{1,j-1,j\})-\ell_{s+1}(\{1,j-1,j\}).
\end{align*}
The first difference is
\[
 \delta_{j,s-2}+\delta_{j,s-1}+2\delta_{j,s}
 +\delta_{j,s+1}+\delta_{j,s+2}.
\]
By~\eqref{part3:eq:ell_difference}, the second difference is
\[
 -\delta_{j,s-2}-\delta_{j,s-1}
 -\delta_{j,s+1}-\delta_{j,s+2}.
\]
This leaves $2\delta_{js}$.  The identities hold at the endpoints of
the stated index ranges as well, since they are identities of integer
indicator functions.

For the boundary column $S_4$, equation~\eqref{part3:eq:ell_difference} gives
\[
 \ell_5(\{1,2,j\})-\ell_4(\{1,2,j\})=1+\delta_{j5}.
\]
Consequently
\[
 \langle b_{S_4},R_j\rangle
 =-\operatorname{sgn}(4-j)-F(j,5)-1-\delta_{j5}=0.
\]
For completeness, the last cancellation follows by inserting
\[
 \operatorname{sgn}(4-j)=1-H(j-4)-H(j-5),\quad
 F(j,5)=H(j-4)+H(j-6)-2,
\]
and $\delta_{j5}=H(j-5)-H(j-6)$.  Similarly,
\begin{align*}
 \langle b_{S_4},S_j\rangle
 &=-F(4,j)+G(5,j)-\delta_{j5}-\delta_{j6}\\
 &=F(5,j)+2-\delta_{j5}-\delta_{j6}
 =2\delta_{j4},
\end{align*}
where $j\geq4$ and
$F(5,j)+2=2\delta_{j4}+\delta_{j5}+\delta_{j6}$.

It remains to check every $T_u$ row.  The boundary multiplicity vector
of $P_I$ is $\sum_{i\in I}\varepsilon_i\in\mathbb Z^N$, where
$\varepsilon_i$ is the $i$th unit vector.  Each column in
\eqref{part3:eq:rectangle_R_column}--\eqref{part3:eq:rectangle_S_column} has total
boundary multiplicity zero.  The function $\ell_u$ extends linearly to
these vectors.  Equation~\eqref{part3:eq:lambda_T} and skew-symmetry therefore
give $\langle b_Y,T_u\rangle=0$ for every mutable $Y$.
This accounts for every row and proves~\eqref{part3:eq:rectangle_compatibility}.
The assertion about deleting columns follows by taking the corresponding
rows of the product $B^{\mathsf T}\Lambda$ and reordering the labels.
\end{proof}

\subsection{A faithful realization of the initial frame}

We first verify algebraic independence in ordinary coordinates.  For
column vectors $u_1,\ldots,u_N\in\mathbb Q^3$, use the ordinary minors
$P_{ijk}=\det(u_i,u_j,u_k)$ with $i<j<k$.  On the open set $P_{123}\ne0$,
write $A=(u_1,u_2,u_3)$, so $\det A=R_3$.  The matrix
$\operatorname{diag}(1,1,R_3)A^{-1}$ has determinant one.  Acting by it
preserves all minors and puts the first three columns in the form
\[
 u_1=(1,0,0)^{\mathsf T},\qquad
 u_2=(0,1,0)^{\mathsf T},\qquad
 u_3=(0,0,R_3)^{\mathsf T}.
\]
Write each column as $u_j=(x_j,y_j,z_j)^{\mathsf T}$.
The fourth column is recovered from the rectangle coordinates by
\begin{equation}\label{part3:eq:inverse_initial}
 x_4=\frac{T_4}{R_3},\qquad
 y_4=-\frac{S_4}{R_3},\qquad z_4=R_4.
\end{equation}
For $j\geq5$, recover successive columns by
\begin{align}
 z_j&=R_j,\qquad
 y_j=\frac{y_{j-1}z_j-S_j}{z_{j-1}},
       \label{part3:eq:inverse_y}\\
 x_j&=\frac{T_j-x_{j-2}S_j
                +x_{j-1}(y_{j-2}z_j-z_{j-2}y_j)}{S_{j-1}}.
       \label{part3:eq:inverse_x}
\end{align}
Indeed,
\[
 S_j=y_{j-1}z_j-z_{j-1}y_j,
\]
and expansion of the adjacent determinant along its first row gives
\[
 T_j=x_{j-2}S_j
     -x_{j-1}(y_{j-2}z_j-z_{j-2}y_j)
     +x_jS_{j-1}.
\]
Thus~\eqref{part3:eq:inverse_initial}--\eqref{part3:eq:inverse_x} recover exactly
the prescribed $R,S,T$ coordinates whenever their displayed denominators
are nonzero.  These nonvanishing conditions define a nonempty open set:
the coordinates themselves may first be chosen as independent
indeterminates, and the formulas then construct the columns.  The
$3N-8$ rectangle coordinates are therefore algebraically independent.

Choose one planar bipartite graph for the top cell of
$\operatorname{Gr}(3,N)$, with black univalent boundary vertices.
We use its formal physical-cover algebra for the quantum realization;
ordinary edge-weight specializations establish algebraic independence.
Its projective boundary measurement has dense image
\cite[Theorem~2.4]{part3:FLL}.  Multiplying all edge weights incident to one
fixed internal vertex by a nonzero scalar $c$ multiplies every almost-perfect matching
weight by $c$, because a matching contains exactly one of these edges.
The matching-coordinate image is therefore stable under nonzero scalar
multiplication.  Since its projectivization is dense, its closure is the
affine Pl\"ucker cone.
The ordinary matching functions $R,S,T$ on this one fixed graph are
therefore algebraically independent as well.

\begin{lemma}\label{part3:lem:seed_faithful}
On the fixed top-cell graph, the initial matching functions
\eqref{part3:eq:rectangle_labels} and their inverses generate a quantum torus
over $\mathbb Q(v)$ faithfully embedded in the skew field of fractions of
\[
 \mathbb T_G\otimes_{\mathbb Z[v^{\pm1}]}\mathbb Q(v).
\]
Its commutation matrix is $\Lambda$.
\end{lemma}

\begin{proof}
Let $L_G$ be the physical-cover lattice.  The algebra
\[
 \mathscr T_G=\bigoplus_{D\in L_G}\mathbb Q[v^{\pm1}]X^D,
 \qquad X^DX^E=v^{2\Omega(D,E)}X^{D+E},
\]
is free as a module over $\mathbb Q[v^{\pm1}]$.
At $v=1$ it becomes the ordinary group algebra of $L_G$.
Choose a $\mathbb Z$-basis of $L_G$.  Its monomials identify the scalar
extension of $\mathscr T_G$ to $\mathbb Q(v)$ with a quantum Laurent polynomial algebra,
so it is a domain and has its usual skew field of fractions.

The initial matching functions pairwise $q$-commute by the path maps
above.  Suppose a finite linear combination of their distinct ordered
nonnegative monomials vanishes, with coefficients in $\mathbb Q(v)$.
Clear the coefficient denominators.  Divide all coefficients by their
largest common power of $v-1$.  This division preserves the relation
because $\mathscr T_G$ is torsion-free over $\mathbb Q[v^{\pm1}]$,
and at least one resulting coefficient is nonzero at $v=1$.
Specialization gives a nonzero polynomial relation among the ordinary
rectangle matching functions, contradicting the algebraic independence
just proved.  Thus these ordered monomials are linearly independent.

A relation involving negative powers can be multiplied on one side by
a sufficiently large ordered seed monomial.  The established
$q$-commutations then rewrite it as a relation among distinct
nonnegative monomials, up to nonzero powers of $q$.  It too is impossible.
This proves faithfulness of the initial quantum torus.
\end{proof}

Let $\mathcal F_{\rm seed}$ be the fraction subfield generated by this
embedded initial quantum torus.  If its ordered generators are
$Y_1,\ldots,Y_m$, where $m=3N-8$, define
\begin{equation}\label{part3:eq:based_monomial}
 M(c)=q^{-\frac12\sum_{i<j}c_ic_j\lambda(Y_i,Y_j)}
       Y_1^{c_1}\cdots Y_m^{c_m},\qquad c\in\mathbb Z^m.
\end{equation}
Moving each factor past those preceding it gives
\begin{equation}\label{part3:eq:based_product}
 M(c)M(d)=q^{c^{\mathsf T}\Lambda d/2}M(c+d).
\end{equation}
Lemma~\ref{part3:lem:seed_faithful} identifies $\mathcal F_{\rm seed}$ with
the skew field generated by this quantum torus.  Hence $M$ is a
toric frame in the sense of~\cite[Definition~4.3]{part3:BZ}, and
Proposition~\ref{part3:prop:rectangle_compatible} makes the chosen rectangle
and each of its stated frozen patterns a quantum seed.

\subsection{Identification of every constructed mutation}

Use the bar involution \eqref{part3:eq:physical-bar}.
Lemma~\ref{part3:lem:primitive-bar} proves that every generating function
$P,Q,C$ is bar invariant.
Formula~\eqref{part3:eq:based_monomial} is bar invariant whenever its
generators are bar invariant: reversal of the ordered product contributes
$q^{-\sum_{i<j}c_ic_j\lambda(Y_i,Y_j)}$, which cancels the change in
its scalar prefactor.

\begin{lemma}\label{part3:lem:bar_force}
Let $(M,B)$ be a faithful quantum seed whose variables are the constructed
$P,Q,C$ functions.  Suppose the constructed positive exchange map in
direction $k$ has a bar-invariant replacement $Y_k'$ and, after expressing
its two target words as based monomials, has the form
\begin{equation}\label{part3:eq:constructed_exchange}
 Y_kY_k'=q^aM(b_k^+)+q^bM(b_k^-).
\end{equation}
Here $b_k=b_k^+-b_k^-$ is the decomposition of the exchange column into
its nonnegative parts.  Then
\begin{equation}\label{part3:eq:BZ_mutation}
 Y_k'=M(-e_k+b_k^+)+M(-e_k+b_k^-).
\end{equation}
The replacement is the Berenstein--Zelevinsky mutation of the current
frame.
\end{lemma}

\begin{proof}
Put $M_\pm=M(b_k^\pm)$ and
$\lambda_\pm=e_k^{\mathsf T}\Lambda b_k^\pm$.  Thus
$Y_kM_\pm=q^{\lambda_\pm}M_\pm Y_k$.
Take bar in~\eqref{part3:eq:constructed_exchange} and multiply the result
on the left by $Y_k$.  Multiply the original equation on the right
by $Y_k$.  Their difference is
\[
 (q^a-q^{\lambda_+-a})M_+Y_k
 +(q^b-q^{\lambda_--b})M_-Y_k=0.
\]
The two monomials are distinct.  Otherwise $b_k^+=b_k^-$ and $b_k=0$,
contrary to the positive diagonal entry in $B^{\mathsf T}\Lambda$.
Faithfulness of the current frame makes them linearly independent.
It follows that $2a=\lambda_+$ and $2b=\lambda_-$.
Finally~\eqref{part3:eq:based_product} gives
\[
 Y_k^{-1}q^{\lambda_\pm/2}M(b_k^\pm)
 =M(-e_k+b_k^\pm),
\]
which proves~\eqref{part3:eq:BZ_mutation}.  The mutation theorem for toric
frames now gives a faithful next frame and the mutated compatible pair
\cite[Propositions~4.7, 4.9 and 4.10]{part3:BZ}.
\end{proof}

Starting with Lemma~\ref{part3:lem:seed_faithful}, this lemma applies successively
to the positive exchanges constructed in Theorem~\ref{part3:thm:finite} and
in the next section.  At each step the current frame supplies the
independence used in the proof; identification of the replacement then
supplies the next frame.  Thus the functions and all their prescribed
quantum shifts are determined along every mutation word.

\section{The unbounded series}\label{part3:sec:dn}

\subsection{Freezing and insertion of boundary labels}

\begin{lemma}\label{part3:lem:freezing}
Keep all rows of an extended seed and freeze a subset of its mutable
labels by deleting their columns.  Every subsequent mutation in a
remaining direction has the same full exchange column and the same
variable as the corresponding mutation of the original pattern.
This assertion holds for the based quantum exchange and for its
positive state map.
\end{lemma}

\begin{proof}
For a mutable direction $k$, matrix mutation is
\begin{equation}\label{part3:eq:matrix_mutation}
 b'_{ij}=
 \begin{cases}
 -b_{ij},&i=k\text{ or }j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+,&i,j\ne k,
 \end{cases}
\end{equation}
where $[x]_+=\max(x,0)$.  For each retained column $j$, every entry
on the right is present and unchanged after deleting the other columns.
Induction on the mutation word proves equality of the full retained
matrices.  The row set, initial frame, and commutation form are retained,
so~\eqref{part3:eq:BZ_mutation} gives the same replacement at each step.
Its endpoint factors and their state sets are identical; the same
positive map and inverse apply.  A row that is zero on all retained
columns stays zero, since every correction to that row in
\eqref{part3:eq:matrix_mutation} contains $b_{ik}=0$.
\end{proof}

\begin{lemma}\label{part3:lem:insertion}
An increasing insertion of unused physical boundary labels preserves
the $P,Q,C$ state objects, their intrinsic degrees, and every ordered
map obtained from the local rules and finite cancellation.  This
identification uses the specified pairing for $Q$ and the same expanded
terminal, sorted claws, and physical reduction tree for $C$.
\end{lemma}

\begin{proof}
All inserted ports have occupancy zero. Their univalent boundary edges
therefore have multiplicity zero. Deleting these ports and edges gives
the smaller boundary graph with the same internal vertices and the same
white-minus-black imbalance. Reinserting them with multiplicity zero is
the inverse operation on every specified cover. For $P$, the boundary
condition on an actual matching is unchanged.  For $Q$, retain the uncolored
double cover and each closed alternating circle with its orientation.
The prescribed colors on an open path determine its coloring uniquely.
If two descriptions prescribe the opposite colors on that path, switch
that path.  Switching exactly these paths is an involution between
the descriptions.  The change in total rotation equals the change in
the open-path offset $\tau_Q$, so the intrinsic degree is unchanged.
For $C$, the occupied physical boundary multiset is unchanged.  Expanding
its repeated ports gives the same ordered ports and the same sorted
claws.  Use the fixed tree $R_{G,D}$ for the same physical subcover $D$;
its histories and all branch degrees are identical.

The relative order of all occupied ports is preserved.  Each open
two-color arc therefore has the same signed half-turn, and every closed
curve has the same rotation.  Thus $\Omega$ on the physical covers is
unchanged.  The ordered product degree, which is the sum of the
intrinsic degrees and pairwise $\Omega$ terms, is unchanged as well.
These identifications commute with applying a specified local map and
its inverse, because those maps read the same physical cover, boundary
pairing, and history labels.  Composing them through a fixed finite
cancellation path proves the assertion for the resulting map.
\end{proof}

\subsection{The common-port Pl\"ucker map}

\begin{lemma}\label{part3:lem:plucker_flip}
For $2\leq a<b<c<d\leq N$, put
\[
 X=P_{1ac},\quad Y=P_{1bd},\quad
 U=P_{1ab}P_{1cd},\quad V=P_{1ad}P_{1bc},
\]
with the factor orders displayed.  There are positive graded
cover-preserving bijections with generating functions
\begin{equation}\label{part3:eq:plucker_both_orders}
 XY=qU+q^{-1}V,\qquad YX=qU+qV.
\end{equation}
\end{lemma}

\begin{proof}
Fix a physical double cover with boundary content
$2\varepsilon_1+\varepsilon_a+\varepsilon_b+\varepsilon_c+\varepsilon_d$.
For every other cover, all source and target fibers are empty.
The common boundary port $1$ is occupied by both colors and is absent
from the alternating endpoints.  The
remaining four ports admit only the two noncrossing alternating pairings
\[
 \pi_0=\{(a,b),(c,d)\},\qquad
 \pi_1=\{(a,d),(b,c)\}.
\]
Color the first factor $0$ and the second factor $1$. Applying the
half-turn rule to the two open paths gives the complete table
\[
\begin{array}{c|rrrr}
 &XY&YX&U&V\\\hline
 \pi_0&-1&1&\varnothing&0\\
 \pi_1& 0&0&-1&\varnothing
\end{array}
\]
where $\varnothing$ means that the word has no coloring with that
pairing. Thus $U$ admits only $\pi_1$ and $V$ only $\pi_0$.
Switch the paths necessary to realize the corresponding target word,
retaining all closed-circle choices.  On $\pi_1$ the source degree
exceeds that of $U$ by $1$; on $\pi_0$ it exceeds that of $V$ by $-1$.
This proves the first formula and constructs its inverse by the same
path switches.  For $YX$, the source open-path degrees on
$\pi_0,\pi_1$ are $1,0$.  The differences from the same target words
are both $1$, proving the second formula with its inverse.
Every switch preserves each physical edge multiplicity.
\end{proof}

\subsection{The full coefficient pattern of type \texorpdfstring{$D_n$}{Dn}}

Fix $n\geq4$ and put $N=n+2$.  Keep
\begin{equation}\label{part3:eq:D_mutable}
 R_4,\ldots,R_{N-1},S_4,S_5
\end{equation}
mutable in the rectangle, retaining all its other labels as frozen
variables.  There are $n$ mutable and $2n-2$ frozen labels.
The entire nonzero extended matrix consists of a fixed part and fan
triangles. The fixed part has the eleven arrows
\begin{equation}\label{part3:eq:D_core}
 \begin{alignedat}{4}
 R_3&\to R_4, &\quad R_4&\to R_5, &\quad R_4&\to S_4, &\quad S_5&\to R_4,\\
 S_4&\to S_5, & R_5&\to S_5, & S_4&\to T_4, & T_5&\to S_4,\\
 S_5&\to T_5, & T_6&\to S_5, & S_5&\to S_6.
 \end{alignedat}
\end{equation}
For each $5\leq t\leq N-1$, add the triangle
\begin{equation}\label{part3:eq:D_fan}
 R_t\longrightarrow R_{t+1}\longrightarrow S_{t+1}
 \longrightarrow R_t.
\end{equation}
Arrows between two frozen labels may be suppressed.  Recall that an
arrow from a row label to a column label contributes $-1$.
For $R_t$, these triangles give exactly
\eqref{part3:eq:rectangle_R_column}; the arrows at $R_4$ are completed by
the fixed part.  The arrows at $S_4,S_5$ give
\eqref{part3:eq:rectangle_S4_column} and the $s=5$ instance of
\eqref{part3:eq:rectangle_S_column}.  These are all columns of the pattern,
so~\eqref{part3:eq:D_core}--\eqref{part3:eq:D_fan} include all nonzero frozen
rows.  In particular $T_7,\ldots,T_N$ have zero rows.

Mutate the principal part at $R_4$. The two paths
$S_5\to R_4\to R_5$ and $S_5\to R_4\to S_4$ cancel the old arrows
$R_5\to S_5$ and $S_4\to S_5$. The three principal arrows incident
with $R_4$ reverse. The resulting tree has central vertex $R_4$,
two leaves $S_4,S_5$, and the chain $R_4,R_5,R_6,\ldots,R_{N-1}$.
Its three arm lengths are $1,1,n-3$, so the pattern is of type $D_n$.

We use the once-punctured $n$-gon with boundary vertices
\begin{equation}\label{part3:eq:D_polygon}
 2,3,5,6,\ldots,N
\end{equation}
in this cyclic order to index its cluster complex.  If $p$ is the
puncture, the initial triangulation has the plain radii
\[
 (p,2)\leftrightarrow R_4,\qquad
 (p,3)\leftrightarrow S_4,\qquad
 (p,5)\leftrightarrow S_5,
\]
and the arcs $(2,j)\leftrightarrow R_j$ for $5\leq j\leq N-1$.
The radii divide the punctured region on vertices $2,3,5$, and the
remaining polygon is triangulated by the fan from $2$.  Its signed
adjacency has the principal arrows in~\eqref{part3:eq:D_core} and
\eqref{part3:eq:D_fan}.  The coefficient-independent tagged-arc description
therefore applies to this very seed
\cite[Theorems~5.6 and 7.11]{part3:FST}.  The boundary polygon indexes
variables and mutations; the state objects continue to live on $G$.

\begin{proposition}\label{part3:prop:ear_compression}
Choose a subset $S=\{s_1<\cdots<s_r\}\subseteq\{7,\ldots,N\}$.
There is a sequence of mutations of the $D_n$ pattern, followed by
freezing, whose nonzero extended seed is the increasing insertion of
the $D_{4+r}$ seed on physical labels
\[
 1,2,3,4,5,6,s_1,\ldots,s_r.
\]
All nonzero coefficient rows retain their actual Pl\"ucker labels.
Every additional original row is zero on the retained mutable columns
and remains zero under further retained mutations.  The common quantum
labels and their commutation form agree under the same insertion.
\end{proposition}

\begin{proof}
Start with $a=6$.  For the next retained vertex $b$, mutate, in order,
the old fan diagonals $R_t=P_{12t}$ with $a<t<b$.
The quadrilateral at this step has vertices $2,a,t,t+1$.
Its four side labels and its two diagonal labels give
\begin{equation}\label{part3:eq:ear_exchange}
 P_{12t}P_{1,a,t+1}
 =qP_{12a}P_{1,t,t+1}+q^{-1}P_{12,t+1}P_{1,a,t},
\end{equation}
by Lemma~\ref{part3:lem:plucker_flip}.  At the first step
$P_{1,a,t}=P_{1,a,a+1}$ is an old side of the fan.  At each later
step it is the new diagonal created at the immediately preceding step.
Thus the same displayed quadrilateral and its labels are valid by
induction throughout the gap.  Set $a=b$ and repeat for the next
retained vertex.  The fan after the last retained vertex needs no
mutation.

Here is the coefficient check at each step.  The quadrilateral
contributes the signed incidence of its two oriented triangles to
the extended matrix.  Mutation reverses the arrows incident to its
old diagonal, adds the arrows along its oriented two-step paths, and
cancels opposite arrows.  The resulting contribution consists of
the two triangles at the other diagonal.  All four side labels are
retained in this calculation, whether they are mutable or frozen.
No triangle outside the quadrilateral changes.  Induction over the
gap and then over the gaps proves the entire labeled incidence
description after the mutation sequence.

The new diagonals separate unpunctured ears containing precisely the
omitted tail vertices.  Freeze the separating arcs and all directions
inside these ears.  The triangles in the remaining punctured region
now form the same fan as~\eqref{part3:eq:D_fan} with the omitted vertices
removed.  The fixed part~\eqref{part3:eq:D_core} was untouched.  If $r>0$,
the retained mutable labels are
\[
 R_4,R_5,R_6,R_{s_1},\ldots,R_{s_{r-1}},S_4,S_5;
\]
for $r=0$ they are $R_4,R_5,S_4,S_5$.
The separating sides include
$P_{1,6,s_1},P_{1,s_1,s_2},\ldots,P_{1,s_{r-1},s_r}$ when $r>0$,
and the last fan side is $R_{s_r}$; for $r=0$ it is $R_6$.
These are exactly the nonzero boundary rows of the smaller seed after
insertion.  An ear triangle contains no retained mutable diagonal.
Its other rows therefore have zero entries in the retained columns.
The final assertion about these zero rows follows directly from
\eqref{part3:eq:matrix_mutation}.

The classical specialization of~\eqref{part3:eq:ear_exchange} is the
ordinary Pl\"ucker flip with these same four side factors.  Hence
the complete nonzero ordinary seed agrees with the inserted smaller
seed, including every coefficient exponent.  In the quantum product,
both source orders in~\eqref{part3:eq:ear_exchange} are furnished by
\eqref{part3:eq:plucker_both_orders}; in the reverse order the two
displayed right-hand coefficients are $q,q$.  Every encountered
label is a matching function.  The path commutors and
Lemma~\ref{part3:lem:bar_force} identify each step with quantum seed
mutation.  On the shared initial labels of the retained seed,
the commutation shifts depend only on the ordered occupied ports,
so they agree with the inserted smaller seed.  All original zero
rows and their variables remain part of the larger frame.
\end{proof}

For an explicit full-column example, take $n=6$, so $N=8$, and retain
the tail label $8$. Mutate $R_7=P_{127}$ to $P_{168}$ using
\[
 P_{127}P_{168}=qP_{126}P_{178}+q^{-1}P_{128}P_{167},
\]
and freeze $P_{168}$. For a row label $L$, let $e_L$ be its unit vector
in the full row lattice. The retained columns are
\begin{align*}
 b_{R_4}&=e_{R_5}+e_{S_4}-e_{R_3}-e_{S_5},\\
 b_{R_5}&=e_{R_6}+e_{S_5}-e_{R_4}-e_{S_6},\\
 b_{R_6}&=e_{R_8}+e_{S_6}-e_{R_5}-e_{P_{168}},\\
 b_{S_4}&=e_{S_5}+e_{T_4}-e_{R_4}-e_{T_5},\\
 b_{S_5}&=e_{S_6}+e_{T_5}+e_{R_4}-e_{S_4}-e_{R_5}-e_{T_6}.
\end{align*}
Indeed, the two old triangles
$R_6\to R_7\to S_7\to R_6$ and
$R_7\to R_8\to S_8\to R_7$ become, after mutation and restriction,
$R_6\to R_8\to P_{168}\to R_6$; the core columns are unchanged.
The nonzero frozen rows are
\[
 P_{123},P_{128},P_{156},P_{168},P_{234},P_{345},P_{456}.
\]
The four additional rows $P_{167},P_{178},P_{567},P_{678}$ are zero
on every retained column. On the twelve nonzero rows, the displayed
columns form the nonzero extended $D_5$ seed on the physical labels
$1,2,3,4,5,6,8$, whose last two boundary fan labels are $P_{128}$ and
$P_{168}$. The smaller full frame also has the zero row $P_{568}$.
The comparison uses its twelve nonzero rows; the four original zero
rows stay in the larger frame. This accounts for all sixteen original
rows.

\subsection{Tagged arcs and the size of the finite core}

We record the topological point needed to pass from a selected seed
to every pair of variables.  An arc always means its actual tagged
isotopy class.  In a once-punctured disk, a tagged arc is either an
ordinary arc between distinct boundary vertices, or a radius with
a plain or notched puncture end.  The tagged convention replaces an
arc enclosing a once-punctured monogon by the corresponding tagged
radius~\cite[Definitions~7.1--7.2]{part3:FST}.
For distinct tagged arcs, the directed compatibility degree means the
tagged intersection number of~\cite[Definition~8.4]{part3:FST}.

\begin{lemma}\label{part3:lem:arc_compression}
Let $\gamma,\gamma'$ be two tagged arcs of~\eqref{part3:eq:D_polygon},
and retain all their endpoints in $\{7,\ldots,N\}$, together with
$2,3,5,6$.  Removing the resulting unpunctured ears preserves their relative
isotopy data, tags, and minimal intersection numbers.  When both
remain arcs, it also preserves both directed compatibility degrees.
For an exchangeable pair neither arc becomes a boundary side, and
the compressed pair is exchangeable in a punctured polygon with
between four and eight boundary vertices.
\end{lemma}

\begin{proof}
At most four tail vertices are retained.  Each ear is a disk without
the puncture, and its open boundary interval contains no endpoint
of either arc.  Choose representatives in general position.  Inside
an ear, an innermost entering segment can be moved across a bigon
to its cutting side; at a retained endpoint use the corresponding
half-bigon.  These moves fix the puncture and all retained endpoints.
They can be performed simultaneously for the two representatives:
choose a sufficiently narrow boundary collar of the omitted interval
and push the entire collar into the retained region, preserving the
order of strands at a common endpoint.  The same map is applied to
both curves.  It creates no intersection and preserves their
isotopy classes relative to the retained endpoints and puncture.

This construction also proves equality of minimal intersection
numbers.  Every pair of representatives in the retained region is
a pair in the original disk, giving one inequality.  Conversely,
start with representatives attaining the minimum in the original
disk and apply the simultaneous pushes just described.  They lie
in the retained region with no more intersections, giving the
opposite inequality.  The two possible boundary-to-boundary classes
on opposite sides of the puncture stay distinct.  Equality of
underlying arcs and the tags at the puncture also stay unchanged.
When both curves remain arcs, the tagged intersection formulas,
including their identical-arc and tag corrections, therefore have
the same values in both surfaces~\cite[Section~8 and Theorem~8.6]{part3:FST}.

Suppose an ordinary arc becomes a boundary side.  Its unpunctured
side in the original disk contains only omitted vertices.  The
other arc has no endpoint there and can be pushed away from this
side; the first arc has no puncture tag.  The two arcs are then
compatible.  Thus this degeneration is impossible for an exchange
pair.  For such a pair both directed compatibility degrees are one.
They remain one by the preceding paragraph, so the finite-type
exchangeability criterion applies in the retained disk
\cite[Proposition~3.5 and Corollary~4.4]{part3:FZ2}.  Its number of
boundary vertices is $4+|S|\leq8$.
\end{proof}

The same argument with a single arc retains at most two tail
vertices.  If it becomes a boundary side, it is the separating
matching variable $P_{1ab}$ from Proposition~\ref{part3:prop:ear_compression}.
Otherwise it is a variable of an inserted $D_4$, $D_5$, or $D_6$
pattern.  Completing its tagged arc to a triangulation and adjoining
the fixed ear triangulations realizes it in the original $D_n$
pattern.  Tagged flip connectivity identifies its label from the
initial seed~\cite[Theorem~7.11]{part3:FST}.

Use the notation $Q(a,b,c,d,e,f)$ of Section~\ref{part3:sec:webs},
with its six displayed physical labels in the specified order and
its offset computed in the actual increasing boundary order.
For $7\leq i<j\leq N$, let $C_{ij}$ be the
history object with boundary multiplicity
\begin{equation}\label{part3:eq:Cij_content}
 2\varepsilon_1+\varepsilon_2+\varepsilon_3+\varepsilon_4
 +\varepsilon_5+\varepsilon_6+\varepsilon_i+\varepsilon_j
\end{equation}
and target $W_{41}$, whose tableau row word is $012012012$.
The two occurrences of port $1$ form its adjacent sorted claw.
The finite $D_4,D_5,D_6$ links verified in Section~\ref{part3:sec:finite}, followed
by increasing insertion, give the following complete list of mutable
objects:
\begin{enumerate}
 \item $P_{1ij}$ for $2\leq i<j\leq N$, except
 $P_{123}$, $P_{12N}$, and $P_{1,j,j+1}$ for $5\leq j\leq N-1$;
 \item $P_I$ for $I\subseteq\{2,3,4,5,6\}$, $|I|=3$,
 except $I=234,345,456$;
 \item $Q(1,2,3,4,5,6)$ and $Q(2,3,4,5,6,1)$;
 \item for each $7\leq t\leq N$, the five
 $Q(a,b,c,d,t,1)$ obtained by omitting one element from
 $\{2,3,4,5,6\}$ and listing the remaining four as $a<b<c<d$;
 \item $C_{ij}$ for $7\leq i<j\leq N$.
\end{enumerate}

The first two families together have $\binom n2+8$ elements,
the next two have $5n-18$, and the last has $\binom{n-4}{2}$.
Their total is $n^2$.  The lists are obtained from the small links
with zero, one, or two tail vertices; the explicit insertion is
the one in Proposition~\ref{part3:prop:ear_compression}.  They thus give
the same $P,Q,C$ object for a variable in every compressed context.
For $Q$ this follows from its actual open pairing and retained
circle orientations, and for $C$ from~\eqref{part3:eq:Cij_content}, its
target and the common physical tree $R_{G,D}$, as in
Lemma~\ref{part3:lem:insertion}.  Distinct labels in the list remain
distinct: any two use at most four tail vertices, so their ordinary
polynomials are increasing insertions of distinct entries of the
verified $D_8$ list.  Substitution of distinct column variables is
injective on these polynomial rings.

\subsection{All exchanges and all compatible commutors}

Fix an exchange pair in the ordinary $D_n$ pattern.  Its two tagged
arcs determine at most four tail vertices.  By
Proposition~\ref{part3:prop:ear_compression} and
Lemma~\ref{part3:lem:arc_compression}, they form an exchange pair in an
inserted $D_m$ pattern, $4\leq m\leq8$, with the same nonzero
coefficient rows. Each full $D_m$ matrix occurs on its natural row
subset in a frozen link of $D_8$. In the $D_8$ rectangle on labels
$1,\ldots,10$, define the retained mutable column set $\mathcal C_m$
and the natural row subset $\mathcal I_m$ by
\begin{align*}
 \mathcal C_m&=\{R_4,\ldots,R_{m+1},S_4,S_5\},\\
 \mathcal I_m&=\{R_3,\ldots,R_{m+2},S_4,\ldots,S_{m+2},
                 T_4,\ldots,T_{m+2}\}.
\end{align*}
Freeze the other mutable directions while retaining all twenty-two
rows. On $\mathcal I_m\times\mathcal C_m$, the full exchange matrix
is exactly that of $D_m$, with the same actual Pl\"ucker labels.
The restriction of $\Lambda$ to $\mathcal I_m\times\mathcal I_m$
also agrees with the smaller full frame. The $3(8-m)$ additional
rows are $R_t,S_t,T_t$ for $m+3\leq t\leq10$; all are zero on
$\mathcal C_m$ and remain zero under further retained mutations.
The smaller frame's own zero rows $T_7,\ldots,T_{m+2}$ are retained
as well. This is the consecutive tail set $\{7,\ldots,m+2\}$ in
Proposition~\ref{part3:prop:ear_compression}, so no ear flips are needed.
Lemma~\ref{part3:lem:freezing} and Theorem~\ref{part3:thm:finite} give the
exchange map in both source orders.  Lemma~\ref{part3:lem:insertion}
executes it on the original graph $G$ and its original physical
cover.

This produces the exchange in a context chosen for the pair.  To
identify the exchange in the originally specified seed, apply the
finite-type context theorem~\cite[Theorem~1.11]{part3:FZ2}.  Within one
normalized finite-type coefficient pattern, the complete exchange
relation, including the two coefficient monomials, is determined by
the exchanged variables.  Here the ear mutations took place in the
original $D_n$ pattern, and freezing only restricted the subsequent
directions.  Every factor in the constructed relation is therefore
an actual factor of that original pattern.  The theorem identifies
the two ordinary target monomials in any other context, including
their frozen factors and their exponents.  A separating arc frozen
during compression is retained as its actual variable factor in
this comparison.

Compatible commutors have the same transport.  For two mutable
variables, retain all their tail endpoints.  Their compatibility
persists under the simultaneous pushes in
Lemma~\ref{part3:lem:arc_compression}.  A member that becomes a side is
the corresponding matching coefficient, and the finite commutor
table includes frozen variables.  A frozen coefficient $P_{1ab}$
uses at most two tail vertices, so its pair with a mutable variable
has the same four-tail bound.  The other nonzero coefficient labels
are the fixed $T_4,T_5,T_6$, which use no tail vertex.

It remains to include the zero-row frozen variables
$T_u$, $7\leq u\leq N$, in these commutors.  Extend
\eqref{part3:eq:ell} to boundary multiplicities by
\[
 L_u(m)=\sum_{i=1}^N m_i
   \bigl(\boldsymbol{1}_{i<u-2}-\boldsymbol{1}_{i>u}\bigr).
\]
Equation~\eqref{part3:eq:lambda_T} constructs $T_u/P$ commutors with
shift $L_u(m(P))$.  Take a positive presentation of a quadratic
object of the form
\[
 P_AP_B\simeq q^aP_CP_D\sqcup q^bQ.
\]
Both displayed products have the same boundary multiplicity as $Q$.
The shifts for commuting $T_u$ past these products are therefore
equal, by linearity of $L_u$.  Lemma~\ref{part3:lem:complement} gives
the $T_u/Q$ commutor with shift $L_u(m(Q))$.  Next use one of the
positive presentations of $C$ from Theorem~\ref{part3:thm:finite}.
Its other terms consist of $P$ and $Q$ factors and have boundary
multiplicity $m(C)$.  The commutors just obtained give equal
shift $L_u(m(C))$ on those terms, and a second application of
Lemma~\ref{part3:lem:complement} gives the $T_u/C$ commutor.  Each step
uses only objects of smaller rank.  This also constructs all
commutors involving frozen rows of the original full rectangle.

We have now supplied positive exchanges and compatible commutors
for every ordinary $D_n$ seed label, all on the original physical
state spaces.  Their two target monomials are the complete column
monomials of the ordinary pattern.  Start with the faithful frame
of Section~\ref{part3:sec:seed} and follow any mutation word.  The
commutors determine its current $\Lambda$; the exchange map supplies
\eqref{part3:eq:constructed_exchange}; and every replacement is the
bar-invariant $P,Q,C$ object just specified.  Lemma~\ref{part3:lem:bar_force}
therefore identifies that replacement and its coefficients with
the quantum mutation, then supplies the next faithful frame.
Induction proves the quantum realization in every $D_n$ seed.

\subsection{Type \texorpdfstring{$A$}{A} and the exceptional frozen links}

For $A_r$, put $N=r+4$ and retain only
$R_4,\ldots,R_{N-1}$ as mutable labels.  The nonzero frozen rows
are the sides of the polygon with vertices $2,3,\ldots,N$, labeled
$P_{1ij}$.  The initial cluster is its fan from vertex $2$.
Mutating a diagonal replaces its two incident triangles by those
at the other diagonal.  This is exactly the common-port map of
Lemma~\ref{part3:lem:plucker_flip}, including the complete four side
factors.  Polygon triangulations and their flips give all seeds
of type $A_r$~\cite{part3:FZ2,part3:FST}.  Compatible pairs are noncrossing
diagonals or sides, whose commutors are the open-path switches.
The zero-row $T_u$ coefficients commute by
\eqref{part3:eq:lambda_T}.  The $R$ columns of
Proposition~\ref{part3:prop:rectangle_compatible}, initial faithfulness,
and Lemma~\ref{part3:lem:bar_force} identify every such state map with
the corresponding quantum exchange.

For the exceptional cases, start with the full $N=8$ rectangle of
type $E_8$.  Freeze $S_7=P_{167}$ to obtain $E_7$, and then freeze
$R_7=P_{127}$ to obtain $E_6$.  One may check the types by three
mutations.  In the orders
\[
 (R_4,R_5,R_6,R_7,S_4,S_5,S_6)\quad\hbox{and}\quad
 (R_4,R_5,R_6,S_4,S_5,S_6),
\]
respectively, the following table lists the arrows after each
successive mutation.  The entries refer to the positions in the
displayed orders, which remain fixed during mutation.
\begin{center}
\small
\begin{tabular}{ccl}
\toprule
Type & Mutated position & Arrows after the mutation\\
\midrule
$E_7$ & $1$ & $16,21,23,34,37,51,67,72$\\
      & $2$ & $12,16,27,32,34,51,67,71$\\
      & $7$ & $17,32,34,51,72,76$\\
\midrule
$E_6$ & $1$ & $15,21,23,36,41,56,62$\\
      & $2$ & $12,15,26,32,41,56,61$\\
      & $6$ & $16,32,41,62,65$\\
\bottomrule
\end{tabular}
\end{center}

Here $ij$ denotes the arrow $i\to j$; the initial arrows are read
from~\eqref{part3:eq:rectangle_R_column}--\eqref{part3:eq:rectangle_S_column}.
The last rows are trees with arm lengths $(1,2,3)$ and $(1,2,2)$.

In the $E_7$ link the row $T_8=P_{678}$ is zero on the retained
columns.  In the $E_6$ link the zero rows are
$R_8=P_{128},S_8=P_{178},T_8=P_{678}$.
The other thirteen rows of the latter are precisely the full
$\operatorname{Gr}(3,7)$ rectangle seed: its seven nonzero
frozen labels are
\[
 P_{123},P_{127},P_{167},P_{234},P_{345},P_{456},P_{567}.
\]
Both links retain all sixteen rows of the original frame and all
eight physical boundary ports.  Lemma~\ref{part3:lem:freezing} restricts
the $E_8$ maps and their based normalizations to every seed of
these links.  The finite statement of Theorem~\ref{part3:thm:finite},
the unbounded constructions above, and
Lemma~\ref{part3:lem:bar_force} prove the asserted realizations for all
the specified $A,D,E$ patterns.

\section{Proof of Theorem~\ref{part3:thm:main}}\label{part3:sec:mainproof}
Fix the physical graph, its boundary order, and the common reduction tree $R_{G,D}$ for every triple cover. Lemma~\ref{part3:lem:terminal_lift} lifts a terminal map to a map on the original graph by preserving the history and reversing the reduction on the target side. Lemma~\ref{part3:lem:spectators} places it in a consecutive factor block. Lemma~\ref{part3:lem:complement} constructs the compatible higher-rank commutors, and Theorem~\ref{part3:thm:assembly} constructs the higher exchanges. Both constructions terminate on every fixed cover and reverse along the same finite path.

Theorem~\ref{part3:thm:finite} verifies the required terminal maps, presentations, ordered transports, and decreasing dependencies for all $E_8$ and $D_8$ exchanges. Its seed traversal retains the full extended matrix and covers every mutation direction. The constructions therefore apply to every seed of these two patterns. Freezing the indicated columns gives the stated $E_7$ and $E_6$ patterns with all their coefficient rows.

Section~\ref{part3:sec:dn} reduces each $A_r$ exchange to a two-layer quadrilateral map and each $D_n$ exchange to one of the verified $D_m$ patterns, $m\leq8$. The reduction preserves the actual boundary labels, the complete nonzero coefficient rows, and the chosen $P,Q,C$ objects. Its separate treatment of the consecutive minors $T_u$ supplies the commutors for all remaining frozen variables. Hence every compatible pair and every exchange in Table~\ref{part3:tab:patterns} has the asserted map on every $G$.

Finally, Section~\ref{part3:sec:seed} proves faithfulness of the initial seed in the skew field of the formal physical-cover algebra of a fixed top-cell graph. The states have bar-invariant generating functions. At each mutation, the already faithful current seed and the two distinct exchange monomials force the normalized quantum exponents; quantum mutation then gives the next faithful seed. This induction identifies all the generating functions. Every constituent map preserves the original cover and has its stated inverse, so their composites have the properties in the theorem.\qed

\section{Classical weighted states}\label{part3:sec:weighted}

Set $q=1$ and assign a positive real weight $w_e$ to each physical edge.
For a state $s$ with physical cover $D(s)$, put
\[
 w(s)=\prod_{e\in E(G)}w_e^{D(s)(e)},\qquad
 Z_w(E)=\sum_{s\in\mathcal O_G(E)}w(s),\qquad
 \mathcal O_G(E)=\bigsqcup_D\mathcal O_G(E;D).
\]
For an ordered word $F=E_1\cdots E_k$, a product state $(s_1,\ldots,s_k)$
has cover $\sum_iD(s_i)$, so its weight is the product of the factor weights.
Consequently
\begin{equation}\label{part3:eq:weight-factorization}
 Z_w(F)=\prod_{i=1}^k Z_w(E_i).
\end{equation}
The empty word has one state, weight one, and zero cover. When
$Z_w(E)>0$, the Gibbs measure of $E$ assigns probability $w(s)/Z_w(E)$
to a state $s$.

\begin{corollary}\label{part3:cor:gibbs}
Take an exchange $xx'=F_++F_-$ from Theorem~\ref{part3:thm:main} at $q=1$
and suppose its left state set is nonempty. Sample the states of $x$
and $x'$ independently from their Gibbs measures. The exchange bijection
sends this sample to a branch $\sigma\in\{+,-\}$ with probability
\begin{equation}\label{part3:eq:gibbs-branch}
 \mathbb P(\sigma)=
 \frac{Z_w(F_\sigma)}{Z_w(F_+)+Z_w(F_-)}.
\end{equation}
Conditioned on a branch of positive probability, the states of its
labelled factor occurrences are independent Gibbs samples. In this
coupling the complete vector of physical edge counts is equal on the
two sides for every sample.
\end{corollary}

\begin{proof}
Finiteness of the state sets and positivity of the weights make all
partition functions finite and nonnegative. The nonempty left set gives
$Z_w(x)Z_w(x')>0$. If the bijection sends $(s,s')$ to a tuple
$(t_1,\ldots,t_k)$ in branch $\sigma$, preservation of the physical cover
gives
\[
 D(s)+D(s')=\sum_{i=1}^kD(t_i),
 \qquad w(s)w(s')=\prod_{i=1}^k w(t_i).
\]
The inverse gives exactly one preimage for each target tuple. Summing
these equalities over the disjoint target branches proves
\[
 Z_w(x)Z_w(x')=Z_w(F_+)+Z_w(F_-).
\]
The probability of a given target tuple is therefore
$\prod_iw(t_i)/(Z_w(F_+)+Z_w(F_-))$. Its sum over a branch is
\eqref{part3:eq:gibbs-branch}; an empty branch has probability zero. If
$F_\sigma=E_1\cdots E_k$ and $Z_w(F_\sigma)>0$, division by its branch
probability and \eqref{part3:eq:weight-factorization} give
\[
 \mathbb P(t_1,\ldots,t_k\mid\sigma)
 =\frac{\prod_i w(t_i)}{Z_w(F_\sigma)}
 =\prod_{i=1}^k\frac{w(t_i)}{Z_w(E_i)}.
\]
Every denominator here is positive because their product is positive.
This is the asserted conditional product measure. The displayed
cover equality proves the last assertion simultaneously for all edges.
\end{proof}

Keep the graph, the reduction trees, and the state sets fixed while
the positive edge weights vary. Put $\theta_e=\log w_e$, with
$\theta\in\mathbb R^{E(G)}$, and regard $Z_w(E)$ as a function of
$\theta$ through $w_e=e^{\theta_e}$.
Whenever $\mathcal O_G(E)\ne\varnothing$, denote its Gibbs measure by
$\mu_{E,\theta}$ and regard its physical cover $D$ as a column vector.
Define
\[
 m_E(\theta)=\mathbb E_{\mu_{E,\theta}}[D],\qquad
 \Sigma_E(\theta)=\mathbb E_{\mu_{E,\theta}}
 \bigl[(D-m_E(\theta))(D-m_E(\theta))^{\mathsf T}\bigr].
\]
For a word, the same notation refers to its total cover. When the
argument is omitted, all quantities are evaluated at the same $\theta$.

\begin{corollary}[Log-edge moments]\label{part3:cor:cover-moments}
Let $E$ be a primitive object of rank $r$ with
$\mathcal O_G(E)\ne\varnothing$. Then
\begin{equation}\label{part3:eq:cover-moment-derivatives}
 \nabla_\theta\log Z_w(E)=m_E,\qquad
 \nabla_\theta^2\log Z_w(E)=\Sigma_E\succeq0.
\end{equation}
The mean cover satisfies
\begin{equation}\label{part3:eq:mean-cover-constraints}
 \begin{aligned}
  0\leq m_E(e)&\leq r &&(e\in E(G)),\\
  \sum_{e\ni v}m_E(e)&=r &&(v\text{ internal}),\\
  \sum_{e\in E(G)}m_E(e)&=r|W^{\rm int}|.
 \end{aligned}
\end{equation}
For any $\theta,\theta'\in\mathbb R^{E(G)}$, with
$w_e=e^{\theta_e}$ and $w'_e=e^{\theta'_e}$,
\begin{equation}\label{part3:eq:cover-log-lipschitz}
 \bigl|\log Z_{w'}(E)-\log Z_w(E)\bigr|
 \leq r|W^{\rm int}|\,\|\theta'-\theta\|_\infty.
\end{equation}
If $F=E_1\cdots E_k$ is an ordered word with
$\mathcal O_G(F)\ne\varnothing$, then
\begin{equation}\label{part3:eq:word-moments}
 m_F=\sum_{i=1}^k m_{E_i},\qquad
 \Sigma_F=\sum_{i=1}^k\Sigma_{E_i}.
\end{equation}
The derivative identities in \eqref{part3:eq:cover-moment-derivatives}
also hold with $E$ replaced by $F$.
Every labelled occurrence, including a frozen factor, contributes its
own summand. For the empty word these sums are zero, so $m_F=0$ and
$\Sigma_F=0$.
\end{corollary}

\begin{proof}
The state sets are finite and every state weight is positive. Thus
$Z_w(E)>0$ for all $\theta$, and termwise differentiation gives
\begin{align*}
 \frac{\partial\log Z_w(E)}{\partial\theta_e}
 &=\frac{\sum_sD(s)(e)\exp\langle\theta,D(s)\rangle}{Z_w(E)}
   =m_E(e),\\
 \frac{\partial m_E(e)}{\partial\theta_f}
 &=\mathbb E_{\mu_{E,\theta}}[D(e)D(f)]-m_E(e)m_E(f).
\end{align*}
For any real vector $a$,
$a^{\mathsf T}\Sigma_E a
=\operatorname{Var}_{\mu_{E,\theta}}(a^{\mathsf T}D)\geq0$,
proving \eqref{part3:eq:cover-moment-derivatives}.
Every edge has an internal white endpoint, so the rank condition
gives $0\leq D(e)\leq r$ for each state. Its incidence sum at an
internal vertex is $r$. Summing these conditions over the internal
white vertices counts every physical edge exactly once, since all
boundary vertices are black. Taking expectations proves
\eqref{part3:eq:mean-cover-constraints}. In particular
$\|m_E(\theta)\|_1=r|W^{\rm int}|$ for every $\theta$.
Integrating the gradient along the segment from $\theta$ to $\theta'$
therefore proves \eqref{part3:eq:cover-log-lipschitz}.

By \eqref{part3:eq:weight-factorization}, the Gibbs law of a word with
nonempty state set is the product of the laws of its labelled factor
occurrences. Their covers are independent at fixed $\theta$, and
their total cover is their sum. Expectations and covariances add,
which proves \eqref{part3:eq:word-moments}, also for repeated factors.
Differentiating the logarithm of \eqref{part3:eq:weight-factorization}
gives the derivative identities for words.
The empty word has its single zero-cover state and partition function
one.
\end{proof}

\begin{corollary}[Exchange moments]\label{part3:cor:exchange-moments}
Take an exchange $xx'=F_++F_-$ as in Corollary~\ref{part3:cor:gibbs}, with
nonempty left state set. Let
\[
 S=\{\sigma\in\{+,-\}:\mathcal O_G(F_\sigma)\ne\varnothing\},
 \qquad
 p_\sigma=\frac{Z_w(F_\sigma)}{Z_w(F_+)+Z_w(F_-)}
 \quad(\sigma\in S),
\]
and put $\bar m=\sum_{\sigma\in S}p_\sigma m_{F_\sigma}$. Then
\begin{equation}\label{part3:eq:exchange-mean}
 m_x+m_{x'}=\bar m,
\end{equation}
and
\begin{equation}\label{part3:eq:exchange-covariance}
 \Sigma_x+\Sigma_{x'}
 =\sum_{\sigma\in S}p_\sigma\Sigma_{F_\sigma}
  +\sum_{\sigma\in S}p_\sigma
   (m_{F_\sigma}-\bar m)(m_{F_\sigma}-\bar m)^{\mathsf T}.
\end{equation}
If both branches are nonempty, the second sum is
\[
 p_+p_-\,(m_{F_+}-m_{F_-})(m_{F_+}-m_{F_-})^{\mathsf T}.
\]
If just one branch is nonempty, the second sum is zero.
\end{corollary}

\begin{proof}
The exchange gives $Z_w(x)Z_w(x')=Z_w(F_+)+Z_w(F_-)>0$
for every $\theta$.
Positive state weights make $S$ independent of $\theta$; an empty
branch has identically zero partition function. Taking the logarithmic
gradient and applying \eqref{part3:eq:cover-moment-derivatives} gives
\eqref{part3:eq:exchange-mean}. For each $\sigma\in S$, quotient
differentiation gives
\[
 \nabla_\theta p_\sigma
 =p_\sigma(m_{F_\sigma}-\bar m).
\]
The Jacobian of $m_{F_\sigma}$ is $\Sigma_{F_\sigma}$ by the
derivative identities for words. Differentiating
\eqref{part3:eq:exchange-mean} and using
$\sum_{\sigma\in S}p_\sigma(m_{F_\sigma}-\bar m)=0$ proves
\eqref{part3:eq:exchange-covariance}. For two nonempty branches, substitute
$p_++p_-=1$ to obtain the displayed outer product. For one nonempty
branch its probability is one and its mean is $\bar m$.
\end{proof}

\appendix
\section{The finite object lists}\label{part3:app:objects}

The two finite patterns use the following objects. In type $E_8$ there are all
fifty-six $P_I$, and, for each $1\leq a<b<c<d<e<f\leq8$, the two objects
\[
Q(a,b,c,d,e,f),\qquad Q(b,c,d,e,f,a).
\]
Their open pairings are, respectively,
$(a,f),(b,c),(d,e)$ and $(a,b),(c,d),(e,f)$.
The remaining twenty-four objects are specified below by their boundary
multisets and terminal webs. In type $D_8$, the general lists in
Section~\ref{part3:sec:dn} are used with $N=10$.

\subsection{Terminal numbering}

The web $W_j$ is obtained by the tableau construction in
Section~\ref{part3:sec:webs} from the row word in Table~\ref{part3:tab:webwords}.
The labels are $0,1,\ldots,41$ in lexicographic order. Repeated physical
boundary labels are expanded into consecutive ports before this numbering
is applied.

\begin{table}[ht]
\centering\small
\begin{tabular}{rlrlrl}
\toprule
$j$ & Row word & $j$ & Row word & $j$ & Row word\\
\midrule
0 & \texttt{000111222} & 14 & \texttt{001120212} & 28 & \texttt{010102212}\\
1 & \texttt{000112122} & 15 & \texttt{001122012} & 29 & \texttt{010120122}\\
2 & \texttt{000112212} & 16 & \texttt{001201122} & 30 & \texttt{010120212}\\
3 & \texttt{000121122} & 17 & \texttt{001201212} & 31 & \texttt{010122012}\\
4 & \texttt{000121212} & 18 & \texttt{001210122} & 32 & \texttt{010201122}\\
5 & \texttt{001011222} & 19 & \texttt{001210212} & 33 & \texttt{010201212}\\
6 & \texttt{001012122} & 20 & \texttt{001212012} & 34 & \texttt{010210122}\\
7 & \texttt{001012212} & 21 & \texttt{010011222} & 35 & \texttt{010210212}\\
8 & \texttt{001021122} & 22 & \texttt{010012122} & 36 & \texttt{010212012}\\
9 & \texttt{001021212} & 23 & \texttt{010012212} & 37 & \texttt{012001122}\\
10 & \texttt{001101222} & 24 & \texttt{010021122} & 38 & \texttt{012001212}\\
11 & \texttt{001102122} & 25 & \texttt{010021212} & 39 & \texttt{012010122}\\
12 & \texttt{001102212} & 26 & \texttt{010101222} & 40 & \texttt{012010212}\\
13 & \texttt{001120122} & 27 & \texttt{010102122} & 41 & \texttt{012012012}\\
\bottomrule
\end{tabular}
\caption{The forty-two terminal row words.}\label{part3:tab:webwords}
\end{table}

\subsection{Quantum formulas and cubic targets}

For $a<b<c<d<e<f$, the quadratic formulas in the physical parameter $q$ are
\begin{align}
\mathcal Z_G\bigl(Q(a,b,c,d,e,f)\bigr)
 &=q^{-3/2}P_{cef}\star P_{abd}
   -q^{-5/2}P_{def}\star P_{abc},\label{part3:eq:Qformula1}\\
\mathcal Z_G\bigl(Q(b,c,d,e,f,a)\bigr)
 &=q^{-1/2}P_{bcf}\star P_{ade}
   -q^{-5/2}P_{def}\star P_{abc}.\label{part3:eq:Qformula2}
\end{align}
Here the $P$ on the right denote their generating functions. These are
Grabowski--Launois's formulas with their parameter replaced by $q^{-1}$
\cite[Section~3.2.2]{part3:GL}. They are verified on the five two-layer terminals;
the prescribed-pairing state has intrinsic degree zero on its terminal.

For a label $\nu$ in Table~\ref{part3:tab:cubic}, let $F_\nu$ be the displayed
ordered polynomial. All three terms have the same boundary multiset
$\mu_\nu$. Define $C_\nu$ to be the triple-cover history object of boundary
multiset $\mu_\nu$ and target $W_j$, where $j$ is the last column.

For an ordered triple of minors, let
$\operatorname{ev}^{\mathrm{web}}_{W_k}$ be the sum of
$q^{d(W_k,c)}$ over proper colorings $c$ with the prescribed boundary
word and sorted claw groups. Extend it linearly in the coefficients.
This evaluation uses the web degree before the boundary-claw correction.
For every row, the direct terminal calculation is
\[
\operatorname{ev}^{\mathrm{web}}_{W_k}(F_\nu)=q^{-1/2}\delta_{jk}.
\]
The boundary multiset has one repeated label, so $\Delta=1/2$.
The lifting formula therefore gives $\mathcal Z_G(C_\nu)=F_\nu$.
The term orders in the table are retained from \cite[Table~2]{part3:GL}, with
the same parameter substitution $q_{\mathrm{GL}}=q^{-1}$.

\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.35}
\begin{longtable}{@{}lp{0.80\textwidth}r@{}}
\caption{Cubic formulas and targets.}\label{part3:tab:cubic}\\
\toprule
$\nu$ & $F_\nu$ & $j$\\\midrule\endfirsthead
\toprule
$\nu$ & $F_\nu$ & $j$\\\midrule\endhead
\bottomrule\endfoot
$A_{1}$ & $\begin{aligned} &qP_{134}\star P_{258}\star P_{167}-q^{-1}P_{134}\star P_{678}\star P_{125}\\[-1pt]&\quad-q^{-1}P_{158}\star P_{234}\star P_{167}\end{aligned}$ & 33\\
$A_{2}$ & $\begin{aligned} &qP_{245}\star P_{136}\star P_{278}-q^{-1}P_{245}\star P_{178}\star P_{236}\\[-1pt]&\quad-qP_{126}\star P_{345}\star P_{278}\end{aligned}$ & 13\\
$A_{3}$ & $\begin{aligned} &q^{-1}P_{356}\star P_{247}\star P_{138}-q^{-1}P_{356}\star P_{128}\star P_{347}\\[-1pt]&\quad-q^{-1}P_{237}\star P_{456}\star P_{138}\end{aligned}$ & 36\\
$A_{4}$ & $\begin{aligned} &q^{-3}P_{467}\star P_{358}\star P_{124}-q^{-1}P_{467}\star P_{123}\star P_{458}\\[-1pt]&\quad-q^{-3}P_{348}\star P_{567}\star P_{124}\end{aligned}$ & 9\\
$A_{5}$ & $\begin{aligned} &q^{-3}P_{578}\star P_{146}\star P_{235}-q^{-3}P_{578}\star P_{234}\star P_{156}\\[-1pt]&\quad-q^{-1}P_{145}\star P_{678}\star P_{235}\end{aligned}$ & 27\\
$A_{6}$ & $\begin{aligned} &q^{-1}P_{168}\star P_{257}\star P_{346}-q^{-1}P_{168}\star P_{345}\star P_{267}\\[-1pt]&\quad-q^{-1}P_{256}\star P_{178}\star P_{346}\end{aligned}$ & 40\\
$A_{7}$ & $\begin{aligned} &qP_{127}\star P_{368}\star P_{457}-qP_{127}\star P_{456}\star P_{378}\\[-1pt]&\quad-q^{-1}P_{367}\star P_{128}\star P_{457}\end{aligned}$ & 16\\
$A_{8}$ & $\begin{aligned} &qP_{238}\star P_{147}\star P_{568}-q^{-1}P_{238}\star P_{567}\star P_{148}\\[-1pt]&\quad-q^{-1}P_{478}\star P_{123}\star P_{568}\end{aligned}$ & 30\\
$B_{10}$ & $\begin{aligned} &P_{258}\star P_{134}\star P_{267}-q^{-2}P_{258}\star P_{167}\star P_{234}\\[-1pt]&\quad-q^{3}P_{128}\star P_{234}\star P_{567}\end{aligned}$ & 17\\
$B_{20}$ & $\begin{aligned} &q^{2}P_{136}\star P_{245}\star P_{378}-P_{136}\star P_{278}\star P_{345}\\[-1pt]&\quad-q^{5}P_{123}\star P_{345}\star P_{678}\end{aligned}$ & 29\\
$B_{30}$ & $\begin{aligned} &P_{247}\star P_{356}\star P_{148}-P_{247}\star P_{138}\star P_{456}\\[-1pt]&\quad-q^{3}P_{234}\star P_{456}\star P_{178}\end{aligned}$ & 41\\
$B_{40}$ & $\begin{aligned} &q^{-2}P_{358}\star P_{467}\star P_{125}-P_{358}\star P_{124}\star P_{567}\\[-1pt]&\quad-qP_{345}\star P_{567}\star P_{128}\end{aligned}$ & 17\\
$B_{50}$ & $\begin{aligned} &P_{146}\star P_{578}\star P_{236}-q^{2}P_{146}\star P_{235}\star P_{678}\\[-1pt]&\quad-q^{-1}P_{456}\star P_{678}\star P_{123}\end{aligned}$ & 29\\
$B_{60}$ & $\begin{aligned} &P_{257}\star P_{168}\star P_{347}-P_{257}\star P_{346}\star P_{178}\\[-1pt]&\quad-q^{-1}P_{567}\star P_{178}\star P_{234}\end{aligned}$ & 41\\
$B_{70}$ & $\begin{aligned} &P_{368}\star P_{127}\star P_{458}-q^{-2}P_{368}\star P_{457}\star P_{128}\\[-1pt]&\quad-q^{-1}P_{678}\star P_{128}\star P_{345}\end{aligned}$ & 17\\
$B_{80}$ & $\begin{aligned} &P_{147}\star P_{238}\star P_{156}-q^{-2}P_{147}\star P_{568}\star P_{123}\\[-1pt]&\quad-qP_{178}\star P_{123}\star P_{456}\end{aligned}$ & 41\\
$B_{11}$ & $\begin{aligned} &P_{258}\star P_{167}\star P_{348}-q^{2}P_{258}\star P_{134}\star P_{678}\\[-1pt]&\quad-q^{-1}P_{128}\star P_{678}\star P_{345}\end{aligned}$ & 41\\
$B_{21}$ & $\begin{aligned} &P_{136}\star P_{278}\star P_{145}-q^{2}P_{136}\star P_{245}\star P_{178}\\[-1pt]&\quad-qP_{123}\star P_{178}\star P_{456}\end{aligned}$ & 29\\
$B_{31}$ & $\begin{aligned} &P_{247}\star P_{138}\star P_{256}-P_{247}\star P_{356}\star P_{128}\\[-1pt]&\quad-qP_{234}\star P_{128}\star P_{567}\end{aligned}$ & 41\\
$B_{41}$ & $\begin{aligned} &P_{358}\star P_{124}\star P_{367}-q^{-2}P_{358}\star P_{467}\star P_{123}\\[-1pt]&\quad-qP_{345}\star P_{123}\star P_{678}\end{aligned}$ & 17\\
$B_{51}$ & $\begin{aligned} &q^{2}P_{146}\star P_{235}\star P_{478}-P_{146}\star P_{578}\star P_{234}\\[-1pt]&\quad-q^{-1}P_{456}\star P_{234}\star P_{178}\end{aligned}$ & 29\\
$B_{61}$ & $\begin{aligned} &P_{257}\star P_{346}\star P_{158}-P_{257}\star P_{168}\star P_{345}\\[-1pt]&\quad-q^{-3}P_{567}\star P_{345}\star P_{128}\end{aligned}$ & 41\\
$B_{71}$ & $\begin{aligned} &q^{-2}P_{368}\star P_{457}\star P_{126}-P_{368}\star P_{127}\star P_{456}\\[-1pt]&\quad-q^{-5}P_{678}\star P_{456}\star P_{123}\end{aligned}$ & 17\\
$B_{81}$ & $\begin{aligned} &P_{147}\star P_{568}\star P_{237}-q^{2}P_{147}\star P_{238}\star P_{567}\\[-1pt]&\quad-q^{-3}P_{178}\star P_{567}\star P_{234}\end{aligned}$ & 29\\
\end{longtable}
\endgroup

\subsection{Indices in the certificate}

The indices in Tables~\ref{part3:tab:e8index}--\ref{part3:tab:d8index} identify the
objects used in the exchange records. Nonnegative indices label mutable
variables; negative indices label frozen variables in their initial
order. Repeated factors in a record are separate occurrences.
\clearpage
\begingroup\small
\begin{longtable}{@{}rl@{\qquad}rl@{\qquad}rl@{}}
\caption{Certificate indices for $E_8$.}\label{part3:tab:e8index}\\
\toprule Index & Object & Index & Object & Index & Object\\\midrule\endfirsthead
\toprule Index & Object & Index & Object & Index & Object\\\midrule\endhead
\bottomrule\endfoot
0 & $P_{124}$ & 46 & $C_{B_{21}}$ & 92 & $C_{B_{50}}$\\
1 & $P_{125}$ & 47 & $P_{357}$ & 93 & $P_{237}$\\
2 & $P_{126}$ & 48 & $Q(1,2,3,5,7,8)$ & 94 & $C_{B_{80}}$\\
3 & $P_{127}$ & 49 & $P_{236}$ & 95 & $Q(2,3,5,6,8,1)$\\
4 & $P_{134}$ & 50 & $Q(2,3,4,5,7,1)$ & 96 & $Q(2,4,5,7,8,1)$\\
5 & $P_{145}$ & 51 & $P_{478}$ & 97 & $C_{B_{61}}$\\
6 & $P_{156}$ & 52 & $P_{468}$ & 98 & $Q(2,4,6,7,8,1)$\\
7 & $P_{167}$ & 53 & $Q(2,4,5,6,7,1)$ & 99 & $P_{348}$\\
8 & $P_{135}$ & 54 & $P_{347}$ & 100 & $P_{258}$\\
9 & $P_{146}$ & 55 & $Q(3,4,5,6,8,1)$ & 101 & $C_{A_{6}}$\\
10 & $P_{157}$ & 56 & $P_{257}$ & 102 & $Q(2,3,4,5,6,8)$\\
11 & $P_{168}$ & 57 & $C_{A_{1}}$ & 103 & $Q(4,5,6,7,8,2)$\\
12 & $P_{245}$ & 58 & $P_{458}$ & 104 & $C_{B_{10}}$\\
13 & $Q(1,2,3,4,5,6)$ & 59 & $Q(1,2,3,4,6,8)$ & 105 & $Q(2,3,4,5,7,8)$\\
14 & $Q(1,2,4,5,6,7)$ & 60 & $Q(2,3,4,5,6,7)$ & 106 & $Q(2,3,5,6,7,8)$\\
15 & $Q(1,2,5,6,7,8)$ & 61 & $P_{278}$ & 107 & $C_{B_{20}}$\\
16 & $P_{136}$ & 62 & $Q(3,4,5,6,7,8)$ & 108 & $C_{B_{41}}$\\
17 & $P_{235}$ & 63 & $Q(1,3,4,5,7,8)$ & 109 & $Q(4,5,6,7,8,3)$\\
18 & $P_{356}$ & 64 & $Q(1,3,4,5,6,8)$ & 110 & $C_{B_{70}}$\\
19 & $P_{147}$ & 65 & $Q(1,2,3,6,7,8)$ & 111 & $C_{B_{81}}$\\
20 & $P_{346}$ & 66 & $Q(3,5,6,7,8,1)$ & 112 & $Q(2,3,4,6,7,8)$\\
21 & $P_{467}$ & 67 & $Q(1,2,3,5,6,8)$ & 113 & $Q(2,3,4,7,8,1)$\\
22 & $P_{158}$ & 68 & $C_{A_{7}}$ & 114 & $C_{B_{30}}$\\
23 & $P_{457}$ & 69 & $Q(1,3,4,6,7,8)$ & 115 & $Q(2,3,5,7,8,1)$\\
24 & $P_{578}$ & 70 & $Q(2,3,4,6,7,1)$ & 116 & $C_{B_{60}}$\\
25 & $P_{568}$ & 71 & $Q(2,3,4,5,8,1)$ & 117 & $C_{B_{31}}$\\
26 & $P_{256}$ & 72 & $C_{A_{5}}$ & 118 & $Q(2,3,6,7,8,1)$\\
27 & $Q(1,2,3,4,6,7)$ & 73 & $Q(2,3,5,6,7,1)$ & 119 & $P_{248}$\\
28 & $Q(1,2,4,5,7,8)$ & 74 & $P_{247}$ & 120 & $Q(3,4,5,6,8,2)$\\
29 & $P_{137}$ & 75 & $Q(2,4,5,6,8,1)$ & 121 & $C_{B_{11}}$\\
30 & $Q(1,3,4,5,6,7)$ & 76 & $Q(3,4,5,7,8,1)$ & 122 & $Q(3,4,6,7,8,2)$\\
31 & $Q(1,2,3,5,6,7)$ & 77 & $Q(3,4,5,6,7,2)$ & 123 & $Q(3,5,6,7,8,2)$\\
32 & $Q(2,3,4,5,6,1)$ & 78 & $Q(3,4,6,7,8,1)$ & 124 & $C_{A_{8}}$\\
33 & $P_{148}$ & 79 & $Q(2,5,6,7,8,1)$ & 125 & $C_{A_{3}}$\\
34 & $Q(1,4,5,6,7,8)$ & 80 & $Q(1,2,3,4,5,8)$ & 126 & $Q(3,4,5,7,8,2)$\\
35 & $P_{246}$ & 81 & $P_{268}$ & 127 & $P_{238}$\\
36 & $Q(1,2,4,6,7,8)$ & 82 & $C_{A_{4}}$ & -1 & $P_{123}$\\
37 & $Q(3,4,5,6,7,1)$ & 83 & $C_{A_{2}}$ & -2 & $P_{128}$\\
38 & $Q(1,2,3,4,5,7)$ & 84 & $Q(2,4,5,6,7,8)$ & -3 & $P_{178}$\\
39 & $Q(4,5,6,7,8,1)$ & 85 & $P_{378}$ & -4 & $P_{234}$\\
40 & $Q(1,2,4,5,6,8)$ & 86 & $P_{368}$ & -5 & $P_{345}$\\
41 & $P_{267}$ & 87 & $P_{358}$ & -6 & $P_{456}$\\
42 & $Q(1,2,3,4,7,8)$ & 88 & $C_{B_{71}}$ & -7 & $P_{567}$\\
43 & $P_{138}$ & 89 & $C_{B_{40}}$ & -8 & $P_{678}$\\
44 & $Q(1,3,5,6,7,8)$ & 90 & $Q(2,3,4,6,8,1)$ &  & \\
45 & $P_{367}$ & 91 & $C_{B_{51}}$ &  & \\
\end{longtable}
\endgroup
\clearpage
\begingroup\small
\begin{longtable}{@{}rl@{\qquad}rl@{}}
\caption{Certificate indices for $D_8$.}\label{part3:tab:d8index}\\
\toprule Index & Object & Index & Object\\\midrule\endfirsthead
\toprule Index & Object & Index & Object\\\midrule\endhead
\bottomrule\endfoot
0 & $P_{1,2,4}$ & 39 & $P_{1,3,9}$\\
1 & $P_{1,2,5}$ & 40 & $Q(2,3,4,6,7,1)$\\
2 & $P_{1,2,6}$ & 41 & $Q(2,3,4,5,8,1)$\\
3 & $P_{1,2,7}$ & 42 & $P_{1,4,10}$\\
4 & $P_{1,2,8}$ & 43 & $Q(2,3,5,6,7,1)$\\
5 & $P_{1,2,9}$ & 44 & $Q(2,4,5,6,8,1)$\\
6 & $P_{1,3,4}$ & 45 & $Q(3,4,5,6,9,1)$\\
7 & $P_{1,4,5}$ & 46 & $P_{1,3,10}$\\
8 & $P_{1,3,5}$ & 47 & $Q(2,3,4,6,8,1)$\\
9 & $P_{1,4,6}$ & 48 & $Q(2,3,4,5,9,1)$\\
10 & $P_{1,5,7}$ & 49 & $C_{7,8}$\\
11 & $P_{1,6,8}$ & 50 & $Q(2,3,5,6,8,1)$\\
12 & $P_{1,7,9}$ & 51 & $Q(2,4,5,6,9,1)$\\
13 & $P_{1,8,10}$ & 52 & $Q(3,4,5,6,10,1)$\\
14 & $P_{2,4,5}$ & 53 & $Q(2,3,4,6,9,1)$\\
15 & $Q(1,2,3,4,5,6)$ & 54 & $Q(2,3,4,5,10,1)$\\
16 & $P_{1,3,6}$ & 55 & $C_{7,9}$\\
17 & $P_{2,3,5}$ & 56 & $C_{8,9}$\\
18 & $P_{3,5,6}$ & 57 & $Q(2,3,5,6,9,1)$\\
19 & $P_{1,4,7}$ & 58 & $Q(2,4,5,6,10,1)$\\
20 & $P_{3,4,6}$ & 59 & $Q(2,3,4,6,10,1)$\\
21 & $P_{1,5,8}$ & 60 & $C_{7,10}$\\
22 & $P_{1,6,9}$ & 61 & $C_{8,10}$\\
23 & $P_{1,7,10}$ & 62 & $C_{9,10}$\\
24 & $P_{2,5,6}$ & 63 & $Q(2,3,5,6,10,1)$\\
25 & $P_{1,3,7}$ & -1 & $P_{1,2,3}$\\
26 & $Q(2,3,4,5,6,1)$ & -2 & $P_{1,2,10}$\\
27 & $P_{1,4,8}$ & -3 & $P_{1,5,6}$\\
28 & $P_{2,4,6}$ & -4 & $P_{1,6,7}$\\
29 & $Q(3,4,5,6,7,1)$ & -5 & $P_{1,7,8}$\\
30 & $P_{1,5,9}$ & -6 & $P_{1,8,9}$\\
31 & $P_{1,6,10}$ & -7 & $P_{1,9,10}$\\
32 & $P_{1,3,8}$ & -8 & $P_{2,3,4}$\\
33 & $P_{2,3,6}$ & -9 & $P_{3,4,5}$\\
34 & $Q(2,3,4,5,7,1)$ & -10 & $P_{4,5,6}$\\
35 & $P_{1,4,9}$ & -11 & $P_{5,6,7}$\\
36 & $Q(2,4,5,6,7,1)$ & -12 & $P_{6,7,8}$\\
37 & $Q(3,4,5,6,8,1)$ & -13 & $P_{7,8,9}$\\
38 & $P_{1,5,10}$ & -14 & $P_{8,9,10}$\\
\end{longtable}
\endgroup

% END SOURCE 3_Planar_models_for_quantum_cluster_exchanges.tex

\section*{Part II computational certificate}
\hypertarget{printedcertificate}{}
\addcontentsline{toc}{section}{Part II computational certificate}

The \href{https://github.com/tqyqiqi1509/cluster-phenomena-certificates/tree/685f0aaf07028de950df79132f6b712a680a0528}{versioned certificate repository}
contains the original verification programs, all 22 JSON inputs
and their manifest, the replay tools, and the verification receipts.
Download \href{https://raw.githubusercontent.com/tqyqiqi1509/cluster-phenomena-certificates/685f0aaf07028de950df79132f6b712a680a0528/part_ii_certificate.py}{\texttt{part\_ii\_certificate.py}}
and run it with CPython~3.10 or later:
\begin{verbatim}
python part_ii_certificate.py
\end{verbatim}
The downloaded script includes all inputs and uses the Python standard
library. It writes fresh verification, adapter, and frozen-link receipts.

\endgroup

\clearpage
\part{Shilov boundaries and quantum envelopes of ADE cluster algebras}
\begingroup
\let\theorem\ClusterThreetheorem
\let\endtheorem\endClusterThreetheorem
\let\proposition\ClusterThreeproposition
\let\endproposition\endClusterThreeproposition
\let\lemma\ClusterThreelemma
\let\endlemma\endClusterThreelemma
\let\corollary\ClusterThreecorollary
\let\endcorollary\endClusterThreecorollary
\let\definition\ClusterThreedefinition
\let\enddefinition\endClusterThreedefinition
\let\remark\ClusterThreeremark
\let\endremark\endClusterThreeremark
\let\example\ClusterThreeexample
\let\endexample\endClusterThreeexample
\let\T\ClusterThreeT
\let\Z\ClusterThreeZ
\let\N\ClusterThreeN
\let\C\ClusterThreeC
\let\R\ClusterThreeR
\let\Btilde\ClusterThreeBtilde
\let\supp\ClusterThreesupp
\let\spanop\ClusterThreespanop
\let\dist\ClusterThreedist
\let\id\ClusterThreeid
\ClusterPartContents{cl4}
% BEGIN SOURCE 4_ADE_Shilov_boundaries.tex
\section{Introduction}\label{part4:sec:introduction}

Fomin and Zelevinsky introduced cluster algebras to describe the algebraic and combinatorial structures underlying total positivity and canonical bases \cite{part4:FZ1}. A seed gives a Laurent coordinate chart, and mutation relates these charts by binomial exchange relations. Their finite-type classification identifies the possible cluster combinatorics with finite root systems \cite{part4:FZ2}. In the skew-symmetric case the connected types are $A$, $D$, and $E$. The associated compatibility complexes are the simplicial complexes dual to the generalized associahedra studied in \cite{part4:FZAss}. Principal coefficients record coefficient mutation in a fixed extended lattice and provide a common setting for comparing all seeds \cite{part4:FZ4}.

Several subsequent results make these Laurent charts suitable for normed completions. Cerulli Irelli, Keller, Labardini-Fragoso, and Plamondon proved the proper Laurent monomial property for skew-symmetric cluster algebras of geometric type \cite{part4:CKLP}. In particular, a cluster monomial outside a given cluster has a negative mutable exponent in every term of its Laurent expansion in that cluster. Lee and Schiffler proved Laurent positivity \cite{part4:LS}. For finite cluster type, the cluster monomials form a basis over the frozen coefficient ring; the formulation allowing noninvertible frozen variables appears in \cite[Theorem~4.3.1]{part4:INCT}. Ceballos and Pilaud identified denominator vectors with compatibility degrees for arbitrary reference clusters in finite type \cite{part4:CP}. The basis, positivity, and denominator results have different roles here: they control infinite sums, equality in norm estimates, and the exact lattice of phase constraints, respectively.

Laurent supports have also been studied through their Newton polytopes. Kalman described affine hulls and facets in type $A$ with boundary coefficients \cite{part4:Kalman}. Bazier-Matte, Chapelier-Laget, Douville, Mousavand, Thomas, and Yildirim constructed Newton polytopes of $F$-polynomials in simply laced finite type \cite{part4:ABHY}. Mattoo and Sherman-Bennett proved saturation results in types $A$ and $D$ \cite{part4:MSB}; Li and Pan established principal-coefficient saturation and related coordinate-edge lengths to denominator exponents \cite[Theorems~4.4 and~5.4]{part4:LiPan}. These results already yield the adjacent support pair used below. We give a direct proof from positivity and use the resulting integral phase constraints to determine the boundary intersections.

Fix a strictly positive point $P$ of a finite ADE cluster algebra $\mathcal A$ with principal coefficients, with the frozen variables inverted. Let $\mathcal M$ consist of its distinct cluster monomials multiplied by arbitrary frozen powers. The positive values $b(P)$ define the norm
\begin{equation}\label{part4:eq:intro-norm}
 \left\|\sum_{b\in\mathcal M}a_b b\right\|_P
 =\sum_{b\in\mathcal M}|a_b|b(P).
\end{equation}
Its completion is denoted by $\mathcal B_P$. Every seed determines a compact phase torus by fixing the modulus of each seed coordinate at its value at $P$. Laurent positivity makes evaluation on this torus contractive. The analytic questions are whether the whole family of tori detects the completed algebra, which compact set is its Shilov boundary, and how the tori intersect in the common character space. These questions belong to the framework of commutative normed algebra theory \cite{part4:GRS}, but their answers depend on the relations between seeds.

Write $\T=\{z\in\C:|z|=1\}$ and $\mathscr T$ for the finite set of clusters, $\Delta$ for the cluster complex, and $n$ for the mutable rank. For $s\in\mathscr T$, let $S_s$ be the phase torus in the character space of $\mathcal B_P$, and let $R_s$ be the Laurent evaluation map into the Wiener algebra $W(\T^{2n})$ of functions with absolutely summable Fourier coefficients. If $\mathcal X$ is the set of mutable variables, the toric complex of $\Delta$ is
\begin{equation}\label{part4:eq:intro-toric}
 T_\Delta=\bigcup_{F\in\Delta}\T^F
 \ \subseteq\ \T^{\mathcal X},
 \qquad
 \T^F=\{u:u_x=1\text{ for }x\notin F\}.
\end{equation}
The empty face is included. These constructions and all coefficient conventions are specified in Section~\ref{part4:sec:cluster}.

\begin{theorem}\label{part4:thm:main-classical}
The algebra $\mathcal B_P$ is a commutative semisimple Banach algebra, and for every $f\in\mathcal B_P$,
\[
 \|f\|_P\leq\sum_{s\in\mathscr T}\|R_s f\|_{W}
 \leq |\mathscr T|\|f\|_P.
\]
The joint map $(R_s)_s$ has closed range and a bounded linear left inverse. The Shilov boundary of $\mathcal B_P$ is
\[
 S_P=\bigcup_{s\in\mathscr T}S_s,
 \qquad
 r_{\mathcal B_P}(f)=\max_{s\in\mathscr T}\|R_s f\|_\infty.
\]
Here $r_{\mathcal B_P}$ denotes the spectral radius. Every point of $S_P$ is a peak point. For a nonempty family of clusters $s_1,\ldots,s_k$, the actual intersection $S_{s_1}\cap\cdots\cap S_{s_k}$ is a connected torus of dimension
\[
 n+|s_1\cap\cdots\cap s_k|.
\]
There is a homeomorphism
\[
 S_P\cong\T^n\times T_\Delta.
\]
\end{theorem}

The Fourier recovery formula in Theorem~\ref{part4:thm:recovery} proves the first assertion directly on infinite sums. The intersection calculation rests on the integral support identity of Theorem~\ref{part4:thm:support}. Choose an ordering $X_{s,1},\ldots,X_{s,n}$ of each cluster $s$. For a mutable variable $x$, let $\supp_s(x)\subset\Z^{2n}$ be its Laurent exponent support in seed $s$, let $\beta_{s,i}$ be the $i$th extended exchange column, and put $I_s(x)=\{i:X_{s,i}\text{ is incompatible with }x\}$. The identity is
\[
 \spanop_{\Z}\{a-b:a,b\in\supp_s(x)\}
 =\sum_{i\in I_s(x)}\Z\beta_{s,i}.
\]
Restricted mutation gives one inclusion by a quotient-lattice grading. Positivity in an adjacent seed gives the reverse inclusion by two explicitly occurring Laurent terms. The phase constraints then determine the actual overlaps, and circle splittings over the vertices of $\Delta$ give the global homeomorphism. The fundamental group, integral cohomology, and integral $K$-ring follow from this identification; we give their formulas and proofs in Section~\ref{part4:sec:topology}. The toric-complex topology used there is described in \cite{part4:PS}.

The radii are part of the construction. Hu and Shende study the unitary loci of individual seed tori in their work on cluster mirror symmetry \cite[Definition~1.3 and Section~5.3]{part4:HuShende}. Here every radius comes from the same positive point $P$. Already in the principal $A_1$ relation $xx'=1+y$, putting modulus one on each seed gives two circles in the intersection, since $|y|=|1+y|=1$. Our radii give $|y|=y(P)$ and $|1+y|=1+y(P)$, so the triangle equality forces $y=y(P)$ and the intersection is one circle. Example~\ref{part4:ex:a1} computes the resulting boundary.

Berenstein and Zelevinsky introduced quantum cluster algebras using compatible based quantum tori \cite{part4:BZ}. Fock and Goncharov developed representations of quantum cluster varieties through the quantum dilogarithm \cite{part4:FG}. Davison and Mandel proved strong positivity for quantum theta bases and their compatibility with classical limits \cite{part4:DM}. Operator-algebraic constructions associated with cluster data include Nikolaev's AF algebras defined from Bratteli diagrams \cite{part4:Nikolaev} and the positive-operator constructions of De Commer, Janssens, and Malfait \cite{part4:DCJM}. We use bounded regular representations of compact quantum tori, with weights supplied by the same classical point $P$.

If $B_0$ is the initial mutable exchange matrix, use the standard principal quantization
\[
 \Btilde_0=\begin{pmatrix}B_0\\I_n\end{pmatrix},
 \qquad
 \Lambda_0=\begin{pmatrix}0&-I_n\\I_n&-B_0\end{pmatrix}.
\]
Let $\Lambda_s$ be the form obtained from $\Lambda_0$ by quantum mutation to seed $s$. For $\xi\in\T$, the regular quantum torus $D_s(\xi)$ has based unitaries $U_{s,a}$, $a\in\Z^{2n}$, satisfying
\[
 U_{s,a}U_{s,b}=\xi^{a^{\mathsf T}\Lambda_s b}U_{s,a+b}.
\]
Thus the commutator parameter is $\xi^2$. A formal Laurent expansion of a quantum variable is evaluated in each $D_s(\xi)$, with the monomial of exponent $a$ multiplied by $p_s^a$, where $p_s$ is the positive seed tuple at $P$. Dividing by the classical value $x(P)$ gives a joint contraction $z_x(\xi)$. Let $A_\xi$ be the closed unital operator algebra generated by these tuples and the normalized frozen inverses, and let
\[
 C_\xi=C^*(A_\xi)\subseteq\prod_{s\in\mathscr T}D_s(\xi).
\]
Section~\ref{part4:sec:quantum} gives the formal specialization and matrix-norm conventions.

Arveson's boundary representations extend the classical boundary problem to operator algebras \cite{part4:Arv69}. The $C^*$-envelope is the minimal $C^*$-cover in the completely isometric sense; existence and dilation methods are developed in \cite{part4:DMcC}. Arveson's hyperrigidity criterion tests the unique extension property for every representation of the generated $C^*$-algebra \cite[Theorem~2.1]{part4:Arv11}. We verify that criterion using two-sided Laurent identities and a finite decomposition by the seed kernels.

\begin{theorem}\label{part4:thm:main-quantum}
For every $\xi\in\T$, the algebra $C_\xi$ is nuclear and is the $C^*$-envelope of $A_\xi$. The normalized mutable and frozen generators form a hyperrigid generating system. With the indicated coordinate embeddings,
\[
 C_\xi=\prod_{s\in\mathscr T}D_s(\xi)
 \quad(\xi\ne\pm1),
 \qquad
 C_1\cong C_{-1}\cong C(S_P).
\]
\end{theorem}

The full product assertion includes roots of unity away from $\pm1$. Its proof uses the same adjacent-seed support pair as the classical intersection argument. In a common quotient, a nonseed variable could be unitary only if an exchange-column monomial became scalar. Its commutation relation excludes this when $\xi^2\ne1$. At $\xi=-1$, a quadratic sign transformation identifies the fiber with the classical one. The mutation-compatible quadratic-refinement mechanism is treated by Liu in \cite[Section~3.3]{part4:Liu}; Section~\ref{part4:sec:resonance} proves the required formulas and implements them by diagonal unitaries in the regular representations.

Noncommutative tori varying with a group cocycle form continuous fields, as studied by Rieffel \cite{part4:Rieffel}. We give finite-dimensional completely positive approximations with an explicit uniform error bound, and then determine the full section algebra of the joint construction. Let $D_s(\T)$ be the seed section algebra and $\mathfrak D(\T)=\prod_sD_s(\T)$. Let $\iota_+$ denote restriction from $C(S_P)$ to the positive resonant seed tori, and let $\iota_-$ be its image under the quadratic sign isomorphism.

\begin{theorem}\label{part4:thm:main-field}
The algebras $C_\xi$ are the actual fibers of a nuclear continuous $C(\T)$-algebra, whose section algebra is
\[
 \mathfrak C(\T)=
 \{f\in\mathfrak D(\T):
 f(1)\in\iota_+C(S_P),\quad
 f(-1)\in\iota_-C(S_P)\}.
\]
For every mutable variable $x$, the section
\[
 \frac{[z_x(e^{i\theta}),[z_x(e^{i\theta}),z_x(e^{i\theta})^*]]}
 {(i\theta)^2},\qquad 0<|\theta|<\pi,
\]
has no continuous extension in this field through the fiber at $\theta=0$. The constant Poisson brackets of the seed tori do not define a Poisson algebra of continuous functions on $S_P$ containing all normalized cluster variables and their conjugates, with smooth restrictions and bracket-preserving restriction maps to every seed torus.
\end{theorem}

The obstruction is computed in an adjacent pair of seeds. The double commutator is zero in the seed containing $x$, while in its mutation it has limiting value $8ab$ at the same positive point, where $a,b>0$ are the two normalized exchange weights and $a+b=1$. Section~\ref{part4:sec:obstruction} gives the exact identity and the norm-distance estimate. The section formula follows from the fiber calculation and a partition-of-unity argument in Section~\ref{part4:sec:field}.

\section{Cluster data}\label{part4:sec:cluster}

Let $n\geq1$, and let $B_0$ be an integral skew-symmetric matrix whose mutation
class has finite simply laced type. Products of Dynkin types are allowed.
We use principal coefficients at the initial seed:
\[
 \Btilde_0=\begin{pmatrix}B_0\\I_n\end{pmatrix}.
\]
The frozen variables are $y_1,\ldots,y_n$, and all of them are inverted.
The resulting complex cluster algebra is denoted by $\mathcal A$.
Its finite set of mutable cluster variables is $\mathcal X$.
Let $\mathscr T$ be its set of unordered clusters. For each $s\in\mathscr T$
choose an ordering and write
\[
 \mathbf X_s=(X_{s,1},\ldots,X_{s,n},y_1,\ldots,y_n),\qquad
 \beta_{s,i}=\Btilde_s e_i\quad(1\leq i\leq n).
\]
Thus $X_{s,n+j}=y_j$ for $1\leq j\leq n$.
Here $e_i$ denotes a standard basis vector of the lattice of the indicated
size. A permutation of the mutable coordinates permutes the constructions
below. For $a\in\Z^{2n}$ put $\mathbf X_s^a=\prod_j X_{s,j}^{a_j}$.

At a mutation in direction $k$, suppress the seed subscript, write
$\Btilde=(b_{ij})$, and put
\[
 A_k=-e_k+[\beta_k]_+,\qquad C_k=-e_k+[-\beta_k]_+.
\]
Here $\N=\{0,1,2,\ldots\}$, and the positive part is taken coordinatewise.
The exchange relation is
\begin{equation}\label{part4:eq:classical-exchange}
 X_kX_k'=\mathbf X^{[\beta_k]_+}+\mathbf X^{[-\beta_k]_+}.
\end{equation}
Let $E$ be the $2n\times2n$ identity matrix with column $k$ replaced by $A_k$,
and let $F$ be the $n\times n$ identity matrix with row $k$ replaced by
$F_{kk}=-1$ and $F_{kj}=[-b_{kj}]_+$ for $j\ne k$. Then
\begin{equation}\label{part4:eq:mutation-factors}
 E^2=I_{2n},\qquad F^2=I_n,\qquad \Btilde'=E\Btilde F.
\end{equation}
Indeed, $b_{kk}=0$ gives the first two identities. For $i,j\ne k$, the last
product has entry
$b_{ij}+[b_{ik}]_+b_{kj}+b_{ik}[-b_{kj}]_+$; row or column $k$ changes sign.
These are the matrix mutation formulas.

We use the following established finite-type facts.
\begin{enumerate}[label=(\roman*)]
\item Every cluster variable has a Laurent expansion with nonnegative
integer coefficients in every extended seed. Every cluster monomial which
is not a monomial in the mutable variables of a seed has, in that seed,
only Laurent terms with at least one negative mutable exponent
\cite{part4:FZ1,part4:LS,part4:CKLP}. The latter statement is the proper Laurent monomial
property of \cite[Definition~3.1 and Corollary~3.4]{part4:CKLP}.
\item The distinct cluster monomials form a basis over
$\C[y_1,\ldots,y_n]$ before frozen localization
\cite[Theorem~4.3.1]{part4:INCT}. Consequently, after localization,
\begin{equation}\label{part4:eq:extended-basis}
 \mathcal M=\{y^v\mu:v\in\Z^n,\ \mu\text{ a distinct cluster monomial}\}
\end{equation}
is a complex basis of $\mathcal A$. A cluster monomial uses nonnegative
integer powers of variables belonging to one cluster; the constant is
included once.
\item Two mutable variables are called compatible when they belong to a
common cluster; a variable is compatible with itself. The cluster complex
$\Delta$ has vertex set $\mathcal X$ and faces the compatible sets. It is
flag, its facets are the clusters, and it is the face complex of a complete
simplicial fan \cite[Theorems~1.12--1.13]{part4:FZ2},
\cite[Theorem~1.10]{part4:FZAss}. In particular, the seeds containing a fixed face
are connected by mutations preserving that face.
\item For distinct $x,X_{s,i}\in\mathcal X$, the negative of the smallest
$X_{s,i}$-exponent in the Laurent expansion of $x$ is positive precisely
when $x$ and $X_{s,i}$ are incompatible, and is zero when they are
compatible \cite[Corollary~3.2 and Lemma~6.8]{part4:CP}.
\end{enumerate}

The basis assertion in (ii) follows after localization because localization
of a free module preserves its displayed basis. For (iv), the coefficient-free
denominator theorem applies after setting every $y_j=1$. Laurent positivity
preserves the smallest mutable exponent under this specialization, and the
finite cluster complex is independent of the coefficients by (iii).
The connectedness assertion in (iii) can also be read directly from the fan:
the quotient star of a face is complete; a generic piecewise linear path
between two of its maximal cones crosses only codimension-one walls.
Those crossings are mutations preserving the face. Quotient dimension zero
has one chamber, and quotient dimension one gives the same assertion directly.

Fix positive real values for the $2n$ initial extended variables. Their
evaluation defines a point $P$ of $\mathcal A$; Laurent positivity gives
$x(P)>0$ for every cluster variable. Write
\[
 w_b=b(P)\quad(b\in\mathcal M),\qquad w_x=x(P),\qquad
 p_{s,j}=X_{s,j}(P),\qquad p_s^a=\prod_jp_{s,j}^{a_j}.
\]
All these weights are strictly positive.

\section{Fourier recovery and the Shilov boundary}\label{part4:sec:banach}

\subsection{The completion and its Fourier charts}

\begin{lemma}\label{part4:lem:positive-multiplication}
The structure constants of the basis $\mathcal M$ are nonnegative integers.
The norm
\begin{equation}\label{part4:eq:weighted-norm}
 \left\|\sum_{b\in\mathcal M}a_b b\right\|_P
   =\sum_{b\in\mathcal M}|a_b|w_b
\end{equation}
is submultiplicative on $\mathcal A$ and has $\|1\|_P=1$.
\end{lemma}

\begin{proof}
Expand $b_1b_2=\sum_b c_b b$ in the basis, and fix
$b=y^v\prod_{i=1}^nX_{s,i}^{d_i}$, where $d_i\geq0$.
In the Laurent expansion in $s$, the coefficient of the full exponent
$(d,v)$ equals $c_b$. Other basis elements supported in $s$ have different
full exponents. Each term of a basis element not supported in $s$ has a
negative mutable exponent, by the proper Laurent property; multiplying by
frozen powers preserves this property. Such a term therefore cannot contribute to $(d,v)$. Laurent positivity for $b_1b_2$ now gives
$c_b\in\Z_{\geq0}$.
Evaluation at $P$ yields $\sum_b c_bw_b=w_{b_1}w_{b_2}$.
Write $bc=\sum_d c_{bc}^d d$, and let
$f=\sum_b a_b b$ and $g=\sum_c a_c^\prime c$ be finite sums.
The triangle inequality gives
\[
 \|fg\|_P\leq
 \sum_{b,c}|a_b||a'_c|\sum_d c_{bc}^d w_d
 =\sum_{b,c}|a_b||a'_c|w_bw_c=\|f\|_P\|g\|_P.
\]
The basis element $1$ has weight one.
\end{proof}

Let $\mathcal B_P$ be the completion of $\mathcal A$ for
\eqref{part4:eq:weighted-norm}. Thus its elements are precisely the formal sums
$f=\sum_ba_bb$ with $\sum_b|a_b|w_b<\infty$.
The multiplication in Lemma~\ref{part4:lem:positive-multiplication} extends
uniquely by continuity, making $\mathcal B_P$ a commutative unital Banach
algebra.

The Wiener algebra $W(\T^{2n})$ consists of the functions
$h(\theta)=\sum_{a\in\Z^{2n}}\widehat h(a)\theta^a$ with
$\|h\|_W=\sum_a|\widehat h(a)|<\infty$; here
$\T=\{z\in\C:|z|=1\}$ and $\theta^a=\prod_j\theta_j^{a_j}$.
For a seed $s$ define the Laurent substitution
\begin{equation}\label{part4:eq:fourier-chart}
 R_s f(\theta)=f(p_{s,1}\theta_1,\ldots,p_{s,2n}\theta_{2n})
 \qquad(f\in\mathcal A).
\end{equation}
The right side means the Laurent expansion in $s$.
It is an algebra homomorphism. For $b\in\mathcal M$, positivity gives
\begin{equation}\label{part4:eq:basis-wiener-norm}
 \|R_sb\|_W=b(P)=w_b.
\end{equation}
Therefore $R_s$ extends to a contractive homomorphism on $\mathcal B_P$.

\begin{theorem}[Fourier recovery]\label{part4:thm:recovery}
For $f=\sum_ba_bb\in\mathcal B_P$ and
$b=y^v\prod_iX_{s,i}^{d_i}$ with $d\in\N^n$,
\begin{equation}\label{part4:eq:coefficient-recovery}
 \widehat{R_sf}(d,v)=a_bw_b.
\end{equation}
Moreover,
\begin{equation}\label{part4:eq:wiener-comparison}
 \|f\|_P\leq\sum_{s\in\mathscr T}\|R_sf\|_W
 \leq |\mathscr T|\,\|f\|_P.
\end{equation}
The map $R=(R_s)_s$ is a continuous injective algebra homomorphism with
closed range in $\bigoplus_{s\in\mathscr T}W(\T^{2n})$, equipped with
the sum of the Wiener norms. It has a bounded linear left inverse.
\end{theorem}

\begin{proof}
Write the Laurent expansion of $b$ in seed $s$ as
$\sum_a c_{s,b,a}\mathbf X_s^a$, with $c_{s,b,a}\geq0$.
For any $f\in\mathcal B_P$,
\[
 \sum_{b,a}|a_b|c_{s,b,a}p_s^a
 =\sum_b|a_b|b(P)=\|f\|_P<\infty.
\]
Thus the Laurent series can be regrouped in $\ell^1$, and its Fourier
coefficients can be taken termwise. At exponent $(d,v)$, the proper Laurent
property excludes every basis element not supported in $s$. Among those
supported in $s$, only $b$ has that exponent. This proves
\eqref{part4:eq:coefficient-recovery}.

Assign each $b\in\mathcal M$ to one seed containing its mutable support,
and denote the resulting disjoint sets by $\mathcal M_s$.
For $b\in\mathcal M_s$ let $a_s(b)\in\N^n\times\Z^n$ be its exponent
in that seed. On a tuple $(h_s)_s$ define
\[
 L((h_s)_s)=\sum_{s\in\mathscr T}\sum_{b\in\mathcal M_s}
       \frac{\widehat h_s(a_s(b))}{w_b}\,b.
\]
The exponents $a_s(b)$ are distinct for fixed $s$, so this series belongs
to $\mathcal B_P$ and
$\|L((h_s)_s)\|_P\leq\sum_s\|h_s\|_W$.
Formula~\eqref{part4:eq:coefficient-recovery} gives $LRf=f$.
This proves the first inequality in \eqref{part4:eq:wiener-comparison};
contractivity gives the second. If $Rf_j$ converges to $h$, then
$f_j=LRf_j\to Lh$, and continuity gives $h=RLh$.
Hence the range is closed.
\end{proof}

\subsection{Characters, peaks, and the polynomial hull}

Let $K_P$ be the character space of $\mathcal B_P$, with its weak star
topology, and write $\widehat f(\chi)=\chi(f)$.
For each $s$, evaluation of $R_sf$ at $\theta\in\T^{2n}$ is a character.
This embeds $\T^{2n}$ continuously in $K_P$: its seed coordinate values
$p_{s,j}\theta_j$ distinguish its points. Denote its image by $S_s$, and put
\[
 S_P=\bigcup_{s\in\mathscr T}S_s.
\]
The union is compact because the number of seeds is finite.
The Shilov boundary means the smallest closed subset of $K_P$ on which
every $\widehat f$ attains its maximum modulus.

\begin{theorem}\label{part4:thm:shilov}
The algebra $\mathcal B_P$ is semisimple, and for every $f\in\mathcal B_P$,
\begin{equation}\label{part4:eq:spectral-radius}
 r_{\mathcal B_P}(f)=\max_{s\in\mathscr T}\|R_sf\|_\infty
                    =\max_{S_P}|\widehat f|.
\end{equation}
Every point of $S_P$ is a peak point of $\mathcal B_P$, and $S_P$ is its
Shilov boundary.
Let $g_1,\ldots,g_r$ list all mutable variables and all $y_j,y_j^{-1}$,
and let $I$ be the kernel of $\C[t_1,\ldots,t_r]\to\mathcal A$,
$t_j\mapsto g_j$. Put
$V(I)=\{z\in\C^r:h(z)=0\text{ for every }h\in I\}$.
In these coordinates,
\begin{equation}\label{part4:eq:character-space}
 K_P=V(I)\cap\prod_{j=1}^r\{z\in\C:|z|\leq g_j(P)\}
     =\widehat{S_P}^{\,\mathrm{pol}},
\end{equation}
where the polynomial hull of a compact set $S\subset\C^r$ is
\[
 \widehat S^{\,\mathrm{pol}}=
 \{z\in\C^r:|h(z)|\leq\max_S|h|
      \text{ for every }h\in\C[t_1,\ldots,t_r]\}.
\]
\end{theorem}

\begin{proof}
If every character vanishes on $f$, then $R_sf=0$ for every $s$.
Fourier uniqueness and Theorem~\ref{part4:thm:recovery} imply $f=0$.
The intersection of the character kernels is therefore zero, which proves
semisimplicity.

The characters of $W(\T^{2n})$ are exactly its point evaluations.
Indeed, a character takes each coordinate function $u_j(\theta)=\theta_j$
and its inverse, both of Wiener norm one, to reciprocal numbers of modulus
at most one. Hence its value on $u_j$ lies in $\T$.
Its values on Laurent polynomials, and then by density on the whole Wiener
algebra, are evaluation at that point.
The Banach-algebra spectral-radius formula now gives
$r_W(h)=\|h\|_\infty$.
Apply \eqref{part4:eq:wiener-comparison} to $f^k$:
\[
 \max_s\|(R_sf)^k\|_W\leq\|f^k\|_P
 \leq |\mathscr T|\max_s\|(R_sf)^k\|_W.
\]
Taking $k$th roots and letting $k\to\infty$ proves
\eqref{part4:eq:spectral-radius}. A finite maximum commutes with this limit.
Gelfand theory gives
$r_{\mathcal B_P}(f)=\max_{K_P}|\widehat f|$ \cite{part4:GRS}; thus $S_P$ is a
closed boundary.

Fix $\zeta\in S_s$ with phase coordinates $\theta^0$ and define
\begin{equation}\label{part4:eq:peak-polynomial}
 F_\zeta=\prod_{j=1}^{2n}
       \frac{1+\overline{\theta_j^0}X_{s,j}/p_{s,j}}{2}.
\end{equation}
Every character satisfies $|\chi(X_{s,j})|\leq\|X_{s,j}\|_P=p_{s,j}$.
Each factor in \eqref{part4:eq:peak-polynomial} therefore has modulus at most
one, and equality in the product forces
$\chi(X_{s,j})=p_{s,j}\theta_j^0$ for every $j$.
These nonzero seed values determine the character: clear the denominators
in the Laurent expression of any cluster variable, and evaluate that
identity. The frozen inverses have the reciprocal character values.
Thus the seed values determine every element of the dense algebra
$\mathcal A$, and then of $\mathcal B_P$.
It follows that $F_\zeta(\zeta)=1$ and
$|\widehat F_\zeta(\chi)|<1$ for $\chi\ne\zeta$.
A closed boundary omitting $\zeta$ would have maximum of
$|\widehat F_\zeta|$ strictly below one, by compactness.
Thus every closed boundary contains $S_P$, proving the Shilov assertion.

Characters satisfy all relations in $I$ and the displayed coordinate
bounds. Conversely, a point of the middle set in
\eqref{part4:eq:character-space} defines an algebra homomorphism on $\mathcal A$.
Every $b\in\mathcal M$ is a product of the listed generators with
nonnegative exponents, so its value has modulus at most $w_b$.
The homomorphism is therefore bounded by \eqref{part4:eq:weighted-norm} and
extends to a character of $\mathcal B_P$.
The coordinate identification is a homeomorphism, since its source is
compact and its target is Hausdorff.

This description makes $K_P$ polynomially convex. A point outside it either
violates a relation $h\in I$, with $h=0$ on $K_P$, or violates one of the
coordinate bounds; the corresponding polynomial separates that point
from $K_P$. Hence $\widehat{S_P}^{\,\mathrm{pol}}\subseteq K_P$.
For any polynomial $h$ in the generators,
\eqref{part4:eq:spectral-radius} gives
$|h(\chi)|\leq\max_{S_P}|h|$ for every $\chi\in K_P$.
This is the reverse inclusion in the polynomial hull.
\end{proof}

\section{Phase-torus intersections}\label{part4:sec:intersections}

\subsection{Integral support lattices}

\begin{lemma}\label{part4:lem:primitive}
The columns of every $\Btilde_s$ form a direct summand of $\Z^{2n}$.
\end{lemma}

\begin{proof}
Initially $J_0=(0\ I_n)$ is an integral left inverse.
If $J\Btilde=I_n$, put $J'=FJE$, with the matrices in
\eqref{part4:eq:mutation-factors}. Then
\[
 J'\Btilde'=FJEE\Btilde F=F^2=I_n.
\]
Thus an integral left inverse exists at every seed.
The decomposition $\Z^{2n}=\operatorname{im}\Btilde_s\oplus\ker J_s$
proves the assertion. Any subset of the columns is also a direct summand.
\end{proof}

For $x\in\mathcal X$, let $\operatorname{supp}_s(x)$ be the finite set
of exponents with nonzero coefficients in its Laurent expansion in $s$.
Define
\[
 L_s(x)=\operatorname{span}_{\Z}\{a-b:a,b\in\operatorname{supp}_s(x)\},
 \qquad
 I_s(x)=\{i\leq n:X_{s,i}\text{ is incompatible with }x\}.
\]

The next support-pair property also follows from the coordinate-edge and
saturation results of \cite[Theorems~4.4 and~5.4]{part4:LiPan}, together with the
coefficient separation formula \cite[Corollary~6.3]{part4:FZ4}. We give a direct
proof using positivity in adjacent seeds.

\begin{lemma}[Adjacent support pair]\label{part4:lem:support-pair}
If the Laurent expansion of $x$ in $s$ has a negative $X_{s,i}$-exponent,
then its support contains two exponents $a$ and $a+\beta_{s,i}$.
For every $x\notin s$, such a pair exists for at least one mutable $i$.
\end{lemma}

\begin{proof}
Suppress $s$, and write $x=\sum_qX_i^qP_q$, where each $P_q$ is a
nonnegative Laurent polynomial in the remaining extended coordinates.
Choose $d>0$ with $P_{-d}\ne0$. Put
$M_+=\mathbf X^{[\beta_i]_+}$ and
$M_-=\mathbf X^{[-\beta_i]_+}$; neither uses $X_i$.
Substitution of $X_i=(M_++M_-)/X_i'$ shows that the coefficient of
$(X_i')^d$ in the adjacent seed is
\[
 Q_d=\frac{P_{-d}}{(M_++M_-)^d}.
\]
Distinct powers $q$ give distinct powers $-q$ of $X_i'$, so this coefficient
is unambiguous. Laurent positivity in the adjacent seed makes $Q_d$ a
nonzero nonnegative Laurent polynomial. Choose a monomial $c\mathbf X^u$
in it with $c>0$. In
$P_{-d}=(M_++M_-)^dQ_d$, the terms
\[
 cM_-^d\mathbf X^u,
 \qquad dcM_+M_-^{d-1}\mathbf X^u
\]
both occur with positive coefficients. Their exponent difference is
$\beta_i$; multiplying by the common factor $X_i^{-d}$ gives the asserted
pair in $x$. For $x\notin s$, the proper Laurent property supplies a
negative mutable exponent.
\end{proof}

The following form of the mutation grading uses an arbitrary quotient
abelian group. The general grading rule is recalled in
\cite[Section~4.2]{part4:INCT}; see also \cite{part4:FZ4}.

\begin{lemma}[Restricted mutation grading]\label{part4:lem:restricted-grading}
Fix a seed $s$ and a set $J\subseteq\{1,\ldots,n\}$.
If $x$ belongs to a seed reached from $s$ using only directions in $J$, then
\[
 L_s(x)\subseteq\sum_{j\in J}\Z\beta_{s,j}.
\]
\end{lemma}

\begin{proof}
Put $H=\sum_{j\in J}\Z\beta_{s,j}$ and grade the Laurent ring of $s$
by the group $G=\Z^{2n}/H$, assigning $\deg\mathbf X_s^a=[a]$.
At a current seed let $d:\Z^{2n}\to G$ record the degrees of its variables.
We prove inductively that the variables are homogeneous rational functions
and $d(\beta_j)=0$ for all $j\in J$.
This holds initially. At a mutation $k\in J$, the two exchange summands
have equal degrees because $A_k-C_k=\beta_k$.
The new variable is homogeneous with degree $d(A_k)$, so $d'=dE$.
Equation~\eqref{part4:eq:mutation-factors} gives
\[
 d'\Btilde'=d\Btilde F.
\]
For $j\ne k$, column $j$ on the right has degree
$d(\beta_j)+[-b_{kj}]_+d(\beta_k)$, and column $k$ has degree
$-d(\beta_k)$. The induction follows.

Each reached variable is thus a quotient $h_1/h_2$ of nonzero homogeneous
elements of the initial Laurent ring. By the Laurent phenomenon it also
has an expansion $f=\sum_{g\in G}f_g$ there, with finitely many homogeneous
components. The identity $h_2f=h_1$ implies that all but one $f_g$ vanish:
the products $h_2f_g$ have distinct degrees, and the Laurent ring is a domain.
Consequently all support exponents of $f$ lie in one coset of $H$, as
required.
\end{proof}

\begin{theorem}\label{part4:thm:support}
For every seed $s$ and every mutable variable $x$,
\begin{equation}\label{part4:eq:exact-support-lattice}
 L_s(x)=\sum_{i\in I_s(x)}\Z\beta_{s,i}.
\end{equation}
\end{theorem}

\begin{proof}
Allowing all directions in Lemma~\ref{part4:lem:restricted-grading} gives
$L_s(x)\subseteq\sum_i\Z\beta_{s,i}$.
If $X_{s,i}$ is compatible with $x$, choose a cluster containing both.
The connectedness of the link of $X_{s,i}$ gives a path from $s$ to that
cluster which never mutates direction $i$.
Lemma~\ref{part4:lem:restricted-grading} then gives
$L_s(x)\subseteq\sum_{j\ne i}\Z\beta_{s,j}$.
The columns are independent by Lemma~\ref{part4:lem:primitive}; intersecting
these subgroups removes precisely the compatible columns.
This proves the upper inclusion in \eqref{part4:eq:exact-support-lattice}.
For $i\in I_s(x)$, the denominator--compatibility theorem in
Section~\ref{part4:sec:cluster} gives a negative $X_{s,i}$-exponent.
Lemma~\ref{part4:lem:support-pair} gives $\beta_{s,i}\in L_s(x)$,
proving the other inclusion.
\end{proof}

\subsection{All intersections}

\begin{proposition}\label{part4:prop:intersections}
In the phase coordinates of $S_s$, the intersection with $S_t$ is
\begin{equation}\label{part4:eq:actual-intersection}
 S_s\cap S_t=
 \{\theta\in\T^{2n}:\theta^{\beta_{s,i}}=1
       \text{ whenever }X_{s,i}\notin t\}.
\end{equation}
For any nonempty family $s_1,\ldots,s_q$, the intersection
$\bigcap_jS_{s_j}$ is a connected torus of dimension
$n+|\bigcap_js_j|$.
On an intersection, the change between normalized phase coordinates is
a group isomorphism given by Laurent characters, independent of $P$.
\end{proposition}

\begin{proof}
If $x=\sum_a c_a\mathbf X_s^a$ with $c_a>0$, then on $S_s$
\begin{equation}\label{part4:eq:phase-convexity}
 \frac{x}{w_x}=\sum_a\frac{c_ap_s^a}{w_x}\theta^a,
 \qquad \sum_a\frac{c_ap_s^a}{w_x}=1.
\end{equation}
A positive convex combination of complex numbers of modulus one has
modulus one precisely when all its terms agree. For example, if the
combination is $z$, then
$\sum_a(c_ap_s^a/w_x)|\theta^a-z|^2=1-|z|^2$.
Thus $|x/w_x|=1$ exactly when every character in $L_s(x)$ is one.
Theorem~\ref{part4:thm:support} identifies these conditions as
$\theta^{\beta_{s,i}}=1$ for $i\in I_s(x)$.

The union of $I_s(x)$ over $x\in t$ consists exactly of the indices
with $X_{s,i}\notin t$. Indeed, a variable compatible with every vertex
of the facet $t$ belongs to $t$, since $\Delta$ is flag and $t$ is maximal.
The resulting equations are also sufficient: they make all normalized
mutable coordinates of $t$ unimodular, while the frozen coordinates
already have that property. These values define a point of $S_t$.
Its nonzero $t$-coordinates agree with those of the original character;
the Laurent identities in $t$ determine all generators, so the two
characters are equal. This proves \eqref{part4:eq:actual-intersection}.

For several seeds, choose $s_1$ as reference. The constrained columns are
exactly those outside their common mutable variables. They are a direct
summand by Lemma~\ref{part4:lem:primitive}. The kernel of the corresponding
character map is therefore a connected torus, and its dimension is
$2n-(n-|\bigcap_js_j|)$.
Finally, on an intersection all terms in \eqref{part4:eq:phase-convexity} agree,
so $x/w_x=\theta^{a_0}$ for any support exponent $a_0$.
The transition is thus monomial and independent of the positive weights.
The reverse transition has the same property, proving the group assertion.
\end{proof}

\section{Boundary topology}\label{part4:sec:topology}

For a face $F\in\Delta$, let
\[
 T_F=\bigcap_{s\supseteq F}S_s,\qquad G=T_{\varnothing}.
\]
These are actual subsets of $K_P$, with compact group structures supplied
by Proposition~\ref{part4:prop:intersections}. The identity of each is the point
$P$. In a seed $s\supseteq F$, set
\[
 q_{s,i}(\theta)=\theta^{\beta_{s,i}}.
\]
The common mutable variables of all clusters containing $F$ are exactly
$F$: if a vertex of $s\setminus F$ is present, mutation at that vertex
preserves $F$ and removes it. Proposition~\ref{part4:prop:intersections} therefore
gives
\begin{equation}\label{part4:eq:face-torus}
 T_F=\{\theta\in S_s:q_{s,i}(\theta)=1
               \text{ for }X_{s,i}\notin F\},\qquad
 G=\ker(q_{s,1},\ldots,q_{s,n}).
\end{equation}
In particular, $G\cong\T^n$, $\dim T_F=n+|F|$, and
\begin{equation}\label{part4:eq:face-intersection}
 T_F\cap T_H=T_{F\cap H}.
\end{equation}
For the last identity, apply the multiple-intersection formula to the union
of the families of clusters containing $F$ and containing $H$; their
common mutable variables are $F\cap H$.

Define the toric complex of $\Delta$ by
\begin{equation}\label{part4:eq:toric-complex}
 T_\Delta=\bigcup_{F\in\Delta}
     \{(a_x)_{x\in\mathcal X}\in\T^{\mathcal X}:
                         a_x=1\text{ for }x\notin F\}.
\end{equation}
The coordinate subtorus associated with $F$ will be denoted by $\T^F$.

\begin{theorem}\label{part4:thm:gluing}
There is a homeomorphism
\begin{equation}\label{part4:eq:boundary-product}
 S_P\cong\T^n\times T_\Delta.
\end{equation}
It can be chosen to identify each $T_F$ with $\T^n\times\T^F$.
For any two strictly positive points $P,Q$, keeping the normalized phase
coordinates in every seed fixed gives a canonical homeomorphism
$S_P\to S_Q$.
\end{theorem}

\begin{proof}
We first make the quotient coordinates in \eqref{part4:eq:face-torus} intrinsic.
On the chart of $s$, put $Y_{s,j}=\mathbf X_s^{\beta_{s,j}}$.
Then $q_{s,j}=Y_{s,j}/Y_{s,j}(P)$ on $S_s$.
Under a mutation at $k$, direct substitution in
\eqref{part4:eq:classical-exchange} and the matrix mutation formula gives
\begin{equation}\label{part4:eq:hat-y-mutation}
 Y_k'=Y_k^{-1},\qquad
 Y_j'=Y_jY_k^{[b_{kj}]_+}(1+Y_k)^{-b_{kj}}\quad(j\ne k).
\end{equation}
For the second identity, write $M_\pm=\mathbf X^{[\pm\beta_k]_+}$ and
$c=[-b_{kj}]_+$. The extra factor relative to $Y_j$ is
$(X_kX_k')^{-b_{kj}}M_+^{b_{kj}}Y_k^c
=Y_k^{b_{kj}+c}(1+Y_k)^{-b_{kj}}$,
which is the stated factor.
If $k$ is outside $F$, then on $T_F$ one has
$Y_k=Y_k(P)>0$. Normalizing \eqref{part4:eq:hat-y-mutation} at $P$ therefore
preserves $q_{s,j}$ for every vertex of $F$.
Connectedness of the seeds containing $F$ shows that these coordinates
define one homomorphism
\[
 q_F:T_F\longrightarrow\T^F.
\]
The primitivity in Lemma~\ref{part4:lem:primitive} makes $q_F$ onto and its
kernel is $G$. For $F\subseteq H$, these maps agree under
$T_F\hookrightarrow T_H$ and $\T^F\hookrightarrow\T^H$,
where the latter sets the coordinates in $H\setminus F$ equal to $1$.

For each vertex $x\in\mathcal X$, the extension of compact tori
\[
 1\longrightarrow G\longrightarrow T_{\{x\}}
       \xrightarrow{q_{\{x\}}}\T\longrightarrow1
\]
splits. Indeed, its connected kernel makes the map on integral fundamental
groups surjective. Lift $1\in\Z$ to a lattice vector of
$T_{\{x\}}$ and exponentiate the corresponding line to obtain a circle
homomorphism $h_x:\T\to T_{\{x\}}$ with $q_{\{x\}}h_x=\mathrm{id}$.
Choose such an $h_x$ for each vertex.
For a face $F$, their images lie in the abelian torus $T_F$, and
\[
 \Phi_F:G\times\T^F\longrightarrow T_F,
 \qquad (g,(a_x))\longmapsto g\prod_{x\in F}h_x(a_x)
\]
is a group isomorphism. Applying $q_F$ to its value recovers $(a_x)$,
so its kernel is trivial; for $t\in T_F$, choose
$(a_x)=q_F(t)$ and then $g=t\prod_xh_x(a_x)^{-1}\in G$ to prove
surjectivity. The maps $\Phi_F$ agree on face inclusions.

Equation~\eqref{part4:eq:face-intersection} makes the resulting map
$G\times T_\Delta\to S_P$ injective: an intersection of two target pieces
is precisely their common face piece, and $q_F$ forces every coordinate
outside that face to be one. It is surjective because $T_s=S_s$ for a
facet $s$. The source has a finite closed cover by $G\times\T^F$, on
which the map is continuous. It is therefore a continuous bijection from
a compact space to a Hausdorff space, hence a homeomorphism.
Identifying $G$ with $\T^n$ proves \eqref{part4:eq:boundary-product}.
Finally, both the intersection equations and the normalized monomial
transitions in Proposition~\ref{part4:prop:intersections} are independent of $P$.
The seedwise phase identifications for $P,Q$ consequently glue to the
claimed canonical homeomorphism.
\end{proof}

\subsection{Cohomology and complex \texorpdfstring{$K$}{K}-theory}

Let $\Gamma$ be the one-skeleton of $\Delta$. Define its right-angled
Artin group and its exterior face ring by
\[
 A_\Gamma=\langle g_x\ (x\in\mathcal X):
       [g_x,g_y]=1\text{ if }\{x,y\}\in\Delta\rangle,
\]
\[
 \Z\langle\Delta\rangle=
 \bigwedge_{\Z}(u_x:x\in\mathcal X)
 \big/\bigl(u_{x_1}\cdots u_{x_k}:
                     \{x_1,\ldots,x_k\}\notin\Delta\bigr).
\]
Each generator of the latter has degree one. Fix an ordering of
$\mathcal X$ when writing its monomials.

\begin{corollary}\label{part4:cor:topology}
The boundary $S_P$ is aspherical, with
\[
 \pi_1(S_P)\cong\Z^n\times A_\Gamma,
 \qquad
 H^*(S_P;\Z)\cong\bigwedge_{\Z}\Z^n\otimes\Z\langle\Delta\rangle.
\]
If $a_1,\ldots,a_n$ denote the first exterior generators, an integral
cohomology basis is
\[
 a_Iu_F=\Bigl(\prod_{i\in I}a_i\Bigr)
         \Bigl(\prod_{x\in F}u_x\Bigr),
 \qquad I\subseteq\{1,\ldots,n\},\quad F\in\Delta.
\]
Its degree is $|I|+|F|$. In particular its Poincar\'e polynomial is
$(1+t)^n\sum_{F\in\Delta}t^{|F|}$.
\end{corollary}

\begin{proof}
Give each circle its CW structure with one vertex and one edge.
The toric complex has one cell of dimension $|F|$ for each face $F$,
and every cellular boundary map is zero, as in the product circle
structure. Pullback of the circle classes gives the displayed face
monomials. Their evaluation on the cell of the same face is one and on every other
cell of that dimension is zero. They therefore form the integral
cell-dual basis. In particular, restrictions to the coordinate facet tori
are jointly injective on cohomology. A product with nonface support
restricts to zero on every such torus, since one of its circle coordinates
is constant there, and hence is zero. Products supported on a face agree
with the exterior products on its torus. This gives the exterior face ring.
The one-cells give the generators of $A_\Gamma$, and the two-cells attach
along exactly the edge commutators. Higher cells do not change the
fundamental group. Since $\Delta$ is flag, this toric complex is the
Salvetti complex of $A_\Gamma$ and is aspherical
\cite[Sections~2.1--2.4]{part4:PS}. Equivalently, the link of its cubical vertex
is the signed flag complex, and the cubical Cartan--Hadamard theorem
gives a contractible universal cover. Apply
Theorem~\ref{part4:thm:gluing} and the integral K\"unneth formula; all homology groups
in question are free abelian.
\end{proof}

\begin{corollary}\label{part4:cor:ktheory}
The complex topological $K$-ring is
\begin{equation}\label{part4:eq:boundary-k-ring}
 K^*(S_P)\cong\bigwedge_{\Z}\Z^n\otimes\Z\langle\Delta\rangle,
\end{equation}
with the degrees on the right read modulo two.
Its integral basis consists of the products of the coordinate circle
$K^1$-classes indexed by $(I,F)$ as in Corollary~\ref{part4:cor:topology}.
If $N_\Delta=\sum_{F\in\Delta}1$, including the empty face, then
\begin{equation}\label{part4:eq:boundary-k-ranks}
 K^0(S_P)\cong K^1(S_P)\cong\Z^{\,2^{n-1}N_\Delta}.
\end{equation}
\end{corollary}

\begin{proof}
Use the product model of Theorem~\ref{part4:thm:gluing}, and denote it by $X$.
The Atiyah--Hirzebruch spectral sequence for complex $K$-theory has
\[
 E_2^{p,q}=H^p(X;K^q(\mathrm{pt}))\Longrightarrow K^{p+q}(X),
 \qquad
 K^q(\mathrm{pt})=
 \begin{cases}\Z,&q\text{ even},\\0,&q\text{ odd}.
 \end{cases}
\]
We use its multiplicative filtration and the rational Chern character
for finite CW complexes \cite{part4:Atiyah}.
The latter identifies the rational $K$ groups with the sums of rational
cohomology groups of the same parity, so every rational differential is
zero. By Corollary~\ref{part4:cor:topology}, every nonzero group on the integral
$E_2$ page is free abelian. Inductively, if the earlier differentials are
zero, the current page is again $E_2$; a homomorphism between its free
groups whose rationalization is zero is zero. Thus every integral
differential vanishes.
The limiting filtration is finite, and its successive quotients are
free. Successive extensions by free abelian groups split as groups, so
$K^0(X)$ and $K^1(X)$ are torsion-free. Their Chern character is therefore
injective before tensoring with $\mathbb Q$.

Choose the generator $\eta\in K^1(\T)$ whose Chern character is the
positive integral $H^1(\T;\Z)$ generator, viewed rationally.
Let $\alpha_i$ and $\eta_x$ be its pullbacks along the $n$ coordinates
of $\T^n$ and the coordinates indexed by $x\in\mathcal X$, respectively.
For every $(I,F)$, the product
$\alpha_I\eta_F=(\prod_{i\in I}\alpha_i)(\prod_{x\in F}\eta_x)$ has filtration
$|I|+|F|$ and leading associated-graded term equal to the corresponding
integral cohomology basis vector, with coefficient one.
These products form an integral basis: subtract the appropriate integer
linear combination at the lowest filtration level and repeat to obtain
spanning; a nontrivial relation would have a lowest filtration term
contradicting independence of the cohomology basis.
Each circle class squares to zero, since this is true in $K^*(\T)$.
A nonface product has zero Chern character, because the corresponding
cohomology product is zero, and hence vanishes by injectivity.
Graded commutativity and the displayed basis show that these are all
relations, proving \eqref{part4:eq:boundary-k-ring}.
Finally, the even and odd ranks are the even and odd coefficient sums of
$(1+t)^n\sum_Ft^{|F|}$. At $t=1$ the value is $2^nN_\Delta$ and at
$t=-1$ it is zero because $n\geq1$. This proves
\eqref{part4:eq:boundary-k-ranks}.
\end{proof}

\begin{example}[Type $A_1$]\label{part4:ex:a1}
The relation is $xx'=1+y$. Write $x(P)=p>0$ and $y(P)=q>0$, so
$x'(P)=(1+q)/p$. On $S_{\{x\}}$, put $x=pu$ and $y=qv$ with
$u,v\in\T$. Then
\[
 \frac{x'}{x'(P)}=\frac{1+qv}{(1+q)u}.
\]
This has modulus one exactly when $v=1$. The two phase two-tori
therefore meet in one circle, with transition
$x'/x'(P)=u^{-1}$ there. The cluster complex consists of two vertices,
so
\[
 S_P\cong\T\times(\T\vee\T).
\]
Its fundamental group is the direct product of $\Z$ with the free group
on two generators, and each parity of its complex $K$-theory has rank three.
\end{example}

\section{Quantum realizations}\label{part4:sec:quantum}

We use the standard principal quantization
\begin{equation}\label{part4:eq:principal-quantization}
 \Lambda_0=\begin{pmatrix}0&-I_n\\ I_n&-B_0\end{pmatrix},
 \qquad \Btilde_0^{\mathsf T}\Lambda_0=(I_n\ \ 0).
\end{equation}
For a seed $s$, let $\Lambda_s$ be its mutated integral skew form.
With the matrix $E$ in \eqref{part4:eq:mutation-factors}, its mutation is
$\Lambda_{\mu_k(s)}=E^{\mathsf T}\Lambda_sE$.
The compatibility identity
$\Btilde_s^{\mathsf T}\Lambda_s=(I_n\ \ 0)$ is preserved:
indeed, $E^2=I$, and skew-symmetry gives $F^{\mathsf T}$ equal to
the upper-left $n\times n$ block of $E$, so
\[
 (E\Btilde_sF)^{\mathsf T}(E^{\mathsf T}\Lambda_sE)
 =F^{\mathsf T}(I_n\ \ 0)E=(I_n\ \ 0).
\]
The based quantum torus of $s$ is the free
$\Z[v^{\pm1}]$-module on symbols $M_s(a)$, $a\in\Z^{2n}$, with
\begin{equation}\label{part4:eq:weyl}
 M_s(a)M_s(b)=v^{a^{\mathsf T}\Lambda_s b}M_s(a+b).
\end{equation}
Thus the commutation factor is $v^{2a^{\mathsf T}\Lambda_s b}$.
Quantum mutation replaces $M_s(e_k)$ by
\[
 M_s(-e_k+[\beta_{s,k}]_+)+M_s(-e_k+[-\beta_{s,k}]_+),
\]
and keeps the other seed variables. These are the conventions of
\cite{part4:BZ}, with $v$ as the square-root parameter.

The quantum Laurent phenomenon \cite[Corollary~5.2]{part4:BZ} and
quantum positivity \cite[Corollary~1.3]{part4:DM} give
\begin{equation}\label{part4:eq:quantum-laurent}
 x(v)=\sum_{a\in\operatorname{supp}_s(x)}c_{x,s,a}(v)M_s(a),
 \qquad 0\ne c_{x,s,a}(v)\in\N[v^{\pm1}],
\end{equation}
with finite support. At $v=1$ this is the classical Laurent
expansion. Positivity ensures that its support is exactly the
classical support. Berenstein--Zelevinsky's specialization theorem
\cite[Theorem~6.1]{part4:BZ} identifies the quantum and classical
exchange graphs. The connectedness of the link of a classical
variable then identifies all its quantum occurrences: along a
path preserving that variable, its quantum lift remains unchanged.
Thus the same finite sets $\mathcal X$ and $\mathscr T$ index the
quantum variables and clusters. For frozen variables and their
inverses, the Laurent formula has one term. Let $\mathcal A_v$ be
the $\C[v^{\pm1}]$-algebra generated by the quantum variables and
frozen inverses in the common formal skew field of fractions of
the initial quantum torus over $\C(v)$.
The Laurent phenomenon places $\mathcal A_v$ in every
scalar-extended seed torus. Its generators and their unscaled
Laurent identities are defined over $\Z[v^{\pm1}]$.

\subsection{Regular quantum tori}

Let $(\delta_b)_{b\in\Z^{2n}}$ be the standard orthonormal basis of
$\ell^2(\Z^{2n})$. For $\xi\in\T$, define unitaries by
\begin{equation}\label{part4:eq:regular-torus}
 U_{s,a}(\xi)\delta_b
   =\xi^{a^{\mathsf T}\Lambda_s b}\delta_{a+b}.
\end{equation}
They satisfy
$U_{s,a}U_{s,b}=\xi^{a^{\mathsf T}\Lambda_s b}U_{s,a+b}$ and
$U_{s,a}^*=U_{s,-a}$.
Let $D_s(\xi)$ be their generated unital $C^*$-algebra.
We record the approximation used both here and in the continuous field.

\begin{lemma}\label{part4:lem:folner}
Let $\Lambda$ be any integral skew form on $\Z^m$ and let $|\xi|=1$.
The universal and regular $C^*$-algebras generated by unitaries
$U_a$, $a\in\Z^m$, subject to $U_0=1$ and
$U_aU_b=\xi^{a^{\mathsf T}\Lambda b}U_{a+b}$ coincide and are nuclear.
For a nonempty finite set $F\subset\Z^m$, there are unital completely
positive (UCP) maps $\alpha_F$ and $\beta_F$, through $M_{|F|}(\C)$, such that
\[
 \beta_F\alpha_F(U_g)=\phi_F(g)U_g,
 \qquad \phi_F(g)=\frac{|F\cap(F-g)|}{|F|}.
\]
For every finite Fourier sum $a=\sum_g c_gU_g$,
\begin{equation}\label{part4:eq:folner-estimate}
 0\le \|a\|-\|\alpha_F(a)\|
 \le\sum_g|c_g|\bigl(1-\phi_F(g)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Let $D^u$ denote the universal algebra, $D^r$ the regular algebra,
and $\lambda:D^u\to D^r$ the regular quotient.
The universal norm exists because the norm of a finite Fourier sum
in every unitary representation is at most the sum of its coefficient
moduli. Let $P_F$ be the projection onto $\ell^2(F)$ and put
\[
 \alpha_F(a)=P_F\lambda(a)P_F,
 \qquad
 \beta_F([t_{u,b}])=\frac1{|F|}\sum_{u,b\in F}t_{u,b}U_uU_b^*,
\]
where the unitaries in the second formula belong to $D^u$.
Compression is unital completely positive. If
$R_F=|F|^{-1/2}(U_u)_{u\in F}$ is a row over $D^u$, then
$\beta_F(t)=R_FtR_F^*$ and $R_FR_F^*=1$, so $\beta_F$ is also
unital completely positive.
The $(u,b)$ entry of $\alpha_F(U_g)$ is nonzero precisely when
$u=g+b$, in which case it equals $\xi^{g^{\mathsf T}\Lambda b}$.
For that entry,
\[
 \xi^{g^{\mathsf T}\Lambda b}U_{g+b}U_b^*
 =\xi^{g^{\mathsf T}\Lambda b+(g+b)^{\mathsf T}\Lambda(-b)}U_g
 =U_g.
\]
Counting the admissible $b$ gives the asserted multiplier formula.
As both maps are contractions,
\[
 \|a\|\le\|a-\beta_F\alpha_F(a)\|+\|\alpha_F(a)\|,
\]
which proves \eqref{part4:eq:folner-estimate}.
For $F_N=[-N,N]^m\cap\Z^m$ and $2N+1\ge\max_j|g_j|$,
\[
 \phi_{F_N}(g)=\prod_{j=1}^m
       \left(1-\frac{|g_j|}{2N+1}\right)\longrightarrow1.
\]
The composites $\beta_{F_N}\alpha_{F_N}$ therefore converge in norm
to the identity on every finite Fourier sum and, by contractivity
and density, on $D^u$. If $\lambda(a)=0$, all these composites kill
$a$, hence $a=0$. This proves $D^u=D^r$.
The same maps are finite-dimensional completely positive
approximations to the identity, giving nuclearity.
\end{proof}

\subsection{Joint Laurent realizations}

For every seed $s$, specialization followed by
$M_s(a)\mapsto p_s^aU_{s,a}(\xi)$ defines an algebra homomorphism
$\iota_{s,\xi}:\mathcal A_v\to D_s(\xi)$.
In particular,
\begin{equation}\label{part4:eq:joint-generators}
 z_x(\xi)=
 \left(\frac1{w_x}\sum_a c_{x,s,a}(\xi)p_s^aU_{s,a}(\xi)
 \right)_{s\in\mathscr T}.
\end{equation}
Here $w_x=x(1)(P)$ is the classical positive value.
For $y_j^{\pm1}$, use $w_{y_j^{\pm1}}=P(y_j)^{\pm1}$.
Let $A_\xi$ be the closed unital algebra generated by the tuples
$z_x(\xi)$ for $x\in\mathcal X$ and $y_j^{\pm1}$, and set
\begin{equation}\label{part4:eq:joint-cstar}
 C_\xi=C^*(A_\xi)\subseteq\prod_{s\in\mathscr T}D_s(\xi).
\end{equation}
All matrix norms are inherited from this concrete product: for
$[a_{ij}]\in M_k(A_\xi)$,
\[
 \|[a_{ij}]\|_{M_k(A_\xi)}
 =\max_{s\in\mathscr T}\|[\rho_s(a_{ij})]\|_{
   \mathcal B(\ell^2(\Z^{2n})\otimes\C^k)},
\]
where $\rho_s:C_\xi\to D_s(\xi)$ is the coordinate map.
Put $K_s=\ker\rho_s$. For the $j$th variable of seed $s$,
\begin{equation}\label{part4:eq:seed-unitaries}
 \rho_s(z_{X_{s,j}})=U_{s,e_j}.
\end{equation}
It follows that every $\rho_s$ is onto and
$\bigcap_{s\in\mathscr T}K_s=0$.

\begin{lemma}\label{part4:lem:quantum-contractions}
Every generator $z_x(\xi)$ in \eqref{part4:eq:joint-generators} has norm at
most one, and each normalized seed variable has a unitary image in
its own seed coordinate.
\end{lemma}
\begin{proof}
For a fixed seed put
\[
 A_a=\frac{c_{x,s,a}(1)p_s^a}{w_x}>0,
 \qquad b_a=\frac{c_{x,s,a}(\xi)p_s^a}{w_x}.
\]
Positivity and evaluation at $P$ give $\sum_aA_a=1$ and
$|b_a|\le A_a$. Hence
\begin{equation}\label{part4:eq:positive-majorant}
 \|\rho_s(z_x)\|
 =\left\|\sum_a b_aU_{s,a}\right\|
 \le\sum_a|b_a|\le\sum_aA_a=1.
\end{equation}
The product norm gives the first claim; the second is
\eqref{part4:eq:seed-unitaries}. The same calculation applies to the
one-term Laurent expansions of frozen variables and their inverses.
\end{proof}

\begin{lemma}\label{part4:lem:subdirect-nuclear}
A $C^*$-subalgebra of a finite product of nuclear $C^*$-algebras
which maps onto every factor is nuclear. In particular, $C_\xi$ is nuclear.
\end{lemma}
\begin{proof}
Induct on the number $r$ of factors. The claim for $r=1$ is immediate.
For a subalgebra $C\subseteq\prod_{j=1}^rD_j$, let $C'$ be its
image in the first $r-1$ factors. This is a closed subalgebra mapping
onto every one of those factors, so it is nuclear by induction.
The kernel $J$ of $C\to C'$ embeds isometrically in $D_r$.
Its image is an ideal of $D_r$: for $d\in D_r$, choose a lift $c\in C$;
then multiplication of an element of $J$ by $c$ on either side
has the required last coordinate and remains in $J$.
Thus $J$ is nuclear. Nuclearity is preserved by ideals and extensions
\cite{part4:CE}; see also \cite[Theorem~15.8.2]{part4:Blackadar}. Hence the exact sequence $0\to J\to C\to C'\to0$ proves
that $C$ is nuclear. Apply Lemma~\ref{part4:lem:folner} to the seed factors.
\end{proof}

\begin{lemma}\label{part4:lem:clearing}
Fix a seed $s$ and a normalized algebra generator $z_x$.
There are polynomials $D,P_x,Q_x$ in the global variables of seed $s$
such that
\begin{equation}\label{part4:eq:two-sided-clearing}
 Dz_x=P_x,\qquad z_xD=Q_x,
\end{equation}
and $\rho_s(D)$ is a nonzero scalar multiple of a unitary.
These identities hold in the joint algebra for every $\xi\in\T$.
\end{lemma}
\begin{proof}
Choose $d\in\N^{2n}$ so that $a+d\in\N^{2n}$ for every exponent
in \eqref{part4:eq:quantum-laurent}. In the formal quantum algebra,
\begin{align*}
 M_s(d)\frac{x(v)}{w_x}
 &=\frac1{w_x}\sum_a c_{x,s,a}(v)
      v^{d^{\mathsf T}\Lambda_sa}M_s(d+a),\\
 \frac{x(v)}{w_x}M_s(d)
 &=\frac1{w_x}\sum_a c_{x,s,a}(v)
      v^{a^{\mathsf T}\Lambda_sd}M_s(a+d).
\end{align*}
For a nonnegative exponent $h$, the based monomial satisfies
\[
 M_s(h)=v^{-\sum_{i<j}h_ih_j(\Lambda_s)_{ij}}
       \prod_{j=1}^{2n}M_s(e_j)^{h_j},
\]
with the product ordered by $j$. Thus the two right sides, and
$M_s(d)$ itself, are seed polynomials with Laurent-polynomial
coefficients in $v$. Apply every $\iota_{t,\xi}$ to these formal
identities and form the joint tuples. This gives
\eqref{part4:eq:two-sided-clearing} with
$\rho_s(D)=p_s^dU_{s,d}(\xi)$. Since $p_s^d>0$, its image under
any unital representation of $D_s(\xi)$ is invertible.
\end{proof}

\section{The \texorpdfstring{$C^*$}{C*}-envelope}\label{part4:sec:envelope}

Put
\[
 \mathcal S_\xi=\operatorname{span}_{\C}
 \{1,z_x,z_x^*:x\in\mathcal X\cup\{y_1,\ldots,y_n\}\}.
\]
In every seed coordinate, the normalized frozen inverse equals
the adjoint of the normalized frozen variable; hence
$z_{y_j^{-1}}=z_{y_j}^*$ in $C_\xi$.
Thus this finite-dimensional operator system generates $C_\xi$.
A unital $*$-representation $\theta:C_\xi\to\mathcal B(H)$ has the
\emph{unique extension property} on $\mathcal S_\xi$ if a unital
completely positive map $\varphi:C_\xi\to\mathcal B(H)$ agreeing
with $\theta$ on $\mathcal S_\xi$ must equal $\theta$ everywhere.

We first recall the multiplicative-domain calculation. For a unital
completely positive map $\varphi$, the two equalities
\[
 \varphi(a^*a)=\varphi(a)^*\varphi(a),\qquad
 \varphi(aa^*)=\varphi(a)\varphi(a)^*
\]
imply $\varphi(ab)=\varphi(a)\varphi(b)$ and
$\varphi(ba)=\varphi(b)\varphi(a)$ for every $b$.
Indeed, in a Stinespring representation $\varphi(c)=V^*\pi(c)V$,
with $V$ an isometry, the first difference is
\[
 V^*\pi(a)^*(1-VV^*)\pi(a)V,
\]
and the second is the analogous expression with $a^*$.
Their vanishing says that $VH$ reduces $\pi(a)$, and the two module
identities follow by inserting $VV^*$. The elements satisfying both
equalities form a $C^*$-subalgebra, the multiplicative domain.
We use the completely positive extension theorem in \cite{part4:Arv69}.

\begin{lemma}\label{part4:lem:seed-uep}
Every representation of $C_\xi$ factoring through a seed map
$\rho_s$ has the unique extension property. It is enough for the
unital completely positive map to agree on the normalized variables
of that seed.
\end{lemma}
\begin{proof}
Write $\theta=\sigma\rho_s$, and suppose that $\varphi$ agrees with
$\theta$ on the normalized seed variables. For such a generator $z$,
Lemma~\ref{part4:lem:quantum-contractions} and \eqref{part4:eq:seed-unitaries} give
\[
 I=\varphi(z)^*\varphi(z)\le\varphi(z^*z)\le I,
 \qquad
 I=\varphi(z)\varphi(z)^*\le\varphi(zz^*)\le I.
\]
Thus all seed variables belong to the multiplicative domain.
For an arbitrary generator $y=z_x$, use
Lemma~\ref{part4:lem:clearing}. The seed polynomials $D,P_x,Q_x$
belong to the multiplicative domain, $\varphi$ agrees with $\theta$
on them, and $\varphi(D)=\theta(D)$ is invertible. From $yD=Q_x$,
\begin{align*}
 \varphi(D)^*\varphi(y^*y)\varphi(D)
 &=\varphi(Q_x^*Q_x)
 =\varphi(Q_x)^*\varphi(Q_x)\\
 &=\varphi(D)^*\varphi(y)^*\varphi(y)\varphi(D).
\end{align*}
Cancelling $\varphi(D)$ gives the first Schwarz equality for $y$.
Using $Dy=P_x$ gives separately
\begin{align*}
 \varphi(D)\varphi(yy^*)\varphi(D)^*
 &=\varphi(P_xP_x^*)
 =\varphi(P_x)\varphi(P_x)^*\\
 &=\varphi(D)\varphi(y)\varphi(y)^*\varphi(D)^*,
\end{align*}
which gives the second. Hence $y$ is in the multiplicative domain.
Moreover,
\[
 \varphi(D)\varphi(y)=\varphi(P_x)
 =\theta(P_x)=\theta(D)\theta(y),
\]
so $\varphi(y)=\theta(y)$. This holds for every algebra generator,
including the frozen inverses. Multiplicativity, adjoints and norm
density now give $\varphi=\theta$ on $C_\xi$.
\end{proof}

\begin{lemma}\label{part4:lem:all-representations-uep}
Every unital $*$-representation of $C_\xi$ has the unique extension
property on $\mathcal S_\xi$.
\end{lemma}
\begin{proof}
Order the seeds as $s_1,\ldots,s_r$ and let
$\theta:C_\xi\to\mathcal B(H)$ be a unital representation.
Let $P_j$ project onto
$\overline{\operatorname{span}\theta(K_{s_j})H}$.
The ideal property makes this a reducing subspace for
$\theta(C_\xi)$, while a positive contractive approximate identity of $K_{s_j}$
converges strongly to $P_j$. Thus $P_j$ belongs both to
$\theta(C_\xi)'$ and to $\theta(C_\xi)''$ and is central in the
latter algebra. In particular these projections commute.
A product with one factor from each $K_{s_j}$ lies in their zero
intersection. Taking the strong approximate-identity limits
successively therefore yields $P_1\cdots P_r=0$.
The central projections
\[
 E_j=(1-P_j)\prod_{i<j}P_i
\]
are pairwise orthogonal and have sum $1-P_1\cdots P_r=1$.
On $H_j=E_jH$ the representation annihilates $K_{s_j}$, so
$\theta_j=\theta|_{H_j}$ factors through $\rho_{s_j}$.
Zero subspaces may be omitted.

Suppose $\varphi$ is unital completely positive and agrees with
$\theta$ on $\mathcal S_\xi$.
Its compression to $H_j$ is unital completely positive and agrees
with $\theta_j$ on that system. Lemma~\ref{part4:lem:seed-uep} implies
\[
 E_j\varphi(c)|_{H_j}=\theta_j(c)\qquad(c\in C_\xi).
\]
For an arbitrary $c$, apply Schwarz to $c^*c$ and take the $(j,j)$
block relative to $H=\bigoplus_jH_j$. With
$\varphi(c)_{ij}=E_i\varphi(c)|_{H_j}$, this gives
\[
 \theta_j(c^*c)\ \ge\
 \theta_j(c)^*\theta_j(c)
   +\sum_{i\ne j}\varphi(c)_{ij}^*\varphi(c)_{ij}.
\]
The first two terms are equal because $\theta_j$ is a representation.
Every off-diagonal block is therefore zero. The diagonal blocks
already equal those of $\theta$, proving $\varphi=\theta$.
\end{proof}

\begin{theorem}\label{part4:thm:envelope}
For every $\xi\in\T$, the algebra $C_\xi$ is nuclear and is the
$C^*$-envelope of $A_\xi$ with its concrete matrix norms.
The operator system $\mathcal S_\xi$ is hyperrigid.
\end{theorem}
\begin{proof}
Nuclearity is Lemma~\ref{part4:lem:subdirect-nuclear}.
Arveson's characterization of hyperrigidity
\cite[Theorem~2.1]{part4:Arv11} applies to the separable $C^*$-algebra
$C_\xi$: by Lemma~\ref{part4:lem:all-representations-uep}, every unital
representation has the unique extension property on $\mathcal S_\xi$.
Thus in every faithful representation, any sequence of unital
completely positive maps on the ambient $\mathcal B(H)$ that
converges to the identity on
$\mathcal S_\xi$ converges to it on all of $C_\xi$.

Let $J$ be a closed ideal such that the quotient
$q:C_\xi\to C_\xi/J$ is completely isometric on $A_\xi$.
For each seed the map
$q(a)\mapsto\rho_s(a)$ is a unital completely contractive
homomorphism $u_s$ on $q(A_\xi)$. Its unital complete contractivity
gives the UCP map
\[
 q(a)+q(b)^*\longmapsto u_s(q(a))+u_s(q(b))^*
 \qquad(a,b\in A_\xi)
\]
on the operator system $q(A_\xi)+q(A_\xi)^*$, extending by continuity
if necessary. The operator-system extension theorem \cite{part4:Arv69}
then extends this map to a UCP map from $C_\xi/J$ into
$\mathcal B(\ell^2(\Z^{2n}))$.
Its composition with $q$ agrees with $\rho_s$ on $A_\xi$;
Lemma~\ref{part4:lem:seed-uep} makes this composition equal to $\rho_s$
on $C_\xi$. Thus $J\subseteq K_s$ for every seed, and $J=0$.
The characterization of the $C^*$-envelope as the quotient by the
largest such boundary ideal \cite[Section~4]{part4:DMcC} now identifies
$C^*_{\mathrm{env}}(A_\xi)$ with $C_\xi$.
\end{proof}

\subsection{Separation of seed quotients}

\begin{lemma}\label{part4:lem:unitary-convexity}
Let $V_1,\ldots,V_N$ and $V=\sum_jt_jV_j$ be unitaries in a
unital $C^*$-algebra, where $t_j>0$ and $\sum_jt_j=1$.
Then $V_j=V$ for every $j$.
\end{lemma}
\begin{proof}
Direct expansion gives
\[
 \sum_jt_j(V_j-V)^*(V_j-V)=1-V^*V=0.
\]
Every summand is positive, hence every $V_j-V$ is zero.
\end{proof}

\begin{theorem}\label{part4:thm:product}
For every $\xi\in\T\setminus\{1,-1\}$, the joint realization is
the full finite product:
\begin{equation}\label{part4:eq:nonresonant-product}
 C_\xi=\prod_{s\in\mathscr T}D_s(\xi).
\end{equation}
\end{theorem}
\begin{proof}
Fix a seed $s$, a variable $x\in\mathcal X\setminus s$, and a nonzero unital
$*$-homomorphism $\eta:D_s(\xi)\to E$ into a unital $C^*$-algebra.
Suppose $\eta(\rho_s(z_x))$ is unitary. Using the coefficients
in \eqref{part4:eq:positive-majorant},
\[
 1=\left\|\sum_a b_a\eta(U_{s,a})\right\|
 \le\sum_a|b_a|\le\sum_aA_a=1.
\]
Since each $|b_a|\le A_a$, equality implies $|b_a|=A_a>0$ for
every $a$. Lemma~\ref{part4:lem:unitary-convexity}, applied with weights
$A_a$, says that all the unitaries
$(b_a/|b_a|)\eta(U_{s,a})$ coincide.
Lemma~\ref{part4:lem:support-pair} provides $a$ and
$a+\beta_{s,i}$ in this support for some mutable $i$.
Multiplying the corresponding equality by $\eta(U_{s,a})^*$
shows that $\eta(U_{s,\beta_{s,i}})$ is a scalar unitary.
Compatibility gives
\[
 U_{s,\beta_{s,i}}U_{s,e_i}
   =\xi^2U_{s,e_i}U_{s,\beta_{s,i}}.
\]
A nonzero scalar unitary can satisfy this relation in $E$ only
when $\xi^2=1$, a contradiction.

For distinct seeds $s,t$, choose $x\in t\setminus s$.
If $C_\xi/(K_s+K_t)$ were nonzero, its quotient maps from
$C_\xi/K_s=D_s(\xi)$ and $C_\xi/K_t=D_t(\xi)$ would send
$z_x$ to the same element. That element is unitary from the
$t$ coordinate, contradicting the preceding paragraph in the
$s$ coordinate. Hence $K_s+K_t=C_\xi$.
Here $K_s+K_t$ is closed because its image modulo $K_s$ is the
closed image of the $C^*$-algebra $K_t$; hence the common quotient
is a $C^*$-algebra.

Pairwise comaximality gives surjectivity onto the product as follows. For each fixed $s$ and every $t\ne s$, choose
$e_{st}\in K_t$ with $e_{st}=1$ modulo $K_s$.
The product $e_s=\prod_{t\ne s}e_{st}$, in any fixed order,
belongs to every $K_t$ with $t\ne s$ and equals $1$ modulo $K_s$.
Given prescribed coordinates, lift the $s$th one to $c_s\in C_\xi$.
Then $\sum_s c_se_s$ has precisely those coordinates.
The joint map is injective because $\bigcap_sK_s=0$, proving
\eqref{part4:eq:nonresonant-product}.
\end{proof}

\begin{proposition}\label{part4:prop:seed-defects}
For every $\xi\in\T$, the ideal $K_s$ is generated by the unitary
defects
\[
 1-z_{X_{s,j}}^*z_{X_{s,j}},\qquad
 1-z_{X_{s,j}}z_{X_{s,j}}^*\qquad(1\le j\le2n).
\]
A mutable variable $x$ has a unitary normalized image in
$D_s(\xi)$ if and only if $x\in s$.
\end{proposition}
\begin{proof}
Let $J_s$ be the ideal generated by these defects. Equation
\eqref{part4:eq:seed-unitaries} gives $J_s\subseteq K_s$.
In $C_\xi/J_s$ all normalized seed variables are unitaries.
The cleared identities of Lemma~\ref{part4:lem:clearing} then express
every other generator in the $C^*$-algebra generated by those
unitaries. Write $D_s^u(\xi)$ for the universal quantum torus
with skew form $\Lambda_s$ from Lemma~\ref{part4:lem:folner}.
The quotient unitaries satisfy its relations, giving surjections
\[
 D_s^u(\xi)\longrightarrow C_\xi/J_s\longrightarrow D_s(\xi).
\]
Their composite is the regular map. Lemma~\ref{part4:lem:folner} makes
that composite an isomorphism; hence both arrows are isomorphisms
and $J_s=K_s$.

If $x\in s$, its normalized image is unitary by
\eqref{part4:eq:seed-unitaries}. If $x\notin s$ and its image were
unitary, the convexity argument in Theorem~\ref{part4:thm:product}
would make all its support unitaries scalar multiples of one
another. Lemma~\ref{part4:lem:support-pair} gives two distinct support
exponents. Their regular unitaries send $\delta_0$ to distinct
standard basis vectors, so they cannot be scalar multiples.
This proves the converse for every parameter.
\end{proof}

\section{The two resonant fibers}\label{part4:sec:resonance}

At $\xi=1$, the Fourier transform identifies $D_s(1)$ with
$C(\T^{2n})=C(S_s)$.  Define
\begin{equation}\label{part4:eq:classical-boundary-embedding}
 \iota_+:C(S_P)\longrightarrow\prod_{s\in\mathscr T}D_s(1),
 \qquad f\longmapsto(f|_{S_s})_{s\in\mathscr T}.
\end{equation}
This is an isometric $*$-homomorphism because $S_P=\bigcup_s S_s$.
Under this map the classical function $z_x=x/w_x$ has image $z_x(1)$.
The cluster and frozen coordinate functions separate points of $S_P$:
agreement on the frozen coordinates also determines their inverse values,
so agreement on these coordinates implies agreement on the dense algebra
$\mathcal A$ and hence on $\mathcal B_P$.
The complex Stone--Weierstrass theorem therefore gives
\begin{equation}\label{part4:eq:positive-resonance}
 C_1=\iota_+\bigl(C(S_P)\bigr).
\end{equation}

The comparison with $\xi=-1$ uses quadratic refinements.  The algebraic
sign mechanism is the one in \cite[Section~3.3]{part4:Liu}; we give the formulas
needed for the regular completions.

Put $\mathbb F_2=\Z/2\Z$; all identities involving $\chi_s$ are
read modulo $2$.

\begin{lemma}\label{part4:lem:quadratic-signs}
For every seed $s$ there is a function
$\chi_s:\Z^{2n}\to\mathbb F_2$ satisfying
\begin{align}
 \chi_s(a+b)&=\chi_s(a)+\chi_s(b)+a^T\Lambda_s b,
                                                   \label{part4:eq:quadratic-refinement}\\
 \chi_s(\beta_{s,j})&=1\qquad(1\le j\le n).
                                                   \label{part4:eq:odd-columns}
\end{align}
Under mutation the rule $\chi'=\chi\circ E$ preserves these conditions.
The two terms in every exchange relation have the same sign.
\end{lemma}

\begin{proof}
For any integral skew matrix $\Lambda$ and specified values
$r_j=\chi(e_j)$, the formula
\[
 \chi(a)=\sum_j r_ja_j+\sum_{i<j}\Lambda_{ij}a_ia_j
\]
defines the unique refinement with these basis values.  In particular,
$\chi(-a)=\chi(a)$ and
$\chi(a+cb)=\chi(a)+c\chi(b)+c\,a^T\Lambda b$ for every integer $c$.
For the initial principal pair, take $r_j=0$ for $j\le n$ and $r_j=1$
for $j>n$.  The column $\beta_{0,j}=(B_0e_j,e_j)$ has exactly one
nonzero frozen entry.  The mutable--mutable block of $\Lambda_0$ is
zero, its mixed contribution to $\chi_0(\beta_{0,j})$ is
$-(B_0)_{jj}=0$, and the frozen--frozen contribution is zero.  Thus
$\chi_0(\beta_{0,j})=1$.

Consider mutation at $k$, suppress the seed subscript, and put
\[
 A=-e_k+[\beta_k]_+,\qquad C=-e_k+[-\beta_k]_+.
\]
Then $A-C=\beta_k$.  Compatibility and $C_k=-1$ give
\[
 A^T\Lambda C=\beta_k^T\Lambda C=-1.
\]
Consequently
\begin{equation}\label{part4:eq:exchange-sign-agreement}
 \chi(A)+\chi(C)=\chi(\beta_k)+A^T\Lambda C=0.
\end{equation}
Use the matrices $E,F$ of \eqref{part4:eq:mutation-factors}, and set
$\chi'=\chi\circ E$.  Since $\Lambda'=E^T\Lambda E$, this is a
refinement for the mutated form.  Moreover,
\[
 E\beta'_k=-\beta_k,
 \qquad E\beta'_j=\beta_j+c\beta_k\quad(j\ne k),
 \qquad c=[-b_{kj}]_+.
\]
For $j\ne k$, compatibility yields
$\beta_j^T\Lambda\beta_k=b_{jk}=-b_{kj}$, hence
\[
 \chi'(\beta'_j)=1+c-cb_{kj}.
\]
If $c=0$, this is $1$.  If $c>0$, then $b_{kj}=-c$ and the correction
is $c(1+c)$, which is even.  Also
$\chi'(\beta'_k)=\chi(-\beta_k)=1$.  This proves preservation of
\eqref{part4:eq:odd-columns}.  Formula \eqref{part4:eq:exchange-sign-agreement}
proves the assertion about the exchange terms at every step.
\end{proof}

\begin{theorem}\label{part4:thm:sign}
There are $*$-isomorphisms
\[
 \Psi_{s,\xi}:D_s(\xi)\longrightarrow D_s(-\xi),
 \qquad U_{s,a}(\xi)\longmapsto
          (-1)^{\chi_s(a)}U_{s,a}(-\xi),
\]
whose product restricts to an isomorphism
$\Psi_\xi:C_\xi\to C_{-\xi}$.  For every cluster or frozen generator
$x$, including frozen inverses, there is a sign $\varepsilon_x$ such that
\begin{equation}\label{part4:eq:joint-sign-map}
 \Psi_\xi\bigl(z_x(\xi)\bigr)=\varepsilon_xz_x(-\xi).
\end{equation}
These maps also restrict to completely isometric isomorphisms
$A_\xi\to A_{-\xi}$, and
$\Psi_{-\xi}\Psi_\xi=\operatorname{id}$.
In particular, with $\iota_-:=\Psi_1\iota_+$,
\begin{equation}\label{part4:eq:negative-resonance}
 C_{-1}=\iota_-\bigl(C(S_P)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
The sign identity \eqref{part4:eq:quadratic-refinement} gives
\[
 (-1)^{\chi_s(a)+\chi_s(b)}(-\xi)^{a^T\Lambda_s b}
 =(-1)^{\chi_s(a+b)}\xi^{a^T\Lambda_s b},
\]
which proves multiplicativity on the based monomials.
The equality $\chi_s(-a)=\chi_s(a)$ proves preservation of adjoints.
On $\ell^2(\Z^{2n})$ define the diagonal unitary
$W_s\delta_b=(-1)^{\chi_s(b)}\delta_b$.  Direct evaluation gives
\begin{align*}
 W_sU_{s,a}(\xi)W_s^*\delta_b
 &=(-1)^{\chi_s(a+b)+\chi_s(b)}\xi^{a^T\Lambda_s b}\delta_{a+b}\\
 &=(-1)^{\chi_s(a)}(-\xi)^{a^T\Lambda_s b}\delta_{a+b}.
\end{align*}
Thus the monomial map extends isometrically at every matrix level to
$D_s(\xi)$.

We next check that the seed maps carry the joint generators to joint
generators with one common sign.  Perform this check first with the
formal parameter $v$.  The initial signed torus map is an isomorphism
from the torus with parameter $v$ to the one with parameter $-v$.
It extends to their skew fields.  If the exchange variable is
$M_s(A)+M_s(C)$, formula \eqref{part4:eq:exchange-sign-agreement} sends it to
\[
 (-1)^{\chi_s(A)}\bigl(M_s^{(-v)}(A)+M_s^{(-v)}(C)\bigr).
\]
The signs of the unchanged variables are $(-1)^{\chi_s(e_j)}$.
The signs of the new ordered variables are therefore
$(-1)^{\chi_s(Ee_j)}$, exactly the basis values of $\chi_s\circ E$.
The based-monomial multiplication then determines the sign of every
new monomial by \eqref{part4:eq:quadratic-refinement}.  Induction proves
compatibility with every quantum mutation.

For a fixed quantum variable the resulting sign is independent of the
mutation path: it is its image under the one fixed initial skew-field
isomorphism, and a nonzero formal variable cannot equal its negative.
In particular, the refinements obtained on a returning seed agree on
the basis and hence on the whole lattice.  Comparing coefficients in
the formal Laurent expansion yields
\begin{equation}\label{part4:eq:laurent-sign-coefficients}
 c_{x,s,a}(-v)=\varepsilon_x(-1)^{\chi_s(a)}c_{x,s,a}(v).
\end{equation}
This is a Laurent-polynomial identity, so it can be specialized at every
$v=\xi\in\T$.

The positive constants $p_s^a/w_x$ in the joint realization do not
depend on $\xi$.  Applying \eqref{part4:eq:laurent-sign-coefficients} term by
term therefore proves \eqref{part4:eq:joint-sign-map}.  The product of the
seed isomorphisms carries the generating set of $C_\xi$ onto that of
$C_{-\xi}$, and likewise for $A_\xi$.  Applying it twice fixes every
based monomial.  Finally, \eqref{part4:eq:positive-resonance} gives
\eqref{part4:eq:negative-resonance}.
\end{proof}

\section{The continuous field}\label{part4:sec:field}

Fix a nonempty compact set $X\subseteq\T$.  For an integral skew form $\Lambda$ on $\Z^m$, write
$D_\Lambda(\xi)$ for the regular algebra generated on
$\ell^2(\Z^m)$ by
$U_g(\xi)\delta_b=\xi^{g^{\mathsf T}\Lambda b}\delta_{g+b}$.
A finite Fourier section is an expression
\begin{equation}\label{part4:eq:fourier-section}
 a(\xi)=\sum_{g\in H}c_g(\xi)U_g(\xi),
 \qquad H\subset\Z^m\text{ finite},\quad c_g\in C(X).
\end{equation}
These sections form a unital $*$-algebra under the fiberwise Weyl
product.  Their norm is
$\|a\|=\sup_{\xi\in X}\|a(\xi)\|$.
Write $D_\Lambda(X)$ for its completion.  This realizes the quantum
torus field directly; continuous fields associated with group cocycles
were studied in \cite{part4:Rieffel}.

\begin{proposition}\label{part4:prop:torus-field}
The algebra $D_\Lambda(X)$ is a nuclear continuous $C(X)$-algebra with
fiber $D_\Lambda(\xi)$ at every $\xi\in X$.
\end{proposition}

\begin{proof}
Let $F_N=[-N,N]^m\cap\Z^m$ and use the completely positive maps
$\alpha_{F_N,\xi},\beta_{F_N,\xi}$ of Lemma~\ref{part4:lem:folner}.
For $a$ as in \eqref{part4:eq:fourier-section}, their composite and
contractivity give
\begin{equation}\label{part4:eq:uniform-field-estimate}
 0\le \|a(\xi)\|-\|\alpha_{F_N,\xi}(a(\xi))\|
 \le\sum_{g\in H}|c_g(\xi)|\bigl(1-\phi_{F_N}(g)\bigr),
\end{equation}
with $\phi_F$ as in Lemma~\ref{part4:lem:folner}.
Choose $R$ such that $|g_j|\le R$ for all $g\in H$ and all $j$.
If $2N+1\ge R$, then
\[
 1-\phi_{F_N}(g)
 =1-\prod_{j=1}^m\left(1-\frac{|g_j|}{2N+1}\right)
 \le\frac{mR}{2N+1}.
\]
The entries of the finite matrix
$\alpha_{F_N,\xi}(a(\xi))$ are continuous functions of $\xi$.
Because the right side of \eqref{part4:eq:uniform-field-estimate} tends to
zero uniformly on $X$, the function $\xi\mapsto\|a(\xi)\|$ is
continuous.  Uniform approximation gives the same conclusion for every
element of $D_\Lambda(X)$.

Evaluation at $\xi_0$ is a $*$-homomorphism with closed image containing
every $U_g(\xi_0)$, and hence is onto $D_\Lambda(\xi_0)$.
If $a(\xi_0)=0$, choose a neighborhood $V$ of $\xi_0$ on which
$\|a(\xi)\|<\epsilon$, and a function $h\in C(X)$ with
$0\le h\le1$, $h(\xi_0)=0$, and $h=1$ outside $V$.
Then $\|a-ha\|\le\epsilon$.  It follows that
\begin{equation}\label{part4:eq:torus-field-kernel}
 \ker\operatorname{ev}_{\xi_0}
 =\overline{C_0(X\setminus\{\xi_0\})D_\Lambda(X)}.
\end{equation}
This proves the asserted quotient-fiber description and continuity.

The maps in Lemma~\ref{part4:lem:folner} also give $C(X)$-linear UCP maps
\[
 D_\Lambda(X)\xrightarrow{\alpha_{F_N}}
 M_{|F_N|}(C(X))\xrightarrow{\beta_{F_N}}D_\Lambda(X).
\]
Their formulas have continuous matrix entries and continuous Fourier
coefficients, respectively.  The fiberwise complete positivity and
uniform norm bounds extend them to the displayed completions.
Their composite converges in norm to the identity on every finite
Fourier section, uniformly on $X$, and therefore on the completion.
For a finite family of matrix-valued continuous functions, evaluation
at finitely many points followed by a subordinate partition of unity
approximates the family uniformly by UCP maps through a finite direct
sum of matrix algebras. Explicitly, for points $\xi_1,\ldots,\xi_r$
and a subordinate partition of unity $h_1,\ldots,h_r$, the maps are
\[
 f\longmapsto(f(\xi_j))_{j=1}^r,
 \qquad (A_j)_{j=1}^r\longmapsto\sum_{j=1}^r h_j A_j.
\]
Both are UCP. Choose the cover so that each function varies by less
than the prescribed error on every member. Composing these maps with
$\alpha_{F_N}$ and $\beta_{F_N}$ gives completely positive
finite-dimensional approximations for $D_\Lambda(X)$.
Thus it is nuclear.
\end{proof}

For the cluster pattern put
\[
 D_s(X):=D_{\Lambda_s}(X),\qquad
 \mathfrak D(X):=\prod_{s\in\mathscr T}D_s(X).
\]
Every joint normalized generator $z_x$ is a section of
$\mathfrak D(X)$: its $s$-coordinate is the finite sum
\[
 \sum_a c_{x,s,a}(\xi)\frac{p_s^a}{w_x}U_{s,a}(\xi).
\]
Define
\begin{equation}\label{part4:eq:joint-field-definition}
 \mathfrak C(X):=C^*(C(X)1,z_x)
 \subseteq\mathfrak D(X),
\end{equation}
where $x$ ranges over the mutable and frozen variables and the frozen
inverses.

\begin{theorem}\label{part4:thm:field}
The algebra $\mathfrak C(X)$ is a nuclear continuous $C(X)$-algebra
whose fiber at $\xi$ is the concrete envelope $C_\xi$.
Its section algebra is
\begin{equation}\label{part4:eq:field-sections}
 \mathfrak C(X)=\left\{a\in\mathfrak D(X):
 \begin{array}{ll}
 a(1)\in\iota_+(C(S_P))&\text{if }1\in X,\\
 a(-1)\in\iota_-(C(S_P))&\text{if }-1\in X
 \end{array}\right\}.
\end{equation}
For $X=\T$, the maps of Theorem~\ref{part4:thm:sign} define an involutive
field isomorphism covering $\xi\mapsto-\xi$.
\end{theorem}

\begin{proof}
The norm of a section of $\mathfrak D(X)$ is the maximum of finitely
many continuous fiber norms.  Hence every element of $\mathfrak C(X)$
has continuous norm.  Its evaluation image is the closed $*$-algebra
generated by the $z_x(\xi)$, namely $C_\xi$.  The cutoff argument
in \eqref{part4:eq:torus-field-kernel} applies inside $\mathfrak C(X)$,
since it contains $C(X)1$, and gives
\[
 \ker(\operatorname{ev}_{\xi_0}|_{\mathfrak C(X)})
 =\overline{C_0(X\setminus\{\xi_0\})\mathfrak C(X)}.
\]
Thus these are its actual quotient fibers.

The projection of $\mathfrak C(X)$ to $D_s(X)$ is onto: its image
contains $C(X)$ and all the coordinate unitaries of seed $s$.
Proposition~\ref{part4:prop:torus-field} and the finite subdirect-product
lemma, Lemma~\ref{part4:lem:subdirect-nuclear}, imply nuclearity.

To determine all sections, let $a\in\mathfrak D(X)$ satisfy
$a(\xi)\in C_\xi$ for every $\xi\in X$.
Surjectivity of evaluation gives, for each $\xi$, an element
$b_\xi\in\mathfrak C(X)$ with $b_\xi(\xi)=a(\xi)$.
For a fixed $\epsilon>0$, continuity gives a neighborhood $V_\xi$
on which $\|a-b_\xi\|<\epsilon$ fiberwise.  Choose a finite
subcover $V_{\xi_1},\ldots,V_{\xi_r}$ and a nonnegative subordinate
partition of unity $h_1,\ldots,h_r$.  Then
\[
 b:=\sum_{j=1}^r h_jb_{\xi_j}\in\mathfrak C(X),
 \qquad
 \|a(\eta)-b(\eta)\|
 \le\sum_j h_j(\eta)\|a(\eta)-b_{\xi_j}(\eta)\|
 \le\epsilon
\]
for every $\eta\in X$.  Closedness proves $a\in\mathfrak C(X)$.
Theorem~\ref{part4:thm:product} identifies $C_\xi$ with the whole ambient
fiber for $\xi\ne\pm1$; equations \eqref{part4:eq:positive-resonance} and
\eqref{part4:eq:negative-resonance} identify the remaining two images.
This proves \eqref{part4:eq:field-sections}.

For $X=\T$, define on finite Fourier sections
\[
 (\mathcal Ja)_s(\xi):=\Psi_{s,-\xi}\bigl(a_s(-\xi)\bigr).
\]
Its coefficients are continuous, it preserves the supremum norm, and
$\mathcal J^2=1$.  It extends to $\mathfrak D(\T)$, sends a scalar
function $h(\xi)$ to $h(-\xi)$, and sends $z_x$ to
$\varepsilon_xz_x$.  Thus it preserves $\mathfrak C(\T)$ and has
the stated action on its fibers.
\end{proof}

For an arc $\xi=e^{i\theta}$, $I=[-\epsilon,\epsilon]$ with
$0<\epsilon<\pi$, use $\mathfrak C(I)$ and $D_s(I)$ for the
corresponding section algebras in this parameter.  Let
$D_s^0(I)=\{a\in D_s(I):a(0)=0\}$.
Equation \eqref{part4:eq:field-sections} gives the short exact sequence
\begin{equation}\label{part4:eq:local-field-extension}
 0\longrightarrow\prod_{s\in\mathscr T}D_s^0(I)
 \longrightarrow\mathfrak C(I)
 \xrightarrow{\operatorname{ev}_0}C(S_P)\longrightarrow0,
\end{equation}
where the last map uses $\iota_+^{-1}$.

\section{The commutator obstruction}\label{part4:sec:obstruction}

Write $u_{s,a}(\zeta)=\zeta^a$ for the character corresponding to
$U_{s,a}(1)$.  On $C^\infty(\T^{2n})$, the constant Poisson bracket
associated with seed $s$ is specified by
\begin{equation}\label{part4:eq:seed-poisson-bracket}
 \{u_{s,a},u_{s,b}\}_s=2a^T\Lambda_sb\,u_{s,a+b}.
\end{equation}
Equivalently, in angular coordinates $t_1,\ldots,t_{2n}$ it is
$\{f,g\}_s=-2\sum_{i,j}(\Lambda_s)_{ij}
(\partial f/\partial t_i)(\partial g/\partial t_j)$.
The Weyl relation gives
\[
 \frac{[U_{s,a}(e^{i\theta}),U_{s,b}(e^{i\theta})]}{i\theta}
 =\frac{2\sin(\theta a^T\Lambda_s b)}{\theta}
       U_{s,a+b}(e^{i\theta}),
\]
whose value at $\theta=0$ is \eqref{part4:eq:seed-poisson-bracket}.

\begin{theorem}\label{part4:thm:obstruction}
Let $x$ be a mutable cluster variable and $z_x(\xi)$ its normalized
joint section.  The section
\begin{equation}\label{part4:eq:double-commutator-section}
 \frac{[z_x(e^{i\theta}),[z_x(e^{i\theta}),z_x(e^{i\theta})^*]]}
      {(i\theta)^2},\qquad\theta\ne0,
\end{equation}
extends to the ambient field $\mathfrak D(I)$, and its value $h$ at
$0$ satisfies
$h\notin\iota_+(C(S_P))$.  Thus it has no extension in
$\mathfrak C(I)$.
More precisely, for an adjacent exchange of $x$ with normalized positive
weights $a,b$, one has
\begin{equation}\label{part4:eq:obstruction-distance}
 \operatorname{dist}\bigl(h,\iota_+(C(S_P))\bigr)\ge4ab>0.
\end{equation}
\end{theorem}

\begin{proof}
Choose a seed $s$ containing $x=X_{s,k}$ and let $t=\mu_k(s)$.
In the $s$-coordinate, $z_x(\xi)$ is a unitary for every parameter,
so both commutators in \eqref{part4:eq:double-commutator-section} vanish.
In the $t$-coordinate the reverse exchange has the based form
\begin{equation}\label{part4:eq:adjacent-two-term-model}
 \begin{gathered}
 z=aU_A+bU_C,\qquad a=\frac{p_t^A}{w_x},\quad b=\frac{p_t^C}{w_x},\\
 A=-e_k+[\beta_{t,k}]_+,\qquad C=-e_k+[-\beta_{t,k}]_+.
 \end{gathered}
\end{equation}
Here $a,b>0$ and $a+b=1$ by the classical exchange evaluated at $P$.
Suppress the index $t$, put $d=A-C$, and write
$\ell=A^T\Lambda_tC$.  Compatibility gives
\[
 \ell=\beta_{t,k}^T\Lambda_tC=C_k=-1,
 \qquad A^T\Lambda_td=C^T\Lambda_td=-\ell.
\]
The four mixed products in $zz^*-z^*z$ yield
\begin{equation}\label{part4:eq:first-commutator-exact}
 [z,z^*]=ab(\xi^{-\ell}-\xi^\ell)(U_d-U_{-d}).
\end{equation}
For $V=A$ or $C$, the Weyl relation gives
\[
 [U_V,U_d]=(\xi^{-\ell}-\xi^\ell)U_{V+d},\qquad
 [U_V,U_{-d}]=-(\xi^{-\ell}-\xi^\ell)U_{V-d}.
\]
Substitution into \eqref{part4:eq:first-commutator-exact} proves the exact
identity
\begin{equation}\label{part4:eq:second-commutator-exact}
 \begin{split}
 [z,[z,z^*]]={}&ab(\xi^{-\ell}-\xi^\ell)^2\\
 &\quad\cdot
 \bigl(aU_{A+d}+bU_{C+d}+aU_{A-d}+bU_{C-d}\bigr).
 \end{split}
\end{equation}
Since $(e^{-i\ell\theta}-e^{i\ell\theta})/(i\theta)$ tends to
$-2\ell$, the $t$-coordinate has the finite Fourier limit
\begin{equation}\label{part4:eq:second-commutator-limit}
 h_t=4\ell^2ab(a u_A+b u_C)(u_d+u_{-d}).
\end{equation}

The ambient extension exists in every seed. Let $\Lambda$ be its skew form
and write the finite Laurent sum as
$z(\theta)=\sum_{\alpha\in H}f_\alpha(\theta)U_\alpha(e^{i\theta})$,
where each $f_\alpha$ is smooth, and put
\[
 k_r(\theta)=
 \begin{cases}2\sin(r\theta)/\theta,&\theta\ne0,\\2r,&\theta=0.\end{cases}
\]
The Weyl relation gives the exact formula
\begin{equation}\label{part4:eq:general-double-commutator}
 \begin{split}
 \frac{[z,[z,z^*]]}{(i\theta)^2}
 =\sum_{\alpha,\beta,\gamma\in H}{}&
 f_\alpha f_\beta\overline{f_\gamma}\,
 k_{-\beta^{\mathsf T}\Lambda\gamma}(\theta)\,
 k_{\alpha^{\mathsf T}\Lambda(\beta-\gamma)}(\theta)\\
 &\hspace{15mm}\cdot U_{\alpha+\beta-\gamma}(e^{i\theta}).
 \end{split}
\end{equation}
The first factor comes from $[U_\beta,U_{-\gamma}]$ and the second
from $[U_\alpha,U_{\beta-\gamma}]$. Every coefficient extends smoothly
to $0$.
Proposition~\ref{part4:prop:torus-field} makes these finite Fourier
extensions sections of all the $D_s(I)$.

The identity phase in each seed represents the same character $P$
of $\mathcal B_P$.  At this phase all $u_A,u_C,u_d,u_{-d}$ equal
$1$.  Thus $h_s(P)=0$, whereas
\[
 h_t(P)=8\ell^2ab=8ab.
\]
Every element of $\iota_+(C(S_P))$ has one value $c\in\C$ at these
two copies of $P$.  Consequently its distance from $h$ is at least
\[
 \max\{|c|,|8ab-c|\}\ge4ab.
\]
Any extension in $\mathfrak C(I)$ must have this ambient value at
zero: the norm of the difference of two continuous sections vanishing
on $I\setminus\{0\}$ also vanishes at zero.
This proves \eqref{part4:eq:obstruction-distance} and excludes an extension
of \eqref{part4:eq:double-commutator-section} in $\mathfrak C(I)$ by
Theorem~\ref{part4:thm:field}.
\end{proof}

\begin{corollary}\label{part4:cor:poisson-obstruction}
There is no complex subalgebra $\mathcal P\subseteq C(S_P)$ containing
every $z_x$ and $\overline{z_x}$ and equipped with a Poisson bracket
for which each seed restriction is a Poisson homomorphism
\[
 \mathcal P\longrightarrow
 \bigl(C^\infty(\T^{2n}),\{\ ,\ \}_s\bigr),
\]
with bracket \eqref{part4:eq:seed-poisson-bracket}.
\end{corollary}

\begin{proof}
Take the variable and adjacent seeds in Theorem~\ref{part4:thm:obstruction}.
If such $\mathcal P$ existed, it would contain
$g=\{z_x,\overline{z_x}\}$ and $h=\{z_x,g\}$.
In seed $s$, $z_x=u_{s,e_k}$, so $g|_{S_s}=h|_{S_s}=0$.
In seed $t$, formula \eqref{part4:eq:adjacent-two-term-model} gives
\[
 g|_{S_t}=-2\ell ab(u_d-u_{-d}),\qquad
 h|_{S_t}=4\ell^2ab(a u_A+b u_C)(u_d+u_{-d}).
\]
At the common point $P$ these formulas give simultaneously $h(P)=0$
and $h(P)=8ab>0$, which contradicts $h\in C(S_P)$.
\end{proof}

% END SOURCE 4_ADE_Shilov_boundaries.tex
\endgroup

\clearpage
\part{Cluster structures on nodal bundle sections}
\begingroup
\let\theorem\ClusterFourtheorem
\let\endtheorem\endClusterFourtheorem
\let\proposition\ClusterFourproposition
\let\endproposition\endClusterFourproposition
\let\lemma\ClusterFourlemma
\let\endlemma\endClusterFourlemma
\let\corollary\ClusterFourcorollary
\let\endcorollary\endClusterFourcorollary
\let\definition\ClusterFourdefinition
\let\enddefinition\endClusterFourdefinition
\let\example\ClusterFourexample
\let\endexample\endClusterFourexample
\let\remark\ClusterFourremark
\let\endremark\endClusterFourremark
\let\C\ClusterFourC
\let\Z\ClusterFourZ
\let\N\ClusterFourN
\let\Gm\ClusterFourGm
\let\Spec\ClusterFourSpec
\let\Az\ClusterFourAz
\let\Reg\ClusterFourReg
\let\Sing\ClusterFourSing
\let\PIdeg\ClusterFourPIdeg
\let\Frac\ClusterFourFrac
\let\gldim\ClusterFourgldim
\let\GKdim\ClusterFourGKdim
\let\gr\ClusterFourgr
\let\Ext\ClusterFourExt
\let\Hom\ClusterFourHom
\let\End\ClusterFourEnd
\let\Pic\ClusterFourPic
\let\Cl\ClusterFourCl
\let\Cox\ClusterFourCox
\let\Res\ClusterFourRes
\let\Pf\ClusterFourPf
\let\supp\ClusterFoursupp
\let\tr\ClusterFourtr
\let\rk\ClusterFourrk
\let\id\ClusterFourid
\let\codim\ClusterFourcodim
\let\Stab\ClusterFourStab
\let\Ad\ClusterFourAd
\setlist{itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\ClusterPartContents{cl6}
% BEGIN SOURCE 6_Cluster_structures_on_nodal_bundle_sections(1).tex
\section{Introduction}

Vector bundles on curves of arithmetic genus one provide a geometric
source of quadratic Poisson brackets and noncommutative polynomial
algebras. Atiyah's classification \cite{part6:Atiyah1957} describes the
bundles on a smooth elliptic curve. Sklyanin \cite{part6:Sklyanin1982}
introduced a four-generator quadratic algebra from Baxter's
eight-vertex $R$-matrix, together with its quadratic Poisson limit.
Odesskii and Feigin \cite{part6:OF1989} extended this construction to
elliptic algebras depending on a curve, discrete coprime parameters
and a translation parameter. Their commutative limits
carry homogeneous quadratic Poisson brackets. Feigin and Odesskii
related these structures to vector bundles and extension spaces in
\cite{part6:FO1998}. For translations of finite order, the centers already
exhibit arithmetic distinctions and descriptions involving invariant
subalgebras and finite central extensions \cite{part6:OF1995}. Odesskii's
survey \cite{part6:Odesskii2002} describes the connections with PBW
algebras, deformation quantization and integrable systems.

Polishchuk \cite{part6:Polishchuk1998} constructed Poisson structures on
moduli spaces of bundles with sections and studied the associated
birational maps. This construction relates the section and extension
descriptions of elliptic Poisson geometry. On a nodal curve,
normalization and gluing make the underlying bundles particularly
explicit. Burban and Kreussler \cite{part6:BK2005} studied Fourier--Mukai
transforms and semistable sheaves on nodal Weierstrass cubics, while
the classification of simple bundles on reduced plane cubics was
developed in \cite{part6:BDG2012}. Hua and Polishchuk \cite{part6:HP2024Bos}
constructed Poisson structures on moduli of complexes and chains on
Gorenstein Calabi--Yau curves. Their work on Kodaira cycles
\cite{part6:HP2025}, in its revised form, relates the resulting brackets
to a torus twist of the standard bracket on positroid varieties.

We consider a simple rank-two bundle $E$ of odd degree $N=2m+1$ on
an irreducible nodal genus-one curve. Its pullback to the
normalization is $\mathcal O(m)\oplus\mathcal O(m+1)$. After choosing
the gluing coordinates, a section is represented by two polynomials
whose endpoint coefficients are identified. A Green kernel on the
normalization computes the section Poisson bracket in these
coefficients. The resultant of the two polynomials records the
divisor of sections with a zero.

The determinant coordinates used below also belong to the theory of
rational functions and integrable lattices. Faybusovich and Gekhtman
\cite{part6:FG2000} constructed compatible Poisson brackets on spaces of
rational functions. Fomin and Zelevinsky introduced cluster
algebras in \cite{part6:FZ2002}, motivated by dual canonical bases and
total positivity. Gekhtman, Shapiro and Vainshtein
\cite{part6:GSV2003} developed the relation between cluster structures and
compatible Poisson brackets, and subsequently used Hankel minors and
cluster transformations in the study of Coxeter--Toda flows
\cite{part6:GSV2011}. Finkelberg, Kuznetsov, Rybnikov and Dobrovolska
\cite{part6:FKR2018} studied the cluster geometry of trigonometric zastava
through a moduli problem on a nodal genus-one curve. In the present
section model, trailing minors of an interleaved Sylvester matrix
give the initial cluster. We prove that the corresponding upper
cluster algebra is the full polynomial ring of section coefficients,
with the resultant retained as a polynomial frozen variable.

We also identify a source of this section bracket in a two-row
Poisson reduction obtained by quasi-Poisson fusion and passage to
invariant functions \cite{part6:AKSM2002}. An explicit change of residual
coordinates, followed by rational interpolation at fixed spectral points,
gives the projective section model. The accompanying matrices are
retained throughout the reduction. Opposite Krylov flags and a
Pad\'e normalization produce a rational projective gauge in which
their mixed brackets with the section coordinates vanish. The
remaining tensor is identified through the boundary values of the
associated Hecke kernel. Burban, Galinat and Stolin \cite{part6:BGS2017}
constructed quasi-trigonometric solutions of the classical
Yang--Baxter equation from simple bundles on a nodal cubic. We
identify our attachment tensor with the finite boundary tensor of their
rank-$N$, degree-two nodal model, with the shift-two gluing convention
made explicit.

Related birational Poisson maps between Cremmer--Gervais spaces and
spaces of rational functions have recently been used to construct
generalized cluster structures in \cite{part6:GSV2026}.

Our mutation arguments use the upper-bound theory of
Berenstein, Fomin and Zelevinsky \cite{part6:BFZ2005} and the quantum
framework of Berenstein and Zelevinsky \cite{part6:BZ2005}. The quantum
coefficient relations arise from path polynomials in a
nearest-neighbor quantum torus. Their lattice antecedents include
the exchange relations and quantum Volterra systems of
\cite{part6:Babelon1990,part6:Volkov1992,part6:FV1993}, the seven-vertex relations of
\cite{part6:AHZ1997}, and the quantizations of the Volterra hierarchy in
\cite{part6:CMW2022}. We give an integral quadratic presentation, prove
that its ordered coefficient monomials form a PBW basis, and identify
it with the integral upper quantum cluster algebra. The prescribed
endpoint closure determines the central quantum resultant and the
normalization of the semiclassical section bracket.

Root-of-unity quantum cluster algebras were developed in
\cite{part6:NTY2025}; their upper algebras, centers and Cayley--Hamilton
structures were studied by Huang, L\^e and Yakimov \cite{part6:HLY2023}.
Poisson geometry and Azumaya loci in this setting are treated by
Muller, Nguyen, Trampel and Yakimov \cite{part6:MNTY2024}. These theories
relate the arithmetic of seed quantum tori to the global algebra
obtained from their charts. For our algebra, denote the commutation
parameter by $q$. When $q$ has odd order $\ell$, put
$g=\gcd(\ell,N)$ and $d=\ell/g$.
Let $S$ be the polynomial ring of section coefficients and $h$ the
resultant of the two section polynomials, with the $\mu_g^2$-action
on $S$ specified in Theorem~\ref{part6:intro:main}.
We compute the full center in the natural coefficients, obtaining
$S^{\mu_g^2}[z]/(z^d-h)$. The computation uses a partial Frobenius
map with a quantum affine source and applies to the noncoprime
orders as well. It also gives the PI degree and the ranks over an
explicit central polynomial subalgebra. Using codimension-one
charts and the homological methods of \cite{part6:BG1997,part6:GL2004}, we prove
that the Azumaya locus equals the regular locus of the full center,
including its intersection with the resultant divisor.

The three-generator member has an established algebraic description.
For $m=1$ and $q^3\ne1$, it is linearly isomorphic to the nodal cubic
algebra $B_q(t^2)$ appearing in \cite{part6:CGWZ2025,part6:GY2026}. We give the
change of generators and treat the third-root specialization
separately. A corrected central element at a primitive fourth root
of unity is exhibited in \cite[Remark~3.7]{part6:GY2026}. Our formulas determine
the entire center at every odd order and make the boundary behavior
explicit. At order nine, the formulas give the known faithful
$\mu_3^2$ action fixing the full center
\cite[Proposition~1.8(2)]{part6:CGWZ2025}.
G\'omez and Venegas \cite[Theorem~4.4]{part6:GV2026} computed the ozone
group, the group of automorphisms fixing the center pointwise, for the
corresponding root-of-unity specializations.
Wu and Yakimov \cite{part6:WY2026} describe Frobenius and ozone
automorphism groups of quantum cluster and upper quantum cluster
algebras at odd roots of unity.

For a Kodaira cycle with an odd number of components, we extend the
polynomial construction to the rank-two bundles whose normalized
restrictions are $\mathcal O(m_i)\oplus\mathcal O(m_i+1)$, with
$m_i\ge1$, and whose gluing interchanges the two summands. Local
Sylvester seeds join cyclically, with one polynomial resultant on
each component, and their upper cluster algebra is the full
coefficient ring. An explicit Green kernel computes the projective
Poisson bracket and its compatibility on the Cox slice. This gives
a coordinate realization for the indicated odd multidegrees within
the Poisson geometry of Kodaira cycles developed in \cite{part6:HP2025}.

For every rank $k\geq2$ and positive degree $D$ coprime to $k$, an
explicit cyclic gluing model gives a simple bundle. When $D>k$, it is
globally generated and the locus of sections with a zero has codimension
$k-1$. A characteristic
polynomial construction produces simple Hecke kernels for every fixed
choice of distinct nonzero spectral parameters and modification points.
Linear equations for bundle homomorphisms then give rational frames for
these families. These constructions also explain the rationality of
the frames used in the two-row model.

\subsection{Results}

Throughout, $\N=\{0,1,2,\ldots\}$, and all schemes and algebras are over
$\C$ unless a coefficient ring is specified.

Let $C$ be an irreducible nodal genus-one curve over $\C$, let $L$ be a line
bundle of odd degree $N=2m+1\geq3$, and let $E$ be the simple rank-two bundle
with determinant $L$. Set $V=H^0(C,E)$. Proposition~\ref{part6:geo:sections}
identifies its sections with
\[
 A(t)=\sum_{i=0}^m a_it^i,
 \qquad
 B(t)=a_m+\sum_{j=1}^m b_jt^j+a_0t^{m+1}.
\]
Let $S=\C[V]$, and let $h$ be the determinant of the interleaved
Sylvester matrix of $A,B$, with the row order in
\eqref{part6:geo:sylvester}. Its trailing minors are $f_1,\ldots,f_N=h$.
In particular, for $m=1$,
$h=a_0a_1b_1-a_0^3-a_1^3$.

Let $\mathcal D$ be the quadratic coefficient algebra over
$\C[v,v^{-1}]$ defined by the three generating identities in
Section~\ref{part6:qt:section}, and write $D_\alpha$ for its specialization
at $v=\alpha\in\C^\times$. The parameter in the commutation relations
is $q=v^2$. The element $H\in\mathcal D$ defined by the central based
monomial \eqref{part6:qt:H-monomial} specializes to $h$ at $v=1$.
An upper algebra with polynomial frozen coordinate means the
intersection of the seed Laurent rings in which the mutable
coordinates are invertible and the frozen coordinate is polynomial.

\begin{theorem}\label{part6:intro:main}
For every $m\geq1$ the following statements hold.
\begin{enumerate}
\item The upper cluster algebra in Section~\ref{part6:cl:section} is $S$.
Its initial mutable variables are $f_1,\ldots,f_{N-1}$,
and $h$ is a polynomial frozen variable.
The open subset of $\mathbb P\Ext^1_C(L,\mathcal O_C)$ parametrizing
extensions with simple middle term is isomorphic to
$\mathbb P(V)\setminus V(h)$. The hypersurface $h=1$ is its $\mu_N$ Cox torsor.

\item The ordered monomials
\[
 a_0^{e_0}\cdots a_m^{e_m}b_1^{j_1}\cdots b_m^{j_m},
 \qquad e_i,j_k\in\N,
\]
form a $\C[v,v^{-1}]$-basis of $\mathcal D$.
The algebra $\mathcal D$ is the corresponding integral upper quantum
cluster algebra with polynomial frozen coordinate $H$.
Its semiclassical projective bracket with respect to $q-1$ at $v=1$
is $-N$ times the section
Poisson bracket for the convention of Proposition~\ref{part6:geo:poisson}.

\item Let $\zeta$ have odd order $\ell\geq1$, and put
\[
 g=\gcd(\ell,N),\qquad d=\ell/g.
\]
Index the commuting coefficients $(a_0,\ldots,a_m,b_1,\ldots,b_m)$
by $u_1,\ldots,u_N$. On $S=\C[u_1,\ldots,u_N]$, let
$G=\mu_g\times\mu_g$ act by
\[
 (\alpha,\beta)u_i=\alpha\beta^{m+1-i}u_i.
\]
Then
\begin{equation}\label{part6:intro:center}
 Z(D_\zeta)\simeq S^G[z]/(z^d-h),\qquad
 \PIdeg D_\zeta=\ell d^{m-1},
\end{equation}
where $z$ maps to $H$.
There is an explicitly constructed central polynomial ring $R_0$ in
$N$ generators such that $D_\zeta$ and $Z(D_\zeta)$ are free over
$R_0$ of ranks $\ell^N$ and $dg^{N-2}$, respectively.
The algebra $D_\zeta$ is also the upper quantum cluster algebra
formed after specialization.

\item The Azumaya locus is the regular locus of the full center:
\[
 \Az(D_\zeta)=\Reg\Spec Z(D_\zeta).
\]
Its closed fibers are matrix algebras of size $\ell d^{m-1}$.
\end{enumerate}
\end{theorem}

The last assertion has a coefficient criterion. Write
$Y=\{z^d=h(u)\}$, so that $\Spec Z(D_\zeta)=Y/G$.
At $\ell=1$ all points are Azumaya; at $\ell>1$ the origin is excluded.
For a point with nonempty support $J=\{i:u_i\neq0\}$, choose $i_0\in J$
and put
\[
 r(J)=\gcd\bigl(g,\{i-i_0:i\in J\}\bigr).
\]
For $d>1$, its image is Azumaya exactly when
$\nabla h(u)\neq0$ and $r(J)=1$. For $d=1<\ell$, the criterion is
$r(J)=1$.
These conditions apply to $z=0$ as well as to $z\neq0$.

The proof retains the affine boundary at each step. Routh inversion
and determinant coprimality give exact mixed charts, and a Jacobian
identity gives their codimension-one coverage. Quantum continuants
produce the coefficient relations and the PBW basis. An ordered
spectral norm constructs the partial Frobenius map; a right-ideal
division proves that its coefficients are polynomial even where
$a_m=0$. A leading-term calculation then determines the entire center.
A positive weight filtration and the central free basis extend the
Azumaya calculation from the mixed charts to every regular central
point. The finite quotient description supplies the support criterion.

The geometric identification and its Poisson normalization are proved
in Section~\ref{part6:geo:section}. Section~\ref{part6:cl:section} establishes the
classical upper structure, and Sections~\ref{part6:qt:section}--\ref{part6:qt:upper-section}
establish the quantum structure.
Section~\ref{part6:cen:section} determines the center at odd roots of unity.
Section~\ref{part6:az:section} proves the Azumaya theorem, and
Section~\ref{part6:ex:section} gives explicit three-generator formulas.
Section~\ref{part6:poly:section} treats odd polygons, their component
resultants, and their Cox Poisson brackets.
Section~\ref{part6:hr:section} constructs coprime bundles and rational
Hecke frames. Sections~\ref{part6:bridge:section}--\ref{part6:bridge:hecke-section}
give the projective interpolation, the rational matrix conjugation,
and the finite boundary tensor.

\section{Sections of a simple bundle on a nodal curve}\label{part6:geo:section}

Let \(C\) be the irreducible nodal curve of arithmetic genus one over
\(\mathbb C\).  Its normalization \(\nu:\mathbb P^1\to C\) identifies
\(0\) and \(\infty\).  We fix
\[
 m\geq1,\qquad N=2m+1,\qquad r=2m,
\]
and a line bundle \(L\) of degree \(N\) on \(C\).
A vector bundle is \emph{simple} if its endomorphisms are scalar.
Denote by
\[
 \Pi_0\subset\mathbb P\operatorname{Ext}^1_C(L,\mathcal O_C)
\]
the locus whose middle bundle is simple.

\begin{proposition}\label{part6:geo:sections}
There is one isomorphism class of simple rank-two bundles with determinant
\(L\).  After choosing the coordinate on the normalization and endpoint
frames, its sections are the pairs
\begin{equation}\label{part6:geo:pair}
 \begin{split}
 A(t)&=\sum_{i=0}^{m}a_i t^i,\\
 B(t)&=a_m+\sum_{j=1}^{m}b_jt^j+a_0t^{m+1}.
 \end{split}
\end{equation}
In particular, \(V=H^0(C,E)\) is an \(N\)-dimensional vector space with
coordinate ring
\[
 S=\mathbb C[a_0,\ldots,a_m,b_1,\ldots,b_m].
\]
\end{proposition}

\begin{proof}
Write \(\nu^*E=\mathcal O(a)\oplus\mathcal O(b)\), where \(a<b\) and
\(a+b=N\).  If \(b-a\geq2\), a nonzero section of
\(\mathcal O(b-a)(-0-\infty)\) gives an off-diagonal endomorphism of
\(\nu^*E\) vanishing at both gluing fibers.  It descends to a nonscalar
endomorphism of \(E\).  Thus a simple bundle has pullback
\(\mathcal O(m)\oplus\mathcal O(m+1)\).

Let its gluing matrix, from the fiber at \(0\) to that at \(\infty\), be
\[
 G=\begin{pmatrix}p&q\\u&w\end{pmatrix},\qquad
 \det G=\delta\ne0.
 \]
An endomorphism of the pullback has endpoint matrices
\[
 T_0=\begin{pmatrix}a&0\\c_0&b\end{pmatrix},
 \qquad
 T_\infty=\begin{pmatrix}a&0\\c_\infty&b\end{pmatrix}.
\]
The values \(c_0,c_\infty\) are independent, since they are the two
endpoint values of a section of \(\mathcal O(1)\).
The equation \(T_\infty G=GT_0\), when \(q\ne0\), first gives \(a=b\)
from its upper-right entry, and then \(c_0=c_\infty=0\).
When \(q=0\), the nonzero entries \(p,w\) leave only
\[
 p c_\infty-w c_0=(a-b)u
\]
as a constraint; nonscalar endomorphisms exist.
Thus simplicity is equivalent to \(q\ne0\).

The two endpoint values of a pullback automorphism can be chosen as
\[
 P_0=\begin{pmatrix}1&0\\p&q\end{pmatrix},
 \qquad
 P_\infty=\begin{pmatrix}1&0\\-w&q\end{pmatrix}.
\]
Their lower-left entries extend to a section of \(\mathcal O(1)\), and
\[
 P_\infty G P_0^{-1}=
 \begin{pmatrix}0&1\\-\delta&0\end{pmatrix}.
\]
This proves the fixed-determinant uniqueness.
For this normal form, descent of a section says
\[
 (A_m,B_{m+1})^{\mathsf t}
 =
 \begin{pmatrix}0&1\\-\delta&0\end{pmatrix}
 (A_0,B_0)^{\mathsf t}.
\]
Hence \(B_0=A_m\) and \(B_{m+1}=-\delta A_0\).
Under \(A(t)\mapsto A(ct)\), \(B(t)\mapsto c^m B(ct)\), the parameter
\(\delta\) becomes \(\delta c^N\).  Choose \(c\in\mathbb C^*\) with
\(\delta c^N=-1\).  The resulting coordinate description is
\eqref{part6:geo:pair}.
\end{proof}

The classification in Proposition~\ref{part6:geo:sections} is the rank-two
case of the classification on reduced plane cubics in
\cite{part6:BDG2012}.  We use its explicit gluing description below.

\subsection{The resultant and the extension open set}

Let \(F\) be the \(N\times N\) matrix whose rows are the coefficient
vectors, in ascending powers \(1,t,\ldots,t^{2m}\), of
\begin{equation}\label{part6:geo:sylvester}
 A,\ B,\ tA,\ tB,\ \ldots,\ t^{m-1}A,\ t^{m-1}B,\ t^m A.
\end{equation}
Write \(f_i\) for its trailing principal minor of size \(i\), and set
\begin{equation}\label{part6:geo:minors}
 f_0=1,\qquad h=f_N=\det F .
\end{equation}
Each \(f_i\) is homogeneous of ordinary degree \(i\).
The polynomial \(h\) is the resultant of the two homogeneous forms,
with the row order fixed by \eqref{part6:geo:sylvester}.
For \(m=1\) this convention gives
\begin{equation}\label{part6:geo:cubic}
 f_1=a_1,\qquad f_2=a_1b_1-a_0^2,\qquad
 h=a_0a_1b_1-a_0^3-a_1^3.
\end{equation}

\begin{lemma}\label{part6:geo:resultant}
The polynomial \(h\) is irreducible in \(S\).  A section of \(E\) is
nowhere zero precisely when \(h\ne0\).
\end{lemma}

\begin{proof}
At the node, evaluation is determined by the independent coefficients
\(a_0,a_m\).  At \(t\in\mathbb C^*\), the coefficient \(a_0\) gives a
nonzero first component of evaluation, and \(b_1\) gives the independent
second component \(t\).  Thus \(E\) is globally generated.
The resultant criterion on \(\mathbb P^1\) now gives the assertion
about zeroes.  The gluing is invertible, so vanishing at one point over
the node is equivalent to vanishing at the other.

For irreducibility, consider the affine incidence variety
\[
 I=\{((A,B),t)\in V\times\mathbb C^*: A(t)=B(t)=0\}.
\]
For each \(t\), these are independent linear equations: solve first for
\(a_0\) using \(A(t)=0\), then for \(b_1\) using \(B(t)=0\).
These solutions are regular in \(t,t^{-1}\).  Consequently \(I\) is
irreducible of dimension \(N-1\).

There are points of \(I\) with exactly one common root.
Take \(A=t^m-1\) and
\[
 B=1+\sum_{j=1}^m b_jt^j-t^{m+1},\qquad
 \sum_{j=1}^m b_j=0.
\]
The root \(1\) is common and is simple in \(A\).  For every other
\(m\)-th root \(\rho\), the condition \(B(\rho)=0\) is a proper linear
condition on the displayed hyperplane: the list
\(\rho,\rho^2,\ldots,\rho^m\) is not constant.
A choice outside these finitely many hyperplanes has no other common
root.  For \(m=1\), the pair \(A=t-1,\ B=1-t^2\) has this property.
It follows that the image closure of \(I\) has dimension \(N-1\).

A common zero at \(0\) or at \(\infty\) imposes the same two conditions
\(a_0=a_m=0\), a locus of codimension two in \(V\).
Every hypersurface component of \(V(h)\) therefore meets the image of
\(I\).  This image has one irreducible closure, so \(h\) has only one
irreducible factor, up to multiplicity.
At the pair constructed above, the product formula for the resultant
is a nonzero constant times the product of \(B\) over the simple roots
of \(A\).  Exactly the factor \(B(1)\) is zero, and variation of \(b_1\)
has nonzero derivative in that factor.  Thus \(h\) has a simple zero.
Its irreducible factor has multiplicity one.
\end{proof}

\begin{proposition}\label{part6:geo:torsor}
There are isomorphisms
\[
 \Pi_0\simeq \mathbb P(V)\setminus V(h),\qquad
 \operatorname{Pic}(\Pi_0)\simeq\mathbb Z/N\mathbb Z.
\]
The class of \(\mathcal O_{\mathbb P(V)}(1)\) generates this Picard
group.  The map
\[
 \{h=1\}\longrightarrow\Pi_0,\qquad s\longmapsto[s],
\]
is its Cox torsor for the trivialization of \(\mathcal O(N)\) supplied
by \(h\).  Its coordinate ring is \(S/(h-1)\), graded by ordinary
degree modulo \(N\).
\end{proposition}

\begin{proof}
A nowhere-zero section gives an exact sequence of vector bundles
\[
 0\longrightarrow\mathcal O_C\longrightarrow E
   \longrightarrow L\longrightarrow0.
\]
Conversely, the middle term of an extension in \(\Pi_0\) is isomorphic
to \(E\), by Proposition~\ref{part6:geo:sections}.  Its injection defines a
line of nowhere-zero sections, independently of that isomorphism,
since \(\operatorname{Aut}(E)=\mathbb C^*\).
These constructions work in families.  Indeed
\[
 H^1\bigl(\mathbb P^1,
   \operatorname{End}(\mathcal O(m)\oplus\mathcal O(m+1))\bigr)=0,
\]
because the summands of the endomorphism bundle have degrees
\(-1,0,0,1\).  The pullback splitting can therefore be trivialized
after an \'etale base change, and the explicit gluing normalization in the
proof of Proposition~\ref{part6:geo:sections} works wherever the entry \(q\)
is a unit.  Each simple fiber has such a neighborhood.
The scalar ambiguity is a line bundle from the base and disappears
on taking the projective section. The projective section map therefore
descends from the \'etale cover. This proves the asserted isomorphism
on families.
Equivalently, Gorenstein Serre duality gives
\(H^1(C,\operatorname{End}E)=\mathbb C\), and its trace map to
\(H^1(C,\mathcal O_C)\) is an isomorphism: the composition of trace
with scalar inclusion is multiplication by two.  The fixed-determinant
deformation space consequently vanishes.

Put \(X=\mathbb P(V)\setminus V(h)\).
The localization sequence for divisors, Lemma~\ref{part6:geo:resultant},
and \(\deg h=N\) give
\[
 \mathbb Z[V(h)]\longrightarrow
 \operatorname{Cl}(\mathbb P(V))=\mathbb Z[\mathcal O(1)]
 \longrightarrow\operatorname{Cl}(X)\longrightarrow0,
\]
where the first map is multiplication by \(N\).
Both varieties are smooth, so their divisor class groups are Picard
groups.  A unit on \(X\) has divisor on \(\mathbb P(V)\) supported on
\(V(h)\); its degree is zero, forcing that divisor to vanish.
It is therefore constant.

The scalar action of \(\mu_N\) on \(\{h=1\}\) is free.
Every projective point of \(X\) has exactly \(N\) lifts, and choosing
an \(N\)-th root of \(h\) locally makes the map a \(\mu_N\)-torsor.
Euler's identity
\[
 \sum_i a_i\frac{\partial h}{\partial a_i}
 +\sum_j b_j\frac{\partial h}{\partial b_j}=Nh
\]
shows that its total space is smooth.
For \(0\leq i<N\), its degree-\(i\) component is
\[
 \underset{k\geq0}{\operatorname{colim}}\ S_{i+kN},
 \qquad F\longmapsto hF.
\]
The map \(F\mapsto F/h^k\) identifies this component with
\(H^0(X,\mathcal O_X(i))\).
Multiplication uses the trivialization \(h\) whenever the sum of
residue degrees crosses \(N\).  This is the Cox-ring multiplication
for the stated generator and trivialization.
\end{proof}

\subsection{The section Poisson bracket}

We fix the dualizing differential \(dt/t\).
For the section Poisson construction we use the sign convention that
the cotangent class represented below by \(\xi\) maps to
\(Ts-\lambda s\) modulo \(\mathbb Cs\).
The construction by the deformation complex of a bundle and a section
is described in \cite[Sections 2--3]{part6:Polishchuk1998} and, for
Gorenstein Calabi--Yau curves, in \cite[Section 3.2]{part6:HP2024Bos}.
We compute it in the gluing model \eqref{part6:geo:pair}.

Set
\[
 H_0=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 E_+=\begin{pmatrix}0&1\\0&0\end{pmatrix},\quad
 E_-=\begin{pmatrix}0&0\\1&0\end{pmatrix}.
\]
The pullback of \(\operatorname{End}_0(E)\) is
\[
 \mathcal O H_0\oplus\mathcal O(-1)E_+
                    \oplus\mathcal O(1)E_-.
\]
Writing a meromorphic endomorphism as \(fH_0+gE_++kE_-\), descent
at the node is the system
\begin{equation}\label{part6:geo:endpoint-end}
 f(\infty)=-f(0),\qquad
 \lim_{t\to\infty}t g(t)=k(0),\qquad
 \lim_{t\to\infty}k(t)/t=g(0).
\end{equation}
Simplicity and Serre duality give
\[
 H^0(C,\operatorname{End}_0 E)=
 H^1(C,\operatorname{End}_0 E)=0.
\]
Consequently, for each smooth \(u\in C\), the residue map
\[
 H^0(C,\operatorname{End}_0(E)(u))
       \longrightarrow\operatorname{End}_0(E)_u
\]
is an isomorphism.  Here residue means residue after multiplication
by \(dt/t\).

\begin{lemma}\label{part6:geo:green}
The inverse residue map is
\begin{equation}\label{part6:geo:green-formula}
 \begin{split}
 R(t,u)(aH_0+bE_++cE_-)
 ={}&a\frac{t+u}{2(t-u)}H_0\\
 &+b\left(\frac{u}{t-u}E_+-(t-u)E_-\right)
   +c\frac{t}{t-u}E_-.
 \end{split}
\end{equation}
Under the trace pairing its tensor kernel is
\begin{equation}\label{part6:geo:r-kernel}
 \begin{split}
 r(t,u)={}&\frac{t+u}{4(t-u)}H_0\otimes H_0
 +\frac{u}{t-u}E_+\otimes E_-\\
 &+\frac{t}{t-u}E_-\otimes E_+
 -(t-u)E_-\otimes E_-.
 \end{split}
\end{equation}
\end{lemma}

\begin{proof}
In \eqref{part6:geo:green-formula}, the endpoint values of the diagonal
coefficient are \(-a/2,a/2\).
The upper-right coefficient has value \(-b\) at zero and satisfies
\(\lim_{t\to\infty}tg(t)=bu\).
The lower-left coefficient has value \(bu\) at zero and satisfies
\(\lim_{t\to\infty}k(t)/t=-b\).
Thus all three equations \eqref{part6:geo:endpoint-end} hold.
The residues of \((t+u)/(2(t-u))\), \(u/(t-u)\), and \(t/(t-u)\)
relative to \(dt/t\) are all one.  The remaining term has no pole.
Uniqueness of the inverse residue map proves the formula.
For the tensor expression, the trace-dual basis to
\((H_0,E_+,E_-)\) is \((H_0/2,E_-,E_+)\); substituting it gives
\eqref{part6:geo:r-kernel}.  Interchanging \(t,u\) and the tensor factors
changes its sign.
\end{proof}

To describe the resulting bracket, put
\[
 \mathscr K(t,u)=\frac{uB(t)A(u)-tB(u)A(t)}{u-t}.
\]
This is a polynomial, since its numerator vanishes at \(u=t\).
The coefficient bracket of the quantum algebra below has generating
functions
\begin{equation}\label{part6:geo:coefficient-bracket}
 \begin{split}
 \{A(t),A(u)\}_{\mathrm c}
   &=-tA'(t)A(u)+uA'(u)A(t),\\
 \{A(t),B(u)\}_{\mathrm c}
   &=N\mathscr K(t,u)-(m+1)A(t)B(u)\\
   &\hspace{9mm}-tA'(t)B(u)+uA(t)B'(u),\\
 \{B(t),B(u)\}_{\mathrm c}
   &=N(t-u)A(t)A(u)-tB'(t)B(u)+uB'(u)B(t).
 \end{split}
\end{equation}
These equations include the endpoint coefficients in
\eqref{part6:geo:pair}.  Their Jacobi identity follows also from the flat
quantization constructed below.

\begin{proposition}\label{part6:geo:poisson}
The projectivization of the bracket
\eqref{part6:geo:coefficient-bracket} is \(-N\) times the section Poisson
bracket for the sign convention fixed above.
Under Proposition~\ref{part6:geo:torsor}, the section and extension
descriptions give the same Poisson bivector on \(\Pi_0\).
\end{proposition}

\begin{proof}
Choose a nonzero representative \(s\) of
\([s]\in\mathbb P H^0(C,E)\). Evaluation on \(s\) identifies
\(\operatorname{Hom}(\mathbb Cs,H^0(C,E)/\mathbb Cs)\) with
\(H^0(C,E)/\mathbb Cs\); Serre duality identifies its dual with
\[
 \{\xi\in H^1(C,E^*):\langle\xi,s\rangle=0\}.
\]
The deformation complex, in degrees zero and one, is
\[
 \operatorname{End}(E)\oplus\mathcal O_C
   \longrightarrow E,\qquad (T,\lambda)\longmapsto Ts-\lambda s.
\]
Its Poisson map sends a representative \(\xi\) to the cocycle pair
\((s\xi,\xi s)\); the Calabi--Yau Serre pairing gives its cotangent
interpretation.
Choose a sufficiently large reduced divisor of smooth points.
The exact sequence for \(E^*\) and this divisor represents every
\(\xi\) by simple principal parts with residue rows \(\eta_p\)
relative to \(dt/t\).
Write \(z_p=\eta_p(s(p))\).  The cotangent condition is
\(\sum_p z_p=0\).
The scalar function
\[
 \lambda(t)=\sum_p z_p\frac{t+p}{2(t-p)}
\]
has these scalar principal parts.  Its values at infinity and zero
differ by \(\sum_pz_p=0\), so it descends through the node.
Use Lemma~\ref{part6:geo:green} to define
\[
 T_0(t)=\sum_pR(t,p)\bigl(s(p)\eta_p-z_pI/2\bigr).
\]
Then \(T=T_0+\lambda I/2\) has principal parts \(s\xi\).
The residues of \(Ts\) and \(\lambda s\) agree at every \(p\);
hence \(Ts-\lambda s=T_0s-\lambda s/2\) is a global section.
Changing \(\eta_p\) by the principal parts of a global meromorphic
row \(\psi\) changes \((T,\lambda)\), up to regular terms, by
\((s\psi,\psi s)\).  This pair contributes zero to
\(Ts-\lambda s\).  The regular endomorphism and scalar ambiguities
are scalar, and their contribution is a multiple of \(s\).
The map is consequently well-defined on the cotangent space.

Its quadratic tensor kernel is
\[
 r_{\mathrm{poly}}(t,u)
   =r(t,u)-\frac{t+u}{4(t-u)}I\otimes I.
\]
The scalar term is the contribution of \(-\lambda s/2\).
Acting on \(s(t)\otimes s(u)\), this kernel has components
\begin{equation}\label{part6:geo:r-components}
 \begin{split}
 AA&=0,\\
 AB&=-\mathscr K(t,u)+\tfrac12 A(t)B(u),\\
 BB&=(u-t)A(t)A(u).
 \end{split}
\end{equation}
For example, the \(AB\) component is
\[
 \frac{uB(t)A(u)}{t-u}
 -\frac{t+u}{2(t-u)}A(t)B(u),
\]
which is the displayed expression.  The \(AA\) diagonal terms cancel;
in the \(BB\) component only
\(-(t-u)E_-\otimes E_-\) remains.

Multiply \eqref{part6:geo:coefficient-bracket} by \(-1/N\) and subtract
\eqref{part6:geo:r-components}.  The three differences are respectively
\[
 \frac{tA'(t)A(u)-uA'(u)A(t)}{N},
\]
\[
 \frac{A(t)B(u)}{2N}
 +\frac{tA'(t)B(u)-uA(t)B'(u)}{N},
\]
and
\[
 \frac{tB'(t)B(u)-uB'(u)B(t)}{N}.
\]
They are the components of \(\mathrm{Euler}\wedge D\), where
\(\mathrm{Euler}(s)=s\), and on ambient coefficient pairs
\[
 D_A=-\frac{t\partial_t}{N},\qquad
 D_B=\frac{1/2-t\partial_t}{N}.
\]
For the chosen principal parts define on the ambient polynomial-pair space
\[
 \ell_\eta(w)=\sum_p\eta_p(w(p)).
\]
Its restriction to \(H^0(C,E)\) represents \(\xi\), and
\(\ell_\eta(s)=0\). The kernels above act by contraction in the
second tensor factor. Thus
\[
\begin{aligned}
 (\operatorname{id}\otimes\ell_\eta)
       (s\otimes D(s)-D(s)\otimes s)
 &=\ell_\eta(D(s))s-\ell_\eta(s)D(s)\\
 &=\ell_\eta(D(s))s.
\end{aligned}
\]
This is a global section and vanishes modulo \(\mathbb Cs\).
The cohomological construction above supplies a tangent projective
class, so this computation establishes the equality of projective
bivectors.
On the nowhere-zero locus put
\[
 \mathcal P=\{T\in\operatorname{End}E:T(s)\in\mathcal O_Cs\}.
\]
For \(T\in\mathcal P\), write \(T(s)=\lambda_Ts\).
The map \(T\mapsto(T,\lambda_T)\) identifies \(\mathcal P\), in degree
zero, with the kernel of the displayed deformation complex.
Its last arrow is surjective: locally \(s\) is a member of a free
basis of \(E\), and an endomorphism can send that basis vector to
any section. Thus this map is a quasi-isomorphism.
The sheaf \(\mathcal P\) is the endomorphism sheaf of the extension
with its subbundle. Its actions on the source and quotient are
\(\lambda_T\) and \(\operatorname{tr}(T)-\lambda_T\), respectively.
Thus the maps recording source and quotient, or source and determinant,
are
\[
 T\longmapsto\bigl(\lambda_T,\operatorname{tr}(T)-\lambda_T\bigr),
 \qquad T\longmapsto\bigl(\lambda_T,\operatorname{tr}(T)\bigr).
\]
They differ by an invertible linear change on \(\mathcal O_C^2\).
Fixing \(\mathcal O_C\) and the determinant therefore fixes the
quotient \(L\); the corresponding deformation fibers and scalar
quotients agree. The cotangent chain map \(\psi\mapsto(s\psi,\psi s)\) and its
trace pairing give the extension Poisson map through this
quasi-isomorphism, as in \cite[\S3, Lemma~3.1]{part6:Polishchuk1998} and
\cite[Lemma~3.13]{part6:HP2024Bos} for Gorenstein Calabi--Yau curves.
This proves the asserted equality on \(\Pi_0\).
\end{proof}

\section{Sylvester minors and the upper cluster algebra}\label{part6:cl:section}

We use the polynomials and minors in
\eqref{part6:geo:pair}--\eqref{part6:geo:minors}.
Define the skew-symmetric \(r\times r\) matrix \(B_m\) by
\begin{equation}\label{part6:cl:matrix}
 (B_m)_{i,i+1}=-2,\qquad (B_m)_{i,i+2}=1,
\end{equation}
with all other upper-triangular entries zero, followed by the
additional change \((B_m)_{1,r}\mapsto(B_m)_{1,r}-1\).
Let \(\widetilde B_m\) have one more row, whose contributions are
\(-1\) in columns \(1,r-1\) and \(+1\) in column \(r\), with
contributions added when the indices coincide.
Thus, for \(m=1\),
\[
 B_1=\begin{pmatrix}0&-3\\3&0\end{pmatrix},
 \qquad
 \widetilde B_1=
 \begin{pmatrix}0&-3\\3&0\\-2&1\end{pmatrix}.
\]
The mutable variables are \(f_1,\ldots,f_r\), and the frozen variable
is \(h\).  We take \(-\widetilde B_m\) as exchange matrix; this sign
choice interchanges the two terms in each exchange and will give
positive compatibility for the quantum form.

For a seed \(\mathbf f_t=(f_{1;t},\ldots,f_{r;t},h)\), write
\[
 L_t=\mathbb C[f_{1;t}^{\pm1},\ldots,f_{r;t}^{\pm1},h],
 \qquad
 \mathcal U_{\mathrm{poly}}=\bigcap_t L_t
       \subset\mathbb C(V).
\]
The intersection runs over the mutation tree of this seed.
Only the mutable variables are inverted.

\begin{theorem}\label{part6:cl:upper}
For every \(m\geq1\), the seed above satisfies
\[
 S=\mathcal U_{\mathrm{poly}}.
\]
Moreover, the initial mixed torus and its \(r\) first mutations are
open subsets of \(V\), their union contains every codimension-one
point, and their coordinate rings have intersection \(S\).
\end{theorem}

\subsection{Routh reconstruction}

\begin{lemma}\label{part6:cl:routh}
In the rational function field of the coefficients, let
\(\mathcal R_0=B,\ \mathcal R_1=A\), and successively choose \(c_k\) in
\begin{equation}\label{part6:cl:routh-recursion}
 \mathcal R_{k-1}=c_k t^{\epsilon_k}\mathcal R_k+\mathcal R_{k+1},
 \qquad
 \epsilon_k=
 \begin{cases}1&k\ \text{odd},\\0&k\ \text{even},\end{cases}
\end{equation}
to cancel the leading term, for \(1\leq k\leq N\).
If \(\lambda_k\) is the leading coefficient of \(\mathcal R_k\), then
\begin{equation}\label{part6:cl:pivots}
 f_i=\lambda_1\cdots\lambda_i,\quad
 c_1=\frac{a_0}{f_1},\quad
 c_k=\frac{f_{k-1}^2}{f_{k-2}f_k}\ (2\leq k\leq N),
\end{equation}
and
\begin{equation}\label{part6:cl:routh-end}
 \mathcal R_N=\frac{h}{f_r},\qquad
 \mathcal R_{N+1}=f_1.
\end{equation}
\end{lemma}

\begin{proof}
The degree sequence is
\[
 \deg\mathcal R_{2j}=m+1-j,\qquad
 \deg\mathcal R_{2j+1}=m-j.
\]
It holds on the locus where the successive leading coefficients are
nonzero.  To compute the minors, subtract \(c_1tA\) from each \(B\)
row in \(F\), using the next \(A\) row.  Each trailing block contains
the companion row whenever it contains the row being changed.
Its determinant is therefore preserved.
The last column then has just one nonzero entry, \(\lambda_1\), in
the last row.  Expanding this column extracts \(\lambda_1\) from
every nonempty trailing minor.
Delete its row and column.  Subtract \(c_2\mathcal R_2\) from the
remaining \(A\) rows, using the next \(\mathcal R_2\) row.
The same argument extracts \(\lambda_2\).
The remaining matrix has the original interleaved shape, for
\((\mathcal R_3,\mathcal R_2)\) and \(m-1\).
Induction proves \(f_i=\lambda_1\cdots\lambda_i\).
Since \(c_k=\lambda_{k-1}/\lambda_k\) for \(k\geq2\), this gives
\eqref{part6:cl:pivots}.  For \(k=1\), the leading coefficient of \(B\)
is \(a_0\), giving the other formula.

The final odd remainder is the constant \(\lambda_N=h/f_r\).
At each odd step in \eqref{part6:cl:routh-recursion}, the subtracted term
is divisible by \(t\); all even remainders have constant term
\(B(0)=f_1\).  In particular,
\(\mathcal R_{N+1}=f_1\), proving \eqref{part6:cl:routh-end}.
\end{proof}

\begin{proposition}\label{part6:cl:routh-chart}
The minors \(f_1,\ldots,f_r,h\) are algebraically independent and
\begin{equation}\label{part6:cl:initial-chart}
 S[(f_1\cdots f_r)^{-1}]
   =\mathbb C[f_1^{\pm1},\ldots,f_r^{\pm1},h].
\end{equation}
\end{proposition}

\begin{proof}
Start with independent invertible symbols \(f_1,\ldots,f_r\) and an
arbitrary symbol \(h\).  Set
\begin{equation}\label{part6:cl:beta}
 \beta=\frac{h}{f_r}
   +f_1\sum_{j=1}^m
       \frac{f_{2j-1}^2}{f_{2j}f_{2j-2}} .
\end{equation}
Define
\[
 \mathcal R_N=h/f_r,\qquad
 \mathcal R_{N-1}=t f_r/f_{r-1}+f_1.
\]
For \(k=N-1,N-2,\ldots,2\), use
\eqref{part6:cl:routh-recursion} backwards with the \(c_k\) in
\eqref{part6:cl:pivots}.  Finally put
\[
 A=\mathcal R_1,\qquad
 B=(\beta/f_1)t\mathcal R_1+\mathcal R_2.
\]
Every coefficient produced belongs to the right-hand side of
\eqref{part6:cl:initial-chart}.  On the open set \(h\ne0\), the initial
definition of \(\mathcal R_{N-1}\) is
\[
 \frac{f_r^2}{f_{r-1}h}\,t\,\frac{h}{f_r}+f_1;
\]
thus it is the last step of the Routh recurrence with its factors
multiplied out.

The backwards degree computation gives leading coefficient
\(\lambda_k=f_k/f_{k-1}\), and the even remainders all have constant
term \(f_1\).
Evaluating the even-index recurrence at \(t=0\) and telescoping gives
\[
 A(0)=\mathcal R_N+
       f_1\sum_{j=1}^m c_{2j}=\beta.
\]
Consequently \(A\) has leading coefficient \(f_1\), while \(B\) has
constant coefficient \(f_1\) and leading coefficient \(\beta=A(0)\).
The endpoint conditions \eqref{part6:geo:pair} hold.
Lemma~\ref{part6:cl:routh} recovers the prescribed minors on \(h\ne0\).
All coefficients in this identity lie in
\(\mathbb C[f_1^{\pm1},\ldots,f_r^{\pm1},h]\), so the identity holds
for arbitrary \(h\).
Conversely, the forward recurrence recovers a pair from its minors
on a dense open set; the two polynomial maps are therefore inverse
on the displayed localizations.  This proves the equality and
algebraic independence.
\end{proof}

\subsection{Hankel identities and the first mutations}

The Hankel coordinates used here also occur in the rational-function
cluster structures of \cite[Section 5]{part6:GSV2011}.
For the next determinant calculations, temporarily let all
coefficients of \(A\) and \(B\) be independent, with
\(\deg A\leq m,\ \deg B\leq m+1\), constant coefficient \(b_0\)
and leading coefficient \(\beta\) for \(B\).
The construction \eqref{part6:geo:sylvester} still defines \(f_i\).
Expand
\[
 \frac{A(t)}{B(t)}=\sum_{\ell\geq0}\mu_\ell t^{-\ell-1},
 \qquad
 D_j^a=\det(\mu_{a+u+v})_{0\leq u,v<j},\quad
 D_0^a=1,\quad D_{-1}^a=0.
\]
\begin{lemma}\label{part6:cl:hankel}
The universal identities are
\begin{equation}\label{part6:cl:hankel-normalization}
 f_{2j-1}=\beta^{2j-1}D_j^0,\qquad
 f_{2j}=(-1)^j\beta^{2j}D_j^1.
\end{equation}
The first identity holds for \(1\leq j\leq m+1\), and the second
for \(1\leq j\leq m\).
For independent moments, \(D_j^a\) is irreducible for
\(j\geq1\) and \(a\geq0\).
The following divisions are polynomial:
\begin{equation}\label{part6:cl:odd-division}
 \frac{D_{j-1}^0(D_j^1)^2+(D_{j-1}^1)^2D_{j+1}^0}{D_j^0}
   =D_{j-1}^0D_j^2-D_{j-2}^2D_{j+1}^0
 \quad(j\geq2),
\end{equation}
and
\begin{equation}\label{part6:cl:even-division}
 D_j^1\ \text{divides}\
 D_{j-1}^1(D_{j+1}^0)^2+(D_j^0)^2D_{j+1}^1
 \quad(j\geq1).
\end{equation}
\end{lemma}

\begin{proof}
Write
\(\widetilde A(z)=z^mA(z^{-1})\) and
\(\widetilde B(z)=z^{m+1}B(z^{-1})\).
Reverse both rows and columns of a trailing block of size \(i\);
the two reversal signs cancel.  Its rows are the truncations of
\[
 \widetilde A,\ \widetilde B,\ z\widetilde A,\ z\widetilde B,\ldots.
\]
Right multiplication by the upper-triangular Toeplitz matrix for
\(1/\widetilde B\) has determinant \(\beta^{-i}\).
The rows become
\[
 (\mu_0,\mu_1,\ldots),\quad e_0,\quad
 (0,\mu_0,\mu_1,\ldots),\quad e_1,\quad\ldots.
\]
Expand along the unit rows.  In size \(2j-1\) the remaining
determinant is \(D_j^0\) with positive sign; in size \(2j\) it is
\(D_j^1\) with sign \((-1)^j\).
This proves \eqref{part6:cl:hankel-normalization}.

For irreducibility, use induction on \(j\).
The determinant \(D_j^a\) is linear in its newest moment
\(\mu_{a+2j-2}\), with coefficient \(D_{j-1}^a\).
For \(j=2\), set \(\mu_a=0,\ \mu_{a+1}=1\); the constant term
is \(-1\).
For \(j\geq3\), set
\[
 \mu_{a+j-3}=\mu_{a+2j-3}=1
\]
and all other moments through \(\mu_{a+2j-2}\) equal to zero.
The leading \((j-1)\)-by-\((j-1)\) block is an invertible
anti-diagonal block of size \(j-2\), followed by a zero row and
column.  The full matrix adds an invertible off-diagonal two-by-two
block on the last two indices.  Hence \(D_{j-1}^a=0\) whereas
the constant term of \(D_j^a\) is nonzero.
The irreducible coefficient \(D_{j-1}^a\) and that constant term
are coprime.  Gauss's lemma proves irreducibility; the case \(j=1\)
is a single variable.

The Desnanot--Jacobi determinant identity gives
\begin{equation}\label{part6:cl:dj}
 D_j^aD_j^{a+2}-(D_j^{a+1})^2
        =D_{j+1}^aD_{j-1}^{a+2}.
\end{equation}
For these matrices, it follows by taking the Schur complement of
the central \((j-1)\)-by-\((j-1)\) block in the Hankel matrix of
size \(j+1\).  On the open set where that block is invertible,
the identity is the two-by-two determinant formula for the Schur
complement, multiplied by the square of the central determinant.
Both sides are polynomials, so the identity holds on every matrix.
Apply it at sizes \(j\) and \(j-1\) with \(a=0\).
Substituting
\[
 (D_j^1)^2=D_j^0D_j^2-D_{j+1}^0D_{j-1}^2,\qquad
 (D_{j-1}^1)^2=D_{j-1}^0D_{j-1}^2-D_j^0D_{j-2}^2
\]
into the numerator proves \eqref{part6:cl:odd-division}.
Let \(E\) be the numerator in \eqref{part6:cl:even-division}.
The three instances
\[
 \begin{split}
 D_{j-1}^1D_{j-1}^3
   &=(D_{j-1}^2)^2+D_j^1D_{j-2}^3,\\
 D_{j+1}^1D_{j-1}^3
   &=D_j^1D_j^3-(D_j^2)^2,\\
 D_{j-1}^2D_{j+1}^0-D_j^0D_j^2
   &=-(D_j^1)^2
 \end{split}
\]
of \eqref{part6:cl:dj} give the following calculation.
After multiplying \(E\) by \(D_{j-1}^3\), the first two identities
leave, apart from terms divisible by \(D_j^1\), the difference
\((D_{j-1}^2D_{j+1}^0)^2-(D_j^0D_j^2)^2\).
Factor this difference of squares and use the third identity.
The result is
\begin{equation}\label{part6:cl:even-identity}
 \begin{split}
 D_{j-1}^3E=D_j^1\bigl[
   &D_{j-2}^3(D_{j+1}^0)^2+(D_j^0)^2D_j^3\\
   &-D_j^1(D_{j-1}^2D_{j+1}^0+D_j^0D_j^2)\bigr].
 \end{split}
\end{equation}
Since \(D_j^1\) is irreducible of degree \(j\), it does not divide
\(D_{j-1}^3\), of degree \(j-1\).  Cancellation in the polynomial
UFD proves \eqref{part6:cl:even-division}.
\end{proof}

\begin{proposition}\label{part6:cl:neighbors}
The first mutation variables \(Q_i\) belong to \(S\).
For \(m\geq2\) their exchange equations are
\begin{equation}\label{part6:cl:exchanges}
 \begin{aligned}
 f_1Q_1&=f_2^2f_r+h f_3,\\
 f_iQ_i&=f_{i-2}f_{i+1}^2+f_{i-1}^2f_{i+2}
                      &&(2\leq i\leq r-1),\\
 f_rQ_r&=h f_{r-2}+f_1f_{r-1}^2,
 \end{aligned}
\end{equation}
where \(f_0=1,\ f_{r+1}=h\).
For \(m=1\) they are
\begin{equation}\label{part6:cl:rank-two-exchanges}
 f_1Q_1=f_2^3+h^2,\qquad f_2Q_2=f_1^3+h,\qquad Q_2=a_0.
\end{equation}
\end{proposition}

\begin{proof}
First work with independent coefficients.
For \(2\leq i\leq2m-1\), substitute
\eqref{part6:cl:hankel-normalization} into
\[
 \frac{f_{i-2}f_{i+1}^2+f_{i-1}^2f_{i+2}}{f_i}.
\]
For \(i=2j-1\), this is \(\beta^{4j-2}\) times the quotient
in \eqref{part6:cl:odd-division}; for \(i=2j\), it is
\(-\beta^{4j}\) times the quotient in
\eqref{part6:cl:even-division}.  Thus it is polynomial after inverting
\(\beta\).

To remove that inverse, no universal \(f_i\) is divisible by
\(\beta\).  At \(\beta=0\), take \(\widetilde B(z)=z\).
For \(i=2j\), choose \(\widetilde A=1+z^j\).
The \(B\) unit rows occupy columns \(1,\ldots,j\) of the reversed
block; the surviving \(A\) rows have unit entries in columns
\(0,j+1,\ldots,2j-1\).
For \(i=2j-1\), choose \(\widetilde A=1+z^{j-1}\); the same
expansion leaves columns \(0,j,\ldots,2j-2\).
For \(j=1\) in the latter case take \(\widetilde A=1\).
Each remaining determinant is a unit triangular determinant, up
to permutation.  Therefore \(f_i\) is not divisible by \(\beta\).
If \(f_i\) divides an exchange numerator after \(\beta\) is
inverted, unique factorization now proves that it divides it
before localization.

The terminal even identity uses the auxiliary determinant
\[
 f_{2m+2}=(-1)^{m+1}\beta^{2m+2}D_{m+1}^1=b_0f_N.
\]
On the dense simple-root locus write
\(B=\beta\prod_{\alpha=1}^{m+1}(t-w_\alpha)\).
Partial fractions give \(\mu_\ell=\sum_\alpha c_\alpha w_\alpha^\ell\).
Factoring the two Vandermonde matrices in the Hankel determinant gives
\[
 D_{m+1}^1=\left(\prod_\alpha w_\alpha\right)D_{m+1}^0=
 (-1)^{m+1}(b_0/\beta)D_{m+1}^0;
\]
the equality then holds as a rational identity.
The even division proves polynomiality of
\[
 \frac{f_N(f_{2m-2}f_N+b_0f_{2m-1}^2)}{f_{2m}}.
\]
The universal resultant \(f_N\) is irreducible: the incidence of a
common projective zero of two independent forms is irreducible,
and a pair with one common simple zero is a reduced point of its
image, as in Lemma~\ref{part6:geo:resultant}.
Since \(\deg f_N=N>2m=\deg f_{2m}\), these two polynomials are
coprime.  Cancelling the factor \(f_N\) proves polynomiality of
the last quotient in \eqref{part6:cl:exchanges}.

Now impose the endpoint conditions.
For \(m\geq2\), first-column expansion and expansion of the trailing
three-by-three block give polynomials
\[
 C=\frac{h-a_0f_r}{f_1},\qquad
 R=\frac{f_2^2+a_0f_3}{f_1}
   =f_1b_m^2-a_0a_{m-1}b_m-a_0f_1b_{m-1}+a_0^2a_{m-2}.
\]
Indeed the only nonzero entries of the first column of \(F\) are
\(a_0,f_1\), and its \(a_0\) cofactor is \(f_r\).
For the second formula, the two small minors are
\[
 \begin{split}
 f_2&=f_1b_m-a_0a_{m-1},\\
 f_3&=f_1a_{m-1}b_m-f_1^2b_{m-1}
              -a_0a_{m-1}^2+a_0f_1a_{m-2}.
 \end{split}
\]
Substitution into \(f_2^2+a_0f_3\) cancels the two
\(a_0^2a_{m-1}^2\) terms and gives \(f_1R\).
Multiplication gives
\[
 f_1(f_rR+Cf_3)=f_rf_2^2+h f_3.
\]
Thus \(Q_1=f_rR+Cf_3\) is polynomial.
For \(m=1\), use \eqref{part6:geo:cubic} to obtain
\[
 Q_1=b_1f_2^2-2a_0f_2f_1^2+f_1^5,\qquad Q_2=a_0.
\]
Multiplying the first formula by \(f_1\) and using
\(f_1b_1=f_2+a_0^2\) gives \(f_2^3+h^2\).
The second exchange is \(a_0f_2=f_1^3+h\).
\end{proof}

\subsection{Coprimality of the divisors}

\begin{lemma}\label{part6:cl:pade}
Let \(n=m+1\).  The space of monic polynomials \(p\) of degree \(n\)
and polynomials \(q\) of degree at most \(n-1\), with
\(\operatorname{Res}(p,q)p(0)\ne0\), is isomorphic to
\[
 \operatorname{Spec}
 \mathbb C[\mu_0,\ldots,\mu_{2n-1},(D_n^0D_n^1)^{-1}],
\]
by the first \(2n\) moments of \(q/p\).
\end{lemma}

\begin{proof}
Write \(p=t^n+p_{n-1}t^{n-1}+\cdots+p_0\).
The negative-power coefficients of \(p(t)\sum_{\ell\geq0}
\mu_\ell t^{-\ell-1}\) give, for \(0\leq k<n\),
\[
 \mu_{n+k}+p_{n-1}\mu_{n+k-1}+\cdots+p_0\mu_k=0.
\]
The coefficient matrix of the unknowns \(p_0,\ldots,p_{n-1}\)
is \((\mu_{k+j})_{0\leq k,j<n}\), of determinant \(D_n^0\).
It determines \(p\) regularly on \(D_n^0\ne0\); the polynomial
part of the product determines \(q\).
Conversely, expansion at infinity recursively expresses all the
moments as polynomials in the coefficients of monic \(p\) and \(q\).
The reconstructed rational function has the prescribed first
\(2n\) moments: the \(n\) nonnegative coefficients determine \(q\),
and the \(n\) equations above determine the next \(n\) coefficients.
The two constructions are inverse.

For distinct nonzero roots \(w_1,\ldots,w_n\) of \(p\), write
\[
 q/p=\sum_{\alpha=1}^n c_\alpha/(t-w_\alpha).
\]
Then \(\mu_\ell=\sum_\alpha c_\alpha w_\alpha^\ell\), and
Vandermonde factorization gives
\[
 D_n^0=\left(\prod_\alpha c_\alpha\right)
       \prod_{\alpha<\beta}(w_\beta-w_\alpha)^2,\qquad
 \frac{D_n^1}{D_n^0}=\prod_\alpha w_\alpha=(-1)^np_0.
\]
Since \(c_\alpha=q(w_\alpha)/p'(w_\alpha)\), the first formula
identifies \(D_n^0\) with \(\operatorname{Res}(p,q)\) up to a
nonzero sign.  These polynomial identities extend from this dense
locus to all coefficients.  Thus the two invertibility conditions
are exactly \(D_n^0D_n^1\ne0\).
\end{proof}

\begin{proposition}\label{part6:cl:coprime}
In \(S\),
\[
 \gcd(f_i,f_j)=1\quad(1\leq i<j\leq r),\qquad
 \gcd(f_i,Q_i)=1\quad(1\leq i\leq r).
\]
\end{proposition}

\begin{proof}
We first prove the corresponding statements for independent
coefficients, after the four endpoint coefficients and the
resultant are inverted.
Normalize \(p=B/\beta,\ q=A/\beta\).
Lemma~\ref{part6:cl:pade} supplies independent moments, and
\eqref{part6:cl:hankel-normalization} identifies the proper minors,
up to units, with the distinct polynomials
\[
 D_1^0,D_1^1,\ldots,D_m^0,D_m^1.
\]
They are irreducible by Lemma~\ref{part6:cl:hankel}.
Different sizes have different degrees.  At the same size,
\(D_j^1\) depends on \(\mu_{2j-1}\), whereas \(D_j^0\) does not.
Hence they are pairwise coprime, and remain so after localization.

For \(i=2j-1\geq3\), the quotient in
\eqref{part6:cl:odd-division} has coefficient
\((D_{j-1}^1)^2\) at its newest moment \(\mu_{2j}\):
this is \eqref{part6:cl:dj} at size \(j-1\).
The denominator \(D_j^0\) does not involve that moment and cannot
divide the coefficient.  It is therefore coprime to the quotient.
For \(i=2j\), the quotient in \eqref{part6:cl:even-division} has
coefficient \((D_j^0)^2\) at \(\mu_{2j+1}\), since only
\(D_{j+1}^1\) involves that moment and its leading coefficient is
\(D_j^1\).
The same irreducibility argument gives coprimality.
At the last index the quotient differs by the invertible
maximal determinant \(D_{m+1}^0\), so the conclusion is unchanged.

We transfer these statements through the endpoint constraints.
Let \(U\) be the independent-coefficient open set where the
endpoints \(A_0,A_m,B_0,\beta\) and the resultant are nonzero.
Let \(V^\circ\subset V\) be \(a_0a_mh\ne0\).
The map
\begin{equation}\label{part6:cl:etale-cover}
 V^\circ\times(\mathbb C^*)^2\longrightarrow U,\qquad
 (A,B,c,w)\longmapsto(A(ct),wB(ct))
\end{equation}
is finite \'etale of degree \(N\).
Indeed, if the target has coefficients with subscripts \(u\), then
\[
 c^N=\frac{\beta_u A_{m,u}}{B_{0,u}A_{0,u}},
 \qquad w=\frac{B_{0,u}c^m}{A_{m,u}},
\]
and the remaining coefficients are recovered by substitution.
The displayed root is a unit, so adjoining it is \'etale in
characteristic zero.
Every \(f_i\), and each of the universal \(Q_i\) for \(i\geq2\),
is homogeneous separately in the \(A\) and \(B\) coefficients
and for \(t\mapsto ct\).  Thus pullback in
\eqref{part6:cl:etale-cover} changes these functions by units.
Suppose that a prime divisor of \(V^\circ\) were contained in the
common zero locus of one of these pairs. Its product with
\((\mathbb C^*)^2\) is a divisor in the source of
\eqref{part6:cl:etale-cover}. A finite morphism maps it to a closed
irreducible subset of the same dimension, hence to a divisor in
\(U\). The two universal functions vanish on this image because
their pullbacks differ from the constrained functions by units.
This contradicts their coprimality on \(U\).

Any additional common irreducible factor in \(S\) must divide
\(a_0a_mh\).  We exclude these factors uniformly.
In reversed polynomials, to set \(a_0=0\), take
\[
 \widetilde A=1,\qquad
 \widetilde B=z^j+z^{m+1},\qquad j=\lceil i/2\rceil.
\]
The endpoint conditions hold, with \(a_m=B_0=1\).
The unit \(A\) rows remove the first \(j\) columns in an odd
block, or the first \(j\) columns in an even block; the remaining
\(B\) rows have leading entries from \(z^j\) on distinct successive
columns.  The \(z^{m+1}\) terms lie strictly to their right.
The remaining determinant is triangular with diagonal entries one,
up to row and column order.  Thus \(f_i\ne0\) at \(a_0=0\).

For \(i\geq2\), set \(a_m=0\) by taking
\[
 \widetilde B=1,\qquad
 \widetilde A=z^d+z^m,\qquad
 d=
 \begin{cases}
 j&i=2j,\\
 j-1&i=2j-1.
 \end{cases}
\]
When the two exponents coincide, use a single monomial with
coefficient one.
The \(B\) unit rows remove columns \(0,\ldots,j-1\) in even
size and \(0,\ldots,j-2\) in odd size.
The remaining \(A\) rows have successive leading columns
\(j,\ldots,2j-1\) or \(j-1,\ldots,2j-2\), respectively.
Their determinant is again a nonzero triangular determinant.
Finally, \(h\) is irreducible of degree \(N>i\) by
Lemma~\ref{part6:geo:resultant}, so it divides none of the proper minors.
These observations prove all claimed pairs except \((f_1,Q_1)\).

For that pair, \(f_1=a_m\) is linear.
If \(m\geq2\), take
\[
 B=t^{m+1},\qquad
 A=
 \begin{cases}
 1&m=2,\\
 1+t^{m-2}&m\geq3.
 \end{cases}
\]
Then \(a_0=1,\ a_m=a_{m-1}=0,\ f_2=f_3=0,\ R=1\).
The forms \(A\) and \(B\) have resultant equal to a nonzero sign,
and first-column expansion gives \(h=f_r\).
Thus \(Q_1=f_r\ne0\) at \(f_1=0\).
For \(m=1\), the formula in Proposition~\ref{part6:cl:neighbors} gives
\(Q_1|_{a_1=0}=b_1a_0^4\), and \(Q_2=a_0\) is coprime to
\(f_2=a_1b_1-a_0^2\).
This completes the proof.
\end{proof}

\subsection{Mixed charts and the upper intersection}

For \(1\leq i\leq r\), denote by \(P_i\) the right-hand side of
the corresponding exchange in
\eqref{part6:cl:exchanges} or \eqref{part6:cl:rank-two-exchanges}.
Put
\[
 U_0=D(f_1\cdots f_r)\subset V,\qquad
 U_i=D\!\left(Q_i\prod_{j\ne i}f_j\right)\subset V.
\]
Write
\[
 L_0=\mathbb C[f_1^{\pm1},\ldots,f_r^{\pm1},h],\qquad
 L_i=\mathbb C[Q_i^{\pm1},f_j^{\pm1}\ (j\ne i),h]\quad(1\leq i\leq r),
\]
and put \(T_i=\operatorname{Spec}L_i\) for \(0\leq i\leq r\).

\begin{proposition}\label{part6:cl:charts}
For every \(0\leq i\leq r\), the seed coordinate map
\(U_i\to T_i=(\mathbb C^*)^r\times\mathbb A^1\) is an
isomorphism.  Their union has complement of codimension at least
two in \(V\).
Every \(f_i\), \(1\leq i\leq r\), is irreducible in \(S\).
\end{proposition}

\begin{proof}
The assertion for \(i=0\) is Proposition~\ref{part6:cl:routh-chart}.
Let
\[
 J=\det\frac{\partial(f_1,\ldots,f_r,h)}
                  {\partial(a_0,\ldots,a_m,b_1,\ldots,b_m)}.
\]
Differentiate \(f_iQ_i=P_i\) and wedge with all unchanged
differentials.  If \(J_i\) denotes the Jacobian with \(f_i\)
replaced by \(Q_i\), this gives
\[
 Q_iJ+f_iJ_i=0.
\]
Proposition~\ref{part6:cl:coprime} implies \(f_i\mid J\).
The pairwise coprimality and the degree identity
\[
 \deg J=\sum_{i=1}^N(i-1)=\sum_{i=1}^r i
       =\deg(f_1\cdots f_r)
\]
then give
\begin{equation}\label{part6:cl:jacobian}
 J=c_m\prod_{i=1}^r f_i,\qquad
 J_i=-c_m Q_i\prod_{j\ne i}f_j
\end{equation}
for a constant \(c_m\).
It is nonzero because Proposition~\ref{part6:cl:routh-chart} gives a
birational change of coordinates in characteristic zero.
Hence \(U_i\to T_i\) is \'etale.
It is birational by the exchange equation and the initial chart.
A separated birational quasi-finite morphism to a normal variety
is an open immersion, by the birational form of Zariski's Main
Theorem \cite[Tag~02LQ]{part6:Stacks}.
We may thus regard \(U_i\) as an open subset of \(T_i\).

Its image contains \(D(P_i)\): there the old coordinate
\(f_i=P_i/Q_i\) is nonzero, and the initial reconstruction
applies.  The divisor \(V(P_i)\subset T_i\) is irreducible.
For an interior exchange, its equation is a Laurent unit times
\(1+z^\alpha\), where \(\alpha\) is a primitive integer vector:
the corresponding interior exchange column has an entry \(1\) or
\(-1\), so the difference of the two exponent vectors is primitive.
An integral change of torus coordinates makes \(z^\alpha\) a
single coordinate, proving irreducibility.
For the exchanges at \(i=1,r-1,r\) when \(m\geq2\), \(P_i\) is
linear in \(h\), with unit coefficient and unit constant term.
When \(m=1\), \(P_2=f_1^3+h\) is linear, while
\(P_1=f_2^3+h^2\) is irreducible in
\(\mathbb C[f_2^{\pm1},h]\): the element \(-f_2^3\) is not a square
in \(\mathbb C(f_2)\), since its \(f_2\)-valuation is odd.
Gauss's lemma applies.

Every irreducible component of \(V(f_i)\subset V\) has a dense
open subset on which \(Q_i\prod_{j\ne i}f_j\ne0\), by
Proposition~\ref{part6:cl:coprime}.
Its image lies in \(V(P_i)\), so the open image of \(U_i\) meets
that irreducible divisor.
The image contains \(D(P_i)\) and the generic point of \(V(P_i)\).
Its omitted set has codimension at least two.
Every element of \(S\), restricted to this image, therefore
extends over \(T_i\), since the coordinate ring of \(T_i\) is a
normal domain.  Concretely, a denominator along an irreducible
polynomial would give a pole on a divisor, and no divisor is omitted.
It follows that \(S\subset L_i\).
All the functions inverted to define \(U_i\) are units in \(L_i\),
so
\[
 S\!\left[\left(Q_i\prod_{j\ne i}f_j\right)^{-1}\right]
    \subset L_i.
\]
The reverse containment follows from the generators
\(Q_i^{\pm1},f_j^{\pm1},h\).  The equality proves the claimed
isomorphism.

A height-one prime of \(S\) outside \(U_0\) contains some \(f_i\).
It contains no other \(f_j\), by pairwise coprimality, and it does
not contain \(Q_i\).  Thus it lies in \(U_i\).
This proves the codimension assertion.
Finally every component of \(V(f_i)\) meets \(U_i\), where
\(f_i=P_i/Q_i\) is an irreducible reduced divisor.
There is only one such component, and its multiplicity is one.
Since \(S\) is a UFD, \(f_i\) is irreducible.
\end{proof}

\begin{lemma}\label{part6:cl:pfaffian}
The matrix \(B_m\) has determinant \(N^2\).
\end{lemma}

\begin{proof}
Let \(C_{2m}\) have the two bands in \eqref{part6:cl:matrix} without
the additional corner term, and put \(p_m=\operatorname{Pf}(C_{2m})\).
Expansion at index \(1\), and then at the remaining index \(2\),
gives
\[
 p_m=-2p_{m-1}-p_{m-2},\qquad p_0=1,\quad p_1=-2.
\]
For the second term, after indices \(1,3\) are removed, index \(2\)
couples only to index \(4\), with entry \(1\); its Pfaffian expansion
has the negative sign displayed above.
The recurrence gives \(p_m=(-1)^m(m+1)\).
Changing entry \((1,2m)\) by \(-1\) changes the Pfaffian by
\(-p_{m-1}\), because its complementary matrix is \(C_{2m-2}\).
Therefore
\[
 \operatorname{Pf}(B_m)=p_m-p_{m-1}=(-1)^m(2m+1).
\]
Squaring proves the statement, including \(m=1\), when the corner
change makes the sole upper entry \(-3\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{part6:cl:upper}]
Proposition~\ref{part6:cl:charts} gives
\begin{equation}\label{part6:cl:finite-upper}
 S=L_0\cap L_1\cap\cdots\cap L_r.
\end{equation}
Indeed the containment from left to right is the chart equality.
An element of the intersection is regular on every \(U_i\);
their complement has codimension at least two, so normality of
\(S\) gives the reverse containment.

Invert \(h\).  Lemma~\ref{part6:cl:pfaffian} shows that the extended
exchange matrix has full column rank.
The upper-bound invariance theorem of
\cite[Proposition 1.8 and Corollary 1.9]{part6:BFZ2005} says that, for
such a geometric-type seed with invertible frozen coefficients,
the intersection of the initial Laurent ring and its first
neighbors is the intersection over the entire mutation tree.
Localization commutes with the finite intersection in
\eqref{part6:cl:finite-upper}; hence
\begin{equation}\label{part6:cl:inverted-upper}
 S[h^{-1}]=
 \bigcap_t\mathbb C[f_{1;t}^{\pm1},\ldots,f_{r;t}^{\pm1},h^{\pm1}].
\end{equation}

Let \(\nu_h\) be the discrete valuation along the prime \(h\).
By \eqref{part6:cl:initial-chart}, its residue field is
\(\mathbb C(f_1,\ldots,f_r)\).
In every seed the mutable variables have valuation zero and
algebraically independent residues.  To prove this inductively,
write a mutation as
\[
 f_{k;t}f_{k;t'}=h^aM_++h^bM_-,
 \qquad \min(a,b)=0,
\]
where \(M_\pm\) are monomials in the other mutable variables.
Modulo \(h\), at least one monomial survives.
If both survive, they are distinct, since the mutable exchange
column is nonzero; this follows from preservation of the full
rank of the principal matrix under mutation.
Their sum is nonzero in the rational function field of the
independent residues.
The new variable has valuation zero, and the same equation
recovers the old variable from the new ones.  Its residues are
therefore again a transcendence basis.

It follows that on the Laurent ring of any seed, \(\nu_h\) is
the minimum exponent of \(h\) among its nonzero coefficients.
Its nonnegative part is exactly \(L_t\).
Intersect \eqref{part6:cl:inverted-upper} with the valuation ring
\(\mathcal O_{\nu_h}\).  Unique factorization in \(S\) gives
\[
 \mathcal U_{\mathrm{poly}}
   =S[h^{-1}]\cap\mathcal O_{\nu_h}=S.
\]
\end{proof}

\begin{corollary}\label{part6:cl:cox-upper}
The coordinate ring \(S/(h-1)\) of the Cox torsor in
Proposition~\ref{part6:geo:torsor} is the coefficient-free upper cluster
algebra with initial variables \(f_1,\ldots,f_r\) and exchange
matrix \(-B_m\).
\end{corollary}

\begin{proof}
The fiber \(h=1\) is smooth by Euler's identity and is irreducible.
For the latter assertion, choose a nonzero linear form \(\lambda\)
on \(V\).  Over the function field of \(\mathbb P(V)\), the scalar
cover is the Kummer extension
\[
 T^N=\lambda^N/h.
\]
At the prime divisor \(V(h)\), the right-hand side has valuation
\(-1\).  The reciprocal equation is Eisenstein, so the extension
has degree \(N\).  Thus the torsor is connected and irreducible.

The chart isomorphisms in Proposition~\ref{part6:cl:charts} restrict,
by the base change \(h=1\), to exact torus charts.
Their complement still has codimension at least two.
To see this, its possible components are contained in the common
zeroes of the homogeneous coprime pairs
\((f_i,f_j)\) or \((f_i,Q_i)\).
Each such common zero locus has dimension at most \(N-2\).
Its irreducible components are stable under the connected scalar
group \(\mathbb C^*\).
Any component meeting \(h=1\) has nonconstant \(h\), because
scalar multiplication changes its nonzero value by an \(N\)-th
power.  Its fiber at \(1\) has dimension at most \(N-3\).
Normality now gives the finite upper intersection on the fiber.
Lemma~\ref{part6:cl:pfaffian} and the same upper-bound theorem
\cite{part6:BFZ2005} identify it with the full upper cluster algebra.
\end{proof}

\section{The quantum coefficient algebra}\label{part6:qt:section}

Put \(R=\mathbb C[v,v^{-1}]\), \(K=\mathbb C(v)\), \(q=v^2\), and
\(s=q^N\). All polynomial arguments in this section are central.
Consider the \(R\)-algebra \(\mathcal T\) with invertible generators
\(y,x_1,\ldots,x_r\) and relations
\begin{equation}\label{part6:qt:volterra}
 x_i x_{i+1}=s x_{i+1}x_i,\qquad
 x_i x_j=x_jx_i\quad (|i-j|>1),\qquad x_i y=qyx_i.
\end{equation}
For \(c,c'\in\Z\), \(u,u'\in\Z^r\), and
\(x^u=x_1^{u_1}\cdots x_r^{u_r}\), the ordered multiplication is
\begin{equation}\label{part6:qt:ordered-product}
 (y^c x^u)(y^{c'}x^{u'})
 =q^{c'\sum_i u_i-N\sum_{i=1}^{r-1}u_{i+1}u_i'}
     y^{c+c'}x^{u+u'}.
\end{equation}
The exponent is bilinear, so this multiplication is associative.
Thus the ordered Laurent monomials form an \(R\)-basis.
For a fixed lexicographic order on the exponent lattice, the largest
exponent of a product is the sum of the largest
exponents of its factors, with a nonzero scalar coefficient.
In particular, this algebra is a domain, and so is its
specialization at any \(v=\alpha\in\mathbb C^*\).
The nearest-neighbor relations in \eqref{part6:qt:volterra} are the open
quantum Volterra relations; see \cite{part6:CMW2022}.

For an interval \(I\subseteq\{1,\ldots,r\}\), let
\[
 E_I(z)=\sum_{\substack{J\subseteq I\\
                     |i-j|>1\text{ for distinct }i,j\in J}}
                 z^{|J|}x_J,\qquad
 x_J=\prod_{j\in J}x_j.
\]
The factors in \(x_J\) commute. Set \(E_\varnothing=1\), and define
\begin{equation}\label{part6:qt:path-polynomials}
\begin{aligned}
 P(t)&=t^m E_{[1,r]}(t^{-1}),&
 Q(t)&=t^m E_{[2,r]}(t^{-1}),\\
 Z&=x_2x_4\cdots x_r,&
 V(t)&=Z^{-1}Q(t),\qquad T=P(0).
\end{aligned}
\end{equation}
Both \(P\) and \(Q\) are monic of degree \(m\). The unique independent
\(m\)-subset of \([2,r]\) is \(\{2,4,\ldots,r\}\), so \(Q(0)=Z\)
and \(V(0)=1\). Define the natural coefficients by
\begin{equation}\label{part6:qt:natural}
 A(t)=yP(t)=\sum_{i=0}^m a_i t^i,\qquad
 B(t)=y\bigl(V(t)+tTP(t)\bigr)
     =a_m+\sum_{j=1}^m b_jt^j+a_0t^{m+1}.
\end{equation}
The two endpoint equalities follow from \(a_m=y\) and \(a_0=yT\).
The order of the factors in \eqref{part6:qt:natural} will be used throughout.

\subsection{Continuants and the defining relations}

\begin{lemma}\label{part6:qt:continuant}
For a path \(x_1,\ldots,x_k\) satisfying the nearest-neighbor
relations in \eqref{part6:qt:volterra}, put
\(F(z)=E_{[1,k]}(z)\) and \(G(z)=E_{[2,k]}(z)\).
A superscript \(-\) on an independence polynomial means that its
first path variable is replaced by \(s^{-1}\) times that variable.
Then
\begin{align}
 F(z)F(w)&=F(w)F(z),\label{part6:qt:continuant-comm}\\
 (w-sz)F^-(z)G(w)
   &=(w-z)G(w)F(z)+(1-s)zF^-(w)G(z).
       \label{part6:qt:continuant-cross}
\end{align}
\end{lemma}

\begin{proof}
We prove the two assertions together by induction on \(k\).
For the empty path both polynomials equal \(1\).
For a one-vertex path, \(F(z)=1+zx_1\), \(G(z)=1\), and the
coefficient of \(x_1\) in \eqref{part6:qt:continuant-cross} is the identity
\[
 s^{-1}z(w-sz)
       =z(w-z)+(1-s)s^{-1}zw.
\]
Now put \(J(z)=E_{[3,k]}(z)\). Independence of the first vertex gives
\[
 F(z)=G(z)+zx_1J(z),\qquad
 G(z)x_1=x_1G^-(z),\qquad J(z)x_1=x_1J(z).
\]
For the shorter pair \(G,J\), write
\[
 U=G^-(z)J(w),\quad V_0=J(w)G(z),\quad
 W=G^-(w)J(z),\quad X=J(z)G(w).
\]
The two orders of the inductive cross relation say
\[
 E_1=(w-sz)U-(w-z)V_0-(1-s)zW=0,
 \quad
 E_2=(z-sw)W-(z-w)X-(1-s)wU=0.
\]
For \(C=w(U-V_0)+z(X-W)\), expansion gives
\[
 (z-w)C=-wE_1-zE_2=0.
\]
Multiplication by the nonzero central polynomial \(z-w\) is
injective in the polynomial ring over the Laurent domain.
Thus \(C=0\). The terms containing no \(x_1\) in
\([F(z),F(w)]\) vanish by inductive commutativity of \(G\);
the terms containing two \(x_1\)'s vanish by inductive
commutativity of \(J\). The remaining terms are \(x_1C\).
This proves \eqref{part6:qt:continuant-comm}.

To prove the cross relation, set
\[
 D=(w-sz)X-s(w-z)W-(1-s)wV_0.
\]
Direct expansion of the two displayed linear equations gives
\[
 (w-z)D=(1-s)wE_1+(w-sz)E_2=0.
\]
The scalar identity underlying this elimination is
\[
 (sw-z)(w-sz)+(1-s)^2wz=s(w-z)^2.
\]
Hence \(D=0\). On substituting
\(F(z)=G(z)+zx_1J(z)\) into the difference of the two sides of
\eqref{part6:qt:continuant-cross}, the terms without \(x_1\) cancel.
Moving \(x_1\) to the left in the other terms leaves
\[
 s^{-1}zx_1\bigl((w-sz)J(z)G(w)
       -s(w-z)G^-(w)J(z)-(1-s)wJ(w)G(z)\bigr)
 =s^{-1}zx_1D=0.
\]
This completes the induction.
\end{proof}

The element \(Z\) commutes with every \(x_i\) for \(i\geq2\).
For an interior odd index the contributions from its two even
neighbors cancel; even variables commute with all factors of \(Z\).
At the first endpoint, \(Zx_1Z^{-1}=s^{-1}x_1\).
It follows from Lemma~\ref{part6:qt:continuant} that \(P\) and \(V\)
separately have commuting coefficients and that
\begin{equation}\label{part6:qt:PV}
 (t-su)P(t)V(u)
    =(t-u)V(u)P(t)+(1-s)uP(u)V(t).
\end{equation}
Indeed, substitute \(z=t^{-1}\), \(w=u^{-1}\) in
\eqref{part6:qt:continuant-cross}, multiply by \(t^mu^m\), and use
conjugation by \(Z\). Two consequences needed below are
\begin{align}
 V(u)T&=sTV(u)-(s-1)P(u),\label{part6:qt:VT}\\
 t[P(t),V(u)]&=u[P(u),V(t)].\label{part6:qt:PV-comm}
\end{align}
The first is \eqref{part6:qt:PV} at \(t=0\).
For the second, subtract \((t-u)P(t)V(u)\) in \eqref{part6:qt:PV}
and write the resulting identity also with \(t,u\) interchanged:
\[
 (t-u)[P(t),V(u)]=(s-1)u(P(t)V(u)-P(u)V(t)),
\]
\[
 (t-u)[P(u),V(t)]=(s-1)t(P(t)V(u)-P(u)V(t)).
\]
Multiplying the first by \(t\), the second by \(u\), and cancelling
\(t-u\) proves \eqref{part6:qt:PV-comm}.

\begin{proposition}\label{part6:qt:relations}
The coefficients in \eqref{part6:qt:natural} satisfy
\begin{align}
 A(t)A(u)&=A(qu)A(q^{-1}t),\label{part6:qt:AA}\\
 \bigl(v^{-N-1}t-v^{N+1}u\bigr)A(t)B(u)
   &=(v^{-2}t-u)B(qu)A(q^{-1}t)\notag\\
   &\quad+v(v^{-N}-v^N)uA(qu)B(q^{-1}t),
                                    \label{part6:qt:AB}\\
 B(t)B(u)-B(qu)B(q^{-1}t)
   &=(v^N-v^{-N})(v^{-1}t-vu)A(qu)A(q^{-1}t).
                                    \label{part6:qt:BB}
\end{align}
\end{proposition}

\begin{proof}
Homogeneity in the \(x_i\)'s gives
\[
 P(t)y=q^m yP(q^{-1}t),\qquad
 V(t)y=yV(q^{-1}t),\qquad Ty=q^myT.
\]
Consequently
\[
 (V(t)+tTP(t))y
  =y\bigl(V(q^{-1}t)+sq^{-1}tTP(q^{-1}t)\bigr).
\]
Commutativity of the coefficients of \(P\) proves \eqref{part6:qt:AA}.
For \eqref{part6:qt:AB}, put \(z=q^{-1}t\), move \(y^2\) to the left,
and cancel its nonzero scalar coefficient. The required identity is
\begin{align*}
 (z-su)P(z)(V(u)+uTP(u))
  &=(z-u)(V(u)+suTP(u))P(z)\\
  &\quad +(1-s)uP(u)(V(z)+zTP(z)).
\end{align*}
Its terms containing \(V\) give \eqref{part6:qt:PV}.
The remaining products agree because \(T,P(z),P(u)\) commute
and \(s(z-u)+(1-s)z=z-su\).

After moving \(y^2\) to the left in \eqref{part6:qt:BB}, its left side is
\begin{align*}
 E={}&(V(z)+szTP(z))(V(u)+uTP(u))\\
     &-(V(u)+suTP(u))(V(z)+zTP(z)).
\end{align*}
The products of two \(V\)'s and those of two \(TP\)'s cancel.
Using \eqref{part6:qt:VT} in the remaining terms yields
\begin{align*}
 E
  &=uV(z)TP(u)-zV(u)TP(z)
       +szTP(z)V(u)-suTP(u)V(z)\\
  &=sT\bigl(u[V(z),P(u)]+z[P(z),V(u)]\bigr)
       +(s-1)(z-u)P(z)P(u)\\
  &=(s-1)(z-u)P(z)P(u),
\end{align*}
where the last line uses \eqref{part6:qt:PV-comm}.
Finally \(q^m(v^N-v^{-N})v=s-1\), which gives exactly
\eqref{part6:qt:BB} on restoring the factors \(y\).
\end{proof}

Let \(\mathcal D\) be the \(R\)-algebra presented by the generators
\(a_0,\ldots,a_m,b_1,\ldots,b_m\) and the coefficient relations
\eqref{part6:qt:AA}--\eqref{part6:qt:BB}, with
\[
 b_0=a_m,\qquad b_{m+1}=a_0,\qquad
 a_i=0\quad\text{if }i\notin\{0,\ldots,m\}.
\]
Proposition~\ref{part6:qt:relations} defines a homomorphism
\(\mathcal D\longrightarrow\mathcal T\) by \eqref{part6:qt:natural}.
Write \(D_K=\mathcal D\otimes_R K\) and
\(D_\alpha=\mathcal D/(v-\alpha)\mathcal D\).

\subsection{A uniform PBW basis}

\begin{theorem}\label{part6:qt:PBW}
The ordered monomials
\begin{equation}\label{part6:qt:PBW-monomials}
 a_0^{e_0}\cdots a_m^{e_m}b_1^{j_1}\cdots b_m^{j_m},
 \qquad e_i,j_k\geq0,
\end{equation}
form an \(R\)-basis of \(\mathcal D\).
They remain linearly independent in the Volterra torus at every
\(\alpha\in\mathbb C^*\). Thus \(D_\alpha\) is a graded domain
with Hilbert series \((1-t)^{-N}\).
\end{theorem}

\begin{proof}
The coefficient of \(t^iu^j\) in \eqref{part6:qt:AA} gives
\[
 a_i a_j=q^{j-i}a_j a_i.
\]
For \(i,j\in\{1,\ldots,m\}\), \eqref{part6:qt:BB} gives
\begin{equation}\label{part6:qt:bb-coeff}
 b_i b_j=q^{j-i}b_j b_i+
 (v^N-v^{-N})q^{j-i}
       (v a_j a_{i-1}-v^{-1}a_{j-1}a_i).
\end{equation}
To move \(b_j\) past \(a_k\), take the coefficient of
\(t^{k+1}u^j\) in \eqref{part6:qt:AB}:
\begin{align}
 v^{-N-1}a_k b_j-v^{N+1}a_{k+1}b_{j-1}
   &=v^{2(j-k-1)}b_j a_k
     -v^{2(j-k-2)}b_{j-1}a_{k+1}\notag\\
   &\quad +(v^{1-N}-v^{N+1})v^{2(j-k-2)}
                   a_{j-1}b_{k+1}.
                                      \label{part6:qt:ba-coeff}
\end{align}
Solving for \(b_ja_k\) only divides by a power of \(v\).
The sole remaining product with a \(b\) before an \(a\) is
\(b_{j-1}a_{k+1}\). Iteration ends at \(j=0\), where
\(b_0=a_m\), or at \(k=m\), where \(a_{m+1}=0\).
Thus each such pair is a sum of products \(a_ib_j\) and \(a_ia_j\)
with coefficients in \(R\).

Use this completely solved two-letter rule inside a word.
Order words first by their number of \(b\)'s, then by the number
of pairs consisting of a \(b\) to the left of an \(a\), and then
by the sum of the inversion counts within the two classes.
The order is lexicographic on nonnegative integers.
A correction in \eqref{part6:qt:bb-coeff} decreases the number of \(b\)'s;
its reordered \(b\)-product decreases a class inversion.
A solved \(ba\)-rule either decreases the number of \(b\)'s or
decreases the cross-class count. An \(aa\)-rule decreases a
class inversion. Hence reduction terminates and proves spanning
by \eqref{part6:qt:PBW-monomials}.

For independence, give an ordered Volterra monomial the weight
\begin{equation}\label{part6:qt:leading-weight}
 \nu(y^c x_1^{u_1}\cdots x_r^{u_r})
       =-\sum_{i=1}^r i u_i,
\end{equation}
refined by a fixed lexicographic order on its exponent vector.
This is a translation-invariant total order. Products have the
sum of their leading exponents, with a scalar factor which is
a power of \(v\).
Let \(e_k(I)\) be the sum over independent \(k\)-subsets of \(I\).
Then \eqref{part6:qt:natural} reads
\[
 a_{m-k}=y e_k([1,r]),\qquad
 b_j=yZ^{-1}e_{m-j}([2,r])
             +y e_m([1,r])e_{m+1-j}([1,r]).
\]
If \(j_1<\cdots<j_k\) is an independent subset of \([1,r]\),
then \(j_h\geq2h-1\). Therefore its weight is at most
\(-k^2\), with equality only for \(\{1,3,\ldots,2k-1\}\).
On \([2,r]\), the unique maximum is
\(\{2,4,\ldots,2k\}\), of weight \(-k(k+1)\).
It follows that
\begin{align}
 \operatorname{LT}(a_{m-k})
      &=yx_1x_3\cdots x_{2k-1},&
       \nu(a_{m-k})&=-k^2,\label{part6:qt:leading-a}\\
 \operatorname{LT}(b_j)
      &=y\prod_{h=m-j+1}^{m}x_{2h}^{-1},&
       \nu(b_j)&=j(2m-j+1).\label{part6:qt:leading-b}
\end{align}
Both leading coefficients are \(1\) in ordered Volterra form.
For \eqref{part6:qt:leading-b}, the first summand has weight
\[
 m(m+1)-(m-j)(m-j+1)=j(2m-j+1)>0,
\]
whereas the largest weight of the second summand is
\(-m^2-(m+1-j)^2<0\).

Let \(Y,E_1,\ldots,E_r\) be the exponent basis of
\(y,x_1,\ldots,x_r\). If \(\alpha_k\) is the leading exponent
of \(a_{m-k}\) and \(\beta_j\) that of \(b_j\), put
\(\beta_0=\alpha_0\). Equations
\eqref{part6:qt:leading-a}--\eqref{part6:qt:leading-b} give
\[
 \alpha_0=Y,\qquad
 \alpha_k-\alpha_{k-1}=E_{2k-1},\qquad
 \beta_j-\beta_{j-1}=-E_{2(m-j+1)}.
\]
Thus these \(N\) leading exponents form an integral basis of
the Volterra lattice. Distinct ordered monomials
\eqref{part6:qt:PBW-monomials} have distinct leading exponents,
and their leading coefficients are units \(v^a\).
Every nonzero finite linear combination consequently has a
nonzero leading term. The same argument holds after \(v=\alpha\)
because \(\alpha^a\ne0\). This proves independence and injectivity
of both the integral and specialized realizations.
All defining relations are quadratic, so the Hilbert series
follows from the number of ordered monomials in each degree.
\end{proof}

The domains \(D_K\) and \(D_\alpha\) have left and right fraction
division rings. Here is a direct Ore argument. If \(D_{\leq n}\)
denotes the span of monomials of degree at most \(n\), then
\(\dim D_{\leq n}=\binom{N+n}{N}\). For nonzero \(a,b\) of
degrees at most \(c\), the subspaces
\(aD_{\leq n}\) and \(bD_{\leq n}\) both have this dimension
and lie in \(D_{\leq n+c}\). For sufficiently large \(n\),
\[
 2\binom{N+n}{N}>\binom{N+n+c}{N},
\]
so their intersection is nonzero. This supplies a common
right multiple of \(a,b\); the same argument with multiplication
on the right supplies a common left multiple.

\begin{lemma}\label{part6:qt:saturation}
Inside the Volterra fraction division ring,
\[
 D_K\cap\mathcal T=\mathcal D.
\]
\end{lemma}
\begin{proof}
Write an element of the intersection in its finite PBW expansion
\(\sum_\lambda c_\lambda(v)P_\lambda\), with \(c_\lambda(v)\in K\).
Choose the largest leading exponent among the terms which occur.
Its coefficient in the Volterra expansion is
\(c_\lambda(v)v^a\) for exactly one \(\lambda\).
Since that coefficient belongs to \(R\), so does \(c_\lambda(v)\).
Subtract this integral PBW term and repeat on the remaining
finite set of terms. Every coefficient belongs to \(R\).
\end{proof}

\subsection{The semiclassical bracket}\label{part6:qt:semiclassical}

The specialization \(D_1\) is \(S\), by
Theorem~\ref{part6:qt:PBW}. In the local parameter ring at \(v=1\), define
\[
 \{\bar a,\bar b\}
       =\left.\frac{ab-ba}{q-1}\right|_{v=1}.
\]
PBW flatness makes this independent of the chosen lifts.
Commutators give the Leibniz and Jacobi identities.
For the commutative polynomials \(A,B\) put
\[
 \mathscr K(t,u)
   =\frac{tB(u)A(t)-uB(t)A(u)}{t-u}.
\]
The numerator vanishes at \(t=u\), so \(\mathscr K\) is a polynomial.
Expanding \eqref{part6:qt:AA}--\eqref{part6:qt:BB} at \(q=1\) gives
\begin{align}
 \{A(t),A(u)\}
    &=uA(t)A'(u)-tA'(t)A(u),\label{part6:qt:Poisson-AA}\\
 \{A(t),B(u)\}
    &=N\mathscr K(t,u)-(m+1)A(t)B(u)
            -tA'(t)B(u)+uA(t)B'(u),\label{part6:qt:Poisson-AB}\\
 \{B(t),B(u)\}
    &=uB(t)B'(u)-tB'(t)B(u)
            +N(t-u)A(t)A(u).\label{part6:qt:Poisson-BB}
\end{align}
Writing \(\epsilon=q-1\) gives
\[
 v^{-N-1}t-v^{N+1}u
  =(t-u)-\tfrac{N+1}{2}\epsilon(t+u)+O(\epsilon^2),
\quad
 v(v^{-N}-v^N)=-N\epsilon+O(\epsilon^2).
\]
The coefficient of \(\epsilon\) in \eqref{part6:qt:AB} is
\begin{align*}
 (t-u)\{A(t),B(u)\}
  &=(t-u)\bigl(uA(t)B'(u)-tA'(t)B(u)\bigr)\\
  &\quad +(mt+(m+1)u)A(t)B(u)-NuA(u)B(t),
\end{align*}
which is \eqref{part6:qt:Poisson-AB}. Similarly,
\((v^N-v^{-N})/\epsilon\) tends to \(N\), proving
\eqref{part6:qt:Poisson-BB}; \eqref{part6:qt:Poisson-AA} also follows from
\(a_ia_j=q^{j-i}a_ja_i\).
Equivalently, the coefficient formulas are
\[
 \{a_i,a_j\}=(j-i)a_ia_j,\qquad
 \{a_i,b_j\}=N[t^iu^j]\mathscr K(t,u)
                       -(m+1+i-j)a_ib_j,
\]
\[
 \{b_i,b_j\}=(j-i)b_ib_j+
                       N(a_ja_{i-1}-a_{j-1}a_i).
\]
By Proposition~\ref{part6:geo:poisson}, the projectivization of
\(-N^{-1}\{\ ,\ \}\) is the section Poisson structure for the
fixed simple nodal bundle. Thus \(\mathcal D\) quantizes the
coefficient lift of that structure.

\section{Quantum upper cluster structure}\label{part6:qt:upper-section}

\subsection{The Routh toric frame}

On the lattice
\(\mathbb ZY\oplus\bigoplus_{i=1}^r\mathbb ZE_i\), let
\[
 \Omega(Y,E_i)=-1,\qquad
 \Omega(E_i,E_{i+1})=N,\qquad
 \Omega(E_i,E_j)=0\quad(|i-j|>1).
\]
For \(u=(u_1,\ldots,u_r)\), define
\begin{equation}\label{part6:qt:Volterra-based}
 \mathsf M(c,u)
  =v^{(c-1)\sum_i u_i-N\sum_{i=1}^{r-1}u_i u_{i+1}}
                      y^c x_1^{u_1}\cdots x_r^{u_r}.
\end{equation}
Relations \eqref{part6:qt:volterra} give
\(\mathsf M(a)\mathsf M(b)=v^{\Omega(a,b)}\mathsf M(a+b)\).
This can also be checked on the exponent basis:
\(\mathsf M(Y)=y\), \(\mathsf M(E_i)=v^{-1}x_i\),
and the three types of pairings are exactly those displayed above.

Define \(\gamma_0=0\) and, for the indicated ranges,
\begin{align}
 \gamma_{2k}
  &=2kY+\sum_{h=1}^m\max(k-h,0)E_{2h-1}
               -\sum_{h=1}^m\min(k,h)E_{2h},
                  &&1\leq k\leq m,\label{part6:qt:gamma-even}\\
 \gamma_{2k+1}
  &=(2k+1)Y+\sum_{h=1}^m\max(k-h+1,0)E_{2h-1}
               -\sum_{h=1}^m\min(k,h)E_{2h},
                  &&0\leq k\leq m.\label{part6:qt:gamma-odd}
\end{align}
Let \(d_i=\gamma_i-\gamma_{i-1}\), and set \(d_{N+1}=d_1=Y\).
The differences in these formulas are
\[
 d_{2j+1}=Y+\sum_{h=1}^jE_{2h-1},\qquad
 d_{2j}=Y-\sum_{h=j}^mE_{2h}.
\]
Their successive same-parity differences recover every \(E_i\);
the first vector is \(Y\). Thus \(d_1,\ldots,d_N\), and hence
\(\gamma_1,\ldots,\gamma_N\), are integral lattice bases.
In particular,
\[
 \lambda_i:=\mathsf M(d_i),\qquad
 \lambda_{N+1}=\lambda_1=y
\]
satisfy the exact formulas
\begin{equation}\label{part6:qt:pivots}
 \lambda_{2j+1}=y\prod_{h=1}^j x_{2h-1},\qquad
 \lambda_{2j}=y\left(\prod_{h=j}^m x_{2h}\right)^{-1},
 \qquad x_i=\lambda_i^{-1}\lambda_{i+2}.
\end{equation}
Indeed, \eqref{part6:qt:Volterra-based} has scalar \(1\) on each \(d_i\),
because its \(Y\)-coordinate is \(1\) and its nonzero
\(x\)-coordinates have one parity.

Let \(e_1,\ldots,e_N\) denote the basis of the seed lattice and
put
\[
 M(a)=\mathsf M\left(\sum_{i=1}^N a_i\gamma_i\right),\qquad
 X_i=M(e_i)\ (1\leq i\leq r),\qquad H=M(e_N).
\]
Write \(\Lambda(a,b)=
\Omega(\sum_i a_i\gamma_i,\sum_i b_i\gamma_i)\).

\begin{lemma}\label{part6:qt:compatibility}
The form \(\Lambda\) has
\[
 \Lambda|_{\mathbb Z^r}=NB_m^{-1},\qquad
 \Lambda(e_N,-)=0,\qquad
 \Lambda(a,\widetilde b_k)=Na_k,
\]
where \(\widetilde b_k\) is the \(k\)-th column of the extended
matrix in \S\ref{part6:cl:section}.
Moreover, if \(x_i=vM(\xi_i)\), then
\begin{equation}\label{part6:qt:xi}
 \xi_i=e_{i+2}-e_{i+1}-e_i+e_{i-1}\quad(i<r),\qquad
 \xi_r=e_1+e_{r-1}-e_r,\qquad e_0=0.
\end{equation}
\end{lemma}

\begin{proof}
Equation \eqref{part6:qt:pivots} and the two same-parity chains show
that the Volterra images of \(\xi_i\) are \(E_i\).
Since \(\mathsf M(E_i)=v^{-1}x_i\), this proves
\eqref{part6:qt:xi} with its scalar.
Substitution in the band matrix gives
\[
 \sum_j(\widetilde b_k)_j\gamma_j=E_{k-1}-E_k
       \quad(2\leq k\leq r),\qquad
 \sum_j(\widetilde b_1)_j\gamma_j=-2E_1-\sum_{i=2}^rE_i.
\]
This follows also by subtracting consecutive formulas
\eqref{part6:qt:xi}; the corner term is included in the second equality.
If \(\gamma_j=cY+\sum_i u_iE_i\), with \(u_0=u_{r+1}=0\), then
\[
 \Omega(\gamma_j,E_{k-1}-E_k)
    =N(u_{k-2}-u_{k-1}-u_k+u_{k+1}),
\]
\[
 \Omega\left(\gamma_j,-2E_1-\sum_{i=2}^rE_i\right)
    =N(c-u_1+u_2+u_r).
\]
Inserting \eqref{part6:qt:gamma-even}--\eqref{part6:qt:gamma-odd} gives,
respectively, \(N\delta_{jk}\) and \(N\delta_{j1}\).
For the first calculation, the differences reduce to
\[
 \min(k,h)-\min(k,h-1)=\mathbf1_{h\leq k},
\quad
 \max(k-h+1,0)-\max(k-h,0)=\mathbf1_{h\leq k}.
\]
For the second, \(c-u_1+u_2+u_r=0\) for every even \(j=2k\)
and every odd \(j=2k+1>1\), while it is \(1\) for \(j=1\).
These computations include \(j=N\).
Thus \(\Lambda\widetilde B_m=N\binom{I_r}{0}\).

The vector \(\gamma_N=NY+\sum_iw_iE_i\) has
\[
 w_{2h-1}=m-h+1,\qquad w_{2h}=-h.
\]
Its coordinates satisfy \(\sum_iw_i=0\) and
\(w_{i-1}-w_{i+1}=1\), where \(w_0=w_{r+1}=0\).
Hence \(\Omega(\gamma_N,Y)=0\) and
\(\Omega(\gamma_N,E_i)=-N+N(w_{i-1}-w_{i+1})=0\).
The last row and column of \(\Lambda\) vanish.
The remaining matrix equation is \(\Lambda_{\rm mut}B_m=NI_r\);
\(\det B_m=N^2\ne0\) by Lemma~\ref{part6:cl:pfaffian}.
\end{proof}

With the positive-diagonal convention of \cite{part6:BZ2005}, the
compatible exchange matrix is \(-\widetilde B_m\), since
\((-\widetilde B_m)^t\Lambda=N(I_r\mid0)\).
We display mutation using \(\widetilde B_m\): its negation exchanges
the two summands and yields the same variables and Laurent charts.
For \(p_{k,+}=[\widetilde b_k]_+\) and
\(p_{k,-}=[-\widetilde b_k]_+\), the adjacent variable is
\begin{equation}\label{part6:qt:mutation}
 X_k'=M(-e_k+p_{k,+})+M(-e_k+p_{k,-}).
\end{equation}

The last based monomial has an explicit Volterra expression.
Set \(\kappa=\sum_{h=1}^m h^2=m(m+1)N/6\). The above \(w_i\)
satisfy
\[
 \sum_{i=1}^{r-1}w_iw_{i+1}
 =-\sum_{h=1}^m h(m-h+1)-\sum_{h=1}^{m-1}h(m-h)
 =-\kappa.
\]
Equation \eqref{part6:qt:Volterra-based} therefore gives
\begin{equation}\label{part6:qt:H-monomial}
 H=v^{N\kappa}y^N
       x_1^m x_2^{-1}x_3^{m-1}x_4^{-2}
                      \cdots x_{2m-1}x_{2m}^{-m}.
\end{equation}
It is central by Lemma~\ref{part6:qt:compatibility}.

To connect this frame with the classical minors, define monic
polynomials by
\[
 \begin{aligned}
 P_{2j}(t)&=t^{m-j+1}E_{[2j,r]}(t^{-1})
                                      &&(1\leq j\leq m),\\
 P_{2j+1}(t)&=t^{m-j}E_{[2j+1,r]}(t^{-1})
                                      &&(0\leq j<m),
 \end{aligned}
\]
and \(P_N=P_{N+1}=1\). Thus \(P_1=P\), \(P_2=Q\).
The independent-set recursion gives
\[
 P_{k-1}=t^{\,k\bmod2}P_k+x_{k-1}P_{k+1}
       \quad(2\leq k\leq N).
\]
Multiplying on the left by \(\lambda_{k-1}\), and using
\eqref{part6:qt:pivots}, shows that
\(\mathcal R_k=\lambda_kP_k\) satisfies the left Routh recursion
\[
 \mathcal R_{k-1}
    =\lambda_{k-1}\lambda_k^{-1}
                       t^{\,k\bmod2}\mathcal R_k+\mathcal R_{k+1}.
\]
The first step is
\[
 B=(a_0y^{-1})tA+\lambda_2Q
       =tyTP+yZ^{-1}Q.
\]
At \(v=1\) these are the classical Routh remainders.
The product formula in Lemma~\ref{part6:cl:routh} gives
\[
 X_i|_{v=1}=f_i,\qquad H|_{v=1}=h.
\]
Over any specialized fraction division ring, successive left
leading-coefficient divisions starting with \(B,A\) recover
the \(\mathcal R_k\) and their nonzero leading coefficients
\(\lambda_k\). Formula \eqref{part6:qt:pivots} then recovers all \(x_i\)
and \(y\). Consequently \(D_\alpha\) and its Volterra torus have
the same fraction division ring, as do \(D_K\) and \(\mathcal T_K\).

\subsection{The adjacent mixed charts}

Let \(\mathcal L_0\) be the based Laurent algebra in
\(X_1,\ldots,X_r\), with coefficients in \(R[H]\).
For \(1\leq k\leq r\), let \(\mathcal L_k\) be the corresponding
algebra after the mutation \eqref{part6:qt:mutation}.
Thus \(H\) has nonnegative exponent in these algebras.

\begin{lemma}\label{part6:qt:two-term}
Suppose that \(d_+-d_-=\widetilde b_k\) and
\((d_+)_k=(d_-)_k=-1\).
Put \(w=d_++e_k-p_{k,+}\).
Then \(w_k=0\), and \(M(d_+)+M(d_-)\) is a power of \(v\)
times \(M(w)X_k'\). If \(w_N\geq0\), this element belongs to
\(\mathcal L_k\).
\end{lemma}
\begin{proof}
The two expressions
\(d_\pm=w-e_k+p_{k,\pm}\) have the same multiplication scalar:
\[
 \Lambda(w,-e_k+p_{k,+})-
 \Lambda(w,-e_k+p_{k,-})
       =\Lambda(w,\widetilde b_k)=Nw_k=0.
\]
Since \(w_k=0\), \(M(w)\) uses only unchanged mutable variables
and \(H\). Its frozen exponent is nonnegative under the stated
hypothesis.
\end{proof}

For \(2\leq k\leq r\), \eqref{part6:qt:xi} gives
\[
 \xi_{k-1}-\xi_k=\widetilde b_k,\qquad
 (\xi_{k-1})_k=(\xi_k)_k=-1.
\]
In Lemma~\ref{part6:qt:two-term} the remaining vector is
\[
 w=-e_{k-1}-e_{k+1}\quad(k<r),\qquad
 w=-e_{r-1}\quad(k=r).
\]
It has frozen coordinate zero. Since both \(x\)'s carry the
same scalar \(v\), we obtain
\begin{equation}\label{part6:qt:local-pair}
 x_{k-1}+x_k\in\mathcal L_k\quad(2\leq k\leq r).
\end{equation}

\begin{proposition}\label{part6:qt:adjacent-inclusion}
Every coefficient of \(A(t)\) and \(B(t)\) belongs to
\(\mathcal L_0\cap\cdots\cap\mathcal L_r\).
\end{proposition}
\begin{proof}
Only \(\xi_{r-1}\) has a nonzero frozen coordinate, equal to \(1\).
Thus every term \(yx_J\) of \(A=yP\) has nonnegative frozen
exponent. For \(k\geq2\), its exponent at \(X_k\) is
\[
 \mathbf1_{k-2\in J}-\mathbf1_{k-1\in J}
       -\mathbf1_{k\in J}+\mathbf1_{k+1\in J},
\]
where indices outside the path are omitted.
Independence of \(J\) makes the minimum equal to \(-1\).
It occurs precisely when exactly one of \(k-1,k\) is chosen
and neither outer neighbor \(k-2,k+1\) is chosen.
These terms pair as
\[
 y(x_{k-1}+x_k)x_{J_0}.
\]
The set \(J_0\) avoids those four indices, so \(x_{J_0}\)
commutes with both displayed path variables and has zero
\(X_k\)-exponent. The paired sets have the same cardinality
and hence occur in the same coefficient of \(A\).
Equation \eqref{part6:qt:local-pair} proves their membership in
\(\mathcal L_k\).
Terms with nonnegative \(X_k\)-exponent also lie there:
the inverse exchange writes \(X_k\) as a sum of Laurent
monomials in the new chart with nonnegative frozen exponents.
For \(k=1\), the exponent of \(yx_J\) is
\[
 1-\mathbf1_{1\in J}+\mathbf1_{2\in J}+\mathbf1_{r\in J}\geq0.
\]
The last two contributions are counted separately when \(r=2\).
This proves the assertion for \(A\).

The first part of \(B\) is \(\lambda_2Q\), because
\[
 yZ^{-1}=\lambda_2=M(e_2-e_1).
\]
For \(k\geq3\), the same pairing works on the path \([2,r]\).
For \(k=2\), the \(+1\) supplied by \(\lambda_2\) cancels every
possible negative path exponent. The second part of \(B\) is
\[
 tyTP=ta_0y^{-1}A.
\]
For \(k\geq2\), \(a_0\) and the coefficients of \(A\) lie
in \(\mathcal L_k\), while \(y^{-1}=X_1^{-1}\) is an unchanged
unit. This treats every mutation except \(k=1\).

For the first mutation put \(O=x_1x_3\cdots x_{r-1}\).
The independent \(m\)-subsets of \([1,2m]\) are exactly
\[
 I_j=\{1,3,\ldots,2j-1\}\cup\{2j+2,2j+4,\ldots,2m\},
                   \qquad 0\leq j\leq m.
\]
To see this, write their elements \(i_1<\cdots<i_m\).
The inequalities \(i_{h+1}\geq i_h+2\) leave exactly one
unused unit of slack among the \(m+1\) gaps; its position
is \(j\). Their \(X_1\)-exponents are \(2\) for \(j=0\),
\(0\) for \(0<j<m\), and \(-1\) for \(j=m\).
The last term is \(O\).

A term \(\lambda_2x_J\) in the first part of \(B\) has
negative \(X_1\)-exponent precisely when \(J\) avoids \(2,r\).
It then has exponent \(-1\), and \(J\subseteq[3,r-1]\).
A term in \(tyTP\) can have negative \(X_1\)-exponent only
when the term in \(T\) is \(O\), and the term in \(P\) is
\(x_1x_J\) with the same independent \(J\subseteq[3,r-1]\).
Both contributions have power \(t^{m-|J|}\).
Their sum, in the order of \eqref{part6:qt:natural}, is
\begin{equation}\label{part6:qt:boundary-pair}
       (yZ^{-1}+yOx_1)x_J.
\end{equation}
Every factor of \(O\) commutes with \(x_1\); so does \(x_J\).
Moreover,
\begin{equation}\label{part6:qt:boundary-phases}
 yZ^{-1}=M(e_2-e_1),\qquad
 yOx_1=M(e_2-e_1-\widetilde b_1).
\end{equation}
For the first equality the normalization factor is
\(v^{-m}v^m=1\). For the second it is
\(v^{m+1}v^{-m-1}=1\): the odd path variables commute,
and pairing \(y\) with each contributes \(v^{-1}\).
The exponent identity is
\[
 \sum_{\text{odd }i}\xi_i+\xi_1+\sum_{\text{even }i}\xi_i
                         =-\widetilde b_1.
\]
Lemma~\ref{part6:qt:two-term} now applies with \(w=-e_2-e_r\).
Its first and frozen coordinates vanish. Every \(x_j\) in
\(x_J\), with \(J\subseteq[3,r-1]\), has zero first coordinate
and nonnegative frozen coordinate by \eqref{part6:qt:xi}. Multiplication
by \(x_J\) therefore preserves chart membership, and
\eqref{part6:qt:boundary-pair} belongs to \(\mathcal L_1\).
For \(m=1\), the formula reads \(w=-2e_2\) and the exponent
identity reads \(2\xi_1+\xi_2=-\widetilde b_1\); thus the
overlapping corner is covered by the same computation.
All other terms have nonnegative first and frozen exponents.
This completes the proof.
\end{proof}

\subsection{Finite-support specialization}

\begin{lemma}\label{part6:qt:specialization-bound}
Let \(\mathcal U_K^{(0)}
 =\bigcap_{k=0}^r(\mathcal L_k\otimes_R K)\).
Give the seed variables degrees \(\deg X_i=i\), \(\deg H=N\).
For every integer \(n\),
\[
 \dim_K\mathcal U_K^{(0)}[n]\leq\dim_{\mathbb C}S[n].
\]
\end{lemma}
\begin{proof}
Let \(R_1=R_{(v-1)}\), with uniformizer \(\pi=v-1\).
On the initial Laurent torus the minimum coefficient valuation
\[
 \nu_\pi\left(\sum_a c_aM(a)\right)
                       =\min_a\operatorname{ord}_\pi(c_a)
\]
is multiplicative. After division by the minimum powers of
\(\pi\), the two factors have nonzero reductions in the
commutative Laurent domain, and their product remains nonzero.
It extends to the common Ore fraction division ring by
\(\nu_\pi(ab^{-1})=\nu_\pi(a)-\nu_\pi(b)\).
A common right denominator for two equal fractions gives the
same difference, so the extension is well defined.
Each neighboring seed has valuation-zero generators whose
residues are algebraically independent classical coordinates.
The same valuation in that chart is therefore the minimum
valuation of its Laurent coefficients.

Put \(\mathcal U_{R_1}^{(0)}
 =\bigcap_{k=0}^r(\mathcal L_k\otimes_R R_1)\).
The minimum rule shows that
\[
 \mathcal U_{R_1}^{(0)}
   =\mathcal U_K^{(0)}\cap(\mathcal L_0\otimes_R R_1).
\]
It also gives an injection
\[
 \mathcal U_{R_1}^{(0)}/\pi\mathcal U_{R_1}^{(0)}
    \longrightarrow
    \bigcap_{k=0}^r\mathcal L_{k,\mathrm{cl}}=S.
\]
Indeed, zero reduction in the initial chart means valuation at
least one; division by \(\pi\) stays integral in every neighboring
chart. The equality on the right is Theorem~\ref{part6:cl:upper}.

All exchanges are homogeneous: both terms differ by a column of
\(\widetilde B_m\), whose weighted degree is zero.
The natural coefficients have degree one because their Volterra
terms have \(y\)-exponent one.
Homogeneous components in the common fraction ring are the
eigenvectors for this grading, so the finite intersection is graded.
Take an arbitrary finite-dimensional subspace
\(W\subseteq\mathcal U_K^{(0)}[n]\), and let \(E\) be the finite
union of the initial Laurent supports of a basis of \(W\).
Then
\[
 L=W\cap\bigoplus_{a\in E}R_1M(a)
\]
is a saturated submodule of a finite free module over a DVR.
It is free of rank \(\dim_KW\), since clearing the finitely many
coefficient denominators places a \(K\)-basis in \(L\).
Its reduction injects into the ambient reduction.
It also injects into
\(\mathcal U_{R_1}^{(0)}/\pi\mathcal U_{R_1}^{(0)}\):
if \(l=\pi u\) for \(l\in L\) and \(u\in\mathcal U_{R_1}^{(0)}\),
then \(u=l/\pi\) remains in \(W\) with support in \(E\), so
\(u\in L\). Hence
\[
 \dim_KW=\dim_{\mathbb C}L/\pi L\leq\dim_{\mathbb C}S[n].
\]
The inequality for all finite-dimensional \(W\) proves the claim,
including finiteness of the component on the left.
\end{proof}

\begin{theorem}\label{part6:qt:finite-upper}
There are equalities
\[
 D_K=\bigcap_{k=0}^r(\mathcal L_k\otimes_RK),
 \qquad
 \mathcal D=\bigcap_{k=0}^r\mathcal L_k.
\]
In particular \(X_1,\ldots,X_r,H\) are elements of \(\mathcal D\).
\end{theorem}
\begin{proof}
Proposition~\ref{part6:qt:adjacent-inclusion} gives the inclusions from
left to right. The PBW dimension in degree \(n\geq0\) is
\(\binom{N+n-1}{N-1}\), equal to that of \(S[n]\), and it is
zero in negative degrees. Lemma~\ref{part6:qt:specialization-bound}
therefore makes the generic inclusion an equality in every
degree. For the integral equality, an element of the finite
intersection belongs both to \(D_K\) and to \(\mathcal T\).
Lemma~\ref{part6:qt:saturation} places it in \(\mathcal D\).
Each \(X_i\) is in every adjacent chart, by the inverse exchange
at \(i\) and by being unchanged at the other vertices.
The element \(H\) is in every chart as the frozen coordinate.
\end{proof}

\subsection{All seeds and all nonzero parameters}

\begin{lemma}\label{part6:qt:specialized-frame}
Every specialized quantum seed at \(v=\alpha\in\mathbb C^*\)
is an injective toric frame in the specialized Volterra fraction
division ring, and generates that same division ring.
\end{lemma}
\begin{proof}
Suppose the assertion holds before a mutation, let \(z\) be the
changed generator, and let \(F_0\) be the fraction division ring
of the unchanged frame. The old fraction ring is
\(F_0(z;\sigma)\), and the exchange has the form
\[
 z'=z^{-1}Q,\qquad 0\ne Q\in F_0.
\]
The two terms of \(Q\) have distinct exponent vectors, since
the principal exchange column is nonzero. This follows from
the full rank of the principal matrix, which mutation preserves.
Their coefficients are nonzero powers of \(\alpha\), so
\(Q\ne0\) at every specialization.
Compatibility gives the prescribed quasi-commutation of \(z'\)
with the unchanged generators. A power \((z')^a\) has old
\(z\)-degree \(-a\) and a nonzero coefficient in \(F_0\).
Grouping a putative Laurent relation by this degree first
separates different \(a\)'s, and independence in the unchanged
frame then separates its other exponents.
Thus the new toric frame is injective.
The inverse equation \(z=Q(z')^{-1}\) gives equality of division
rings. Induction on a mutation word proves the lemma.
\end{proof}

\begin{theorem}\label{part6:qt:integral-upper}
Let \(\mathcal L_t\) be the mixed Laurent algebra of any reachable
quantum seed, over \(R\) and with \(H\) polynomial. Then
\[
 D_K=\bigcap_t(\mathcal L_t\otimes_RK),
 \qquad
 \mathcal D=\bigcap_t\mathcal L_t.
\]
Every quantum cluster variable is a polynomial in the natural
coefficients with coefficients in \(R\).
For every \(\alpha\in\mathbb C^*\), the specialized algebra
\(D_\alpha\) is contained in every specialized mixed seed chart,
and all specialized cluster variables belong to \(D_\alpha\).
\end{theorem}
\begin{proof}
First invert the central coordinate \(H\).
Localization at \(H\) commutes with the finite intersection in
Theorem~\ref{part6:qt:finite-upper}: a common sufficiently large power
clears the finitely many denominators.
The upper-bound invariance theorem
\cite[Theorem~5.1 and Corollary~5.2]{part6:BZ2005}, applied to the
compatible matrix \(-\widetilde B_m\), gives
\begin{equation}\label{part6:qt:inverted-upper}
 D_K[H^{-1}]
       =\bigcap_t(\mathcal L_t\otimes_RK)[H^{-1}].
\end{equation}

The central \(H\)-adic valuation on the initial fraction ring
has residue division ring equal to that of the mutable torus.
All mutable seed coordinates have valuation zero.
This remains true after any mutation. If its frozen entry is
nonzero, exactly one exchange monomial survives modulo \(H\);
the resulting substitution is an invertible monomial change.
If its frozen entry is zero, both monomials survive.
They have distinct mutable exponents by full rank of the
principal matrix, and the \(z\)-degree argument of
Lemma~\ref{part6:qt:specialized-frame} proves that the residual frame
is injective and generates the same residue division ring.
Thus induction proves, in every seed, that the \(H\)-adic
valuation of a Laurent expression is its minimum \(H\)-exponent.
In particular,
\[
 \mathcal L_t\otimes_RK
  =(\mathcal L_t\otimes_RK)[H^{-1}]
                         \cap\{\nu_H\geq0\}.
\]
Intersecting this equality over all seeds and using
\eqref{part6:qt:inverted-upper}, then the finite version of the same
equality and Theorem~\ref{part6:qt:finite-upper}, proves the first
asserted upper equality.
The Laurent phenomenon in \cite[Corollary~5.2]{part6:BZ2005}
places every cluster variable in the inverted upper algebra;
the residue argument gives it \(H\)-valuation zero.
It therefore belongs to \(D_K\).

We now remove scalar parameter denominators.
Fix \(\alpha\ne0\), and put \(\pi_\alpha=v-\alpha\).
The minimum coefficient \(\pi_\alpha\)-valuation on the initial
torus is multiplicative because its reduction is the quantum
torus domain at \(\alpha\). Its extension to the fraction ring
has the specialized fraction division ring as residue.
Lemma~\ref{part6:qt:specialized-frame}, applied successively along a
mutation word, shows that each current generator has valuation
zero and that its residue frame is injective.
Consequently, in every seed,
\[
 \nu_\alpha\left(\sum_a c_a(v)M_t(a)\right)
                         =\min_a\operatorname{ord}_{v-\alpha}c_a(v).
\]
An element \(F\in\mathcal D\) has \(\nu_\alpha(F)\geq0\) from
its integral Volterra expression. The generic upper equality
gives a finite expansion of \(F\) in any chosen mixed chart.
The displayed minimum rule implies that each scalar coefficient
has no pole at any \(\alpha\in\mathbb C^*\).
A rational function with this property lies in \(R\).
Hence \(F\in\mathcal L_t\) for every \(t\), and
\[
 \mathcal D\subseteq\bigcap_t\mathcal L_t
             \subseteq\bigcap_{k=0}^r\mathcal L_k=\mathcal D.
\]

For a cluster variable \(X\), the same valuation induction gives
\(\nu_\alpha(X)=0\) for every \(\alpha\ne0\).
Its generic initial Laurent expansion therefore has coefficients
in \(R\). Since \(X\in D_K\), Lemma~\ref{part6:qt:saturation} gives
\(X\in\mathcal D\).
Finally specialize these polynomial and Laurent identities.
Theorem~\ref{part6:qt:PBW} and Lemma~\ref{part6:qt:specialized-frame} make
both realizations injective after specialization, so the stated
inclusions hold inside the common specialized fraction ring.
\end{proof}

The construction also works over \(R_{\mathbb Z}=\mathbb Z[v,v^{-1}]\).
Let \(\mathcal D_{\mathbb Z}\), \(\mathcal T_{\mathbb Z}\), and
\(\mathcal L_{t,\mathbb Z}\) be the natural algebra, Volterra torus,
and mixed charts over this ring. The rewriting coefficients, Volterra
expressions, and local pairings all have coefficients in
\(R_{\mathbb Z}\), and the leading PBW coefficients are units \(v^a\).
An element of the finite adjacent-chart intersection belongs to
\(D_K\cap\mathcal T_{\mathbb Z}\). Successive elimination of its
largest PBW leading exponent forces every PBW coefficient to lie in
\(R_{\mathbb Z}\). Thus the finite intersection is
\(\mathcal D_{\mathbb Z}\). After inverting \(H\), the integral
coefficient-group version of \cite[Theorem~5.1]{part6:BZ2005}, with
coefficient group generated by \(v\) and \(H\), identifies
this finite intersection with the intersection over all seeds.
Intersecting with \(\{\nu_H\geq0\}\), using the minimum-exponent
formula proved above in each chart, restores the polynomial frozen
coordinate and gives
\[
 \mathcal D_{\mathbb Z}=\bigcap_t\mathcal L_{t,\mathbb Z}.
\]
The integral Laurent phenomenon and \(\nu_H(X)=0\) place every
cluster variable \(X\) in this intersection. Its expression in the
natural PBW basis therefore has coefficients in
\(\mathbb Z[v,v^{-1}]\).

\section{Partial Frobenius and the center}\label{part6:cen:section}

Fix a primitive root $\zeta$ of odd order $\ell\geq 1$, and put
\begin{equation}\label{part6:cen:parameters}
 q=\zeta^2,\qquad s=q^N,\qquad
 g=\gcd(\ell,N),\qquad d=\ell/g,\qquad
 \eta=\zeta^{d^2},\qquad \rho=\zeta^{d^2-d}.
\end{equation}
Then $s$ has order $d$, $q^d$ has order $g$, and
\begin{equation}\label{part6:cen:parameter-identities}
 \eta^g=1,\qquad \eta^N=\rho^N=1,\qquad q^{Nd}=1.
\end{equation}
We use the following indexed notation for the natural generators and their
weights:
\begin{equation}\label{part6:cen:natural-list}
 (c_1,\ldots,c_N)=(a_0,\ldots,a_m,b_1,\ldots,b_m),\qquad
 (\delta_1,\ldots,\delta_N)=(m,m-1,\ldots,0,-1,\ldots,-m).
\end{equation}
Superscripts $(\eta)$ distinguish generators of $D_\eta$ when both
parameters occur. The polynomial ring
$S=\mathbb C[u_1,\ldots,u_N]$ is the classical coefficient ring in this
same order; $h(u)$ denotes its Sylvester determinant.

\subsection{The integral commutator lattice}

Let $\Gamma$ be the exponent lattice of the Volterra torus, with basis
$Y,E_1,\ldots,E_r$. Its alternating form is
\begin{equation}\label{part6:cen:volterra-form}
 \Omega(E_i,Y)=1,\qquad
 \Omega(E_i,E_{i+1})=N,\qquad
 \Omega(E_i,E_j)=0\quad (|i-j|>1).
\end{equation}
The exponent of $H$ is
\begin{equation}\label{part6:cen:central-vector}
 \mathbf h=N Y+
 \sum_{i=1}^{m}\bigl((m-i+1)E_{2i-1}-i E_{2i}\bigr).
\end{equation}

\begin{lemma}\label{part6:cen:smith}
The form on $\Gamma$ has an integral basis with Gram matrix
\[
 J(1)\oplus J(N)^{\oplus(m-1)}\oplus(0),
 \qquad J(a)=\begin{pmatrix}0&a\\-a&0\end{pmatrix},
\]
whose last vector is $\mathbf h$. At the parameter $\zeta$, the index of
the commutator radical in $\Gamma$ is
$\ell^2d^{2m-2}$.
\end{lemma}

\begin{proof}
Put $U_0=E_1$, $V_0=Y$, and, for $1\leq j\leq m-1$, put
\[
 U_j=\sum_{i=1}^{j}(E_{2i+1}-E_1),\qquad
 V_j=E_{2j+2}-E_1.
\]
The vectors $E_i-E_1$, $3\leq i\leq r$, are orthogonal to $U_0,V_0$.
Their form is $N$ times the nearest-neighbor alternating form on the
even path $3,\ldots,r$. In $\Omega(U_i,V_j)$, the summand $E_{2j+1}$
contributes $N$, and the summand $E_{2j+3}$ contributes $-N$ when it is
present. Both occur for $j<i$, precisely the first occurs for $j=i$,
and neither occurs for $j>i$. Consequently
\[
 \Omega(U_i,V_j)=N\delta_{ij},\qquad
 \Omega(U_i,U_j)=\Omega(V_i,V_j)=0\quad(i,j\geq1).
\]
Also $\Omega(U_0,V_0)=1$.
Writing the $E_i$-coefficients of $\mathbf h$ as $w_i$, with
$w_0=w_{r+1}=0$, gives
$w_{i-1}-w_{i+1}=1$ and $\sum_iw_i=0$.
These identities show that $\Omega(\mathbf h,E_i)=
\Omega(\mathbf h,Y)=0$.

The change from the tail differences $E_3-E_1,\ldots,E_r-E_1$ to
$U_1,V_1,\ldots,U_{m-1},V_{m-1}$ has determinant $1$: consecutive
differences recover the odd tail vectors, while the even tail vectors
are retained. The coefficient of $E_2$ in $\mathbf h$ is $-1$,
and every other listed vector omits $E_2$. Thus
\[
 U_0,V_0,U_1,V_1,\ldots,U_{m-1},V_{m-1},\mathbf h
\]
is an integral basis.

Two based monomials commute exactly when
$\ell\mid2\Omega(e,f)$. Since $\ell$ is odd, the factor $2$ can be
cancelled. The radical is therefore generated by
\[
 \ell U_0,\ \ell V_0,\ dU_j,\ dV_j\ (1\leq j<m),\ \mathbf h.
\]
Its index is the asserted product.
\end{proof}

Let $\nu_i\in\Gamma$ be the leading exponent of $c_i$ in the
Volterra realization. These vectors form an integral basis by
Theorem~\ref{part6:qt:PBW}. The formulas \eqref{part6:qt:leading-a} and
\eqref{part6:qt:leading-b} give
\begin{equation}\label{part6:cen:h-leading}
 \sum_{i=1}^N\nu_i=\mathbf h.
\end{equation}
Indeed the odd variable $x_{2j-1}$ occurs in $m-j+1$ odd prefixes, and
$x_{2j}^{-1}$ occurs in $j$ even suffixes. Every leading monomial has
one factor $y$.

\subsection{The source at \texorpdfstring{$\eta^N=1$}{eta to the N equals 1}}

Give $S$ the grading by $\mathbb Z\times\mathbb Z/N\mathbb Z$ defined by
\begin{equation}\label{part6:cen:bigrading}
 \deg u_i=(1,\delta_i).
\end{equation}
For homogeneous $f,f'$ of degrees $(a,w),(a',w')$, define
\begin{equation}\label{part6:cen:cocycle}
 f\star f'=\eta^{wa'-aw'}ff'.
\end{equation}
The scalar is well-defined since $\eta^N=1$. Bilinearity of its exponent
gives $(f\star f')\star f''=f\star(f'\star f'')$.

\begin{lemma}\label{part6:cen:source-twist}
The map on generators $u_i\mapsto c_i^{(\eta)}$ extends to an algebra
isomorphism
\[
 T_\eta:(S,\star)\longrightarrow D_\eta.
\]
It maps each classical cluster variable to the corresponding quantum
cluster variable and maps $h$ to $H_\eta$. If $\mathcal L_{t,\eta}$
denotes a mixed quantum chart, then
\begin{equation}\label{part6:cen:source-upper}
 D_\eta=\bigcap_{t\in\mathcal T_\star}\mathcal L_{t,\eta},
\end{equation}
where $\mathcal T_\star$ consists of the initial seed and its $r$ first
neighbors.
\end{lemma}

\begin{proof}
At this parameter the $x_i$ commute. Each natural generator is
$y$ times a Laurent polynomial in them of total $x$-degree
$\delta_i$ modulo $N$. For $a_i$ this degree is $m-i$.
The two contributions to $b_j$ have degrees $-j$ and $N-j$,
so they have the same residue. Moving $y$ through these expressions gives
\begin{equation}\label{part6:cen:source-commutation}
 c_i^{(\eta)}c_j^{(\eta)}
 =\eta^{2(\delta_i-\delta_j)}c_j^{(\eta)}c_i^{(\eta)}.
\end{equation}
The products $u_i\star u_j$ satisfy the same relations.
Ordered monomials form bases on both sides, so the generator map is an
isomorphism.

This isomorphism extends to localizations at homogeneous elements.
In classical Volterra coordinates the grading is
$\deg y=(1,0)$ and $\deg x_i=(0,1)$, and the extension is
\begin{equation}\label{part6:cen:twist-volterra}
 T_\eta(y)=y,\qquad T_\eta(x_i)=\eta^{-1}x_i.
\end{equation}
For example, $y\star x^a=\eta^{-\sum a_i}yx^a$, while the image of
$x^a$ is $\eta^{-\sum a_i}x^a$. Thus $T_\eta(yx^a)=yx^a$,
which verifies the unscaled natural-generator normalization above.
The form \eqref{part6:cen:volterra-form}, reduced modulo the order of $\eta$,
is precisely $wa'-aw'$. Thus an ordinary classical Volterra monomial
with exponent $a$ maps to $\mathsf M_\eta(a)$.
The seed lattice is identified with the Volterra lattice by
$e_i\mapsto\gamma_i$, as in \eqref{part6:qt:gamma-even}--\eqref{part6:qt:gamma-odd}.
Hence $T_\eta(f^e)=M_\eta(e)$ for every initial Laurent monomial $f^e$;
in particular $f_i$ maps to $X_{i,\eta}$.
Each exchange is homogeneous for \eqref{part6:cen:bigrading}; applying
$T_\eta$ to its two based monomial summands gives the two summands of
the quantum exchange. Induction along a mutation word proves the
assertion for every cluster variable.

The homogeneous degrees of the initial minors are
\[
 \deg f_{2k}=(2k,k(k-m-1)),\qquad
 \deg f_{2k+1}=(2k+1,k(k-m)),
\]
where the second component is read modulo $N$. Substitution in the
initial exchanges verifies homogeneity, which is preserved by the
usual mutation rule for these degrees.
The determinant $h$ has degree $(N,0)$.
Its classical Volterra expression is $y^Nx^w$, with
$\sum_iw_i=0$. The quantum expression is
$\eta^{N\kappa}y^Nx^w$, where
$\kappa=m(m+1)N/6$, by \eqref{part6:qt:H-monomial}.
Thus \eqref{part6:cen:twist-volterra} gives
$T_\eta(h)=H_\eta$ with the specified determinant sign.

Let $s_t$ be the product of the classical mutable variables in the
seed $t\in\mathcal T_\star$. The chart equalities of
Proposition~\ref{part6:cl:charts} are
$S[s_t^{-1}]=\mathcal L_{t,1}$. All $s_t$ are homogeneous.
The finitely many rings $\mathcal L_{t,1}$ lie in the common graded
localization $S[(\prod_{t\in\mathcal T_\star}s_t)^{-1}]$.
Twisting changes its multiplication and leaves its vector space and
the underlying vector spaces of these subrings unchanged. It therefore
preserves their intersection. Apply Theorem~\ref{part6:cl:upper} to obtain
\eqref{part6:cen:source-upper}.
\end{proof}

\subsection{Spectral norms of the continuants}

Retain $P,V,T,Z$ from the Volterra construction, so that
\[
 A(t)=yP(t),\qquad B(t)=y\bigl(V(t)+tTP(t)\bigr),\qquad T=P(0).
\]
Write $P(t)=\sum_{i=0}^mP_it^i$ and
$V(t)=\sum_{j=0}^mV_jt^j$, with $P_m=V_0=1$.
Their coefficients commute within each polynomial, and the mixed
relation \eqref{part6:qt:PV} is
\begin{equation}\label{part6:cen:PV-relation}
 (t-su)P(t)V(u)
 =(t-u)V(u)P(t)+(1-s)uP(u)V(t).
\end{equation}
Define
\begin{equation}\label{part6:cen:norm-definition}
 \mathcal N_P(t)=\prod_{k=0}^{d-1}P(s^kt),\qquad
 \mathcal N_V(t)=\prod_{k=0}^{d-1}V(s^kt).
\end{equation}

\begin{lemma}\label{part6:cen:norm}
The coefficients of both norms commute with every $x_i$. Moreover,
\begin{align}
 \mathcal N_P(t)
 &=\sum_{J\subseteq[1,r]\ \mathrm{independent}}
       t^{d(m-|J|)}x_J^d,\label{part6:cen:P-norm}\\
 \mathcal N_V(t)
 &=Z^{-d}\sum_{J\subseteq[2,r]\ \mathrm{independent}}
       t^{d(m-|J|)}x_J^d.\label{part6:cen:V-norm}
\end{align}
\end{lemma}

\begin{proof}
The case $d=1$ follows from commutativity of the $x_i$.
Suppose $d>1$.
The coefficients $P_0,\ldots,P_{m-1}$ are algebraically independent:
their distinct odd-prefix leading exponents are linearly independent.
Set $F_P=\mathbb C(P_0,\ldots,P_{m-1})$, a commutative subfield of
the Volterra division algebra. Consider the finite-dimensional left
$F_P$-space
\[
 W_P=\operatorname{span}_{F_P}\{1,V_1,\ldots,V_m\}.
\]
Right multiplication by every $P_i$ preserves $W_P$.
Indeed coefficient comparison in \eqref{part6:cen:PV-relation} gives
\begin{equation}\label{part6:cen:right-P}
 V_jP_i=P_iV_j-sP_{i+1}V_{j-1}+V_{j-1}P_{i+1}
                  -(1-s)P_{j-1}V_{i+1}.
\end{equation}
Coefficients outside the stated ranges are zero.
The sole remaining reversed product has its $V$-index reduced by one.
Repeated use of \eqref{part6:cen:right-P} ends at $V_0=1$ or $P_m=1$,
proving the assertion. These right-multiplication operators are
$F_P$-linear by associativity.

Extend scalars in $W_P$ to a splitting field of the generic monic
polynomial $P$. Its roots $z_1,\ldots,z_m$ are distinct and nonzero.
This extension is an extension of the left vector space and of its
linear operators. For right multiplication by $P(t)$,
\eqref{part6:cen:PV-relation} reads
\[
 V(u)P(t)=\frac{t-su}{t-u}P(t)V(u)
            -\frac{(1-s)u}{t-u}P(u)V(t).
\]
Evaluation at $u=z_i$, with scalar coefficients acting on the left,
shows that the vector $V(z_i)$ has eigenvalue
\[
 P(t)\frac{t-sz_i}{t-z_i}.
\]
The vectors $1,V(z_1),\ldots,V(z_m)$ span the extended space:
their coefficient matrix in $1,V_1,\ldots,V_m$ has determinant
$\bigl(\prod_i z_i\bigr)\prod_{i<j}(z_j-z_i)$ up to sign.
For right multiplication by $\mathcal N_P(t)$, the extra factors satisfy
\[
 \prod_{k=0}^{d-1}\frac{s^kt-sz_i}{s^kt-z_i}=1.
\]
Thus that operator is scalar left multiplication by
$\mathcal N_P(t)$ on a spanning set, and hence on $W_P$.
Descending the scalar extension gives
$[\mathcal N_P(t),V_j]=0$ for every $j$.
The norm already commutes with every $P_i$.

For the other norm, multiply \eqref{part6:cen:PV-relation} by $u-st$
and substitute its instance with $t,u$ interchanged. Collecting terms gives
\[
\begin{aligned}
 -s(t-u)^2P(t)V(u)
 ={}&-s(t-u)(t-s^{-1}u)V(u)P(t)\\
    &-(1-s)u(t-u)V(t)P(u).
\end{aligned}
\]
Cancelling the nonzero central polynomial $-s(t-u)$ gives
\begin{equation}\label{part6:cen:dual-PV}
 (t-u)P(t)V(u)
 =(t-s^{-1}u)V(u)P(t)+(s^{-1}-1)uV(t)P(u).
\end{equation}
The inverse-even-suffix leading exponents prove algebraic independence
of $V_1,\ldots,V_m$. Over
$F_V=\mathbb C(V_1,\ldots,V_m)$, right multiplication by each $V_j$
preserves the left vector space
\[
 W_V=\operatorname{span}_{F_V}\{1,P_0,\ldots,P_{m-1}\}.
\]
The coefficient recursion is
\begin{equation}\label{part6:cen:right-V}
 P_iV_j=V_jP_i+P_{i+1}V_{j-1}-s^{-1}V_{j-1}P_{i+1}
                     +(s^{-1}-1)V_{i+1}P_{j-1}.
\end{equation}
Its reversed product again has smaller $V$-index, so the recursion
terminates. In a splitting field for $V$, its roots $w_1,\ldots,w_m$
are distinct and nonzero, because $V_0=1$ and its other coefficients
are independent. Evaluating \eqref{part6:cen:dual-PV} at $t=w_i$ shows that
$P(w_i)$ is an eigenvector for right multiplication by $V(u)$, with
eigenvalue
\[
 V(u)\frac{w_i-s^{-1}u}{w_i-u}.
\]
The vectors
\[
 1,P(w_1),\ldots,P(w_m)
\]
span by the Vandermonde determinant on the powers
$1,w_i,\ldots,w_i^{m-1}$.
The product of the extra eigenvalue factors over
$u,su,\ldots,s^{d-1}u$ is $1$. It follows that
$\mathcal N_V(u)$ commutes with all $P_i$, and also with all $V_j$.

The coefficients of $P,V$ generate the division algebra of the
$r$-variable $x$-torus, where $r=2m$. To see this directly, $V_m=Z^{-1}$, so
$Q=V_m^{-1}V$. Set
\[
 E_{[1,r]}(z)=z^mP(z^{-1}),\qquad
 E_{[2,r]}(z)=z^mQ(z^{-1}).
\]
With $E_{[j,r]}=1$ for $j>r$, the tail recurrence gives
\[
 E_{[i,r]}(z)-E_{[i+1,r]}(z)=zx_iE_{[i+2,r]}(z),
\]
and hence
\[
\begin{aligned}
 x_i&=[z]\bigl(E_{[i,r]}(z)-E_{[i+1,r]}(z)\bigr),\\
 E_{[i+2,r]}(z)&=x_i^{-1}z^{-1}
                  \bigl(E_{[i,r]}(z)-E_{[i+1,r]}(z)\bigr).
\end{aligned}
\]
Each $E_{[i,r]}$ has constant term $1$. These equations successively recover
all $x_i$. Both norms therefore commute with every $x_i$.

The alternating nearest-neighbor matrix on the even path is unimodular:
its Pfaffian is the product of the edges in its unique perfect matching,
and equals $1$. Since $s$ has order $d$, a Laurent monomial commuting
with every $x_i$ has every exponent divisible by $d$.
Every exponent in the expansion of $\mathcal N_P$ lies between $0$
and $d$. A surviving exponent is consequently $0$ or $d$ in each
coordinate. Two adjacent coordinates cannot both equal $d$.
For a given independent set $J$, the resulting exponent can arise
only by selecting $J$ in each of the $d$ factors. Its coefficient is
\[
 s^{(m-|J|)d(d-1)/2}=1,
\]
because $d$ is odd. This proves \eqref{part6:cen:P-norm}.
The polynomial $Q$ uses only $x_2,\ldots,x_r$, all of which commute
with $Z$. Hence $\mathcal N_V=Z^{-d}\prod_kQ(s^kt)$.
Also $Z^d$ commutes with the entire $x$-torus. Applying the same
support argument to this last product proves \eqref{part6:cen:V-norm}.
\end{proof}

\subsection{Polynomial fusion in the natural generators}

Put
\begin{equation}\label{part6:cen:A-fusion}
 \sigma=q^{md(d-1)/2},\qquad
 \mathcal A_d(t)=\sigma^{-1}
 A((qs)^{d-1}t)\cdots A(qst)A(t).
\end{equation}
The order displayed in each product below is part of its definition.
The relation $P(t)y=q^myP(q^{-1}t)$ gives
\begin{equation}\label{part6:cen:A-fusion-value}
 \mathcal A_d(t)=y^d\mathcal N_P(t),\qquad
 a_0^d=\sigma y^dT^d.
\end{equation}
Indeed, the factor with argument $(qs)^kt$ passes through $k$ later
copies of $y$, leaving argument $s^kt$ and scalar $q^{mk}$.

\begin{lemma}\label{part6:cen:divisibility}
If $E\in yD_\zeta$ and $b_1E=\lambda Eb_1$ for a nonzero scalar
$\lambda$, then $E\in y^dD_\zeta$.
\end{lemma}

\begin{proof}
For $d=1$ the assertion is immediate. For $d>1$, the coefficient
relations give
\[
 b_1y=q^{-1}yb_1+\gamma a_0^2,\qquad
 \gamma=q^{-m-1}(s-1),\qquad
 a_0^2y=q^{N-1}ya_0^2.
\]
Induction on $k$ yields
\begin{equation}\label{part6:cen:b1-powers}
 b_1y^k=q^{-k}y^kb_1+\gamma_k y^{k-1}a_0^2,
 \qquad
 \gamma_k=\gamma q^{(N-1)(k-1)}
                   \sum_{j=0}^{k-1}s^{-j}.
\end{equation}
For the induction, multiplying on the right by $y$ replaces
$\gamma_k$ by $q^{-k}\gamma+q^{N-1}\gamma_k$, which is exactly
the displayed value for $k+1$. Since $s$ has order $d$,
$\gamma_k\ne0$ for $1\leq k<d$.

The right ideal $yD_\zeta$ is the PBW span of the monomials with
positive $a_m$-exponent. Moving a leftmost $y=a_m$ across the earlier
$a_i$ uses scalar commutation. Left multiplication by $a_0^2$
preserves this exponent and is injective on the PBW span with
zero $a_m$-exponent.
Suppose $E=y^kE_k$, where $1\leq k<d$.
Use \eqref{part6:cen:b1-powers} in $b_1E=\lambda Eb_1$ and cancel the
regular left factor $y^{k-1}$. The result is
\[
 \gamma_k a_0^2E_k
   =y\bigl(\lambda E_kb_1-q^{-k}b_1E_k\bigr)\in yD_\zeta.
\]
The PBW observation forces $E_k\in yD_\zeta$.
Repeating this argument increases $k$ to $d$.
\end{proof}

Define
\begin{align}
 C(t)&=yB(t)-q^{-m}ta_0A(t)=y^2V(t),\label{part6:cen:C-definition}\\
 \mathcal F_d(t)&=C((q^2s)^{d-1}t)\cdots C(q^2st)C(t),\nonumber\\
 \tau&=(\sigma q^{md^2})^{-1},\nonumber\\
 \mathcal G_d(t)&=\mathcal F_d(t)+\tau t^da_0^d\mathcal A_d(t).
 \label{part6:cen:G-definition}
\end{align}

\begin{proposition}\label{part6:cen:fusion}
There is a unique polynomial $\mathcal B_d(t)\in D_\zeta[t]$ such that
$y^d\mathcal B_d(t)=\mathcal G_d(t)$. In the Volterra torus,
\begin{equation}\label{part6:cen:B-fusion-value}
 \mathcal B_d(t)=
 y^d\bigl(\mathcal N_V(t)+t^dT^d\mathcal N_P(t)\bigr).
\end{equation}
Both $\mathcal A_d$ and $\mathcal B_d$ involve only powers $t^{dj}$,
and their coefficients have natural degree $d$.
\end{proposition}

\begin{proof}
The identity $V(t)y^2=y^2V(q^{-2}t)$ gives
\[
 \mathcal F_d(t)=y^{2d}\mathcal N_V(t).
\]
Also $T^dy^d=q^{md^2}y^dT^d$.
Using \eqref{part6:cen:A-fusion-value} in the correction term gives
\begin{equation}\label{part6:cen:G-value}
 \mathcal G_d(t)=
 y^{2d}\bigl(\mathcal N_V(t)+t^dT^d\mathcal N_P(t)\bigr).
\end{equation}

We prove left divisibility in the polynomial algebra.
Expand $\mathcal F_d$ using \eqref{part6:cen:C-definition}.
In a term containing a factor $yB$, take the first such factor from
the left. Its preceding factors are products of $a$-generators.
Moving this $y$ to the left across them uses scalar commutation,
so the term belongs to the right ideal $yD_\zeta[t]$.
The term selecting only the other summand equals
\[
 (-1)^dq^{-md}(q^2s)^{d(d-1)/2}t^d
 \prod_{k=d-1}^{0}\bigl(a_0A((q^2s)^kt)\bigr).
\]
The identity $A(u)a_0=a_0A(q^{-1}u)$ moves all copies of $a_0$
to the left. The $A$-factor indexed by $k$ then has argument
$(qs)^kt$. Since $d$ is odd and $s^{d(d-1)/2}=1$, this term is
\begin{equation}\label{part6:cen:pure-a-term}
 -q^{-md+d(d-1)}\sigma t^da_0^d\mathcal A_d(t).
\end{equation}
The ratio of its positive scalar to $\tau$ is
\[
 q^{-md+d(d-1)}\sigma^2q^{md^2}
       =q^{Nd(d-1)}=1.
\]
It therefore cancels the correction in
\eqref{part6:cen:G-definition}, and
$\mathcal G_d(t)\in yD_\zeta[t]$.

Let $W_j$ be the coefficient of $t^{dj}$ in the parenthesis in
\eqref{part6:cen:G-value}. By Lemma~\ref{part6:cen:norm}, $W_j$ is a Laurent
polynomial in $x_1^d,\ldots,x_r^d$, so it commutes with every $x_i$.
Its total $x$-degree is $-dj$ modulo $\ell$:
the $\mathcal N_V$ contribution has this degree, whereas the
$T^d\mathcal N_P$ contribution has degree $d(N-j)$.
These differ by $Nd$, a multiple of $\ell$.
Write $b_1=yF_1(x)$. The terms of $F_1$ have degrees $-1$ and $N-1$.
Since $q^{2dN}=1$, moving $F_1$ through $y^{2d}$ multiplies both
parts by $q^{-2d}$. Moving $W_j$ through one $y$ multiplies it by
$q^{-dj}$. Thus
\[
 b_1(y^{2d}W_j)=q^{d(j-2)}(y^{2d}W_j)b_1.
\]
Apply Lemma~\ref{part6:cen:divisibility} to each coefficient of
$\mathcal G_d$. It lies in $y^dD_\zeta[t]$.
The domain property gives a unique quotient, and cancellation in the
Volterra torus gives \eqref{part6:cen:B-fusion-value}.
The norm formulas give its powers of $t$. Ordinary degree in the
natural generators is $2d$ in $\mathcal G_d$ and $d$ in $y^d$;
the PBW grading therefore gives degree $d$ for every quotient
coefficient. The same degree assertion for $\mathcal A_d$ follows
from its definition.
\end{proof}

\subsection{The partial Frobenius homomorphism}

\begin{theorem}\label{part6:cen:frobenius}
There is an injective algebra homomorphism
$\Phi_d:D_\eta\longrightarrow D_\zeta$ given by
\begin{align}
 \Phi_d(a_i^{(\eta)})
    &=\rho^{m-i}[t^{di}]\mathcal A_d(t),\label{part6:cen:Fr-a}\\
 \Phi_d(b_j^{(\eta)})
    &=\rho^{-j}[t^{dj}]\mathcal B_d(t).\label{part6:cen:Fr-b}
\end{align}
For every seed $t$ and mutable index $i$,
\begin{equation}\label{part6:cen:Fr-clusters}
 \Phi_d(X_{i,t,\eta})=X_{i,t,\zeta}^{d},\qquad
 \Phi_d(H_\eta)=H^d.
\end{equation}
\end{theorem}

\begin{proof}
On the initial based tori define
\begin{equation}\label{part6:cen:torus-Fr}
 M_\eta(e)\longmapsto M_\zeta(de).
\end{equation}
This map is multiplicative because
$\eta^{\Lambda(e,f)}=\zeta^{d^2\Lambda(e,f)}$, and it is injective
by linear independence of distinct based monomials.
The Volterra normalization $x_i=v\mathsf M(E_i)$ gives
\begin{equation}\label{part6:cen:Fr-volterra}
 y_\eta\longmapsto y^d,\qquad
 x_{i,\eta}\longmapsto
       \eta\zeta^{-d}x_i^d=\rho x_i^d.
\end{equation}
The coefficient $P_i$ has degree $m-i$ in the $x$-variables.
For the two parts of the coefficient of $t^j$ in
$V+tTP$, those degrees are $-j$ and $N-j$.
Since $\rho^N=1$, Lemma~\ref{part6:cen:norm} and
\eqref{part6:cen:A-fusion-value}, \eqref{part6:cen:B-fusion-value} show that
the restriction of \eqref{part6:cen:torus-Fr} is exactly
\eqref{part6:cen:Fr-a}--\eqref{part6:cen:Fr-b}.
Proposition~\ref{part6:cen:fusion} puts all these images in $D_\zeta$,
so the restriction is the required homomorphism.

The two terms $U,V$ in a target quantum mutation satisfy
$UV=sV U$ or $UV=s^{-1}VU$. Their commutation parameter has exact
order $d$. For $0<k<d$, the Gaussian binomial coefficient has numerator
containing $1-s^d$ and denominator
$\prod_{j=1}^{k}(1-s^j)$ times nonzero factors, so it vanishes.
Consequently
\[
 (U+V)^d=U^d+V^d.
\]
Each summand is based, and $M(e)^d=M(de)$ since
$\Lambda(e,e)=0$. Applying \eqref{part6:cen:torus-Fr} to a source exchange
therefore gives the $d$th power of the target exchange.
Compatibility preserves the diagonal $N$ after every mutation,
so the same calculation applies inductively to every mutation word.
It proves \eqref{part6:cen:Fr-clusters}; the frozen equality already follows
from \eqref{part6:cen:torus-Fr}. For $d=1$, the map and the displayed
identities are identities.
\end{proof}

\subsection{Finite free modules and the full center}

Set
\begin{equation}\label{part6:cen:G-and-R0}
 G_i=\Phi_d(c_i^{(\eta)}),\qquad
 \mathcal K=\Phi_d(D_\eta),\qquad
 R_0=\mathbb C[G_1^g,\ldots,G_N^g].
\end{equation}
The following scalar normality holds in the full natural algebra:
\begin{equation}\label{part6:cen:normality}
 c_iG_j=q^{d(\delta_i-\delta_j)}G_jc_i.
\end{equation}
To verify it, write $c_i=yF_i(x)$ and
$G_j$ as a scalar multiple of $y^dF'_j(x^d)$ using
\eqref{part6:cen:Fr-volterra}. The $x$-degrees of $F_i$ are congruent to
$\delta_i$ modulo $N$, and those of $F'_j(x^d)$ are congruent to
$d\delta_j$ modulo $\ell$. The latter polynomial commutes with each
$x_i$. Moving its factors through $y$, and moving $F_i$ through $y^d$,
gives the ratio $q^{d\delta_i-d\delta_j}$. Equation
$q^{dN}=1$ makes the ratio independent of the chosen terms.

\begin{proposition}\label{part6:cen:free}
The algebra $D_\zeta$ is free as a left and as a right
$\mathcal K$-module on
\[
 \{c_1^{\alpha_1}\cdots c_N^{\alpha_N}:0\leq\alpha_i<d\}.
\]
The algebra $R_0$ is a central polynomial ring, and $D_\zeta$ is free
over $R_0$ on
\begin{equation}\label{part6:cen:R0-basis}
 \{c_1^{\alpha_1}\cdots c_N^{\alpha_N}:0\leq\alpha_i<\ell\}.
\end{equation}
In particular its $R_0$-rank is $\ell^N$.
\end{proposition}

\begin{proof}
The leading exponent of $G_i$ is $d\nu_i$, and its leading coefficient
is nonzero. This follows either from \eqref{part6:cen:Fr-volterra} or from
the norm formulas, since the leading independent set in a natural
coefficient is unique. Thus $G_i$ has degree $d$, and its leading
PBW term is a nonzero scalar multiple of $c_i^d$.
For a PBW exponent $\alpha$, write uniquely
$\alpha=d\beta+\gamma$, with $0\leq\gamma_i<d$.
An appropriate scalar multiple of
$G_1^{\beta_1}\cdots G_N^{\beta_N}c_1^{\gamma_1}\cdots c_N^{\gamma_N}$
has the same leading term as $c^\alpha$.
Subtract it. Every remaining PBW term has the same ordinary degree
and smaller leading order. There are finitely many PBW monomials
in that degree, so repeated subtraction terminates and proves spanning.
For independence, expand coefficients in the PBW basis of
$\mathcal K\cong D_\eta$. The leading exponents
$d\beta+\gamma$ are all distinct, so a nonzero finite linear
combination has a nonzero leading term.
Equation~\eqref{part6:cen:normality} moves these coefficients to either
side and proves both module assertions.

Since $q^d$ has order $g$, \eqref{part6:cen:normality} makes $G_i^g$ central.
These elements have degree $\ell$ and leading exponents $\ell\nu_i$.
Distinct monomials in them have distinct leading exponents, so they
are algebraically independent. The preceding argument with $\ell$
in place of $d$ proves the basis \eqref{part6:cen:R0-basis}.
\end{proof}

Let $\mathsf G=\mu_g\times\mu_g$ act on $S$ by
\begin{equation}\label{part6:cen:group-action}
 (\alpha,\beta)\cdot u_i=\alpha\beta^{\delta_i}u_i.
\end{equation}
An ordinary monomial $u^\gamma$ is invariant exactly when
\begin{equation}\label{part6:cen:invariant-congruences}
 \sum_i\gamma_i\equiv0\pmod g,\qquad
 \sum_i\delta_i\gamma_i\equiv0\pmod g.
\end{equation}
Since $h$ has degree $(N,0)$, it belongs to $S^{\mathsf G}$.
On invariant homogeneous elements the scalar in
\eqref{part6:cen:cocycle} is $1$, by $\eta^g=1$.
Consequently
\begin{equation}\label{part6:cen:iota}
 \iota=\Phi_d\circ T_\eta\big|_{S^{\mathsf G}}:
 S^{\mathsf G}\longrightarrow D_\zeta
\end{equation}
is an ordinary algebra embedding.

\begin{theorem}\label{part6:cen:center}
There is an isomorphism, with $f\in S^{\mathsf G}$,
\begin{equation}\label{part6:cen:center-presentation}
 Z(D_\zeta)\cong S^{\mathsf G}[z]/(z^d-h),
 \qquad f\longmapsto\iota(f),\quad z\longmapsto H.
\end{equation}
As a module over $\iota(S^{\mathsf G})$, the center is free on
$1,H,\ldots,H^{d-1}$. As a module over $R_0$, it has the basis
\begin{equation}\label{part6:cen:center-basis}
 \left\{\iota(u^\gamma)H^j:
 \begin{array}{l}
 0\leq\gamma_i<g,\quad 0\leq j<d,\\
 \sum_i\gamma_i\equiv\sum_i\delta_i\gamma_i\equiv0\pmod g
 \end{array}\right\}.
\end{equation}
Its $R_0$-rank is $dg^{N-2}$, and
\begin{equation}\label{part6:cen:PI-degree}
 \operatorname{PIdeg}D_\zeta=\ell d^{m-1}.
\end{equation}
\end{theorem}

\begin{proof}
For a monomial $u^\gamma$, equation~\eqref{part6:cen:normality} gives
\begin{equation}\label{part6:cen:monomial-normality}
 c_i\Phi_d(T_\eta(u^\gamma))
 =q^{d(\delta_i\sum_j\gamma_j-\sum_j\delta_j\gamma_j)}
     \Phi_d(T_\eta(u^\gamma))c_i.
\end{equation}
Thus $\iota(S^{\mathsf G})$ is central.
The element $H$ is central as well, and
Lemma~\ref{part6:cen:source-twist} and Theorem~\ref{part6:cen:frobenius} give
\begin{equation}\label{part6:cen:H-power}
 H^d=\Phi_d(H_\eta)=\iota(h).
\end{equation}

We prove that these elements exhaust the center.
Each homogeneous component of a central element is central, because
the defining relations and the generators are homogeneous.
Let $F$ be a nonzero homogeneous central element, and let
$\alpha\in\mathbb N^N$ be its leading PBW exponent.
The division algebra generated by $D_\zeta$ is the Volterra division
algebra. Hence $F$ commutes with every Volterra generator.
Distinct Laurent monomials are linearly independent, so every
exponent in its Volterra support, in particular
$\sum_i\alpha_i\nu_i$, is in the commutator radical.

Lemma~\ref{part6:cen:smith} shows that reduction modulo $d$ of this radical
is contained in the line generated by $\mathbf h$.
Together with \eqref{part6:cen:h-leading}, this gives the unique expression
\begin{equation}\label{part6:cen:leading-decomposition}
 \alpha=d\gamma+j(1,\ldots,1),\qquad
 0\leq j<d,\qquad \gamma\in\mathbb N^N.
\end{equation}
Nonnegativity follows coordinatewise: each $\alpha_i$ has residue
$j$ and is nonnegative.
Subtracting $j\mathbf h$ leaves a radical exponent, so the leading
monomial of $\Phi_d(T_\eta(u^\gamma))$ has trivial commutator with
each leading natural generator.
The scalar in \eqref{part6:cen:monomial-normality} must therefore be $1$.
Since $q^d$ has order $g$, this says
\[
 \delta_i\sum_j\gamma_j-\sum_j\delta_j\gamma_j\equiv0\pmod g
 \quad\text{for every }i.
\]
The weights include $0$ and $1$. Subtracting their two equations
gives $\sum_j\gamma_j\equiv0$, and the equation for weight $0$
then gives $\sum_j\delta_j\gamma_j\equiv0$.
Thus $u^\gamma$ is invariant.

A nonzero scalar multiple of $\iota(u^\gamma)H^j$ has the same
leading term as $F$. Its degree is
$d\sum_i\gamma_i+jN=\sum_i\alpha_i$.
Subtract and repeat within this finite-degree PBW space. The process
terminates, proving
\begin{equation}\label{part6:cen:center-direct-sum}
 Z(D_\zeta)=\bigoplus_{j=0}^{d-1}\iota(S^{\mathsf G})H^j.
\end{equation}
Directness follows because the exponents
$d\gamma+j(1,\ldots,1)$ are distinct for distinct pairs
$(\gamma,j)$ in this range.
Equation~\eqref{part6:cen:H-power} and this direct sum give precisely
\eqref{part6:cen:center-presentation}, including the absence of further
relations.

Every invariant exponent decomposes uniquely as $g\beta+\gamma$,
where $0\leq\gamma_i<g$ and $\gamma$ still satisfies
\eqref{part6:cen:invariant-congruences}.
Therefore $S^{\mathsf G}$ is free over
$\mathbb C[u_1^g,\ldots,u_N^g]$ on the corresponding $u^\gamma$.
The homomorphism
\[
 (\mathbb Z/g\mathbb Z)^N\longrightarrow
 (\mathbb Z/g\mathbb Z)^2,\qquad
 \gamma\longmapsto
 \left(\sum_i\gamma_i,\sum_i\delta_i\gamma_i\right)
\]
is split surjective, since the two columns of weights $0,1$ have
determinant $1$. Its kernel has cardinality $g^{N-2}$.
Also $\iota(u_i^g)=G_i^g$, because repeated multiplication of one
homogeneous generator has cocycle factor $1$.
This proves \eqref{part6:cen:center-basis} and its rank.

Tensor $D_\zeta$ and its center with $\operatorname{Frac}R_0$.
They become finite-dimensional domains over a field, and hence
division algebras. Their dimensions over that field are $\ell^N$
and $dg^{N-2}$. The latter field is $\operatorname{Frac}Z(D_\zeta)$,
so
\[
 [\operatorname{Frac}D_\zeta:\operatorname{Frac}Z(D_\zeta)]
 =\frac{\ell^N}{dg^{N-2}}
 =\ell^2d^{N-3}.
\]
This is the square of the PI degree, giving \eqref{part6:cen:PI-degree}.
It agrees with the independent lattice index in
Lemma~\ref{part6:cen:smith}.
\end{proof}

\subsection{Specialized upper algebras and central charts}

For a seed $t$, let $s_t\in S$ be the product of its classical mutable
variables, and put
\begin{equation}\label{part6:cen:chart-denominator}
 \Delta_t=\Phi_d(T_\eta(s_t))^g.
\end{equation}
The element $s_t$ is homogeneous for \eqref{part6:cen:bigrading}.
Equation~\eqref{part6:cen:monomial-normality}, applied to all its terms,
shows that $\Phi_d(T_\eta(s_t))$ is normal with scalar commutators, and that
$\Delta_t$ is central. Moreover,
\begin{equation}\label{part6:cen:Delta-iota}
 \Delta_t=\iota(s_t^g).
\end{equation}
Indeed $s_t^g$ is $\mathsf G$-invariant, and a homogeneous element
has zero cocycle exponent with itself.

\begin{theorem}\label{part6:cen:root-upper}
For every seed $t$,
\begin{equation}\label{part6:cen:central-localization}
 D_\zeta[\Delta_t^{-1}]=\mathcal L_{t,\zeta}.
\end{equation}
Furthermore,
\begin{equation}\label{part6:cen:root-upper-equality}
 D_\zeta=
 \bigcap_{t\in\mathcal T_\star}\mathcal L_{t,\zeta}
 =\bigcap_{t}\mathcal L_{t,\zeta}.
\end{equation}
\end{theorem}

\begin{proof}
Theorem~\ref{part6:qt:integral-upper} places every natural coefficient in
$\mathcal L_{t,\zeta}$, and every specialized cluster variable in
$D_\zeta$. By \eqref{part6:cen:Fr-clusters}, $\Phi_d(T_\eta(s_t))$ is a nonzero scalar
multiple of the ordered product of the $d$th powers of the target
mutable variables. These variables pairwise commute up to nonzero
scalars. Inverting that product, equivalently its central power $\Delta_t$,
therefore makes each of them invertible. For example the inverse of
one $d$th power is the ordered product of the other $d$th powers
times the inverse of the entire product, with its scalar commutation
factor; the inverse of
the variable itself is then its $(d-1)$st power times that inverse.
Thus the left side of \eqref{part6:cen:central-localization} contains the
whole mixed chart. The reverse inclusion follows from the Laurent
property and the fact that $\Delta_t$ is a Laurent unit in this chart.

Use the common right $\mathcal K$-basis in
Proposition~\ref{part6:cen:free}. Central localization gives
\begin{equation}\label{part6:cen:localized-module}
 \mathcal L_{t,\zeta}
 =\bigoplus_{0\leq\alpha_i<d}
 c^\alpha\,\mathcal K[\Delta_t^{-1}].
\end{equation}
Under $\Phi_d$, the coefficient algebra here is
\[
 \mathcal K[\Delta_t^{-1}]
 \cong D_\eta[T_\eta(s_t)^{-1}]=\mathcal L_{t,\eta}.
\]
The last equality follows either from the twisted classical chart
identity in Lemma~\ref{part6:cen:source-twist}, or by inverting the source
mutable variables as above.

All direct sums in \eqref{part6:cen:localized-module} have a common ambient
right vector space. Namely, central localization at the nonzero
elements of $R_0$ makes $\mathcal K$ a finite-dimensional domain over
$\operatorname{Frac}R_0$: its source PBW basis over the $g$th powers
has rank $g^N$. It is therefore its own division algebra of fractions.
The same localization makes $D_\zeta$ its division algebra
of fractions. The displayed $\mathcal K$-basis remains a basis after
this localization. Coordinates in it are unique, so finite
intersections in \eqref{part6:cen:localized-module} can be taken
coefficientwise. Lemma~\ref{part6:cen:source-twist} now gives
\[
 \bigcap_{t\in\mathcal T_\star}\mathcal L_{t,\zeta}
 =\bigoplus_{0\leq\alpha_i<d}c^\alpha\mathcal K=D_\zeta.
\]
The all-seed intersection is contained in this finite intersection
and contains $D_\zeta$ by the integral Laurent theorem. This proves
\eqref{part6:cen:root-upper-equality}.
\end{proof}

\begin{proposition}\label{part6:cen:height-one}
The central principal open sets
$D(\Delta_t)\subseteq\operatorname{Spec}Z(D_\zeta)$,
$t\in\mathcal T_\star$, contain every height-one point. On each of
them the localized algebra is a mixed quantum torus. In particular
$D_\zeta$ is Azumaya at every height-one point of its center.
\end{proposition}

\begin{proof}
Set
\[
 Y=\operatorname{Spec}S[z]/(z^d-h),
\]
and let $\mathsf G$ act as in \eqref{part6:cen:group-action}, fixing $z$.
The invariant ring is
$(S[z]/(z^d-h))^{\mathsf G}=S^{\mathsf G}[z]/(z^d-h)$:
every element has a unique expression in the $S$-basis
$1,z,\ldots,z^{d-1}$, and invariance is coefficientwise.
Thus Theorem~\ref{part6:cen:center} identifies the central spectrum with
$Y/\mathsf G$.
The polynomial $z^d-h$ is irreducible over $S$ by Eisenstein at the
prime $h$ when $d>1$, and for $d=1$ the assertion is immediate.
Hence $Y$ is irreducible of dimension $N$.

The complement of the classical initial and neighboring charts is
\[
 W=\bigcap_{t\in\mathcal T_\star}V(s_t)\subseteq\operatorname{Spec}S.
\]
It has codimension at least two by Proposition~\ref{part6:cl:charts}.
The map $Y\to\operatorname{Spec}S$ is finite, so its inverse image
of $W$ has dimension at most $N-2$. The finite quotient
$Y\to Y/\mathsf G$ preserves the dimension of a closed subset.
By \eqref{part6:cen:Delta-iota}, the common zero locus of the $\Delta_t$
is exactly the image of this inverse image: over a complex point
of $Y$, $\Delta_t$ vanishes if and only if $s_t$ vanishes.
It therefore has codimension at least two in the central spectrum.
This proves the covering assertion.

The localized algebra is the mixed quantum torus by
\eqref{part6:cen:central-localization}. Its center is the Laurent group
algebra of the mutable commutator radical with the polynomial
variable $H$ adjoined. Lemma~\ref{part6:az:torus} proves that this mixed
torus is Azumaya over that center, at every value of $H$.
Finally central localization commutes with taking the center:
if $x/\Delta_t^k$ commutes with the generators, their commutators
with $x$ are killed by a power of the nonzero central element
$\Delta_t$, and hence vanish in the domain $D_\zeta$.
Thus its center is precisely $Z(D_\zeta)[\Delta_t^{-1}]$,
which gives the final assertion.
\end{proof}

\section{The Azumaya locus}\label{part6:az:section}

We retain the natural order \eqref{part6:cen:natural-list}.
The filtration below applies to every specialization $v\in\C^\times$.

\begin{proposition}\label{part6:az:filtration}
Put
\begin{align*}
 w(a_{m-k})&=m^2+1-k^2 &&(0\leq k\leq m),\\
 w(b_j)&=m^2+1+j(2m-j+1) &&(1\leq j\leq m).
\end{align*}
The filtration by these weights has associated graded algebra a quantum affine
$N$-space. Consequently $D_v$ is noetherian, Auslander regular and
Cohen--Macaulay, and
\[
 \gldim D_v=\GKdim D_v=N.
\]
\end{proposition}

\begin{proof}
Use the weight $\nu$ from \eqref{part6:qt:leading-weight}.
Equations~\eqref{part6:qt:leading-a}--\eqref{part6:qt:leading-b} give a unique
term of maximal $\nu$-weight in each natural generator, with
coefficient $1$ at every specialization. Their exponent vectors
form an integral basis by the proof of Theorem~\ref{part6:qt:PBW}.

Write $L_i$ for the leading monomial of $c_i$, and choose
$\kappa_{ij}\in\C^\times$ so that $L_jL_i=\kappa_{ij}L_iL_j$.
The torus expansion of $c_jc_i-\kappa_{ij}c_ic_j$ has weight strictly less
than $\nu(c_i)+\nu(c_j)$. Expand it in the PBW basis. Each term has ordinary
degree two. Distinct PBW monomials have distinct leading exponents, so a
term of maximal $\nu$-weight in this expansion cannot cancel. Hence every
term of the expansion has strictly smaller $\nu$-weight. Adding $m^2+1$
to the weight of each generator preserves this strict inequality in
ordinary degree two. All resulting weights are positive. The defining
rewriting relations thus preserve the weight filtration and have leading
relations
\[
 \overline c_j\overline c_i
   =\kappa_{ij}\overline c_i\overline c_j.
\]
The PBW basis proves that these are all the relations in the associated
graded algebra.

This is a positive, locally finite filtration whose associated graded
algebra is an iterated skew polynomial ring over $\C$, with scalar
commutation parameters in $\C^\times$. The filtered regularity theorem
of G\'omez-Torrecillas--Lobillo \cite[Theorem~3]{part6:GL2004} applies: the
coefficient ring is the field $\C$, its automorphisms are trivial, and
each commutation coefficient is a unit. The associated graded
coefficient ring is $\C$ itself, which is finitely presented,
noetherian, Auslander regular and Cohen--Macaulay.
The theorem gives the stated noetherian,
Auslander-regular and Cohen--Macaulay properties.
To obtain the global-dimension bound, give a finitely generated module
a good filtration and lift homogeneous generators of its associated
graded module to a strict filtered free surjection. Repeat for the
kernel, with its induced filtration. Noetherianity of the associated
graded ring makes each such kernel finitely generated. This constructs
a filtered free resolution whose associated graded sequence is exact.
A quantum affine $N$-space has global dimension $N$, by the iterated
skew-polynomial resolution; its $N$th syzygy in this resolution is
therefore graded projective. A finitely generated graded projective
module over this connected graded ring is graded free: lift a
homogeneous basis modulo the positive-degree ideal, split the resulting
graded surjection, and apply graded Nakayama to its kernel.
Lifting that graded basis to the filtered syzygy gives a free basis,
since the associated graded map is an isomorphism. Thus every finitely
generated module has projective dimension at most $N$. The same
argument applies on both sides. Since the algebra is noetherian, its
global dimension is the supremum of the projective dimensions of its
cyclic modules, giving $\gldim D_v\leq N$.
The ordinary PBW grading gives
$\GKdim D_v=N$. The augmentation module $\C$ has Gelfand--Kirillov
dimension zero; the Cohen--Macaulay grade equality gives its grade $N$.
Its projective dimension is at least its grade, so $\gldim D_v\geq N$.
\end{proof}

Fix henceforth a primitive odd $\ell$-th root $\zeta$. Write
$Z=Z(D_\zeta)$ and $p=\ell d^{m-1}$, where $d=\ell/\gcd(\ell,N)$.
An algebra finite over its center is Azumaya at a central point if it
is locally projective there and the natural multiplication map to its
endomorphism algebra is an isomorphism. At a closed point of the
Azumaya locus its fiber is $\operatorname{Mat}_p(\C)$.

\begin{lemma}\label{part6:az:torus}
Every mixed quantum torus in the preceding section is Azumaya over its
full center, including its fiber at $H=0$.
\end{lemma}

\begin{proof}
Let $\Gamma=\Z^r$ be its mutable exponent lattice and let
$K\subseteq\Gamma$ be the radical of the commutator bicharacter at
$\zeta$. The algebra is the twisted group algebra of $\Gamma$, with
the central polynomial variable $H$ adjoined. Its center is the twisted
group algebra of $K$, with $H$ adjoined; after a choice of a basis of $K$
this is a Laurent polynomial algebra tensored with $\C[H]$.
Coset representatives for $\Gamma/K$ give a free basis over the center.
At each closed central point the fiber is a twisted group algebra of
the finite group $\Gamma/K$. Its commutator bicharacter is nondegenerate
by the definition of $K$. In a central linear combination of its group
basis, comparison with every basis element forces the coefficient of
each nontrivial group element to vanish. The fiber center is therefore
$\C$. The twisted version of Maschke's averaging proof applies because
$|\Gamma/K|$ is invertible in $\C$: averaging a linear projection using
conjugation by the invertible group basis yields an equivariant
projection. The fiber is semisimple and central, hence a full matrix
algebra. The multiplication map for the free algebra over its center
is thus an isomorphism on every closed fiber. Its source and target
are free of the same rank, so Nakayama's lemma makes it an isomorphism
at every maximal ideal and hence everywhere. The algebra is Azumaya.
The argument allows every scalar value of $H$.
\end{proof}

\begin{theorem}\label{part6:az:main}
For every odd $\ell\geq1$,
\[
 \Az(D_\zeta)=\Reg\Spec Z(D_\zeta).
\]
Every closed fiber on this locus is $\operatorname{Mat}_{\ell d^{m-1}}(\C)$.
\end{theorem}

\begin{proof}
Proposition~\ref{part6:cen:free} supplies a central polynomial subalgebra
$R_0=\C[G_1^g,\ldots,G_N^g]$ over which $D_\zeta$ is finite free.
Proposition~\ref{part6:cen:height-one} supplies mixed central localizations
covering every height-one point of $\Spec Z$.
Lemma~\ref{part6:az:torus} proves the Azumaya property at
all these points.

Let $\mathfrak n$ be a closed central point and put
$B=Z_{\mathfrak n}$ and $D=(D_\zeta)_{\mathfrak n}$.
Write $\mathfrak n\cap R_0=(G_1^g-\gamma_1,\ldots,G_N^g-\gamma_N)$.
Freeness over $R_0$ makes the sequence
$G_1^g-\gamma_1,\ldots,G_N^g-\gamma_N$ regular on $D_\zeta$.
Localization preserves its injectivity assertions. Its final quotient
after localization is nonzero: otherwise Nakayama's lemma, applied to
the finite nonzero $B$-module $D$, would give $D=0$. Since $Z$ is finite
over $R_0$, this sequence is a system of parameters of the
$N$-dimensional local ring $B$. Thus $D$ is maximal Cohen--Macaulay as a
$B$-module.

Suppose $B$ is regular. Then $D$ has finite projective dimension over
$B$. The Auslander--Buchsbaum formula and $\operatorname{depth}_B D=N$
give $\operatorname{pd}_B D=0$ \cite[Tags~065U, 090V]{part6:Stacks},
so $D$ is free over the local ring $B$.
Its rank is $p^2$, by Theorem~\ref{part6:cen:center}. Consider
\[
 \mu:D\otimes_B D^{\mathrm{op}}\longrightarrow\End_B(D),
 \qquad a\otimes b\longmapsto(c\mapsto acb).
\]
Both sides are free of rank $p^4$. Over $\Frac B$ the algebra is central
simple, so $\det\mu\neq0$. At every height-one prime of $B$, the
height-one Azumaya assertion makes $\mu$ an isomorphism. Hence
$\det\mu$ belongs to no height-one prime. A nonzero nonunit in a
noetherian local domain lies in a height-one prime: a prime minimal
over its principal ideal has height at most one by the principal
ideal theorem, and has positive height because the element is nonzero.
Consequently $\det\mu$ is a unit. This proves that $D$ is Azumaya.

Conversely, suppose $D$ is Azumaya over $B$. It is then finite
projective over $B$. Proposition~\ref{part6:az:filtration} gives finite global
dimension for $D_\zeta$, and central localization preserves the bound.
Take a finite projective $D$-resolution of
$D/\mathfrak nD\simeq\operatorname{Mat}_p(\C)$.
On restriction of scalars, every projective $D$-module in the resolution
is projective over $B$, because $D$ is projective over $B$.
Thus $\C^{p^2}$ has finite projective dimension over $B$.
Its direct summand $\C$ also has finite projective dimension. The
Auslander--Buchsbaum--Serre criterion makes $B$ regular
\cite[Tag~065U]{part6:Stacks}.

The Azumaya and regular loci are open. Since $\Spec Z$ is an affine
variety over $\C$, equality on closed points implies equality of these
open subsets. The asserted matrix size follows from their common
generic rank.
\end{proof}

\subsection{The quotient criterion}

Let $S=\C[u_1,\ldots,u_N]$ be the commuting coefficient copy in the
center theorem, let
\[
 G=\mu_g\times\mu_g,\qquad
 (\alpha,\beta)u_i=\alpha\beta^{\delta_i}u_i,
 \qquad \delta_i=m+1-i,
\]
and put
\[
 Y=\Spec S[z]/(z^d-h),\qquad X=Y/G=\Spec Z(D_\zeta).
\]
The action fixes $z$. For a variety with a finite group action, its free
locus is the set of points having trivial stabilizer.

\begin{proposition}\label{part6:az:quotient}
The variety $Y$ is normal and Cohen--Macaulay, and
\[
 \Reg X=(\Reg Y\cap Y_{\mathrm{free}})/G.
\]
If $d>1$, then
\[
 \Sing Y=\{(u,z):z=0,\ \nabla h(u)=0\}.
\]
If $d=1$, then $Y\simeq\mathbb A^N$.
\end{proposition}

\begin{proof}
For $d=1$, eliminate $z$. Suppose $d>1$. The polynomial $z^d-h$ is
Eisenstein at the prime $h$ in $S$, so $Y$ is integral.
The hypersurface equation has
derivatives $dz^{d-1}$ and $-\partial h/\partial u_i$. This proves the
displayed singular-locus formula. Euler's identity
\[
 \sum_i u_i\frac{\partial h}{\partial u_i}=Nh
\]
shows that $\nabla h=0$ implies $h=0$.
The partial derivatives have no common irreducible factor. Such a
factor would divide $h$ by Euler's identity; irreducibility of $h$
would then make it an associate of $h$, although a nonzero partial
derivative has smaller degree. The critical set in $\mathbb A^N$ has
codimension at least two. The finite map $Y\to\mathbb A^N$ preserves
dimensions of closed subsets, so $\Sing Y$ has codimension at least two
in $Y$. A hypersurface is Cohen--Macaulay and satisfies Serre's
condition $S_2$. Regularity in codimension one gives normality.

We next show that every nonidentity element of $G$ has fixed locus of
codimension at least two in $Y$. If $\beta$ has order $e>1$, the indices
fixed by $(\alpha,\beta)$ satisfy
$\beta^{\delta_i}=\alpha^{-1}$. Either there are no such indices, or
they form one residue class modulo $e$. Since $e\mid g\mid N$, there
are exactly $N/e$ of them. The fixed coefficient subspace has dimension
at most $N/e$, and the equation for $z$ is monic, so the fixed locus in
$Y$ has dimension at most $N/e$. Since $e$ is odd and greater than one,
$N-N/e\geq2$. If $\beta=1$ and $\alpha\neq1$, all coefficients vanish,
and the fixed locus is zero-dimensional. Thus the finite quotient
$Y\to X$ is a finite \'etale $G$-torsor outside the union of these
fixed loci \cite[Tag~07S5]{part6:Stacks}, and is therefore \'etale at every
height-one point.

The quotient of the smooth free locus is smooth by finite \'etale
descent. For the converse, let $x\in X$ be a closed regular point,
$B=\mathcal O_{X,x}$, and let $A$ be the finite semilocal algebra of the
preimage of $\Spec B$ in $Y$. A system of parameters of $B$ is a system
of parameters in each local ring of $A$. These local rings are
Cohen--Macaulay. The parameters are therefore an $A$-regular sequence,
so $A$ is a maximal Cohen--Macaulay $B$-module.
Regularity of $B$ gives $A$ finite projective dimension;
Auslander--Buchsbaum then makes it finite free over $B$.

The trace pairing
\[
 A\times A\longrightarrow B,
 \qquad (a,b)\longmapsto\operatorname{Tr}_{A/B}(ab)
\]
is nondegenerate over $\Frac B$, since the function-field extension is
separable. It is perfect at every height-one prime, by the \'etaleness
already proved. Its determinant is therefore a unit by the same
principal-ideal argument used in Theorem~\ref{part6:az:main}. A finite locally
free algebra with perfect trace pairing is \'etale
\cite[Tag~0BVH]{part6:Stacks}. Thus $A/B$ is \'etale. The points above $x$
are regular. The action is faithful because the weights contain
$0$ and $1$. Thus the quotient has degree
$|G|$, and its geometric fibers are $G$-orbits; \'etaleness forces each
such fiber to have $|G|$ distinct points. Every stabilizer is trivial.
This proves the converse on closed points and hence the assertion.
\end{proof}

For a nonempty support $J=\{i:u_i\neq0\}$, choose $i_0\in J$ and define
\[
 r(J)=\gcd\bigl(g,\{\delta_i-\delta_{i_0}:i\in J\}\bigr).
\]
The value is independent of $i_0$, and the convention for a singleton
is $r(J)=g$.

\begin{corollary}\label{part6:az:criterion}
Let $x\in X$ be represented by $(u,z)\in Y$.
If $\ell=1$, every point is Azumaya.
Suppose $\ell>1$. The image of the origin is not Azumaya.
For nonempty support $J$, if $d>1$, the point $x$ is Azumaya exactly when
\[
 \nabla h(u)\neq0\quad\text{and}\quad r(J)=1.
\]
If $d=1$, a point of nonempty support is Azumaya exactly when $r(J)=1$.
\end{corollary}

\begin{proof}
At a point of nonempty support, the stabilizer equations are
\[
 \alpha=\beta^{-\delta_{i_0}},\qquad
 \beta^{\delta_i-\delta_{i_0}}=1\quad(i\in J),\qquad \beta^g=1.
\]
Their solution group has order $r(J)$. The empty support has stabilizer
$G$. At the origin, $d>1$ gives $z=0$ and $\nabla h=0$, while
$d=1<\ell$ gives the nontrivial stabilizer $G$. Thus its image is
not Azumaya when $\ell>1$.
For $d>1$, a point with nonzero gradient automatically has nonempty
support. Euler's identity also shows that $z\neq0$ implies
$\nabla h\neq0$; hence the smoothness condition in
Proposition~\ref{part6:az:quotient} is precisely $\nabla h\neq0$ on $Y$.
Combine that proposition with Theorem~\ref{part6:az:main}. For $\ell=1$ the
algebra is the polynomial ring $S$.
\end{proof}

\section{The three-generator algebra}\label{part6:ex:section}

For $m=1$, coefficient comparison in the quadratic relations gives
\begin{equation}\label{part6:ex:relations}
 \begin{split}
 a_0a_1&=qa_1a_0,\\
 b_1a_1&=q^{-1}a_1b_1+(q-q^{-2})a_0^2,\\
 b_1a_0&=qa_0b_1-q(q-q^{-2})a_1^2.
 \end{split}
\end{equation}
The degree-two quantum minor and the central cubic are
\begin{equation}\label{part6:ex:cubic-ordered}
 X_2=v^{-1}a_1b_1-v^{-3}a_0^2,
 \qquad
 H=v^{-1}a_0a_1b_1-v^{-3}a_0^3-v^3a_1^3.
\end{equation}
Indeed $X_2=v^{-1}y^2x_2^{-1}$ in the Volterra realization, and
\[
 X_2a_0-v^{-3}a_1^3
   =v^3y^3x_1x_2^{-1}=H.
\]
To put the left side into natural PBW order, use
\[
 a_1b_1a_0=a_0a_1b_1-q(q-q^{-2})a_1^3,
 \qquad
 v^{-1}q(q-q^{-2})+v^{-3}=v^3.
\]
This gives \eqref{part6:ex:cubic-ordered} and its specialization
$h=a_0a_1b_1-a_0^3-a_1^3$.

\subsection{The nodal cubic presentation}

The algebra denoted $B_q(t^2)$ in \cite{part6:CGWZ2025,part6:GY2026} has generators
$u_0,u_1,w$ and relations
\[
 u_0u_1=qu_1u_0,\qquad
 wu_0=qu_0w+u_1^2,\qquad
 wu_1=q^{-1}u_1w+u_0^2.
\]
Suppose $q^3\neq1$. Put $c=q-q^{-2}$ and choose
$\theta\in\C^\times$ with $\theta^3=-q$. The map
\[
 u_0\longmapsto a_0,\qquad
 u_1\longmapsto\theta a_1,\qquad
 w\longmapsto b_1/(\theta c)
\]
is an isomorphism. The first relation is immediate, while the two
commutator differences map to
\[
 \frac{-qc a_1^2}{\theta c}
   =\theta^2a_1^2,
 \qquad
 \frac{b_1a_1-q^{-1}a_1b_1}{c}=a_0^2.
\]
The linear change of generators is invertible. At $q^3=1$ the three
relations \eqref{part6:ex:relations} instead give a quantum affine space.

\subsection{A primitive cube root}

Let $v=\zeta$ have order three. Then $g=3$, $d=1$, and
\[
 a_0a_1=qa_1a_0,\qquad
 a_1b_1=qb_1a_1,\qquad b_1a_0=qa_0b_1.
\]
A PBW monomial $a_0^ia_1^jb_1^k$ is central if and only if
$i\equiv j\equiv k\pmod3$. Set
\[
 x=a_0^3,\qquad y=a_1^3,\qquad z=b_1^3,
 \qquad R=\zeta^{-1}a_0a_1b_1.
\]
Every central exponent is uniquely $3\alpha+j(1,1,1)$, with
$\alpha\in\N^3$ and $0\leq j<3$. Reordering the cube of $R$
gives $R^3=xyz$. The PBW basis therefore gives
\[
 Z(D_\zeta)=\C[x,y,z,R]/(R^3-xyz),\qquad H=R-x-y.
\]
The derivatives of $R^3-xyz$ show that its smooth locus consists of
points where at least two of $x,y,z$ are nonzero. At such a point,
the two corresponding generators are invertible and form a
degree-three quantum torus. The central product $R$ determines the
third generator. The central fiber is consequently
$\operatorname{Mat}_3(\C)$. At a point with at most one of $x,y,z$
nonzero, setting the other two natural generators to zero gives a
one-dimensional representation with that central character. This
also checks the Azumaya criterion directly in this specialization.

\subsection{A primitive ninth root}

Let $v=\zeta$ have order nine. Write $q=\zeta^2$ and
$\omega=q^3=\zeta^6$. Then $\omega$ is a primitive cube root,
$g=d=3$, $\eta=1$ and $\rho=\omega$.
Solving \eqref{part6:ex:cubic-ordered} in the fraction algebra gives
\[
 b_1=L_0+L_1+L_2,
\]
where
\begin{equation}\label{part6:ex:Laurent-terms}
 L_0=\zeta^{-1}a_0^{-1}a_1^{-1}H,
 \qquad L_1=\zeta^2a_0^2a_1^{-1},
 \qquad L_2=\zeta^2a_0^{-1}a_1^2.
\end{equation}
For example, $(a_0a_1)^{-1}=q^{-1}a_0^{-1}a_1^{-1}$ and
$a_1^ja_0^i=q^{-ij}a_0^ia_1^j$ give all three coefficients.
The exponent pairs are $(-1,-1),(2,-1),(-1,2)$; their consecutive
alternating determinants are three. Thus
\[
 L_0L_1=\omega L_1L_0,\qquad
 L_1L_2=\omega L_2L_1,\qquad
 L_2L_0=\omega L_0L_2.
\]
In $(L_0+L_1+L_2)^3$, each group of terms with multiplicities $(2,1,0)$
has coefficient $1+\omega+\omega^2=0$. The six terms of multiplicity
$(1,1,1)$ have sum
\[
 3(1+\omega^{-1})L_0L_1L_2=-3\omega L_0L_1L_2.
\]
The ordered products are
\begin{align*}
 L_0^3&=a_0^{-3}a_1^{-3}H^3,&
 L_1^3&=a_0^6a_1^{-3},\\
 L_2^3&=a_0^{-3}a_1^6,&
 L_0L_1L_2&=\zeta^3H.
\end{align*}
The scalar factors in the first three expressions are respectively
$\zeta^{-9},\zeta^{18},\zeta^{18}$, all equal to one. Since
$\omega\zeta^3=1$, this proves
\[
 b_1^3=a_0^{-3}a_1^{-3}H^3
       +a_0^6a_1^{-3}+a_0^{-3}a_1^6-3H.
\]
The elements $a_0^3,a_1^3$ commute. Multiplying by their product gives
the polynomial identity
\begin{equation}\label{part6:ex:ninth-identity}
 H^3=a_0^3a_1^3(b_1^3+3H)-a_0^9-a_1^9.
\end{equation}
Injectivity into the fraction algebra makes this an identity in
$D_\zeta$.

We next identify its partial Frobenius coordinates with their precise
normalization. For $m=1$ the Volterra expressions are
\[
 a_0=y(x_1+x_2),\quad a_1=y,\quad
 b_1=y\bigl(x_2^{-1}+(x_1+x_2)^2\bigr),\quad
 H=\zeta^3y^3x_1x_2^{-1}.
\]
The source at $\eta=1$ is commutative. Its based torus map sends
$y$ to $y^3$ and each $x_i$ to $\rho x_i^3$, with $\rho=\omega$.
The equality $(x_1+x_2)^3=x_1^3+x_2^3$ and
\[
 \bigl(y(x_1+x_2)\bigr)^3
      =q^3y^3(x_1+x_2)^3
\]
show that the first two natural coefficients map to $a_0^3,a_1^3$.
The third maps to
\[
 \rho^{-1}y^3\bigl(x_2^{-3}+(x_1^3+x_2^3)^2\bigr),
\]
and the classical resultant maps to $H^3$.
Apply this substitution to
$h=a_0a_1b_1-a_0^3-a_1^3$ and compare with
\eqref{part6:ex:ninth-identity}. Cancellation of the nonzero factor
$a_0^3a_1^3$ gives
\begin{equation}\label{part6:ex:ninth-frobenius}
 \Phi_3(a_0)=a_0^3,\qquad
 \Phi_3(a_1)=a_1^3,\qquad
 \Phi_3(b_1)=b_1^3+3H.
\end{equation}
Here the arguments of $\Phi_3$ are generators in its commutative source.

Put $G_b=b_1^3+3H$. The Laurent expressions above give
\[
 a_0G_b=q^6G_ba_0,\qquad a_1G_b=q^3G_ba_1.
\]
The invariant ring in Theorem~\ref{part6:cen:center} is generated by the
cubes of the three commuting coordinates $a_0^3,a_1^3,G_b$ and their
product. Using \eqref{part6:ex:ninth-identity}, the center becomes
\begin{equation}\label{part6:ex:ninth-center}
 Z(D_\zeta)\simeq
 \C[x,y,z,H]\big/\bigl((H^3+x+y)^3-xyz\bigr),
\end{equation}
with $x\mapsto a_0^9$, $y\mapsto a_1^9$ and $z\mapsto G_b^3$.
The PI degree is nine.

In this algebra $b_1^9$ is noncentral. Indeed
\[
 b_1^9=(G_b-3H)^3
       =G_b^3-9HG_b^2+27H^2G_b-27H^3.
\]
Conjugation by $a_0$ fixes $H$ and multiplies $G_b$ by $q^6$.
It changes both middle coefficients. The terms $HG_b^2$ and $H^2G_b$
have distinct PBW leading exponents, so their nonzero commutator
contributions cannot cancel.

\begin{corollary}\label{part6:ex:ninth-center-action}
At a primitive ninth root, the assignments
\[
 a_0\longmapsto\alpha a_0,\qquad
 a_1\longmapsto\beta a_1,\qquad
 b_1\longmapsto(\alpha\beta)^{-1}b_1,
 \qquad (\alpha,\beta)\in\mu_3^2,
\]
define a faithful action by algebra automorphisms that fix the center
pointwise.
\end{corollary}
\begin{proof}
In \eqref{part6:ex:relations}, the two sides of the first relation scale by
$\alpha\beta$. The terms $b_1a_1,a_1b_1,a_0^2$ in the second
scale by $\alpha^{-1}=\alpha^2$, and the terms
$b_1a_0,a_0b_1,a_1^2$ in the third scale by
$\beta^{-1}=\beta^2$. Thus the assignments preserve the relations;
replacing $(\alpha,\beta)$ by $(\alpha^{-1},\beta^{-1})$ gives the
inverse. The formulas for $H$ and $G_b$ show that both are fixed.
The four generators $a_0^9,a_1^9,G_b^3,H$ of
\eqref{part6:ex:ninth-center} are consequently fixed. The action is faithful
because the nonzero PBW generators $a_0,a_1$ have respective
multipliers $\alpha,\beta$.
\end{proof}

\begin{remark}
Under the isomorphism above, this action recovers the
$\mu_3^2$-action on $B_q(t^2)$ for $q$ of order nine
in \cite[Proposition~1.8(2)]{part6:CGWZ2025}.
It also gives a counterexample to the statement of
\cite[Theorem~3.13]{part6:GY2026} at $f(t)=t^2$ and $n=9$:
the hypothesis $n\nmid3$ holds, while the center-fixing
action is nontrivial. In this case the conditions
$\xi^9=\xi^3=1$ allow all cube roots of unity.
The general correction is given in \cite[Theorem~4.4]{part6:GV2026};
its relation with the nodal cubic calculation is discussed in
\cite[Remark~4.11]{part6:GV2026}.
\end{remark}

\subsection{Points on the resultant divisor}

In the commuting coefficient model for $m=1$, the point
\[
 (u_1,u_2,u_3,z)=(1,-1,0,0)
\]
satisfies $h=0$ and $\nabla h=(-3,-3,-1)$.
Its two nonzero coordinates have weights differing by one, so its
stabilizer is trivial for both possible values $g=1,3$.
Corollary~\ref{part6:az:criterion} therefore makes its image Azumaya for
every odd root order. For $3\mid\ell$, the point
$(u_1,u_2,u_3)=(1,0,0)$ has $h=-1$ and stabilizer of order three.
Choosing any $z$ with $z^d=-1$ gives a non-Azumaya point with $H\neq0$.
The gradient and support conditions distinguish both kinds of fiber.

\section{Odd polygons and component resultants}\label{part6:poly:section}

Let \(c\geq3\) be odd.  Let \(C_c\) be the nodal polygon obtained from
\(c\) copies of \(\mathbb P^1\) by gluing infinity on component \(i\)
to zero on component \(i+1\), with cyclic component indices.  Fix
\(m_i\geq1\), and put
\[
 n_i=2m_i+1,\qquad r_i=2m_i,\qquad
 \mathcal N=\sum_i n_i,\qquad \mathcal R=\sum_i r_i.
\]
On component \(i\) take \(\mathcal O(m_i)\oplus\mathcal O(m_i+1)\),
and use the interchange matrix at every node.  Denote the resulting
bundle by \(E\), and put \(V=H^0(C_c,E)\), \(S=\C[V]\).
A section consists of pairs
\[
 A_i(t)=\sum_{j=0}^{m_i}a_{i,j}t^j,\qquad
 B_i(t)=x_{i-1}+\sum_{j=1}^{m_i}b_{i,j}t^j+
                    \alpha_{i+1}t^{m_i+1},
 \quad x_i=a_{i,m_i},\quad\alpha_i=a_{i,0}.
\]
All the displayed \(a_{i,j},b_{i,j}\) are independent coordinates;
in particular \(\dim V=\mathcal N\).

For each component use the interleaved Sylvester matrix of
\eqref{part6:geo:sylvester}, with \(A,B,m\) replaced by \(A_i,B_i,m_i\).
Let \(f_{i,k}\) be its trailing principal minor of size \(k\), and put
\[
 f_{i,0}=1,\qquad f_{i,n_i}=H_i,\qquad f_{i,1}=x_i.
\]
Thus \(H_i\) is the homogeneous resultant of the two component
sections, with the sign fixed by this row order.

\begin{lemma}\label{part6:poly:simple}
The bundle \(E\) is simple.  Its nowhere-zero section locus is
\(V\setminus\bigcup_i V(H_i)\).
\end{lemma}

\begin{proof}
On component \(i\), a regular endomorphism has the form
\[
 \begin{pmatrix}u_i&0\\v_{i,0}+t v_{i,1}&w_i\end{pmatrix}.
\]
Conjugating the zero-endpoint matrix on component \(i+1\) by the
interchange matrix and comparing with the infinity-endpoint matrix
on component \(i\) gives
\[
 u_i=w_{i+1},\quad w_i=u_{i+1},\quad
 v_{i,1}=0,\quad v_{i+1,0}=0.
\]
All lower entries vanish.  Going around the odd cycle makes every
diagonal entry equal, proving simplicity.  The homogeneous resultant
vanishes precisely when \(A_i,B_i\) vanish together at a point of
component \(i\), including an endpoint.  The node identifications
identify their common endpoint zero on both branches.  This proves
the assertion about sections.
\end{proof}

\subsection{The polynomial-frozen upper algebra}

Use \(f_{i,k}\), \(1\leq k\leq r_i\), as mutable variables and
\(H_1,\ldots,H_c\) as frozen variables.  Define a skew-symmetric
principal matrix \(B\) by the within-component entries
\[
 B_{(i,k),(i,k+1)}=-2,\qquad
 B_{(i,k),(i,k+2)}=1,
\]
and the cyclic entries
\[
 B_{(i,1),(i+1,r_{i+1})}=-1.
\]
All other entries are zero before skew-symmetry is imposed.  Define
\(\widetilde B\) by adjoining frozen rows: row \(H_i\) contributes
\(+1\) in column \((i,r_i)\) and \(-1\) in columns
\((i,r_i-1)\) and \((i-1,1)\).  The first exchanges are
\begin{equation}\label{part6:poly:exchanges}
\begin{aligned}
 f_{i,1}Q_{i,1}
   &=f_{i+1,r_{i+1}}f_{i,2}^2+H_{i+1}f_{i,3},\\
 f_{i,k}Q_{i,k}
   &=f_{i,k-2}f_{i,k+1}^2+f_{i,k-1}^2f_{i,k+2}
       &&(2\leq k\leq r_i-1),\\
 f_{i,r_i}Q_{i,r_i}
   &=H_i f_{i,r_i-2}+x_{i-1}f_{i,r_i-1}^2.
\end{aligned}
\end{equation}
When \(m_i=1\), the first right-hand side contains
\(H_{i+1}H_i\), and the last is \(H_i+x_{i-1}x_i^2\).
These are the literal instances of \eqref{part6:poly:exchanges}.

For each seed \(t\), let
\[
 L_t=\C[H_1,\ldots,H_c]
       [f_{i,k;t}^{\pm1}:1\leq i\leq c,\ 1\leq k\leq r_i],
 \qquad\mathcal U_{\rm poly}=\bigcap_t L_t.
\]

\begin{theorem}\label{part6:poly:upper}
The seed \(\widetilde B\) satisfies
\[
 \mathcal U_{\rm poly}=S.
\]
Its initial chart and all its first mutation charts are isomorphic
to \((\C^*)^{\mathcal R}\times\mathbb A^c\), with coordinates
\(H_i\) on the affine factor.  Their union contains every
codimension-one point of \(V\).  The principal matrix is nonsingular,
with
\[
 \left|\operatorname{Pf}(B)\right|
   =\prod_i(m_i+1)+\prod_i m_i.
\]
\end{theorem}

\begin{proof}
We prove polynomiality, reconstruct the charts, and then take the
upper intersection.

\emph{Polynomial first mutations.}
For this calculation write
\(\beta_i=\alpha_{i+1}\) and \(\gamma_i=x_{i-1}\), the leading and
constant coefficients of \(B_i\).  The internal and last quotients
in \eqref{part6:poly:exchanges} are the independent-coefficient determinant
divisions of Lemma~\ref{part6:cl:hankel} and Proposition~\ref{part6:cl:neighbors}.
The first quotient has an additional two-component identity.
Direct expansion of the first three trailing minors gives
\begin{align*}
 R_i&=\frac{f_{i,2}^2+\beta_i f_{i,3}}{x_i}\\
 &=x_i b_{i,m_i}^2-\beta_i a_{i,m_i-1}b_{i,m_i}
   -\beta_i x_i b_{i,m_i-1}+\beta_i^2 a_{i,m_i-2}.
\end{align*}
Coefficients outside their ranges are zero and \(b_{i,0}=\gamma_i\).
Expansion of the full Sylvester determinant along its first column
also makes
\[
 C_{i+1}=\frac{H_{i+1}-\alpha_{i+1}f_{i+1,r_{i+1}}}
                    {\gamma_{i+1}}
\]
a polynomial.  As \(\gamma_{i+1}=x_i\), the identity
\[
 Q_{i,1}=f_{i+1,r_{i+1}}R_i+C_{i+1}f_{i,3}
\]
proves the first exchange and its polynomiality, including \(m_i=1\).

\emph{Initial reconstruction.}
Start with independent invertible symbols \(f_{i,k}\),
\(k\leq r_i\), and arbitrary \(H_i\).  Set
\[
 \mathcal R_{i,n_i}=H_i/f_{i,r_i},\qquad
 \mathcal R_{i,n_i-1}=t f_{i,r_i}/f_{i,r_i-1}+x_{i-1}.
\]
Use the backwards Routh recurrence \eqref{part6:cl:routh-recursion} for
\(k=r_i,r_i-1,\ldots,2\), with
\[
 c_{i,k}=\frac{f_{i,k-1}^2}{f_{i,k-2}f_{i,k}}.
\]
It gives \(A_i=\mathcal R_{i,1}\) and
\begin{equation}\label{part6:poly:alpha}
 \alpha_i=\frac{H_i}{f_{i,r_i}}+
 x_{i-1}\sum_{j=1}^{m_i}
       \frac{f_{i,2j-1}^2}{f_{i,2j}f_{i,2j-2}}.
\end{equation}
Finally put
\[
 B_i=(\alpha_{i+1}/x_i)tA_i+\mathcal R_{i,2}.
\]
The leading coefficient of \(A_i\) is \(x_i\), its constant
coefficient is \eqref{part6:poly:alpha}, and \(B_i\) has constant
coefficient \(x_{i-1}\) and leading coefficient \(\alpha_{i+1}\).
The node equations hold.  Lemma~\ref{part6:cl:routh} recovers the prescribed
minors when all \(H_i\ne0\).  All the displayed coefficients have
only mutable denominators, so this identity extends to arbitrary
\(H_i\).  The two rational reconstructions are inverse on a dense
open set and hence on these localizations.  We obtain
\begin{equation}\label{part6:poly:initial-chart}
 S\left[\left(\prod_{i,k\leq r_i}f_{i,k}\right)^{-1}\right]
 =\C[H_1,\ldots,H_c][f_{i,k}^{\pm1}:k\leq r_i].
\end{equation}

\emph{Divisors and coprimality.}
Since \(c\geq3\) and \(m_i\geq1\), the full coefficient set of each
individual pair \((A_i,B_i)\) is a set of distinct independent
global coordinates.  Generic local polynomial arguments therefore
apply in \(S\) without any specialization of those coefficients.
The generic resultant \(H_i\) is irreducible: the incidence of a
common zero of two independent binary forms is an irreducible
divisor after projection from \(\mathbb P^1\), and at pairs with
one simple common zero it is generically reduced.  This also follows
by the incidence argument in Lemma~\ref{part6:geo:resultant}.

Every proper local minor is irreducible.  Indeed, invert \(\beta_iH_i\)
and apply the proof of Lemma~\ref{part6:cl:pade} without imposing
\(p(0)\ne0\).  Its reconstruction only uses \(D_{m_i+1}^0\ne0\),
so the resulting ring has independent moments with this determinant
inverted and with an independent invertible \(\beta_i\).
By \eqref{part6:cl:hankel-normalization}, a proper minor is a unit times
one of the smaller irreducible \(D_j^0,D_j^1\).  A lost factor in
the original ring could only divide \(\beta_iH_i\).
It cannot divide \(H_i\), whose degree \(n_i\) is greater than the
degree of the minor.  It cannot divide \(\beta_i\): in reversed
polynomials set \(\widetilde B_i=bz\).  For size \(2j\), choose
\(\widetilde A_i=1+z^j\); for size \(2j-1\geq3\), choose
\(\widetilde A_i=1+z^{j-1}\).  The \(B\) rows occupy columns
\(1,\ldots,\lfloor k/2\rfloor\), and the remaining \(A\) rows give
a triangular determinant with nonzero diagonal.  For size one,
\(\widetilde A_i(0)=1\) suffices.  All these choices have \(\beta_i=0\).

For \(k\geq2\), the same specialization shows a nonzero term of
degree \(\lfloor k/2\rfloor\) in the interior coefficient
\(b_{i,m_i}\).  This coefficient occurs in no other component's
pair.  Thus proper minors from different components are
nonassociate; within a component the Hankel determinants are
nonassociate by their degrees and newest moments.  The size-one
minors are the distinct coordinate variables \(x_i\).
All mutable minors are consequently pairwise coprime.

For \(k\geq2\), the newest-moment argument in the independent-
coefficient part of Proposition~\ref{part6:cl:coprime} shows
\(\gcd(f_{i,k},Q_{i,k})=1\).  Explicitly, the odd Hankel quotient
has coefficient \((D_{j-1}^1)^2\) at its newest moment and the even
quotient has coefficient \((D_j^0)^2\); the denominator determinant
depends on neither new moment and divides neither coefficient.
At the last index multiplication by the invertible maximal
determinant does not alter the conclusion.  Irreducibility of
\(f_{i,k}\) removes the localizations.
For the first quotient, reduce its polynomial formula modulo \(x_i\).
The coefficient of \(b_{i,m_i}\) is
\[
 -\beta_i a_{i,m_i-1}f_{i+1,r_{i+1}},
\]
and is nonzero: the neighboring minor is not divisible by its
independent coefficient \(\gamma_{i+1}=x_i\).  Hence
\(\gcd(x_i,Q_{i,1})=1\).
The resultants \(H_i\) are also pairwise nonassociate, since each
depends on its own interior \(B_i\) coefficients.

\emph{All adjacent mixed charts.}
Let \(U_0\) be the initial open in \eqref{part6:poly:initial-chart}, and
let \(U_{i,k}\) be the principal open where
\(Q_{i,k}\prod_{(j,l)\ne(i,k),\ l\leq r_j}f_{j,l}\ne0\).
Write \(P_{i,k}\) for the exchange polynomial in
\eqref{part6:poly:exchanges}.  Let \(\mathfrak J\) be the coefficient
Jacobian of all the \(f_{i,k}\), including \(H_i\).
Differentiating an exchange and wedging with the unchanged
differentials gives
\(Q_{i,k}\mathfrak J+f_{i,k}\mathfrak J_{i,k}=0\).
Coprimality makes every mutable \(f_{i,k}\) divide \(\mathfrak J\).
The degree identity
\[
 \sum_i\sum_{k=1}^{n_i}k-\mathcal N
   =\sum_i\sum_{k=1}^{r_i}k
\]
and the initial reconstruction give
\[
 \mathfrak J=\kappa\prod_{i,k\leq r_i}f_{i,k},\qquad
 \mathfrak J_{i,k}=-\kappa Q_{i,k}
        \prod_{(j,l)\ne(i,k),\ l\leq r_j}f_{j,l},
 \qquad\kappa\ne0.
\]
The coordinate map from \(U_{i,k}\) to its mixed Laurent space
\(T_{i,k}\cong(\C^*)^{\mathcal R}\times\mathbb A^c\) is therefore
\'etale and birational.  Zariski's Main Theorem makes it an open
immersion.  Its image contains \(D(P_{i,k})\), by the initial
reconstruction.

Each \(P_{i,k}\) is irreducible in the mixed Laurent ring.
An interior exchange with only mutable terms is a Laurent unit
times a binomial with primitive exponent difference. The exchange at
\(k=r_i\), and also at \(k=r_i-1\) when \(r_i\geq4\), is linear in
\(H_i\), with unit leading and constant coefficients.
The first exchange is linear in \(H_{i+1}\), with
unit constant coefficient.  When \(m_i=1\), its leading coefficient
is \(H_i\); it is still primitive, so Gauss's lemma applies.
Coprimality shows that \(U_{i,k}\) meets the divisor \(f_{i,k}=0\),
and hence its open image meets the irreducible divisor
\(P_{i,k}=0\).  Its omitted subset in \(T_{i,k}\) has codimension
at least two.  Normality extends every element of \(S\) over that
subset.  After inverting the chart variables, this proves that its
coordinate ring equals the whole mixed Laurent ring of \(T_{i,k}\),
so the open immersion is an isomorphism.

A height-one prime of \(S\) outside \(U_0\) contains exactly one
mutable minor and does not contain its first mutation.  It therefore
lies in the corresponding \(U_{i,k}\).  The union of these charts
omits codimension at least two; normality gives
\begin{equation}\label{part6:poly:finite-upper}
 S=L_0\cap\bigcap_{i,k\leq r_i}L_{i,k}.
\end{equation}

\emph{Rank and the full upper intersection.}
The open band block of size \(2m\), with entries \(-2,1\) at
distances one and two, has Pfaffian
\(p_m=(-1)^m(m+1)\).  Expanding its first row gives
\(p_m=-2p_{m-1}-p_{m-2}\), with \(p_0=1,p_1=-2\).
Deleting its first and last vertices gives \(p_{m-1}\).
In a perfect matching of \(B\), every block uses either zero or
two cross endpoints, because its size is even.  Choosing one cross
edge consequently forces all cyclic cross edges.  There are two
classes of terms.  With vertices ordered by component and then by
local index, their sum is
\[
 \operatorname{Pf}(B)=\prod_i p_{m_i}-\prod_i p_{m_i-1}
 =(-1)^{\sum_i m_i}
     \left(\prod_i(m_i+1)-(-1)^c\prod_i m_i\right).
\]
This proves the asserted nonsingularity.

After all \(H_i\) are inverted, the full-rank upper-bound theorem
\cite[Corollary~1.9]{part6:BFZ2005} makes the finite upper bound mutation
invariant.  Equation \eqref{part6:poly:finite-upper} therefore gives
\[
 \mathcal U_{\rm inv}=S[(H_1\cdots H_c)^{-1}].
\]
For each prime \(H_i\), the initial chart identifies its valuation
with the ordinary \(H_i\)-exponent valuation; the residues of the
mutable variables and the other frozen variables are algebraically
independent.  This remains true after mutation.  Indeed reduction
of a normalized exchange modulo \(H_i\) leaves a nonzero monomial
or binomial, and the exchange and its inverse give a birational
coordinate change in the residue field.  Thus each mutated variable
has valuation zero and no cancellation changes the minimum
\(H_i\)-exponent of a Laurent expression.
Consequently, in every seed its polynomial-frozen Laurent ring is
the intersection of its inverted-frozen Laurent ring with the
valuation rings \(v_{H_i}\geq0\).  Intersecting over seeds restores
exactly \(S\), and proves \(\mathcal U_{\rm poly}=S\).
\end{proof}

\subsection{The Cox torsor}

Put
\[
 X=\mathbb P(V)\setminus\bigcup_i V(H_i),\qquad
 d=\gcd(n_1,\ldots,n_c).
\]
Choose integers \(e_1,\ldots,e_c\) with \(\sum_i e_i n_i=d\), and
define the invertible homogeneous function
\[
 J=\prod_i H_i^{e_i}\quad\text{on }V\setminus\bigcup_iV(H_i).
\]

\begin{theorem}\label{part6:poly:cox}
One has \(\operatorname{Pic}(X)=\Z/d\), generated by
\(\mathcal O_X(1)\).  The variety
\[
 Y=\{J=1\}\subset V\setminus\bigcup_iV(H_i)
\]
is smooth and connected, and its scalar projection to \(X\) is the
\(\mu_d\)-Cox torsor for this generator and the trivialization
\(J\) of \(\mathcal O_X(d)\).  Its coordinate ring is an ordinary
upper cluster algebra with principal matrix \(B\) and \(c-1\)
invertible frozen variables.
\end{theorem}

\begin{proof}
The divisor localization sequence for the smooth projective space
\(\mathbb P(V)\), with the distinct irreducible divisors \(V(H_i)\),
gives
\[
 \operatorname{Pic}(X)
  =\Z/\langle n_1,\ldots,n_c\rangle=\Z/d.
\]
The integer vector \(e\) is primitive: a common divisor of its entries
would divide \(\sum_i e_i(n_i/d)=1\).  The function \(J\) has degree
\(d\), so every scalar orbit in the open cone meets \(Y\) in a
\(\mu_d\)-orbit, and the action is free.  Locally trivializing
\(\mathcal O_X(1)\) identifies this morphism with adjoining a
\(d\)-th root of a unit; it is a finite \'etale \(\mu_d\)-torsor.
Euler's formula \(\mathrm{Euler}(J)=dJ\) also proves directly that
\(Y\) is smooth.

In the initial chart, \(Y\) is
\[
 (\C^*)^{\mathcal R}\times
   \ker\bigl((\C^*)^c\xrightarrow{H\mapsto H^e}\C^*\bigr).
\]
The kernel is a torus because \(e\) is primitive, so this is
irreducible.  Every component of \(Y\) meets this chart.  Indeed,
each omitted divisor \(f_{i,k}=0\) is homogeneous, and scalar
rescaling changes \(J\) by degree \(d\ne0\).  The map
\(\C^*\times(\{f_{i,k}=0\}\cap Y)\to
 \{f_{i,k}=0\}\cap D(\prod H_i)\)
is surjective with finite fibers.  Its source therefore has
dimension \(\mathcal N-1\), and the intersection with \(Y\) has
dimension \(\mathcal N-2\).  A component of the smooth
\((\mathcal N-1)\)-dimensional \(Y\) cannot be contained there.
Thus the displayed irreducible torus is dense in \(Y\), proving
connectedness and irreducibility.

The \(\mu_d\)-eigenspace of character \(j\bmod d\) in
\(\mathcal O(Y)\) consists of homogeneous fractions on the open
cone, with degrees congruent to \(j\).  Multiplication by powers of
\(J\) identifies degrees differing by \(d\); the resulting space
is \(H^0(X,\mathcal O_X(j))\).  Multiplication uses the stated
trivialization of \(\mathcal O_X(d)\).  This identifies its graded
algebra with the Cox algebra for the asserted generator and
trivialization.

Complete \(e\) to an integral basis of the frozen character lattice,
with coordinates \(J,y_2,\ldots,y_c\).  Express every \(H_i\) as a
Laurent monomial in them and set \(J=1\).  Normalize each exchange
by a common invertible frozen monomial; its first mutated variable
is then an invertible frozen multiple of \(Q_{i,k}\).  This defines
an ordinary geometric-type seed with principal matrix \(B\).
The initial and first mutation Laurent charts on \(Y\) are exactly
the restrictions of the mixed charts proved above.  Their complement
still has codimension at least two: it is the intersection with
\(J=1\) of a homogeneous subset of codimension at least two in the
open cone, and the same scalar-rescaling argument lowers both
dimensions by one.  Normality identifies \(\mathcal O(Y)\) with
the finite upper bound of this seed.  The full-rank theorem again
identifies that finite upper bound with its entire upper algebra.
\end{proof}

\subsection{The section Poisson bracket and strict compatibility}

Use the dualizing differential \(dt_i/t_i\) on each component, and
the sign convention of Proposition~\ref{part6:geo:poisson}.  Order all
\(\mathcal N\) minors by component and then by size, including each
\(H_i=f_{i,n_i}\).  Write \(\epsilon_k=k\bmod2\) and let
\(w_{i,k}=k\), the ordinary homogeneous degree of the minor.
Define the skew matrix \(\Lambda\) by
\begin{equation}\label{part6:poly:log-matrix}
\begin{aligned}
 \Lambda_{(i,k),(i,l)}
   &=-\frac{k(l-k)+\epsilon_k(1-\epsilon_l)}4
       &&(k<l),\\
 \Lambda_{(i,k),(j,l)}
   &=\frac{kl-(-1)^{j-i}\epsilon_k\epsilon_l}4
       &&(i<j).
\end{aligned}
\end{equation}
Regard the exponent vector \(e\) of \(J\) as a vector of length
\(\mathcal N\), zero on mutable indices, so that \(w^te=d\).
Put
\begin{equation}\label{part6:poly:horizontal-matrix}
 v=\Lambda e,\qquad
 \Lambda_e=\Lambda+\frac{wv^t-vw^t}{d}.
\end{equation}
Let \(I_{\rm mut}\) be the \(\mathcal R\)-by-\(\mathcal N\) matrix
whose row at a mutable index has a one in that index and zeros
elsewhere.

\begin{theorem}\label{part6:poly:poisson}
The log bracket with matrix \(\Lambda\), restricted to rational
functions of homogeneous degree zero, is the section Poisson
bracket on \(\mathbb P(V)\).  Moreover,
\[
 \Lambda_e e=0,\qquad \widetilde B^t\Lambda_e=I_{\rm mut}.
\]
The log bracket with matrix \(\Lambda_e\) extends to a regular
homogeneous quadratic Poisson bracket on \(V\) and has this same
projectivization.  It makes \(J\) central.  Its restriction to the
Cox torsor \(Y\) is the pullback of the section bracket and is
compatible with the ordinary seed of Theorem~\ref{part6:poly:cox}.
On the nowhere-zero section locus the section and extension
Poisson maps agree, with middle term \(E\) and quotient
\(\det E\).
\end{theorem}

\begin{proof}
We compute the geometric kernel first and then its determinant
coordinates.

\emph{The Green operator.}
Let \(h=\operatorname{diag}(1,-1)\), \(e_+=e_{12}\), and
\(e_-=e_{21}\).  On each component the traceless endomorphism
bundle is
\(\mathcal O h\oplus\mathcal O(-1)e_+\oplus\mathcal O(1)e_-\).
Its endpoint conditions, for coefficient functions \(a_i,b_i,c_i\),
are
\[
 a_i(\infty)=-a_{i+1}(0),\quad
 \lim_{t\to\infty}tb_i(t)=c_{i+1}(0),\quad
 \lim_{t\to\infty}c_i(t)/t=b_{i+1}(0).
\]
By Lemma~\ref{part6:poly:simple} and Serre duality,
\(H^0(\operatorname{End}_0E)=H^1(\operatorname{End}_0E)=0\).
The residue map at a smooth point is therefore an isomorphism.
For a pole at \(u\) on component \(j\), its inverse has the following
values.  A residue \(ah\) gives
\(a(t+u)/(2(t-u))\) on component \(j\) and the constant
\((-1)^q a/2\) on component \(j+q\), \(1\leq q<c\).
A residue \(b e_+\) gives \(bu/(t-u)e_+\) on component \(j\),
\(-bt e_-\) on component \(j-1\), and \(bu e_-\) on component
\(j+1\).  A residue \(b e_-\) gives only
\(bt/(t-u)e_-\) on component \(j\).
The residues are one in the stated scalar factors relative to
\(dt/t\), and their endpoint values obey the three displayed
equations.  This verifies the formulas and, by uniqueness, proves
that they are the Green operator.

Using the trace-dual basis \((h/2,e_-,e_+)\), its tensor is
\begin{align*}
 r_{jj}(t,u)&=\frac{t+u}{4(t-u)}h\otimes h
       +\frac{u}{t-u}e_+\otimes e_-
       +\frac{t}{t-u}e_-\otimes e_+,\\
 r_{ij}(t,u)&=\frac{(-1)^q}{4}h\otimes h
       +\boldsymbol1_{i=j+1}u\,e_-\otimes e_-
       -\boldsymbol1_{i=j-1}t\,e_-\otimes e_-
       \quad(i\ne j),
\end{align*}
where \(q\in\{1,\ldots,c-1\}\) represents \(i-j\bmod c\),
and the indicators use cyclic component indices.
For scalar principal parts choose
\[
 g_{ii}(t,u)=\frac{t+u}{2(t-u)},\qquad
 g_{ij}=\frac12\ (i>j),\qquad g_{ij}=-\frac12\ (i<j).
\]
For residues \(z_p\) of total sum zero, the functions
\(\lambda_i(t)=\sum_p g_{i,j(p)}(t,p)z_p\) match across every
node: ordinary consecutive nodes have identical endpoint sums,
and the last-to-first discrepancy is \(\sum_pz_p=0\).

Here is the resulting cotangent computation.  Represent a projective
cotangent class by residue rows \(\eta_p\), put
\(z_p=\eta_p(s(p))\), and use the Green operator on
\(s(p)\eta_p-z_p I/2\) to obtain \(T_0\).
The section
\(T_0s-\lambda s/2\) is regular: its residues cancel, and all
endpoint conditions hold.  Changing the residue representative
by the principal parts of a meromorphic row \(\psi\) changes
\((T_0+\lambda I/2,\lambda)\) by \((s\psi,\psi s)\), up to scalar
regular terms.  The first pair contributes zero to
\((T_0+\lambda I/2)s-\lambda s\), and the regular terms contribute
a multiple of \(s\).  Thus this computes the well-defined
projective Poisson map of the deformation complex
\[
 \operatorname{End}(E)\oplus\mathcal O_{C_c}
       \longrightarrow E,\qquad (T,\lambda)\longmapsto Ts-\lambda s.
\]
Its kernel is consequently
\begin{equation}\label{part6:poly:projective-kernel}
 Q_{ij}(t,u)=r_{ij}(t,u)-\tfrac12 g_{ij}(t,u)I\otimes I.
\end{equation}

\emph{The local rational-function calculation.}
For independent polynomials \(A,B\) of degrees at most \(m,m+1\),
the same-component part of \eqref{part6:poly:projective-kernel} is
\[
 \{A(t),A(u)\}=\{B(t),B(u)\}=0,\qquad
 \{A(t),B(u)\}=-\mathscr K(t,u)+\tfrac12 A(t)B(u),
\]
where \(\mathscr K\) is the polynomial in
\eqref{part6:geo:coefficient-bracket}.  Separate the bracket with mixed
entry \(-\mathscr K\), denoted by \(\{\ ,\ \}_{\rm rat}\).
The leading coefficient \(\beta\) of \(B\) is central for it, and
direct division gives, for \(R=A/B\),
\begin{equation}\label{part6:poly:rational-bracket}
 \{R(t),R(u)\}_{\rm rat}
 =-\frac{(tR(t)-uR(u))(R(t)-R(u))}{t-u}.
\end{equation}
This is the bracket of \cite[equation~(5.6)]{part6:GSV2011}.
We use its Hankel log-canonicity from
\cite[Lemma~5.1]{part6:GSV2011}, with the following precise substitution.
Take the denominator degree \(m+1\), the sequence
\((2,0,\ldots,0)\), and hence \(\kappa_j=j-1\) in that paper.
Their signed moments are \(H_l=(-1)^l\mu_l\); their two consecutive
Hankel determinants are
\[
 \Delta_j^{(j-1)}=D_j^0,\qquad
 \Delta_j^{(j)}=(-1)^jD_j^1.
\]
Thus their coordinates in equation~(5.14) are precisely
\(f_k/\beta^k\), \(1\leq k\leq2m+1\), followed by
\(\beta/B(0)\).  This applies on the dense open where
\(\beta B(0)\operatorname{Res}(A,B)\ne0\) and proves log-canonicity
for the rational bracket \eqref{part6:poly:rational-bracket}.

We compute its constants directly.  Let \(w_1,\ldots,w_{m+1}\) be
distinct nonzero roots of \(B\), and put \(u_\alpha=A(w_\alpha)\).
Substitution in the mixed polynomial kernel gives
\[
 \{w_\alpha,w_\beta\}_{\rm rat}=0,
 \quad\{u_\alpha,u_\beta\}_{\rm rat}=0,
 \quad\{w_\alpha,u_\beta\}_{\rm rat}
        =\delta_{\alpha\beta}w_\alpha u_\alpha.
\]
For example, differentiating the identity \(B(w_\alpha)=0\)
against \(A(w_\beta)\) proves the last equality; off the diagonal
the numerator contains \(B(w_\alpha)\), and on the diagonal its
limit is \(-w_\alpha u_\alpha B'(w_\alpha)\).
The partial-fraction expansion and Cauchy--Binet give
\[
 D_j^a=(-1)^{j(j-1)/2}\beta^{-j}
 \sum_{|I|=j}
 \frac{\prod_{\alpha\in I}u_\alpha w_\alpha^a}
 {\prod_{\alpha\in I,\ \rho\notin I}(w_\alpha-w_\rho)}.
\]
For nested subsets \(I\subset J\) of sizes \(j\leq l\), logarithmic
differentiation of their respective summands in \(D_j^a,D_l^b\)
gives the constant
\[
 j(a-b)-j(l-j).
\]
Indeed the powers of \(w_\alpha\) contribute \(j(a-b)\).
Every pair in \(I\times(J\setminus I)\) contributes \(-1\) from
the denominator derivatives, and the contributions involving
\(I\) and the complement of \(J\) cancel in pairs.
The product monomial
\(\prod_{\alpha\in I}u_\alpha^2
  \prod_{\alpha\in J\setminus I}u_\alpha\)
comes from this unique pair of summands.  Log-canonicity therefore
forces the same constant for the full determinants.
Using \eqref{part6:cl:hankel-normalization}, we conclude that
\[
 \frac{\{f_k,f_l\}_{\rm rat}}{f_kf_l}
   =-\left\lceil\frac{k}{2}\right\rceil
       \left(\left\lfloor\frac l2\right\rfloor
             -\left\lfloor\frac k2\right\rfloor\right)
       \qquad(k<l).
\]
The remaining same-component term is
\(\tfrac12 E_A\wedge E_B\), where the Euler fields scale the two
polynomials separately.  Their weights on \(f_k\) are
\(\lceil k/2\rceil,\lfloor k/2\rfloor\).  Adding this contribution
gives exactly the first line of \eqref{part6:poly:log-matrix}.

\emph{Cross components and the cotangent restriction.}
The extra adjacent-component terms in \(r_{ij}\) act as
\(D_i^0\otimes D_j^1\) or \(-D_i^1\otimes D_j^0\), where
\[
 D_i^0(B_i)=A_i,\quad D_i^1(B_i)=tA_i,\quad
 D_i^0(A_i)=D_i^1(A_i)=0.
\]
Every trailing minor is killed by \(D_i^1\): each \(B_i\) row
inside the trailing block is accompanied by the next \(tA_i\) row,
so the shear is a determinant-preserving row operation.
Those extra tensor terms consequently vanish on pairs of minors.
The remaining Cartan and scalar terms use the weights
\((E_A-E_B)f_k=\epsilon_k f_k\) and
\((E_A+E_B)f_k=k f_k\).  For \(i<j\), the cyclic distance from
\(j\) to \(i\) has parity opposite to \(j-i\), since \(c\) is odd,
and \(g_{ij}=-1/2\).  This gives the second line of
\eqref{part6:poly:log-matrix}.

These ambient determinant computations have the required geometric
meaning.  Extend a degree-zero rational function of section
coordinates to the space of independent component pairs by its
determinant expression.  Its differential can, by polynomial
interpolation on each component, be written as a finite sum of
evaluation covectors at smooth points.  Its value on \(s\) is zero
by homogeneity; hence the total scalar residue is zero and it
represents a projective cotangent class.  Formula
\eqref{part6:poly:projective-kernel} computes its contraction.  Two
extensions differing on the ambient space represent the same class
when their restrictions agree, by the principal-parts argument
above.  This proves the first assertion of the theorem.

\emph{Compatibility in all sizes.}
Homogeneity of the exchanges gives \(\widetilde B^t w=0\).
Let \(q\) be the mutable vector with entries
\[
 q_{(1,r_1)}=\tfrac12,\qquad q_{(c,1)}=-\tfrac12,
\]
and all other entries zero.  We claim
\begin{equation}\label{part6:poly:cut-identity}
 \widetilde B^t\Lambda=I_{\rm mut}+q w^t.
\end{equation}
For a fixed target index, denote a row entry of \(\Lambda\) by
\(F(i,k)\) and put \(F(i,0)=0\).  At an interior column the
matrix product is
\[
 F(i,k-2)-2F(i,k-1)+2F(i,k+1)-F(i,k+2).
\]
For a target in another component this annihilates both \(k\) and
\(\epsilon_k\).  For a target in the same component it annihilates
the two polynomial-parity expressions on either side of the target;
substitution at distances zero and one gives respectively \(1\)
and \(0\).  The conventions \(F(i,0)=0\) and
\(F(i,n_i)=F(H_i)\) include the first and last interior columns.
At the last and first columns the products are, respectively,
\[
 F(i,r_i-2)-2F(i,r_i-1)+F(i,n_i)-F(i-1,1)
\]
and
\[
 2F(i,2)-F(i,3)+F(i+1,r_{i+1})-F(i+1,n_{i+1}).
\]
Away from the two components involved, substitute
\(F(i,k)=\sigma(kl-a\epsilon_k\epsilon_l)/4\), where
\(\sigma=\operatorname{sgn}(j-i)\) and \(a=(-1)^{j-i}\).
In both formulas the local combination is
\(\sigma(l+a\epsilon_l)/4\); the neighboring term cancels it.
Crossing the cut \(c\to1\) reverses \(\sigma\) without reversing
\(a\), leaving \(+l/2\) in the last column of component one and
\(-l/2\) in the first column of component \(c\).
For a target in either of the two components, substitution of the
first line of \eqref{part6:poly:log-matrix} gives the same cut term and
the additional Kronecker delta at the column's own target.
These formulas are unchanged for \(r_i=2\), when \(F(i,3)=F(H_i)\).
This proves \eqref{part6:poly:cut-identity}.

Since \(e\) has only frozen entries, multiplication of
\eqref{part6:poly:cut-identity} by \(e\) gives
\(\widetilde B^tv=dq\).  Skew-symmetry gives \(e^t\Lambda e=0\),
and therefore \eqref{part6:poly:horizontal-matrix} yields
\[
 \Lambda_e e=0,\qquad
 \widetilde B^t\Lambda_e
   =I_{\rm mut}+qw^t-(dq)w^t/d=I_{\rm mut}.
\]
The horizontal representative of \(d\log f_a\) on \(J=1\) is
\(d\log f_a-(w_a/d)d\log J\).  Pairing these representatives by
\(\Lambda\) gives precisely \(\Lambda_e\), so the latter bracket
on \(Y\) is the pullback of the geometric projective bracket.

A constant skew log matrix is Poisson.  The displayed compatibility
identity makes its bracket log-canonical after every mutation, so
it preserves each polynomial-frozen seed Laurent ring.  Their
intersection is \(S\) by Theorem~\ref{part6:poly:upper}.  It is thus a
regular bracket on \(V\), and homogeneity makes it quadratic in
the original section coefficients.  Its difference from the
bracket represented by \(\Lambda\) is an Euler wedge and vanishes
on degree-zero functions.  The equation \(\Lambda_e e=0\) makes
\(J\) central.  Change frozen lattice coordinates to
\(J,y_2,\ldots,y_c\), normalize the exchanges as in
Theorem~\ref{part6:poly:cox}, and delete the central coordinate \(J=1\).
The compatibility equation survives this integral coordinate
change and the multiplication of first mutations by frozen units.
It is exactly the ordinary compatibility equation on \(Y\).

Finally, a nowhere-zero section gives
\(0\to\mathcal O_{C_c}\to E\to\det E\to0\).
The subsheaf of endomorphisms preserving its first term maps to the
displayed deformation complex by
\(T\mapsto(T,\lambda_T)\), where \(T(s)=\lambda_Ts\).
This is a quasi-isomorphism, since a nowhere-zero section extends
locally to a frame.  The source and quotient scalar actions are
\(\lambda_T\) and \(\operatorname{tr}(T)-\lambda_T\); fixing source
and determinant is the same as fixing source and quotient.
The cotangent map \(\psi\mapsto(s\psi,\psi s)\) and the trace
pairing are unchanged under this identification.  As in the
explicit computation of Proposition~\ref{part6:geo:poisson}, this proves
equality with the extension Poisson map.
\end{proof}

\section{Coprime bundles and rational Hecke frames}\label{part6:hr:section}

Let \(C\) be the irreducible rational nodal curve, with normalization
\(\nu:\mathbb P^1\to C\), and identify the two points \(0,\infty\).
For \(\mathcal O(d)\) we use the usual endpoint frames in which a
polynomial section has endpoint values equal to its constant and leading
coefficients.  A clutching matrix \(G\) means that
\(v(\infty)=Gv(0)\).

\subsection{An explicit model and the locus of sections with a zero}

\begin{proposition}\label{part6:hr:mechanical}
Let \(k\geq2\), \(D>0\), and \(\gcd(k,D)=1\).  Write
\(D=ak+b\), where \(0<b<k\), and set
\[
 \epsilon_i=\left\lfloor\frac{(i+1)b}{k}\right\rfloor
             -\left\lfloor\frac{ib}{k}\right\rfloor,
 \qquad d_i=a+\epsilon_i\qquad(0\leq i<k).
\]
Indices on \(d_i\) and \(\epsilon_i\) are cyclic. Let
\(e_0,\ldots,e_{k-1}\) denote the standard endpoint frames. Glue
\(\bigoplus_{i=0}^{k-1}\mathcal O(d_i)\) by
\(Ge_i=\zeta e_{i+1}\), where \(\zeta\in\C^*\).  The resulting
rank-\(k\), degree-\(D\) vector bundle \(E\) is simple.
If \(D>k\), it is globally generated and \(h^0(C,E)=D\).
In that case the closed locus
\[
 Z_E=\{[s]\in\mathbb P H^0(C,E):s\text{ vanishes at a point of }C\}
\]
is irreducible of codimension \(k-1\).
\end{proposition}

\begin{proof}
First consider an endomorphism of the normalization.  Its entry from
summand \(i\) to summand \(i+j\) is a section of
\(\mathcal O(\epsilon_{i+j}-\epsilon_i)\).  The clutch equation
propagates its endpoint values around this cyclic diagonal; the scalar
\(\zeta\) cancels.  For fixed \(1\leq j<k\), the partial sums of these
degrees are
\[
 \sum_{i=0}^{L-1}(\epsilon_{i+j}-\epsilon_i)
 =\left\lfloor\frac{(j+L)b}{k}\right\rfloor
  -\left\lfloor\frac{jb}{k}\right\rfloor
  -\left\lfloor\frac{Lb}{k}\right\rfloor\in\{0,1\}.
\]
The nonzero degrees therefore alternate between \(+1\) and \(-1\)
cyclically.  There is at least one of each: otherwise
\(\epsilon_{i+j}=\epsilon_i\) for every \(i\), and the word of length
\(k\) and weight \(b\) would have a proper period, contradicting
\(\gcd(k,b)=1\).  An entry of degree \(-1\) is zero.  An entry of
degree zero is constant, so its two endpoint values agree.  Between two
successive negative entries there is precisely one positive entry;
the endpoint equations force both endpoint values of that section of
\(\mathcal O(1)\) to be zero.  All entries on this cyclic diagonal
vanish.  On the main diagonal all entries are constants, and the node
equation makes them equal.  Thus \(\operatorname{End}_C(E)=\C\).

Suppose now that \(D>k\).  Then \(d_i\geq1\) for every \(i\), and at
least one \(d_i\) is at least two.  The \(k\) node equations on the
\(D+k\) polynomial coefficients are independent: the top coefficient
in summand \(i\) is \(\zeta\) times the constant coefficient in summand
\(i-1\).  This gives \(h^0(C,E)=D\), and also arbitrary values at the
node.

At a smooth point \(t=\tau\in\C^*\), let a row \((y_i)\) annihilate
the evaluations of all sections.  An interior coefficient in any
summand with \(d_i\geq2\) gives \(y_i=0\).  Varying a constant
coefficient and its linked top coefficient gives
\[
 y_i+\zeta\tau^{d_{i+1}}y_{i+1}=0.
\]
Since every factor is nonzero, these equations propagate the zero to
every \(y_i\).  Evaluation is surjective at all points, proving global
generation.

The evaluation kernel is a vector bundle of rank \(D-k\) on \(C\).
Its projectivization is the incidence variety
\[
 I_E=\{(p,[s])\in C\times\mathbb P H^0(C,E):s(p)=0\},
\]
which is irreducible of dimension \(D-k\).  The projection to the
second factor is proper.  Every fiber is finite, since a nonzero
section of a vector bundle on the integral curve \(C\) has only
finitely many zeros.  Its image \(Z_E\) is consequently closed and
irreducible of dimension \(D-k\), and has codimension \(k-1\) in
\(\mathbb P^{D-1}\).
\end{proof}

\subsection{Simple kernels with fixed modification points}

Fix integers \(0<s<k\) with \(\gcd(k,s)=1\), and put \(p=k-s\).
Let \(\lambda_1,\ldots,\lambda_k\) be distinct nonzero constants and
let \(t_1,\ldots,t_s\in\C^*\) be distinct.  Write
\[
 \Lambda=\operatorname{diag}(\lambda_1,\ldots,\lambda_k),\qquad
 D_t=\operatorname{diag}(I_p,-t_1,\ldots,-t_s).
\]
Let \(E_\Lambda\) be the degree-zero bundle whose normalization is
\(\mathcal O^k\) and whose clutch is \(\Lambda\).
For linearly independent nonzero rows
\(a_1,\ldots,a_s\in(\C^k)^*\), define
\begin{equation}\label{part6:hr:hecke-kernel}
 F_a=\ker\left(E_\Lambda\longrightarrow
       \bigoplus_{\mu=1}^s\C_{t_\mu}\right),
 \qquad v\longmapsto\bigl(a_\mu v(t_\mu)\bigr)_\mu.
\end{equation}
Changing a row by a nonzero scalar leaves this bundle unchanged.

\begin{theorem}\label{part6:hr:hecke-simple}
For every choice of the fixed parameters above, the full-row-rank
parameter space in \eqref{part6:hr:hecke-kernel} contains a nonempty open
locus of simple bundles.  Their normalization is
\(\mathcal O^p\oplus\mathcal O(-1)^s\).
Choose \(J e_i=e_{i+s}\), with indices cyclic modulo \(k\), and a
fixed scalar \(\zeta\in\C^*\) such that
\[
 \zeta^k\det J=\det\Lambda\det D_t.
\]
Every simple bundle in this family is isomorphic to the bundle with
normalization \(\mathcal O^p\oplus\mathcal O(-1)^s\) and clutch
\(G_0=\zeta J\).  These isomorphisms can be chosen rationally on a
nonempty parameter open set by solving a linear system.
\end{theorem}

\begin{proof}
Choose a matrix \(S\in GL_k\) whose first \(p\) columns span the joint
kernel of the rows and whose last \(s\) columns are a right inverse
of the row matrix.  Then
\[
 P_a(z)=S\operatorname{diag}(I_p,z-t_1,\ldots,z-t_s)
\]
is the normalization injection of \(F_a\) into \(E_\Lambda\).
It has exactly the required simple elementary modification at each
\(t_\mu\).  Its endpoint matrices are \(SD_t\) and \(S\), so its
clutch is
\begin{equation}\label{part6:hr:clutch}
 G_a=S^{-1}\Lambda S D_t.
\end{equation}
The splitting and the constant value of \(\det G_a\) follow.

We first construct a simple point with the prescribed \(\Lambda\) and
\(t_\mu\).  Put \(A=\zeta J D_t^{-1}\).  It is a weighted directed
\(k\)-cycle, every edge weight is nonzero, and
\(\det A=\det\Lambda\).  Use indices \(1,\ldots,k\) for the following
matrix construction and write \(v=p\), so that \(Jv=k\).
Let \(X\) be supported in row \(p\) and column \(k\) of the upper-right
\(p\)-by-\(s\) block.  This gives \(k-1\) entries and \(X^2=0\).
For \(1\leq\ell<k\), let \(r_\ell\) be the representative of
\(\ell s\bmod k\) in \(\{1,\ldots,k-1\}\), and label these entries by
\begin{equation}\label{part6:hr:chords}
 X_{k-r_\ell,k}=x_\ell\quad(r_\ell\geq s),\qquad
 X_{p,p+r_\ell}=x_\ell\quad(r_\ell<s).
\end{equation}
Since multiplication by \(s\) permutes the nonzero residues, this
labels every allowed entry exactly once.

In \(C_X=(I+X)A\), the added edge is respectively
\(v\to J^{-(\ell-1)}v\) or \(J^{\ell-1}v\to v\).
Together with the old cycle edges, it makes one cycle of length
\(\ell\), with weight \(\kappa_\ell x_\ell\) for a nonzero constant
\(\kappa_\ell\).  Every added edge is incident to \(v\), so every
cycle other than the original full cycle contains \(v\).  A simple
cycle uses at most two added edges.  If it uses an outgoing chord
labelled \(a\) and an incoming chord labelled \(b\), the path between
their other endpoints must avoid \(v\).  This happens precisely when
\(a+b\geq k+2\), and its total length is
\(\ell=a+b-k<\min(a,b)\).
No two such cycles can occur disjointly in a determinant permutation.
The permutation expansion therefore gives, for \(1\leq\ell<k\),
\begin{equation}\label{part6:hr:triangular-char}
 [z^{k-\ell}]\det(zI-C_X)
 =-\kappa_\ell x_\ell
  -\sum_{a+b=k+\ell}\kappa_{ab}x_ax_b,
\end{equation}
where only the legal outgoing--incoming pairs occur and every index
in the sum is greater than \(\ell\).  The constant term is unchanged
because \(\det(I+X)=1\).
Solving \eqref{part6:hr:triangular-char} successively for
\(x_{k-1},\ldots,x_1\) realizes any monic characteristic polynomial
with this fixed constant term.

Apply this construction to \(\prod_i(z-\lambda_i)\).  The resulting
\(C_X\) is diagonalizable, so choose \(S\) with
\(C_X=S^{-1}\Lambda S\), and take \(a_\mu\) to be row \(p+\mu\) of
\(S^{-1}\).  Formula \eqref{part6:hr:clutch} gives
\(G_a=(I+X)\zeta J\).  The normalization automorphism \(I+zX\) has
endpoint values \(I\) and \(I+X\); hence it identifies this bundle
with the bundle of clutch \(G_0\).

To see that the latter is simple, dualize.  Its normalization becomes
\(\mathcal O^p\oplus\mathcal O(1)^s\), and its permutation clutch
is still \(J\), since \(J^{-T}=J\).  Reorder the summands along the
orbit \(1,1+s,1+2s,\ldots\bmod k\), with representatives in
\(\{1,\ldots,k\}\).  If \(r\in\{0,\ldots,k-1\}\) represents
\(\ell s\bmod k\), the summand in position \(\ell\) has index
\(r+1\).  Its degree is one precisely when \(r\geq k-s\), that is, when
\[
 \left\lfloor\frac{(\ell+1)s}{k}\right\rfloor
 -\left\lfloor\frac{\ell s}{k}\right\rfloor=1.
\]
Proposition~\ref{part6:hr:mechanical} applies.  Simplicity is open here:
endomorphisms are the kernel of a finite matrix of linear endpoint
equations, and scalar endomorphisms always form a one-dimensional
subspace.  The constructed point shows that the maximal-rank locus
is nonempty.  The full-row-rank parameter space is irreducible, so
this locus meets every nonempty coordinate chart.

It remains to construct the asserted rational isomorphism.  An
automorphism of the normalization has the form
\begin{equation}\label{part6:hr:normal-aut}
 B(z)=\begin{pmatrix}U&C_0+zC_1\\0&W\end{pmatrix},\quad
 B_0=\begin{pmatrix}U&C_0\\0&W\end{pmatrix},\quad
 B_\infty=\begin{pmatrix}U&C_1\\0&W\end{pmatrix},
\end{equation}
where \(U\in GL_p\), \(W\in GL_s\).
This group has dimension \(k^2\) and acts on clutches by
\(G\mapsto B_\infty G B_0^{-1}\); it preserves the determinant.
The stabilizer of a simple clutch is precisely \(\C^*\), so its
orbit is open in the irreducible fixed-determinant variety of
dimension \(k^2-1\).  Any two such open orbits intersect and are
therefore equal.  In particular every simple \(G_a\) is isomorphic
to \(G_0\).

Choose \(S=S(a)\) rationally by inverting a nonzero row minor.
The equation
\begin{equation}\label{part6:hr:hom-system}
 B_\infty G_a=G_0 B_0
\end{equation}
is a homogeneous linear system in the \(k^2\) entries in
\eqref{part6:hr:normal-aut}.  On the simple locus its solution space has
dimension one, and every nonzero solution is an isomorphism.
Choose a nonzero maximal cofactor and normalize a corresponding
entry.  Cramer's rule then supplies \(B\) rationally on a nonempty
open set.  In particular the infinity-fiber map
\begin{equation}\label{part6:hr:rational-frame}
 T(a)=B_\infty(a)S(a)^{-1}
\end{equation}
is rational.  The only root chosen in the construction was the
fixed constant \(\zeta\).
\end{proof}

\subsection{Connections in the rational frame}

The preceding rational choice also gives a useful compatibility
with differentiation.  The following statement fixes the precise
principal-part conditions needed for this use.

\begin{corollary}\label{part6:hr:horizontal-frame}
Let \(K\) be the rational function field of a parameter open set on
which \eqref{part6:hr:hom-system} has the chosen solution, and let \(\delta\)
be a \(\C\)-derivation of \(K\).  Suppose that
\[
 X(z)=H+\sum_{\mu=1}^s\frac{t_\mu}{z-t_\mu}v_\mu a_\mu,
 \qquad a_\mu v_\mu=0,
\]
satisfies
\[
 X(\infty)=\Lambda X(0)\Lambda^{-1},\qquad
 a_\mu X_{\rm reg}(t_\mu)-\delta(a_\mu)\in K a_\mu
 \quad(1\leq\mu\leq s).
\]
Then there is \(\gamma\in K\) such that
\[
 TH-\delta(T)=\gamma T.
\]
Consequently, for every matrix \(K_j\) satisfying
\(\delta K_j=[K_j,H]\), the matrix \(\widehat K_j=TK_jT^{-1}\)
satisfies \(\delta\widehat K_j=0\).  This rational change preserves
the characteristic polynomial of every \(K_j\).
\end{corollary}

\begin{proof}
Near \(t_\mu\), a section of \(F_a\) is a regular column \(u(z)\)
with \(a_\mu u(t_\mu)=0\).  The polar part of \(Xu\) is zero there.
Moreover \(a_\mu v_\mu=0\) and the regular-part condition give
\[
 a_\mu(\delta u+Xu)(t_\mu)
 =\bigl(a_\mu X_{\rm reg}(t_\mu)-\delta a_\mu\bigr)u(t_\mu)=0.
\]
Thus \(\delta+X\) preserves the family of Hecke kernels; the node
equation says that it respects their gluing.  Conjugating by the
bundle isomorphism \(B(z)P_a(z)^{-1}\) transports this operator to
the fixed bundle of clutch \(G_0\).  Its difference from \(\delta\)
is a regular global endomorphism of that bundle, hence a scalar.
At infinity this is
\(THT^{-1}-\delta(T)T^{-1}=\gamma I\).
Differentiating \(TK_jT^{-1}\) and substituting this equality and
\(\delta K_j=[K_j,H]\) gives zero.  The characteristic-polynomial
assertion follows from conjugation.
\end{proof}

\section{Two spectral rows and projective section coordinates}
\label{part6:bridge:section}

Fix pairwise distinct numbers
\(\lambda_1,\ldots,\lambda_N\in\C^*\) and distinct
\(t_1,t_2\in\C^*\), and put
\[
 s(a,b)=\frac{a+b}{2(a-b)},\qquad
 \sigma=s(t_1,t_2),\qquad
 \alpha=\frac12-\sigma=-\frac{t_2}{t_1-t_2},\qquad
 \beta=\frac12+\sigma=\frac{t_1}{t_1-t_2}.
\]
Thus \(\alpha+\beta=1\) and \(\alpha\beta\ne0\).
All these parameters are fixed complex numbers.

The effective row and column diagonal quotient of a two-by-\(N\)
matrix \(X=(x_{\mu i})\) has rational coordinates
\[
 u_1=1,\qquad
 u_i=\frac{x_{2i}x_{11}}{x_{1i}x_{21}},\quad 2\leq i\leq N.
\]
Consider the row and column biderivation
\begin{equation}\label{part6:bridge:entry-bracket}
 \{x_{\mu i},x_{\nu j}\}
   =\bigl(s(t_\mu,t_\nu)-s(\lambda_i,\lambda_j)\bigr)
                  x_{\mu j}x_{\nu i},
\end{equation}
where the first summand is zero for \(\mu=\nu\), and the second
is zero for \(i=j\).  We use this biderivation on functions invariant
under row and column scaling.  On the coordinates above it is
\begin{align}
 \{u_i,u_j\}_{\mathrm{nat}}
   ={}&\sigma(u_i-1)(u_j-1)(u_i-u_j)
       +s(\lambda_i,\lambda_j)(u_i-u_j)^2\notag\\
     &+u_j s(\lambda_1,\lambda_i)(1-u_i)^2
       -u_i s(\lambda_1,\lambda_j)(1-u_j)^2,
       \qquad i,j\geq2.                         \label{part6:bridge:native}
\end{align}
Indeed, after making the first row equal to \(\mathbf1\), the
ratios of the second row to the first have representative bracket
\begin{equation}\label{part6:bridge:raw}
 \mathscr P_{ij}
   =\sigma(u_j^2-u_i^2)
           +s(\lambda_i,\lambda_j)(u_i-u_j)^2,
 \qquad \mathscr P_{ii}=0.
\end{equation}
Applying the quotient rule to \(u_i/u_1\) gives
\eqref{part6:bridge:native}.  The bracket on the invariant field is Poisson;
this also follows from the explicit identification below.

\begin{theorem}\label{part6:bridge:section-field}
Let \(V\) be the section space in Proposition~\ref{part6:geo:sections},
with its endpoint normalization \eqref{part6:geo:pair}.  Set
\[
 \kappa=-\lambda_1\alpha\beta
       =\frac{\lambda_1t_1t_2}{(t_1-t_2)^2},
 \qquad \rho^2=\kappa,
\]
where one square root \(\rho\in\C^*\) is fixed.  Define
\begin{equation}\label{part6:bridge:z-change}
 z_i=\frac{\lambda_1-\lambda_i}{u_i-1}
                                  +\lambda_1\beta-\alpha\lambda_i,
 \qquad
 u_i=1+\frac{\lambda_1-\lambda_i}
                        {z_i-\lambda_1\beta+\alpha\lambda_i},
 \quad 2\leq i\leq N.
\end{equation}
There is a birational map
\[
 \Phi:\bigl(\C^{N-1},\{\ ,\ \}_{\mathrm{nat}}\bigr)
       \dashrightarrow
       \bigl(\mathbb P(V),N^{-1}\{\ ,\ \}_{\mathrm c}\bigr)
\]
specified by
\begin{equation}\label{part6:bridge:interpolation}
 \frac{B(\lambda_i)}{A(\lambda_i)}=\frac{z_i}{\rho},
          \qquad 2\leq i\leq N.
\end{equation}
Here the bracket on the target is the projectivization of the coefficient
bracket \eqref{part6:geo:coefficient-bracket}.  Thus \(\Phi\) is
anti-Poisson for the section bracket convention of
Proposition~\ref{part6:geo:poisson}.

For every prescribed choice of the distinct nonzero spectral parameters,
the map and its inverse restrict to isomorphisms of nonempty Zariski
open subsets.  The inverse in \eqref{part6:bridge:interpolation} is obtained
by maximal cofactors of its \((N-1)\)-by-\(N\) coefficient matrix.
\end{theorem}

\begin{proof}
First put
\(y_i=(\lambda_1-\lambda_i)/(u_i-1)\).
Substitution in \eqref{part6:bridge:native}, keeping all four summands, gives
\begin{align*}
 \{y_i,y_j\}_{\mathrm{nat}}
  ={}&\frac{(y_i-y_j)(\lambda_jy_i-\lambda_i y_j)}
                   {\lambda_i-\lambda_j}\\
     &+(\lambda_1\beta+\alpha\lambda_i)y_j
                  -(\lambda_1\beta+\alpha\lambda_j)y_i.
\end{align*}
Replacing \(y_i\) by \(z_i-\lambda_1\beta+\alpha\lambda_i\) cancels the linear
terms and gives
\begin{equation}\label{part6:bridge:z-bracket}
 \{z_i,z_j\}_{\mathrm{nat}}
   =\frac{(z_i-z_j)(\lambda_jz_i-\lambda_i z_j)}
                    {\lambda_i-\lambda_j}
          +\kappa(\lambda_i-\lambda_j).
\end{equation}

Write \(w(t)=B(t)/A(t)\).  The quotient rule and
\eqref{part6:geo:coefficient-bracket} give
\begin{equation}\label{part6:bridge:w-bracket}
 \{w(t),w(v)\}_{\mathrm c}
 =N\left((t-v)
       +\frac{(w(t)-w(v))(v w(t)-t w(v))}{t-v}\right).
\end{equation}
The terms containing \(A'\) or \(B'\) cancel in the
quotient rule, as do the two contributions with coefficient \(m+1\).
The remaining mixed contribution is
\[
 N(w(v)-w(t))\frac{\mathscr K(t,v)}{A(t)A(v)},
 \qquad
 \frac{\mathscr K(t,v)}{A(t)A(v)}
       =\frac{v w(t)-t w(v)}{v-t},
\]
which proves \eqref{part6:bridge:w-bracket}.  Since \(\rho^2=\kappa\),
\eqref{part6:bridge:z-bracket} and \eqref{part6:bridge:w-bracket} agree under
\eqref{part6:bridge:interpolation}, with the factor \(N^{-1}\) displayed
in the statement.

We prove the birational assertion for every fixed spectral set
through the following interpolation fact. Let \(\mu_1,\ldots,\mu_{2m}\) be any
distinct nonzero points.  The rational evaluation map
\begin{equation}\label{part6:bridge:eval-map}
 \mathbb P(V)\dashrightarrow(\mathbb P^1)^{2m},
 \qquad [A,B]\longmapsto
       \bigl([B(\mu_i):A(\mu_i)]\bigr)_i
\end{equation}
is birational.  Given target values \([p_i:q_i]\), its inverse, when
defined, is the projective kernel of the linear system
\[
 q_iB(\mu_i)-p_iA(\mu_i)=0,\qquad 1\leq i\leq2m.
\]
We exhibit a point at which this system has rank \(2m\) and its
kernel has no common zero at any \(\mu_i\).

Put \(D(t)=\prod_i(t-\mu_i)\) and \(r_0=-D(0)^{-1}\).
Choose a subset \(I\) of \(m\) evaluation points avoiding \(r_0\)
if \(r_0\) is an evaluation point, and let \(J\) be its complement.
Such a choice is always possible.  Set
\[
 P_I(t)=\prod_{i\in I}(t-\mu_i),\qquad
 P_J(t)=\prod_{j\in J}(t-\mu_j).
\]
Prescribe the value \(\infty\) at the points in \(I\) and the
value \(0\) at the points in \(J\).  The solutions have the form
\[
 A=aP_I,\qquad B=(bt+c)P_J.
\]
The endpoint conditions \(B(0)=A_m\) and \(B_{m+1}=A(0)\)
force
\[
 b=aP_I(0),\qquad c=\frac{a}{P_J(0)}.
\]
Thus the kernel is exactly one-dimensional.  For \(a=1\),
\[
 A=P_I,\qquad
 B=\bigl(P_I(0)t+P_J(0)^{-1}\bigr)P_J.
\]
The additional root of \(B\) is precisely \(r_0\), which was
excluded from \(I\).  Hence \(A\) and \(B\) have no common root;
in particular, none of the evaluation pairs vanishes.  Full row rank
and this nonvanishing persist on an open neighborhood in
\((\mathbb P^1)^{2m}\).  That neighborhood meets the dense chart of
finite evaluation values.  On this nonempty open, maximal cofactors
give a regular projective kernel, and evaluation and kernel formation
are inverse.  This proves \eqref{part6:bridge:eval-map} for every fixed
choice of the \(\mu_i\).

Apply this fact to \(\mu_i=\lambda_{i+1}\), and intersect with
the nonempty domain of \eqref{part6:bridge:z-change}.  More explicitly, in
the finite target chart let \(M(w)\) be the coefficient matrix of
\(B(\lambda_i)-w_iA(\lambda_i)\).  Its columns, in the order
\(a_0,\ldots,a_m,b_1,\ldots,b_m\), have row
\[
 (\lambda_i^{m+1}-w_i,
  -w_i\lambda_i,\ldots,-w_i\lambda_i^{m-1},
  1-w_i\lambda_i^m,
  \lambda_i,\ldots,\lambda_i^m).
\]
Use the open where \(\operatorname{rank}M(w)=N-1\), its cofactor
kernel satisfies \(A(\lambda_i)\ne0\), and the denominators in
\eqref{part6:bridge:z-change} are nonzero.  Its inverse image is the required
open in \(\mathbb P(V)\).  The Poisson identity established above
then holds on the function fields.  Finally,
Proposition~\ref{part6:geo:poisson} identifies
\(N^{-1}\{\ ,\ \}_{\mathrm c}\) with the negative of the section
bracket.
\end{proof}

\begin{remark}\label{part6:bridge:scale}
The target of Theorem~\ref{part6:bridge:section-field} is the projective
section space, of dimension \(N-1\).  The endpoint conditions remove
two coefficients from the unrestricted polynomial-pair space, and the
common scalar is removed by projectivization.  The choice of \(\rho\)
is a choice of a complex constant on each fixed parameter fiber.  Over
a rational field of varying parameters, the same normalized formulas
are instead defined after adjoining a square root of \(\kappa\).
\end{remark}

\begin{lemma}\label{part6:bridge:symplectic}
The bracket \eqref{part6:bridge:native} is generically symplectic for every
choice of the prescribed spectral parameters.  Its rational Poisson
center is \(\C\).
\end{lemma}

\begin{proof}
Partition \(\{2,\ldots,N\}\) into sets \(I,J\) of size \(m\),
and evaluate its Poisson matrix at
\(u_i=1\) for \(i\in I\) and \(u_j=0\) for \(j\in J\).
The two diagonal blocks vanish.  The cross block is
\[
 C_{ij}=s(\lambda_i,\lambda_j)-s(\lambda_1,\lambda_j)
   =\frac{\lambda_j(\lambda_1-\lambda_i)}
           {(\lambda_i-\lambda_j)(\lambda_1-\lambda_j)}.
\]
It is a Cauchy matrix multiplied on both sides by invertible diagonal
matrices.  Its determinant is nonzero since all the \(\lambda_i\)
are distinct and nonzero.  The full Poisson matrix has the form
\(\left(\begin{smallmatrix}0&C\\-C^{\mathsf t}&0\end{smallmatrix}\right)\)
and determinant \((\det C)^2\ne0\).  A central rational function
therefore has zero differential on a dense open, and hence is constant.
\end{proof}

\subsection{A cluster structure on a projective affine chart}
\label{part6:bridge:projective-cluster}

The birational map above also transports a cluster structure on an
affine chart of \(\mathbb P(V)\).  The following construction uses
the degree-one coordinate \(f_1=a_m\).

\begin{theorem}\label{part6:bridge:dehomogenized-upper}
On \(\mathbb P(V)\cap D(a_m)\), put
\[
 \bar f_i=\frac{f_i}{f_1^i}\quad(2\leq i\leq r),
 \qquad \bar h=\frac{h}{f_1^N}.
\]
Let \(\mathcal B\) be the submatrix of \(\widetilde B_m\) with
rows \(2,\ldots,N\) and columns \(2,\ldots,r\).
There is an ordinary upper cluster structure with mutable variables
\(\bar f_2,\ldots,\bar f_r\), polynomial frozen variable \(\bar h\),
and exchange matrix \(-\mathcal B\).  Its upper algebra is
\begin{equation}\label{part6:bridge:projective-ring}
 \bigl(S[f_1^{-1}]\bigr)_0
  =\C\left[\frac{a_0}{a_m},\ldots,\frac{a_{m-1}}{a_m},
             \frac{b_1}{a_m},\ldots,\frac{b_m}{a_m}\right].
\end{equation}
The subscript denotes ordinary homogeneous degree zero.

Let \(\Lambda\) be the log-canonical form of
Lemma~\ref{part6:qt:compatibility}.  In the order \(2,\ldots,N\), the
coefficient Poisson form of this seed is
\begin{equation}\label{part6:bridge:projective-lambda}
 \bar\Lambda_{ij}
     =\Lambda_{ij}-j\Lambda_{i1}-i\Lambda_{1j},
 \qquad
 (-\mathcal B)^{\mathsf t}\bar\Lambda
       =N(I_{r-1}\mid0).
\end{equation}
Consequently the pullback through Theorem~\ref{part6:bridge:section-field}
is a compatible seed in the complete native residual Poisson field,
with compatibility diagonal equal to one.
\end{theorem}

\begin{proof}
The initial degree vector is \(\mathbf d=(1,2,\ldots,N)\), and
\(\mathbf d\widetilde B_m=0\), either by the displayed exchange
matrix or by homogeneity of the exchanges.  Freeze \(f_1\), keeping
it invertible, and mutate only in directions \(2,\ldots,r\).
Every resulting exchange is homogeneous.  If a mutable variable has
degree \(d\), divide it by \(f_1^d\).  The two exchange monomials
have equal degree, so this substitution removes their common power of
\(f_1\).  It gives exactly the exchanges obtained by deleting the
first row and first column.  Since mutation of the retained rows and
columns does not use the deleted column, this remains true after every
finite sequence of the retained mutations.  The initial normalized
variables are algebraically independent and generate the degree-zero
function field: the original \(f_1,\ldots,f_N\) are rational
coordinates, and \(f_1\) has degree one.

Set \(v_i=e_i-i e_1\) for \(2\leq i\leq N\).  For the \(k\)-th
column \(\widetilde b_k\), \(k\geq2\), homogeneity gives
\[
 \widetilde b_k=\sum_{i=2}^N (\widetilde b_k)_i v_i.
\]
Lemma~\ref{part6:qt:compatibility} therefore gives
\[
 \sum_{j=2}^N\Lambda(v_i,v_j)\mathcal B_{jk}
   =\Lambda(v_i,\widetilde b_k)=N\delta_{ik},
 \qquad 2\leq i\leq N,\quad 2\leq k\leq r.
\]
This proves \eqref{part6:bridge:projective-lambda}; in particular,
\(\mathcal B\) has full column rank.  Notice that full column rank
is a property of the extended matrix, even though its principal part
has odd size.

We prove the assertion about the upper algebra, including its polynomial
frozen coordinate.  The mixed charts of Proposition~\ref{part6:cl:charts},
restricted to \(D(f_1)\), need only the initial chart and the neighbors
in directions \(2,\ldots,r\): a height-one prime of \(S[f_1^{-1}]\)
outside the initial chart contains some \(f_i\), \(i\geq2\), and
is covered by the corresponding neighbor.  Their chart rings are
graded.  Taking degree zero commutes with their finite intersection,
and each degree-zero chart is the Laurent ring of the corresponding
normalized seed.  Thus, if \(\bar L_0,\bar L_2,\ldots,\bar L_r\)
are these mixed Laurent rings,
\begin{equation}\label{part6:bridge:finite-projective-upper}
 \bigl(S[f_1^{-1}]\bigr)_0
      =\bar L_0\cap\bar L_2\cap\cdots\cap\bar L_r.
\end{equation}
Equivalently, the scalar quotient of each homogeneous chart is its
degree-zero chart, and their complement in the affine space
\eqref{part6:bridge:projective-ring} has codimension at least two.

After inverting \(\bar h\), the full-column-rank upper-bound
invariance theorem \cite[Proposition 1.8 and Corollary 1.9]{part6:BFZ2005}
identifies the finite intersection in
\eqref{part6:bridge:finite-projective-upper} with the intersection over
all retained mutation words.  The element \(\bar h\) is prime in
\eqref{part6:bridge:projective-ring}: this follows by localizing the prime
\(h\) at \(f_1\) and using \(h=f_1^N\bar h\).
Initially the mutable variables have valuation zero along \(\bar h\)
and algebraically independent residues.  These assertions persist under
mutation.  Indeed, reduce an exchange
\[
 x_kx_k'=\bar h^aM_++\bar h^bM_-,\qquad
                  \min(a,b)=0,
\]
modulo \(\bar h\).  If \(a=b=0\), the two monomials are distinct
because the extended column is nonzero and its frozen entry is zero.
If the principal column is zero, full extended rank forces the frozen
entry to be nonzero, and exactly one monomial survives.  In either case
the surviving polynomial is nonzero in the residue field, and the same
equation rationally recovers the old residue from the new one.  Hence
the nonnegative part of each fully Laurent chart for this valuation is
exactly the chart with polynomial frozen coordinate \(\bar h\).
Intersecting the inverted upper algebra with this valuation ring proves
\eqref{part6:bridge:projective-ring}.

Finally, scaling the bracket by \(N^{-1}\) scales
\eqref{part6:bridge:projective-lambda} by the same factor, and
Theorem~\ref{part6:bridge:section-field} gives the asserted native pullback.
\end{proof}

\begin{example}\label{part6:bridge:degree-three-chart}
For \(m=1\), the projective chart has one mutable variable and one
polynomial frozen variable:
\[
 x=\bar f_2=\frac{b_1}{a_1}-\left(\frac{a_0}{a_1}\right)^2,
 \qquad h_0=\bar h,
 \qquad xx'=1+h_0,
 \qquad x'=\frac{a_0}{a_1}.
\]
Thus its upper algebra is \(\C[x,x']\), with
\(h_0=xx'-1\).  This dehomogenization differs from setting \(h=1\),
which gives the cyclic Cox cover in Corollary~\ref{part6:cl:cox-upper}.
\end{example}

\section{Fixed-spectrum matrices and the two-row connection}
\label{part6:bridge:attachments}

Fix \(k\geq1\) regular semisimple conjugacy classes
\(\mathcal O_1,\ldots,\mathcal O_k\subset GL_N(\C)\), with prescribed
nonzero spectra.  The two-row reduction retains one full matrix in each
class.  We first specify its Poisson structure and then construct a
rational change of frame that separates every matrix from the section
coordinates.

Let \(e_1,\ldots,e_N\) be the standard columns and put
\(E_{ab}=e_ae_b^{\mathsf t}\) for \(1\leq a,b\leq N\).
For matrix variables \(K_j\), write
\[
 \operatorname{ad}_j(X)K_j=[K_j,X],\qquad
 \operatorname{ad}_{\mathrm{diag}}=\sum_j\operatorname{ad}_j.
\]
For a matrix \(K\), define
\[
 \mathcal A(K)_{ab,cd}
       =\frac{\delta_{ad}(K^2)_{cb}-\delta_{cb}(K^2)_{ad}}2.
\]
The ordered fusion bivector is
\begin{equation}\label{part6:bridge:fusion}
 \Pi_{\mathrm{fus}}
   =\sum_{j=1}^k\mathcal A(K_j)
      -\frac12\sum_{j<l}\sum_{a,b=1}^N
              \operatorname{ad}_j(E_{ab})
                   \wedge\operatorname{ad}_l(E_{ba}).
\end{equation}
Here and below \(X\wedge Y=X\otimes Y-Y\otimes X\).
Put \(\Lambda_0=\operatorname{diag}(\lambda_1,\ldots,\lambda_N)\)
and let \(\mathbf1\) denote the row of ones.  Define
\begin{equation}\label{part6:bridge:S-lambda}
 S_\lambda
  =\sum_{a<b}s(\lambda_a,\lambda_b)
       (E_{ab}-E_{bb})\wedge(E_{ba}-E_{aa})
       -\frac12\sum_a(e_a\mathbf1)\wedge E_{aa}.
\end{equation}
For a rational function \(f=f(u_2,\ldots,u_N)\), extend \(f\) to a
homogeneous function of degree zero in \(u_1,\ldots,u_N\).
At \(u_1=1\), let \(F_c\) denote its partial derivatives.  Explicitly,
\[
 F_1=-\sum_{a=2}^N u_a\frac{\partial f}{\partial u_a},
 \qquad F_a=\frac{\partial f}{\partial u_a}\quad(a\geq2),
 \qquad \sum_cu_cF_c=0.
\]
Set
\begin{align}
 \mathcal H_c={}&\frac12e_c(u-u_c\mathbf1)-\sigma\operatorname{diag}(u)
       +\sum_{i\ne c}s(\lambda_c,\lambda_i)(u_i-u_c)
                                      (E_{ci}-E_{ii}),\notag\\
 \mathcal H_f={}&\sum_cF_c\mathcal H_c.             \label{part6:bridge:H}
\end{align}

\begin{proposition}\label{part6:bridge:matrix-model}
The function field
\[
 \C(u_2,\ldots,u_N)
          \bigl(\mathcal O_1\times\cdots\times\mathcal O_k\bigr)
\]
has the two-row reduced Poisson bracket determined by
\eqref{part6:bridge:native} and
\begin{equation}\label{part6:bridge:coupled-bracket}
 \{K_j,f\}=[K_j,\mathcal H_f],\qquad
 \Pi_{KK}
    =\Pi_{\mathrm{fus}}
           +\operatorname{ad}_{\mathrm{diag}}(S_\lambda).
\end{equation}
It is birational to the quotient of
\[
 \mathcal C_t\times\operatorname{Mat}_{2,N}
             \times\mathcal C_\lambda
             \times\mathcal O_1\times\cdots\times\mathcal O_k
\]
by \(GL_2\times GL_N\), where \(\mathcal C_t\) and
\(\mathcal C_\lambda\) have spectra \((t_1,t_2)\) and
\((\lambda_1,\ldots,\lambda_N)\), respectively, and the quotient has
the ordered fusion structure described in the proof.  Its dimension is
\[
 kN(N-1)+(N-1).
\]
\end{proposition}

\begin{proof}
Let the rectangular matrix be \(A\), and use the actions
\[
 L_A(X)A=-XA,\qquad R_A(Y)A=AY.
\]
The zero bivector on \(\operatorname{Mat}_{2,N}\) is quasi-Poisson
for these two commuting actions with the trace forms.  This assertion
can be checked in coordinates: for the coordinate \(a_{\mu i}\),
the trace-dual infinitesimal action covectors are
\[
 J_N(da_{\mu i})=e_i\,\operatorname{row}_\mu A,\qquad
 J_2(da_{\mu i})=-(\operatorname{col}_i A)e_\mu^{\mathsf t}.
\]
For three coordinates, the trace of the commutator contraction on the
\(N\)-side is
\[
 a_{\mu j}a_{\nu l}a_{\rho i}
       -a_{\mu l}a_{\rho j}a_{\nu i},
\]
and the \(2\)-side gives its negative.  Their Cartan trivectors
therefore cancel.

At the \(N\)-vertex fuse the factors in the order
\(\mathcal C_\lambda,A,\mathcal O_1,\ldots,\mathcal O_k\), and at
the \(2\)-vertex fuse \(\mathcal C_t,A\).  The fusion convention is
\(-\frac12\sum\rho_1(E_{ab})\wedge\rho_2(E_{ba})\).
Thus, if the spectral matrices are \(C,T\), and the attachment
matrices before normalization are \(B_j\), the bivector is
\begin{align*}
 &\mathcal A(C)+\mathcal A(T)+\Pi_{\mathrm{fus}}(B)\\
 &\quad+\frac12\sum_{a,b}\operatorname{ad}_{B}(E_{ab})
                                     \wedge R_A(E_{ba})
       -\frac12\sum_{a,b}\operatorname{ad}_{C}(E_{ab})
                                     \wedge D_N(E_{ba})\\
 &\quad-\frac12\sum_{\mu,\nu}
              \operatorname{ad}_{T}(E_{\mu\nu})
                                     \wedge L_A(E_{\nu\mu}),
\end{align*}
where \(D_N\) acts simultaneously on \(B_1,\ldots,B_k,A\).
Fusion and passage to invariant functions give a Poisson bracket.
Concretely, the fusion identity is
\cite[Proposition 5.1, equation (18)]{part6:AKSM2002}; the quotient
calculation uses that the resulting Cartan trivector annihilates
invariant one-forms, as in the beginning of Section 6 of that paper.
These are identities of Schouten brackets and invariant trace tensors,
so the same calculation applies to the present complex algebraic
actions and their invariant rational functions.

Diagonalize \(C\) and \(T\) in their prescribed eigenvalue orders.
This is a rational operation on a dense open: for each fixed
eigenvalue, apply its polynomial spectral projector to a fixed vector,
and normalize one nonzero coordinate.  The remaining groups are
their diagonal centralizers.  For an invariant extension of a function
on this slice, the off-diagonal derivatives are
\[
 \frac{\partial F}{\partial C_{ab}}
       =-\frac{D_N(E_{ab})f}{\lambda_a-\lambda_b},
 \qquad
 \frac{\partial F}{\partial T_{\mu\nu}}
       =-\frac{L_A(E_{\mu\nu})f}{t_\mu-t_\nu}.
\]
At a diagonal matrix \(Z=\operatorname{diag}(z)\), the relevant
entry of its class bivector is
\(\mathcal A(Z)_{ab,ba}=(z_b^2-z_a^2)/2\).  Consequently its
contribution to the slice is
\[
 \frac{(z_b^2-z_a^2)/2}{(z_a-z_b)(z_b-z_a)}
       =s(z_a,z_b).
\]
The two fusion terms involving the spectral matrices vanish on
invariant pairs, because the trace Casimir is symmetric.  The remaining
slice tensor is therefore
\begin{equation}\label{part6:bridge:slice-tensor}
 \Pi_{\mathrm{fus}}(B)
   +\frac12\sum_{a,b}\operatorname{ad}_{B}(E_{ab})
                                  \wedge R_A(E_{ba})
   +L_A(R_t)+D_N(R_\lambda),
\end{equation}
where \(R_z=\sum_{a<b}s(z_a,z_b)E_{ab}\wedge E_{ba}\).

Write the rows of \(A\) as \(r^{(1)},r^{(2)}\).  On \(r_i^{(1)}\ne0\), let
\[
 D_r=\operatorname{diag}(r_i^{(1)}),\qquad
 K_j=D_rB_jD_r^{-1},\qquad u_i=r_i^{(2)}/r_i^{(1)}.
\]
The residual row scaling makes \(u\) projective; on \(u_1\ne0\)
normalize \(u_1=1\).  These operations give a rational inverse to
the quotient description, and every \(K_j\) retains its prescribed
characteristic polynomial.

The normalized tensor follows directly from
\eqref{part6:bridge:slice-tensor}.  The column field \(E_{ab}\) acts on
the normalized matrices as
\[
 K_j\longmapsto[K_j,E_{ab}-E_{bb}].
\]
The derivative of \(D_r\) in the mixed fusion term contributes
\(-\frac12\sum_a(e_a\mathbf1)\wedge E_{aa}\).
These are exactly the two terms of \(S_\lambda\).
For the bracket with a residual coordinate \(u_c\), the mixed fusion
term contributes
\[
 \frac12[K_j,e_c(u-u_c\mathbf1)].
\]
The row spectral term contributes
\([K_j,-\sigma\operatorname{diag}(u)]\), and the column term
contributes
\[
 \left[K_j,\sum_{i\ne c}s(\lambda_c,\lambda_i)(u_i-u_c)
                              (E_{ci}-E_{ii})\right].
\]
Their contraction with the homogeneous gradient of \(f\) gives
\eqref{part6:bridge:H}.  Terms proportional to \(u_c\), with a common
matrix independent of \(c\), vanish by \(\sum u_cF_c=0\).
The residual-residual calculation is
\eqref{part6:bridge:raw} followed by projectivization.  This proves
\eqref{part6:bridge:coupled-bracket}.  The displayed dimension follows
from these rational coordinates.
\end{proof}

\subsection{An explicit rational frame}
\label{part6:bridge:frame-subsection}

Write \(\delta_f g=\{g,f\}_{\mathrm{nat}}\).  The projective
Hamiltonian vector field on the row \(u=(1,u_2,\ldots,u_N)\) is
\begin{equation}\label{part6:bridge:projective-vector-field}
 V_f=\sum_c\mathscr P_{1c}F_c,\qquad
 \delta_fu_i=\sum_c\mathscr P_{ic}F_c-u_iV_f.
\end{equation}
In particular, \(\delta_fu_1=0\).  For a row \(v\), define
\[
 \mathcal D_fv=v\mathcal H_f-\delta_fv.
\]
This operator satisfies
\(\mathcal D_f(av)=a\mathcal D_fv-(\delta_fa)v\).
For every integer \(j\), put
\[
 \mathsf a_j=\sum_c\lambda_c^jF_c,\qquad
 \mathsf b_j=\sum_c\lambda_c^ju_cF_c,\qquad
 \mathsf c_j=\sum_c\lambda_c^ju_c^2F_c.
\]
Thus \(\mathsf b_0=0\).  Define two-by-\(N\) matrices
\[
 U_j=\begin{pmatrix}\mathbf1\Lambda_0^j\\u\Lambda_0^j\end{pmatrix},
\quad
 R_+=\begin{pmatrix}0&\alpha\mathsf a_0\\
                  -\beta\mathsf c_0&V_f\end{pmatrix},
\quad
 S_j=\begin{pmatrix}-\mathsf b_j&\mathsf a_j\\
                   -\mathsf c_j&\mathsf b_j\end{pmatrix}.
\]
Also put
\[
 D=\operatorname{diag}(-\beta,\alpha),\qquad
 R_-=DR_+D^{-1}
      =\begin{pmatrix}0&-\beta\mathsf a_0\\
                    \alpha\mathsf c_0&V_f\end{pmatrix}.
\]

\begin{lemma}\label{part6:bridge:krylov-identities}
For every rational projective Hamiltonian \(f\),
\begin{align}
 \mathcal D_fU_j
     &=R_+U_j+\sum_{h=1}^jS_hU_{j-h},
                              &&j\geq0,\label{part6:bridge:krylov-positive}\\
 \mathcal D_fU_{-j}
     &=R_-U_{-j}-\sum_{h=1}^{j-1}S_{-h}U_{-(j-h)},
                              &&j\geq1.\label{part6:bridge:krylov-negative}
\end{align}
\end{lemma}

\begin{proof}
For any fixed function \(\phi\) on the labeled spectral values, let
\[
 P(\phi)=(\phi(\lambda_i))_i,\qquad
 Q(\phi)=(u_i\phi(\lambda_i))_i.
\]
Expand \(\mathcal H_f\) using \eqref{part6:bridge:H}.  The identity
\(\frac12+s(\lambda_c,\lambda_i)
   =\lambda_c/(\lambda_c-\lambda_i)\), together with
\(\mathsf b_0=0\), gives
\begin{align*}
 (\mathcal D_fP(\phi))_i
    &=\alpha\mathsf a_0u_i\phi_i
      +\sum_{c\ne i}F_c(u_i-u_c)
               \frac{\lambda_c(\phi_c-\phi_i)}{\lambda_c-\lambda_i},\\
 (\mathcal D_fQ(\phi))_i
    &=-\beta\mathsf c_0\phi_i+V_fu_i\phi_i
      +\sum_{c\ne i}u_cF_c(u_i-u_c)
               \frac{\lambda_c(\phi_c-\phi_i)}{\lambda_c-\lambda_i}.
\end{align*}
In the second identity the term \(V_fQ(\phi)\) is exactly the
projective correction from \eqref{part6:bridge:projective-vector-field}.
For \(\phi(z)=z^j\), use
\[
 \frac{\lambda_c(\lambda_c^j-\lambda_i^j)}
             {\lambda_c-\lambda_i}
       =\sum_{h=1}^j\lambda_c^h\lambda_i^{j-h}.
\]
This gives \eqref{part6:bridge:krylov-positive}.  For \(\phi(z)=z^{-j}\),
use
\[
 \frac{\lambda_c(\lambda_c^{-j}-\lambda_i^{-j})}
             {\lambda_c-\lambda_i}
       =-\sum_{h=0}^{j-1}\lambda_c^{-h}\lambda_i^{-(j-h)}.
\]
The \(h=0\) term changes \(R_+\) into \(R_-\), and the other terms
give \eqref{part6:bridge:krylov-negative}.
\end{proof}

On a nonempty open there is a unique relation, up to scalar,
\begin{equation}\label{part6:bridge:pade}
 \sum_{j=0}^m c_jU_j=0,\qquad
 c_j=(p_j,q_j),\qquad
 p(\lambda_i)+u_iq(\lambda_i)=0,
\end{equation}
where \(p(t)=\sum_{j=0}^mp_jt^j\) and
\(q(t)=\sum_{j=0}^mq_jt^j\).  We use the rational normalization
\(q_0=1\).  Put
\[
 a=c_m=(p_m,q_m),\qquad
 b=c_0D=(-\beta p_0,\alpha q_0),\qquad
 \Delta=\det\begin{pmatrix}a\\b\end{pmatrix}
        =\alpha p_mq_0+\beta q_mp_0.
\]

\begin{theorem}\label{part6:bridge:full-frame}
For every prescribed set of spectral parameters, there is a nonempty
open in the residual projective space and an explicitly constructed
rational invertible matrix \(T(u)\) such that
\begin{equation}\label{part6:bridge:scalar-gauge}
 T\mathcal H_f-\{T,f\}=\gamma(f)T
\end{equation}
for every rational residual function \(f\).  With \(q_0=1\), the scalar is
\[
 \gamma(f)=V_f-\beta p_0\mathsf a_0.
\]
Consequently the rational change
\begin{equation}\label{part6:bridge:hat-matrices}
 \widehat K_j=T(u)K_jT(u)^{-1},\qquad 1\leq j\leq k,
\end{equation}
preserves every prescribed spectrum and satisfies
\[
 \{\widehat K_j,f\}=0
\]
for every residual rational function.  This change has inverse
\(K_j=T(u)^{-1}\widehat K_jT(u)\).
\end{theorem}

\begin{proof}
We give the open set and the matrix explicitly.  At the specialization
\[
 u_i=\lambda_i^m/\lambda_1^m,
\]
the rows \(U_0,\ldots,U_m\) span the evaluations of the powers
\(0,\ldots,2m\), so they have rank \(N\).  The rows
\(U_0,\ldots,U_{m-1}\) have rank \(2m\).  The unique relation has
\[
 p(t)=-t^m/\lambda_1^m,\qquad q(t)=1.
\]
Thus \(q_0\ne0\) and \(\Delta\ne0\) on a nonempty open.  On that
open the coefficients in \eqref{part6:bridge:pade} are rational, obtained
from maximal cofactors and divided by \(q_0\).

Apply \(\mathcal D_f\) to \eqref{part6:bridge:pade} and use
\eqref{part6:bridge:krylov-positive}.  Since its relation space is
one-dimensional, there is a common scalar \(\gamma(f)\) such that
\begin{equation}\label{part6:bridge:pade-coefficients}
 \delta_fc_j=c_jR_+
         +\sum_{h=1}^{m-j}c_{j+h}S_h-\gamma(f)c_j,
                       \qquad 0\leq j\leq m.
\end{equation}
In particular, \(\delta_fa=aR_+-\gamma a\).  The bottom coefficient
has the same scalar.  To see this explicitly, the relation at the
spectral points and \(\mathsf b_0=0\) give
\begin{equation}\label{part6:bridge:gamma-equality}
 \sum_{h=1}^m c_hS_h
       =(q_0\mathsf c_0,-p_0\mathsf a_0)
       =c_0(R_--R_+).
\end{equation}
For example, the first component of the sum is
\[
 -\sum_cu_cF_c
       \bigl(p(\lambda_c)-p_0
                       +u_c(q(\lambda_c)-q_0)\bigr)
       =q_0\mathsf c_0,
\]
and the second component is \(-p_0\mathsf a_0\).
It follows that
\[
 \delta_fc_0=c_0R_--\gamma c_0,\qquad
 \delta_fb=bR_+-\gamma b.
\]
The second component of the first equation, using \(q_0=1\), gives
the stated formula for \(\gamma\).

Define the following two ordered lists of \(N\) rows:
\begin{align}
 Z^+={}&(bU_0,aU_0,bU_1,aU_1,\ldots,
                         bU_{m-1},aU_{m-1},bU_m),\label{part6:bridge:positive-flag}\\
 Z^-={}&(aD^{-1}U_{-1},bD^{-1}U_{-1},\ldots,
                         aD^{-1}U_{-m},bD^{-1}U_{-m},bU_0).
                                                     \label{part6:bridge:negative-flag}
\end{align}
Let \(G_j^+\) and \(G_j^-\) denote their prefix row spans.
The identities just proved and Lemma~\ref{part6:bridge:krylov-identities}
show that these prefix spaces are invariant under every \(\mathcal D_f\).
On each one-dimensional successive quotient, \(\mathcal D_f\) acts
by the same scalar \(\gamma(f)\).

These full flags are opposite on a nonempty open for every fixed
spectral set.  At the specialization above, their rows, up to nonzero
constant multiples, are evaluations of the powers
\[
 Z^+:\quad m,0,m+1,1,\ldots,2m-1,m-1,2m,
\]
and
\[
 Z^-:\quad -1,m-1,-2,m-2,\ldots,-m,0,m.
\]
For \(1\leq j\leq N-1\) with \(j=2h\), the exponents in the first \(j\) positive rows and
the first \(N-j\) negative rows form the interval
\([h-m-1,m+h-1]\).  For \(j=2h+1\), they form
\([h-m,m+h]\).  In each case there are \(N\) consecutive powers.
Their evaluation determinant is a nonzero monomial in the
\(\lambda_i\) times a Vandermonde determinant.  At \(j=0\), the
negative basis has the powers \(-m,\ldots,m\); at \(j=N\), the
positive basis has the powers \(0,\ldots,2m\).  These are also
Vandermonde bases.  This proves
\begin{equation}\label{part6:bridge:opposite-flags}
 G_j^+\oplus G_{N-j}^-=\C^N,\qquad 0\leq j\leq N,
\end{equation}
on a common nonempty open.

For \(1\leq j\leq N\), form the \((N+1)\)-by-\(N\) matrix \(M_j\)
whose rows are the first \(j\) rows of \(Z^+\), followed by the
first \(N+1-j\) rows of \(Z^-\).  Put
\[
 d_i=(-1)^{i+1}\det(M_j\text{ with row }i\text{ deleted}).
\]
Their alternating-cofactor relation gives
\[
 v_j=\sum_{i=1}^j d_i z_i^+
       =-\sum_{l=1}^{N+1-j}d_{j+l}z_l^-
       \in G_j^+\cap G_{N+1-j}^-.
\]
The coefficient \(d_j\) is nonzero: deleting row \(j\) leaves
the direct-sum basis in \eqref{part6:bridge:opposite-flags} for \(j-1\).
Set \(\tau_j=v_j/d_j\).  This is the unique row on the intersection
line satisfying
\begin{equation}\label{part6:bridge:unit-normalization}
 \tau_j=z_j^+\pmod{G_{j-1}^+}.
\end{equation}
Let \(T\) have rows \(\tau_1,\ldots,\tau_N\).  Relative to the basis
\(Z^+\), this is a lower unitriangular row change; hence \(T\)
is invertible.  Its entries are regular after inverting the
finitely many cofactors and the Padé normalization denominator.

The intersection line is \(\mathcal D_f\)-invariant.  If
\(\mathcal D_f\tau_j=\eta_j(f)\tau_j\), reduction modulo \(G_{j-1}^+\)
and \eqref{part6:bridge:unit-normalization} give
\(\eta_j(f)=\gamma(f)\).  The coefficient of \(z_j^+\) in the
normalization is exactly one, so no logarithmic derivative enters
this comparison.  Therefore every row of \(T\) has the same
character, proving \eqref{part6:bridge:scalar-gauge}.

Finally, the Leibniz rule and \eqref{part6:bridge:coupled-bracket} give
\[
 \{\widehat K_j,f\}
  =\left[\widehat K_j,\,
          T\mathcal H_fT^{-1}-\{T,f\}T^{-1}\right]=0.
\]
Conjugation preserves the characteristic polynomial, and the displayed
inverse is rational.
\end{proof}

\subsection{The transported matrix tensor}
\label{part6:bridge:schur-subsection}

Let \(P=(\{u_a,u_b\}_{\mathrm{nat}})_{a,b=2}^N\) be the
projective Poisson matrix, and put
\[
 \mathcal H_a^{\,0}
       =\mathcal H_{u_a}=\mathcal H_a-u_a\mathcal H_1,
                       \qquad 2\leq a\leq N.
\]
For a matrix \(X\), write \(\pi_0(X)=X-\operatorname{tr}(X)I/N\).
Wedges containing \(I\) have zero adjoint action, so tensors acting
on the matrix variables may be projected by
\(\pi_0\otimes\pi_0\).

\begin{theorem}\label{part6:bridge:schur-tensor}
On the common frame and symplectic open, the complete bracket on the
matrices \(\widehat K_j\) is
\[
 \Pi_{\widehat K\widehat K}
       =\Pi_{\mathrm{fus}}(\widehat K)
                    +\operatorname{ad}_{\mathrm{diag}}(\widehat R),
\]
where
\begin{equation}\label{part6:bridge:Rhat}
 \widehat R
  =(\operatorname{Ad}_T\otimes\operatorname{Ad}_T)
       (\pi_0\otimes\pi_0)
       \left(S_\lambda+
          \frac12\sum_{a,b=2}^N(P^{-1})_{ab}
                    \mathcal H_a^{\,0}\wedge\mathcal H_b^{\,0}\right)
       \in\bigwedge\nolimits^2\mathfrak{sl}_N.
\end{equation}
This tensor is independent of \(u\).  In particular, the change
\eqref{part6:bridge:hat-matrices}, together with
Theorem~\ref{part6:bridge:section-field}, is a birational Poisson product
decomposition of the full two-row matrix field.
\end{theorem}

\begin{proof}
Use local matrix coordinates \(y\), and write the original Poisson
matrix in the block form
\[
 \begin{pmatrix}Q&C\\-C^{\mathsf t}&P\end{pmatrix},
 \qquad C_a(y)=\{y,u_a\}.
\]
If \(J_y,J_u\) are the two Jacobian blocks of \(\widehat y\),
Theorem~\ref{part6:bridge:full-frame} gives
\[
 J_yC+J_uP=0,\qquad J_u=-J_yCP^{-1}.
\]
Substitution into the chain rule yields
\begin{equation}\label{part6:bridge:schur-sign}
 \{\widehat y,\widehat y\}
       =J_y\bigl(Q+CP^{-1}C^{\mathsf t}\bigr)J_y^{\mathsf t}.
\end{equation}
The sign of the correction is positive.  Since
\(C_a=\operatorname{ad}_{\mathrm{diag}}(\mathcal H_a^{\,0})\),
the correction is the adjoint action of
\[
 \frac12\sum_{a,b}(P^{-1})_{ab}
                  \mathcal H_a^{\,0}\wedge\mathcal H_b^{\,0}.
\]
The invariant fusion tensor is preserved by a simultaneous conjugation
with \(u\) held fixed.  Equation~\eqref{part6:bridge:schur-sign} therefore
proves \eqref{part6:bridge:Rhat}.

By Jacobi and \(\{\widehat K_j,u_a\}=0\), every coefficient of the
transported matrix bivector Poisson-commutes with the residual field.
Lemma~\ref{part6:bridge:symplectic} makes that bivector independent of \(u\).
To prove that the traceless tensor itself is independent of \(u\),
apply the same formula with two independent
regular semisimple matrix factors.  The infinitesimal
\(\mathfrak{sl}_N\)-action on either noncentral class is faithful:
its kernel is a Lie ideal, and the action is nonzero.  The mixed
component on the product of the two classes is consequently faithful
on \(\mathfrak{sl}_N\otimes\mathfrak{sl}_N\).
Differentiating \eqref{part6:bridge:Rhat} in any residual direction therefore
gives zero as a tensor.  The formula for \(\widehat R\) is independent
of the number of factors, so this conclusion applies also when \(k=1\).

All opens used here are nonempty opens in the same irreducible residual
space.  The frame open was proved nonempty in
Theorem~\ref{part6:bridge:full-frame}, the symplectic open in
Lemma~\ref{part6:bridge:symplectic}, and the interpolation open in
Theorem~\ref{part6:bridge:section-field}.  Their intersection is nonempty
for every fixed spectral set.  The rational inverse keeps all matrix
coordinates, so the product decomposition has the full stated dimension.
\end{proof}

\section{The two-point Hecke kernel and the boundary tensor}
\label{part6:bridge:hecke-section}

Let \(C\) be the same nodal curve, with normalization coordinate \(z\)
and branches \(0,\infty\).  Let \(E_{\Lambda_0}\) be the degree-zero
rank-\(N\) bundle whose normalization is trivial and whose gluing is
\[
 v(\infty)=\Lambda_0v(0).
\]
For \(u=(1,u_2,\ldots,u_N)\), define the two-point modification
\begin{equation}\label{part6:bridge:hecke-kernel}
 F(u)=\ker\left(E_{\Lambda_0}
       \longrightarrow\C_{t_1}\oplus\C_{t_2}\right),
 \qquad
 v\longmapsto\bigl(\mathbf1v(t_1),u\,v(t_2)\bigr).
\end{equation}
The quotient rows are nonzero, and \(t_1\ne t_2\), so \(F(u)\) is a
vector bundle of rank \(N\) and degree \(-2\).

\begin{theorem}\label{part6:bridge:hecke-simple}
On the locus where \(\mathbf1,u\) are independent,
\[
 \nu^*F(u)\simeq
         \mathcal O^{N-2}\oplus\mathcal O(-1)^2.
\]
Choose columns \(v,w\) and an \(N\)-by-\((N-2)\) matrix \(Z\),
all independent of the normalization coordinate,
such that
\[
\begin{gathered}
 \mathbf1v=1,\quad uv=0,\qquad
 \mathbf1w=0,\quad uw=1,\\
 \operatorname{im}Z=\ker\mathbf1\cap\ker u,\qquad
 S=(Z,v,w)\in GL_N.
\end{gathered}
\]
In this frame the gluing matrix of \(F(u)\) is
\begin{equation}\label{part6:bridge:hecke-clutch}
 G_F=S^{-1}\Lambda_0S
                \operatorname{diag}(I_{N-2},-t_1,-t_2).
\end{equation}
Moreover, there is an isomorphism of vector spaces
\begin{equation}\label{part6:bridge:end-corank}
 \operatorname{End}_C(F(u))/\C I
       \simeq \ker P(u),
\end{equation}
where \(P\) is the projective Poisson matrix in
Theorem~\ref{part6:bridge:schur-tensor}.  In particular \(F(u)\) and its dual
are simple on the nonempty symplectic open.
\end{theorem}

\begin{proof}
The matrix
\[
 S\operatorname{diag}(I_{N-2},z-t_1,z-t_2)
\]
is the injection
\(\mathcal O^{N-2}\oplus\mathcal O(-1)^2\hookrightarrow\mathcal O^N\)
whose two quotient rows are exactly those in \eqref{part6:bridge:hecke-kernel}.
Its endpoint matrices, in the standard local frames, are
\[
 P_0=S\operatorname{diag}(I_{N-2},-t_1,-t_2),
 \qquad P_\infty=S.
\]
The gluing equation \(P_\infty G_F=\Lambda_0P_0\) proves
\eqref{part6:bridge:hecke-clutch}.  These choices can be made rationally in
\(u\).  For example, on \(u_2\ne1\), take
\[
 v=\frac{u_2e_1-e_2}{u_2-1},\qquad
 w=\frac{-e_1+e_2}{u_2-1},\qquad
 Z_i=e_i-v-u_iw\quad(3\leq i\leq N).
\]

We compute every endomorphism.  A global endomorphism of \(F(u)\),
viewed as a rational matrix in the trivial normalization of
\(E_{\Lambda_0}\), has at most simple poles at \(t_1,t_2\) and no
other poles.  At an elementary modification with quotient row \(\ell\),
conjugation by a local frame
\(\operatorname{diag}(z-t,1,\ldots,1)\) shows that the pole coefficient
has the form \(a\ell\), with \(\ell a=0\), and the regular part
preserves the line spanned by \(\ell\).  These conditions are also
sufficient.  Thus every endomorphism has the form
\begin{equation}\label{part6:bridge:end-general}
 X(z)=H+\frac{t_1}{z-t_1}\eta^{(1)}\mathbf1
           +\frac{t_2}{z-t_2}\eta^{(2)}u,
 \qquad \mathbf1\eta^{(1)}=0,\quad u\eta^{(2)}=0.
\end{equation}
The diagonal part of the node equation
\(X(\infty)=\Lambda_0X(0)\Lambda_0^{-1}\) gives
\(\eta^{(1)}=-\operatorname{diag}(u)\eta^{(2)}\).
Write \(\eta=\eta^{(2)}\), so \(u\eta=0\).  Its off-diagonal part gives
\[
 H_{ci}=\frac{\lambda_c}{\lambda_c-\lambda_i}
                        \eta_c(u_i-u_c),\qquad c\ne i.
\]
These are the off-diagonal entries of
\(\mathcal H_\eta=\sum_c\eta_c\mathcal H_c\).

The identities in the proof of Lemma~\ref{part6:bridge:krylov-identities},
with \(\phi=1\), give
\begin{equation}\label{part6:bridge:row-H}
 \mathbf1\mathcal H_\eta
      =\alpha\Bigl(\sum_c\eta_c\Bigr)u,\qquad
 u\mathcal H_\eta
      =(\mathscr P\eta)^{\mathsf t}
           -\beta\Bigl(\sum_cu_c^2\eta_c\Bigr)\mathbf1.
\end{equation}
Consequently the meromorphic matrix
\begin{equation}\label{part6:bridge:principal-parts}
 X_\eta(z)=\mathcal H_\eta
        -\frac{t_1}{z-t_1}\operatorname{diag}(u)\eta\mathbf1
        +\frac{t_2}{z-t_2}\eta u
\end{equation}
has homogeneous node jump and satisfies
\begin{equation}\label{part6:bridge:regular-part-flows}
 \mathbf1X_{\eta,\mathrm{reg}}(t_1)=0,\qquad
 uX_{\eta,\mathrm{reg}}(t_2)=(\mathscr P\eta)^{\mathsf t}.
\end{equation}
Indeed, the first regular part adds
\(t_2(t_1-t_2)^{-1}(\sum\eta_c)u=-\alpha(\sum\eta_c)u\).
The second adds
\(t_1(t_1-t_2)^{-1}(\sum u_c^2\eta_c)\mathbf1
   =\beta(\sum u_c^2\eta_c)\mathbf1\).

An \(H\) in \eqref{part6:bridge:end-general} differs from
\(\mathcal H_\eta\) only by a diagonal matrix.  Preservation of the
first quotient row and \eqref{part6:bridge:regular-part-flows} force this
diagonal matrix to be scalar.  Preservation of the second quotient row
is then equivalent to \(\mathscr P\eta\) being proportional to \(u\).
Write \(\eta_1=-\sum_{a=2}^Nu_a\eta_a\).  By
\eqref{part6:bridge:projective-vector-field}, this last condition is exactly
\[
 P(\eta_2,\ldots,\eta_N)^{\mathsf t}=0.
\]
Conversely every covector in this kernel gives an endomorphism by
\eqref{part6:bridge:principal-parts}.  This proves \eqref{part6:bridge:end-corank}.
Lemma~\ref{part6:bridge:symplectic} proves the generic simplicity.
\end{proof}

\begin{remark}\label{part6:bridge:connection-geometric}
For a Hamiltonian \(f\), take \(\eta=(F_c)\) in
\eqref{part6:bridge:principal-parts}.  The node equation and
\eqref{part6:bridge:regular-part-flows} show that \(\mathcal H_f\) is the
infinity-fiber value of the meromorphic connection that fixes the first
quotient row and moves the second by its projective Hamiltonian
vector field.  Both row spectral parameters and all column spectral
parameters occur in this construction.
\end{remark}

\subsection{The finite Manin problem at the node}
\label{part6:bridge:boundary-subsection}

For a skew tensor \(R=\sum A_i\otimes B_i\), use first-leg contraction
\[
 R^\sharp(J)=\sum_i\operatorname{tr}(JA_i)B_i.
\]
The second-leg contraction is then \(-R^\sharp\).
Work on the simple locus of \(F(u)\). Here \(\mathbf1,u\) are
independent: otherwise \(u=\mathbf1\) and
\(\nu^*F(u)\simeq\mathcal O^{N-1}\oplus\mathcal O(-2)\).
A nonzero section of \(\mathcal O(2)(-0-\infty)\), placed in an
upper-right entry, vanishes at both node branches and therefore
descends to a nonscalar endomorphism of \(F(u)\), a contradiction.
Set
\[
 \ell_F=
 \left\{\left(X_\infty,\Lambda_0X_0\Lambda_0^{-1}\right):
    X\in H^0(\mathbb P^1,\operatorname{End}_0(\nu^*F))\right\}
        \subset\mathfrak{sl}_N\oplus\mathfrak{sl}_N.
\]
The endpoints here are written in the original trivialization of
\(\nu^*E_{\Lambda_0}\).

\begin{theorem}\label{part6:bridge:boundary-equals-schur}
The subalgebra \(\ell_F\) is Lagrangian for
\[
 \langle(A,B),(A',B')\rangle
        =\operatorname{tr}(AA')-\operatorname{tr}(BB'),
\]
and is transverse to the diagonal.  For every
\(J\in\mathfrak{sl}_N\) there is a unique trace-free section of
\(\operatorname{End}(\nu^*F)\) with endpoint difference
\[
 X_\infty-\Lambda_0X_0\Lambda_0^{-1}=J.
\]
Define its skew boundary operator by
\[
 \mathcal R_F(J)=
       \frac{X_\infty+\Lambda_0X_0\Lambda_0^{-1}}2
       =X_\infty-\frac J2.
\]
It satisfies
\[
 [\mathcal R_F(X),\mathcal R_F(Y)]
  -\mathcal R_F\bigl([\mathcal R_F(X),Y]+[X,\mathcal R_F(Y)]\bigr)
       =-\frac14[X,Y].
\]
Then
\begin{equation}\label{part6:bridge:boundary-schur}
 \mathcal R_F
   =\left[
       (\pi_0\otimes\pi_0)
       \left(S_\lambda+
           \frac12\sum_{a,b=2}^N(P^{-1})_{ab}
                 \mathcal H_a^{\,0}\wedge\mathcal H_b^{\,0}\right)
     \right]^\sharp.
\end{equation}
Thus the constant tensor in Theorem~\ref{part6:bridge:schur-tensor} is the
finite boundary tensor of this Hecke kernel, expressed in the
frame \(T(u)\).
\end{theorem}

\begin{proof}
In a splitting frame, a global endomorphism of
\(\mathcal O^{N-2}\oplus\mathcal O(-1)^2\) has constant diagonal
blocks, a degree-at-most-one upper-right block, and zero lower-left
block.  Its tracefree subspace has dimension \(N^2-1\).
Evaluation at both endpoints is injective.  The trace of a product of
two such endomorphisms is a regular function on \(\mathbb P^1\),
so its endpoint values agree.  Hence \(\ell_F\) is an isotropic
Lie subalgebra of half the dimension, and is Lagrangian.
Its intersection with the diagonal is
\(H^0(C,\operatorname{End}_0F)=0\), by
Theorem~\ref{part6:bridge:hecke-simple}.  Endpoint difference is therefore
an isomorphism onto \(\mathfrak{sl}_N\), giving the stated unique
solution.  Isotropy makes \(\mathcal R_F\) skew-adjoint.
To obtain the displayed modified Yang--Baxter identity, bracket the
pairs
\((\mathcal R_F(X)+X/2,\mathcal R_F(X)-X/2)\) and
\((\mathcal R_F(Y)+Y/2,\mathcal R_F(Y)-Y/2)\) in \(\ell_F\).
Their difference is
\([\mathcal R_F(X),Y]+[X,\mathcal R_F(Y)]\), whereas their average is
\([\mathcal R_F(X),\mathcal R_F(Y)]+[X,Y]/4\).
Closure of \(\ell_F\) gives the identity.

We solve the endpoint problem in two steps.  First impose only the
modification with quotient row \(\mathbf1\) at \(t_1\).  For
\(J\in\mathfrak{sl}_N\), let \(d=(J_{11},\ldots,J_{NN})^{\mathsf t}\)
and set
\[
 \Phi_J^0(z)=H_0+\frac{t_1}{z-t_1}d\mathbf1,\qquad
 \mathbf1H_0=\nu\mathbf1,
\]
where the jump equation is
\[
 H_0-\Lambda_0(H_0-d\mathbf1)\Lambda_0^{-1}=J.
\]
Since \(\mathbf1d=0\), the pole condition holds.  For \(i\ne j\),
the jump equation gives
\begin{equation}\label{part6:bridge:one-row-boundary}
 (H_0)_{ij}
    =\frac{\lambda_i}{\lambda_i-\lambda_j}J_{ii}
       -\frac{\lambda_j}{\lambda_i-\lambda_j}J_{ij}.
\end{equation}
The row condition fixes its diagonal entries up to a scalar, which is
fixed by taking trace zero.  Direct contraction of
\eqref{part6:bridge:S-lambda} gives
\begin{equation}\label{part6:bridge:one-row-sharp}
 H_0-\frac J2=S_\lambda^\sharp(J)\pmod{\C I}.
\end{equation}
Indeed, their off-diagonal entries are
\[
 -s(\lambda_i,\lambda_j)J_{ij}
       +\frac{\lambda_i}{\lambda_i-\lambda_j}J_{ii}.
\]
Moreover
\(\mathbf1S_\lambda^\sharp(J)=-\frac12\mathbf1J\), since
\(\mathbf1(E_{ij}-E_{jj})=0\) and the last term of
\eqref{part6:bridge:S-lambda} has this contraction.  Thus the two matrices
also have the same first-row preservation condition, up to a scalar.

Let \(w=u\Phi_J^0(t_2)\) and write its projective components as
\[
 w_a^0=w_a-u_aw_1,\qquad 2\leq a\leq N.
\]
For a covector \(\eta\) with \(u\eta=0\), apply the residue theorem
on \(\mathbb P^1\) to
\[
 \operatorname{tr}\bigl(\Phi_J^0(z)X_\eta(z)\bigr)\,\frac{dz}{z}.
\]
The residue at \(t_1\) is zero.  The double-pole trace vanishes
because each residue is a column times \(\mathbf1\) and its row
pairing is zero; the remaining terms vanish by
\(\mathbf1H_0=\nu\mathbf1\) and
\(\mathbf1X_{\eta,\mathrm{reg}}(t_1)=0\).
The residue at \(t_2\) is \(w\eta\).
Using the homogeneous jump of \(X_\eta\), the sum of the two
node-branch residues is
\[
 \operatorname{tr}(\Phi_J^0(0)X_\eta(0))
          -\operatorname{tr}(H_0\mathcal H_\eta)
       =-\operatorname{tr}(J\mathcal H_\eta).
\]
The residue theorem therefore proves
\begin{equation}\label{part6:bridge:residue-duality}
 w\eta=\operatorname{tr}(J\mathcal H_\eta),\qquad
 w_a^0=\operatorname{tr}(J\mathcal H_a^{\,0}).
\end{equation}

Adding \(X_\eta\) preserves the jump and the first modification.
By \eqref{part6:bridge:regular-part-flows}, its effect on the second
projective regular part is
\(P(\eta_2,\ldots,\eta_N)^{\mathsf t}\).  The unique choice imposing
the second modification is consequently
\[
 (\eta_2,\ldots,\eta_N)^{\mathsf t}=-P^{-1}w^0.
\]
At infinity, this changes \(H_0\) by \(\mathcal H_\eta\).
Writing \(h_a=\operatorname{tr}(J\mathcal H_a^{\,0})\), we obtain
\[
 \mathcal R_F(J)=
       S_\lambda^\sharp(J)
                +\sum_{b=2}^N(-P^{-1}h)_b\mathcal H_b^{\,0}
                     \pmod{\C I}.
\]
Finally,
\[
 \left(\frac12\sum_{a,b}(P^{-1})_{ab}
               \mathcal H_a^{\,0}\wedge\mathcal H_b^{\,0}\right)^\sharp(J)
       =\sum_{a,b}(P^{-1})_{ab}h_a\mathcal H_b^{\,0}
       =\sum_b(-P^{-1}h)_b\mathcal H_b^{\,0}.
\]
This proves \eqref{part6:bridge:boundary-schur}, including its sign.
Conjugating both endpoint values by \(T(u)\) proves the final assertion.
\end{proof}

\subsection{A canonical shift-two boundary tensor}
\label{part6:bridge:canonical-subsection}

The finite boundary problem can be identified explicitly with the
coprime rank-\(N\), degree-two nodal model.  The model and its associated
geometric \(r\)-matrix are studied in \cite{part6:BGS2017}; the finite
identification needed here has a direct proof.

Let \(\mathfrak h\subset\mathfrak{sl}_N\) be the trace-zero diagonal
Cartan subalgebra, and define
\[
 \varepsilon_a(\operatorname{diag}(x_1,\ldots,x_N))=x_a,\qquad
 \alpha_a=\varepsilon_a-\varepsilon_{a+1}\quad(1\leq a<N).
\]
We use the root vectors \(e_{\varepsilon_a-\varepsilon_b}=E_{ab}\)
for \(a\ne b\), with positive roots given by \(a<b\).
Let \(\pi_-\), \(\pi_+\), and \(\pi_{\mathfrak h}\) be the
projections onto the strictly lower triangular, strictly upper
triangular, and diagonal parts, respectively.

Let \(c=N-2\), and let \(J\) be the cyclic permutation matrix
\[
 Je_i=e_{i+2},
\]
with indices read modulo \(N\).  Consider the degree-two bundle with
normalization \(\mathcal O^c\oplus\mathcal O(1)^2\) and clutch \(J\).
Its finite boundary algebra is
\begin{equation}\label{part6:bridge:canonical-manin}
 \ell_{\mathrm{can}}=
 \left\{\left(Y',JY''J^{-1}\right):
   \begin{aligned}
    Y'&=\begin{pmatrix}A&0\\ C'&D_0\end{pmatrix},
    &Y''&=\begin{pmatrix}A&0\\ C''&D_0\end{pmatrix},\\
    \operatorname{tr}A+\operatorname{tr}D_0&=0
   \end{aligned}\right\}.
\end{equation}
Define \(\mathcal R_{\mathrm{can}}\) by solving
\[
 X=Y'-JY''J^{-1},\qquad
 \mathcal R_{\mathrm{can}}(X)=\frac{Y'+JY''J^{-1}}2.
\]

\begin{proposition}\label{part6:bridge:canonical-comparison}
The algebra \(\ell_{\mathrm{can}}\) is Lagrangian and transverse to
the diagonal.  Its Belavin--Drinfeld root datum, in the displayed
orientation, is
\begin{equation}\label{part6:bridge:shift-two}
 \begin{aligned}
  \Gamma_1&=\{\alpha_1,\ldots,\alpha_{N-1}\}
                                  \setminus\{\alpha_{N-2}\},\\
  \Gamma_2&=\{\alpha_1,\ldots,\alpha_{N-1}\}
                                  \setminus\{\alpha_2\},\\
  \gamma(\alpha_i)&=\alpha_{i+2\pmod N}.
 \end{aligned}
\end{equation}
The deleted index is never used in the last formula.

There is a constant Lie algebra isomorphism, consisting of a fixed
inner conjugation and \(X\mapsto-X^{\mathsf t}\), that carries
\(\widehat R^\sharp\) to \(\mathcal R_{\mathrm{can}}\).
The constant conjugator is obtained by one finite linear system at a
fixed residual point in the common open.
\end{proposition}

\begin{proof}
Isotropy and the dimension of \(\ell_{\mathrm{can}}\) follow as in
Theorem~\ref{part6:bridge:boundary-equals-schur}.  Its first projection is
the lower parabolic with blocks \((N-2,2)\), and its second projection
is the upper parabolic with blocks \((2,N-2)\).  Conjugation by \(J\)
maps their Levi simple roots precisely as in
\eqref{part6:bridge:shift-two}.  Iteration terminates: addition of \(2\)
is a cyclic permutation of the \(N\) indices, and its orbit reaches
the deleted index \(N-2\).  Thus \(\gamma\) is nilpotent.

Here is also a direct transversality proof.  Partition the positive
roots into their finite \(\gamma\)-chains
\(\beta_0,\ldots,\beta_l\).  For each chain, the positive-root
part of \(\ell_{\mathrm{can}}\) has basis
\[
 (0,e_{\beta_0}),\qquad
       (e_{\beta_i},e_{\beta_{i+1}})\quad(0\leq i<l).
\]
A diagonal pair in this span has zero coefficient at the last root
in its first component, which forces all its coefficients successively
to vanish.  The reversed negative-root chains give the same conclusion.
On the Cartan subalgebra, a diagonal pair is fixed by the cyclic
permutation \(J\), so it is scalar; it is zero in \(\mathfrak{sl}_N\).
This proves transversality, and also proves directly that the canonical
degree-two bundle is simple.

The operator is explicit.  On a positive-root chain it is
\begin{equation}\label{part6:bridge:canonical-root-operator}
 \mathcal R_{\mathrm{can}}(e_{\beta_i})
      =-\frac12e_{\beta_i}-\sum_{h<i}e_{\beta_h};
\end{equation}
on the negative roots it is determined by trace skew-adjointness.
On the trace-zero Cartan, put \(P_J=\operatorname{Ad}_J\).  Then
\begin{equation}\label{part6:bridge:canonical-cartan}
 \mathcal R_{\mathrm{can},0}
       =\frac12(I+P_J)(I-P_J)^{-1}.
\end{equation}
The inverse exists there because the only diagonal matrices fixed by
the \(N\)-cycle are scalars.

We compare this model with the kernel \(F(u)\). At a fixed point
\(u_*\) in the common open, \(F(u_*)^*\) is simple with normalization
\(\mathcal O^c\oplus\mathcal O(1)^2\).  Let
\(G_*=(G_F(u_*))^{-\mathsf t}\), in the dual splitting frame.
Choose the constant \(\zeta\in\C^*\) so that
\(\det G_*=\zeta^N\det J\).
For this splitting, an automorphism of the normalization has the form
\[
 B(z)=\begin{pmatrix}A&0\\ C_0+zC_1&D_0\end{pmatrix},\qquad
 B_0=\begin{pmatrix}A&0\\ C_0&D_0\end{pmatrix},\quad
 B_\infty=\begin{pmatrix}A&0\\ C_1&D_0\end{pmatrix}.
\]
Its group has dimension
\(c^2+4+4c=N^2\), and its action on clutches is
\(G\mapsto B_\infty GB_0^{-1}\).
This action preserves determinant.  A simple clutch has scalar
stabilizer, so its orbit has dimension \(N^2-1\).
The fixed nonzero-determinant fiber in \(GL_N\) is irreducible of that
same dimension.  A locally closed orbit of full dimension is open in
that fiber.  Two distinct simple orbits would therefore be disjoint
nonempty opens in an irreducible variety, which is impossible.
The simple clutch of \(F(u_*)^*\) and \(\zeta J\) are consequently isomorphic.

The isomorphism is computed by solving the linear equations
\begin{equation}\label{part6:bridge:constant-hom-system}
 B_\infty G_*=\zeta J B_0.
\end{equation}
Their solution space is one-dimensional, since both bundles are simple
and isomorphic; every nonzero solution is invertible.  This is a finite
linear construction over the fixed constants.

The normalization-to-ambient infinity frame of \(F(u_*)\) is \(S(u_*)\).
Put
\[
 B_*=B_\infty\bigl(T(u_*)S(u_*)\bigr)^{\mathsf t},
 \qquad \theta(X)=-X^{\mathsf t}.
\]
Duality followed by the bundle isomorphism gives
\begin{equation}\label{part6:bridge:constant-comparison}
 (\operatorname{Ad}_{B_*}\theta)\,
       \widehat R^\sharp\,
       (\operatorname{Ad}_{B_*}\theta)^{-1}
          =\mathcal R_{\mathrm{can}}.
\end{equation}
Indeed both maps act on the two node endpoint values in the same way,
so they carry the finite endpoint-difference problem to the canonical
one.  The equality initially holds at \(u_*\); the independence of
\(\widehat R\) from \(u\), proved in
Theorem~\ref{part6:bridge:schur-tensor}, makes it hold throughout the common
open.
\end{proof}

\begin{corollary}\label{part6:bridge:inner-BD-orientation}
The conversion to the usual second-leg skew operator of the shift-two
datum can be made by an inner conjugation of the matrices; it
preserves all prescribed eigenvalues.

More explicitly, extend the root map \(\gamma\) by the trace-orthogonal
Levi projection, and put \(\eta=\gamma^*\), where the star denotes
the adjoint for the trace form. Put
\[
 C_0=-\mathcal R_{\mathrm{can},0},\qquad
 G=\sum_{r\geq1}\eta^r\pi_-,\qquad
 C_\gamma=C_0\pi_{\mathfrak h}
                        +\frac{\pi_- -\pi_+}{2}+G-G^*.
\]
The sum is finite because \(\eta\) is nilpotent on the negative root
spaces. The map \(\eta\) is the inverse root map on its Levi domain.
The extension of \(C_0\) on scalar matrices is zero.  For
\[
 \widetilde K_j=B_*^{-\mathsf t}\widehat K_jB_*^{\mathsf t},
\]
the matrix bivector is the invariant fusion bivector plus the adjoint
action of the tensor whose second-leg contraction is \(C_\gamma\).
\end{corollary}

\begin{proof}
Equations~\eqref{part6:bridge:canonical-root-operator} and
\eqref{part6:bridge:canonical-cartan} give
\[
 C_\gamma=-\theta\mathcal R_{\mathrm{can}}\theta.
\]
For the Cartan condition, if \(\alpha_i\in\Gamma_1\), then
\(\gamma(\alpha_i)=\alpha_iP_J^{-1}\) and
\[
 C_0+\frac I2=-P_J(I-P_J)^{-1}
\]
on the trace-zero Cartan.  Hence
\[
 (\alpha_i-\gamma(\alpha_i))(C_0+I/2)=\alpha_i.
\]
Together with \(C_0^*=-C_0\), these are the required Cartan equations
in second-leg convention.

The second-leg operator of \(\widehat R\) is
\(-\widehat R^\sharp\).  Applying \(\theta\) to
\eqref{part6:bridge:constant-comparison} sends it to \(C_\gamma\).
But
\[
 \theta\operatorname{Ad}_{B_*}\theta
      =\operatorname{Ad}_{B_*^{-\mathsf t}}.
\]
Thus the two outer operations compose to the displayed inner
conjugation.  Inner conjugation preserves both
\eqref{part6:bridge:fusion} and each individual characteristic polynomial.
\end{proof}

\begin{remark}\label{part6:bridge:scope}
The constructions above give isomorphisms on explicit rational opens.
The open sets are specified by the nonzero denominators in the coordinate
changes, the evaluations \(A(\lambda_i)\), the evaluation cofactors,
the chosen Padé normalization, the opposite-flag cofactors, and
\(\det P\); a fixed pivot may also be used for the splitting frame.
All corresponding opens meet for every prescribed distinct nonzero
spectral set.  The projective cluster theorem describes the full
coordinate ring of \(D(a_m)\subset\mathbb P(V)\).  Its native pullback,
and the matrix product decomposition, are statements about the
corresponding rational opens and function fields.
\end{remark}

% END SOURCE 6_Cluster_structures_on_nodal_bundle_sections(1).tex
\endgroup

\clearpage
\part{Azumaya degrees on Laurent phenomenon varieties}
\begingroup
\let\theorem\ClusterFivetheorem
\let\endtheorem\endClusterFivetheorem
\let\lemma\ClusterFivelemma
\let\endlemma\endClusterFivelemma
\let\proposition\ClusterFiveproposition
\let\endproposition\endClusterFiveproposition
\let\corollary\ClusterFivecorollary
\let\endcorollary\endClusterFivecorollary
\let\definition\ClusterFivedefinition
\let\enddefinition\endClusterFivedefinition
\let\remark\ClusterFiveremark
\let\endremark\endClusterFiveremark
\let\Z\ClusterFiveZ
\let\Q\ClusterFiveQ
\let\C\ClusterFiveC
\let\A\ClusterFiveA
\let\Gm\ClusterFiveGm
\let\LL\ClusterFiveLL
\let\Br\ClusterFiveBr
\let\Pic\ClusterFivePic
\let\coker\ClusterFivecoker
\let\Spec\ClusterFiveSpec
\let\Hom\ClusterFiveHom
\let\End\ClusterFiveEnd
\let\Mat\ClusterFiveMat
\let\OO\ClusterFiveOO
\let\rank\ClusterFiverank
\let\ind\ClusterFiveind
\let\per\ClusterFiveper
\let\Pf\ClusterFivePf
\ClusterPartContents{cl7}
% BEGIN SOURCE 7_Azumaya_degrees_on_Laurent_phenomenon_varieties.tex
\section{Introduction}

An Azumaya algebra of degree $m$ is a locally free algebra of rank $m^2$ which is locally a matrix algebra in the appropriate topology. For an algebraic Brauer class $\beta$ on a complex variety $X$, let
\[
 \begin{aligned}
 a(\beta)&=\min\{\deg\mathcal B:[\mathcal B]=\beta,\ \mathcal B\text{ algebraic Azumaya}\},\\
 h(\beta)&=\min\{\deg\mathcal B:[\mathcal B]=\beta,\ \mathcal B\text{ holomorphic Azumaya}\}.
 \end{aligned}
\]
In the second expression, an algebraic class is sent to the holomorphic Brauer group by analytification. Its period $\per(\beta)$ is its order in the Brauer group. Over a field, its index is the degree of the central division algebra in that class. We compute these invariants and construct representatives of both minimum degrees on an explicit family of smooth affine varieties.

Fix integers $n\geq4$ and $d\geq2$. Let $A_{n,d}=(a_{ij})$ be the matrix
\begin{equation}\label{part7:eq:cyclicA}
 a_{ij}=\begin{cases}
 0&i=j,\\
 1&i<j,\\
 2d-1&(i,j)=(n,1),\\
 d-1&i>j,\ (i,j)\ne(n,1).
 \end{cases}
\end{equation}
Put
\begin{equation}\label{part7:eq:X}
 M_i=\prod_{j\ne i}x_j^{a_{ij}},\qquad P=\prod_{i=1}^n x_i,
 \qquad X_{n,d}=\Spec\C[x_1,\ldots,x_n,z]/(zP-1+\textstyle\sum_iM_i).
\end{equation}
The open set $T=\{P\ne0\}$ is the torus $(\C^*)^n$. For a primitive $d$th root $\zeta_d$, the symbol $(a,b)_d$ denotes the Brauer class of the algebra generated by $U,V$ with $U^d=a$, $V^d=b$ and $UV=\zeta_dVU$. We use compatible roots of unity and the corresponding Kummer convention. Define on $T$
\begin{equation}\label{part7:eq:alpha}
 \alpha=\sum_{i<j}(x_i,x_j)_d.
\end{equation}

\begin{theorem}\label{part7:thm:main}
The variety $X_{n,d}$ is smooth, rational, factorial and simply connected. Its coordinate ring is both the Laurent phenomenon algebra and the full upper Laurent phenomenon algebra with initial exchange polynomials $1-M_i$, with all $n$ variables mutable. The class $\alpha$ extends to $X_{n,d}$ and generates its Brauer group of order $d$. Analytification induces an isomorphism
\[
 \Br(X_{n,d})\xrightarrow{\sim}\Br_{\mathrm{hol}}(X_{n,d}^{\mathrm{an}}).
\]
For every class $\beta$ of period $e$, set $r=\lfloor n/2\rfloor$ and $\ell=\lfloor(n-1)/2\rfloor$. Then
\begin{equation}\label{part7:eq:profile}
 a(\beta)=e^r,\qquad h(\beta)=e^\ell.
\end{equation}
Both minima are attained. If $E_i=\{x_i=0\}$, then
\begin{equation}\label{part7:eq:indices}
 \ind_{\C(X_{n,d})}(\beta)=e^r,
 \qquad \ind_{\C(E_i)}(\beta|_{E_i})=e^{r-1}
 \quad(1\leq i\leq n).
\end{equation}
For the zero class, $e=1$ and all these quantities are one.
\end{theorem}

Thus, in even dimension, $a(\beta)/h(\beta)=e$. In odd dimension the two minima agree. The algebraic construction takes place inside a single division algebra. Near each boundary divisor it has one quantum Weyl factor and $r-1$ quantum torus factors. The local algebras coincide on their overlaps. For the holomorphic minimum, an explicit homotopy pushout reduces twisted $K$-theory to integral equations in exterior lattices. These equations determine the rank image, and an obstruction argument produces a bundle of its least positive rank.

The same boundary description applies to the larger family $X_A$ obtained from any matrix with positive off-diagonal entries and primitive rows. Its Brauer group is the dual of the cokernel of an integer matrix with one column for each pair of coordinates. We compute all integral cohomology groups by exterior powers of the boundary residue maps. In dimension three, the finite Brauer groups in this family are exactly the nontrivial cyclic groups. In dimension $n\geq4$, they are exactly the finite abelian groups requiring at most $\lfloor n/2\rfloor$ generators. These varieties also have smooth integral models and a point count depending only on $n$.

\subsection{Brauer groups and degrees of representatives}

The Brauer group of a field classifies central simple algebras up to Morita equivalence. Wedderburn's theorem gives a unique division algebra in each class, and every other representative is a matrix algebra over it. Thus the possible degrees over a field are exactly the positive multiples of its index. Auslander and Goldman extended this theory to commutative rings~\cite{part7:AG}. Grothendieck placed it in \'etale cohomology, related it to the Kummer sequence, and developed the residue methods used to test extension across divisors~\cite{part7:Grothendieck}. Gabber's theorem identifies Azumaya classes with cohomological torsion classes on schemes with an ample line bundle; we use the formulation proved by de Jong~\cite{part7:Gabber}.

For a regular integral scheme, restriction to the function field is injective on the Brauer group. The generic index consequently divides the degree of every global representative. Attainment of this lower bound is a separate extension problem. Antieau and Williams constructed smooth affine complex varieties carrying unramified division algebras with no Azumaya maximal order~\cite{part7:AWorders}. The boundary construction below proves attainment for the specified classes on $X_{n,d}$ by extending one division algebra to explicit Azumaya orders on a finite open cover.

The torus calculation has an earlier history. Magid computed the Brauer group of an algebraic torus over an algebraically closed field of characteristic zero and represented its torsion by coordinate symbols~\cite[Theorem 6 and Corollary 7]{part7:Magid}. In invariant form, the character lattice $V$ identifies this group with $\bigwedge^2V\otimes\Q/\Z$. The index of an alternating symbol form can be read from its finite row group. Brussel's index formula and symplectic decomposition are recalled in Gille--Pianzola~\cite[Theorem 4.7]{part7:GP}; their Proposition~4.8 gives representatives of minimum degree over Laurent polynomial rings. Our integral decomposition adapts that torus representative to each primitive boundary row. One symplectic pair becomes a quantum Weyl algebra, while the other pairs remain quantum tori.

The realization of finite groups as Brauer groups also predates the present construction. Ford proved that every finite abelian group is the Brauer group of a ring~\cite{part7:Ford}. The family $X_A$ permits a simultaneous calculation of the geometry, topology and Brauer group. Its positive exponent rows give disjoint divisors, and its primitive rows identify each divisor with $\A^1\times(\Gm)^{n-2}$. The integer residue matrix then determines which finite groups occur at a fixed dimension. The resulting varieties are smooth, rational, factorial and simply connected.

\subsection{Laurent phenomenon algebras and quantum orders}

Fomin and Zelevinsky introduced cluster algebras in connection with canonical bases and total positivity~\cite{part7:FZ}. Their Laurent phenomenon theorem treats a broader class of exchange recurrences~\cite{part7:FZLaurent}. Lam and Pylyavskyy defined Laurent phenomenon algebras by allowing irreducible exchange polynomials and prescribing normalization and factor removal under mutation~\cite{part7:LP}. Gastineau and Moreland studied a binomial LP algebra attached to a complete graph~\cite{part7:GM}. For the present seeds, every initial normalized exchange is $1-M_i$. A product identity expresses $z$ in the initial variables and their first mutations; a codimension-one intersection argument gives equality with the full upper algebra. Fei's general recognition theorem places this equality within a broader description of exchange rings~\cite[Theorem 1.2]{part7:Fei}.

The equation of $X_A$ is also an affine modification of affine space. Kaliman and Zaidenberg studied affine modifications and their topological properties~\cite{part7:KZ}. In our family, the normal coordinate $x_i$ frames the normal bundle of each boundary divisor. These framings determine the attaching maps of a finite homotopy pushout. The same character quotients therefore govern integral cohomology, Kummer residues and the line bundles that describe the topological Brauer twist.

Root-of-unity quantum algebras supply finite central algebras on the torus charts. Brown and Yakimov determine discriminant ideals and Azumaya loci for broad classes of quantum Weyl algebras~\cite{part7:BY}. Muller, Nguyen, Trampel and Yakimov relate root-of-unity quantum cluster algebras to Poisson geometry and Azumaya loci~\cite{part7:MNTY}. Tang and Zhang give exchange factorizations into rank-one Azumaya factors and residual quantum tori for quantum skew-symmetric matrices, together with a boundary index drop~\cite[Theorems 5.1 and 5.11, Corollary 5.12]{part7:TZ}. Here the two-generator Weyl calculation works for every order $e\geq2$. The boundary orders are constructed inside one division algebra and agree there on their overlaps.

For even $n$ and a nonzero class covered by Theorem~\ref{part7:thm:algebraic}, the fixed global order determines quantum lifts of the entire classical LP pattern. At a coordinate divisor, its residual index is exactly $e^{n/2-1}$. A valuation calculation in a rank-one module over a division algebra then selects one prime factor of the exchange norm. This choice propagates through all mutations. The resulting quantum algebra is generated by the initial roots and their first mutations and equals the intersection of all seed quantum tori. A calculation in dimension four also shows that retaining every monomial in the classical exchange support can violate quasi-commutation after three mutations. The norm factors give the corresponding root-of-unity exchanges.

\subsection{Twisted bundles and algebraic \texorpdfstring{$K$}{K}-theory}

Donovan and Karoubi introduced twisted $K$-theory~\cite{part7:DK}. Atiyah and Segal developed its basic constructions~\cite{part7:AS}, and Freed, Hopkins and Teleman describe changes of trivialization by line bundles and the associated Mayer--Vietoris sequence~\cite[Propositions 3.3 and 3.4]{part7:FHT}. Antieau and Williams used twisted $K$-theory to study the topological period--index problem and its obstruction theory~\cite{part7:AWK,part7:AW6,part7:AWconj}. Crowley and Gu study the odd-primary problem in a range of dimensions depending on the prime~\cite{part7:CG}. For $X_{n,d}$, the finite torus pushout gives integral matching equations in every degree. Their solutions have rank image $e^{\lfloor(n-1)/2\rfloor}\Z$. A Stiefel-manifold argument realizes its positive generator by a twisted vector bundle.

Grauert's Oka principle identifies topological and holomorphic principal bundles with complex Lie structure group on Stein spaces~\cite{part7:Grauert}. Applied to $PGL_m(\C)$, it preserves the degree of the corresponding Azumaya algebra. Benoist and Hotchkiss compare Brauer groups over rings of global holomorphic functions with analytic and topological Brauer groups on Stein spaces~\cite{part7:BH}. Our degree formulas concern the algebraic coordinate ring and the holomorphic sheaf on the same affine variety. In even dimension they give a factor of $e$ between their minimum degrees for every class of period $e$.

Quillen's localization and fundamental theorems compute the algebraic $K$-theory of a regular scheme from a closed subscheme and its complement, and split the $K$-theory of a split torus into suspended copies of the base spectrum~\cite{part7:Quillen}. Applied to the strata of $X_A$, they give a finite boundary matrix over $K(B)$ for every regular Noetherian base ring $B$ of finite Krull dimension. Products of unit classes retain the relation $[u]^2=[-1][u]$; this supplies the arithmetic correction in the integral spectrum. In dimension three the matrix reduces to a single homotopy fibre. Bai, Carmeli, Juran and Riedel describe the $K$-theory of general algebraic tori through equivariant homology of their character tori~\cite{part7:KBCJR}. Liu and Liu obtain rational motivic and $K$-theoretic comparisons for full-rank sink-recurrent cluster varieties~\cite[Theorem A and Corollary 7.2]{part7:LiuLiuMotives}. Their integral cellular Milnor--Witt calculations retain the sign class in the boundary maps~\cite[Theorem A.5 and Corollary A.6]{part7:LiuLiuBundles}. Below we compute the Quillen $K(B)$-module spectrum for the present LP family.

For ordinary cluster varieties, Hlavinka proves integral Chow vanishing in the really full-rank sink-recurrent case and obtains $K_0=\Z$ in characteristic zero~\cite[Theorem 5.5 and Corollary 4.33]{part7:Hlavinka}. Here really full rank means that the extended exchange matrix defines a split injection of integer lattices. Liu and Liu establish the same vanishing and stable freeness for acyclic seeds for which every set of pairwise nonadjacent mutable vertices indexes linearly independent exchange columns spanning a saturated sublattice~\cite[Proposition 2.2]{part7:LiuLiuBundles}; their Theorem C.2 gives a criterion in terms of connected strata under the corresponding rank and tameness hypotheses. Localization for the torus and its disjoint boundary in $X_A$ uses the same Koszul mechanism.

Localization gives $\operatorname{CH}^{j}(X_A)=0$ for $j>0$ and $K_0(X_A)=\Z$. Asok and Fasel classify rank-two bundles on complex affine threefolds by their first two Chern classes~\cite{part7:AsokFasel}. Their motivic splitting theorem~\cite[Theorem 1.1]{part7:KAFSplitting} applies here in every dimension: purity for the disjoint boundary bounds the $\A^1$-cohomological dimension of $X_A$ by one, and hence every algebraic vector bundle on $X_A$ is free. Section~\ref{part7:k:bundles} defines this cohomological dimension and proves the required vanishing. Over perfect fields of characteristic different from two, Liu and Liu prove triviality of vector bundles on cluster varieties with principal coefficients at an acyclic seed of irreducible finite Dynkin type~\cite{part7:LiuLiuBundles}. In dimension four, our holomorphic bundles of rank at least two are classified by their second Chern class. For even-dimensional varieties in Theorem~\ref{part7:thm:algebraic}, the minimum-degree representatives constructed here for the nonzero classes also carry stably free nonfree modules. Stafford's constructions over quantum Laurent algebras and the Margaux example described by Gille and Pianzola are precedents for this module phenomenon~\cite{part7:Stafford,part7:GPForms}. The modules constructed here extend across the whole LP variety; their underlying ordinary vector bundles and their holomorphic modules are free.

The first algebraic $K$-group has a presentation by the same pair-incidence matrix as the Brauer group. Explicit $2\times2$ matrices represent all its reduced stable classes. Nagao's amalgamated-product theorem~\cite{part7:KNagao} underlies the free quotients constructed by Krsti\'c and McCool~\cite{part7:KKrsticMcCool}. A boundary cocharacter carries their fixed-parameter construction to every $X_A$, giving a countably generated free retract in the kernel of stabilization on $SL_2$.

Finally, the Weyl presentation extends the tame constructions over a cyclotomic localization of $\Z$. In characteristic $p$, ordinary Weyl algebras give additional classes with explicitly calculated periods and indices. The general nontriviality and infinitude of positive-characteristic affine Brauer groups are established in earlier work, including the results surveyed and proved by Gille and Semenov~\cite{part7:GilleSemenov}. We compute the resulting Artin--Schreier symbols on this integral LP family, including their norm obstructions over imperfect fields.

\subsection{Conventions and organization}

All varieties are over $\C$ unless an integral model is specified. Unadorned cohomology and homotopy refer to the complex analytification, with integral coefficients unless another coefficient group is written. The algebraic Brauer group is the group of Azumaya algebras modulo Morita equivalence; the holomorphic group is defined with holomorphic Azumaya algebras. For an abelian group $G$ and a positive integer $m$, put $G[m]=\ker(m:G\to G)$ and let $G_{\mathrm{tors}}$ denote its torsion subgroup. For a finite abelian group $D$, write $D^\vee=\Hom(D,\Q/\Z)$. The evaluation map $D\to D^{\vee\vee}$ is a canonical isomorphism, while a decomposition into invariant factors is understood as an abstract group decomposition.

Sections~\ref{part7:geom:section}--\ref{part7:geom:brauersection} compute the geometry, LP algebra, topology and Brauer group of the general family. Sections~\ref{part7:sec:class}--\ref{part7:sec:boundaryindex} identify the cyclic classes and construct their minimum-degree algebraic representatives. Sections~\ref{part7:sec:clutch}--\ref{part7:sec:actual} compute and realize the holomorphic minimum. Sections~\ref{part7:k:cycliccohom}--\ref{part7:k:alltwisted} develop the cohomology, vector bundles and $K$-theory calculations. Sections~\ref{part7:quant:boundary-section}--\ref{part7:twmod:analytic-section} treat quantum mutation and stably free modules. Section~\ref{part7:sec:arithmetic} gives the cyclotomic and positive-characteristic constructions.

\section{The varieties and their Laurent phenomenon algebras}\label{part7:geom:section}

Let $n\geq3$, and let $A=(a_{ij})$ be an integer matrix satisfying
\begin{equation}\label{part7:geom:hyp}
 a_{ii}=0,\qquad a_{ij}>0\quad(i\ne j),\qquad
 \gcd(a_{ij}:j\ne i)=1\quad(1\leq i\leq n).
\end{equation}
We call the last condition row primitivity. Set
\begin{equation}\label{part7:geom:family}
 \begin{gathered}
 P=\prod_{i=1}^n x_i,\qquad
 M_i=\prod_{j\ne i}x_j^{a_{ij}},\qquad
 G=1-\sum_{i=1}^n M_i,\qquad Q_i=P/x_i,\\
 R_A=\C[x_1,\ldots,x_n,z]/(zP-G),\qquad X_A=\Spec R_A.
 \end{gathered}
\end{equation}
For a function $f$, $D(f)$ denotes its nonvanishing locus.

\begin{proposition}\label{part7:geom:geometry}
The variety $X_A$ is smooth, rational and factorial of dimension $n$. Its units are $\C^*$ and $\Pic(X_A)=0$. The open set $T=D(P)$ is the torus $(\C^*)^n$, and its complement is the disjoint union
\begin{equation}\label{part7:geom:boundary}
 E_i=V(x_i)=\{x_i=0,\ M_i=1\}
 \cong\A^1\times(\Gm)^{n-2},\qquad 1\leq i\leq n.
\end{equation}
Each $E_i$ is the reduced principal divisor of $x_i$. The integral model
\[
 \mathscr X_A=\Spec\Z[x_1,\ldots,x_n,z]/(zP-G)
\]
is smooth over $\Z$ and has the same split strata. Consequently
\begin{equation}\label{part7:geom:counts}
 [X_A]=(\mathbb L-1)^n+n\mathbb L(\mathbb L-1)^{n-2},\qquad
 \#\mathscr X_A(\mathbb F_q)=(q-1)^n+nq(q-1)^{n-2},
\end{equation}
where $\mathbb L=[\A^1]$ in the Grothendieck ring of varieties.
\end{proposition}
\begin{proof}
For every $i$, setting $x_i=0$ in $G$ gives $1-M_i$. This polynomial is nonzero and has constant term one, so no $x_i$ divides $G$. Hence $\gcd(P,G)=1$. The polynomial $zP-G$, regarded as a polynomial in $z$ over $\C[x_1,\ldots,x_n]$, is primitive and linear over the fraction field. Gauss's lemma makes it irreducible, and thus prime in this polynomial unique factorization domain. Therefore $R_A$ is a domain. Localizing at $P$ eliminates $z$ and identifies $R_A[P^{-1}]$ with $\C[x_1^{\pm1},\ldots,x_n^{\pm1}]$. This proves the dimension and rationality assertions.

If $x_i=x_j=0$ for distinct indices, then $P$ and every $M_h$ vanish: even $M_i$ contains $x_j$ and $M_j$ contains $x_i$. The defining equation would give $0=1$. Thus at most one coordinate vanishes. On $x_i=0$, the equation is $M_i=1$, which also makes every $x_j$, $j\ne i$, invertible. Put
\begin{equation}\label{part7:geom:lattices}
 V=\bigoplus_{j=1}^n\Z e_j,\qquad
 W_i=\bigoplus_{j\ne i}\Z e_j,\qquad
 a_i=\sum_{j\ne i}a_{ij}e_j,\qquad
 L_i=W_i/\Z a_i,
\end{equation}
and let $q_i:W_i\to L_i$ be the quotient. Row primitivity says that $a_i$ extends to an integral basis of $W_i$. In the associated Laurent coordinates, $M_i=1$ is one coordinate set equal to one. The remaining character lattice is the free group $L_i$ of rank $n-2$. The coordinate $z$ is unrestricted. This proves \eqref{part7:geom:boundary}, including its validity over $\Z$.

Write $H=zP-1+\sum_iM_i$. On $T$, $\partial H/\partial z=P$ is invertible. On $E_i$, for $j\ne i$ one has
\[
 \left.\frac{\partial H}{\partial x_j}\right|_{E_i}
 =\frac{a_{ij}}{x_j}.
\]
Indeed, every other term still contains a positive power of $x_i$. Over a field of any characteristic, at least one $a_{ij}$ in row $i$ is nonzero, since their integer gcd is one. The Jacobian criterion therefore proves smoothness of every geometric fibre. To check flatness over $\Z$, choose a monomial order with $z$ preceding the other variables. The leading term of $H$ is $zP$ with coefficient one. Division by this monic polynomial gives a $\Z$-basis consisting of monomials not divisible by $zP$: a nonzero multiple of $H$ has leading monomial divisible by $zP$, so the remainder is unique. The coordinate ring is thus free over $\Z$. Flatness, finite presentation and the smoothness of the geometric fibres give smoothness over $\Z$.

The quotient $R_A/(x_i)$ is the domain described in \eqref{part7:geom:boundary}. Since $X_A$ is smooth, $(x_i)$ is a height-one prime and $\operatorname{div}(x_i)=E_i$ with multiplicity one. The divisor localization sequence is
\[
 \bigoplus_{i=1}^n\Z[E_i]\longrightarrow
 \operatorname{Cl}(X_A)\longrightarrow\operatorname{Cl}(T)\longrightarrow0.
\]
The last group is zero because a Laurent polynomial ring is factorial, and the first map is zero because every $E_i$ is principal. Hence $\operatorname{Cl}(X_A)=0$. The regular affine ring $R_A$ is therefore factorial, and its Picard group vanishes. A unit restricts on $T$ to $c\prod_i x_i^{b_i}$ with $c\in\C^*$ and $b_i\in\Z$. Its valuation along $E_i$ is $b_i$. Applying regularity to the unit and its inverse gives $b_i\geq0$ and $-b_i\geq0$, hence $b_i=0$ for all $i$. Finally, additivity for the disjoint strata $T,E_1,\ldots,E_n$ gives both formulas in \eqref{part7:geom:counts}.
\end{proof}

\subsection{The full LP algebra}\label{part7:geom:lp}
We use Laurent phenomenon (LP) seeds and mutation over the coefficient field $\C$ as in Lam--Pylyavskyy~\cite[Section 2]{part7:LP}. A seed consists of a transcendence basis and irreducible exchange polynomials, with the $i$th exchange independent of the $i$th variable and divisible by no seed variable. Mutation replaces $x_i$ by $\widehat F_i/x_i$, where $\widehat F_i$ is the normalized exchange Laurent polynomial, and transforms the other exchange polynomials by the LP mutation rule. The LP algebra $\mathcal A$ is generated by the variables in all seeds obtained by finite mutation sequences. The upper LP algebra $\mathcal U$ is the intersection of their Laurent polynomial rings inside $\C(x_1,\ldots,x_n)$. All $n$ variables in the seed below are mutable.

\begin{proposition}\label{part7:geom:LP}
The polynomials $F_i=1-M_i$ define an LP seed with initial variables $x_1,\ldots,x_n$. Its normalized exchanges satisfy $\widehat F_i=F_i$. If
\begin{equation}\label{part7:geom:yi}
 y_i=\frac{1-M_i}{x_i}
     =zQ_i+\sum_{j\ne i}\frac{M_j}{x_i},
\end{equation}
then
\begin{equation}\label{part7:geom:LPidentity}
 \mathcal A=\mathcal U=R_A
 =\C[x_1,\ldots,x_n,y_1,\ldots,y_n].
\end{equation}
\end{proposition}
\begin{proof}
The primitive character $a_i$ extends to an integral basis of $W_i$, so a Laurent change of coordinates turns $F_i$ into $1-u$ for one Laurent variable $u$. Hence $F_i$ is irreducible in the Laurent ring. If it factored in the polynomial ring, a factor becoming a Laurent unit would be a scalar times a monomial. Its constant term one excludes a nonconstant monomial factor. Thus $F_i$ is irreducible in the polynomial ring as well. It is independent of $x_i$ and divisible by no variable, as required.

For $j\ne i$, LP normalization tests the divisibility by $F_j$ after substituting $x_j=F_j/u$ in $F_i$, where $u$ is a new variable. Since $F_i|_{x_j=0}=1$, the coefficient of $u^0$ in this substitution is one. No positive power of $F_j$ divides the result in the Laurent coefficient ring. Therefore no negative power of $x_j$ occurs in the normalization, and $\widehat F_i=F_i$. This proves that $y_i$ is the first mutated variable. Positivity of the exponents makes each $M_j/x_i$, $j\ne i$, a polynomial, so \eqref{part7:geom:yi} proves that $y_i\in R_A$.

Expanding the product of the exchange polynomials gives
\begin{equation}\label{part7:geom:loweridentity}
 \prod_{i=1}^n y_i
 =z+\sum_{\substack{S\subseteq\{1,\ldots,n\}\\ |S|\geq2}}
      (-1)^{|S|}\frac{\prod_{i\in S}M_i}{P}.
\end{equation}
Every summand on the right after $z$ is a polynomial. Indeed, if $i,j\in S$ are distinct, then $M_j$ contains $x_i$, $M_i$ contains $x_j$, and both contain every other coordinate with positive exponent. Thus $P$ divides $M_iM_j$, and hence divides $\prod_{i\in S}M_i$. Formula~\eqref{part7:geom:loweridentity} puts $z$ in $\C[x_1,\ldots,x_n,y_1,\ldots,y_n]$, proving that these $2n$ elements generate $R_A$.

For the reverse inclusion from the upper algebra, use the initial and adjacent Laurent charts. On $U_i=D(Q_i)$, equation \eqref{part7:geom:yi} gives
\begin{equation}\label{part7:geom:chart}
 R_A[Q_i^{-1}]
 \cong\C[x_j^{\pm1}:j\ne i][x_i,y_i]/(x_iy_i-(1-M_i)).
\end{equation}
The inverse map sends $z$ to $(y_i-\sum_{j\ne i}M_j/x_i)/Q_i$, whose summands are regular. After inverting $y_i$, the variable $x_i=(1-M_i)/y_i$ is eliminated. Thus the adjacent Laurent ring is
\[
 \mathcal L_i=\C[y_i^{\pm1},x_j^{\pm1}:j\ne i]
             =R_A[(Q_iy_i)^{-1}],
\]
and the initial Laurent ring is $\mathcal L_0=R_A[P^{-1}]$.

Every height-one prime of $R_A$ either avoids $P$ or contains one $x_i$. In the second case it equals the height-one prime $(x_i)$. This prime avoids $Q_i$. It also avoids $y_i$, because modulo $x_i$ formula \eqref{part7:geom:yi} is a degree-one polynomial in the free variable $z$ with nonzero leading coefficient $Q_i$. Hence every height-one prime lies in the initial or an adjacent Laurent chart. Normality and the height-one intersection formula now imply
\[
 \mathcal L_0\cap\bigcap_{i=1}^n\mathcal L_i=R_A.
\]
The LP Laurent theorem~\cite[Theorem 5.1]{part7:LP} gives $\mathcal A\subseteq\mathcal U$. By definition, $\mathcal U$ is contained in the displayed finite intersection. The initial variables and their first mutations generate $R_A$, so $R_A\subseteq\mathcal A$. These inclusions prove \eqref{part7:geom:LPidentity}.
\end{proof}

\section{Topology and residues}\label{part7:geom:topology}

\subsection{A finite homotopy model}
Write $Y=X_A^{\mathrm{an}}$. Under the usual winding-number convention, $e_j\in V$ is the class in $H^1(T,\Z)$ of the coordinate $x_j:T\to\C^*$. The lattices in \eqref{part7:geom:lattices} identify
\[
 H^*(T,\Z)=\Lambda^*V,\qquad H^*(E_i,\Z)=\Lambda^*L_i.
\]

\begin{proposition}\label{part7:geom:model}
The space $Y$ is simply connected and has the homotopy type of a finite CW complex of dimension at most $n$. There is a homotopy pushout
\begin{equation}\label{part7:geom:pushout}
 \begin{matrix}
 \bigsqcup_i H_i&\longrightarrow&T\\
 \big\downarrow&&\big\downarrow\\
 \bigsqcup_i E_i&\longrightarrow&Y,
 \end{matrix}
\end{equation}
where $H_i\simeq E_i\times S^1$. If $s_i$ is the positively oriented normal-circle class, then
\begin{equation}\label{part7:geom:attach}
 H^1(H_i,\Z)=\Z s_i\oplus L_i,\qquad
 f_i^*e_i=s_i,\qquad f_i^*e_j=q_i(e_j)\quad(j\ne i),
\end{equation}
for the attaching map $f_i:H_i\to T$; the map to $E_i$ kills $s_i$.
\end{proposition}
\begin{proof}
The disjoint smooth divisors $E_i$ admit pairwise disjoint tubular neighborhoods $N_i$ in $Y$. The differential of the reduced defining function $x_i$ trivializes their conormal line bundles, and hence their normal line bundles. Thus
\[
 N_i\simeq E_i,\qquad H_i:=N_i\cap T\simeq E_i\times S^1.
\]
These statements allow disc radii varying continuously over the noncompact base. The cover $Y=T\cup\bigsqcup_iN_i$ gives a homotopy pushout, and replacing $N_i$ by its deformation retract $E_i$ gives \eqref{part7:geom:pushout}.

The coordinate $x_i$ winds once on a positively oriented normal circle and is framed by its own nonzero normal derivative. In this framing it is homotopic, on the punctured normal disc bundle, to the normal coordinate. Thus it has no base component in $H^1(H_i,\Z)$. Each $x_j$, $j\ne i$, extends as a nonvanishing function over $N_i$, so its normal winding is zero and its base class is the character $q_i(e_j)$. These observations prove \eqref{part7:geom:attach}. The retraction to $E_i$ is the projection of the trivial normal circle bundle.

The spaces $T$, $E_i$ and $H_i$ have the homotopy types of real tori of dimensions $n$, $n-2$ and $n-1$, respectively. A map into $T\simeq K(\Z^n,1)$ is determined up to homotopy by its induced homomorphism on fundamental groups, equivalently by the dual map in degree-one cohomology. Replace the pieces by these compact tori and the arrows by cellular maps in the homotopy classes specified in \eqref{part7:geom:attach}. The resulting double mapping cylinder is a finite CW model for the homotopy pushout. Its cells come from the pieces and the cylinders on the $H_i$, and therefore
\begin{equation}\label{part7:geom:cw}
 \dim_{\mathrm{CW}}Y\leq n.
\end{equation}

For simple connectivity, any loop in $Y$ can be moved away from the real codimension-two divisor $\bigsqcup_iE_i$ by transversality. Thus $\pi_1(T)\to\pi_1(Y)$ is surjective. A null-homotopy transverse to the divisor has finitely many intersection points; deleting small discs about them shows that the kernel is normally generated by the divisor meridians. The meridian about $E_i$ represents the $i$th standard basis element of $\pi_1(T)=\Z^n$ by \eqref{part7:geom:attach}. All these generators vanish in $Y$, so $\pi_1(Y)=1$. Complex comparison for finite \'etale covers also gives $\pi_1^{\mathrm{\acute et}}(X_A)=1$.
\end{proof}

\subsection{Integral cohomology}
Let $\iota_i$ be contraction by the dual of $e_i$: on an ordered monomial $e_{j_1}\wedge\cdots\wedge e_{j_k}$ it is zero if $i$ is absent, and removes $e_{j_h}$ with sign $(-1)^{h-1}$ if $j_h=i$. For $k\geq1$ define
\begin{equation}\label{part7:geom:delta}
 \delta_k:\Lambda^kV\longrightarrow\bigoplus_{i=1}^n\Lambda^{k-1}L_i,
 \qquad
 \delta_k(\omega)=\bigl((\Lambda^{k-1}q_i)(\iota_i\omega)\bigr)_i.
\end{equation}
Set $\delta_0:\Z\to0$, and interpret negative exterior powers as zero. We write $q_i$ for its induced maps on exterior powers as well.

\begin{theorem}\label{part7:geom:cohomology}
For each $k\geq1$ there is an exact sequence
\begin{equation}\label{part7:geom:gysin}
 0\longrightarrow\coker\delta_{k-1}\longrightarrow H^k(Y,\Z)
 \longrightarrow\ker\delta_k\longrightarrow0,
\end{equation}
which splits as a sequence of abelian groups. In particular,
\begin{equation}\label{part7:geom:vanishing}
 H^0(Y,\Z)=\Z,\qquad H^1(Y,\Z)=H^2(Y,\Z)=0,
 \qquad H^k(Y,\Z)=0\quad(k>n),
\end{equation}
and
\begin{equation}\label{part7:geom:top}
 H^n(Y,\Z)\cong\Z\oplus\coker A.
\end{equation}
\end{theorem}
\begin{proof}
Excision and the Thom isomorphism for each oriented complex normal line give
\[
 H^k(Y,T;\Z)\cong\bigoplus_iH^{k-2}(E_i,\Z).
\]
The boundary homomorphism is obtained by restriction to $H_i$ and integration over its oriented normal circle. Write an exterior class uniquely as $\omega=\omega_0+e_i\wedge\iota_i\omega$, where $\omega_0$ has no $e_i$ factor. Formula \eqref{part7:geom:attach} gives
\[
 f_i^*\omega=q_i(\omega_0)+s_i\wedge q_i(\iota_i\omega).
\]
Integration over the circle extracts $q_i(\iota_i\omega)$. Thus the boundary homomorphism is exactly \eqref{part7:geom:delta}. The long exact sequence of the pair is consequently
\[
 \Lambda^{k-1}V\xrightarrow{\delta_{k-1}}
 \bigoplus_i\Lambda^{k-2}L_i\longrightarrow H^k(Y,\Z)
 \longrightarrow\Lambda^kV\xrightarrow{\delta_k}
 \bigoplus_i\Lambda^{k-1}L_i.
\]
It gives \eqref{part7:geom:gysin}. The kernel on the right is a subgroup of a free abelian group and is free, so this short exact sequence splits.

The map $\delta_1$ is the identity $\Z^n\to\Z^n$. For $\omega\in\Lambda^2V\otimes\Q$, write its alternating coefficients as $b_{ij}$, so $\iota_i\omega=\sum_{j\ne i}b_{ij}e_j$. If $\delta_2\omega=0$, there are rational numbers $\lambda_i$ with $b_{ij}=\lambda_i a_{ij}$. Alternation gives
\begin{equation}\label{part7:geom:edge}
 a_{ij}\lambda_i+a_{ji}\lambda_j=0\qquad(i<j).
\end{equation}
If some $\lambda_i$ were nonzero, every other $\lambda_j$ would be a nonzero negative multiple of it. For distinct $i,j,h$, the edge $jh$ would then relate two numbers of the same sign by a negative factor, a contradiction. Hence $\omega=0$. Thus $\delta_2$ is injective and \eqref{part7:geom:gysin} gives $H^1=H^2=0$. The ranks $\rank V=n$ and $\rank L_i=n-2$ give vanishing above $n$ directly from the same exact sequence.

For the last nonzero residue, put $\Omega=e_1\wedge\cdots\wedge e_n$ and $\omega_j=\iota_j\Omega$. These form an integral basis of $\Lambda^{n-1}V$. Identify $\Lambda^{n-2}L_i$ with $\Z$ by assigning to a lift $\widetilde\eta\in\Lambda^{n-2}W_i$ the coefficient of $\Omega$ in $e_i\wedge a_i\wedge\widetilde\eta$. A different lift differs by a multiple of $a_i$ in the exterior algebra, so the value is well-defined. Since $a_i$ is primitive, it is an integral isomorphism. For $i=j$ the contraction $\iota_i\omega_i$ is zero. For $i\ne j$ one has $e_i\wedge\iota_i\omega_j=\omega_j$, and hence
\[
 e_i\wedge a_i\wedge\iota_i\omega_j
 =-a_i\wedge\omega_j=-a_{ij}\Omega.
\]
The matrix of $\delta_{n-1}$ is therefore $-A$. The map $\delta_n$ has zero target and kernel $\Lambda^nV=\Z$. Applying \eqref{part7:geom:gysin} proves \eqref{part7:geom:top}.
\end{proof}

\section{The Brauer group and finite group realization}\label{part7:geom:brauersection}

The algebraic Brauer group $\Br(X_A)$ consists of Morita equivalence classes of Azumaya algebras; its operation is tensor product. Define
\begin{equation}\label{part7:geom:C}
 C_A:\Z^n\longrightarrow\Z^{\binom n2},\qquad
 (C_A\lambda)_{ij}=a_{ij}\lambda_i+a_{ji}\lambda_j\quad(i<j),
 \qquad D_A=\coker C_A^t.
\end{equation}
\begin{theorem}\label{part7:geom:brauer}
The group $D_A$ is finite, and there are isomorphisms
\begin{equation}\label{part7:geom:brauerformula}
 \Br(X_A)\cong
 \ker\bigl(C_A:(\Q/\Z)^n\to(\Q/\Z)^{\binom n2}\bigr)
 =D_A^\vee,
 \qquad \pi_2(Y)\cong D_A.
\end{equation}
Analytification induces an isomorphism
\begin{equation}\label{part7:geom:analytic}
 \Br(X_A)\xrightarrow{\sim}\Br_{\mathrm{hol}}(Y)
 \cong H^3(Y,\Z)_{\mathrm{tors}}.
\end{equation}
\end{theorem}
\begin{proof}
Fix $m\geq1$ and use $\zeta_m=\exp(2\pi\sqrt{-1}/m)$ to identify $\mu_m$ with $\Z/m$. The symbol $(u,v)_m$ denotes the Brauer class of the algebra generated by $U,V$ with $U^m=u$, $V^m=v$ and $UV=\zeta_mVU$. We use the cup-product convention in which $(x_i,x_j)_m$ has coefficient $e_i\wedge e_j$; see~\cite[Section~2.5 and Proposition~4.7.1]{part7:GS}. Complex comparison and the finite-coefficient version of the preceding Gysin sequence give
\begin{equation}\label{part7:geom:finitegysin}
 \begin{split}
 H^1(T,\mu_m)&\longrightarrow\bigoplus_iH^0(E_i,\Z/m)
 \longrightarrow H^2(X_A,\mu_m)\\
 &\longrightarrow H^2(T,\mu_m)
 \xrightarrow{\partial}\bigoplus_iH^1(E_i,\Z/m).
 \end{split}
\end{equation}
Here the groups involving $\mu_m$ may equivalently be computed in the \'etale topology~\cite[Sections 16 and 21]{part7:Milne}. The first arrow is the reduction of $\delta_1$, hence is the identity. Thus $H^2(X_A,\mu_m)$ injects into $H^2(T,\mu_m)$ with image $\ker\partial$.

For either $Z=X_A$ or $Z=T$, the Kummer exact sequence gives
\[
 0\longrightarrow\Pic(Z)/m\longrightarrow H^2(Z,\mu_m)
 \longrightarrow H^2(Z,\mathbb G_m)[m]\longrightarrow0.
\]
Both Picard groups vanish. Both schemes are affine, so they have an ample invertible sheaf, and Gabber's theorem identifies the torsion in $H^2(Z,\mathbb G_m)$ with the Azumaya Brauer group~\cite[Theorem 1.1]{part7:Gabber}. Consequently \eqref{part7:geom:finitegysin} computes $\Br(X_A)[m]$ inside $\Br(T)[m]$.

The torus cohomology is the exterior algebra on the coordinate Kummer classes. A class in $\Br(T)[m]$ has a unique expression
\[
 \sum_{i<j}b_{ij}(x_i,x_j)_m,
 \qquad b_{ij}\in\Z/m.
\]
Extend its coefficients by $b_{ji}=-b_{ij}$ and $b_{ii}=0$. Normal-circle integration as in the proof of Theorem~\ref{part7:geom:cohomology} identifies its residue at $E_i$ with
\begin{equation}\label{part7:geom:residue}
 q_i\left(\sum_{j\ne i}b_{ij}e_j\right)\in L_i\otimes\Z/m.
\end{equation}
The exact sequence $0\to\Z a_i\to W_i\to L_i\to0$ splits over $\Z$, so it stays exact modulo every $m$. The residue vanishes exactly when
\[
 b_{ij}=\lambda_i a_{ij}\quad(j\ne i)
\]
for a unique $\lambda_i\in\Z/m$. Uniqueness follows by choosing integers $c_j$ with $\sum_{j\ne i}c_j a_{ij}=1$ and recovering $\lambda_i=\sum_{j\ne i}c_j b_{ij}$. Alternation of the coefficients is then precisely the system \eqref{part7:geom:edge} modulo $m$. Passing to the compatible direct limit over $m$ gives the kernel in \eqref{part7:geom:brauerformula}. A homomorphism $D_A\to\Q/\Z$ is exactly a tuple annihilating all columns of $C_A^t$, which gives its equality with $D_A^\vee$.

The rational kernel of $C_A$ is zero by the same positive-triangle argument used for \eqref{part7:geom:edge}. Hence $C_A$ has column rank $n$ and $D_A$ is finite. By Proposition~\ref{part7:geom:model}, $H_2(Y,\Z)$ is finitely generated and $H_1(Y,\Z)=0$. The integral universal coefficient theorem and $H^2(Y,\Z)=0$ give $\Hom(H_2(Y,\Z),\Z)=0$, so $H_2(Y,\Z)$ is finite. Kummer comparison and the vanishing Picard group give
\[
 \Br(X_A)\cong H^2(Y,\Q/\Z)
 \cong\Hom(H_2(Y,\Z),\Q/\Z).
\]
The direct limit commutes with cohomology on the finite CW model, and $\Q/\Z$ is injective as an abelian group. Dualizing the resulting isomorphism of finite groups gives $H_2(Y,\Z)\cong D_A$. Since $Y$ is simply connected, the degree-two Hurewicz isomorphism gives $\pi_2(Y)\cong H_2(Y,\Z)$.

Finally, $Y$ is Stein. Vanishing of positive-degree coherent cohomology and the exponential sequence give
\[
 \Pic_{\mathrm{hol}}(Y)=H^2(Y,\Z)=0,\qquad
 H^2(Y,\OO_Y^*)_{\mathrm{tors}}=H^3(Y,\Z)_{\mathrm{tors}}.
\]
The algebraic and analytic Kummer sequences have zero Picard terms and are identified by finite-coefficient complex comparison. Every analytic torsion class therefore comes from an algebraic Azumaya class, whose analytification represents it holomorphically. The natural map from holomorphic Azumaya classes to $H^2(Y,\OO_Y^*)_{\mathrm{tors}}$ is injective: a zero scalar obstruction lifts the projective transition functions to a holomorphic vector bundle and makes the algebra its endomorphism algebra. This proves \eqref{part7:geom:analytic}, with the comparison map given by analytification.
\end{proof}

\subsection{Groups at a fixed dimension}\label{part7:geom:groupsection}
Let $d(D)$ denote the minimum number of generators of a finite abelian group $D$.

\begin{theorem}\label{part7:geom:realization}
As $A$ varies under \eqref{part7:geom:hyp}, the possible abstract groups $D_A$, and hence the possible groups $\Br(X_A)$ and $\pi_2(Y)$, are exactly
\[
 \begin{cases}
 \text{the nontrivial finite cyclic groups},&n=3,\\
 \text{the finite abelian groups $D$ with $d(D)\leq\lfloor n/2\rfloor$},&n\geq4.
 \end{cases}
\]
\end{theorem}
\begin{proof}
For a prime $p$, the $p$-torsion of $\Br(X_A)$ is the kernel of $C_A$ over $\mathbb F_p$. On the vertices $1,\ldots,n$, join $i$ and $j$ when both $a_{ij}$ and $a_{ji}$ are nonzero modulo $p$. An edge equation expresses either kernel variable as a nonzero multiple of the other. Each connected component therefore contributes at most one free scalar; an inconsistent cycle forces that scalar to zero. If exactly one of $a_{ij},a_{ji}$ is nonzero, its equation kills the variable on that side and thus the whole component containing it. A component contributing a nonzero scalar cannot be an isolated vertex $i$: row primitivity supplies a $j$ with $a_{ij}\ne0\pmod p$, and isolation forces $a_{ji}=0$, killing the variable. Each contributing component has at least two vertices. Hence
\[
 \dim_{\mathbb F_p}\Br(X_A)[p]\leq\lfloor n/2\rfloor.
\]
For a finite abelian group the minimum number of generators is the maximum of its $p$-ranks. The bound follows, for both $D_A$ and its finite dual.

For realization in even dimension, write $n=2r\geq4$ and
\[
 D=\bigoplus_{s=1}^r\Z/d_s,\qquad d_s\geq1,
\]
using trivial summands if necessary. Label each pair of vertices $u_s=2s-1$, $v_s=2s$. Set $a_{u_sv_s}=a_{v_su_s}=1$. For $s<t$, assign every entry from the $s$th pair to the $t$th pair the value $d_s$, and every entry in the reverse direction the value $d_t$, except that $a_{v_tv_s}=2d_t$. All off-diagonal entries are positive, and every row contains a one.

Use generators $h_1,\ldots,h_n$ for the presentation of $D_A$ in \eqref{part7:geom:C}. The relation internal to the $s$th pair gives $h_{v_s}=-h_{u_s}$. Put $g_s=h_{u_s}$. For $s<t$, the $u_su_t$ and $v_sv_t$ relations become
\[
 d_sg_s+d_tg_t=0,\qquad -d_sg_s-2d_tg_t=0.
\]
Adding them gives $d_tg_t=0$, and the first then gives $d_sg_s=0$. Conversely those two torsion relations imply all four cross-pair edge relations, including $d_sg_s-d_tg_t=0$ and $-d_sg_s+d_tg_t=0$. Since $r\geq2$, every pair participates in such a comparison. Thus the entire presentation reduces to the independent relations $d_sg_s=0$, proving $D_A\cong D$.

For $n=2r+1\geq5$, start with this matrix on the first $2r$ vertices and add the vertex $v=2r+1$. Set
\[
 a_{vj}=1,\qquad a_{jv}=d_{\lceil j/2\rceil}
 \quad(1\leq j\leq2r).
\]
The old rows retain an entry one, and the new row consists of ones. The new relations are $h_v+d_sg_s=0$ and $h_v-d_sg_s=0$. The old relations already give $d_sg_s=0$, so the new ones impose only $h_v=0$. The presented group is again $D$.

When $n=3$, the generator bound makes $D_A$ cyclic. The square matrix $C_A$ has
\[
 |\det C_A|=a_{12}a_{31}a_{23}+a_{21}a_{13}a_{32}\geq2,
\]
so this cyclic group is nontrivial. For every $m\geq2$, take
\begin{equation}\label{part7:geom:threefold}
 A_m=\begin{pmatrix}0&1&1\\1&0&1\\1&m-1&0\end{pmatrix},\qquad
 X_m=\{zx_1x_2x_3=1-x_2x_3-x_1x_3-x_1x_2^{m-1}\}.
\end{equation}
Its edge matrix is
\[
 C_m=\begin{pmatrix}1&1&0\\1&0&1\\0&1&m-1\end{pmatrix}.
\]
It has determinant $-m$ and a $2\times2$ minor of absolute value one. Thus its Smith invariants are $1,1,m$, and $D_{A_m}=\Z/m$. This proves the last realization statement and the theorem.
\end{proof}

For the threefold in \eqref{part7:geom:threefold}, formulas \eqref{part7:geom:top}, \eqref{part7:geom:brauerformula} and \eqref{part7:geom:counts} specialize to
\[
 \Br(X_m)\cong\pi_2(X_m^{\mathrm{an}})\cong\Z/m,
 \qquad H^3(X_m^{\mathrm{an}},\Z)\cong\Z\oplus\Z/m,
 \qquad \#\mathscr X_{A_m}(\mathbb F_q)=q^3-1.
\]
Indeed, $A_m$ has determinant $m$ and a unit $2\times2$ minor, so $\coker A_m\cong\Z/m$.

\section{The cyclic family}\label{part7:sec:class}

We apply the preceding results to the matrix $A_{n,d}$ in \eqref{part7:eq:cyclicA}. Each row before the last contains a one, and the last row is primitive because $\gcd(d-1,2d-1)=1$.

Write $g_1,\ldots,g_n$ for the generators of the presentation of $D_A=\coker C_A^t$. The relation for an edge $i<j$ is
\[
 a_{ij}g_i+a_{ji}g_j=0.
\]
The edges to $n$ give
\[
 g_j=-(d-1)g_n\quad(2\leq j<n),\qquad g_1=-(2d-1)g_n.
\]
The edge $(2,3)$, which exists for $n\geq4$, then gives $d(d-1)g_n=0$, and the edge $(1,2)$ gives $d^2g_n=0$. Every edge between vertices in $\{2,\ldots,n-1\}$ gives the first relation; every edge from $1$ to one of these vertices gives the second. The presentation therefore reduces to one generator with these two relations. Since $\gcd(d(d-1),d^2)=d$,
\begin{equation}\label{part7:eq:cyclicbr}
 D_{A_{n,d}}\cong\Z/d,\qquad \Br(X_{n,d})\cong\Z/d.
\end{equation}

Let $B_n=(b_{ij})$ be the alternating integer matrix with $b_{ij}=1$ for $i<j$, and let
\begin{equation}\label{part7:eq:theta}
 \Theta=\sum_{i<j}e_i\wedge e_j\in\Lambda^2V
\end{equation}
be its corresponding exterior form. Here $V=\Z^n$ is the character lattice, identified with $H^1(T,\Z)$ by the coordinate circles. The $i$th row of $A_{n,d}$ is congruent modulo $d$ to the $i$th row of $B_n$. Hence
\[
 q_i(\iota_i\Theta)=0\quad\text{in }L_i/dL_i.
\]
The residue criterion proves that \eqref{part7:eq:alpha} extends from $T$ to $X_{n,d}$. The coefficient of $e_1\wedge e_2$ is one modulo $d$, so its restriction to $T$ has order $d$. Injectivity of Brauer restriction and \eqref{part7:eq:cyclicbr} show that $\alpha$ generates the entire group.

For a nonzero class $\beta=k\alpha$, choose $1\leq k<d$ and put
\begin{equation}\label{part7:eq:periodreduction}
 g=\gcd(k,d),\qquad e=d/g,\qquad t=k/g.
\end{equation}
Then $\per(\beta)=e$, $\gcd(t,e)=1$, and its torus coefficient is $t\Theta/e$ under the identification
\[
 \Br(T)=\Lambda^2V\otimes\Q/\Z.
\]
Since $e\mid d$, the congruence $A_{n,d}\equiv B_n\pmod e$ holds. We use this reduced period and unit coefficient in both degree calculations.

\section{A division algebra on the torus}\label{part7:sec:support}

For the algebraic construction, let $n\geq3$, let $e\geq2$, and let $A$ have zero diagonal, positive off-diagonal entries and primitive rows. Suppose
\begin{equation}\label{part7:eq:congruence}
 A\equiv B_n\pmod e.
\end{equation}
Let $t\in\Z$ satisfy $\gcd(t,e)=1$, and put $r=\lfloor n/2\rfloor$. The residue formula gives a unique class $\beta\in\Br(X_A)$ whose restriction to $T$ has coefficient $t\Theta/e$. We construct its representative of minimum algebraic degree. We write $x^w=\prod_{j=1}^n x_j^{w_j}$ for $w=(w_1,\ldots,w_n)\in V=\Z^n$.

\subsection{The integral symplectic lattice}

For $1\leq j\leq r$, define
\begin{equation}\label{part7:eq:f}
 h_{2j-1}=e_{2j-1}-\sum_{k>2j}e_k,
 \qquad h_{2j}=e_{2j}+\sum_{k>2j}e_k.
\end{equation}
Let $\Phi$ be the matrix with these $2r$ columns, and let $J$ be the block diagonal matrix with $r$ blocks $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$. Then
\begin{equation}\label{part7:eq:factorB}
 B_n=\Phi J\Phi^t,
 \qquad \Theta=\sum_{j=1}^r h_{2j-1}\wedge h_{2j}.
\end{equation}
Indeed, if $S=e_3+\cdots+e_n$, then
\[
 (e_1-S)\wedge(e_2+S)
 =e_1\wedge e_2+\sum_{k=3}^n(e_1\wedge e_k+e_2\wedge e_k).
\]
Subtracting this expression from $\Theta$ leaves the same expression in the coordinates $e_3,\ldots,e_n$. Repetition proves both identities in \eqref{part7:eq:factorB}.

Set $W=\bigoplus_{j=1}^{2r}\Z h_j$. If $n$ is even, the coordinate matrix of the $h_j$ is triangular with diagonal one, so $W=V$. If $n$ is odd, appending $e_n$ gives a triangular matrix with diagonal one. In this case, for
\begin{equation}\label{part7:eq:W}
 \kappa:V\longrightarrow\Z,
 \qquad \kappa(w)=w_1-w_2+w_3-\cdots+w_n,
\end{equation}
we have $\kappa(h_j)=0$ and $\kappa(e_n)=1$. Consequently
\[
 V=W\oplus\Z e_n,\qquad W=\ker\kappa.
\]
Thus $W$ is primitive in either parity. Equation~\eqref{part7:eq:factorB}, the surjectivity of $\Phi^t:V^*\to\Z^{2r}$, and the invertibility of $J$ show that $W=\operatorname{im}(B_n:V^*\to V)$. Define the alternating pairing $\omega$ on $W$ by declaring its matrix in the basis $h_1,\ldots,h_{2r}$ to be $J$. This pairing is unimodular.

\subsection{The center and the generic division algebra}

Choose $\bar t\in\Z$ with $t\bar t\equiv1\pmod e$, and put $\zeta=\zeta_e^{\bar t}$. Over $\OO(T)$ define an algebra $\mathcal B_T$ with invertible generators $\mathsf U_j,\mathsf V_j$, $1\leq j\leq r$, and relations
\begin{equation}\label{part7:eq:qt}
 \mathsf U_j^e=x^{h_{2j-1}},\qquad \mathsf V_j^e=x^{h_{2j}},
 \qquad \mathsf U_j\mathsf V_j=\zeta \mathsf V_j\mathsf U_j.
\end{equation}
Generators belonging to distinct pairs commute.

The monomials $x^{h_j}$, together with $x_n$ in odd dimension, are Laurent coordinates on $T$. Eliminating $x^{h_{2j-1}}$ and $x^{h_{2j}}$ by \eqref{part7:eq:qt} identifies $\mathcal B_T$ with a twisted Laurent algebra. As a complex vector space, it has the basis
\begin{equation}\label{part7:eq:laurentbasis}
 \prod_{j=1}^r \mathsf U_j^{a_j}\mathsf V_j^{b_j}\quad(a_j,b_j\in\Z),
\end{equation}
with an additional independent factor $x_n^c$, $c\in\Z$, in odd dimension. The product of two basis monomials is a nonzero scalar times the basis monomial whose exponent vector is their sum. Order the exponent lattice lexicographically. This order is compatible with addition, so the largest term of a product of two nonzero finite sums is the product of their largest terms. Its coefficient is nonzero. Hence $\mathcal B_T$ is a domain.

A monomial in \eqref{part7:eq:laurentbasis} commutes with every $\mathsf U_j,\mathsf V_j$ exactly when all $a_j,b_j$ are divisible by $e$. For a finite sum, commuting with a fixed generator compares coefficients of distinct basis monomials separately, so the same condition holds term by term. Therefore the full center is $\OO(T)$. Grouping the exponents modulo $e$ gives a free basis
\begin{equation}\label{part7:eq:centralbasis}
 \left\{\prod_j \mathsf U_j^{a_j}\mathsf V_j^{b_j}:0\leq a_j,b_j<e\right\}
\end{equation}
over this center, of cardinality $e^{2r}$.

The closed fibres are matrix algebras. For a single pair with specified nonzero central powers $a,b\in\C^*$, choose $\lambda^e=a$ and $\mu^e=b$. On a basis $\epsilon_0,\ldots,\epsilon_{e-1}$, with subscripts read modulo $e$, set
\[
 U\epsilon_j=\lambda\zeta^j\epsilon_j,
 \qquad V\epsilon_j=\mu\epsilon_{j+1}.
\]
Then $UV=\zeta VU$. The distinct eigenvalues of $U$ yield every diagonal matrix unit by polynomial interpolation; powers of $V$ yield the remaining matrix units. Thus this representation is surjective onto $\Mat_e(\C)$, and the basis \eqref{part7:eq:centralbasis} makes it an isomorphism. Tensoring the $r$ pairs proves that each fibre is $\Mat_{e^r}(\C)$. Hence $\mathcal B_T$ is Azumaya of degree $e^r$.

Let $K=\C(X_A)=\C(x_1,\ldots,x_n)$ and set
\begin{equation}\label{part7:eq:generic}
 D=\mathcal B_T\otimes_{\OO(T)}K.
\end{equation}
Central localization preserves the domain property. Every nonzero element of the finite-dimensional $K$-algebra $D$ acts injectively by left and right multiplication, hence bijectively. It is therefore invertible. The center of $D$ is $K$: if $a/s$ commutes with the original generators, where $a\in\mathcal B_T$ and $0\ne s\in\OO(T)$, then $a$ commutes with those generators and belongs to $\OO(T)$. Thus $D$ is a central division algebra of degree $e^r$.

We identify its Brauer class with the prescribed $\beta$. Replacing $\mathsf U_j$ by $\mathsf U_j^t$ changes the commutation factor to $\zeta_e$ and its central power to $x^{t h_{2j-1}}$. If $pt+qe=1$, then
\[
 \mathsf U_j=(\mathsf U_j^t)^p(x^{h_{2j-1}})^q,
\]
so this replacement preserves the generated algebra. The class of the $j$th pair is consequently $t(x^{h_{2j-1}},x^{h_{2j}})_e$. The exterior description of torus Kummer cohomology makes the symbol pairing alternating and bilinear. Hence \eqref{part7:eq:factorB} gives
\begin{equation}\label{part7:eq:torusclass}
 [\mathcal B_T]=\beta|_T,\qquad \ind_K(\beta)=e^r.
\end{equation}
This is the symplectic torus computation of~\cite[Proposition 4.8]{part7:GP}, in the coordinates used for the boundary construction.

\subsection{Normalized monomials}

Choose $\eta\in\C$ with $\eta^e=(-1)^{e-1}$. For
\[
 w=\sum_{j=1}^r(s_jh_{2j-1}+t_jh_{2j})\in W
\]
define
\begin{equation}\label{part7:eq:Q}
 Q(w)=\eta^{\sum_j s_jt_j}\prod_{j=1}^r\mathsf U_j^{s_j}\mathsf V_j^{t_j},
\end{equation}
with each $\mathsf U_j$ preceding $\mathsf V_j$. All exponents are integers. The commutation relation implies
\[
 (\mathsf U_j^{s_j}\mathsf V_j^{t_j})^e
 =\zeta^{-\binom e2 s_jt_j}\mathsf U_j^{es_j}\mathsf V_j^{et_j}
 =(-1)^{(e-1)s_jt_j}x^{s_j h_{2j-1}+t_j h_{2j}}.
\]
For odd $e$, the exponent $\binom e2$ is divisible by $e$; for even $e$, $\zeta^{e/2}=-1$. This verifies the last equality in both cases. The $e$th power of the scalar in \eqref{part7:eq:Q} cancels the displayed sign. Consequently
\begin{equation}\label{part7:eq:Qidentities}
 Q(w)^e=x^w,
 \qquad Q(w)Q(w')=\zeta^{\omega(w,w')}Q(w')Q(w).
\end{equation}
The same multiplication rule shows that $Q(w+w')$ is a nonzero complex scalar times $Q(w)Q(w')$.

\section{Orders on the boundary charts}\label{part7:sec:orders}

\subsection{An adapted symplectic plane}

Let $v_i=\sum_{j\ne i}(B_n)_{ij}e_j$ be the $i$th row of $B_n$. In column notation $v_i=-B_ne_i\in W$, and $(v_i)_i=0$. For $w\in W$,
\begin{equation}\label{part7:eq:omega}
 \omega(v_i,w)=-w_i.
\end{equation}
Indeed, the coordinates of $v_i$ in the $h$ basis are $-J\Phi^te_i$. Their transpose multiplied by $J$ is $-e_i^t\Phi$, which evaluates to $-w_i$ on the coordinate vector of $w$.

Choose $b_i\in W$ with $(b_i)_i=1$. For even $n$, take $b_i=e_i$. For odd $n$, choose any $j\ne i$ and take
\[
 b_i=e_i-\kappa_i\kappa_j e_j,
 \qquad\kappa_j=(-1)^{j-1}.
\]
Then $\kappa(b_i)=0$ and $\omega(b_i,v_i)=1$. Define
\begin{equation}\label{part7:eq:plane}
 W_i^0=\{w\in W:\omega(w,b_i)=\omega(w,v_i)=0\}.
\end{equation}
For every $w\in W$, the vector
\[
 w-\omega(w,v_i)b_i+\omega(w,b_i)v_i
\]
belongs to $W_i^0$. The same formula is the identity on $W_i^0$ and vanishes on $b_i,v_i$. It proves the integral orthogonal decomposition
\begin{equation}\label{part7:eq:planesplit}
 W=\Z b_i\oplus\Z v_i\oplus W_i^0.
\end{equation}
The first two summands have pairing matrix $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$; hence the restriction to $W_i^0$ is unimodular. To construct a symplectic basis of $W_i^0$, take a primitive vector $u$. Unimodularity implies that the functional $\omega(u,-)$ is primitive, so there is $w$ with $\omega(u,w)=1$. Split off this plane by the displayed projection and repeat. This yields an integral basis
\[
 u_1,w_1,\ldots,u_{r-1},w_{r-1},
 \qquad\omega(u_j,w_k)=\delta_{jk},
\]
with all other pairings between these basis vectors zero. When $r=1$, the complement is zero and this basis is empty. Equation~\eqref{part7:eq:omega} shows that their $i$th coordinates vanish.

By \eqref{part7:eq:congruence},
\begin{equation}\label{part7:eq:centralshift}
 c_i=(a_i-v_i)/e\in W_i.
\end{equation}
Inside $D$, put
\begin{equation}\label{part7:eq:NX}
 \mathsf N_i=x^{c_i}Q(v_i),\qquad X_i=Q(b_i),
 \qquad\rho_i=x^{b_i-e_i},\qquad q=\zeta^{-1}.
\end{equation}
The monomials $x^{c_i}$ and $\rho_i$ involve only the coordinates $x_j$, $j\ne i$, so both are units on $U_i$. By \eqref{part7:eq:Qidentities} and \eqref{part7:eq:omega},
\begin{equation}\label{part7:eq:powersNX}
 \mathsf N_i^e=M_i,\qquad X_i^e=x_i\rho_i,
 \qquad \mathsf N_iX_i=qX_i\mathsf N_i.
\end{equation}

\subsection{The quantum Weyl factor}

The coordinate ring of $U_i=D(Q_i)$ is
\begin{equation}\label{part7:eq:chart}
 R_i=\C[x_j^{\pm1}\ (j\ne i),x_i,y_i]/(x_i y_i-(1-M_i)).
\end{equation}
Indeed $y_i=zQ_i+\sum_{j\ne i}M_j/x_i$ is regular, and this equality also recovers $z$ after inverting $Q_i$. In particular, both $M_i$ and $\rho_i$ are units in $R_i$.

Define $Y_i=X_i^{-1}(1-\mathsf N_i)$ in $D$. Then
\begin{equation}\label{part7:eq:weylrelations}
 \begin{gathered}
 Y_iX_i=qX_iY_i+1-q,\qquad 1-X_iY_i=\mathsf N_i,\\
 Y_i^e=X_i^{-e}\prod_{j=0}^{e-1}(1-q^{-j}\mathsf N_i)
      =\frac{1-M_i}{x_i\rho_i}=\frac{y_i}{\rho_i}.
 \end{gathered}
\end{equation}
For the first equality, $Y_iX_i=1-q\mathsf N_i$, whereas $X_iY_i=1-\mathsf N_i$. For the power calculation, move each successive $X_i^{-1}$ to the left using $\mathsf N_iX_i=qX_i\mathsf N_i$, then reindex the full period to obtain $\prod_{j=0}^{e-1}(1-q^{-j}\mathsf N_i)=\prod_{j=0}^{e-1}(1-q^j\mathsf N_i)=1-\mathsf N_i^e$.

The following quantum Weyl calculation supplies the boundary factor; see~\cite[Theorems 6.1 and 6.2]{part7:BY} for the general root-of-unity theory.

\begin{lemma}\label{part7:lem:weyl}
For a primitive $e$th root $q$, $e\geq2$, let
\[
 W_q=\C\langle X,Y\rangle/(YX-qXY-(1-q)),
 \qquad S=X^e,\quad T'=Y^e.
\]
The elements $S,T'$ generate a central polynomial ring, over which $W_q$ is free of rank $e^2$. If $N=1-XY$ and $\Delta=1-ST'$, then
\[
 NX=qXN,\qquad N^e=\Delta,
\]
and $W_q[\Delta^{-1}]$ is Azumaya of degree $e$ over $\C[S,T',\Delta^{-1}]$.
\end{lemma}

\begin{proof}
The relation presents the Ore extension $\C[X][Y;\sigma,\delta]$, where $\sigma(X)=qX$ and $\delta(X)=1-q$. Thus the monomials $X^aY^b$, $a,b\geq0$, form a basis. Induction gives
\[
 YX^j=q^jX^jY+(1-q^j)X^{j-1},
 \qquad Y^jX=q^jXY^j+(1-q^j)Y^{j-1}.
\]
Taking $j=e$ proves centrality of $S,T'$. The basis proves their algebraic independence; grouping $a,b$ modulo $e$ proves freeness with basis $X^aY^b$, $0\leq a,b<e$.

Direct multiplication gives $NX=qXN$. Central localization at $S$ is injective by the basis calculation and makes $X$ invertible. There $Y=X^{-1}(1-N)$, so the same cyclotomic product as in \eqref{part7:eq:weylrelations} gives $S T'=1-N^e$. Injectivity proves this identity in $W_q$.

Consider a closed fibre with $\Delta\ne0$. If $S\ne0$, the elements $X,N$ are invertible, with $NX=qXN$, and they generate the fibre because $Y=X^{-1}(1-N)$. Their central powers are prescribed nonzero scalars. The diagonal and cyclic shift matrices used above give $\Mat_e(\C)$. If $T'\ne0$, use the invertible pair $Y,N$, which satisfies $YN=qNY$, and recover $X=(1-N)Y^{-1}$.

It remains to treat $S=T'=0$. On a basis $\epsilon_0,\ldots,\epsilon_{e-1}$, put
\[
 X\epsilon_j=\epsilon_{j+1}\ (j<e-1),\quad X\epsilon_{e-1}=0,
 \qquad
 Y\epsilon_j=(1-q^j)\epsilon_{j-1}\ (j\geq1),\quad Y\epsilon_0=0.
\]
For $0\leq j<e-1$, the two sides of $YX=qXY+1-q$ have the common coefficient $1-q^{j+1}$ on $\epsilon_j$. For $j=e-1$, that coefficient is $1-q^e=0$. Thus the relation holds, and $N\epsilon_j=q^j\epsilon_j$. For $0\leq j<e$, the polynomial
\[
 P_j=\prod_{\substack{0\leq k<e\\k\ne j}}
       \frac{N-q^k}{q^j-q^k}
\]
acts as the projection onto $\C\epsilon_j$. Hence $P_j=E_{jj}$, and
\[
 XP_j=E_{j+1,j}\quad(0\leq j<e-1),\qquad
 (1-q^j)^{-1}YP_j=E_{j-1,j}\quad(1\leq j<e).
\]
All denominators are nonzero because $q$ has order $e$. Products of these adjacent matrix units give every $E_{ab}$. The fibre therefore surjects onto $\Mat_e(\C)$; both have dimension $e^2$, so it is an isomorphism.

Finally, the natural map from this finite free algebra tensored with its opposite algebra to its endomorphism algebra is an isomorphism on every closed fibre. Both sides are free of rank $e^4$ over $\C[S,T',\Delta^{-1}]$. The determinant of this map lies outside every maximal ideal, hence is a unit. The map is therefore an isomorphism, which is the Azumaya criterion.
\end{proof}

Apply the central base change
\begin{equation}\label{part7:eq:weylbase}
 \mathcal W_i=R_i\otimes_{\C[S,T',\Delta^{-1}]}W_q[\Delta^{-1}],
 \quad S\longmapsto x_i\rho_i,
 \quad T'\longmapsto y_i/\rho_i,
 \quad\Delta\longmapsto M_i.
\end{equation}
Equation~\eqref{part7:eq:chart} gives $ST'=1-M_i$, so this is a well-defined base change. The algebra $\mathcal W_i$ is free and Azumaya of degree $e$. Equations~\eqref{part7:eq:weylrelations} define a homomorphism from it to $D$.

\subsection{The residual factors}

Using the symplectic basis of $W_i^0$, let $\mathcal C_i$ be the $R_i$-algebra with invertible generators $A_j,B_j$, $1\leq j\leq r-1$, and relations
\begin{equation}\label{part7:eq:residual}
 A_j^e=x^{u_j},\qquad B_j^e=x^{w_j},
 \qquad A_jB_j=\zeta B_jA_j,
\end{equation}
with distinct pairs commuting. Each central power is a unit in $R_i$ because its $i$th exponent is zero. The algebra is a base change of the symplectic quantum torus. Its ordered monomials with exponents between $0$ and $e-1$ form a free basis of rank $e^{2r-2}$, and the fibre calculation above makes it Azumaya of degree $e^{r-1}$. For $r=1$, put $\mathcal C_i=R_i$.

The assignments $A_j\mapsto Q(u_j)$, $B_j\mapsto Q(w_j)$ define a homomorphism into $D$. Orthogonality in \eqref{part7:eq:planesplit} makes its image commute with $X_i,\mathsf N_i$, hence with $Y_i$. We obtain
\begin{equation}\label{part7:eq:localorder}
 \mathcal A_i=\mathcal W_i\otimes_{R_i}\mathcal C_i\longrightarrow D.
\end{equation}
The source is free over $R_i$ and Azumaya of degree $e^r$. At the generic point, \eqref{part7:eq:localorder} is a unital map between central simple $K$-algebras of the same dimension $e^{2r}$. Its kernel is a proper two-sided ideal, hence zero; equality of dimensions gives an isomorphism. Since the source is torsion-free over the domain $R_i$, the original map is injective. We henceforth regard each $\mathcal A_i$ as a subalgebra of the fixed division algebra $D$.

\section{The algebraic minimum}\label{part7:sec:glue}

The open sets $U_i$ cover $X_A$, and $U_i\cap U_j=T$ for $i\ne j$. On $T$, both $X_i$ and $\mathsf N_i$ are invertible since their $e$th powers are units. Thus $\mathcal A_i|_T$ contains
\[
 Q(b_i)^{\pm1},\qquad Q(v_i)^{\pm1}=(x^{-c_i}\mathsf N_i)^{\pm1},
 \qquad Q(u_j)^{\pm1},\quad Q(w_j)^{\pm1}.
\]
Their exponents form an integral basis of $W$. By the multiplication rule following \eqref{part7:eq:Qidentities}, they generate $\mathcal B_T$ over $\OO(T)$. Conversely, every generator of $\mathcal A_i|_T$ belongs to $\mathcal B_T$, including $Y_i=X_i^{-1}(1-\mathsf N_i)$. We have equality inside $D$:
\begin{equation}\label{part7:eq:identity}
 \mathcal A_i|_T=\mathcal B_T\qquad(1\leq i\leq n).
\end{equation}

Use the identity on $\mathcal B_T$ as each transition map. All triple overlaps are $T$, and the transition maps satisfy the cocycle relation. The local algebras therefore glue to an Azumaya algebra $\mathcal A_X$ of degree $e^r$ on $X_A$. Its torus restriction represents $\beta|_T$, so injectivity of $\Br(X_A)\to\Br(T)$ gives $[\mathcal A_X]=\beta$. The generic algebra is $D$.

For any Azumaya representative $\mathcal E$ of $\beta$, the Artin--Wedderburn theorem gives $\mathcal E\otimes K\cong\Mat_m(D)$ for some positive integer $m$. Its degree is $me^r$. The construction of $\mathcal A_X$ attains $m=1$ and proves the following result.

\begin{theorem}\label{part7:thm:algebraic}
Let $n\geq3$, let $e\geq2$, and let $A$ have zero diagonal, positive off-diagonal entries and primitive rows, with $A\equiv B_n\pmod e$. For every integer $t$ coprime to $e$, the class with torus coefficient $t\Theta/e$ satisfies
\[
 \ind_{\C(X_A)}(\beta)=a(\beta)=e^{\lfloor n/2\rfloor}.
\]
It is represented by the Azumaya algebra obtained from \eqref{part7:eq:identity}. On $U_i$, this algebra is the tensor product of the quantum Weyl factor $\mathcal W_i$ and the residual quantum torus $\mathcal C_i$.
\end{theorem}

Applying this theorem to $A_{n,d}$ and the reduction \eqref{part7:eq:periodreduction} proves the algebraic degree formula in Theorem~\ref{part7:thm:main}.

\section{The boundary index}\label{part7:sec:boundaryindex}

\begin{proposition}\label{part7:prop:boundary}
Under the hypotheses of Theorem~\ref{part7:thm:algebraic}, put $r=\lfloor n/2\rfloor$. For every boundary divisor $E_i$,
\[
 \mathcal A_X|_{E_i}\cong\Mat_e(\mathcal C_i|_{E_i}),
 \qquad \ind_{\C(E_i)}(\beta|_{E_i})=e^{r-1}.
\]
\end{proposition}

\begin{proof}
On $E_i$, the central parameters of the Weyl factor satisfy $S=x_i\rho_i=0$ and $\Delta=M_i=1$. We first split this factor over a commutative complex algebra $R'$ with any chosen $\tau\in R'$. On the free module with basis $\epsilon_0,\ldots,\epsilon_{e-1}$, define
\begin{equation}\label{part7:eq:boundarymatrices}
 \begin{aligned}
 X\epsilon_j&=\epsilon_{j+1}\quad(j<e-1),& X\epsilon_{e-1}&=0,\\
 Y\epsilon_j&=(1-q^j)\epsilon_{j-1}\quad(j\geq1),&
 Y\epsilon_0&=(\tau/e)\epsilon_{e-1}.
 \end{aligned}
\end{equation}
We have $X^e=0$. Factoring $u^e-1$ and evaluating $(u^e-1)/(u-1)$ at $u=1$ gives
\[
 \prod_{j=1}^{e-1}(1-q^j)=e.
\]
Each basis vector traverses all coefficients of $Y$ in $e$ successive applications, so $Y^e=\tau$. The relation $YX=qXY+1-q$ holds by the same coefficient calculation as in Lemma~\ref{part7:lem:weyl}: the added term $Y\epsilon_0$ is killed by $X$. Also $(1-XY)\epsilon_j=q^j\epsilon_j$. Its spectral projectors are polynomials with complex coefficients, since all differences $q^j-q^k$, $j\ne k$, are nonzero. These projectors and the adjacent ladder coefficients generate every matrix unit over $R'$. Thus \eqref{part7:eq:boundarymatrices} gives a surjection
\[
 (R'\otimes_\C W_q)/(S,T'-\tau)\longrightarrow\Mat_e(R').
\]
Both modules are free of rank $e^2$. A surjective square matrix over a commutative ring has a right inverse, hence invertible determinant, so the map is an isomorphism. Taking $R'=\OO(E_i)$ and $\tau=y_i/\rho_i$ proves
\begin{equation}\label{part7:eq:boundarysplit}
 \mathcal A_X|_{E_i}\cong\Mat_e(\mathcal C_i|_{E_i}).
\end{equation}

We compute the generic index of the residual factor. In even dimension, \eqref{part7:eq:omega} and \eqref{part7:eq:planesplit} imply
\[
 W_i=\Z v_i\oplus W_i^0.
\]
Indeed the coefficient of $b_i$ in \eqref{part7:eq:planesplit} is the $i$th coordinate, so it vanishes exactly on $W_i$. In odd dimension, $\kappa|_{W_i}$ is surjective because its coefficients are $\pm1$. Choose $c\in W_i$ with $\kappa(c)=1$. Then $W_i\cap W=\Z v_i\oplus W_i^0$, and
\[
 W_i=\Z v_i\oplus W_i^0\oplus\Z c.
\]
In either case, write $W_i=\Z v_i\oplus H_i^0$, where $H_i^0=W_i^0$ in even dimension and $H_i^0=W_i^0\oplus\Z c$ in odd dimension.

Since $a_i=v_i+ec_i$, its $v_i$ coefficient in this decomposition is an integer $h=1+e\gamma$. Hence $h\ne0$ and $\gcd(h,e)=1$. The natural map $H_i^0\to L_i=W_i/\Z a_i$ is injective: if $w=ka_i$ belongs to $H_i^0$, comparison of $v_i$ coefficients gives $kh=0$, and therefore $k=0$. Moreover
\[
 L_i/H_i^0\cong W_i/(H_i^0+\Z a_i)\cong\Z/h\Z.
\]
Thus $H_i^0$ is a sublattice of index $|h|$ in $L_i$. Passing to group algebras and then fraction fields gives an extension of degree $|h|$. One can see the degree directly by taking coset representatives for $L_i/H_i^0$: their monomials form a basis of $\C[L_i]$ over $\C[H_i^0]$, and the associated torus map is finite of degree $|h|$. Primitivity of $a_i$ makes $L_i$ free, so these are integral Laurent rings.

The coordinate $y_i$ is a free affine coordinate on $E_i$, by \eqref{part7:eq:chart} with $x_i=0$. Define
\[
 F=\operatorname{Frac}\C[H_i^0](y_i),
 \qquad F'=\C(E_i)=\operatorname{Frac}\C[L_i](y_i).
\]
Then $[F':F]=|h|$. Over $F$, the residual algebra is a central division algebra of degree $s=e^{r-1}$. In fact, the basis $u_j,w_j$ consists of all symplectic coordinates of $H_i^0$, with the additional central coordinate $c$ in odd dimension. The twisted Laurent basis and leading-term argument of Section~\ref{part7:sec:support}, with the independent central variable $y_i$ adjoined, show that this algebra is a domain with the specified center. Central localization therefore gives a division algebra, exactly as in \eqref{part7:eq:generic}.

Let $D_0$ denote that division algebra, and write
\[
 D_0\otimes_F F'\cong\Mat_m(D'),
 \qquad\deg D'=s',\qquad ms'=s.
\]
In particular $s'\mid s$. A simple left module for this matrix algebra has $F'$-dimension $m(s')^2=ss'$ and $F$-dimension $|h|ss'$. Restricted to $D_0$, it is a finite free module over a division algebra of $F$-dimension $s^2$. Consequently
\[
 s^2\mid |h|ss',\qquad s\mid |h|s'.
\]
Since $s=e^{r-1}$ and $\gcd(h,e)=1$, this gives $s\mid s'$. Together with $s'\mid s$, it gives $s'=s$. Equation~\eqref{part7:eq:boundarysplit} now proves the asserted boundary index.
\end{proof}

The degree of $\mathcal A_X$ is $e^r$ on all of $X_A$, and each closed complex fibre is $\Mat_{e^r}(\C)$. Proposition~\ref{part7:prop:boundary} computes the division degree of its class over the function field of each boundary component.

\section{The Brauer class as a line-bundle transition}\label{part7:sec:clutch}

A $\beta$-twisted vector bundle of rank $m$ is locally a rank-$m$ vector bundle whose transition maps compose on triple overlaps up to a scalar cocycle representing $\beta$. Its endomorphism algebra is an ordinary Azumaya algebra of degree $m$ and class $\beta$. For a torsion twist represented by a finite Azumaya algebra on a finite CW complex, twisted $K^0$ is the Grothendieck group of finite twisted bundles~\cite[Propositions 2.5--2.8]{part7:AWK}. Thus every class can be written as a difference of such bundles. We perform the calculation on the finite CW model of Proposition~\ref{part7:geom:model}. Homotopy invariance transports the twist, twisted $K$-classes and finite twisted bundles between that model and $Y=X_{n,d}^{\mathrm{an}}$.

Return to $A=A_{n,d}$, and write $Y=X_{n,d}^{\mathrm{an}}$. We use the homotopy pushout \eqref{part7:geom:pushout}, its attaching maps $f_i:H_i\to T$, and the projections $p_i:H_i\to E_i$. Thus
\[
 H^1(H_i,\Z)=\Z s_i\oplus L_i,\qquad
 f_i^*e_i=s_i,\qquad f_i^*e_j=q_i(e_j)\quad(j\ne i).
\]
Fix a nonzero class $\beta=k\alpha$ and the integers $e,t$ of \eqref{part7:eq:periodreduction}. Define
\begin{equation}\label{part7:eq:gamma}
 \gamma_i=\frac{t}{e}\,q_i(\iota_i\Theta)\in L_i,
 \qquad \Theta_i=q_i(\Theta|_{e_i=0})\in\Lambda^2L_i.
\end{equation}
Exterior powers of $q_i$ are understood in expressions involving exterior forms. The first element is integral: $a_i\equiv\iota_i\Theta\pmod d$ and $q_i(a_i)=0$, so $q_i(\iota_i\Theta)$ is divisible by $d$, and $e\mid d$. The attaching formula gives
\begin{equation}\label{part7:eq:clutchdifference}
 f_i^*(t\Theta)-p_i^*(t\Theta_i)=e\,s_i\wedge\gamma_i.
\end{equation}

Write $v=\sum_j\lambda_j e_j$. The degree-one Mayer--Vietoris difference map is the integral isomorphism
\begin{equation}\label{part7:eq:MVH1}
 V\oplus\bigoplus_iL_i\longrightarrow
 \bigoplus_i(\Z s_i\oplus L_i),\qquad
 (v,(u_i))\longmapsto
 \bigl(\lambda_i s_i+q_i(v|_{e_i=0})-u_i\bigr)_i.
\end{equation}
Indeed, the coefficient of $s_i$ uniquely determines $\lambda_i$, after which the remaining component determines $u_i$. The same map is an isomorphism modulo $e$. Consequently, a matching pair of degree-two classes modulo $e$ has a unique lift to $H^2(Y,\Z/e)$. Equation~\eqref{part7:eq:clutchdifference} gives such a pair, namely $t\Theta$ on $T$ and $t\Theta_i$ on $E_i$. Its restriction to $T$ is the Kummer class of $\beta$. Since restriction to $T$ is injective, it is the Kummer lift of that class on $Y$.

Choose a topological line bundle $\mathscr L_i$ on $H_i$ with
\begin{equation}\label{part7:eq:lineclutch}
 c_1(\mathscr L_i)=s_i\wedge\gamma_i.
\end{equation}
We verify its relation with the integral degree-three twist. Write $C^*(-,\Z)$ for singular cochains. Let
\[
 \begin{gathered}
 \mathscr P^*=C^*(T,\Z)\oplus\bigoplus_i C^*(E_i,\Z),
 \qquad \mathscr H^*=\bigoplus_i C^*(H_i,\Z),\\
 R(a_T,(a_{E_i}))=(f_i^*a_T-p_i^*a_{E_i})_i.
 \end{gathered}
\]
A cochain model for the homotopy pushout is
\[
 \mathscr D^j=\mathscr P^j\oplus\mathscr H^{j-1},\qquad
 d(a,b)=(da,R(a)-db).
\]
Choose integral cocycles $a$ representing $(t\Theta,(t\Theta_i))$ and $c$ representing $(s_i\wedge\gamma_i)_i$. Equation~\eqref{part7:eq:clutchdifference} says $[R(a)]=e[c]$, so there is an integral cochain $b$ with $R(a)-db=ec$. The cochain $(a,b)$ modulo $e$ represents the global Kummer class, and
\[
 \frac{1}{e}d(a,b)=(0,c).
\]
Its Bockstein is therefore the Mayer--Vietoris connecting image $\partial[c]$ in $H^3(Y,\Z)$. By the Kummer comparison, this is the class of $\beta$.

The restrictions of this torsion degree-three class to $T$ and $E_i$ vanish, since the integral cohomology of a torus is torsion-free. We trivialize the twist on these pieces. Across $H_i$, take the transition from the $E_i$ trivialization to the $T$ trivialization to be tensoring by $\mathscr L_i$. We use the convention in which this transition has Dixmier--Douady class $\partial c_1(\mathscr L_i)$ and a twisted bundle satisfies $f_i^*\mathcal E_T\cong\mathscr L_i\otimes p_i^*\mathcal E_i$. This fixes the signs of the twist and of the matching equations together. Line-bundle changes of trivialization have this tensor action in twisted $K$-theory~\cite[Propositions 3.3 and 3.4(ii)]{part7:FHT}.

\section{Integral matching in twisted \texorpdfstring{$K$}{K}-theory}\label{part7:sec:matching}

For a real torus, the complex $K$-ring is the integral exterior algebra on its odd circle classes. Iterating the circle calculation and the torsion-free K\"unneth theorem gives
\[
 K^*((S^1)^m)=\Lambda^*\Z^m
\]
with parity as grading~\cite{part7:Atiyah}. Choose each odd generator so that its Chern character is the corresponding degree-one integral class. Products then have exactly the exterior monomials as their Chern characters. This identifies $K^0$ with the even exterior algebra integrally and naturally on tori: rational naturality of the Chern character, together with its injectivity on these torsion-free $K$-groups, proves compatibility with pullbacks.

Since $(s_i\wedge\gamma_i)^2=0$, the line bundle in \eqref{part7:eq:lineclutch} has
\begin{equation}\label{part7:eq:lineK}
 [\mathscr L_i]=1+s_i\wedge\gamma_i
\end{equation}
in this exterior ring. Indeed its Chern character is $\exp(s_i\wedge\gamma_i)=1+s_i\wedge\gamma_i$, and the latter is already an integral exterior class.

Twisted Mayer--Vietoris gives an exact sequence containing
\begin{equation}\label{part7:eq:KMV}
 K^0(Y,\beta)\longrightarrow
 K^0(T)\oplus\bigoplus_iK^0(E_i)
 \longrightarrow\bigoplus_iK^0(H_i),
\end{equation}
where the second arrow sends $(\xi,(\chi_i))$ to
\[
 \bigl(f_i^*\xi-[\mathscr L_i]p_i^*\chi_i\bigr)_i;
\]
see~\cite[Section 4]{part7:AS} and~\cite[Section 3.1]{part7:FHT}. We identify $\Lambda^*L_i$ with its image under $p_i^*$. Exactness says that
\[
 \xi\in\Lambda^{\mathrm{even}}V,\qquad
 \chi_i\in\Lambda^{\mathrm{even}}L_i
\]
are the restrictions of a virtual $\beta$-twisted class precisely when
\begin{equation}\label{part7:eq:matching}
 f_i^*\xi=(1+s_i\wedge\gamma_i)\chi_i\quad(1\leq i\leq n).
\end{equation}
Its rank is the degree-zero component $m=\xi_0=(\chi_i)_0$.

Write $\xi=\sum_j\xi_{2j}$. Decomposing a form into its $e_i$-free term and its $e_i\wedge\iota_i$ term, the component of \eqref{part7:eq:matching} free of $s_i$ gives
\[
 \chi_i=q_i(\xi|_{e_i=0}).
\]
The coefficient of $s_i$ gives, in each degree,
\begin{equation}\label{part7:eq:recursion}
 q_i(\iota_i\xi_{2j})
 =\gamma_i\wedge q_i(\xi_{2j-2}|_{e_i=0})
 \quad(j\geq1),\qquad \xi_0=m.
\end{equation}
These are equations in integral exterior lattices. We next determine their possible ranks.

\section{Principal minors and the rank image}\label{part7:sec:injectivity}

Recall the residue maps
\[
 \delta_k:\Lambda^k V\longrightarrow\bigoplus_i\Lambda^{k-1}L_i,
 \qquad \delta_k(\omega)=(q_i(\iota_i\omega))_i.
\]

\begin{lemma}\label{part7:lem:minor}
Let $2\leq k<n$. If every principal submatrix of $A$ of size $k+1$ is nonsingular over $\Q$, then $\delta_k\otimes\Q$ is injective.
\end{lemma}
\begin{proof}
Suppose $\delta_k\omega=0$ over $\Q$. The kernel of the exterior quotient by $\Q a_i$ consists of the forms divisible by $a_i$, so
\[
 \iota_i\omega\in a_i\wedge\Lambda^{k-2}(W_i\otimes\Q).
\]
Choose a subset $S\subset\{1,\ldots,n\}$ of size $k+1$ and project all forms onto its coordinates. For $i\in S$, projection commutes with $\iota_i$, giving the corresponding equation for the restricted row $a_i|_S$ and $\omega_S$. Put $\Omega_S=\bigwedge_{j\in S}e_j$, in increasing order, and write
\[
 \omega_S=\sum_{j\in S}c_j\iota_j\Omega_S.
\]
The $i$th one-dimensional quotient target has the rational coordinate
\[
 \eta\longmapsto\operatorname{coeff}_{\Omega_S}
 \bigl(e_i\wedge a_i|_S\wedge\widetilde\eta\bigr),
\]
where $\widetilde\eta$ is any lift. This is independent of the lift, since their difference is divisible by $a_i|_S$. For $i\ne j$,
\[
 e_i\wedge e_j\wedge\iota_i\iota_j\Omega_S=-\Omega_S,
\]
whereas $\iota_i^2=0$. The coordinate of the residue of $\omega_S$ is consequently $-\sum_{j\in S}a_{ij}c_j$. The residue matrix is $-A_S$. Its nonsingularity implies $c_j=0$ for all $j\in S$. Each coefficient of $\omega$ occurs in some such subset $S$, and hence $\omega=0$.
\end{proof}

For $A=A_{n,d}$, put $q_0=d-1\geq1$. A principal submatrix of size $m\geq2$ has all upper entries one and all lower entries $q_0$, with one possible additional $d$ in its lower-left corner. This additional term occurs exactly when the subset contains both $1$ and $n$. Its determinant is
\begin{equation}\label{part7:eq:principal}
 (-1)^{m-1}\left(q_0+q_0^2+\cdots+q_0^{m-1}+\varepsilon d\right),
 \qquad \varepsilon\in\{0,1\}.
\end{equation}
For the matrix without the additional entry, perform $R_h\leftarrow R_h-R_{h-1}$ in descending order, from $h=m$ to $2$. Row $h\geq2$ then has only $q_0$ in column $h-1$ and $-1$ in column $h$. The minor at the first-row entry in column $j\geq2$ is $q_0^{j-1}(-1)^{m-j}$. Its contribution to the determinant is $(-1)^{m-1}q_0^{j-1}$. Summing gives the geometric sum in \eqref{part7:eq:principal}. The unsigned minor of the lower-left entry is one: applying the same row differences to this minor makes its last column zero except at the first row, whose entry is one; deleting that row and column leaves a triangular matrix with diagonal $-1$, and the two signs cancel. Thus increasing the lower-left entry by $d$ adds $(-1)^{m+1}d$, as claimed.

The integer in parentheses is positive. Lemma~\ref{part7:lem:minor}, together with $\delta_1$ being the identity, gives
\begin{equation}\label{part7:eq:allinjective}
 \delta_k\otimes\Q\text{ is injective for }1\leq k<n.
\end{equation}
The target of $\delta_n$ is zero because $\rank L_i=n-2$.

\begin{proposition}\label{part7:prop:rank}
For a class $\beta$ of period $e$, with $\ell=\lfloor(n-1)/2\rfloor$, the rank image is
\begin{equation}\label{part7:eq:indtop}
 \operatorname{im}\bigl(\rank:K^0(Y,\beta)\to\Z\bigr)=e^\ell\Z.
\end{equation}
\end{proposition}
\begin{proof}
The zero class has a rank-one representative, so assume $e\geq2$. Over $\Q$, the finite exterior exponential
\[
 \exp(t\Theta/e)=\sum_j\frac{t^j\Theta^j}{j!e^j}
\]
satisfies \eqref{part7:eq:recursion} with rank one. To see this, contraction gives
\[
 \iota_i\exp(t\Theta/e)
 =\frac{t}{e}(\iota_i\Theta)\wedge\exp(t\Theta/e).
\]
After restricting the remaining factor to $e_i=0$ and applying $q_i$, this is exactly the recursion, by \eqref{part7:eq:gamma}.

Suppose that an integral $\xi$ of rank $m$ satisfies \eqref{part7:eq:recursion}. Induct on $j$. Once the degree $2j-2$ component is known, subtract the equations for $m\exp(t\Theta/e)$. The difference of the degree $2j$ components lies in $\ker(\delta_{2j}\otimes\Q)$. Equation~\eqref{part7:eq:allinjective} therefore gives
\begin{equation}\label{part7:eq:forced}
 \xi_{2j}=\frac{m t^j\Theta^j}{j!e^j}\qquad(2j<n).
\end{equation}
When $n$ is even, the top component $\xi_n$ restricts to zero on all the $(n-1)$-dimensional overlaps. Its equation also has both sides in $\Lambda^{n-1}L_i=0$, so it is unrestricted.

Every even principal Pfaffian of $B_n$ is one. For size $2j$, expansion along the first row gives $\sum_{h=2}^{2j}(-1)^h$ times the Pfaffian of size $2j-2$. This alternating sum is one, and the initial Pfaffian in size two is one. The exterior expansion hence gives
\begin{equation}\label{part7:eq:primitive}
 \frac{\Theta^j}{j!}=\sum_{|S|=2j}e_S,
 \qquad e_S=\bigwedge_{s\in S}e_s\ \text{in increasing order}.
\end{equation}
In particular this form is integral and primitive. Taking $j=\ell$ in \eqref{part7:eq:forced}, and using $\gcd(t,e)=1$, shows $e^\ell\mid m$.

Conversely, take $m=e^\ell$ and set
\begin{equation}\label{part7:eq:integralP}
 \xi_{2j}=e^{\ell-j}t^j\frac{\Theta^j}{j!}\quad(0\leq j\leq\ell),
 \qquad \xi_n=0\quad\text{if }n\text{ is even}.
\end{equation}
All coefficients are integral by \eqref{part7:eq:primitive}. Put $\chi_i=q_i(\xi|_{e_i=0})$. The exponential calculation proves the matching equation in every degree visible on an overlap; the possible top even degree vanishes there. Exactness of \eqref{part7:eq:KMV} produces a virtual class of rank $e^\ell$. This proves \eqref{part7:eq:indtop}.
\end{proof}

\section{Realizing the holomorphic minimum}\label{part7:sec:actual}

\begin{lemma}\label{part7:lem:stiefel}
Let $Z$ be a connected paracompact Hausdorff space with the homotopy type of a finite CW complex of dimension at most $n$, and let $\beta$ be represented by a finite topological Azumaya algebra. If $K^0(Z,\beta)$ contains a class of positive rank $m$ and $n\leq2m+1$, then $\beta$ has a twisted vector bundle of rank $m$ and an Azumaya representative of degree $m$.
\end{lemma}
\begin{proof}
First suppose $Z$ is the finite CW complex itself. Write the class as $[\mathcal E]-[\mathcal F]$, with ranks $p,q$ and $p-q=m$. If $q=0$, $\mathcal E$ gives the conclusion. Otherwise the twist cancels in $\Hom_\beta(\mathcal F,\mathcal E)$, which is an ordinary vector bundle with fibre $\Mat_{p\times q}(\C)$. The subbundle of injective maps has fibre homotopy equivalent, by Gram--Schmidt, to the complex Stiefel manifold $V_q(\C^{q+m})$.

This manifold is $2m$-connected. For $q=1$ it is $S^{2m+1}$. For $q>1$, projection to the first unit vector has base $S^{2(q+m)-1}$ and fibre $V_{q-1}(\C^{q+m-1})$; induction and the homotopy exact sequence give the asserted connectivity. When extending a section over a $k$-cell, the obstruction belongs to $\pi_{k-1}$ of the fibre. These groups vanish for $k\leq n\leq2m+1$. A section therefore exists over all cells and defines an injective twisted bundle map $\mathcal F\to\mathcal E$. Its cokernel is a locally free twisted bundle of rank $m$. Taking its endomorphism algebra gives the required representative.

In general, choose a finite CW model $C$ and homotopy inverse maps $h:Z\to C$ and $g:C\to Z$. Pull the twist, its finite representative and the virtual class back by $g$. The preceding construction gives a $g^*\beta$-twisted bundle on $C$ of rank $m$. Pulling it back by $h$ produces the required bundle on $Z$, since $g\circ h\simeq\mathrm{id}_Z$ and hence $h^*g^*\beta=\beta$.
\end{proof}

The model \eqref{part7:geom:cw} has dimension at most $n$. An algebraic Azumaya representative already exists by Theorem~\ref{part7:thm:algebraic}. For $e\geq2$, Proposition~\ref{part7:prop:rank} gives a virtual rank $m=e^\ell$. This lies in the range of Lemma~\ref{part7:lem:stiefel}. Indeed, if $n=2r\geq4$, then
\[
 m\geq2^{r-1}\geq r,\qquad n=2r\leq2m+1.
\]
If $n=2r+1\geq5$, then $m\geq2^r\geq r+1$, which again gives $n\leq2m+1$. We obtain a topological Azumaya algebra of degree $e^\ell$ on $Y$.

Such an algebra is classified by a principal $PGL_{e^\ell}(\C)$-bundle: the compact subgroup $PU(e^\ell)$ is a deformation retract. The space $Y$ is Stein, and Grauert's Oka principle for complex Lie groups identifies topological and holomorphic principal bundles~\cite{part7:Grauert}. It gives a holomorphic Azumaya algebra of the same degree and topological Brauer class. The analytification isomorphism \eqref{part7:geom:analytic} identifies that class with the prescribed $\beta$.

Conversely, every holomorphic representative of $\beta$ gives a topological twisted bundle whose rank is its degree. Proposition~\ref{part7:prop:rank} makes this degree divisible by $e^\ell$. Thus $h(\beta)=e^\ell$. The zero class is represented by $\OO_Y$ and has minimum one. Together with the algebraic construction and boundary calculation, this proves Theorem~\ref{part7:thm:main}.

\section{Degree comparisons}

For a class of period $e\geq2$, the first dimensions in Theorem~\ref{part7:thm:main} give
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$n$ & $a(\beta)$ & $h(\beta)$ & $\ind_{\C(E_i)}(\beta|_{E_i})$\\
\midrule
4 & $e^2$ & $e$ & $e$\\
5 & $e^2$ & $e^2$ & $e$\\
6 & $e^3$ & $e^2$ & $e^2$\\
7 & $e^3$ & $e^3$ & $e^2$\\
8 & $e^4$ & $e^3$ & $e^3$\\
\bottomrule
\end{tabular}
\end{center}

For $n=4$ and $d=2$, the exponent matrix has all off-diagonal entries one except $a_{41}=3$. Thus
\[
 X_{4,2}=\left\{z x_1x_2x_3x_4
 =1-x_2x_3x_4-x_1x_3x_4-x_1x_2x_4-x_1^3x_2x_3\right\}.
\]
Its unique nonzero Brauer class has period two, minimum algebraic degree four, and minimum holomorphic degree two. Its restriction to each boundary function field has index two.

\begin{corollary}
In every even dimension $n\geq4$, the ratios $a(\beta)/h(\beta)$ on smooth rational factorial simply connected LP varieties are unbounded. For even $n$, a minimum-degree holomorphic representative of a nonzero class on $X_{n,d}$ is not algebraizable.
\end{corollary}
\begin{proof}
Take $\beta=\alpha$ and vary $d$; the ratio equals $d$. If a minimum-degree holomorphic representative had an algebraization, injectivity of analytification on the Brauer group would force its algebraic class to be $\beta$. Its degree would then be at least $e^{n/2}$, whereas the holomorphic degree is $e^{n/2-1}$. Since $e>1$, this is impossible.
\end{proof}

The integral models in a fixed dimension have the common point count
\[
 \#\mathscr X_{A_{n,d}}(\mathbb F_q)=(q-1)^n+nq(q-1)^{n-2}.
\]
Thus, in each fixed even dimension, the same split-stratum count occurs with arbitrarily large periods and arbitrarily large ratios of the two minimum degrees.

\section{Cohomology of the cyclic family}\label{part7:k:cycliccohom}

\begin{proposition}\label{part7:k:cyclictop}
For $n\geq4$ and $d\geq2$, put
\begin{equation}\label{part7:k:cyclicN}
 N_{n,d}=d+\sum_{j=1}^{n-1}(d-1)^j.
\end{equation}
Then
\begin{equation}\label{part7:k:cyclictopformula}
 H^n(X_{n,d},\Z)\cong\Z\oplus\Z/N_{n,d}.
\end{equation}
The Betti numbers $b_k=\dim_{\Q}H^k(X_{n,d},\Q)$ are
\begin{equation}\label{part7:k:betti}
 \begin{gathered}
 b_0=1,\qquad b_1=b_2=0,\qquad b_n=1,\\
 b_k=n\binom{n-2}{k-2}-\binom n{k-1}
 \qquad(3\leq k<n).
 \end{gathered}
\end{equation}
\end{proposition}
\begin{proof}
Formula~\eqref{part7:eq:principal}, applied to the full matrix, gives
$\det A_{n,d}=(-1)^{n-1}N_{n,d}$. To determine its Smith factors, delete
row $n$ and column $1$. Write $t=d-1$. The resulting matrix $B$ of
size $n-1$ has entries
\[
 B_{rs}=\begin{cases}
 1,&r\leq s,\\
 0,&r=s+1,\\
 t,&r>s+1.
 \end{cases}
\]
For $s=n-1,n-2,\ldots,2$, replace column $s$ by column $s$ minus
column $s-1$. The first row becomes $(1,0,\ldots,0)$; after deleting
its first row and column, the matrix is lower bidiagonal with diagonal
entries $1$ and subdiagonal entries $-t$. Thus $\det B=1$. The gcd of
the $(n-1)$-minors is therefore one, so the Smith form of $A_{n,d}$ is
$\operatorname{diag}(1,\ldots,1,N_{n,d})$. Formula~\eqref{part7:geom:top}
proves~\eqref{part7:k:cyclictopformula}.

By~\eqref{part7:eq:allinjective}, $\delta_k\otimes\Q$ is injective for
$1\leq k<n$. For $3\leq k<n$, the exact sequence~\eqref{part7:geom:gysin}
therefore identifies $H^k(X_{n,d},\Q)$ with the cokernel of
$\delta_{k-1}\otimes\Q$. Its target has dimension
$n\binom{n-2}{k-2}$ and its source has dimension $\binom n{k-1}$.
The remaining Betti numbers follow from~\eqref{part7:geom:vanishing} and
the nonsingularity of $A_{n,d}$.
\end{proof}

\section{Chow groups and vector bundles}\label{part7:k:bundles}

For a smooth variety $X$, write $CH^j(X)$ for its Chow group of
codimension-$j$ cycles and $K_0(X)$ for the Grothendieck group of
algebraic vector bundles. For a field $k$, put
$X_{A,k}=\mathscr X_A\times_{\Spec\Z}\Spec k$.

The localization argument below is parallel to the cluster-variety
calculations in~\cite[Theorem 5.5 and Corollary 4.33]{part7:Hlavinka}
and~\cite[Proposition 2.2]{part7:LiuLiuBundles}.

\begin{proposition}\label{part7:k:chowkzero}
Let $A$ satisfy~\eqref{part7:geom:hyp}. Over every field $k$,
\begin{equation}\label{part7:k:chowformula}
 CH^0(X_{A,k})=\Z,\qquad CH^j(X_{A,k})=0\quad(j>0),
 \qquad K_0(X_{A,k})\cong\Z.
\end{equation}
The last isomorphism is the rank map. Every algebraic vector bundle
on $X_{A,k}$ is stably free.
\end{proposition}
\begin{proof}
Localization for the open immersion $\Gm^s\subset\A^s$ gives a
surjection $CH^j(\A^s)\to CH^j(\Gm^s)$, and homotopy invariance
identifies $CH^j(\A^s)$ with $CH^j(\Spec k)=0$ for $j>0$;
see~\cite[Sections 1.8 and 3.3]{part7:KFulton}.
Homotopy invariance gives the same vanishing for
$E_i\cong\A^1\times\Gm^{n-2}$. For the disjoint boundary the
localization sequence is
\[
 \bigoplus_iCH^{j-1}(E_i)\longrightarrow CH^j(X_{A,k})
 \longrightarrow CH^j(T)\longrightarrow0.
\]
For $j\geq2$ both outside groups vanish. For $j=1$ the left group
is generated by the divisors $E_i=\operatorname{div}(x_i)$, whose
classes are zero. Since $X_{A,k}$ is integral, $CH^0(X_{A,k})=\Z$.

Regularity identifies the Grothendieck groups of vector bundles
and coherent sheaves. Quillen localization and the regular Laurent
theorem~\cite[Sections 5--6]{part7:Quillen} give
\[
 \bigoplus_i K_0(E_i)\longrightarrow K_0(X_{A,k})
 \longrightarrow K_0(T)\longrightarrow0,
 \qquad K_0(E_i)=K_0(T)=\Z.
\]
The image of the generator of $K_0(E_i)$ is zero, since
\[
 0\longrightarrow\OO_X\xrightarrow{x_i}\OO_X
 \longrightarrow\OO_{E_i}\longrightarrow0
\]
is exact. Thus restriction to $T$ identifies $K_0(X_{A,k})$ with
$\Z$ by rank.

Let $R=\OO(X_{A,k})$, and let $P$ be a projective $R$-module of
rank $r$. The equality $[P]=r[R]$ means that
$P\oplus Q\cong R^r\oplus Q$ for some finitely generated projective
module $Q$. Choose a projective complement $Q'$ with
$Q\oplus Q'\cong R^s$. Adding $Q'$ gives
$P\oplus R^s\cong R^{r+s}$.
\end{proof}

\subsection{Triviality of algebraic vector bundles}

A Nisnevich sheaf $\mathcal F$ of abelian groups on smooth complex
varieties is \emph{strictly $\A^1$-invariant} if projection induces
isomorphisms
\[
 H^q_{\mathrm{Nis}}(U,\mathcal F)
 \xrightarrow{\sim}H^q_{\mathrm{Nis}}(U\times\A^1,\mathcal F)
 \qquad(q\geq0)
\]
for every smooth $U$. Its contraction is
\[
 \mathcal F_{-1}(U)=\ker\bigl(\mathcal F(U\times\Gm)
 \xrightarrow{t=1}\mathcal F(U)\bigr).
\]
Contraction preserves strict $\A^1$-invariance. We use the
$\A^1$-cohomological dimension convention of~\cite[Definition 3.17]{part7:KAFSplitting}:
the inequality $\operatorname{cd}_{\A^1}(U)\leq d$ means that
$H^q_{\mathrm{Nis}}(U,\mathcal F)=0$ for every such $\mathcal F$
and every $q>d$.

\begin{proposition}\label{part7:k:aonecd}
For every complex variety $X_A$ of Section~\ref{part7:geom:section},
\[
 H^q_{\mathrm{Nis}}(X_A,\mathcal F)=0\qquad(q\geq2)
\]
for every strictly $\A^1$-invariant sheaf $\mathcal F$.
Thus $\operatorname{cd}_{\A^1}(X_A)\leq1$.
\end{proposition}
\begin{proof}
For a smooth divisor $D\subset U$ with a chosen normal framing,
homotopy purity identifies cohomology with support as
\begin{equation}\label{part7:k:nis-purity}
 H^q_D(U,\mathcal F)
 \cong H^{q-1}_{\mathrm{Nis}}(D,\mathcal F_{-1})
 \qquad(q\geq1).
\end{equation}
Here $H^q_D$ denotes Nisnevich cohomology with support in $D$.
Indeed, the quotient $U/(U\setminus D)$ is the Thom space of the
normal line; the framing identifies it with
$(\A^1/(\A^1\setminus\{0\}))\wedge D_+$.
The subscript $+$ means that a disjoint base point has been added,
and $\wedge$ is the smash product of pointed spaces.
The simplicial suspension shifts cohomological degree by one,
and the pointed $\Gm$ factor gives the contraction; see
\cite[Section 3, Theorem 2.23]{part7:KMorelVoevodsky} and
\cite[Remark 2.26(1), Example 2.36]{part7:KMorelSawant}.

Apply~\eqref{part7:k:nis-purity} to the zero section of $U\times\A^1$.
The canonical map from cohomology with support on this section to
$H^q_{\mathrm{Nis}}(U\times\A^1,\mathcal F)$ is zero: its
pullback along the disjoint section $t=1$ is zero, and this pullback
is an isomorphism by strict $\A^1$-invariance. Localization therefore
gives
\begin{equation}\label{part7:k:nis-torus}
 \begin{aligned}
 0\longrightarrow H^q_{\mathrm{Nis}}(U,\mathcal F)
 &\longrightarrow H^q_{\mathrm{Nis}}(U\times\Gm,\mathcal F)\\
 &\longrightarrow H^q_{\mathrm{Nis}}(U,\mathcal F_{-1})
 \longrightarrow0.
 \end{aligned}
\end{equation}
The Nisnevich cohomology of a field vanishes in positive degrees.
Starting with $U=\Spec\C$, induction in~\eqref{part7:k:nis-torus},
applied simultaneously to all strictly invariant sheaves, gives
$H^q_{\mathrm{Nis}}(\Gm^s,\mathcal F)=0$ for $q>0$ and all
$s\geq0$. Homotopy invariance gives the same vanishing for
$\A^1\times\Gm^s$.

The complement of $T$ in $X_A$ is the disjoint union of the smooth
divisors $E_i\cong\A^1\times\Gm^{n-2}$. Each normal line is
framed by $x_i$. Excision and~\eqref{part7:k:nis-purity} turn localization
into the exact sequence
\[
 \bigoplus_i H^{q-1}_{\mathrm{Nis}}(E_i,\mathcal F_{-1})
 \longrightarrow H^q_{\mathrm{Nis}}(X_A,\mathcal F)
 \longrightarrow H^q_{\mathrm{Nis}}(T,\mathcal F).
\]
Both outside groups vanish for $q\geq2$, proving the assertion.
\end{proof}

\begin{theorem}\label{part7:k:allbundlesfree}
Every algebraic vector bundle on $X_A$ is free.
\end{theorem}
\begin{proof}
The scheme $X_A$ is smooth affine over $\C$, and
Proposition~\ref{part7:k:aonecd} gives $\operatorname{cd}_{\A^1}(X_A)\leq1$.
The motivic splitting theorem~\cite[Theorem 1.1]{part7:KAFSplitting}
therefore gives a decomposition
$\mathcal E\cong\mathcal O_{X_A}\oplus\mathcal E'$ for every
bundle $\mathcal E$ of rank $r\geq2$, with $\mathcal E'$ of rank
$r-1$. Its obstruction argument uses the
$\A^1$-$(r-2)$-connected fibre $\A^r\setminus\{0\}$ of
$BGL_{r-1}\to BGL_r$, where $BGL_r$ is the motivic classifying
space for rank-$r$ vector bundles. The obstruction groups occur
in Nisnevich degrees at least $r$. They vanish by
Proposition~\ref{part7:k:aonecd}; the determinant twists are trivial
because $\Pic(X_A)=0$. Affine representability holds in every
rank, so these lifts give vector-bundle decompositions also for
$r=2$~\cite[Theorem 3.11 and the proof of Theorem 1.1]{part7:KAFSplitting}.
Iterating the decomposition gives
$\mathcal E\cong\mathcal O_{X_A}^{r-1}\oplus\mathcal L$ for a
line bundle $\mathcal L$. Proposition~\ref{part7:geom:geometry} gives
$\Pic(X_A)=0$, so $\mathcal L\cong\mathcal O_{X_A}$.
\end{proof}

\subsection{Holomorphic bundles in dimension four}

Write $\operatorname{Vect}^{\mathrm{hol}}_r(Y)$ for the set of
isomorphism classes of rank-$r$ holomorphic vector bundles on $Y$.

\begin{theorem}\label{part7:k:fourfoldbundles}
Suppose $n=4$ and $Y=X_A^{\mathrm{an}}$. For every $r\geq2$, the
second Chern class gives a bijection
\begin{equation}\label{part7:k:holclassification}
 c_2:\operatorname{Vect}^{\mathrm{hol}}_r(Y)
 \xrightarrow{\sim}H^4(Y,\Z)
 \cong\Z\oplus\coker A.
\end{equation}
The zero class is precisely the class of an algebraizable bundle.
All holomorphic line bundles on $Y$ are trivial. As additive groups,
\begin{equation}\label{part7:k:topkzero}
 K^0(Y)\cong\Z\oplus H^4(Y,\Z),
\end{equation}
and the image of $K_0(X_A)$ is the rank summand.
\end{theorem}
\begin{proof}
By~\eqref{part7:geom:cw}, $Y$ has the homotopy type of a finite CW complex
of dimension at most four. The groups $H^1(Y,\Z)$ and $H^2(Y,\Z)$
vanish by~\eqref{part7:geom:vanishing}. A complex bundle therefore has
trivial determinant, and its determinant trivialization is unique up
to homotopy, since the choices form $[Y,U(1)]=H^1(Y,\Z)$.

For $r\geq2$, the space $BSU(r)$ is $3$-connected and has
$\pi_4(BSU(r))=\Z$. The class $c_2$ generates
$H^4(BSU(r),\Z)$ and identifies its fourth Postnikov stage with
$K(\Z,4)$. The homotopy fibre of this Postnikov map has no homotopy
groups in degrees at most four. Obstruction theory on the cells of
$Y$, and on the relative cells of $Y\times[0,1]$, consequently gives
\[
 [Y,BSU(r)]\xrightarrow[\sim]{c_2}[Y,K(\Z,4)]
 =H^4(Y,\Z).
\]
Grauert's Oka principle~\cite{part7:Grauert} identifies topological and
holomorphic vector-bundle classes on the Stein space $Y$.
Formula~\eqref{part7:geom:top} now gives~\eqref{part7:k:holclassification}.
For line bundles the same principle gives
$\Pic_{\mathrm{hol}}(Y)=H^2(Y,\Z)=0$.

The topological Chern class of an algebraic bundle is the image of
its algebraic Chern class under the integral cycle class map. Since
$CH^2(X_A)=0$, every algebraic bundle has $c_2=0$. Conversely, the
zero class in~\eqref{part7:k:holclassification} is represented by the
trivial algebraic bundle. This proves the algebraization assertion.

Stabilization preserves $c_2$ and induces the same fourth Postnikov
stage. Since $c_1=0$, the Whitney formula gives
$c_2(E\oplus F)=c_2(E)+c_2(F)$. Thus rank and $c_2$ identify the
additive group $K^0(Y)$ with the right side of~\eqref{part7:k:topkzero}.
Proposition~\ref{part7:k:chowkzero} identifies the algebraic image.
\end{proof}

For the fourfold $X_{4,d}$, Theorem~\ref{part7:k:fourfoldbundles} and
Proposition~\ref{part7:k:cyclictop} give
\[
 \operatorname{Vect}^{\mathrm{hol}}_r(X_{4,d}^{\mathrm{an}})
 \cong\Z\oplus\Z/(d^3-2d^2+3d-1),\qquad r\geq2.
\]
In particular, $d=2$ gives holomorphic bundles with each prescribed
class in $\Z\oplus\Z/5$. Nonzero torsion classes yield bundles with
zero rational Chern character beyond their rank and with nonzero
integral $c_2$. The general Chern-class obstruction to algebraization
and its refinements are studied in~\cite{part7:KAFH}.

\section{Algebraic \texorpdfstring{$K_1$}{K1} and rank-two matrices}
\label{part7:k:kone}

Let $B$ be a commutative regular Noetherian ring of finite Krull
dimension. Set
\begin{equation}\label{part7:k:base}
 \begin{aligned}
 R_{A,B}&=B[x_1,\ldots,x_n,z]/(zP-1+\textstyle\sum_iM_i),\\
 X_{A,B}&=\Spec R_{A,B}.
 \end{aligned}
\end{equation}
The integral model in Proposition~\ref{part7:geom:geometry} makes
$X_{A,B}$ smooth over $B$, hence regular. We retain the lattices
$V,W_i,L_i$, the quotient maps $q_i$, and the matrix $C_A$ from
\eqref{part7:geom:lattices} and~\eqref{part7:geom:C}. For a ring $R$, let
$GL_{\mathrm{st}}(R)$ be the direct limit under stabilization,
$E_{\mathrm{st}}(R)$ its elementary subgroup, and
\[
 SK_1(R)=\ker\bigl(\det:K_1(R)\longrightarrow R^*\bigr)
 =SL_{\mathrm{st}}(R)/E_{\mathrm{st}}(R).
\]
For a unit $u$, write $[u]\in K_1(R)$ for its class.

\begin{theorem}\label{part7:k:koneformula}
There are split isomorphisms
\begin{equation}\label{part7:k:lowk}
 \begin{aligned}
 K_0(X_{A,B})&\cong K_0(B),\\
 K_1(X_{A,B})&\cong K_1(B)\oplus
       \bigl(K_0(B)\otimes_{\Z}\coker C_A\bigr).
 \end{aligned}
\end{equation}
If $B$ is a field or $\Z$, then
\begin{equation}\label{part7:k:skone}
 SK_1(R_{A,B})\cong\coker C_A.
\end{equation}
This group has free rank $n(n-3)/2$. Over $\C$ its torsion subgroup
is abstractly isomorphic to $\Br(X_A)$.
\end{theorem}
\begin{proof}
The regular Laurent theorem and homotopy invariance give
\begin{equation}\label{part7:k:laurentlow}
 \begin{aligned}
 K_0(T)&=K_0(B),& K_0(E_i)&=K_0(B),\\
 K_1(T)&=K_1(B)\oplus(K_0(B)\otimes V),&
 K_1(E_i)&=K_1(B)\oplus(K_0(B)\otimes L_i),\\
 K_2(T)&=K_2(B)\oplus(K_1(B)\otimes V)
                   \oplus(K_0(B)\otimes\Lambda^2V).
 \end{aligned}
\end{equation}
The decomposition uses multiplication by the coordinate-unit
classes. Localization and regular d\'evissage yield
\begin{equation}\label{part7:k:lowexact}
 \begin{aligned}
 K_2(T)&\xrightarrow{\partial_2}\bigoplus_iK_1(E_i)
 \longrightarrow K_1(X_{A,B})\longrightarrow K_1(T)\\
 &\xrightarrow{\partial_1}\bigoplus_iK_0(E_i)
 \longrightarrow K_0(X_{A,B})\longrightarrow K_0(T)
 \longrightarrow0.
 \end{aligned}
\end{equation}
At $E_i$, the function $x_i$ is a Cartier parameter of multiplicity
one and every $x_j$, $j\ne i$, is a unit. The product formula for
localization therefore gives
\[
 \partial_1(\xi[x_j])=(0,\ldots,\xi,\ldots,0)
 \quad\bigl(\xi\in K_0(B)\bigr),
\]
with the nonzero entry in position $j$. Classes from $K_1(B)$ have
zero boundary. Thus $\partial_1$ is onto, with kernel $K_1(B)$,
and it proves the first formula in~\eqref{part7:k:lowk}.

The summand $K_2(B)$ in~\eqref{part7:k:laurentlow} extends to $X_{A,B}$
and has zero boundary. The products $\alpha[x_i]$, with
$\alpha\in K_1(B)$, map onto the constant $K_1(B)$ summand at
$E_i$. After quotienting these constant summands, the remaining
boundary is $1\otimes\delta_2$. Explicitly, for $i<j$,
\[
 e_i\wedge e_j\longmapsto
 \bigl(q_i(e_j)\text{ in }L_i,\ -q_j(e_i)\text{ in }L_j\bigr).
\]
All these identities hold on the neighbourhood obtained by inverting
the other coordinates, so they are identities in $K_1(E_i)$.
Right exactness of tensor product gives
\[
 \coker\partial_2\cong K_0(B)\otimes\coker\delta_2.
\]
Consequently~\eqref{part7:k:lowexact} gives an exact sequence
\[
 0\longrightarrow K_0(B)\otimes\coker\delta_2
 \longrightarrow K_1(X_{A,B})\longrightarrow K_1(B)
 \longrightarrow0.
\]
Pullback along the structure map splits it. The section
$x_1=\cdots=x_n=1$, $z=1-n$ also exhibits this splitting directly.

Present $\bigoplus_iL_i$ with generators $g_{ij}$ for $i\ne j$ and
relations $\sum_{j\ne i}a_{ij}g_{ij}=0$. The image of $\delta_2$
adds $g_{ij}-g_{ji}=0$. Eliminating duplicate generators leaves
one generator for each unordered pair and the relations
\[
 \sum_{j\ne i}a_{ij}g_{\{i,j\}}=0\qquad(1\leq i\leq n).
\]
This is the presentation of $\coker C_A$, proving~\eqref{part7:k:lowk}.

For $B$ a field or $\Z$, one has $K_0(B)=\Z$ and $K_1(B)=B^*$.
A unit on $X_{A,B}$ restricts on the torus to a base unit times
a coordinate monomial. Its valuations along every $E_i$ vanish,
so all exponents are zero. Therefore $R_{A,B}^*=B^*$, and the
determinant identifies the first summand of~\eqref{part7:k:lowk} with
all units. This proves~\eqref{part7:k:skone}.

The positive-triangle argument in~\eqref{part7:geom:edge} gives
$\rank C_A=n$. Hence the cokernel has rank
$\binom n2-n=n(n-3)/2$. A matrix and its transpose have the same
nonzero Smith factors, so the torsion has the invariant factors
of $D_A=\coker C_A^t$. Theorem~\ref{part7:geom:brauer} identifies
$\Br(X_A)$ with $D_A^\vee$, which has the same invariant factors.
\end{proof}

\subsection{Explicit stable generators}

Use the regular functions $y_i=(1-M_i)/x_i$ from~\eqref{part7:geom:yi} and set
\begin{equation}\label{part7:k:Smatrix}
 S_{ij}=\begin{pmatrix}x_j&x_i\\-y_i&M_i/x_j\end{pmatrix}
 \qquad(i\ne j).
\end{equation}
All entries are regular, and
$\det S_{ij}=M_i+x_i y_i=1$.

\begin{proposition}\label{part7:k:ranktwo}
Suppose $B$ is a field or $\Z$. The stable classes of the matrices
$S_{ij}$ generate $SK_1(R_{A,B})$. They have the presentation
\begin{equation}\label{part7:k:Srelations}
 [S_{ij}]=[S_{ji}],\qquad
 \sum_{j\ne i}a_{ij}[S_{ij}]=0.
\end{equation}
In particular, stabilization induces an isomorphism
\begin{equation}\label{part7:k:ranktwoquotient}
 \frac{SL_2(R_{A,B})}{SL_2(R_{A,B})\cap E_{\mathrm{st}}(R_{A,B})}
 \xrightarrow{\sim}\coker C_A.
\end{equation}
\end{proposition}
\begin{proof}
Consider the universal scheme and matrix
\[
 S=\Spec\Z[u,f,h,v]/(uv+fh-1),\qquad
 M=\begin{pmatrix}u&f\\-h&v\end{pmatrix}.
\]
Thus $S=SL_{2,\Z}$. Its open set $U=D(f)$ is
$\Gm\times\A^2$, and $E=V(f)$ is
$\operatorname{Spec}\Z[u^{\pm1},h]$. In the localization sequence for this pair,
\[
 K_2(U)=K_2(\Z)\oplus K_1(\Z)[f],\qquad
 K_1(E)=K_1(\Z)\oplus\Z[u].
\]
The boundary kills the first source summand and identifies the
second with the constant $K_1(\Z)$ summand of the target.
Likewise $K_1(U)\to K_0(E)$ is the identity on the coordinate
summand and zero on constants. Hence
\[
 SK_1(S)=\Z\cdot i_*[u].
\]
The identical calculation over $\C$ shows that base change sends
this displayed generator to a generator of $SK_1(S_{\C})$.

Analytically, $SL_2(\C)$ retracts onto $SU(2)=S^3$, while $U(\C)$
and $E(\C)$ have the homotopy type of $S^1$. Restriction
$K^0(S^3)\to K^0(S^1)$ is the rank isomorphism. Restriction in
$K^1$ is zero, since $K^1(S^1)$ is detected by determinant winding
and $H^1(S^3,\Z)=0$. The topological localization sequence and the
complex Thom isomorphism therefore give an isomorphism
\[
 i_*:K^1(E(\C))\xrightarrow{\sim}K^1(S(\C)).
\]
The unit $u$ has winding one. The tautological matrix $M$ restricts
to the inclusion $SU(2)\to U(2)\to U$, which is a generator of
$\pi_3(U)=\Z$. Indeed, $SU(2)\to U(2)$ induces an isomorphism on
$\pi_3$, and the fibrations $U(r)\to U(r+1)\to S^{2r+1}$ show
that stabilization is an isomorphism on $\pi_3$ for $r\geq2$.
The algebraic comparison respects this Gysin map, since its Thom
class is represented by the same two-term Koszul complex. It follows
that $[M]=\sigma i_*[u]$ for one sign $\sigma\in\{1,-1\}$ over
$\C$, and hence over $\Z$ by the preceding generator calculation.

The substitution
\[
 (u,f,h,v)=(x_j,x_i,y_i,M_i/x_j)
\]
defines a morphism $X_{A,B}\to S$. Pulling back the resolution
$[\OO_S\xrightarrow{f}\OO_S]$ gives
$[\OO_X\xrightarrow{x_i}\OO_X]$, which resolves $\OO_{E_i}$
because $x_i$ is a nonzerodivisor. Thus the divisor square is
Tor-independent. Base change for the regular-immersion pushforward
\cite[Proposition 3.18]{part7:KTT} gives
\[
 [S_{ij}]=\sigma(i_i)_*[x_j|_{E_i}],
\]
with the same sign for every pair $i,j$. The integer presentation
in the proof of Theorem~\ref{part7:k:koneformula} proves
\eqref{part7:k:Srelations} and proves that these are all stable relations.
Products and inverses of the same $2\times2$ matrices represent all
sums of their stable classes, proving surjectivity in
\eqref{part7:k:ranktwoquotient}. Its kernel is the stated intersection
by the definition of stable $K_1$.
\end{proof}

\subsection{A free retract in the stable kernel}\label{part7:k:unstable}

For a ring $R$, define
\[
 N_2(R)=SL_2(R)\cap E_{\mathrm{st}}(R),
 \qquad
 U_2(R)=\langle g\in SL_2(R):g-I\text{ is nilpotent}\rangle.
\]
Conjugation preserves unipotence, so $U_2(R)$ is normal in $SL_2(R)$.
Let $F_\infty$ denote the free group with generators $\gamma_k$,
$k\geq1$.

\begin{lemma}[Krsti\'c--McCool]\label{part7:k:fixedp}
Let $D$ be an integral domain and $p\in D$ a nonzero nonunit. There
is a homomorphism
\[
 r_D:SL_2(D[z])\longrightarrow F_\infty
\]
which kills $U_2(D[z])$ and sends the matrices
\begin{equation}\label{part7:k:hpk}
 h_{p,k}=\begin{pmatrix}
 1+pz^k&z^{3k}\\
 p^3&1-pz^k+p^2z^{2k}
 \end{pmatrix},\qquad k\geq1,
\end{equation}
to $\gamma_k$. In particular, the assignment $\gamma_k\mapsto h_{p,k}$
is a section.
\end{lemma}
\begin{proof}
This is the fixed-parameter form of~\cite{part7:KKrsticMcCool}. We give the
tree argument with the orbit calculation. Let $F$ be the fraction
field of $D$. Put $G=SL_2(F[z])$, $H=SL_2(D[z])$, and
$G_0=SL_2(F)$. Let $B_0$ be the upper triangular subgroup of $G$
and $C_0=G_0\cap B_0$. Nagao's theorem~\cite{part7:KNagao} gives
$G=G_0*_{C_0}B_0$. The associated tree $\mathcal T$ has vertices
$G/G_0\sqcup G/B_0$ and edges $G/C_0$. For
$\Gamma=H\backslash\mathcal T$, the structure theorem for a group
acting on a tree gives a surjection
\[
 H\longrightarrow\pi_1(\Gamma)
\]
whose kernel contains all vertex stabilizers; see
\cite[Chapter I, Section 5]{part7:KSerreTrees}. Every unipotent of $H$
fixes a vertex. To see this, a nonidentity unipotent over the PID
$F[z]$ has a rank-one kernel for $g-I$. This kernel is saturated,
because its quotient embeds in the free module $F[z]^2$ through
$g-I$. A generator therefore extends to a basis, in which $g$ is
upper triangular. After rescaling a basis vector its change-of-basis
matrix has determinant one. Thus $g$ is conjugate into $B_0$.

Write $E(s)=\left(\begin{smallmatrix}1&s\\0&1\end{smallmatrix}\right)$,
and put
\[
 \alpha_k=\frac{z^k}{p^2}-\frac{z^{2k}}p,
 \qquad \beta_k=\frac{z^k}{p^2},
 \qquad e_k=E(\alpha_k)C_0,
 \qquad e'_k=E(\beta_k)C_0.
\]
These edges meet the vertex $B_0$. Their other endpoints are
$v_k=E(\alpha_k)G_0$ and $v'_k=E(\beta_k)G_0$. Direct multiplication
gives
\begin{equation}\label{part7:k:treeidentity}
 E(\beta_k)
 \begin{pmatrix}1&0\\p^3&1\end{pmatrix}
 E(-\alpha_k)=h_{p,k},
\end{equation}
so $h_{p,k}v_k=v'_k$. Hence the images of $e_k,e'_k$ have the same
endpoints in $\Gamma$.

Suppose $e_k$ is $H$-equivalent to $E(\gamma)C_0$, with
$\gamma=\alpha_\ell$ or $\beta_\ell$. Then, for some $u\in F^*$
and $r\in F$,
\[
 E(\gamma)\begin{pmatrix}u&r\\0&u^{-1}\end{pmatrix}E(-\alpha_k)
 =\begin{pmatrix}u&r+u^{-1}\gamma-u\alpha_k\\0&u^{-1}\end{pmatrix}
 \in H.
\]
The diagonal entries imply $u\in D^*$; evaluating at $z=0$ gives
$r\in D$. Thus $u^{-1}\gamma-u\alpha_k\in D[z]$. If
$\gamma=\alpha_\ell$ and $\ell\ne k$, its highest coefficient is
a unit times $1/p$, which is outside $D$. If $\gamma=\beta_\ell$
and $\ell\ne2k$, the highest coefficient is a unit times $1/p$
or $1/p^2$, again outside $D$. In the remaining case
$\gamma=\beta_{2k}$, the coefficient of $z^{2k}$ is
\[
 \frac{1+u^2p}{up^2}.
\]
Membership in $D$ would imply $1+u^2p\in p^2D$ and then
$1\in pD$, contrary to the choice of $p$. Consequently the
images of the $e_k$ are pairwise distinct and disjoint from all
images of the $e'_\ell$.

Deleting the images of all $e_k$ leaves a connected graph: each
deleted edge has the retained parallel edge $e'_k$, so every finite
path can be rerouted. Choose a spanning tree in this connected
remainder. The edges $e_k$ are part of the resulting free basis
of $\pi_1(\Gamma)$. Kill the other basis elements to obtain a
surjection onto $F_\infty$. A path from $B_0$ to $h_{p,k}B_0$
consists of $e'_k$ followed by the reverse of $h_{p,k}e_k$, by
\eqref{part7:k:treeidentity}. Its image is the loop $e'_ke_k^{-1}$.
Orient the surviving basis edge so that this loop represents
$\gamma_k$. The resulting map $r_D$ has the stated properties.
\end{proof}

\begin{theorem}\label{part7:k:freeretract}
Let $B$ be a field or $\Z$, and let $R=R_{A,B}$. Fix distinct
indices $i,j,\ell$, put $p=x_j-1$, and define
\begin{equation}\label{part7:k:Hk}
 H_k=\begin{pmatrix}
 1+pz^k&z^{3k}\\
 p^3&1-pz^k+p^2z^{2k}
 \end{pmatrix}\in SL_2(R),\qquad k\geq1.
\end{equation}
There is a split surjection $\rho:SL_2(R)\to F_\infty$ with
$\rho(H_k)=\gamma_k$ and $U_2(R)\subseteq\ker\rho$. Each $H_k$
belongs to $N_2(R)$. Consequently both $N_2(R)$ and $N_2(R)/U_2(R)$
have $F_\infty$ as a retract, and $E_2(R)\subsetneq N_2(R)$.
\end{theorem}
\begin{proof}
Define a ring homomorphism
\begin{equation}\label{part7:k:boundaryphi}
 \begin{aligned}
 \phi:R&\longrightarrow B[t,t^{-1},z],\\
 x_i&\longmapsto0,& x_j&\longmapsto t^{a_{i\ell}},&
 x_\ell&\longmapsto t^{-a_{ij}},\\
 x_h&\longmapsto1\quad(h\notin\{i,j,\ell\}),&
 z&\longmapsto z.
 \end{aligned}
\end{equation}
The image of $M_i$ is one, and every other $M_h$ contains $x_i$
with positive exponent and maps to zero. Thus the defining equation
is respected. In the domain $D=B[t,t^{-1}]$, the element
$p_0=t^{a_{i\ell}}-1$ is nonzero and is a nonunit: units in this
Laurent ring are a base unit times a monomial. Formula~\eqref{part7:k:Hk}
maps to $h_{p_0,k}$. Composing $SL_2(\phi)$ with the map of
Lemma~\ref{part7:k:fixedp} gives $\rho$. Ring maps preserve unipotence,
so $\rho$ kills $U_2(R)$, and the assignment $\gamma_k\mapsto H_k$
is a section.

Consider over $\Z[p,q]$ the universal matrix
\[
 H(p,q)=\begin{pmatrix}1+pq&q^3\\p^3&1-pq+p^2q^2\end{pmatrix}.
\]
Its determinant is
$(1+pq)(1-pq+p^2q^2)-p^3q^3=1$.
The family $H(sp,sq)$ joins the identity to $H(p,q)$ over
$\Z[p,q,s]$. Regular homotopy invariance identifies the evaluation
maps at $s=0$ and $s=1$ on $K_1$, so $[H(p,q)]=0$.
Specializing $q=z^k$ and $p=x_j-1$ proves $H_k\in N_2(R)$.

For any unipotent $I+N$ over $R$, the matrix $I+sN$ has a polynomial
inverse given by its finite geometric series. Regular homotopy
invariance gives $[I+N]=[I]=0$ in $K_1(R)$. Thus
$U_2(R)\subseteq N_2(R)$, and the section descends to
$N_2(R)/U_2(R)$. Elementary matrices are unipotent, whereas the
image of $H_1$ under $\rho$ is nontrivial. Hence
$H_1\in N_2(R)\setminus E_2(R)$.
\end{proof}

\section{The algebraic \texorpdfstring{$K$}{K}-theory spectrum}
\label{part7:k:spectrum}

Write $K(Z)$ for the nonconnective algebraic $K$-theory spectrum of
a regular scheme $Z$. Its homotopy group in degree $q\geq0$ is
$K_q(Z)$, and its negative homotopy groups vanish. Set
\[
 \mathcal K=K(B),\qquad \eta_B=[-1]\in K_1(B)=\pi_1\mathcal K.
\]
All spectrum equivalences below are equivalences of
$\mathcal K$-modules. Write $[m]=\{1,\ldots,m\}$,
$\operatorname{fib}$ for the homotopy fibre, $\Sigma$ for suspension, and
$\mathcal K/s$ for the cofiber of multiplication by $s$ on
$\mathcal K$.

\begin{theorem}\label{part7:k:spectrummatrix}
Choose an ordered integral basis $f_{i,1},\ldots,f_{i,n-2}$ of
$L_i$, with coordinate-unit classes $u_{i,1},\ldots,u_{i,n-2}$
in $K_1(E_i)$. Then
\begin{equation}\label{part7:k:fullfiber}
 \begin{gathered}
 K(X_{A,B})\simeq\operatorname{fib}(\partial),\\
 \partial:
 \bigoplus_{I\subseteq[n]}\Sigma^{|I|}\mathcal K
 \longrightarrow
 \bigoplus_{i=1}^n\ \bigoplus_{J\subseteq[n-2]}
               \Sigma^{|J|+1}\mathcal K.
 \end{gathered}
\end{equation}
For $I=\{i_1<\cdots<i_s\}$, the source generator is
$[x_I]=[x_{i_1}]\cdots[x_{i_s}]$. Its component at $E_i$ is
\begin{equation}\label{part7:k:spectrumresidue}
 \partial_i[x_I]=
 \begin{cases}
 0,&i\notin I,\\
 (-1)^{r-1}\displaystyle\prod_{j\in I\setminus\{i\}}
                   [x_j|_{E_i}],&i=i_r,
 \end{cases}
\end{equation}
where the remaining indices keep their order. Every matrix entry
is obtained by substituting
\begin{equation}\label{part7:k:charactersubstitution}
 q_i(e_j)=\sum_\ell q_{i,\ell,j}f_{i,\ell},\qquad
 [x_j|_{E_i}]=\sum_\ell q_{i,\ell,j}u_{i,\ell},
\end{equation}
and reducing products by
\begin{equation}\label{part7:k:squarerelation}
 u_{i,\ell}^2=\eta_Bu_{i,\ell},\qquad
 u_{i,\ell}u_{i,h}=-u_{i,h}u_{i,\ell}\quad(\ell\ne h).
\end{equation}
In particular, each entry is an integer multiple of a power of
$\eta_B$ determined by the quotient lattices.
\end{theorem}
\begin{proof}
For $E=\bigsqcup_iE_i$, localization and regular d\'evissage give
\begin{equation}\label{part7:k:localizationtriangle}
 K(E)\longrightarrow K(X_{A,B})\longrightarrow K(T)
 \xrightarrow{\partial}\Sigma K(E).
\end{equation}
The perfect complexes supported on $E$, the perfect complexes on
$X_{A,B}$, and restriction to $T$ are linear over the tensor
category of perfect $B$-complexes: tensoring by a pullback
preserves support and commutes with these functors. Algebraic
$K$-theory is a lax symmetric monoidal localizing functor
\cite[Theorem 5.8 and Proposition 5.9]{part7:KBGT}. It sends this
localization sequence, including the connecting map, to an exact
triangle of $\mathcal K$-modules. D\'evissage respects the same
action. The product and projection formulas are also given in
\cite[Sections 3.17 and 6.5]{part7:KTT}.

For one Laurent variable $t$, pullback and multiplication by
$[t]$ give a $\mathcal K$-module map
\[
 \mathcal K\oplus\Sigma\mathcal K
 \longrightarrow K(B[t,t^{-1}]).
\]
The regular Laurent theorem makes it an isomorphism on every
homotopy group, hence an equivalence. Iteration and homotopy
invariance for the affine-line factor give
\begin{equation}\label{part7:k:freesplittings}
 \begin{aligned}
 K(T)&\simeq\bigoplus_{I\subseteq[n]}\Sigma^{|I|}\mathcal K,\\
 \Sigma K(E_i)&\simeq\bigoplus_{J\subseteq[n-2]}
                         \Sigma^{|J|+1}\mathcal K.
 \end{aligned}
\end{equation}
Use the suspension sign convention in which a coordinate
parameter placed first has residue the product of the remaining
unit classes. On $D(\prod_{j\ne i}x_j)$ all other coordinates
are units and $x_i$ is a parameter with boundary one. The
localization product formula gives~\eqref{part7:k:spectrumresidue},
with the sign from moving $[x_i]$ to the first position.

The relation $M_i=1$ identifies the restricted characters with
their images in $L_i$, giving~\eqref{part7:k:charactersubstitution}.
The universal Steinberg relation $\{t,-t\}=0$ over
$\Z[t,t^{-1}]$ gives $[t]^2=[-1][t]$ after every commutative
base change~\cite[Chapter III, Remark 5.10.4]{part7:KWeibel}.
Together with graded commutativity and $2[-1]=0$, this proves
\eqref{part7:k:squarerelation}. Expanding a product of $s-1$
characters and reducing repeated generators makes the coefficient
of the square-free monomial $u_{i,J}$ an integer multiple of
$\eta_B^{s-1-|J|}$.

For every $\mathcal K$-module $M$,
\[
 [\Sigma^a\mathcal K,M]_{\mathcal K}=\pi_aM,\qquad
 [\Sigma^a\mathcal K,\Sigma^b\mathcal K]_{\mathcal K}
       =\pi_{a-b}\mathcal K.
\]
The source in~\eqref{part7:k:fullfiber} is finite free. Its generator
images determine the entire homotopy class of the map, and
\eqref{part7:k:localizationtriangle} identifies its fibre.
\end{proof}

\begin{corollary}\label{part7:k:smithspectrum}
Let $\mathcal K'=\mathcal K[1/2]$, or let
$\mathcal K'=\mathcal K$ when $\eta_B=0$. For $2\leq k<n$, put
\[
 m_k=\binom nk,\qquad c_k=n\binom{n-2}{k-1},\qquad
 r_k=\rank_{\Q}\delta_k,
\]
and let $s_{k,1},\ldots,s_{k,r_k}$ be the positive nonzero Smith
factors of $\delta_k$. Then
\begin{equation}\label{part7:k:smithformula}
 \begin{aligned}
 K(X_{A,B})\otimes_{\mathcal K}\mathcal K'
 \simeq{}&\mathcal K'\oplus\Sigma^n\mathcal K'\\
 &\oplus\bigoplus_{k=2}^{n-1}
 \left(
 (\Sigma^k\mathcal K')^{m_k-r_k}
 \oplus(\Sigma^{k-1}\mathcal K')^{c_k-r_k}
 \oplus\bigoplus_{j=1}^{r_k}\Sigma^{k-1}(\mathcal K'/s_{k,j})
 \right).
 \end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
The element $\eta_B$ maps to zero in either specified
$\mathcal K'$. The boundary splits by exterior degree, with
block $\delta_k$ in degree $k$. The degree-one block is the
identity; the degree-zero and degree-$n$ source terms have zero
boundary. Integer unimodular Smith operations are equivalences
of free $\mathcal K'$-modules. A nonzero Smith factor $s$ has
fibre $\Sigma^{k-1}(\mathcal K'/s)$. A zero source coordinate
contributes $\Sigma^k\mathcal K'$, and a zero target coordinate
contributes $\Sigma^{k-1}\mathcal K'$. This gives the formula.
\end{proof}

\subsection{The threefold normal form}\label{part7:k:threefoldspectrum}

In dimension three write
\begin{equation}\label{part7:k:threeA}
 A=\begin{pmatrix}0&a&b\\c&0&d\\e&f&0\end{pmatrix},\qquad
 N=bcf+ade,
\end{equation}
with all entries positive and
$\gcd(a,b)=\gcd(c,d)=\gcd(e,f)=1$. Define
\begin{equation}\label{part7:k:epsilon}
 \epsilon=
 \begin{cases}
 1,&b\equiv d,\ a\equiv f,\ c\equiv e\pmod2,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}

\begin{theorem}\label{part7:k:threefoldnormal}
For every base $B$ as in~\eqref{part7:k:base},
\begin{equation}\label{part7:k:normalform}
 K(X_{A,B})\simeq\mathcal K\oplus
 \operatorname{fib}\left(
 (N,\epsilon\eta_B):\Sigma^2\mathcal K\oplus\Sigma^3\mathcal K
                  \longrightarrow\Sigma^2\mathcal K
 \right).
\end{equation}
The condition $\epsilon=1$ implies that $N$ is even.
\end{theorem}
\begin{proof}
Choose quotient coordinates
\[
 \begin{array}{ll}
 q_1(e_2)=b,&q_1(e_3)=-a,\\
 q_2(e_1)=d,&q_2(e_3)=-c,\\
 q_3(e_1)=f,&q_3(e_2)=-e.
 \end{array}
\]
Each map identifies $L_i$ with $\Z$. In source order
$([x_1][x_2],[x_1][x_3],[x_2][x_3])$, the degree-two matrix
and degree-three column are
\begin{equation}\label{part7:k:Dv}
 D=\begin{pmatrix}b&-a&0\\-d&0&-c\\0&-f&e\end{pmatrix},
 \qquad v=\begin{pmatrix}-ab\\cd\\-ef\end{pmatrix},
 \qquad [D,\eta_Bv].
\end{equation}
The three residues of $[x_1][x_2][x_3]$ are
$-ab\eta_Bu_1$, $cd\eta_Bu_2$, and $-ef\eta_Bu_3$.
Every nonempty product reduces to positive coordinate-degree
terms. Thus only singleton source coordinates map to constant
boundary terms, and those maps form the identity. Cancelling
them leaves
\begin{equation}\label{part7:k:threefiber}
 \begin{split}
 K(X_{A,B})\simeq\mathcal K\oplus\operatorname{fib}\bigl(
 [D,\eta_Bv]:(\Sigma^2\mathcal K)^3\oplus\Sigma^3\mathcal K
 \longrightarrow(\Sigma^2\mathcal K)^3\bigr).
 \end{split}
\end{equation}

Expansion gives $\det D=-N$. Modulo any prime, each row is
nonzero. If the rank were at most one, all three rows would
span one line. The forced zeros in three different columns
would make that line zero, a contradiction. Thus the gcd of
the $2\times2$ minors is one, and the Smith form is
$\operatorname{diag}(1,1,N)$. Choose unimodular $U,V$ with
$UDV$ equal to this diagonal matrix. Triangular source changes
remove the first two entries of $\eta_BUv$ using the identity
factors. Cancelling these factors leaves
\[
 \mathcal K\oplus\operatorname{fib}
 \bigl((N,t\eta_B):\Sigma^2\mathcal K\oplus\Sigma^3\mathcal K
                         \to\Sigma^2\mathcal K\bigr)
\]
for an integer $t$.

If $N$ is odd, multiplication by $N$ fixes $\eta_B$, so a
triangular source operation removes $t\eta_B$. If $N$ is even,
$D\bmod2$ has rank two and a unique nonzero left-null vector
$w\in\mathbb F_2^3$. The last row of $U\bmod2$ is $w$, so
\begin{equation}\label{part7:k:paritydot}
 t\equiv w\cdot v\pmod2.
\end{equation}
The support of $w$ has size at least two. If its size is two,
the two corresponding rows of $D\bmod2$ are equal. Their
distinct forced zero positions make both rows supported only
in their common remaining column. Both corresponding products
among $ab,cd,ef$ vanish, so $w\cdot v=0$.

If the support has size three, then $w=(1,1,1)$ and $wD=0$
is exactly $b=d$, $a=f$, $c=e$ in $\mathbb F_2$. In this case
$w\cdot v=ab+bc+ac$. Primitivity makes each of $(a,b)$,
$(b,c)$, and $(a,c)$ nonzero; thus at least two of $a,b,c$
are one, and $ab+bc+ac=1$. Therefore
$t\eta_B=\epsilon\eta_B$. These equalities also give
$N\equiv bca+abc=0\pmod2$ when $\epsilon=1$, proving both
assertions.
\end{proof}

\begin{corollary}\label{part7:k:threefoldsplit}
If $Nc=\epsilon\eta_B$ for some $c\in K_1(B)$, then
\begin{equation}\label{part7:k:splitthree}
 K(X_{A,B})\simeq\mathcal K\oplus\Sigma(\mathcal K/N)
                         \oplus\Sigma^3\mathcal K.
\end{equation}
This holds when $\epsilon=0$, when $\eta_B=0$, and over every
algebraically closed field. Consequently, for $q\geq0$,
\begin{equation}\label{part7:k:allgroups}
 K_q(X_{A,B})\cong K_q(B)\oplus K_{q-1}(B;\Z/N)
                            \oplus K_{q-3}(B),
\end{equation}
where $K_j(B;\Z/N)=\pi_j(\mathcal K/N)$ and negative-index
terms are zero.
\end{corollary}
\begin{proof}
The element $c$ defines a map
$\Sigma^3\mathcal K\to\Sigma^2\mathcal K$. Subtracting its
multiple of the second source coordinate from the first
changes $(N,\epsilon\eta_B)$ to $(N,0)$. The latter map has
the fibre in~\eqref{part7:k:splitthree}. Over an algebraically closed
field choose a unit $b$ with $b^N=(-1)^\epsilon$ and take
$c=[b]$. Taking homotopy groups gives~\eqref{part7:k:allgroups}.
\end{proof}

\begin{corollary}\label{part7:k:closedgroups}
If $k$ is algebraically closed of characteristic zero, then
\begin{equation}\label{part7:k:closedcharzero}
 K_q(X_{A,k})\cong K_q(k)\oplus K_{q-3}(k)\oplus
 \begin{cases}
 \Z/N,&q\geq1\text{ odd},\\
 0,&q\text{ even}.
 \end{cases}
\end{equation}
In characteristic $p>0$, let $N'$ be the prime-to-$p$ part of
$N$. The last summand is $\Z/N$ for $q=1$, $\Z/N'$ for odd
$q\geq3$, and zero for even $q$.
\end{corollary}
\begin{proof}
Suslin's finite-coefficient theorem gives
$K_j(k;\Z/N)=\Z/N$ in nonnegative even degrees and zero in
odd degrees in characteristic zero
\cite[Chapter VI, Proposition 1.4]{part7:KWeibel}. In characteristic
$p$, the positive even groups are uniquely divisible, and
the odd groups are divisible with torsion $\Q/\Z[1/p]$
\cite[Chapter VI, Corollary 1.3.1]{part7:KWeibel}. The exact sequence
\[
 0\longrightarrow K_j(k)/NK_j(k)
 \longrightarrow K_j(k;\Z/N)
 \longrightarrow K_{j-1}(k)[N]\longrightarrow0
\]
then gives $\Z/N$ in degree zero, $\Z/N'$ in positive even
degrees, and zero in odd degrees. Formula~\eqref{part7:k:allgroups}
proves the result.
\end{proof}

\subsection{Arithmetic of the sign class}\label{part7:k:arithmetic}

\begin{proposition}\label{part7:k:ktwoarithmetic}
Let $A$ be the threefold matrix~\eqref{part7:k:threeA}. The reduced
summand $\widetilde K_2(X_{A,B})$ complementary to $K_2(B)$
satisfies
\begin{equation}\label{part7:k:ktwoextension}
 0\longrightarrow
 \frac{K_1(B)}{NK_1(B)+\epsilon\eta_BK_0(B)}
 \longrightarrow\widetilde K_2(X_{A,B})
 \longrightarrow K_0(B)[N]\longrightarrow0.
\end{equation}
In particular, for a field $k$,
\begin{equation}\label{part7:k:fieldktwo}
 K_2(X_{A,k})\cong K_2(k)\oplus
 \frac{k^*}{(k^*)^N\langle(-1)^\epsilon\rangle}.
\end{equation}
Over $\Z$ one has
\begin{equation}\label{part7:k:integralktwo}
 K_2(X_{A,\Z})\cong
 \begin{cases}
 \Z/2,&N\text{ odd or }\epsilon=1,\\
 (\Z/2)^2,&N\text{ even and }\epsilon=0,
 \end{cases}
\end{equation}
and
\begin{equation}\label{part7:k:integralkthree}
 K_3(X_{A,\Z})\cong K_3(\Z)\oplus\Z\oplus
 \begin{cases}
 0,&N\text{ odd},\\
 \Z/2,&\epsilon=1,\\
 \Z/4,&\epsilon=0,\ N\equiv2\pmod4,\\
 (\Z/2)^2,&\epsilon=0,\ 4\mid N.
 \end{cases}
\end{equation}
\end{proposition}
\begin{proof}
Apply the homotopy exact sequence to the fibre in
\eqref{part7:k:normalform}. The map in degree three is
\[
 K_1(B)\oplus K_0(B)\longrightarrow K_1(B),
 \qquad (a,b)\longmapsto Na+\epsilon\eta_Bb,
\]
and the map in degree two is multiplication by $N$ on $K_0(B)$.
Their cokernel and kernel give~\eqref{part7:k:ktwoextension}. Over a
field $K_0(k)=\Z$ and $K_1(k)=k^*$, proving~\eqref{part7:k:fieldktwo}.

Over $\Z$, the groups $K_1(\Z)$ and $K_2(\Z)$ are both
$\Z/2$, generated by $\eta_{\Z}$ and $\eta_{\Z}^2$, respectively
\cite[Chapter III, Example 5.2.2]{part7:KWeibel}. Formula
\eqref{part7:k:ktwoextension} gives~\eqref{part7:k:integralktwo}.
For the reduced $K_3$, the adjacent maps are
\begin{equation}\label{part7:k:ktwoadjacent}
 \begin{aligned}
 K_2(\Z)\oplus K_1(\Z)&\longrightarrow K_2(\Z),
 &(a,b)&\longmapsto Na+\epsilon\eta_{\Z}b,\\
 K_1(\Z)\oplus\Z&\longrightarrow K_1(\Z),
 &(a,b)&\longmapsto Na+\epsilon\eta_{\Z}b.
 \end{aligned}
\end{equation}
If $N$ is odd, the first map is onto and the second has kernel
$\Z$. If $\epsilon=1$, then $N$ is even, the first map is
onto because $\eta_{\Z}^2$ generates $K_2(\Z)$, and the
second kernel is $\Z/2\oplus2\Z$.

For even $N$ and $\epsilon=0$, Corollary~\ref{part7:k:threefoldsplit}
identifies the reduced group with
$\Z\oplus K_2(\Z;\Z/N)$. The coefficient theorem
\cite[Chapter IV, Theorem 2.5 and Example 2.5.1]{part7:KWeibel} gives
\[
 K_2(\Z;\Z/2)=\Z/4,
 \qquad K_2(\Z;\Z/N)=(\Z/2)^2\quad(4\mid N).
\]
If $N=2s$ with $s$ odd, coprime Moore coefficients split:
$\mathcal K/(2s)\simeq\mathcal K/2\oplus\mathcal K/s$.
Indeed, the reduction maps of Moore spectra induce the Chinese
remainder isomorphism on integral homology; their cofiber is
bounded below and has zero integral homology, hence is zero by
the first nonzero-degree Hurewicz theorem. Smashing with
$\mathcal K$ preserves the equivalence. The coefficient exact
sequence gives $K_2(\Z;\Z/s)=0$, so the remaining case is
$K_2(\Z;\Z/N)=\Z/4$. This proves~\eqref{part7:k:integralkthree}.
\end{proof}

For a concrete pair with the same $N$, take
\begin{equation}\label{part7:k:arithmeticpair}
 A_+=\begin{pmatrix}0&1&1\\1&0&1\\1&5&0\end{pmatrix},\qquad
 A_0=\begin{pmatrix}0&1&2\\1&0&2\\2&1&0\end{pmatrix}.
\end{equation}
Both have $N=6$. Their parity parameters are $\epsilon=1$ and
$\epsilon=0$, respectively. Thus
\[
 \begin{array}{c|c|c}
 &X_{A_+,\Z}&X_{A_0,\Z}\\ \hline
 K_2&\Z/2&(\Z/2)^2\\
 K_3&K_3(\Z)\oplus\Z\oplus\Z/2
     &K_3(\Z)\oplus\Z\oplus\Z/4.
 \end{array}
\]
Over any algebraically closed field their $K$-theory module
spectra are equivalent by~\eqref{part7:k:splitthree}. Both integral
models have $q^3-1$ points over $\mathbb F_q$ by
\eqref{part7:geom:counts}.

\subsection{An explicit cyclic threefold}

For the threefold $X_m$ in \eqref{part7:geom:threefold}, one has
$N=m$ and $\epsilon\equiv m-1\pmod2$. Consequently
\begin{equation}\label{part7:k:cyclicthreefoldspectrum}
 K(X_{A_m,B})\simeq\mathcal K\oplus
 \operatorname{fib}\left(
 (m,(m-1)\eta_B):\Sigma^2\mathcal K\oplus\Sigma^3\mathcal K
 \longrightarrow\Sigma^2\mathcal K\right).
\end{equation}
The edge presentation for $C_{A_m}$ has generators
$g_{12},g_{13},g_{23}$ and relations
\[
 g_{12}+g_{13}=0,\qquad g_{12}+g_{23}=0,\qquad
 g_{13}+(m-1)g_{23}=0.
\]
Elimination gives $\coker C_{A_m}=\Z/m$, generated by $g_{12}$.
Thus the matrix
\begin{equation}\label{part7:k:Sm}
 S_m=\begin{pmatrix}
 x_2&x_1\\
 -(zx_2x_3+x_3+x_2^{m-1})&x_3
 \end{pmatrix}
\end{equation}
has exact order $m$ in $SK_1(R_{A_m,B})$ for $B$ a field or
$\Z$. Over $\C$ all algebraic bundles on $X_{A_m,\C}$ are
free by Theorem~\ref{part7:k:allbundlesfree}.

Over $\Z$, formulas~\eqref{part7:k:integralktwo} and
\eqref{part7:k:integralkthree} specialize to
\[
 \begin{aligned}
 K_2(X_{A_m,\Z})&=\Z/2,\\
 K_3(X_{A_m,\Z})&\cong K_3(\Z)\oplus\Z\oplus
 \begin{cases}\Z/2,&m\text{ even},\\0,&m\text{ odd}.
 \end{cases}
 \end{aligned}
\]
For even $m$, the $\eta_{\Z}$ entry changes $K_2$: the spectrum
$\mathcal K\oplus\Sigma(\mathcal K/m)\oplus\Sigma^3\mathcal K$
has degree-two group $(\Z/2)^2$. The sign class therefore
contributes to the integral fibre. In Corollary~\ref{part7:k:smithspectrum},
$\mathcal K[1/2]$ denotes localization of the spectrum; for
example $2$ is a unit in $\Q$ while $[-1]\in K_1(\Q)=\Q^*$
is nonzero.

\section{Degrees on the cyclic threefolds}\label{part7:sec:threefolddegrees}

Consider the threefold $X_m$ in \eqref{part7:geom:threefold}, with
$m\geq2$. Its Brauer group is cyclic of order $m$.

\begin{theorem}\label{part7:thm:threefolddegrees}
The torus symbol
\[
 \theta_m=(x_1x_3,x_2x_3)_m
\]
extends to a generator of $\Br(X_m)$. Every class $\beta$ of period
$e$ satisfies
\[
 \ind_{\C(X_m)}(\beta)=a(\beta)=h(\beta)=e,
 \qquad
 \ind_{\C(E_i)}(\beta|_{E_i})=1\quad(1\leq i\leq3).
\]
There is a degree-$e$ Azumaya representative whose restriction to
each $E_i$ is $\Mat_e(\OO_{E_i})$.
\end{theorem}

\begin{proof}
Put
\[
 h_1=e_1+e_3,\qquad h_2=e_2+e_3,\qquad
 W=\Z h_1\oplus\Z h_2,\qquad \omega(h_1,h_2)=1.
\]
The vectors $h_1,h_2,e_3$ form an integral basis of $\Z^3$. The
contractions of $h_1\wedge h_2$ are
\[
 v_1=h_2,\qquad v_2=-h_1,\qquad v_3=-h_1+h_2.
\]
For $w=ah_1+bh_2=(a,b,a+b)$ these give
$\omega(v_i,w)=-w_i$. The exponent rows satisfy
$a_1=v_1$, $a_2=-v_2$ and $a_3=-v_3+me_2$. Thus every residue
of $(h_1\wedge h_2)/m$ vanishes, and the residue criterion extends
$\theta_m$ to $X_m$. Its $e_1\wedge e_2$ coefficient is $1/m$, so
its torus restriction has order $m$. Since $\Br(X_m)\cong\Z/m$,
this class is a generator.

The zero class has the asserted representatives and degrees.
For a nonzero class of period $e$, write
$\beta=(m/e)t\theta_m$, where $\gcd(t,e)=1$. Choose
$t\bar t\equiv1\pmod e$ and $\zeta=\zeta_e^{\bar t}$.
On $T$ take
\[
 U^e=x_1x_3,\qquad V^e=x_2x_3,\qquad UV=\zeta VU.
\]
Replacing $U$ by $U^t$ identifies its class with
$t(x_1x_3,x_2x_3)_e=\beta|_T$. Eliminating $x_1,x_2$ gives the
ordered Laurent basis $U^aV^bx_3^c$, $a,b,c\in\Z$.
The leading-term argument makes this a domain; its centre is
$\OO(T)$ and its rank over the centre is $e^2$. Its central
localization $D$ is therefore a division algebra of degree $e$.

Choose $\eta^e=(-1)^{e-1}$ and put
$Q(ah_1+bh_2)=\eta^{ab}U^aV^b$. The calculation
\eqref{part7:eq:Qidentities} gives
$Q(w)^e=x^w$ and commutator $\zeta^{\omega(w,w')}$.
Use the following integral data:
\[
 \begin{array}{c|ccccc}
 i&v_i&b_i&\epsilon_i&c_i&\rho_i\\ \hline
 1&h_2&h_1&1&0&x_3\\
 2&-h_1&h_2&-1&0&x_3\\
 3&-h_1+h_2&h_1&-1&(m/e)e_2&x_1
 \end{array}
\]
Each pair $(b_i,v_i)$ is an integral basis of $W$ with pairing one,
$(b_i)_i=1$, $a_i=\epsilon_i v_i+ec_i$, and
$\rho_i=x^{b_i-e_i}$. The monomials $x^{c_i},\rho_i$ are units
on $U_i=D(Q_i)$. In $D$ set
\[
 N_i=x^{c_i}Q(v_i)^{\epsilon_i},\qquad
 X_i=Q(b_i),\qquad
 Y_i=X_i^{-1}(1-N_i),\qquad q_i^{\mathrm W}=\zeta^{-\epsilon_i}.
\]
Then $q_i^{\mathrm W}$ has order $e$, and
\[
 \begin{aligned}
 N_i^e&=M_i,& X_i^e&=x_i\rho_i,\\
 N_iX_i&=q_i^{\mathrm W}X_iN_i,&
 Y_iX_i&=q_i^{\mathrm W}X_iY_i+1-q_i^{\mathrm W},\\
 Y_i^e&=\frac{1-M_i}{x_i\rho_i}=\frac{y_i}{\rho_i}.
 \end{aligned}
\]
The last power follows by multiplying
$\prod_{j=0}^{e-1}(1-(q_i^{\mathrm W})^jN_i)=1-N_i^e$.
Lemma~\ref{part7:lem:weyl}, with central parameters
$(x_i\rho_i,y_i/\rho_i)$ and discriminant parameter $M_i$,
gives a free degree-$e$ Azumaya algebra on $U_i$. Its map to $D$
is generically an isomorphism of central simple algebras of
dimension $e^2$; freeness over the chart domain makes this map
injective.

On $T$, the chart algebra contains $Q(b_i)^{\pm1}$ and
$Q(v_i)^{\pm1}$, recovered from $X_i,N_i$ and the central unit
$x^{c_i}$. These generate the original quantum Laurent algebra
because $(b_i,v_i)$ is an integral basis. The reverse inclusion
follows from the formulas for $X_i,N_i,Y_i$. Thus all three chart
algebras agree on their pairwise intersection $T$, and identity
gluing gives a degree-$e$ representative $\mathcal A_\beta$.
On $E_i$, the matrices \eqref{part7:eq:boundarymatrices}, with
$q=q_i^{\mathrm W}$ and $\tau=y_i/\rho_i$, identify its Weyl factor with
$\Mat_e(\OO_{E_i})$. This is the entire chart algebra.
The generic division algebra has degree $e$, so every algebraic
representative has degree divisible by $e$. Hence
$a(\beta)=\ind_{\C(X_m)}(\beta)=e$, and every boundary index is one.

Analytification of $\mathcal A_\beta$ gives $h(\beta)\leq e$.
The isomorphism \eqref{part7:geom:analytic} preserves the period $e$.
For a holomorphic Azumaya algebra of degree $N$, refine a
trivializing cover so that its projective transition functions
lift to matrices $G_{ab}\in GL_N(\OO)$. On triple overlaps write
$G_{ab}G_{bc}=\lambda_{abc}G_{ac}$. Taking determinants gives
\[
 (\det G_{ab})(\det G_{bc})(\det G_{ac})^{-1}
   =\lambda_{abc}^{\,N}.
\]
Thus $N$ annihilates the Brauer class, so $e\mid N$.
Consequently $h(\beta)=e$.
\end{proof}

\section{Fourfold cohomology and higher homotopy}
\label{part7:k:fourfoldtopology}

\begin{proposition}\label{part7:k:fourfoldgroups}
Let $n=4$ and $r=\dim_{\Q}\ker(A:\Q^4\to\Q^4)$. The nonzero
integral cohomology groups of $X_A$, apart from $H^0=\Z$, are
\begin{equation}\label{part7:k:fourfoldcohomology}
 \begin{aligned}
 H^3(X_A,\Z)&\cong\Z^{2+r}\oplus\Br(X_A),\\
 H^4(X_A,\Z)&\cong\Z\oplus\coker A.
 \end{aligned}
\end{equation}
Its positive-degree homology groups are
\begin{equation}\label{part7:k:fourfoldhomology}
 \begin{aligned}
 H_2(X_A,\Z)&\cong\Br(X_A)^\vee,\\
 H_3(X_A,\Z)&\cong\Z^{2+r}
                \oplus(\operatorname{Tor}\coker A)^\vee,\\
 H_4(X_A,\Z)&\cong\Z^{1+r}.
 \end{aligned}
\end{equation}
Here $\operatorname{Tor}$ denotes the torsion subgroup, and all
displayed decompositions are of abelian groups.
\end{proposition}
\begin{proof}
The injective map $\delta_2$ has source rank six and target rank
eight, so its cokernel has free rank two. Its torsion is
$H^3(X_A,\Z)_{\mathrm{tors}}=\Br(X_A)$ by
Theorem~\ref{part7:geom:brauer}. The next residue is represented by
$-A$, so its kernel has rank $r$. Formula~\eqref{part7:geom:gysin}
gives the first line of~\eqref{part7:k:fourfoldcohomology}; its second
line is~\eqref{part7:geom:top}.

Theorem~\ref{part7:geom:brauer} already identifies $H_2$ with the dual
Brauer group. The universal coefficient sequence in degree four
is
\[
 0\longrightarrow\operatorname{Ext}^1(H_3(X_A,\Z),\Z)
 \longrightarrow H^4(X_A,\Z)
 \longrightarrow\Hom(H_4(X_A,\Z),\Z)\longrightarrow0.
\]
For a finitely generated abelian group, the Ext term is the dual
of its torsion subgroup. Therefore the torsion of $H_3$ is
$(\operatorname{Tor}\coker A)^\vee$. Its free rank is the free
rank $2+r$ of $H^3$. The finite four-dimensional CW model makes
$H_4$ a subgroup of its free group of four-chains, so $H_4$ is
free. Its rank is the free rank $1+r$ of $H^4$.
\end{proof}

\begin{proposition}\label{part7:k:fourparameter}
For positive integers $a,b,c,d$, set
\begin{equation}\label{part7:k:fourparameterA}
 A(a,b,c,d)=
 \begin{pmatrix}
 0&a&1&1\\
 b&0&1&1\\
 1&1&0&c\\
 1&1&d&0
 \end{pmatrix}.
\end{equation}
Then
\begin{equation}\label{part7:k:fourparameterformula}
 \begin{aligned}
 \Br(X_{A(a,b,c,d)})&\cong\Z/\gcd(a+b,c+d),\\
 \det A(a,b,c,d)&=abcd-(a+b)(c+d).
 \end{aligned}
\end{equation}
The nullity of this matrix is one when its determinant vanishes
and zero otherwise.
\end{proposition}
\begin{proof}
The four cross-pair equations in~\eqref{part7:geom:brauerformula} give
$\lambda_1=\lambda_2=t$ and $\lambda_3=\lambda_4=-t$ in
$\Q/\Z$. The two other equations are $(a+b)t=0$ and
$(c+d)t=0$. Their common solution group is the cyclic group of
order $\gcd(a+b,c+d)$.

In $2\times2$ block form, the diagonal blocks are
$U=\left(\begin{smallmatrix}0&a\\b&0\end{smallmatrix}\right)$
and $V=\left(\begin{smallmatrix}0&c\\d&0\end{smallmatrix}\right)$,
and both off-diagonal blocks are the all-ones matrix $J$.
Put $s=1/a+1/b$. Then $JU^{-1}J=sJ$, so
\[
 \begin{aligned}
 \det A
 &=(-ab)\det\begin{pmatrix}-s&c-s\\d-s&-s\end{pmatrix}\\
 &=(-ab)\bigl(-cd+s(c+d)\bigr)
 =abcd-(a+b)(c+d).
 \end{aligned}
\]
The Schur complement $V-sJ$ is nonzero because its diagonal
entries are $-s$. If its determinant is zero, it has rank one;
otherwise it has rank two. Since $U$ is invertible, this proves
the nullity assertion.
\end{proof}

\begin{corollary}\label{part7:k:pi3torsion}
For $m\geq3$, let
\begin{equation}\label{part7:k:fourfoldm}
 A^{(m)}=A(1,1,1,m-2)
 =\begin{pmatrix}
 0&1&1&1\\
 1&0&1&1\\
 1&1&0&1\\
 1&1&m-2&0
 \end{pmatrix}.
\end{equation}
Its Smith form is $\operatorname{diag}(1,1,1,m)$, and
\begin{equation}\label{part7:k:fourfoldmgroups}
 \begin{aligned}
 \Br(X_{A^{(m)}})&\cong\Z/\gcd(2,m-1),\\
 H^3(X_{A^{(m)}},\Z)&\cong\Z^2\oplus\Z/\gcd(2,m-1),\\
 H^4(X_{A^{(m)}},\Z)&\cong\Z\oplus\Z/m,\\
 H_3(X_{A^{(m)}},\Z)&\cong\Z^2\oplus\Z/m.
 \end{aligned}
\end{equation}
For even $m\geq4$, the space $X_{A^{(m)}}^{\mathrm{an}}$ is
$2$-connected and
\begin{equation}\label{part7:k:pi3formula}
 \pi_3(X_{A^{(m)}}^{\mathrm{an}})\cong\Z^2\oplus\Z/m.
\end{equation}
\end{corollary}
\begin{proof}
Formula~\eqref{part7:k:fourparameterformula} gives $\det A^{(m)}=-m$.
The minor with rows $1,2,3$ and columns $1,2,4$ is
\[
 \det\begin{pmatrix}0&1&1\\1&0&1\\1&1&1\end{pmatrix}=1.
\]
Thus its first three Smith factors are one. The preceding two
propositions give~\eqref{part7:k:fourfoldmgroups}. If $m$ is even,
$\gcd(2,m-1)=1$. Theorem~\ref{part7:geom:brauer} then gives
$\pi_2=0$, and Proposition~\ref{part7:geom:model} gives simple
connectivity. The degree-three Hurewicz isomorphism proves
\eqref{part7:k:pi3formula}.
\end{proof}

The fourfold in~\eqref{part7:k:fourfoldm} has equation
\[
 zx_1x_2x_3x_4
 =1-x_2x_3x_4-x_1x_3x_4-x_1x_2x_4-x_1x_2x_3^{m-2}.
\]
Theorem~\ref{part7:k:fourfoldbundles} identifies its holomorphic
rank-$r$ bundles, for every $r\geq2$, with $\Z\oplus\Z/m$
by $c_2$, with zero as the algebraizable class. For even $m$
this occurs on a $2$-connected space with zero Brauer group.

\subsection{Fixed Brauer group and varying Betti numbers}

The two parameter choices $(2,2,2,2)$ and $(1,3,1,3)$ in
\eqref{part7:k:fourparameterA} both give Brauer group $\Z/4$. Their
determinants are $0$ and $-7$. Consequently their complete
positive-degree cohomology is
\[
 \begin{array}{c|c|c}
 A&A(2,2,2,2)&A(1,3,1,3)\\ \hline
 H^3(X_A,\Z)&\Z^3\oplus\Z/4&\Z^2\oplus\Z/4\\
 H^4(X_A,\Z)&\Z^2\oplus\Z/4&\Z\oplus\Z/7\\
 (b_3,b_4)&(3,2)&(2,1).
 \end{array}
\]
For the first matrix, the minor with rows $1,3$ and columns
$1,4$ equals $-1$. Its kernel is spanned by
$v=(1,1,-1,-1)^t$; since it is symmetric of rank three,
its adjugate is a scalar multiple of $vv^t$. The $(4,4)$
cofactor is $4$, so the adjugate is $4vv^t$. Hence the gcd
of its three-minors is $4$, and its Smith form is
$\operatorname{diag}(1,1,4,0)$. For the second matrix, the
absolute determinant is the prime $7$, forcing Smith form
$\operatorname{diag}(1,1,1,7)$. This proves the torsion entries
in the table.

Every fourfold in the family has the same class and point count
\[
 [X_A]=\LL^4-2\LL^2+1,\qquad
 \#\mathscr X_A(\mathbb F_q)=q^4-2q^2+1,
\]
by~\eqref{part7:geom:counts}. The table therefore gives equal
Grothendieck classes and equal point counts with different
rational Betti numbers.

\section{Topological \texorpdfstring{$K$}{K}-groups for Brauer twists}
\label{part7:k:alltwisted}

Let $A$ satisfy~\eqref{part7:geom:hyp}, let $Y=X_A^{\mathrm{an}}$, and
let $\beta\in\Br(X_A)$ have period $e$. Its Kummer lift restricts
to the reduction of an integral form
$\Omega_\beta\in\Lambda^2V$. For the zero class take $e=1$ and
$\Omega_\beta=0$. The vanishing of the Brauer residues gives
\begin{equation}\label{part7:k:generalgamma}
 \gamma_i=\frac{q_i(\iota_i\Omega_\beta)}e\in L_i.
\end{equation}
For $\varepsilon\in\{0,1\}$, put
\[
 \Lambda^\varepsilon V=
 \bigoplus_{k\equiv\varepsilon\ ({\rm mod}\ 2)}\Lambda^kV,
\]
and use the same parity notation for $L_i$. Define an integer map
\begin{equation}\label{part7:k:twistedD}
 \begin{aligned}
 \mathcal D_\varepsilon:\Lambda^\varepsilon V
 &\longrightarrow\bigoplus_i\Lambda^{1-\varepsilon}L_i,\\
 \xi&\longmapsto
 \bigl(q_i(\iota_i\xi)
       -\gamma_i\wedge q_i(\xi|_{e_i=0})\bigr)_i.
 \end{aligned}
\end{equation}

\begin{theorem}\label{part7:k:twistedgroups}
The twisted topological groups are, as abelian groups,
\begin{equation}\label{part7:k:twistedformula}
 \begin{aligned}
 K^0(Y,\beta)&\cong\coker\mathcal D_1\oplus\ker\mathcal D_0,\\
 K^1(Y,\beta)&\cong\coker\mathcal D_0\oplus\ker\mathcal D_1.
 \end{aligned}
\end{equation}
Thus two finite integer matrices determine the groups in both
parities. For the zero twist,
\begin{equation}\label{part7:k:untwistedcohomology}
 K^\varepsilon(Y)\cong
 \bigoplus_{k\equiv\varepsilon\ ({\rm mod}\ 2)}H^k(Y,\Z).
\end{equation}
\end{theorem}
\begin{proof}
Use the homotopy pushout of Proposition~\ref{part7:geom:model}, with
overlap $H_i$ having character lattice $L_i\oplus\Z s_i$.
Put $\Omega_i=q_i(\Omega_\beta|_{e_i=0})$. The attaching map gives
\[
 f_i^*\Omega_\beta-p_i^*\Omega_i
 =e\,s_i\wedge\gamma_i.
\]
Modulo $e$, the two piecewise degree-two classes therefore agree.
The preceding degree-one Mayer--Vietoris map is an integral
isomorphism: the coefficient of $s_i$ determines the $i$th
coordinate from $V$, and the remaining $L_i$ component is
uniquely supplied by its boundary summand. The same holds
modulo $e$. Thus the piecewise classes give the unique Kummer
lift of $\beta$. Computing its Bockstein by lifting to these
integral classes and dividing their difference by $e$ shows
that its degree-three class is the Mayer--Vietoris connecting
class of $(s_i\wedge\gamma_i)_i$.

Choose a line bundle $\mathscr L_i$ on $H_i$ with
$c_1(\mathscr L_i)=s_i\wedge\gamma_i$. Trivial twists on $T$
and the $E_i$, glued by these line bundles with the convention
of Section~\ref{part7:sec:clutch}, therefore represent $\beta$.
The torus calculation of Section~\ref{part7:sec:matching} identifies
its topological $K$-ring with its integral exterior algebra,
naturally for the attaching maps. Since
$(s_i\wedge\gamma_i)^2=0$, it gives
\[
 [\mathscr L_i]=1+s_i\wedge\gamma_i.
\]
Twisted Mayer--Vietoris~\cite[Section 4]{part7:AS} then has the piecewise
map in parity $\varepsilon$
\begin{equation}\label{part7:k:unreducedD}
 \begin{aligned}
 \Lambda^\varepsilon V\oplus\bigoplus_i\Lambda^\varepsilon L_i
 &\longrightarrow
 \bigoplus_i\Lambda^\varepsilon(L_i\oplus\Z s_i),\\
 (\xi,(\chi_i))&\longmapsto
 \Bigl(q_i(\xi|_{e_i=0})-\chi_i\Bigr.\\[-2pt]
 &\hspace{26mm}\Bigl.
 +s_i\wedge\bigl(q_i(\iota_i\xi)
                         -\gamma_i\wedge\chi_i\bigr)\Bigr)_i.
 \end{aligned}
\end{equation}
Replace $\chi_i$ by
$\chi'_i+q_i(\xi|_{e_i=0})$. The component free of $s_i$
becomes $-\chi'_i$. Subtracting $\gamma_i$ times this component
from the coefficient of $s_i$ removes the term involving
$\chi'_i$. These are invertible integer column and row operations.
They turn~\eqref{part7:k:unreducedD} into the direct sum of identity
blocks and $\mathcal D_\varepsilon$.

The two-periodic exact sequence consequently gives
\[
 \begin{aligned}
 0&\longrightarrow\coker\mathcal D_1
 \longrightarrow K^0(Y,\beta)
 \longrightarrow\ker\mathcal D_0\longrightarrow0,\\
 0&\longrightarrow\coker\mathcal D_0
 \longrightarrow K^1(Y,\beta)
 \longrightarrow\ker\mathcal D_1\longrightarrow0.
 \end{aligned}
\]
Both kernels are subgroups of finite free abelian groups and
are free. Both sequences therefore split, proving
\eqref{part7:k:twistedformula}.

For $\beta=0$, every $\gamma_i$ is zero and
$\mathcal D_\varepsilon$ is the direct sum of $\delta_k$ for
$k\equiv\varepsilon\pmod2$. Its source-degree-zero block is
$\delta_0:\Z\to0$ and contributes $\ker\delta_0=\Z$ to
$K^0(Y)$. The positive-degree contributions in
\eqref{part7:k:twistedformula} are
$\coker\delta_{k-1}\oplus\ker\delta_k$ for $k\geq1$ in the
stated parity. Theorem~\ref{part7:geom:cohomology} identifies them
with $H^k(Y,\Z)$, proving~\eqref{part7:k:untwistedcohomology}.
\end{proof}

\section{Boundary indices under LP mutation}\label{part7:quant:boundary-section}

Fix the positive primitive-row family \(X_A\) of
\eqref{part7:geom:family}.  A seed \(\sigma\) has coordinates
\(x_{1;\sigma},\ldots,x_{n;\sigma}\), and its Laurent ring is
\[
 L_\sigma=\C[x_{1;\sigma}^{\pm1},\ldots,x_{n;\sigma}^{\pm1}].
\]
Proposition~\ref{part7:geom:LP} gives \(R_A=\bigcap_\sigma L_\sigma\).
Every exchange polynomial in an LP seed is irreducible, is a nonunit,
and has no coordinate factor.

\begin{proposition}\label{part7:quant:boundary-invariance}
Every seed coordinate is a prime element of \(R_A\).  For a Brauer class
\(\gamma\in\Br(X_A)\), the vector
\[
 \left(
 \ind_{\C(V(x_{i;\sigma}))}
       \bigl(\gamma|_{V(x_{i;\sigma})}\bigr)
 \right)_{i=1}^n
\]
is constant on the labelled mutation tree.  Under the hypotheses of
Theorem~\ref{part7:thm:algebraic}, every reachable coordinate divisor \(D\) satisfies
\begin{equation}\label{part7:quant:all-boundary-index}
 \ind_{\C(D)}(\beta|_D)=e^{\lfloor n/2\rfloor-1}.
\end{equation}
\end{proposition}

\begin{proof}
Fix a seed and suppress its subscript.  If \(x_i=fg\) in \(R_A\), then
\(f\) and \(g\) are units of \(L_\sigma\).  Hence
\[
 f=cx^a,\qquad g=c^{-1}x^{e_i-a}
 \quad(c\in\C^*,\ a\in\Z^n).
\]
In the seed obtained by mutating \(j\), substitute
\(x_j=\widehat F_j/y_j\).  If \(a_j<0\), the expression for \(f\)
has a negative power of the nonunit irreducible factor \(F_j\).
Its other factors are Laurent monomials in the retained coordinates and
\(y_j\), and therefore cannot cancel that factor.  Membership in the
neighboring Laurent ring forces \(a_j\geq0\).  The same argument for
\(g\) gives \((e_i-a)_j\geq0\).  Thus \(a\) is either \(0\) or \(e_i\);
one factor is constant.  The factoriality of \(R_A\) now makes \(x_i\)
prime.  Distinct coordinates in a seed are nonassociate, by algebraic
independence and \(R_A^*=\C^*\).

For a mutation in direction \(i\), put
\[
 R_0=\C[x_j^{\pm1}:j\ne i],\qquad
 x=x_i,\qquad y=\widehat F_i/x_i.
\]
Expansion in powers of \(x\) gives the intersection inside
\(\operatorname{Frac}(R_0)(x)\):
\begin{equation}\label{part7:quant:rank-one-intersection}
 R_0[x^{\pm1}]\cap R_0[y^{\pm1}]
   =R_0[x,y]/(xy-\widehat F_i).
\end{equation}
Indeed, a coefficient of \(x^{-k}\), \(k>0\), must be divisible by
\(\widehat F_i^k\) in order to belong to the second Laurent ring.
It then gives a polynomial multiple of \(y^k\).  Nonnegative
\(x\)-powers already belong to the displayed ring.  Conversely, its
generators belong to both Laurent rings.  Since \(R_A\) contains the
coordinates of both seeds and is contained in both rings,
\begin{equation}\label{part7:quant:rank-one-chart}
 R_A[x_j^{-1}:j\ne i]
   =R_0[x,y]/(xy-\widehat F_i).
\end{equation}
Write \(\widehat F_i=x^bF_i\), where \(b_i=0\); the monomial \(x^b\)
is a unit of \(R_0\).

Let \(F=\operatorname{Frac}(R_0/(F_i))\).  The generic parts of
the divisors \(x=0\) and \(y=0\) in
\eqref{part7:quant:rank-one-chart} are the affine lines
\(\Spec F[y]\) and \(\Spec F[x]\).  They meet at \(x=y=0\).
The homotopy identity
\(\Br(F[u])=\Br(F)\) for a characteristic-zero field
\cite{part7:AG} shows that the restrictions of \(\gamma\) to these lines
come from the same class \(\gamma_0\in\Br(F)\), namely its value at
the common origin.  Their generic classes are therefore
\(\gamma_{0,F(y)}\) and \(\gamma_{0,F(x)}\).

A central division \(F\)-algebra remains division after a purely
transcendental central extension.  Its polynomial ring in a central
variable is a domain by multiplication of leading coefficients.
Central localization gives a finite-dimensional domain over \(F(u)\),
which is a division algebra.  It follows that the two indices are both
\(\ind_F(\gamma_0)\).  Mutation changes only this coordinate slot;
the other prime divisors are unchanged.  Induction proves constancy
on the labelled tree.  Proposition~\ref{part7:prop:boundary} supplies the
initial values in \eqref{part7:quant:all-boundary-index}.
\end{proof}
\section{Quantum mutation in a fixed Azumaya algebra}
\label{part7:quant:order-section}

Throughout this section \(n=2r\geq4\), \(e\geq2\),
\(A\equiv B_n\pmod e\), and \(\gcd(t,e)=1\).
We use the class \(\beta\) with torus coefficient \(t\Theta/e\)
and the algebra \(\mathcal A_X\) constructed in
Theorem~\ref{part7:thm:algebraic}.  Put
\[
 N=e^r,\qquad
 \mathscr A=\Gamma(X_A,\mathcal A_X)\subset D,\qquad
 \zeta=\zeta_e^{\bar t},\quad t\bar t\equiv1\pmod e.
\]
Write \(\mu_e=\{\lambda\in\C^*: \lambda^e=1\}\).
A quantum frame over a classical seed consists of invertible elements
\(X_1,\ldots,X_n\in D\) satisfying
\begin{equation}\label{part7:quant:frame}
 X_j^e=x_j,\qquad X_jX_k=\zeta^{\Lambda_{jk}}X_kX_j,
\end{equation}
whose Laurent monomials are linearly independent over \(\C\).
Here \(\Lambda\) is an integral unimodular alternating matrix.
We write \(\mathscr T_\sigma\) for the quantum Laurent algebra they
generate.  Its full center is \(L_\sigma\), and it is Azumaya of
degree \(N\), by the monomial and fibre calculations of
Section~\ref{part7:sec:support}; see also \cite[Section 6]{part7:QHLY}.
For \(a\in\Z^n\), choose a scalar multiple \(Q_\sigma(a)\) of the
ordered monomial with exponent \(a\) such that
\(Q_\sigma(a)^e=x^a\).  We take \(Q_\sigma(e_j)=X_j\).

\begin{lemma}\label{part7:quant:global-initial}
All initial roots \(X_j=Q(e_j)\) belong to \(\mathscr A\).
The first mutated roots
\[
 Y_i=X_i^{-1}(1-\mathsf N_i),\qquad
 \mathsf N_i=x^{c_i}Q(v_i),
\]
also belong to \(\mathscr A\), and \(Y_i^e=y_i\).
\end{lemma}

\begin{proof}
In even dimension \(W=V\) and \(b_i=e_i\).  The decomposition
\eqref{part7:eq:planesplit} and identity \eqref{part7:eq:omega} give
\begin{equation}\label{part7:quant:zero-coordinate-lattice}
 \{w\in V:w_i=0\}=\Z v_i\oplus W_i^0.
\end{equation}
On \(U_i\), the root \(Q(e_i)\) is the Weyl generator.  If \(j\ne i\),
then \eqref{part7:quant:zero-coordinate-lattice} expresses \(Q(e_j)\),
up to a nonzero scalar, as a product of powers of \(Q(v_i)\) and
the residual generators.  The residual generators are invertible,
and \(Q(v_i)=x^{-c_i}\mathsf N_i\) is invertible because
\(\mathsf N_i^e=M_i\in R_i^*\).  Thus every \(Q(e_j)\) belongs to
every boundary order \(\mathcal A_i\), and hence to \(\mathscr A\).

The equality \(a_i=v_i+ec_i\) shows that \(\mathsf N_i\) is a
scalar multiple of \(Q(a_i)\).  All coordinates of \(a_i\) are
nonnegative, so this is a product of nonnegative powers of global
initial roots.  Thus \(\mathsf N_i\in\mathscr A\).
On \(D(x_i)\), the formula for \(Y_i\) is regular because \(X_i\)
is invertible.  On \(U_i\), it is the Weyl generator of the
constructed order.  These two open sets cover \(X_A\).
The power identity is \eqref{part7:eq:weylrelations}, with \(\rho_i=1\).
\end{proof}

\subsection{A normalizer over a discrete valuation ring}

\begin{lemma}\label{part7:quant:normalizer}
Let \(O\) be a discrete valuation ring containing \(\C\), with
fraction field \(H\), residue field \(k\), and uniformizer \(\pi\).
Let \(B\) be an Azumaya \(O\)-algebra of degree \(es\) with
\(\ind(B\otimes_O k)=s\).  Suppose that
\[
 \begin{gathered}
 P\in B,\qquad P^e=\pi,\qquad Z\in B\otimes_O H,\\
 ZP=\epsilon PZ,\qquad \epsilon\in\C^*,\qquad \epsilon^e=1,
 \qquad Z^e=z\in O\setminus\{0\}.
 \end{gathered}
\]
Then \(Z\in B\).  If \(z\in O^*\), then \(Z\in B^*\).
\end{lemma}

\begin{proof}
Membership in the finite free \(O\)-module \(B\) can be checked
after completion: in an \(O\)-basis, the assertion follows from
\(H\cap\widehat O=O\) inside the fraction field of \(\widehat O\).
We therefore assume \(O\) complete.

Write \(B/\pi B=\Mat_e(\delta)\), where \(\delta\) is central
division of degree \(s\) over \(k\). A primitive matrix idempotent
lifts to an idempotent \(f\in B\) as follows. For an arbitrary lift,
put \(a=f^2-f\in\pi B\) and \(u=2f-1\). Since
\(u^2=1+4a\), completeness makes \(u\) invertible. The elements
\(f,a,u^{-1}\) commute, and the replacement
\[
 f'=f-u^{-1}a
 \quad\text{satisfies}\quad
 (f')^2-f'=u^{-2}a^2.
\]
Iteration doubles the error order and preserves the residual
idempotent, so its \(\pi\)-adic limit is the required lift.
Put \(C_0=fBf\) and \(M=Bf\).
Lifting a basis of the residual column module gives
\[
 C_0/\pi C_0=\delta,\qquad
 M\cong C_0^e\text{ as a right }C_0\text{-module},\qquad
 B=\End_{C_0}(M).
\]
For the last equality, left multiplication is an isomorphism
modulo \(\pi\); the source and target are finite free \(O\)-modules
of the same rank, so it is an isomorphism over \(O\).
These observations also verify the lifted basis assertion by Nakayama.

Set \(\Delta=C_0\otimes_O H\).  Every nonzero element of \(C_0\)
is \(\pi^a\) times an element with nonzero image in \(\delta\).
Such an element is a unit: lift its residual inverse and invert
the resulting element of \(1+\pi C_0\) by a convergent geometric
series.  Central localization now shows that \(\Delta\) is division.

The polynomial \(T^e-\pi\) is Eisenstein.  Consequently
\[
 L=H[P],\qquad O_L=O[P]
\]
are a totally ramified degree-\(e\) field extension and its
valuation ring, with uniformizer \(P\). More explicitly, for the
valuation normalized by \(\nu_L(P)=1\),
\[
 \nu_L\left(\sum_{j=0}^{e-1}a_jP^j\right)
 =\min_j\bigl(e\,\operatorname{ord}_O(a_j)+j\bigr).
\]
The finite values have distinct residues modulo \(e\), so the
least term cannot cancel. This valuation is nonnegative exactly
when all \(a_j\) lie in \(O\), proving \(O_L=O[P]\).
The left \(L\)-action
and right \(\Delta\)-action on \(V=M\otimes_O H\) commute.  Define
\[
 \Gamma=O_L\otimes_O C_0^{\mathrm{op}},\qquad
 C=L\otimes_H\Delta^{\mathrm{op}}.
\]
The ring \(\Gamma\) is finite free over \(O_L\), and
\(\Gamma/P\Gamma=\delta^{\mathrm{op}}\).  For every nonzero
\(c\in C\), multiplication by a suitable power of \(P\) places it
in \(\Gamma\setminus P\Gamma\).  Its residue is invertible, and
completeness gives an inverse in \(\Gamma\).  Thus
\begin{equation}\label{part7:quant:division-valuation}
 C\text{ is division},\qquad
 C^*=\{P^a u:a\in\Z,\ u\in\Gamma^*\}.
\end{equation}
This defines a valuation \(\nu_C\) with \(\nu_C(P)=1\).

Both \(C\) and \(V\) have \(H\)-dimension \(es^2\).
The action therefore makes \(V\) a one-dimensional left
\(C\)-space.  Write \(V=Cv_0\).  The full \(O\)-lattice \(M\)
is stable under \(\Gamma\).  The set of valuations of its
nonzero coefficients relative to \(v_0\) is bounded below.
Choose its least value \(a\).  By \eqref{part7:quant:division-valuation},
an element of that valuation generates \(P^a\Gamma v_0\) over
\(\Gamma\), and all other elements of \(M\) belong to this lattice.
Hence
\begin{equation}\label{part7:quant:rank-one-lattice}
 M=P^a\Gamma v_0.
\end{equation}

Let \(\sigma\) be the automorphism of \(C\) which sends
\(P\) to \(\epsilon P\) and fixes \(\Delta^{\mathrm{op}}\).
It preserves \(\Gamma\) and \(\nu_C\), and \(\sigma^e=1\).
Since \(Z\) is right \(\Delta\)-linear and \(ZP=\epsilon PZ\),
there is \(b\in C^*\) such that
\[
 Z(cv_0)=\sigma(c)b v_0.
\]
Iterating \(e\) times gives
\[
 \sigma^{e-1}(b)\cdots\sigma(b)b=z.
\]
Taking valuations yields
\begin{equation}\label{part7:quant:normalizer-valuation}
 e\nu_C(b)=\nu_C(z)=e\,\operatorname{ord}_O(z).
\end{equation}
It follows that \(\nu_C(b)\geq0\), so
\eqref{part7:quant:rank-one-lattice} implies \(Z(M)\subseteq M\).
Thus \(Z\in\End_{C_0}(M)=B\).  If \(z\) is a unit, its valuation
is zero, and \(Z(M)=M\), proving invertibility.
\end{proof}

\subsection{Norm factors in a retained center}

\begin{lemma}\label{part7:quant:norm-factor}
Let a quantum frame \eqref{part7:quant:frame} correspond to a classical
seed of \(X_A\), and let \(\widehat F_i=x^bF_i\), \(b_i=0\), be
its normalized exchange.  Put
\[
 B_\sigma=-\Lambda^{-1},\qquad
 v_i=\text{row}_i(B_\sigma),\qquad
 L_i^{\mathrm{ret}}=\{a\in\Z^n:a_i=0\},
 \qquad R_0=\C[x_j^{\pm1}:j\ne i].
 \]
The center of the retained quantum torus is the Laurent polynomial ring
\begin{equation}\label{part7:quant:retained-center}
 S=R_0[N_i^{\pm1}]/(N_i^e-x^{v_i}),
 \qquad N_i=Q_\sigma(v_i).
\end{equation}
The polynomial \(F_i\) has \(e\) distinct conjugate prime factors
in \(S\).  A generator \(p\) of any one of these prime ideals satisfies
\begin{equation}\label{part7:quant:norm-polynomial}
 \operatorname{N}_{S/R_0}(p)=c x^aF_i
 \quad(c\in\C^*,\ a\in L_i^{\mathrm{ret}}).
\end{equation}
Set \(h=b-a\), choose \(c_1^e=c^{-1}\), and define
\begin{equation}\label{part7:quant:norm-mutation}
 Y_i=Q_\sigma(-e_i+h)c_1p,\qquad Y_j=X_j\quad(j\ne i).
\end{equation}
These elements form a quantum frame for the mutated classical seed,
with \(Y_i^e=\widehat F_i/x_i\), in the same division algebra \(D\).
\end{lemma}

\begin{proof}
The identity \(\Lambda(v_i,e_j)=-\delta_{ij}\) shows that \(v_i\)
is primitive and belongs to \(L_i^{\mathrm{ret}}\).  The central
exponent lattice of the retained torus is
\begin{equation}\label{part7:quant:center-lattice}
 \{a\in L_i^{\mathrm{ret}}:
      \Lambda(a,L_i^{\mathrm{ret}})\subseteq e\Z\}
     =eL_i^{\mathrm{ret}}+\Z v_i.
\end{equation}
Indeed, modulo \(e\) the functional \(\Lambda(a,-)\) is supported
only at coordinate \(i\), so the invertibility of \(\Lambda\)
modulo \(e\) makes \(a\) a multiple of \(v_i\).  The converse
follows from the displayed pairing identity.  Extending \(v_i\)
to an integral basis of \(L_i^{\mathrm{ret}}\) identifies \(S\)
with a Laurent polynomial ring: replace the central coordinate
\(x^{v_i}\) by its root \(N_i\).  In particular \(S\) is a UFD.
It is finite étale cyclic of degree \(e\) over \(R_0\), and
conjugation by \(X_i\) generates its Galois group.

The integral symplectic plane spanned by \(e_i,v_i\) gives a
decomposition of the generic Brauer class
\[
 \beta=t(x_i,x^{v_i})_e+\beta_{\mathrm{ret}},
\]
where \(\beta_{\mathrm{ret}}\) is a sum of symbols in retained
monomials.  This is the same parameter computation as
\eqref{part7:eq:torusclass}: the commutation root is
\(\zeta_e^{\bar t}\), so the symbol coefficient is \(t\).
In the next classical torus put \(y=\widehat F_i/x_i\).
At the divisor \(F_i=0\), all retained coordinates and \(y\)
are units, while \(x_i=\widehat F_i/y\) has valuation one.
The tame residue of the globally defined class \(\beta\)
therefore says that \((x^{v_i})^t\) is an \(e\)-th power in
\(\operatorname{Frac}(R_0/(F_i))(y)\).  Since \(t\) is a unit
modulo \(e\), the same holds for \(x^{v_i}\).  A field is
relatively algebraically closed in its rational function field,
so it already holds in
\[
 F=\operatorname{Frac}(R_0/(F_i)).
\]

The étale cover \(S/R_0\) consequently has \(e\) primes above
\((F_i)\), each of residue degree one.  They are permuted
simply transitively by its cyclic group.  Each is principal,
because \(S\) is factorial.  The product of the conjugates of
a generator has exactly the divisor of \(F_i\), with multiplicity
one.  It is invariant and belongs to \(R_0\).  The quotient by
\(F_i\) is a unit of \(R_0\), which proves
\eqref{part7:quant:norm-polynomial}.

The retained monomial \(Q_\sigma(h)\) commutes with \(S\).
Thus conjugation by \(Q_\sigma(-e_i+h)\) on \(S\) is the inverse
of conjugation by \(X_i\).  Taking the \(e\)-th power of
\eqref{part7:quant:norm-mutation} gives
\[
 Y_i^e=x_i^{-1}x^h c_1^e\operatorname{N}_{S/R_0}(p)
      =\widehat F_i/x_i.
\]
The factor \(p\) commutes with each retained root.  If \(E\)
is the integer matrix with \(Ee_i=h-e_i\) and \(Ee_j=e_j\)
for \(j\ne i\), the new commutation matrix is \(E^t\Lambda E\).
Since \(\det E=-1\), it is again integral and unimodular.
Over the division ring of the retained torus, different powers
of \(Y_i\) have different \(X_i\)-degrees.  Their coefficients
are nonzero, so the new Laurent monomials are independent.
Finally, \(Y_i\) is a nonzero retained element times \(X_i^{-1}\);
solving for \(X_i\) recovers the old division ring.
\end{proof}

\begin{proposition}\label{part7:quant:norm-prime-quotient}
For every seed and every factor \(p\) in
Lemma~\ref{part7:quant:norm-factor}, the quotient of the retained
quantum torus by \(p\) is a domain.  Its generic algebra over
\(\operatorname{Frac}(S/(p))\) is division of degree \(e^{r-1}\).
\end{proposition}

\begin{proof}
The plane spanned by \(e_i,v_i\) is unimodular.  Its orthogonal
complement \(H_i\) satisfies
\[
 \Z^n=\Z e_i\oplus\Z v_i\oplus H_i,\qquad
 L_i^{\mathrm{ret}}=\Z v_i\oplus H_i.
\]
Choose an integral symplectic basis of \(H_i\).  The corresponding
retained roots commute with \(X_i,N_i\).  They present a residual
Azumaya algebra \(C_{\mathrm{ret}}\) of degree \(e^{r-1}\), and
the retained torus is its scalar extension by \(N_i^{\pm1}\).

At the generic point of \(x_i=0\), the selected prime \(p\)
specifies an \(e\)-th root of \(x^{v_i}\) in \(F\).
It lifts by Hensel's lemma to the henselian discrete valuation
ring.  The cyclic factor on \(X_i,N_i\) therefore splits over
its fraction field.
The residual factors have unit central parameters and extend
over this ring.  Injectivity of the Brauer group of a discrete
valuation ring into that of its fraction field identifies the
specialization of \(\beta\) with the residual class.
Proposition~\ref{part7:quant:boundary-invariance} gives its index
\(e^{r-1}\) after the purely transcendental extension \(F(y)\),
and hence already over \(F\).  Since \(S/(p)\) has fraction
field \(F\), the generic residual algebra has index equal to
its degree and is division.  The retained torus is free over
\(S\); its quotient by \(p\) is free over \(S/(p)\) and embeds
in that generic division algebra.  It is therefore a domain.
\end{proof}

\subsection{The integral norm branch}

\begin{theorem}\label{part7:quant:coherent-order}
The initial quantum frame extends to the whole labelled LP mutation
tree so that every coordinate belongs to \(\mathscr A\).
At an edge with prescribed incoming frame, exactly one of the
conjugate prime factors in Lemma~\ref{part7:quant:norm-factor} gives
an element of \(\mathscr A\); its normalized root is determined
up to \(\mu_e\).  For every resulting seed,
\begin{equation}\label{part7:quant:seed-order}
 \mathscr T_\sigma
   =\mathscr A\otimes_{R_A}L_\sigma
 \qquad\text{as subalgebras of }D.
\end{equation}
In particular, every quantum coordinate is Laurent in every
quantum seed, and the seed orders agree by identity on all overlaps.
\end{theorem}

\begin{proof}
Assume that the incoming roots \(X_1,\ldots,X_n\) belong to
\(\mathscr A\), and mutate \(i\).  First work at
\(D_i=V(x_i)\).  This is a reduced prime divisor by
Proposition~\ref{part7:quant:boundary-invariance}.  Every retained
coordinate is a unit there, and \(y=\widehat F_i/x_i\) is a
unit: modulo \(x_i\), the chart
\eqref{part7:quant:rank-one-chart} has coordinate ring
\((R_0/(F_i))[y]\).  Thus
\[
 \operatorname{ord}_{D_i}(x_i)=1,\qquad
 \operatorname{ord}_{D_i}(F_i)=1.
\]
Let \(O\) be the completed discrete valuation ring, with uniformizer
\(\pi=x_i\), and let \(B\) be the completed order. Apply the proof of
Lemma~\ref{part7:quant:normalizer} with \(P=X_i\) and
\(s=e^{r-1}=N/e\).  Its index hypothesis is precisely
\eqref{part7:quant:all-boundary-index}.  We obtain
\[
 B=\End_{C_0}(M),\qquad
 \dim_{\delta}(M/X_iM)=1,\qquad
 \pi M\subseteq X_iM,
\]
where \(M\) has right \(C_0\)-rank \(e\).

The residue of \(x^{v_i}\) has an \(e\)-th root in the residue
field.  Hensel's lemma lifts its \(e\) distinct roots to units
\(\lambda_0,\ldots,\lambda_{e-1}\in O\).
The spectral projectors of \(N_i\) consequently belong to \(B\),
and they decompose
\begin{equation}\label{part7:quant:eigenlattices}
 M=\bigoplus_{\ell=0}^{e-1}M_\ell.
\end{equation}
Conjugation by \(X_i\) cyclically permutes the eigenvalues over
the fraction field.  Each \(M_\ell\) therefore has right
\(C_0\)-rank one.  The lattice \(X_iM\) is \(N_i\)-stable.
Since its cokernel is one-dimensional over \(\delta\) and
\(\pi M\subseteq X_iM\), exactly one summand in
\eqref{part7:quant:eigenlattices}, say \(M_{\ell_0}\), satisfies
\[
 X_iM\cap M_{\ell_0}=\pi M_{\ell_0};
\]
all other intersections equal \(M_\ell\).

Evaluate a norm-prime generator \(p\) at these eigenvalues.
Its Laurent coefficients are integral, because retained
coordinates are units.  The product of the \(e\) evaluations
is its norm and has valuation one.  Exactly one evaluation
has valuation one, and the others are units.  The \(e\)
conjugate prime factors place this vanishing evaluation at
the \(e\) different eigenvalues.  The retained monomial
\(Q_\sigma(h)\) preserves each \(M_\ell\) bijectively.
Consequently
\[
 X_i^{-1}Q_\sigma(h)p\in B
 \quad\Longleftrightarrow\quad
 Q_\sigma(h)pM\subseteq X_iM
 \quad\Longleftrightarrow\quad
 p(\lambda_{\ell_0})\in\pi O.
\]
This selects exactly one prime factor.

Every unit of the Laurent ring \(S\) has the form
\(cN_i^k x^\ell\).  Replacing \(p\) by this unit times \(p\)
changes its norm exponent by \(kv_i+e\ell\), and changes
\(h\) by \(-kv_i-e\ell\).  In
\eqref{part7:quant:norm-mutation} these monomials cancel up to a
nonzero scalar.  The equation \(Y_i^e=y\) leaves exactly
the scalar ambiguity \(\mu_e\).

Choose the selected factor.  We check regularity at every
height-one prime \(\mathfrak p\) of \(R_A\).  If \(\mathfrak p\)
contains no current coordinate, all \(X_j\) are invertible in
\(\mathscr A_{\mathfrak p}\), and the Laurent expression
\eqref{part7:quant:norm-mutation} belongs to this order.  At
\((x_i)\), regularity was just proved.  At \((x_j)\) with
\(j\ne i\), the root \(X_j\) is integral and \(X_j^e=x_j\)
is a uniformizer.  The candidate \(Y_i\) quasi-commutes with
\(X_j\) and has central \(e\)-th power \(y\in R_A\).
The specialized index is \(N/e\), so
Lemma~\ref{part7:quant:normalizer} gives
\(Y_i\in\mathscr A_{(x_j)}\).  These cases exhaust all
height-one primes because the coordinates are prime.
Normality and finite projectivity give
\[
 \mathscr A=
 \bigcap_{\operatorname{ht}\mathfrak p=1}
 \mathscr A_{\mathfrak p}\subset D.
 \]
Thus \(Y_i\) is global.  Lemma~\ref{part7:quant:global-initial}
starts the induction; reverse-edge phases can be chosen
to return the previous root.

For every seed,
\[
 R_A[(x_{1;\sigma}\cdots x_{n;\sigma})^{-1}]=L_\sigma,
\]
because \(R_A\subset L_\sigma\) and it contains every seed
coordinate.  The global roots become invertible in the
corresponding localization of \(\mathscr A\), giving a
unital inclusion
\[
 \mathscr T_\sigma\longrightarrow
 \mathscr A\otimes_{R_A}L_\sigma.
\]
Both algebras are Azumaya of degree \(N\).  At every residue
field this is a unital map between central simple algebras
of the same dimension, hence an isomorphism.  Finite
projectivity and Nakayama give \eqref{part7:quant:seed-order}.
Every global root belongs to every such localization.
The asserted Laurent property and the equality on arbitrary
overlaps follow.
\end{proof}

\subsection{Lower and upper algebras}\label{part7:quant:lower-upper-subsection}

\begin{theorem}\label{part7:quant:lower-upper}
Let \(\mathscr L_0\) be the \(\C\)-algebra generated by the
initial roots and their first mutations, let \(\mathscr L\)
be generated by all roots of Theorem~\ref{part7:quant:coherent-order},
and let \(\mathscr U=\bigcap_\sigma\mathscr T_\sigma\).
Then
\begin{equation}\label{part7:quant:lower-upper-equality}
 \mathscr L_0=\mathscr L=\mathscr A=\mathscr U.
\end{equation}
If \(\mathscr T_0\) is the initial torus and
\(\mathscr T_i\) its first neighbor in direction \(i\), then
\begin{equation}\label{part7:quant:finite-upper}
 \mathscr A=\mathscr T_0\cap\bigcap_{i=1}^n\mathscr T_i.
\end{equation}
These algebras have center \(R_A\), degree \(e^r\), and generic
division algebra \(D\).
\end{theorem}

\begin{proof}
In the initial retained center, \(1-\mathsf N_i\) is prime.
Its exponent is \(a_i=v_i+ec_i\) in the center lattice
\(eL_i^{\mathrm{ret}}+\Z v_i\).  Row primitivity makes \(a_i\)
primitive already in the full retained lattice, hence also
in this sublattice.  A Laurent change of basis turns
\(1-\mathsf N_i\) into one minus a Laurent coordinate.
Its norm is \(1-M_i\).  Thus the first root of
Lemma~\ref{part7:quant:global-initial} is a norm-prime mutation.
Its global regularity and Theorem~\ref{part7:quant:coherent-order}
identify it with the selected branch, up to \(\mu_e\).
Choose its phase to be \(Y_i=X_i^{-1}(1-\mathsf N_i)\).

The central powers of the initial and first roots are \(x_i,y_i\).
They generate \(R_A\) by Proposition~\ref{part7:geom:LP}, so
\(R_A\subseteq\mathscr L_0\).  On \(U_i=D(Q_i)\), retained
roots have inverses
\[
 X_j^{-1}=x_j^{-1}X_j^{e-1}\quad(j\ne i).
\]
Consequently \(\mathscr L_0[Q_i^{-1}]\) contains every retained
quantum monomial, including all residual generators of
\(\mathcal A_i\), and it contains its Weyl pair \(X_i,Y_i\).
These generate the local algebra, giving
\[
 \mathscr L_0[Q_i^{-1}]
   =\mathscr A[Q_i^{-1}]=\mathcal A_i.
\]
Since the \(U_i\) cover \(X_A\), the \(R_A\)-module
\(\mathscr A/\mathscr L_0\) vanishes on this finite cover,
and is zero.  This proves \(\mathscr L_0=\mathscr A\).
Every root in the full tree belongs to \(\mathscr A\), so
\(\mathscr L_0\subseteq\mathscr L\subseteq\mathscr A\)
proves the lower equality.

For the upper equality, Theorem~\ref{part7:quant:coherent-order}
already gives \(\mathscr A\subseteq\mathscr T_\sigma\) for
all \(\sigma\).  Let an element belong to the finite
intersection in \eqref{part7:quant:finite-upper}.
At a height-one prime avoiding all initial \(x_i\), the
initial torus belongs to \(\mathscr A_{\mathfrak p}\).
Every remaining height-one prime is \((x_i)\); there all
retained coordinates and \(y_i\) are units by
\eqref{part7:quant:rank-one-chart}, so
\(\mathscr T_i\subseteq\mathscr A_{(x_i)}\).
The element therefore belongs to every
\(\mathscr A_{\mathfrak p}\) of height one.  Reflexivity
places it in \(\mathscr A\), proving \eqref{part7:quant:finite-upper}
and then \eqref{part7:quant:lower-upper-equality}.
The statements about center and degree follow from the
constructed Azumaya algebra.
\end{proof}

\subsection{Normalization around exchange loops}\label{part7:quant:loop-subsection}

For a nonzero Laurent sum \(f\), let \(\operatorname{Newt}(f)\)
be the convex hull of the exponents with nonzero coefficient.

\begin{lemma}\label{part7:quant:newton}
Let \(\mathscr T\) have a Laurent monomial basis indexed by
\(\Z^m\), with the product of two basis elements equal to a
nonzero scalar times the basis element of the summed exponent.
For nonzero finite sums \(f,g\), their Newton polytopes satisfy
\begin{equation}\label{part7:quant:newton-product}
 \operatorname{Newt}(fg)
    =\operatorname{Newt}(f)+\operatorname{Newt}(g).
\end{equation}
Every unit of \(\mathscr T\) is a nonzero scalar monomial.
The same Newton identity holds over a division coefficient
algebra commuting with the variables, with central commutation
scalars.
\end{lemma}

\begin{proof}
Support multiplication gives inclusion in the right side.
Choose a real linear functional outside the finitely many
hyperplanes which identify two support exponents of \(f\) or
of \(g\).  Each factor has a unique maximal exponent.
Their sum is the unique maximal product exponent, with
nonzero coefficient.  Hence the support functions of the
two polytopes in \eqref{part7:quant:newton-product} agree on a dense
set, and by continuity they agree everywhere.  Equality of
compact convex polytopes follows.  The coefficient argument
also applies to a division algebra.  If \(fg=1\), the
Minkowski sum of their Newton polytopes is a point, so each
polytope is a point.  Each support then has one exponent.
\end{proof}

\begin{proposition}\label{part7:quant:phase-descent}
Fix actual rational functions as representatives of all classical
LP coordinates.  Every such coordinate \(f\) has exactly one
\(\mu_e\)-orbit of roots \(U\in\mathscr A\) satisfying \(U^e=f\).
The phases can be chosen simultaneously so that the quantum
frames descend to the exchange graph of these representatives.
Every loop returning to a classical seed returns each quantum
coordinate exactly.
\end{proposition}

\begin{proof}
Choose a coherent seed containing \(f\), with corresponding
root \(U\), and let \(V\in\mathscr A\) satisfy \(V^e=f\).
Both belong to its quantum torus by \eqref{part7:quant:seed-order}.
Since \(f\) is central and invertible there,
\[
 V^{-1}=f^{-1}V^{e-1}
\]
also belongs to that torus.  Lemma~\ref{part7:quant:newton} makes
\(V\) a scalar monomial in its quantum coordinates.
Its \(e\)-th power is a scalar times the corresponding
classical Laurent monomial.  Algebraic independence and
\(V^e=f\) force the exponent vector to be the coordinate
vector of \(f\).  Thus \(V=cU\), with \(c^e=1\).

Order the initial Laurent monomial basis lexicographically.
Every global root is a finite sum in this basis.  Its leading
coefficient is nonzero.  In its \(\mu_e\)-orbit there is a unique
root whose leading coefficient has argument in
\([0,2\pi/e)\).  Choose this root \(U_f\) for each actual
classical coordinate \(f\).  The initial monomials, whose
leading coefficient is one, keep their phases.
Replacing all occurrences of a root by \(U_f\) multiplies
them only by elements of \(\mu_e\).  It preserves every
power, commutation relation and generated torus.
At each mutation the selected prime already determines the
outgoing root up to \(\mu_e\), so its scalar phase can be
chosen to give \(U_f\).  These choices are simultaneous for
all appearances of \(f\), which proves strict return around
every loop and strict involutivity on reversed edges.
\end{proof}

\begin{corollary}\label{part7:quant:cyclic-all-classes}
For every even \(n\geq4\), every \(d\geq2\), and every nonzero
\(\beta\in\Br(X_{n,d})\) of period \(e\), the fixed minimum-degree
representative of \(\beta\) is the lower and upper algebra of
the normalized quantum pattern above.  Its degree is \(e^{n/2}\),
and the generic specialized index at every reachable coordinate
divisor is \(e^{n/2-1}\).
\end{corollary}

\begin{proof}
Use the reduction \(e=d/\gcd(k,d)\), \(t=k/\gcd(k,d)\) for
\(\beta=k\alpha\) in \eqref{part7:eq:periodreduction}.
Then \(e\mid d\), \(A_{n,d}\equiv B_n\pmod e\), and
\(\gcd(t,e)=1\).  All preceding constructions apply with
\(\zeta=\zeta_e^{\bar t}\).
\end{proof}

\section{Exchange supports and norm numerators}\label{part7:quant:support-section}

\begin{proposition}\label{part7:quant:support-obstruction}
For the four-dimensional variety \(X_{4,d}\), \(d\geq2\), and
the generator \(\alpha\) of period \(d\), the classical mutation
path \((3,2,1)\) produces an exchange whose nonzero support
admits no scalar-coefficient quantum numerator quasi-commuting
with all retained roots in the corresponding frame.
The same exchange has the norm numerator
\eqref{part7:quant:explicit-norm} below.
\end{proposition}

\begin{proof}
Write the initial classical coordinates as \((a,b,c,s)\),
and set \(\varepsilon=(-1)^{d-1}\), \(m=d(d-1)\).
The initial exchange polynomials are
\[
 \begin{aligned}
 F_1&=1-bcs,&
 F_2&=1-a^{d-1}cs,\\
 F_3&=1-a^{d-1}b^{d-1}s,&
 F_4&=1-a^{2d-1}b^{d-1}c^{d-1}.
 \end{aligned}
\]
After mutation \(3\), with new coordinate \(u\), they become
\begin{equation}\label{part7:quant:first-ledger}
 \bigl(u-bs,\ u-a^{d-1}s,\ 1-a^{d-1}b^{d-1}s,\
       u^{d-1}-a^{2d-1}b^{d-1}\bigr).
\end{equation}
The three slices of \(F_3\) used for updating the other
polynomials are all \(1\); substituting \(c=1/u\) and
clearing the respective powers \(u,u,u^{d-1}\) gives
\eqref{part7:quant:first-ledger}.  Every pair of distinct slots
has reciprocal dependence at this seed, so all hats equal
the displayed polynomials.

Mutate \(2\), with new coordinate \(v\).  The substitutions
for the other three exchanges give
\[
 \begin{aligned}
 u-bs\bigm|_{b=u/v}
   &=\frac{u(v-s)}{v},\\
 1-a^{d-1}b^{d-1}s
     \bigm|_{b=-a^{d-1}s/v}
   &=\frac{v^{d-1}-\varepsilon a^m s^d}{v^{d-1}},\\
 u^{d-1}-a^{2d-1}b^{d-1}
     \bigm|_{b=u/v}
   &=\frac{u^{d-1}(v^{d-1}-a^{2d-1})}{v^{d-1}}.
 \end{aligned}
\]
Removing the slice factors \(u,u^{d-1}\) in the first
and third expressions gives, in coordinates \((a,v,u,s)\),
\begin{equation}\label{part7:quant:second-ledger}
 \bigl(v-s,\ u-a^{d-1}s,\
       v^{d-1}-\varepsilon a^m s^d,\
       v^{d-1}-a^{2d-1}\bigr).
\end{equation}
The middle transformed numerator has no factor \(a\) or
\(s\), so no slice factor remains there.  To check hats,
reciprocal dependence excludes every possible denominator
except powers of \(a\) and \(s\) in the third exchange.
Substitution of the corresponding first or fourth exchange,
followed by reduction modulo that exchange, leaves the
nonzero monomial \(v^{d-1}\) in each case.  Thus all hats
in \eqref{part7:quant:second-ledger} equal their polynomials.

Mutate \(1\), putting \(w=(v-s)/a\).  The other updates are
\[
 \begin{aligned}
 u-a^{d-1}s\bigm|_{a=-s/w}
   &=\frac{uw^{d-1}-\varepsilon s^d}{w^{d-1}},\\
 v^{d-1}-\varepsilon a^m s^d
      \bigm|_{a=(v-s)/w}
   &=\frac{v^{d-1}w^m-\varepsilon s^d(v-s)^m}{w^m},\\
 v^{d-1}-a^{2d-1}\bigm|_{a=v/w}
   &=\frac{v^{d-1}(w^{2d-1}-v^d)}{w^{2d-1}}.
 \end{aligned}
\]
The last update removes \(v^{d-1}\).  The first numerator
has no \(s\)-factor.  In the second, setting \(v=s\) leaves
\(s^{d-1}w^m\ne0\), so there is no \(v-s\)-factor to remove.
The resulting polynomials in \((w,v,u,s)\) are
\begin{equation}\label{part7:quant:third-ledger}
 \bigl(v-s,\ uw^{d-1}-\varepsilon s^d,\
       v^{d-1}w^m-\varepsilon s^d(v-s)^m,\
       w^{2d-1}-v^d\bigr).
\end{equation}
For the third polynomial, substitution \(w=(v-s)/\xi\)
gives
\[
 (v-s)^m\bigl(v^{d-1}\xi^{-m}-\varepsilon s^d\bigr).
\]
The second factor is nonzero after setting \(v=s\).
Hence its hat has \(w\)-exponent \(-m\).  For the possible
\(v\)-denominator, reduction after substituting the second
exchange leaves \(-\varepsilon s^d(-s)^m\), a nonzero
Laurent monomial.  For the possible \(s\)-denominator,
reduction after substituting the fourth exchange leaves
\(v^{d-1}w^m\).  Therefore
\begin{equation}\label{part7:quant:third-hat}
 \widehat F_3
   =v^{d-1}-\varepsilon s^d\left(\frac{v-s}{w}\right)^m.
\end{equation}

Starting with \(\Lambda_0=-B_4^{-1}\), use the integral
mutation matrices \(E\) whose changed columns are
\(-e_3\), \(e_3-e_2\), and \(e_2-e_1\), respectively.
Their successive congruences give
\[
 \begin{aligned}
 \Lambda_0&=
 \begin{pmatrix}
 0&1&-1&1\\-1&0&1&-1\\1&-1&0&1\\-1&1&-1&0
 \end{pmatrix},
 &\Lambda_1&=
 \begin{pmatrix}
 0&1&1&1\\-1&0&-1&-1\\-1&1&0&-1\\-1&1&1&0
 \end{pmatrix},\\[3pt]
 \Lambda_2&=
 \begin{pmatrix}
 0&0&1&1\\0&0&1&0\\-1&-1&0&-1\\-1&0&1&0
 \end{pmatrix},
 &\Lambda_3&=
 \begin{pmatrix}
 0&0&0&-1\\0&0&1&0\\0&-1&0&-1\\1&0&1&0
 \end{pmatrix}.
 \end{aligned}
\]
For the three exchanges used along this path, the support
differences give the explicit rows
\[
 \begin{aligned}
 (d-1,d-1,0,1)\Lambda_0&=(-d,d,-1,0),\\
 (d-1,0,-1,1)\Lambda_1&=(0,d-1,d,d),\\
 (0,-1,0,1)\Lambda_2&=(-1,0,0,0).
 \end{aligned}
\]
They pair to zero modulo \(d\) with every retained coordinate
and to a unit modulo \(d\) with the mutated coordinate.
Their cyclic norm expressions have respective monomial
coefficients \(1,u,v\).  Thus the displayed changed columns
give the commutation matrices of the successive root frames.

Consecutive terms in the expansion of \((v-s)^m\) have
support difference \(\delta=e_2-e_4\), and
\begin{equation}\label{part7:quant:obstructing-row}
 \delta^t\Lambda_3=(-1,0,0,0).
\end{equation}
Their coefficients are nonzero in characteristic zero.
In \eqref{part7:quant:third-ledger}, these terms have \(w\)-exponent
zero and the other summand has \(w\)-exponent \(m>0\);
no terms cancel.  Passing to the hat translates all
exponents by \(-me_1\) and leaves their differences unchanged.
For a Laurent sum to quasi-commute with a fixed root, all
its support exponents must have the same pairing with
that root modulo \(d\), by monomial independence.
Equation~\eqref{part7:quant:obstructing-row} violates this condition
for the retained first root, for every \(d\geq2\).
The conclusion holds for every choice of nonzero scalar
coefficients on this support.

For the norm expression, let \((W,V,U,S)\) have commutation
matrix \(\Lambda_3\), with respective \(d\)-th powers
\((w,v,u,s)\).  The retained center for direction \(3\) is
\(\C[w^{\pm1},s^{\pm1},V^{\pm1}]\), with \(V^d=v\).
Conjugation by \(U\) acts by
\(\tau(V)=\zeta_d^{-1}V\) and fixes \(w,s\).
Choose \(c_0\in\C\) with \(c_0^d=\varepsilon\), and put
\begin{equation}\label{part7:quant:explicit-norm}
 g=c_0\left[
 V^{d-1}-c_0s\left(\frac{v-s}{w}\right)^{d-1}
 \right].
\end{equation}
For commuting \(T,A'\), the factorization of \(T^d-(A')^d\)
gives
\[
 \prod_{k=0}^{d-1}(\zeta_d^kT-A')
     =(-1)^{d-1}\bigl(T^d-(A')^d\bigr).
\]
Since \(-(d-1)\equiv1\pmod d\), applying this identity with
\(T=V^{d-1}\) and
\(A'=c_0s((v-s)/w)^{d-1}\), and using \(c_0^d=\varepsilon\),
gives
\[
 \prod_{k=0}^{d-1}\tau^k(g)
 =v^{d-1}-\varepsilon s^d
       \left(\frac{v-s}{w}\right)^{d(d-1)}
 =\widehat F_3.
\]
Thus \(Y=U^{-1}g\) satisfies \(Y^d=\widehat F_3/u\).
The numerator \(g\) is central in the retained torus, so
\(Y\) quasi-commutes with all retained roots.  Its Laurent
expression uses only monomial denominators.  Different
powers have different \(U\)-degrees, and \(U=gY^{-1}\)
recovers the old division ring.  This proves the claimed
norm mutation.
\end{proof}

\begin{remark}\label{part7:quant:odd-center}
For odd \(n\) and \(e\geq2\), a quantum Laurent algebra on
\(n\) generators with \(X_i^e=x_i\) has center strictly larger
than \(\C[x_1^{\pm1},\ldots,x_n^{\pm1}]\).
Indeed, choose a prime \(p\mid e\).  An odd alternating matrix
has a nonzero radical vector \(a\) modulo \(p\).
For an integral lift of \(a\), the vector \(b=(e/p)a\) is
nonzero modulo \(e\) and lies in the radical modulo \(e\).
Its quantum monomial is central and has \(e\)-th power
a nonzero scalar times \(x^b\).  At least one coordinate
valuation of \(x^b\) is not divisible by \(e\), so this
root does not belong to \(\C(x_1,\ldots,x_n)\).
The odd-dimensional order of Section~\ref{part7:sec:orders}
instead uses the rank-\(n-1\) lattice \(W=\ker\kappa\)
and the remaining central coordinate.
\end{remark}

\section{Stably free modules over the global order}\label{part7:twmod:section}

Return to the even-dimensional hypotheses of
Section~\ref{part7:quant:order-section}.  The torus kernel used below
is a classical source of nonfree stably free modules:
Stafford's skew-Laurent construction gives this mechanism
\cite[Theorem 1.2]{part7:Stafford}, and Gille--Pianzola give the
corresponding two-variable quantum-torus kernel and its
endomorphism algebra \cite[Proposition 3.20]{part7:GPForms}.
The global initial roots of Lemma~\ref{part7:quant:global-initial}
extend the kernel over \(X_A\).
The group \(K_0(\mathscr A)\) is the Grothendieck group of
finitely generated projective right \(\mathscr A\)-modules.

For \(i\ne j\), define the right \(\mathscr A\)-module
\begin{equation}\label{part7:twmod:kernel}
 P_{ij}=\ker\left[
  (1+X_i,-1-X_j):\mathscr A^2\longrightarrow\mathscr A
 \right],
 \qquad
 \mathscr B_{ij}=\End_{\mathscr A}(P_{ij}).
\end{equation}
The matrix of the initial pairing is \(-B_n^{-1}\), whose
upper-triangular entries are
\[
 (-B_n^{-1})_{ij}=(-1)^{i+j+1}\qquad(i<j).
\]
Multiplication by \(B_n\) verifies this formula: its diagonal
entries are \(\sum_{k\ne i}(-1)^{i+k}=-1\), and the
off-diagonal alternating sums vanish because \(n\) is even.
Thus, writing \(X=X_i\), \(Y=X_j\) and \(YX=qXY\), the scalar
\(q=\zeta^{(-B_n^{-1})_{ji}}\) is a primitive \(e\)-th root.

\begin{lemma}\label{part7:twmod:split-row}
The row in \eqref{part7:twmod:kernel} is split surjective and
\begin{equation}\label{part7:twmod:stable}
 P_{ij}\oplus\mathscr A\cong\mathscr A^2.
\end{equation}
An explicit idempotent with image \(P_{ij}\) is \(I_2-sh\), where
\[
 h=(1+X,-1-Y),\qquad
 s=\frac1{1-q}\binom{1+qY}{X+q}.
\]
\end{lemma}

\begin{proof}
Using \(YX=qXY\) gives
\[
 (1+X)(1+qY)-(1+Y)(X+q)=1-q,
\]
so \(hs=1\).  Therefore \((I_2-sh)^2=I_2-sh\), and its image
is \(\ker h\).  The mutually inverse maps in
\eqref{part7:twmod:stable} are
\[
 (p,a)\longmapsto p+sa,\qquad
 v\longmapsto\bigl(v-sh(v),h(v)\bigr).
\]
Their coefficients belong to \(\mathscr A\) even where \(X\)
or \(Y\) vanishes.
\end{proof}

\begin{lemma}\label{part7:twmod:torus-nonfree}
Let \(\mathscr T\) be a quantum Laurent algebra whose commutation
parameters have finite order.  Suppose two coordinate generators
\(X,Y\) satisfy \(YX=qXY\), where \(q\ne1\) has order \(e\).  Then
\[
 \ker\bigl[(1+X,-1-Y):\mathscr T^2\longrightarrow\mathscr T\bigr]
\]
is not a free right \(\mathscr T\)-module.
\end{lemma}

\begin{proof}
Write \(a=1+X\), \(b=1+Y\), and set
\[
 \begin{aligned}
 a'&=\sum_{k=0}^{e-1}(-X)^k,&
 F&=aa'=a'a=1-(-X)^e,\\
 b'&=\sum_{k=0}^{e-1}(-Y)^k,&
 G&=bb'=b'b=1-(-Y)^e.
 \end{aligned}
\]
Since \(q^e=1\), \(F\) commutes with \(b\) and \(G\) commutes
with \(a\).  Hence the two columns
\[
 \binom{a'b}{F},\qquad \binom{G}{b'a}
\]
belong to the kernel.  Central localization of \(\mathscr T\)
is a division algebra: it is a finite-dimensional domain
over the fraction field of its center.  Thus a free kernel
would have rank one by Lemma~\ref{part7:twmod:split-row}.  Let
\((\lambda,\mu)^t\) generate it.  There would be
\(c_1,c_2\in\mathscr T\) with
\begin{equation}\label{part7:twmod:divisibilities}
 \lambda c_1=a'b,\qquad \mu c_1=F,\qquad
 \lambda c_2=G,\qquad \mu c_2=b'a.
\end{equation}
All these elements are nonzero.

Let \(e_i,e_j\) denote the coordinate directions of \(X,Y\).
By Lemma~\ref{part7:quant:newton}, \(\operatorname{Newt}(\lambda)\)
is a Minkowski summand of
\(\operatorname{Newt}(G)=[0,e]e_j\).
A Minkowski summand of a segment parallel to \(e_j\)
is a point or a parallel segment: projecting onto
\(\mathbb R^n/\mathbb R e_j\) makes the sum a point, and
therefore makes each summand a point.  The first equality
of \eqref{part7:twmod:divisibilities} bounds its \(e_j\)-width by
the \(e_j\)-width of
\[
 \operatorname{Newt}(a'b)=[0,e-1]e_i+[0,1]e_j.
\]
Consequently
\[
 \operatorname{Newt}(\lambda)
    =m_\lambda+[0,\ell_\lambda]e_j,\qquad
 \ell_\lambda\in\{0,1\},\quad m_\lambda\in\Z^n.
\]
Similarly,
\[
 \operatorname{Newt}(\mu)
    =m_\mu+[0,\ell_\mu]e_i,\qquad
 \ell_\mu\in\{0,1\},\quad m_\mu\in\Z^n.
\]
The endpoints are integral because they are support exponents.
Applying \eqref{part7:quant:newton-product} to \(a\lambda=b\mu\)
gives
\[
 m_\lambda+[0,1]e_i+[0,\ell_\lambda]e_j
   =m_\mu+[0,\ell_\mu]e_i+[0,1]e_j.
\]
Comparing the two coordinate widths gives
\(\ell_\lambda=\ell_\mu=1\); comparing coordinate minima
gives \(m_\lambda=m_\mu=m\).

Each of these unit lattice segments has only its two
endpoints as lattice points.  Common right multiplication
of the generator column by the inverse monomial of
exponent \(m\) therefore replaces it by
\[
 \lambda=A+BY,\qquad \mu=C+DX,
 \qquad A,B,C,D\in\C^*.
\]
This common multiplication preserves the kernel relation.
Comparing the coefficients of \(1,X,Y,XY\) in
\((1+X)(A+BY)=(1+Y)(C+DX)\) yields
\[
 A=C,\qquad A=D,\qquad B=C,\qquad B=qD.
\]
The first three equalities identify four nonzero coefficients;
the fourth gives \(q=1\), a contradiction.
\end{proof}

\begin{theorem}\label{part7:twmod:algebraic}
For every pair \(i\ne j\), the module \(P_{ij}\) is Zariski
locally free of rank one over \(\mathscr A\), is stably free,
and is not free.  The algebra \(\mathscr B_{ij}\) is Azumaya
of degree \(N=e^{n/2}\) and satisfies
\begin{equation}\label{part7:twmod:brauer-end}
 [\mathscr B_{ij}]=[\mathscr A]=\beta,\qquad
 (\mathscr B_{ij})_{\C(X_A)}\cong D,\qquad
 \mathscr B_{ij}\not\cong\mathscr A
       \text{ as }R_A\text{-algebras}.
\end{equation}
The underlying \(R_A\)-modules of
\(\mathscr A,P_{ij},\mathscr B_{ij}\) are free of rank \(N^2\).
Moreover,
\begin{equation}\label{part7:twmod:kclass}
 [P_{ij}]=[\mathscr A]\quad\text{in }K_0(\mathscr A),
\end{equation}
and
\begin{equation}\label{part7:twmod:units-aut}
 \mathscr A^*=\C^*,\qquad
 \operatorname{Aut}_{R_A\text{-alg}}(\mathscr A)=\{1\}.
\end{equation}
\end{theorem}

\begin{proof}
Stable freeness is \eqref{part7:twmod:stable}.  Central localization
at \(\prod_i x_i\) identifies \(P_{ij}\) with the kernel in
Lemma~\ref{part7:twmod:torus-nonfree} over the initial quantum torus.
Hence \(P_{ij}\) cannot be free globally.

At a prime \(\mathfrak p\) of \(R_A\), reduce
\eqref{part7:twmod:stable} modulo its maximal ideal.  The resulting
algebra \(\overline{\mathscr A}\) is central simple.  Over
this simple artinian algebra, multiplicities of its unique
simple right module are additive, so
\(\overline P_{ij}\cong\overline{\mathscr A}\).
Lift the element corresponding to \(1\) to
\((P_{ij})_{\mathfrak p}\).  Right multiplication gives a
map
\[
 \mathscr A_{\mathfrak p}\longrightarrow(P_{ij})_{\mathfrak p}
\]
which is an isomorphism modulo the maximal ideal.
Both underlying modules are free of the same rank \(N^2\)
over the local ring \((R_A)_{\mathfrak p}\).  Its determinant
is a unit, and the map is an isomorphism.
Finite presentation extends the isomorphism to a Zariski
neighborhood.  This proves local rank one.

On such a neighborhood,
\[
 \mathscr B_{ij}
   =\End_{\mathscr A}(P_{ij})
   \cong\End_{\mathscr A}(\mathscr A)
   \cong\mathscr A
\]
by left multiplication.  Hence \(\mathscr B_{ij}\) is
Azumaya of degree \(N\).  The module \(P_{ij}\) is the
associated \((\mathscr B_{ij},\mathscr A)\)-Morita
equivalence, giving equality of Brauer classes.
At the generic point it is one-dimensional over \(D\), so
its endomorphism algebra is \(D\).

Suppose an \(R_A\)-algebra isomorphism
\(\phi:\mathscr A\longrightarrow\mathscr B_{ij}\) existed.
Give \(P_{ij}\) the left \(\mathscr A\)-action supplied by
\(\phi\) and its existing right action.  They commute and
have the same central action.  The Azumaya identity
\[
 \mathscr A\otimes_{R_A}\mathscr A^{\mathrm{op}}
       \cong\End_{R_A}(\mathscr A)
\]
and ordinary matrix Morita equivalence then give
\[
 P_{ij}\cong\mathscr A\otimes_{R_A}L
\]
as bimodules, where \(L\) is a line bundle.
Explicitly, \(L\) is the module of bimodule homomorphisms
from \(\mathscr A\) to \(P_{ij}\); after an étale matrix
trivialization, the evaluation map is the ordinary
matrix-module Morita isomorphism.  Since the underlying
ranks of \(P_{ij}\) and \(\mathscr A\) are both \(N^2\),
the rank of \(L\) is one.  Proposition~\ref{part7:geom:geometry}
gives \(\Pic(R_A)=0\), so \(L\) is free.  This would make
\(P_{ij}\) a free right \(\mathscr A\)-module, a contradiction.
The degree \(N\) is the minimum for both representatives
by Theorem~\ref{part7:thm:algebraic}.

The underlying ordinary vector bundles of
\(\mathscr A,P_{ij},\mathscr B_{ij}\) are free by
Theorem~\ref{part7:k:allbundlesfree}, each of rank \(N^2\).
Equation~\eqref{part7:twmod:kclass} follows directly from
\eqref{part7:twmod:stable}.

For \(u\in\mathscr A^*\), localization places \(u\) in
the unit group of the initial quantum torus.  By
Lemma~\ref{part7:quant:newton}, \(u=cQ(m)\) for
\(c\in\C^*\), \(m\in\Z^n\).  Its \(e\)-th power is
\(c^e x^m\in R_A^*\).  Since \(R_A^*=\C^*\), the
coordinate valuations force \(m=0\).  Thus
\(\mathscr A^*=\C^*\).

Finally, for an \(R_A\)-algebra automorphism \(\phi\), consider
the intertwiners
\[
 I_\phi=\{u\in\mathscr A:\phi(a)u=ua
                    \text{ for every }a\in\mathscr A\}.
\]
Étale locally, matrix Morita equivalence makes \(I_\phi\)
a line generated by an invertible implementing matrix.
Thus \(I_\phi\) is a line bundle.  Its global generator,
which exists because \(\Pic(R_A)=0\), is locally a scalar
unit times an implementing unit, and is therefore a unit
of \(\mathscr A\).  The preceding unit computation makes
it scalar, so \(\phi\) is the identity.
\end{proof}

\section{Holomorphic triviality of the twisted modules}
\label{part7:twmod:analytic-section}

Analytification of an algebra or module denotes analytification
of its associated locally free sheaf.

\begin{proposition}\label{part7:twmod:analytic}
The modules and algebras in \eqref{part7:twmod:kernel} satisfy
\begin{equation}\label{part7:twmod:analytic-isomorphisms}
 P_{ij}^{\mathrm{an}}\cong\mathscr A^{\mathrm{an}}
     \text{ as right }\mathscr A^{\mathrm{an}}\text{-modules},
 \qquad
 \mathscr B_{ij}^{\mathrm{an}}\cong\mathscr A^{\mathrm{an}}.
\end{equation}
After any surjective finite étale cover of \(X_A\), the
algebraic pullback of \(P_{ij}\) remains nonfree, and the
two pulled-back algebras in \eqref{part7:twmod:brauer-end}
remain nonisomorphic as algebras over the cover.
\end{proposition}

\begin{proof}
Put \(Y=X_A^{\mathrm{an}}\) and use a subscript
\(\mathrm{top}\) for the underlying continuous bundles.
The stable splitting gives two sections of the bundle
\[
 \operatorname{Emb}_{\mathscr A_{\mathrm{top}}}
       (\mathscr A_{\mathrm{top}},\mathscr A_{\mathrm{top}}^2)
       \longrightarrow Y:
\]
the embedding \(s\) from Lemma~\ref{part7:twmod:split-row} and
a standard coordinate embedding.  At a point, choose a
matrix presentation \(\mathscr A_y\cong\Mat_N(\C)\).
Morita equivalence by a primitive matrix idempotent
sends its regular right module to \(\C^N\), so the
embedding fibre is
\[
 \operatorname{Inj}(\C^N,\C^{2N})
       \simeq V_N(\C^{2N})=U(2N)/U(N).
\]
The complex Stiefel space \(V_k(\C^m)\) is
\(2(m-k)\)-connected.  To verify this bound, forget its
last frame vector: the fibre is
\(S^{2(m-k)+1}\), and the base is
\(V_{k-1}(\C^m)\).  Starting with
\(V_1(\C^m)=S^{2m-1}\), the long exact homotopy
sequences give the stated connectivity by induction.
Here the fibre is \(2N\)-connected.

Proposition~\ref{part7:geom:model} gives a finite CW model of
\(Y\) of dimension at most \(n\).  On this model, joining
the two sections is a relative extension problem over
the product with \([0,1]\).  Its relative cells have
dimension at most \(n+1\), so every obstruction lies in
a homotopy group of the fibre of degree at most \(n\).
All vanish because \(2N\geq n\).
This argument applies to the embedding bundle with its
actual transition functions: the obstruction coefficient
groups vanish for every twisting of these groups.
Thus the two embeddings are homotopic through module
embeddings.

Their quotient modules are isomorphic.  One explicit
verification is to choose local continuous module-linear
retractions and patch them by a scalar partition of
unity.  This yields a family of module-linear idempotents.
For sufficiently close idempotents \(p,q\),
\[
 v=qp+(1-q)(1-p)
\]
is invertible and satisfies \(qv=vp\).
Indeed it equals \(1\) when \(q=p\), so invertibility
holds near the diagonal; the intertwining identity
follows by multiplication.  A finite subdivision of the
interval on the compact CW model identifies the images
at its ends.  Pullback along the homotopy equivalence
gives the same identification on \(Y\); the preceding
idempotent argument also proves the needed homotopy
invariance of the module bundles.
The quotient by the image of \(s\) is \(P_{ij,\mathrm{top}}\),
and the standard quotient is \(\mathscr A_{\mathrm{top}}\).
Hence these continuous right modules are isomorphic.

Consider the holomorphic bundle
\[
 h:Z=
 \operatorname{Isom}_{\mathscr A^{\mathrm{an}}}
       (P_{ij}^{\mathrm{an}},\mathscr A^{\mathrm{an}})
       \longrightarrow Y.
\]
Its fibre is \(\operatorname{GL}_N(\C)\), and the continuous
isomorphism supplies a continuous section.  On the
holomorphic vector bundle \(h^*\mathscr A^{\mathrm{an}}\)
over \(Z\), define
\[
 S(f,a)=L_{\exp(a)}\circ f.
\]
Here \(L_b\) denotes left multiplication by \(b\).
The exponential series converges in every finite-dimensional
algebra fibre, is holomorphic, and is preserved by algebra
isomorphisms.  This is therefore a global holomorphic
spray along the fibres of \(h\).  It fixes the zero section,
and its vertical derivative at \((f,0)\) is
\[
 a\longmapsto L_a\circ f.
\]
Since \(f\) is invertible, this is an isomorphism onto
the vertical tangent space.  The spray is dominating.
The base \(Y\) is Stein because \(X_A\) is smooth affine.
The Oka principle for sections of subelliptic submersions
\cite[Theorem 1.1]{part7:QForstneric} deforms the continuous
section to a holomorphic section.  This proves the
first isomorphism in \eqref{part7:twmod:analytic-isomorphisms}.
Analytification commutes with the endomorphism bundle
of a finite locally free module, and taking endomorphisms
proves the second.

Finally, \(Y\) is connected and simply connected by
Proposition~\ref{part7:geom:model}.  The comparison between
complex finite étale covers and finite topological covers
makes every connected finite étale cover of \(X_A\)
isomorphic to \(X_A\).  A surjective finite étale cover is
therefore a finite disjoint union of copies of \(X_A\).
An algebraic trivialization of the pulled-back module,
or an isomorphism of the pulled-back algebras, would
restrict on any component to one on \(X_A\), contradicting
Theorem~\ref{part7:twmod:algebraic}.
\end{proof}

\section{Arithmetic models}\label{part7:sec:arithmetic}

For a commutative ring $C$, write
\[
 X_{A,C}=\Spec C[x_1,\ldots,x_n,z]/
 \left(z\prod_i x_i-1+\sum_iM_i\right),
 \qquad M_i=\prod_{j\ne i}x_j^{a_{ij}}.
\]
Write $T_C=D(P)$ and $E_{i,C}=V(x_i)$ for its torus and boundary components.
Throughout this section, $n\geq3$ and $A$ satisfies
\eqref{part7:geom:hyp}. For a field $k$ and a class $\gamma\in\Br(X_{A,k})$,
let $a_k(\gamma)$ be the least degree of an Azumaya algebra representing
$\gamma$ on $X_{A,k}$.

\subsection{A cyclotomic model}

Fix $e\geq2$ and $t\in\Z$ with $\gcd(t,e)=1$, and suppose
$A\equiv B_n\pmod e$. Choose $\bar t\in\Z$ with
$t\bar t\equiv1\pmod e$, and set
\begin{equation}\label{part7:arith:coefficients}
 \begin{gathered}
 S_e=\Z[1/e,\zeta_{2e}],\qquad
 \zeta_e=\zeta_{2e}^{\,2},\qquad
 \zeta=\zeta_e^{\bar t},\qquad q=\zeta^{-1},\\
 \eta=\begin{cases}
 1,&e\text{ odd},\\
 \zeta_{2e},&e\text{ even}.
 \end{cases}
 \end{gathered}
\end{equation}
Here $\zeta_{2e}$ is a primitive $2e$th root of unity in characteristic
zero, so $S_e$ is a domain. In particular,
$\eta^e=(-1)^{e-1}$.

\begin{theorem}\label{part7:arith:tame}
Put $r=\lfloor n/2\rfloor$. There is an Azumaya algebra
$\mathcal A_{e,t}$ of degree $e^r$ on the smooth $S_e$-scheme
$X_{A,S_e}$, given by the presentations
\eqref{part7:eq:qt}, \eqref{part7:eq:weylbase}, \eqref{part7:eq:residual} and the identity
gluing \eqref{part7:eq:identity}, with the constants in
\eqref{part7:arith:coefficients}.

Let $k$ be an algebraically closed field with a homomorphism $S_e\to k$,
and put $\beta_k=[\mathcal A_{e,t}|_{X_{A,k}}]$. Its restriction to the
torus is $t\sum_{i<j}(x_i,x_j)_e$, and
\begin{equation}\label{part7:arith:tame-degrees}
 \begin{aligned}
 \per(\beta_k)&=e,\\
 \ind_{k(X_{A,k})}(\beta_k)&=a_k(\beta_k)=e^r,\\
 \mathcal A_{e,t}|_{E_{i,k}}
   &\cong\Mat_e(\mathcal C_i|_{E_{i,k}}),\\
 \ind_{k(E_{i,k})}(\beta_k|_{E_{i,k}})&=e^{r-1}
 \qquad(1\leq i\leq n).
 \end{aligned}
\end{equation}
The symbols use the image of $\zeta_e$ in $k$.
\end{theorem}

\begin{proof}
The cyclotomic factorization gives
\begin{equation}\label{part7:arith:root-units}
 \prod_{j=1}^{e-1}(1-q^j)=e.
\end{equation}
Since $e\in S_e^*$, each factor is a unit. Hence all differences
$q^j-q^k$, for $0\leq j<k<e$, are units. The image of $q$ consequently
has exact order $e$ in every residue field of $S_e$. Every field receiving
a homomorphism from $S_e$ has characteristic prime to $e$.

The open sets $U_{i,S_e}=D(Q_i)$ cover $X_{A,S_e}$ and have pairwise
intersection $T_{S_e}=D(P)$. Indeed, a prime containing two distinct
$x_i,x_j$ would contain $P$ and every $M_h$, contradicting the defining
equation. The chart presentation is
\begin{equation}\label{part7:arith:chart}
 R_{i,S_e}=S_e[x_j^{\pm1}\ (j\ne i),x_i,y_i]
       /(x_iy_i-(1-M_i)).
\end{equation}
Primitivity of $a_i$ extends $M_i$ to Laurent coordinates
$M_i,z_1,\ldots,z_{n-2}$. Eliminating $M_i$ yields
\begin{equation}\label{part7:arith:smooth-chart}
 R_{i,S_e}\cong
 S_e[z_1^{\pm1},\ldots,z_{n-2}^{\pm1},x_i,y_i,
                      (1-x_iy_i)^{-1}].
\end{equation}
These charts are smooth over $S_e$. They are domains and have the common
dense torus $T_{S_e}$, so $X_{A,S_e}$ is integral. The same chart
calculation proves smoothness and integrality over any field, with
function field $k(x_1,\ldots,x_n)$.

The lattice identities \eqref{part7:eq:factorB}--\eqref{part7:eq:planesplit} are
integral. Use the basis $h_1,\ldots,h_{2r}$ of the primitive symplectic
support lattice $W$. The algebra on $T_{S_e}$ generated by
$\mathsf U_j,\mathsf V_j$ with relations \eqref{part7:eq:qt} is a twisted
Laurent algebra over $S_e$, with the additional independent central
coordinate $x_n$ when $n$ is odd. Its ordered Laurent monomials form an
$S_e$-basis. The leading term of a product, for the lexicographic order
on exponent vectors, is the product of the leading terms, multiplied
by a power of $\zeta$. Thus this algebra is a domain.

Commuting with each generator shows, coefficient by coefficient, that a
central Laurent monomial has all $\mathsf U_j,\mathsf V_j$ exponents
divisible by $e$. The root differences in \eqref{part7:arith:root-units} are
units, so the same assertion holds after any base change from $S_e$.
The centre is $S_e[x_1^{\pm1},\ldots,x_n^{\pm1}]$, and the ordered
monomials with exponents from $0$ to $e-1$ form a free basis of rank
$e^{2r}$ over the centre. For every geometric fibre, the diagonal and
cyclic shift matrices in Section~\ref{part7:sec:support} generate all matrix
units. The fibre is therefore $\Mat_{e^r}$ over its algebraically closed
residue field. The map from the algebra tensored with its opposite to
its endomorphism algebra is a map between free modules of the same
rank and is an isomorphism on every geometric fibre. Its determinant
is a unit, proving the Azumaya property over $S_e$.
Localizing at the nonzero central elements gives a finite-dimensional
central domain over $\operatorname{Frac}(S_e)(x_1,\ldots,x_n)$.
Left and right multiplication by a nonzero element are injective
linear maps, hence surjective; this domain is a division algebra.

For $w=\sum_j(s_jh_{2j-1}+t_jh_{2j})$, define $Q(w)$ by
\eqref{part7:eq:Q}, using \eqref{part7:arith:coefficients}. The calculation
\[
 \begin{aligned}
 \left(\prod_j\mathsf U_j^{s_j}\mathsf V_j^{t_j}\right)^e
   &=\prod_j\zeta^{-\binom e2 s_jt_j}
                  x^{s_jh_{2j-1}+t_jh_{2j}}\\
   &=(-1)^{(e-1)\sum_j s_jt_j}x^w
 \end{aligned}
\]
and $\eta^e=(-1)^{e-1}$ prove
\begin{equation}\label{part7:arith:normalized}
 Q(w)^e=x^w,
 \qquad
 Q(w)Q(w')=\zeta^{\omega(w,w')}Q(w')Q(w).
\end{equation}
All scalars in the multiplication of normalized monomials are powers
of $\eta$ and $\zeta$, hence belong to $S_e^*$.

We next verify the quantum Weyl calculation over $S_e$. Put
\[
 W_q=S_e\langle X,Y\rangle/(YX-qXY-(1-q)),
 \qquad s_0=X^e,\quad t_0=Y^e,\quad N=1-XY.
\]
The Ore presentation over $S_e[X]$ gives the basis
$X^aY^b$, $a,b\geq0$. Induction gives
\[
 YX^j=q^jX^jY+(1-q^j)X^{j-1},
 \qquad
 Y^jX=q^jXY^j+(1-q^j)Y^{j-1}.
\]
Thus $s_0,t_0$ generate a central polynomial ring and $W_q$ is free of
rank $e^2$ over it. Direct multiplication gives $NX=qXN$. Localization
at $s_0$ is injective by the ordered basis. In this localization,
$Y=X^{-1}(1-N)$ and
\[
 s_0t_0=\prod_{j=0}^{e-1}(1-q^jN)=1-N^e.
\]
This identity therefore holds in $W_q$. Set $\Delta=1-s_0t_0$.

In a geometric fibre with $\Delta\ne0$, if $s_0\ne0$ then the
invertible pair $X,N$ is a quantum torus pair and generates the fibre;
if $t_0\ne0$, use $Y,N$. These fibres are matrix algebras. For
$s_0=t_0=0$, act on $\epsilon_0,\ldots,\epsilon_{e-1}$ by
\[
 \begin{aligned}
 X\epsilon_j&=\epsilon_{j+1}\quad(j<e-1),&
 X\epsilon_{e-1}&=0,\\
 Y\epsilon_j&=(1-q^j)\epsilon_{j-1}\quad(j\geq1),&
 Y\epsilon_0&=0.
 \end{aligned}
\]
The relation holds on each basis vector, and
$N\epsilon_j=q^j\epsilon_j$. The spectral projectors of $N$ exist
because the eigenvalue differences are units. They and the adjacent
ladder operators give all matrix units. This representation is
surjective between vector spaces of dimension $e^2$, hence an
isomorphism. The finite free fibre criterion now proves that
$W_q[\Delta^{-1}]$ is Azumaya over
$S_e[s_0,t_0,\Delta^{-1}]$.

Use the integral adapted basis $b_i,v_i,u_j,w_j$ of
\eqref{part7:eq:planesplit}. The vector $c_i=(a_i-v_i)/e$ is integral and
has $i$th coordinate zero. Put
\[
 \mathsf N_i=x^{c_i}Q(v_i),\qquad
 X_i=Q(b_i),\qquad \rho_i=x^{b_i-e_i}.
\]
Both $x^{c_i}$ and $\rho_i$ are units in \eqref{part7:arith:chart}, and
\[
 \mathsf N_i^e=M_i,\qquad X_i^e=x_i\rho_i,
 \qquad \mathsf N_iX_i=qX_i\mathsf N_i.
\]
Inside the generic division algebra over
$\operatorname{Frac}(S_e)(x_1,\ldots,x_n)$, set
$Y_i=X_i^{-1}(1-\mathsf N_i)$. Then
\[
 \begin{aligned}
 Y_iX_i&=qX_iY_i+1-q,\\
 Y_i^e&=X_i^{-e}(1-\mathsf N_i^e)=y_i/\rho_i.
 \end{aligned}
\]
Consequently the Weyl factor is the central base change
\[
 s_0\longmapsto x_i\rho_i,\qquad
 t_0\longmapsto y_i/\rho_i,\qquad
 \Delta\longmapsto M_i.
\]
It is free and Azumaya of degree $e$ on $U_{i,S_e}$. The residual
factors with central powers $x^{u_j},x^{w_j}$ are free and Azumaya of
degree $e^{r-1}$ by the quantum torus calculation. Orthogonality makes
their images commute with $X_i$ and $\mathsf N_i$, hence with $Y_i$.
Their tensor product is free and Azumaya of degree $e^r$.

At the generic point, its map to the fixed division algebra is a
unital map of central simple algebras of equal dimension, so it is an
isomorphism. Freeness over the domain $R_{i,S_e}$ makes the original
map injective. On $T_{S_e}$ the elements
\[
 Q(b_i)^{\pm1},\quad Q(v_i)^{\pm1},\quad
 Q(u_j)^{\pm1},\quad Q(w_j)^{\pm1}
\]
generate the same quantum Laurent algebra: their exponents form an
integral basis of $W$, and all multiplication scalars are in $S_e^*$.
Conversely, every chart generator belongs to that Laurent algebra,
including $Y_i=X_i^{-1}(1-\mathsf N_i)$. Thus the chart algebras agree
on every pairwise overlap. Their identity maps satisfy the cocycle
identity and give $\mathcal A_{e,t}$.

Now base change to $k$. The image of $\zeta$ still has order $e$.
The ordered Laurent basis over $k$, with the same leading-term
argument, is a domain with centre
$k[x_1^{\pm1},\ldots,x_n^{\pm1}]$. Central localization is a
finite-dimensional domain, hence a central division algebra of
degree $e^r$. Thus the generic index is $e^r$. Every Azumaya
representative of its class has generic algebra $\Mat_m(D)$ for that
division algebra $D$, so its degree is a positive multiple of $e^r$.
The algebra just constructed attains this degree.

Replacing $\mathsf U_j$ by $\mathsf U_j^t$ identifies the torus class
with $t\sum_j(x^{h_{2j-1}},x^{h_{2j}})_e$. Bilinearity of symbols and
\eqref{part7:eq:factorB} give $t\sum_{i<j}(x_i,x_j)_e$. The split-torus
calculation~\cite[Theorem~2.8]{part7:GilleSemenov} identifies the classes
$(x_i,x_j)_e$, $i<j$, with the standard basis of
$\Br(T_k)[e]\cong(\Z/e)^{\binom n2}$. Thus this restriction has
order $e$. Its $e$th multiple is zero on the generic point, and
injectivity of $\Br(X_{A,k})\to\Br(k(X_{A,k}))$
\cite[Theorem~7.2]{part7:AG} proves $\per(\beta_k)=e$.

For the boundary calculation, work first over any $S_e$-algebra $R'$
and let $\tau\in R'$. The matrices
\[
 \begin{aligned}
 X\epsilon_j&=\epsilon_{j+1}\quad(j<e-1),&
 X\epsilon_{e-1}&=0,\\
 Y\epsilon_j&=(1-q^j)\epsilon_{j-1}\quad(j\geq1),&
 Y\epsilon_0&=(\tau/e)\epsilon_{e-1}
 \end{aligned}
\]
satisfy $X^e=0$, $Y^e=\tau$, and $YX=qXY+1-q$.
Indeed, each basis vector encounters all the coefficients of $Y$ in
one full cycle, whose product is $\tau$ by
\eqref{part7:arith:root-units}. Also
$(1-XY)\epsilon_j=q^j\epsilon_j$. Its spectral projectors have
coefficients in $S_e$, and the adjacent ladder coefficients are units.
They generate every matrix unit over $R'$. The resulting surjection
from the specialized Weyl algebra to $\Mat_e(R')$ is an isomorphism:
both are free of rank $e^2$, and a surjective square matrix over a
commutative ring has invertible determinant. Apply this with
$R'=\OO(E_{i,k})$ and $\tau=y_i/\rho_i$. This proves the matrix
factorization in \eqref{part7:arith:tame-degrees}.

It remains to compute the residual index over $k(E_{i,k})$. The
integral lattice calculation in Proposition~\ref{part7:prop:boundary} gives
\[
 W_i=\Z v_i\oplus H_i^0,
 \qquad
 H_i^0=\begin{cases}
 W_i^0,&n\text{ even},\\
 W_i^0\oplus\Z c,&n\text{ odd},
 \end{cases}
\]
where $c\in W_i$ has $\kappa(c)=1$ in the odd case. Since
$a_i=v_i+ec_i$, its coefficient along $v_i$ is
$h=1+e\gamma$ for an integer $\gamma$. In particular,
$h\ne0$ and $\gcd(h,e)=1$. The map
$H_i^0\to L_i=W_i/\Z a_i$ is injective, with cokernel
$\Z/h\Z$. Both lattices are free because $a_i$ is primitive.
Monomials representing the cosets give a free basis of $k[L_i]$ over
$k[H_i^0]$. Consequently
\[
 F=\operatorname{Frac}k[H_i^0](y_i),\qquad
 F'=\operatorname{Frac}k[L_i](y_i)=k(E_{i,k}),
 \qquad [F':F]=|h|.
\]
The ordered quantum Laurent basis over $F$ makes the residual algebra
a central division algebra $D_0$ of degree $s=e^{r-1}$; in odd
dimension the coordinate $c$ and, in both parities, $y_i$ are independent
central variables. Write
\[
 D_0\otimes_FF'\cong\Mat_m(D'),
 \qquad \deg D'=s',\qquad ms'=s.
\]
A simple module over this matrix algebra has $F'$-dimension $ss'$.
As a module over the division algebra $D_0$, its $F$-dimension is a
multiple of $s^2$. Hence
\[
 s^2\mid |h|ss',\qquad s\mid |h|s',\qquad s'\mid s.
\]
Since $\gcd(|h|,s)=1$, these divisibilities give $s'=s$. The argument
applies to every finite field extension $F'/F$, including the
inseparable case when $\operatorname{char}k$ divides $h$. This proves
the last line of \eqref{part7:arith:tame-degrees}.
\end{proof}

\subsection{Weyl classes in positive characteristic}

Weyl algebras in characteristic $p$ are Azumaya over their centres
\cite{part7:Revoy}. Knus, Ojanguren and Saltman computed characteristic-$p$
Brauer groups of polynomial rings~\cite{part7:KOS}. Gille and Semenov
extended the nontriviality results to regular geometrically integral
affine schemes~\cite[Section~4]{part7:GilleSemenov}; their proof of
Proposition~4.2 recalls polynomial quotient subgroups from
\cite[Proposition~5.3]{part7:KOS}. Negron gives additive families of Weyl
classes over affine space for $p\ne2$
\cite[Proposition~6.4]{part7:Negron}. The following calculation supplies
explicit classes and their minimum degrees on $X_{A,k}$.

Let $k$ be any field of characteristic $p>0$. Put
\[
 R=k[X_{A,k}],\qquad
 V_p(k)=\bigoplus_{\substack{m\geq1\\p\nmid m}}kT^m\subset k[T].
\]
Here $T$ is an indeterminate, and the direct sum denotes polynomials with finite support. For
$f\in V_p(k)$ define
\begin{equation}\label{part7:arith:wild-algebra}
 W_f=R\langle U,V\rangle/
       (VU-UV-1, U^p-x_1, V^p-f(x_2)).
\end{equation}

\begin{theorem}\label{part7:arith:wild}
Each $W_f$ is a free Azumaya algebra of degree $p$. The assignment
\begin{equation}\label{part7:arith:wild-injection}
 V_p(k)\longrightarrow\Br(X_{A,k})[p],\qquad f\longmapsto[W_f]
\end{equation}
is an injective homomorphism of additive groups. For every nonzero
$f\in V_p(k)$,
\begin{equation}\label{part7:arith:wild-degrees}
 \per([W_f])=\ind_{k(X_{A,k})}([W_f])=a_k([W_f])=p.
\end{equation}
In particular, $\Br(X_{A,k})[p]$ contains an infinite-dimensional
$\mathbb F_p$-vector space.
\end{theorem}

\begin{proof}
Consider the Weyl algebra
$W=k\langle U,V\rangle/(VU-UV-1)$. It is the Ore extension
$k[U][V;\operatorname{id},d/dU]$, so $U^aV^b$, $a,b\geq0$, form a
$k$-basis. The identities
\[
 [V,U^a]=aU^{a-1},\qquad [U,V^b]=-bV^{b-1}
\]
show that $U^p,V^p$ are central. Their monomials are linearly
independent by the ordered basis, so they generate a polynomial ring
$k[U^p,V^p]$. Grouping exponents modulo $p$ shows that $W$ is free of
rank $p^2$ over this ring, with basis $U^aV^b$, $0\leq a,b<p$.

For a geometric fibre with central values $a,b$, let $\Omega$ be its
algebraically closed residue field and choose
$\alpha^p=a$, $\beta^p=b$ in $\Omega$. On
$\Omega[w]/(w^p)$ let $M_w$ be multiplication by $w$ and let $D_w$
be differentiation. Then
\[
 U=\alpha+M_w,\qquad V=\beta+D_w
\]
satisfy the required relations: $[D_w,M_w]=1$,
$M_w^p=D_w^p=0$, and the scalar summands commute with both operators.
The operators $M_w,D_w$ belong to the image. On the ordered basis
$1,w,\ldots,w^{p-1}$, the operator $H_0=M_wD_w$ has eigenvalue $j$
on $w^j$. Define
\[
 e_0=\prod_{j=1}^{p-1}\frac{H_0-j}{-j}.
\]
All denominators are nonzero elements of $\mathbb F_p$. The operator
$e_0$ projects onto the constant basis vector, and
\[
 \frac{1}{j!}M_w^i e_0D_w^j=E_{ij}
 \qquad(0\leq i,j<p),
\]
where $E_{ij}$ sends $w^j$ to $w^i$ and kills the other basis
vectors. Thus the fibre is $\Mat_p(\Omega)$. The finite free fibre
criterion proves that $W$ is Azumaya over $k[U^p,V^p]$.
The substitution $U^p\mapsto x_1$, $V^p\mapsto f(x_2)$ gives
\eqref{part7:arith:wild-algebra}, proving its freeness and Azumaya property.

For a field $F$ of characteristic $p$, $a\in F$ and $b\in F^*$,
write $[a,b)_p$ for the Brauer class of the algebra with relations
\begin{equation}\label{part7:arith:AS-convention}
 H^p-H=a,\qquad Z^p=b,\qquad ZHZ^{-1}=H+1.
\end{equation}
This algebra has basis $H^iZ^j$, $0\leq i,j<p$, and is central simple
of degree $p$. To see this, the algebra
$L_a=F[H]/(H^p-H-a)$ is finite \'etale of rank $p$, and translation
$H\mapsto H+1$ has order $p$. The crossed-product multiplication
gives the displayed basis. Over an algebraic closure, multiplication
by $H$ is diagonal with $p$ distinct eigenvalues; $Z$ cyclically
permutes the eigenspaces, with one coefficient chosen to give
$Z^p=b$. These matrices generate all matrix units. Dimension
comparison proves central simplicity over $F$.

We record additivity in the first argument. In the tensor product of
the algebras for $[a,b)_p$ and $[c,b)_p$, use generators
$H_1,Z_1,H_2,Z_2$. The pairs
\[
 (H_1+H_2,Z_1),\qquad (H_2,Z_1^{-1}Z_2)
\]
satisfy the presentations for $[a+c,b)_p$ and $[c,1)_p$.
They commute: conjugation by $Z_1^{-1}Z_2$ decreases $H_1$ by one
and increases $H_2$ by one, fixing their sum, and the other
commutations follow from the tensor factors. They generate all four
original generators. Thus multiplication defines a surjection from
the tensor product of these two new symbol algebras to the original
one. Both have dimension $p^4$, so it is an isomorphism. The algebra
for $[c,1)_p$ is split: it acts on $L_c$ by multiplication by $H$
and translation $H\mapsto H+1$. After an algebraic closure this is
the diagonal-and-cycle matrix representation just described, so
the action is an isomorphism to $\End_F(L_c)$. Consequently
\begin{equation}\label{part7:arith:AS-additive}
 [a,b)_p+[c,b)_p=[a+c,b)_p.
\end{equation}
The class $[0,b)_p$ is zero. Indeed, on a basis
$\epsilon_0,\ldots,\epsilon_{p-1}$ over $F$, put
\[
 H\epsilon_j=j\epsilon_j,\qquad
 Z\epsilon_j=\epsilon_{j-1}\ (j\geq1),\qquad
 Z\epsilon_0=b\epsilon_{p-1}.
\]
These operators satisfy \eqref{part7:arith:AS-convention} with $a=0$ and
generate all matrix units. Thus each symbol in
\eqref{part7:arith:AS-convention} is annihilated by $p$.

Set $\theta=UV$ in the generic algebra of $W_f$. Induction on $m$
using $VU-UV=1$ gives
\[
 U^mV^m=\prod_{j=0}^{m-1}(\theta-j).
\]
Indeed, $U\theta=(\theta-1)U$, which proves the induction step.
Taking $m=p$ yields
\[
 \theta^p-\theta=U^pV^p=x_1 f(x_2).
\]
Since $x_1\ne0$ in the function field, $U$ is invertible. For
$H=-\theta$ and $Z=U$ we obtain
\[
 H^p-H=-x_1 f(x_2),\qquad Z^p=x_1,\qquad ZHZ^{-1}=H+1.
\]
The elements $H,Z$ recover $U=Z$ and $V=-Z^{-1}H$, so
\begin{equation}\label{part7:arith:AS-identification}
 [W_f]_{k(X_{A,k})}=[-x_1 f(x_2),x_1)_p.
\end{equation}
Formula~\eqref{part7:arith:AS-additive} proves generic additivity in $f$.
The ring $R$ is regular and integral by
\eqref{part7:arith:smooth-chart}; the injection
$\Br(R)\to\Br(k(X_{A,k}))$~\cite[Theorem~7.2]{part7:AG} proves
additivity on $X_{A,k}$.

For $f=0$ there is a global splitting on the free $R$-module
$R[u]/(u^p-x_1)$: let $U$ multiply by $u$ and let $V=d/du$.
Differentiation is well defined because $d(u^p-x_1)/du=0$.
The commutator and central power relations hold. The operator $UV$
has eigenvalue $j$ on $u^j$. With
$e_0=\prod_{j=1}^{p-1}(UV-j)/(-j)$, one obtains
\[
 \frac{1}{j!}U^i e_0V^j=E_{ij}\qquad(0\leq i,j<p).
\]
Thus $W_0\cong\Mat_p(R)$. Additivity and the characteristic of $k$
now show that every $[W_f]$ is annihilated by $p$.

Take $f\ne0$, and let $m$ be its largest exponent. By definition
$m>0$ and $p\nmid m$. Complete $k(x_1,x_2)$ at $x_2=\infty$:
\[
 K_\infty=k(x_1)((\tau)),\qquad \tau=x_2^{-1},\qquad v(\tau)=1.
\]
The parameter $a=-x_1 f(x_2)$ has valuation $-m$. The equation
$h^p-h=a$ has no solution in $K_\infty$. If $v(h)\geq0$, its
left-hand side has nonnegative valuation; if $v(h)<0$, that
valuation is $pv(h)$, divisible by $p$. The polynomial
$H^p-H-a$ is therefore irreducible: the field generated by any
root contains all roots, obtained by adding $\mathbb F_p$, so its
Galois group is a subgroup of the group of order $p$. Its degree
is consequently either one or $p$.

Let $L=K_\infty(h)$ be this cyclic degree-$p$ extension, and
normalize its unique extension valuation $w$ by $w(L^*)=\Z$.
Write $d_0$ for its ramification index, so
$w|_{K_\infty}=d_0v$. Since $w(a)=-md_0<0$, one has
$w(h)<0$, and
\[
 pw(h)=w(h^p-h)=-md_0.
\]
Thus $p\mid d_0$. The fundamental inequality gives
$d_0\leq[L:K_\infty]=p$, so $d_0=p$. The residue field is
$k(x_1)$ and the residue degree is one.

The algebra \eqref{part7:arith:AS-convention} with parameter $a$ is split
exactly when $b$ is a norm from $L$. If the algebra is split, its
simple module has dimension $p$ over
$K_\infty$ and dimension one over the embedded field $L$.
Identifying this module with $L$, the operator $Z$ is
$c\sigma$ for some $c\in L^*$, where $\sigma(h)=h+1$.
Then $Z^p$ is multiplication by $N_{L/K_\infty}(c)$, so
$b=N_{L/K_\infty}(c)$.
Conversely, for $c\in L^*$ with this norm, multiplication by $h$ and
the operator $c\sigma$ on $L$ satisfy
\eqref{part7:arith:AS-convention}. The resulting unital map from the
central simple algebra to $\End_{K_\infty}(L)$ is injective and has
equal-dimensional source and target, so it is an isomorphism.

Suppose $x_1=N_{L/K_\infty}(c)$. Every automorphism of $L$ preserves
$w$, because the complete discretely valued field $K_\infty$ has a
unique extension of its valuation to $L$. Hence
\[
 p\,v(N_{L/K_\infty}(c))
   =w(N_{L/K_\infty}(c))=p\,w(c).
\]
The left side is zero, so $c$ is a unit. All automorphisms act
trivially on the residue field, which is $k(x_1)$. Reducing the norm
therefore gives
\[
 x_1=\overline c^{\,p}\quad\text{in }k(x_1).
\]
This is impossible: the valuation at $x_1=0$ of a $p$th power is
divisible by $p$, whereas that of $x_1$ is one. Thus
$[-x_1 f(x_2),x_1)_p$ is nonsplit over $K_\infty$, and hence over
$k(x_1,x_2)$. A nonsplit central simple algebra of prime degree $p$
is a division algebra.

For any central division algebra $D$ over a field $F$, the central
polynomial ring $D[T]$ is a domain, as the product of two leading
coefficients is nonzero. Its central localization
$D\otimes_FF(T)$ is again a domain. Being finite dimensional over
$F(T)$, it is a division algebra. Repeating this argument preserves
division after adjoining $x_3,\ldots,x_n$. Therefore the generic
algebra of $W_f$ is division of degree $p$ over
$k(X_{A,k})=k(x_1,\ldots,x_n)$.

The kernel of \eqref{part7:arith:wild-injection} is consequently zero.
Every nonzero image class has order $p$, and every Azumaya
representative has degree divisible by its generic index $p$.
The algebra $W_f$ attains this degree, proving
\eqref{part7:arith:wild-degrees}. Finally, the monomials $T^m$ with
$m\geq1$, $p\nmid m$, are linearly independent over $\mathbb F_p$.
Their images give the asserted infinite-dimensional subspace.
\end{proof}

\begin{proposition}\label{part7:arith:wild-high-index}
Let $1\leq r\leq\lfloor n/2\rfloor$. The $R$-algebra
\begin{equation}\label{part7:arith:wild-pairs}
 \mathcal D_r=\bigotimes_{j=1}^r
 R\langle U_j,V_j\rangle/
 \bigl(V_jU_j-U_jV_j-1,
       U_j^p-x_{2j-1},
       V_j^p-x_{2j}\bigr)
\end{equation}
is free and Azumaya of degree $p^r$. Its class $\delta_r$ satisfies
\[
 \per(\delta_r)=p,\qquad
 \ind_{k(X_{A,k})}(\delta_r)=a_k(\delta_r)=p^r.
\]
\end{proposition}

\begin{proof}
The tensor product of the $r$ universal Weyl algebras has the ordered
monomial basis
\[
 \prod_{j=1}^r U_j^{a_j}V_j^{b_j},\qquad a_j,b_j\geq0,
\]
with different pairs commuting. Its total-degree filtration has
associated graded ring
$k[U_1,V_1,\ldots,U_r,V_r]$. The product of two nonzero principal
symbols is nonzero, so the Weyl algebra itself is a domain.

The $p$th powers generate a central polynomial ring
\[
 C_r=k[U_1^p,V_1^p,\ldots,U_r^p,V_r^p].
\]
The ordered monomials with all exponents less than $p$ give a free
basis of rank $p^{2r}$ over $C_r$. The geometric fibre calculation
in Theorem~\ref{part7:arith:wild}, tensored over the $r$ pairs, shows that
this algebra is Azumaya of degree $p^r$ over $C_r$. In particular its
centre is $C_r$.

Localizing at the nonzero central elements preserves the domain
property. The result is finite dimensional and central simple over
$\operatorname{Frac}(C_r)$, so it is a central division algebra of
degree $p^r$. The substitution
$U_j^p\mapsto x_{2j-1}$, $V_j^p\mapsto x_{2j}$ identifies this
field with $k(x_1,\ldots,x_{2r})$. Adjoining the remaining independent
coordinates preserves division by the polynomial argument in the
preceding proof. Thus the generic algebra of \eqref{part7:arith:wild-pairs}
is division of degree $p^r$.

Each factor has generic symbol
$[-x_{2j-1}x_{2j},x_{2j-1})_p$. Its $p$th multiple is zero by
\eqref{part7:arith:AS-additive}; injectivity of Brauer restriction proves
the same on $X_{A,k}$. Hence $p\delta_r=0$. Since $r\geq1$, the
generic division algebra has degree greater than one, so
$\delta_r\ne0$ and its period is $p$. Every representative has
degree divisible by $p^r$, and \eqref{part7:arith:wild-pairs} attains it.
\end{proof}

% END SOURCE 7_Azumaya_degrees_on_Laurent_phenomenon_varieties.tex
\endgroup

\clearpage
\part{Finite generation of weighted coordinate-face LP algebras}
\begingroup
\let\theorem\ClusterSixtheorem
\let\endtheorem\endClusterSixtheorem
\let\proposition\ClusterSixproposition
\let\endproposition\endClusterSixproposition
\let\lemma\ClusterSixlemma
\let\endlemma\endClusterSixlemma
\let\corollary\ClusterSixcorollary
\let\endcorollary\endClusterSixcorollary
\let\definition\ClusterSixdefinition
\let\enddefinition\endClusterSixdefinition
\let\example\ClusterSixexample
\let\endexample\endClusterSixexample
\let\remark\ClusterSixremark
\let\endremark\endClusterSixremark
\let\A\ClusterSixA
\let\U\ClusterSixU
\let\Z\ClusterSixZ
\let\Q\ClusterSixQ
\let\R\ClusterSixR
\let\N\ClusterSixN
\let\Frac\ClusterSixFrac
\let\Spec\ClusterSixSpec
\let\Newt\ClusterSixNewt
\let\conv\ClusterSixconv
\let\ord\ClusterSixord
\let\mult\ClusterSixmult
\let\supp\ClusterSixsupp
\let\adj\ClusterSixadj
\let\CT\ClusterSixCT
\ClusterPartContents{cl9}
% BEGIN SOURCE 9_weighted_lp.tex
\section{Introduction}
Fomin and Zelevinsky introduced cluster algebras in their 2001 preprint,
published in 2002, to study algebraic structures arising from total positivity
and canonical bases~\cite{part9:FZ1}. Starting from a transcendence basis and
exchange data, mutation replaces one variable at a time. The algebra is
generated by the variables obtained along all finite mutation sequences.
The Laurent phenomenon says that each of these variables is a Laurent
polynomial in the coordinates of any seed. It places the cluster-variable
algebra inside the intersection of all seed Laurent rings.

Berenstein, Fomin, and Zelevinsky introduced upper cluster algebras through
this intersection and distinguished three questions: finite generation of
the cluster algebra, equality with its upper algebra, and finite generation
of the upper algebra~\cite[Problems~1.23, 1.25, and~1.27]{part9:BFZ}.
Their acyclic theory gives equality and finite presentations under the
stated coprimality hypotheses. In rank three they proved that a
skew-symmetrizable cluster algebra is finitely generated over its coefficient
group ring precisely when its mutation class contains an acyclic seed~\cite[Theorem~1.24]{part9:BFZ}.
The obstruction in the cyclic case is a family of valuations: for each
finite mutation ball, one valuation is nonnegative on its variables and
negative on a variable beyond the ball. The positive weighted recurrence
in their proof~\cite[Section~8]{part9:BFZ} is the model for the argument below.

The distinction between the two algebras is already visible in the
Markov example. Muller proved that the Markov cluster algebra is
infinitely generated and non-Noetherian, using its positive grading
\cite[Proposition~11.3]{part9:Muller}. The same paper extends the finite-generation
and equality results of acyclic cluster algebras to locally acyclic cluster
algebras. Matherne and Muller developed methods for computing upper
algebras by saturation and by comparing rings away from subsets of
codimension at least two~\cite{part9:MM}. In the equal-exponent rank-three family,
they obtained, for every integer \(a\ge2\),
\[
 \mathbb Z[x_1,x_2,x_3,M]\big/
 (x_1x_2x_3M-x_1^a-x_2^a-x_3^a),
 \qquad
 M=\frac{x_1^a+x_2^a+x_3^a}{x_1x_2x_3},
\]
as the upper cluster algebra~\cite[Proposition~6.2.2]{part9:MM}.
This gives a direct antecedent for the rational generator and
hypersurface presentation considered here.

Coordinate-face transformations also occur in the early theory of the
Laurent phenomenon. For coefficient parameters \(\alpha_{ij}\),
Fomin and Zelevinsky considered
\[
 Q=x_1^2+\cdots+x_n^2+\sum_{i<j}\alpha_{ij}x_ix_j,
 \qquad
 x_i\longmapsto \frac{Q|_{x_i=0}}{x_i},
 \qquad n\ge3,
\]
and proved that every composition is Laurent
\cite[Example~1.9 and Theorem~1.10]{part9:FZLaurent}.
Their caterpillar argument treats exchange patterns beyond the original
binomial setting. Lam and Pylyavskyy subsequently defined Laurent
phenomenon algebras, in a 2012 preprint published in 2016~\cite{part9:LP}.
An LP seed has irreducible polynomial exchanges over a unique
factorization domain. Mutation changes both the variables and the
exchange polynomials. It includes normalization by coordinate
monomials and removal, with full multiplicity, of the factors supported
on a specialized exchange polynomial. The changing exchanges are
therefore essential data in a finite-generation argument.

Chekhov and Shapiro introduced generalized cluster mutations given
by reciprocal polynomials, motivated by triangulations of surfaces
with orbifold points, in a 2011 preprint published in 2014~\cite{part9:CS}.
Their relation with LP algebras is discussed in
\cite[Section~7.3]{part9:LP}. Bai, Chen, Ding, and Xu formulate generalized
cluster mutation using an exchange matrix, column divisors, and
coefficient strings~\cite[Definitions~2.1--2.2]{part9:BCDX}.
In rank three, the faces in the present family are binary weighted forms.
Section~\ref{part9:sec:rank-three} gives their string mutations explicitly
when the pure-power coefficients are one. Over an algebraically closed
field, irreducibility forces the three exponents to be pairwise coprime
and the polynomial to be diagonal. Its nonlinear LP pattern is then an
ordinary cyclic cluster pattern. In characteristic zero, the corresponding
finite-generation obstruction is the rank-three result of
Berenstein--Fomin--Zelevinsky.

Finite generation also differs from finite type, meaning finiteness of
the cluster-variable classes. Lam and Pylyavskyy described the finite
type LP algebras whose linear seeds arise from graphs~\cite{part9:LPLinear}.
Daisey proves finite type for every LP algebra admitting a seed in
which all exchanges have ordinary total degree at most one
\cite[Theorem~1.2]{part9:Daisey}. The linear case of our theorem refers to
one pure-power exponent of \(G\). It can have infinitely many cluster
variables; Example~\ref{part9:ex:fg-infinite-type} gives an explicit sequence.

For upper LP algebras, Du and Li proved mutation invariance of the
upper bound when polynomial and normalized Laurent exchanges coincide
\cite[Theorem~4.9 and Corollary~4.14]{part9:DL}.
Fei's starfish theorem identifies the full upper LP algebra with the
intersection of the initial Laurent ring and its adjacent Laurent rings
over a UFD~\cite[Theorem~1.3]{part9:FeiBranching}. His subsequent work proves
general factoriality and gives divisorial and valuation descriptions
of upper LP algebras~\cite[Proposition~1.1, Lemma~1.6,
and Proposition~B.8]{part9:FeiTheta}.
We derive the starfish statement needed here from the local
Lam--Pylyavskyy lemmas and compute the upper algebra by its coordinate
prime divisors. The remaining step is to control the actual LP exchanges
through every mutation.

Let \(S\) be a Noetherian unique factorization domain, and let \(n\geq3\).
Choose positive integers \(w_1,\ldots,w_n,N\) with \(w_i\mid N\), and write
\[
 a_i=\frac{N}{w_i},\qquad c=N-\sum_{i=1}^n w_i.
\]
A polynomial \(G\in S[x_1,\ldots,x_n]\) is \emph{weighted homogeneous of degree
\(N\)} if every monomial \(x^\alpha\) with nonzero coefficient satisfies
\(\sum_iw_i\alpha_i=N\). We call it \emph{convenient} if the coefficient of
\(x_i^{a_i}\) is nonzero for every \(i\). For the main theorem, let
\(G\) be convenient and weighted homogeneous of degree \(N\), and suppose
that every coordinate face
\[
 F_i=G|_{x_i=0}
\]
is irreducible in \(S[x_j:j\ne i]\). Each face is then nonconstant and has no
coordinate factor, so these faces define an ordinary Laurent phenomenon
seed. All \(n\) coordinates are mutable.

Let \(\A_S\) be the \(S\)-algebra generated by the cluster variables in all
reachable seeds, and let \(\U_S\) be the intersection of their Laurent rings.
Put
\[
 P=x_1\cdots x_n,\qquad z=\frac{G}{P}.
\]

\begin{theorem}\label{part9:thm:main}
Under the preceding hypotheses,
\begin{equation}\label{part9:eq:main-upper}
 \U_S=S[x_1,\ldots,x_n,z]
 \cong S[x_1,\ldots,x_n,Z]/(ZP-G).
\end{equation}
This ring is a Noetherian unique factorization domain, with unit group
\(S^\times\). Moreover, the following conditions are equivalent:
\begin{enumerate}
\item \(\A_S\) is finitely generated as an \(S\)-algebra;
\item \(\A_S\) is a Noetherian ring;
\item \(\A_S=\U_S\);
\item \(a_i=1\) for some \(i\).
\end{enumerate}

If \(a_i=1\), mutation first at \(i\) and then at any \(j\ne i\) produces \(z\),
up to multiplication by a unit of \(S\). If every \(a_i\geq2\), then
\[
 \A_S\subsetneq\U_S=\A_S[z],
\]
and \(z\) is not integral over \(\A_S\).
\end{theorem}

The main structural statement describes every seed over \(K=\Frac(S)\).
If every \(a_i\geq2\), then at a labelled seed with coordinates
\(u_1,\ldots,u_n\) there are positive integers \(h_1,\ldots,h_n\) and a
convenient polynomial \(g\) such that
\begin{equation}\label{part9:eq:intro-invariant}
 z=\frac{g(u)}{\prod_i u_i^{h_i}},\qquad
 \deg u_i=w_i h_i,\qquad
 g|_{u_i=0}=\kappa_iF_i^{h_i}\quad(\kappa_i\in K^\times).
\end{equation}
Here \(F_i\) is the current exchange polynomial; its normalized Laurent
exchange also equals \(F_i\).
The integers satisfy
\begin{equation}\label{part9:eq:intro-hurwitz}
 \sum_i w_i h_i^2+c=N\prod_i h_i,\qquad
 h_i'=a_i\prod_{j\ne i}h_j-h_i.
\end{equation}
The weights \(w_i\) remain attached to the mutation slots. The face identities
in \eqref{part9:eq:intro-invariant} control all factors removed by LP mutation.
They yield a positive weighted valuation recurrence to which the
finite-ball argument of Berenstein--Fomin--Zelevinsky applies.

The same recurrence determines the exchange complex and the Newton polytopes.
In the nonlinear branch the normalized exchange graph is the \(n\)-regular
tree, and its cluster complex is the Coxeter complex of
\(C_2*\cdots*C_2\) with \(n\) factors, where \(C_2\) is the cyclic group
of order two. For a fixed labelled mutation word,
the Newton polytope of the resulting variable depends only on
\((w_1,\ldots,w_n,N)\). When \(N=\sum_iw_i\), the Laurent polynomial \(z\)
has degree zero. Its Newton simplex in each quotient torus is Fano, and
the mutations of these simplices are induced by the actual LP substitutions.

The integer mutation in \eqref{part9:eq:intro-hurwitz} has the Vieta form
familiar from Markov--Hurwitz equations; Baragar studies their
involution groups and integer orbits~\cite{part9:Baragar}.
Akhtar, Coates, Galkin, and Kasprzyk introduced algebraic and combinatorial
mutations of Laurent polynomials and Newton polytopes, and proved
invariance of periods~\cite{part9:ACGK}.
Coates, Gonshaw, Kasprzyk, and Nabijou determined the changes of
weights and multiplicities under mutations between Fano simplices
\cite[Theorem~4.6]{part9:CGKN}. Cho proves invariance of admissible-facet counts and associated Markov-type
equations under facet mutation, and identifies the induced Vieta involutions
\cite[Theorems~3.3 and~4.3]{part9:Cho}.
For the degree-zero subfamily, the face-power identities identify these
mutations with the actual LP substitutions. We compute the simplex index
in the seed's degree-zero character lattice and give an algebraic proof
of constant-term invariance. The diagonal case yields an explicit
multinomial series.

The general coordinate-face presentation also gives geometric examples
without a homogeneity assumption. Such realizations are related to the
geometric treatment of LP mutation through blowups of toric boundaries
\cite[Remark~2.7]{part9:Ducat}.
In rank two, de Saint Germain and Zhang identify a family of
generalized upper cluster algebras with hypersurfaces
\(xyz=A(x)+B(y)-c_0\), where the univariate polynomials \(A,B\)
have common constant coefficient \(c_0\)
\cite[Theorem~4.3]{part9:SGZ}.
Fei realizes three-point conformal-block rings as upper LP algebras
with frozen determinant sections \cite[Theorem~0.2]{part9:FeiConformal}.
Appendix~\ref{part9:sec:geometric-applications} constructs smooth factorial
upper algebras and explicit completed local hypersurfaces.
One construction has equal cluster-variable and upper algebras and realizes
\(f(Y)+ST+x_0V\) over any field, for every nonzero polynomial
\(f\) with \(f(0)=0\).

Section~\ref{part9:sec:lp} treats LP mutation and coefficient localization.
Section~\ref{part9:sec:upper} proves the general upper presentation.
Sections~\ref{part9:sec:faces}--\ref{part9:sec:boundary} prove the finite-generation
dichotomy. Section~\ref{part9:sec:rank-three} identifies the rank-three
patterns. Sections~\ref{part9:sec:complex} and~\ref{part9:sec:fano} describe
the exchange complex, Newton polytopes, Fano simplices, and periods.
Section~\ref{part9:sec:examples} gives explicit mutations.

\section{LP mutation and coefficient localization}\label{part9:sec:lp}

We use the mutation of Lam and Pylyavskyy~\cite{part9:LP}. Let \(S\) be a UFD
and let \(\mathcal F=\Frac(S)(u_1,\ldots,u_n)\). An \emph{LP seed} consists
of a transcendence basis \(u=(u_1,\ldots,u_n)\) and polynomials
\(F_1,\ldots,F_n\in S[u_1,\ldots,u_n]\). Each \(F_i\) is irreducible,
is divisible by no coordinate variable, and is independent of \(u_i\).

For \(i\ne j\), substitute \(u_j=F_j/t\) in \(F_i\), where \(t\) is a new
indeterminate, and let \(r_{ij}\) be the multiplicity of the prime \(F_j\)
in the resulting element of the Laurent polynomial ring
\(S[u_\ell^{\pm1}:\ell\ne j][t^{\pm1}]\).
The \emph{normalized exchange} is
\begin{equation}\label{part9:eq:normalization}
 \widehat F_i=F_i\prod_{j\ne i}u_j^{-r_{ij}}.
\end{equation}
Mutation in direction \(i\) replaces \(u_i\) by
\[
 u_i'=\widehat F_i/u_i
\]
and leaves the other coordinates unchanged. The exchange in slot \(i\)
remains \(F_i\). An exchange \(F_j\) independent of \(u_i\) remains
unchanged. If \(F_j\) depends on \(u_i\), put
\[
 Z_{ij}=\widehat F_i|_{u_j=0}.
\]
This is a well-defined nonzero Laurent polynomial in the unchanged
coordinates. Substitute \(u_i=Z_{ij}/u_i'\) in \(F_j\), remove every
irreducible factor supported on \(Z_{ij}\), with its full multiplicity,
and multiply by a coordinate Laurent monomial so that the result is a
polynomial divisible by no coordinate. The resulting \(F_j'\) is
determined up to a unit of \(S\). These operations preserve the seed
axioms and are involutive up to coefficient units
\cite[Section 2]{part9:LP}.
A mutation word is \emph{reduced} if consecutive directions are distinct.
Deleting adjacent equal directions changes representatives only by
coefficient units, and leaves their Laurent rings unchanged.

For a seed \(t\), write
\[
 L_S(t)=S[u_1^{\pm1},\ldots,u_n^{\pm1}],\qquad
 \U_S^*(t)=L_S(t)\cap\bigcap_{i=1}^nL_S(\mu_i t).
\]
The first expression is its Laurent ring; the second is its
\emph{first-star intersection}. The LP Laurent phenomenon
\cite[Theorem 5.1]{part9:LP} gives
\[
 \A_S\subseteq \U_S:=\bigcap_{t\text{ reachable}}L_S(t).
\]
Here \(\A_S\) uses all cluster variables in the mutation pattern.

\begin{lemma}[LP starfish theorem {\cite[Theorem~1.3]{part9:FeiBranching}}]\label{part9:lem:star}
For every LP seed over a UFD, \(\U_S^*(t)=\U_S\).
\end{lemma}
\begin{proof}
In ranks zero and one, the assertion follows immediately from
involutivity. For rank at least two, consider three consecutive mutations in directions \(i,j,i\), with
\(i\ne j\), and suppress the unchanged coordinates:
\[
 (x,y)\longrightarrow(a,y)\longrightarrow(a,b)
             \longrightarrow(c,b).
\]
Let \(L_0,L_1,L_2,L_3\) be their Laurent rings. The local caterpillar
lemmas of Lam--Pylyavskyy \cite[Lemmas 5.2--5.4]{part9:LP} state that
\[
 b,c\in L_0,\qquad
 \gcd_{L_0}(a,b)=\gcd_{L_0}(a,c)=1.
\]
The element \(a\) is associated in \(L_0\) to the first exchange
polynomial, hence is prime. The case of associated exchange polynomials
is included in \cite[Lemma 5.3]{part9:LP}.

If \(f\in L_1\cap L_3\), clearing the powers of the new coordinates gives
\[
 f=A/a^r=B/(b^sc^q),\qquad
 A,B\in L_0,\quad r,s,q\geq0.
\]
Indeed, all unchanged coordinates are units in \(L_0\), and \(b,c\)
belong to \(L_0\). Thus \(Ab^sc^q=Ba^r\). The two coprimalities force
\(a^r\mid A\), so \(f\in L_0\). Reversing the path proves
\(L_0\cap L_2\subseteq L_3\).

Fix a mutation \(\mu_i\) at \(t\). For each \(j\ne i\), apply this last
inclusion to
\[
 \mu_jt\longrightarrow t\longrightarrow\mu_it
                        \longrightarrow\mu_j\mu_it.
\]
An element of \(\U_S^*(t)\) belongs to the Laurent rings at the first
and third vertices, and therefore to the fourth. It already belongs
to \(L_S(t)\) and \(L_S(\mu_it)\), which proves
\(\U_S^*(t)\subseteq\U_S^*(\mu_it)\).
The reverse edge gives the opposite inclusion. All first-star
intersections consequently coincide. Their common ring belongs to
every reachable Laurent ring, proving the assertion.
\end{proof}

\begin{lemma}[Localization of the coefficients]\label{part9:lem:basechange}
Let \(S\) be a UFD, \(K=\Frac(S)\), and suppose that every exchange of
an initial LP seed over \(S\) is nonconstant. Every reachable exchange
is nonconstant, and extension of coefficients to \(K\) commutes with
the mutation pattern up to units of \(K\). In particular,
\begin{equation}\label{part9:eq:basechange}
 K\otimes_S\A_S=\A_K
\end{equation}
inside the common rational function field.
\end{lemma}
\begin{proof}
We first prove preservation of nonconstancy over \(S\). Put
\(T=u_i'\) for the new coordinate in an \(i\)-mutation.
An exchange independent of the mutated coordinate stays unchanged.
Otherwise write
\[
 F_j=\sum_{r=0}^e A_r u_i^r,\qquad e>0,\quad A_0A_e\ne0.
\]
The constant term \(A_0\) is nonzero because \(u_i\nmid F_j\).
Substitution \(u_i=Z_{ij}/T\) gives terms with distinct \(T\)-exponents
\(0\) and \(-e\), both with nonzero coefficients. Removing factors
supported on \(Z_{ij}\), which is independent of \(T\), preserves
this exponent difference. Clearing coordinate monomials therefore
leaves a polynomial of positive degree in \(T\). The exchange in the
mutated slot also stays nonconstant. This proves the assertion at every
seed.

A nonconstant irreducible polynomial over a UFD is primitive. Gauss's
lemma makes it irreducible over \(K\). For such an exchange \(F_j\),
divisibility by any power \(F_j^r\) in a Laurent polynomial ring is
unchanged by extending \(S\) to \(K\). In fact, a divisibility over \(K\)
can be cleared to \(sH=F_j^rB\), where \(0\ne s\in S\) and \(B\) has
coefficients in \(S\). Since the prime \(F_j\) divides no nonzero
constant \(s\), it follows that \(F_j^r\mid H\) over \(S\).
The reverse implication is immediate. Thus every exponent \(r_{ij}\)
in \eqref{part9:eq:normalization} is preserved.

In the mutation of an exchange, its nonconstant primitive prime factors
remain prime over \(K\), with the same multiplicities. Coefficient
prime factors become units. Consequently removing all factors supported
on \(Z_{ij}\) gives the same result over \(K\), up to a nonzero scalar.
The coordinate exponents used to clear Laurent monomials are unchanged
by such a scalar. This proves compatibility for one mutation.
The preservation of nonconstancy permits iteration along every finite
word. Scalar changes of seed representatives yield equivalent patterns
over \(K\). Their cluster variables therefore generate the same
\(K\)-subalgebra, which is exactly \eqref{part9:eq:basechange}.
\end{proof}

\section{Coherent coordinate faces and the upper algebra}\label{part9:sec:upper}

This section allows arbitrary coordinate faces; weighted homogeneity
will be imposed in Section~\ref{part9:sec:faces}.

\begin{proposition}\label{part9:prop:upper}
Let \(S\) be a Noetherian UFD, \(n\geq2\), and
\(G\in S[x_1,\ldots,x_n]\). Suppose each
\(F_i=G|_{x_i=0}\) is nonconstant, irreducible, and divisible by no
coordinate variable. Then
\[
 \U_S=S[x_1,\ldots,x_n,G/P]
 \cong S[x_1,\ldots,x_n,Z]/(ZP-G),\qquad P=\prod_i x_i.
\]
This ring is a Noetherian UFD with unit group \(S^\times\).
For every reachable seed \(u\),
\[
 \U_S[(u_1\cdots u_n)^{-1}]
       =S[u_1^{\pm1},\ldots,u_n^{\pm1}].
\]
\end{proposition}
\begin{proof}
Put \(Q_i=P/x_i\), and write \(G=F_i+x_i B_i\). Define
\[
 I_i=\{j\ne i:F_j\text{ is independent of }x_i\},\qquad
 M_i=\prod_{j\in I_i}x_j.
\]
We first compute the initial normalization:
\begin{equation}\label{part9:eq:face-normalization}
 \widehat F_i=F_i/M_i.
\end{equation}
For \(j\ne i\), the compatibility of coordinate restrictions gives
\[
 C_{ij}:=F_i|_{x_j=0}=F_j|_{x_i=0}\ne0.
\]
The last inequality follows from \(x_j\nmid F_i\).
After substituting \(x_j=F_j/t\) in \(F_i\), the coefficient at \(t^0\)
is \(C_{ij}\). If \(F_j\) depends on \(x_i\), its Laurent width in
\(x_i\) is positive, whereas that of \(C_{ij}\) is zero.
Here the width is the largest exponent minus the smallest exponent;
it is additive under multiplication in a Laurent polynomial domain.
Thus \(F_j\nmid C_{ij}\), and the normalization exponent is zero.
If \(F_j\) is independent of \(x_i\), then \(C_{ij}=F_j\).
All coefficients after substitution are divisible by \(F_j\), and
the coefficient at \(t^0\) has multiplicity exactly one. The exponent
is therefore one. This proves \eqref{part9:eq:face-normalization}.

If \(j\in I_i\), restriction of \(G=F_i+x_iB_i\) to \(x_j=0\)
shows \(x_j\mid B_i\). Hence \(M_i\mid B_i\), as well as \(M_i\mid Q_i\).

Since \(x_i\nmid G\) for every \(i\), the polynomials \(P\) and \(G\)
are coprime in \(S[x]\). The polynomial \(ZP-G\) is primitive and
linear in \(Z\), hence irreducible by Gauss's lemma. It is prime
in the UFD \(S[x,Z]\). Division in \(\Frac(S[x])[Z]\) shows that every polynomial
vanishing at \(G/P\) is divisible there by \(ZP-G\).
Primitivity and Gauss's lemma give the same divisibility in \(S[x,Z]\).
Thus
\[
 R:=S[x,Z]/(ZP-G)
\]
embeds in \(\Frac(S)(x)\) under \(Z\mapsto z=G/P\).
We use this embedding to write \(R=S[x,z]\).
For every \(i\),
\[
 R/(x_i)=S[x_j:j\ne i,z]/(F_i)
\]
is a domain, so \(x_i\) is a prime element of \(R\).
The primes \(x_i\) are pairwise nonassociated: if \(x_j\in(x_i)\)
for \(j\ne i\), then \(F_i\mid x_j\), contrary to the assumptions.
Furthermore
\[
 R[P^{-1}]=S[x_1^{\pm1},\ldots,x_n^{\pm1}]
\]
is a UFD. The ring \(R\) is Noetherian, hence admits factorization into
irreducibles. We apply Nagata's criterion \cite[Tag 0AFU]{part9:Stacks},
whose argument here is short.
Let \(r\) be an irreducible of \(R\) not associated to any \(x_i\).
It remains a nonunit in \(R[P^{-1}]\): if \(rb=P^m\), the
primality of each \(x_i\) and \(x_i\nmid r\) allow all coordinate
factors to be cancelled from \(b\), giving \(rb_0=1\).
For a factorization \(r=(a/P^q)(b/P^t)\), clear denominators.
From \(P^{q+t}r=ab\), remove each coordinate prime on the left
from one factor on the right, using its primality. The resulting
identity is \(r=a_0b_0\) in \(R\). One of \(a_0,b_0\) is a unit,
so the corresponding original factor is a unit after localization.
Thus \(r\) remains irreducible, and hence prime, in the Laurent UFD.
If \(r\mid ab\) in \(R\), it divides one factor in the localization,
say \(P^m a=rb'\) in \(R\). Primality of the \(x_i\) and
\(x_i\nmid r\) let us cancel all factors of \(P^m\) from \(b'\),
giving \(r\mid a\) in \(R\).
Every irreducible of \(R\) is therefore prime, proving that \(R\) is a UFD.

Let
\[
 y_i=zQ_i-B_i=F_i/x_i.
\]
The actual first mutant is
\[
 x_i'=y_i/M_i=z(Q_i/M_i)-B_i/M_i\in R.
\]
Upon inverting \(Q_i\), elimination of \(z\) gives an isomorphism
\[
 R[Q_i^{-1}]
 \cong S[x_j^{\pm1}:j\ne i][x_i,y_i]/(x_i y_i-F_i),
\]
whose inverse is \(z=(y_i+B_i)/Q_i\).
Inverting \(y_i\) then yields the first neighboring Laurent ring
\begin{equation}\label{part9:eq:neighbor-chart}
 L_S(\mu_i t)=R[(Q_i y_i)^{-1}].
\end{equation}
The factors \(M_i\) are units after \(Q_i\) is inverted, so this is
also the Laurent ring in the normalized variable \(x_i'\).

Modulo \((x_i)\), the polynomial \(y_i=zQ_i-B_i\) has nonzero leading
coefficient \(Q_i\) as a polynomial in \(z\). Indeed every other
coordinate is nonzero in the domain \(S[x_j:j\ne i]/(F_i)\).
Thus \(x_i\nmid Q_i y_i\) in \(R\).
An element in the initial Laurent ring \(R[P^{-1}]\) can have negative
prime exponents only at the \(x_i\). Membership in
\eqref{part9:eq:neighbor-chart} forces its exponent at \(x_i\) to be
nonnegative, since this localization inverts no multiple of \(x_i\).
Unique factorization consequently gives
\[
 R=R[P^{-1}]\cap\bigcap_iR[(Q_i y_i)^{-1}].
\]
Lemma~\ref{part9:lem:star} identifies this first-star intersection with
the full upper algebra.

A unit of \(R\) becomes \(s\prod_i x_i^{b_i}\) in the initial
Laurent ring, where \(s\in S^\times\) and \(b_i\in\Z\).
Its exponent at the prime \(x_i\) is \(b_i\). Regularity of the unit
and its inverse forces \(b_i=0\) for all \(i\), proving
\(R^\times=S^\times\).

Finally every cluster variable belongs to \(\U_S\) by the Laurent
phenomenon. For a reachable seed \(u\), the inclusion
\(\U_S\subseteq S[u^{\pm1}]\) gives one inclusion after the \(u_i\)
are inverted; the membership \(u_i\in\U_S\) gives the reverse.
\end{proof}

\begin{lemma}\label{part9:lem:coherent-extension}
Let \(S\) be a commutative ring and
\(F_i\in S[x_j:j\ne i]\) for \(1\le i\le n\).
There exists \(G\in S[x_1,\ldots,x_n]\) with \(G|_{x_i=0}=F_i\)
for every \(i\) if and only if
\[
 F_i|_{x_j=0}=F_j|_{x_i=0}\qquad(i\ne j).
\]
All such extensions differ by a multiple of \(P=\prod_i x_i\).
\end{lemma}
\begin{proof}
Necessity follows by commuting coordinate restrictions.
For sufficiency, put \([n]=\{1,\ldots,n\}\). For a nonempty
\(J\subseteq[n]\), choose \(i\in J\) and set
\[
 F_J=F_i|_{x_j=0\ (j\in J\setminus\{i\})}.
\]
Restricting the pairwise compatibility identity shows that \(F_J\)
is independent of the choice of \(i\). Define
\[
 G_0=\sum_{\varnothing\ne J\subseteq[n]}(-1)^{|J|+1}F_J.
\]
Upon setting \(x_i=0\), the terms indexed by a nonempty set \(J\)
not containing \(i\) and by \(J\cup\{i\}\) cancel.
The remaining term is \(F_{\{i\}}=F_i\). Thus \(G_0\) is an extension.
If \(G\) and \(G'\) have the same faces, every monomial of \(G-G'\)
contains every coordinate, so \(P\mid G-G'\).
Conversely, adding a multiple of \(P\) preserves every face.
\end{proof}

The compatible systems in Lemma~\ref{part9:lem:coherent-extension} are called
\emph{coherent coordinate faces}.
In \(S[x,P^{-1}]\), replacing \(G\) by \(G+PH\) replaces
\(z=G/P\) by \(z+H\), and hence preserves \(S[x,z]\).

For the weighted family of Theorem~\ref{part9:thm:main}, convenience makes
the hypotheses of Proposition~\ref{part9:prop:upper} automatic once the
faces are irreducible. Since \(x_i\in\A_S\subseteq\U_S\), it also gives
\begin{equation}\label{part9:eq:adjoin-z}
 \U_S=\A_S[z].
\end{equation}

\section{Face powers in every seed}\label{part9:sec:faces}

We now work over a field \(k\), use the weighted hypotheses in the
introduction, and assume every \(a_i\geq2\).
Degrees of rational functions are defined with an indeterminate \(t\):
\(f\) has degree \(d\) when
\[
 f(t^{w_1}x_1,\ldots,t^{w_n}x_n)=t^d f(x_1,\ldots,x_n)
\]
in \(k(x_1,\ldots,x_n,t)\). This agrees with weighted degree on
polynomials and Laurent polynomials in every characteristic.

\begin{theorem}[All-seed face powers]\label{part9:thm:faces}
At every labelled seed \(u=(u_1,\ldots,u_n)\) there are positive integers
\(h_i\) and a convenient polynomial \(g\in k[u_1,\ldots,u_n]\) such that
\begin{align}
 d_i:=\deg u_i&=w_i h_i,&
 z&=\frac{g(u)}{\prod_i u_i^{h_i}},\label{part9:eq:face-invariant}\\
 D:=\deg g&=c+\sum_iw_i h_i^2,&
 g|_{u_i=0}&=\kappa_iF_i^{h_i},\qquad \kappa_i\in k^\times.\label{part9:eq:face-power}
\end{align}
The polynomial \(g\) is homogeneous for the positive weights \(d_i\),
and \(\widehat F_i=F_i\) for every \(i\).
Moreover
\begin{equation}\label{part9:eq:hurwitz}
 D=N\prod_i h_i,\qquad
 h_i'=a_i\prod_{j\ne i}h_j-h_i.
\end{equation}
Only \(h_i\) changes under an \(i\)-mutation.
\end{theorem}
\begin{proof}
Initially \(h_i=1\), \(d_i=w_i\), \(g=G\), and \(D=N\).
We prove the assertions preceding \eqref{part9:eq:hurwitz} by induction.

At a seed satisfying \eqref{part9:eq:face-invariant}--\eqref{part9:eq:face-power},
the lowest and highest homogeneous terms of \(F_i^{h_i}\) show that
\(F_i\) is homogeneous. These extreme terms are nonzero in a domain.
Its degree is \(D/h_i\). Restriction to an axis and convenience give
the positive integral exponents
\begin{equation}\label{part9:eq:axis-exponents}
 m_i=\deg_{u_i}g=\frac{D}{d_i},\qquad
 b_{ij}=\deg_{u_j}F_i=\frac{D}{h_i d_j}\quad(j\ne i).
\end{equation}
In particular \(F_i\) has a nonzero pure power of every \(u_j\), \(j\ne i\).

For \(i\ne j\), let \(K_{ij}=F_i|_{u_j=0}\). This is nonzero.
Its Laurent width in \(u_i\) is zero. The polynomial \(F_j\) contains
both a pure \(u_i\)-power and a pure power of a third variable,
so its width in \(u_i\) is positive. Therefore \(F_j\nmid K_{ij}\).
Reduction modulo \(F_j\) in the normalization test leaves \(K_{ij}\);
the normalizing exponent is zero. Hence \(\widehat F_i=F_i\).
This also proves the initial normalization statement.

Mutate in direction \(i\), and write \(T=F_i/u_i\) and \(m=m_i\).
Define
\begin{equation}\label{part9:eq:degree-mutation}
 h_i'=m-h_i,\qquad d_i'=\frac{D}{h_i}-d_i=w_i h_i'.
\end{equation}
The integer \(h_i'\) is positive because
\begin{align*}
 w_i h_i h_i'
 &=D-w_i h_i^2
   =\sum_{j\ne i}w_jh_j^2+c\\
 &\geq \sum_{j\ne i}w_j+N-\sum_jw_j
   =N-w_i>0.
\end{align*}
Keep the remaining \(h_j,d_j\) unchanged. Since
\(h_i'+h_i=m=D/(w_i h_i)\),
\[
 \left(c+\sum_jw_j(h_j')^2\right)-D
 =w_i(h_i'-h_i)(h_i'+h_i)
 =D\,\frac{h_i'-h_i}{h_i}.
\]
Hence
\begin{equation}\label{part9:eq:D-change}
 D':=c+\sum_jw_j(h_j')^2=D\,\frac{h_i'}{h_i}.
\end{equation}

Set
\begin{equation}\label{part9:eq:new-numerator}
 g'=\frac{T^m g(u_i=F_i/T)}{F_i^{h_i}}.
\end{equation}
Then
\[
 z=\frac{g'}{T^{h_i'}\prod_{j\ne i}u_j^{h_j}}.
\]
Since \(m\) is the largest \(u_i\)-exponent of \(g\), expression
\eqref{part9:eq:new-numerator} belongs to
\[
 B[F_i^{-1}],\qquad B=k[u_j:j\ne i][T].
\]
Proposition~\ref{part9:prop:upper} implies that \(z\)
is Laurent at this new seed. Thus \(g'\) also belongs to the Laurent
ring obtained from \(B\) by inverting its coordinate variables.
The polynomial \(F_i\) has no coordinate factor, so unique factorization
in \(B\) gives
\[
 B[F_i^{-1}]\cap k[u_j^{\pm1}:j\ne i][T^{\pm1}]=B.
\]
Consequently \(g'\) is a polynomial. Write
\(g=\sum_{r=0}^m A_ru_i^r\); each nonzero \(A_r\) has degree
\(D-rd_i\). Its term in \(g'\) is
\(A_rF_i^{r-h_i}T^{m-r}\), of new weighted degree
\[
 (D-rd_i)+(r-h_i)(d_i+d_i')+(m-r)d_i'
 =m d_i'=D',
\]
where \(D=h_i(d_i+d_i')\). Thus \(g'\) is homogeneous.

Its coefficient at \(T^m\) is the nonzero scalar \(\kappa_i\).
If \(\rho_i\in k^\times\) is the coefficient of \(u_i^m\) in \(g\),
then
\[
 g'|_{T=0}=\rho_iF_i^{m-h_i}=\rho_iF_i^{h_i'}.
\]
The latter polynomial supplies all other pure-axis terms, so \(g'\)
is convenient and has the required face in the mutated slot.

Fix \(j\ne i\), and put
\[
 K=F_i|_{u_j=0},\qquad
 E=\deg_{u_i}F_j=\frac{m}{h_j},\qquad
 Q=T^E F_j(u_i=K/T).
\]
The number \(E\) is an integer by \eqref{part9:eq:axis-exponents}, and \(Q\)
is polynomial. Restriction of \eqref{part9:eq:new-numerator} gives
\begin{equation}\label{part9:eq:other-face}
 g'|_{u_j=0}=\kappa_j\,\frac{Q^{h_j}}{K^{h_i}}.
\end{equation}
For each irreducible factor \(q\) of \(K\), the left side is not
divisible by \(q\): its leading \(T\)-coefficient is \(\kappa_i\).
Writing \(\ord_q\) for prime-factor multiplicity gives
\begin{equation}\label{part9:eq:exact-cancellation}
 h_j\ord_q(Q)=h_i\ord_q(K).
\end{equation}
Remove from \(Q\) every factor supported on \(K\), with its entire
multiplicity, and call the remaining polynomial \(Q_0\).
Equation \eqref{part9:eq:exact-cancellation} cancels every prime exponent
in the denominator of \eqref{part9:eq:other-face}. It follows that
\[
 g'|_{u_j=0}=\kappa_j'Q_0^{h_j},\qquad \kappa_j'\in k^\times.
\]
Convenience of \(g'\) excludes every coordinate factor of \(Q_0\).
The definition of LP mutation therefore identifies \(Q_0\), up to
a scalar, with \(F_j'\). Its irreducibility follows from preservation
of the LP seed axioms. All new faces have the required power form.
The width argument already proved then shows that the new
normalizations are again trivial. This completes the induction.

Finally, \eqref{part9:eq:D-change} makes \(D/\prod_j h_j\) invariant under
mutation. Its initial value is \(N\), so \(D=N\prod_jh_j\).
Substitution in \eqref{part9:eq:degree-mutation} gives the Vieta rule
in \eqref{part9:eq:hurwitz}.
\end{proof}

A useful form of \eqref{part9:eq:axis-exponents} is
\begin{equation}\label{part9:eq:bij}
 b_{ij}=a_j\prod_{\ell\ne i,j}h_\ell.
\end{equation}
Thus the integer data attached to any labelled word depend only on
the initial weights and the weighted degree.

\section{Valuations and the finite-generation obstruction}\label{part9:sec:valuations}

Continue over a field \(k\) in the branch \(a_i\geq2\).
Write \(w=(w_1,\ldots,w_n)\), and let \(e_1,\ldots,e_n\) be the
standard basis of \(\Z^n\).
For a Laurent polynomial \(f=\sum_\alpha c_\alpha x^\alpha\), its
Newton polytope is
\(\Newt(f)=\conv\{\alpha:c_\alpha\ne0\}\).
For \(v=(v_1,\ldots,v_n)\in\R^n\), the \emph{Gauss valuation} in the
initial coordinates is
\[
 \nu_v\!\left(\sum_\alpha c_\alpha x^\alpha\right)
     =\min_{c_\alpha\ne0}\langle\alpha,v\rangle.
\]
Set \(\nu_v(0)=+\infty\). It extends to the rational function field by
\(\nu_v(f/g)=\nu_v(f)-\nu_v(g)\) and is trivial on \(k^\times\).
The equality \(\nu_v(fg)=\nu_v(f)+\nu_v(g)\) follows because the
product of the terms of least weight is nonzero in the associated
graded polynomial domain.

\begin{lemma}\label{part9:lem:tropical}
For mutation at \(i\) in any seed,
\begin{equation}\label{part9:eq:tropical}
 \nu_v(u_i)+\nu_v(u_i')
       =\min_{j\ne i}b_{ij}\nu_v(u_j).
\end{equation}
Writing \(\delta_i=\nu_v(u_i)/d_i\), this becomes
\begin{equation}\label{part9:eq:normalized-min}
 d_i\delta_i+d_i'\delta_i'
       =(d_i+d_i')\min_{j\ne i}\delta_j.
\end{equation}
Replacing \(v\) by \(v+t(w_1,\ldots,w_n)\) replaces every normalized
value \(\delta_i\), in every seed, by \(\delta_i+t\).
\end{lemma}
\begin{proof}
First suppose that the coordinates of \(v\) are linearly independent
over \(\Q\). At a seed whose coordinate values are \(\Q\)-linearly
independent, distinct monomials in \(F_i\) have distinct values.
Positive weighted homogeneity and convenience give
\[
 \Newt(F_i)=\conv\{b_{ij}e_j:j\ne i\}.
\]
Consequently the least-value monomial is a unique pure-axis monomial,
and the exchange identity \(u_i u_i'=F_i\) gives
\eqref{part9:eq:tropical}. If the minimum is attained at \(j\), the
coordinate value vector changes by replacing its \(i\)-th entry with
\(-\nu_v(u_i)+b_{ij}\nu_v(u_j)\). This is an integral linear
transformation of determinant \(-1\); hence \(\Q\)-linear
independence persists. Induction proves \eqref{part9:eq:tropical} along
every finite word for these initial weights.

Each cluster variable is a Laurent polynomial in the initial seed.
Its Gauss value is therefore the minimum of finitely many real
linear functions of \(v\), and is continuous. Vectors with
\(\Q\)-linearly independent coordinates are dense. Thus
\eqref{part9:eq:tropical} holds for all \(v\), including weights for which
the minimum is attained more than once. The argument applies with
any seed as the initial chart.

By \eqref{part9:eq:axis-exponents} and \eqref{part9:eq:degree-mutation},
\[
 b_{ij}d_j=D/h_i=d_i+d_i'.
\]
Dividing \eqref{part9:eq:tropical} accordingly gives
\eqref{part9:eq:normalized-min}. Finally, a homogeneous Laurent expression
of degree \(d_i\) has every exponent \(\alpha\) satisfying
\(\langle\alpha,w\rangle=d_i\). Adding \(tw\) to \(v\) therefore
adds \(td_i\) to its value, which proves the translation assertion.
\end{proof}

\begin{proposition}\label{part9:prop:not-fg}
The algebra \(\A_k\) is not finitely generated over \(k\).
\end{proposition}
\begin{proof}
Use initial weights \(v=(0,\ldots,0,w_n)\). The initial normalized
values are \((0,\ldots,0,1)\).
Before slot \(n\) is first mutated, every new normalized value is
zero. Indeed, a mutated slot then has value zero, and among the
other slots at least one has value zero because \(n\geq3\).
At the first mutation of slot \(n\), equation
\eqref{part9:eq:normalized-min} produces a unique negative minimum.

Suppose a reduced continuation has just created a unique minimum
\(m<0\) in its last mutated slot. Its next mutation uses a different
slot \(i\), whose old value is strictly larger than \(m\).
The minimum of the other slots is \(m\), and
\begin{equation}\label{part9:eq:strict-minimum}
 \delta_i'=m+\frac{d_i}{d_i'}(m-\delta_i)<m.
\end{equation}
Thus every subsequent step in this reduced word creates a strictly
smaller unique minimum.

For \(r\geq0\), let \(B_r\) be the finite set of variables appearing in
fixed representatives of the seeds obtained by words of length at
most \(r\). Let \(M_r\) be the least normalized value of these
variables. We have \(M_0=0\) and \(M_1<0\).
For \(r\geq1\), choose a variable realizing \(M_r<0\).
Represent it along a reduced word and truncate that word at the
step where the variable was created. The reduction changes representatives
only by coefficient scalars, which have degree and valuation zero. Since its value is negative,
this step occurs at or after the first mutation of slot \(n\). At its creation
the variable is the unique minimum. Extend the word by one direction
different from its last direction. Formula \eqref{part9:eq:strict-minimum}
produces a variable with smaller normalized value in \(B_{r+1}\).
Hence
\[
 M_{r+1}<M_r\qquad(r\geq0).
\]

Now replace the initial weight vector by \(v-M_rw\).
Lemma~\ref{part9:lem:tropical} shows that its Gauss valuation is
nonnegative on every variable in \(B_r\), and negative on a variable
in \(B_{r+1}\). Its valuation ring therefore contains \(k[B_r]\)
and excludes that latter variable. Thus \(k[B_r]\ne\A_k\) for every \(r\).

Each finite set of elements of \(\A_k\) consists of polynomial
expressions in finitely many cluster variables, all contained in
some \(B_r\). Such a finite set cannot generate \(\A_k\).
This is the finite-ball separation argument of
\cite[Section 8, Lemma 8.1]{part9:BFZ}, with the positive weights supplied
by Theorem~\ref{part9:thm:faces}.
\end{proof}

\begin{proposition}\label{part9:prop:noetherian-integral}
The algebra \(\A_k\) is not Noetherian, and \(z\) is not integral over it.
\end{proposition}
\begin{proof}
Theorem~\ref{part9:thm:faces} makes every cluster variable homogeneous of
positive integer degree. Consequently
\[
 \A_k=\bigoplus_{d\geq0}(\A_k)_d,\qquad (\A_k)_0=k.
\]
The grading is the restriction of the weighted Laurent grading,
so homogeneous components of distinct degrees are independent.

Suppose \(\A_k\) were Noetherian. Its ideal
\(\A_{k,+}=\bigoplus_{d>0}(\A_k)_d\) would have finitely many
generators. Taking all their homogeneous components gives finitely
many homogeneous generators \(f_1,\ldots,f_m\) of the same ideal:
these components belong to the ideal, and their ideal contains
the original generators. If \(f\) is homogeneous of positive degree
\(d\), write \(f=\sum_j b_jf_j\) and take the component of degree \(d\).
The relevant component of \(b_j\) has degree \(d-\deg f_j<d\).
Induction on \(d\) proves that \(f\) lies in \(k[f_1,\ldots,f_m]\).
Thus \(\A_k\) would be finitely generated, contradicting
Proposition~\ref{part9:prop:not-fg}.

If \(z\) were integral over \(\A_k\), then
\(\U_k=\A_k[z]\) would be finite as an \(\A_k\)-module.
The ring \(\U_k\) is finitely generated over \(k\) by
Proposition~\ref{part9:prop:upper}. The Artin--Tate lemma then forces
\(\A_k\) to be finitely generated over \(k\)
\cite[Tag 00IS]{part9:Stacks}.

The Artin--Tate argument is as follows.
Choose finitely many algebra generators of \(\U_k\) over \(k\),
and module generators \(b_1,\ldots,b_m\) over \(\A_k\), including \(1\).
Express those algebra generators and every product \(b_i b_j\)
as \(\A_k\)-linear combinations of the \(b_\ell\).
Let \(A_0\subseteq\A_k\) be the \(k\)-algebra generated by the finitely
many coefficients in these expressions. The module
\(\sum_\ell A_0 b_\ell\) is a subalgebra containing all chosen algebra
generators of \(\U_k\), so it equals \(\U_k\).
Thus \(\U_k\) is finite over the Noetherian ring \(A_0\).
Its submodule \(\A_k\) is finite over \(A_0\), which makes \(\A_k\)
a finitely generated \(k\)-algebra. The contradiction proves the claim.
\end{proof}

\section{The linear boundary and the coefficient-ring dichotomy}\label{part9:sec:boundary}

\begin{lemma}\label{part9:lem:linear}
Let \(S\) be a Noetherian UFD and \(n\geq3\). Suppose
\[
 G=\gamma x_i+H,\qquad 0\ne\gamma\in S,
\]
where \(H\) is independent of \(x_i\), and suppose all coordinate
faces of \(G\) satisfy the assumptions of
Proposition~\ref{part9:prop:upper}. Then mutation at \(i\), followed by
any \(j\ne i\), produces \(z=G/P\), up to a unit of \(S\).
Consequently \(\A_S=\U_S=S[x_1,\ldots,x_n,z]\).
\end{lemma}
\begin{proof}
Here \(F_i=H\), and for \(j\ne i\) put
\(K_j=H|_{x_j=0}\ne0\). The other faces are
\(F_j=\gamma x_i+K_j\).
In the initial normalization test for \(H\), reduction modulo \(F_j\)
leaves \(K_j\). The latter has width zero in \(x_i\), whereas
\(F_j\) has width one. Hence the normalization of \(H\) is trivial,
and the first mutation gives
\[
 T=H/x_i.
\]
For \(j\ne i\), the exchange substitution is
\[
 \gamma K_j/T+K_j=K_j(T+\gamma)/T.
\]
All factors of \(K_j\) are removed. The monic polynomial \(T+\gamma\)
has no common factor with \(K_j\), so the new polynomial exchange
is \(F_j'=T+\gamma\), up to a unit of \(S\). The exchange in slot
\(i\) remains \(H\).

For \(k\ne i,j\), the exchanges \(F_j'\) and \(F_k'\) coincide and
are independent of \(x_k\); the normalization exponent is exactly
one. In direction \(i\), substitution \(T=H/t\) gives
\(H/t+\gamma\). The nonconstant irreducible \(H\) divides no
nonzero coefficient \(\gamma\), so this exponent is zero.
Thus representatives can be chosen with
\[
 \widehat F_j'=\frac{T+\gamma}{\prod_{k\ne i,j}x_k},\qquad
 x_j'=\frac{T+\gamma}{\prod_{k\ne i}x_k}
      =\frac{\gamma x_i+H}{P}=z.
\]
All generators of the upper ring in Proposition~\ref{part9:prop:upper}
are therefore cluster variables, proving equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{part9:thm:main}]
The upper presentation, factoriality, units and equality
\(\U_S=\A_S[z]\) follow from Proposition~\ref{part9:prop:upper}.
If \(a_i=1\), then \(w_i=N\). Positive weighted homogeneity forces
\[
 G=\gamma x_i+H,\qquad 0\ne\gamma\in S,
\]
with \(H\) independent of \(x_i\).
Lemma~\ref{part9:lem:linear} gives \(\A_S=\U_S\), which is finitely generated as an
\(S\)-algebra and is Noetherian.

Suppose instead that all \(a_i\geq2\), and put \(K=\Frac(S)\).
All initial faces are nonconstant irreducible polynomials, so
Lemma~\ref{part9:lem:basechange} applies:
\(K\otimes_S\A_S=\A_K\).
The same \(G\) is convenient and weighted homogeneous over \(K\);
Gauss's lemma preserves all face irreducibilities.
Propositions~\ref{part9:prop:not-fg} and \ref{part9:prop:noetherian-integral}
show that \(\A_K\) is neither finitely generated over \(K\) nor
Noetherian, and that \(z\) is not integral over \(\A_K\).

Finite generation of \(\A_S\) over \(S\) would persist after
localizing the coefficients, contradicting the first conclusion.
Noetherianity of \(\A_S\) would persist under the same localization,
contradicting the second. A monic equation for \(z\) over \(\A_S\)
would remain a monic equation over \(\A_K\), contradicting the third.
Since \(\U_S\) is finitely generated over \(S\), the inclusion
\(\A_S\subseteq\U_S\) is strict. The two cases exhaust the positive
integers \(a_i\), proving all the equivalences.
\end{proof}

\begin{proposition}\label{part9:prop:singular-axis}
Let \(k\) be a field and suppose that every \(a_i\ge2\).
Every point of the line
\[
 C=\Spec\bigl(\U_k/(x_1,\ldots,x_n)\bigr)\subseteq\Spec\U_k
\]
has a nonregular local ring. Its embedding dimension is one greater
than its Krull dimension.
\end{proposition}
\begin{proof}
Put \(B=k[x_1,\ldots,x_n,Z]\), \(I=(x_1,\ldots,x_n)\), and
\(H=ZP-G\). Since \(w_i<N\) for all \(i\), weighted homogeneity
excludes constant and linear terms from \(G\). Thus \(H\in I^2\),
and \(B/(I,H)=k[Z]\).
Let \(\mathfrak p\supseteq I\) be a prime of \(B\), and let
\(\mathfrak m\) and \(\kappa\) be the maximal ideal and residue
field of \(B_{\mathfrak p}\). This is a regular local ring \cite[Tag~00OQ]{part9:Stacks}, so
\[
 \dim_\kappa\mathfrak m/\mathfrak m^2=\dim B_{\mathfrak p}.
\]
The nonzero element \(H\in\mathfrak m^2\) is a nonzerodivisor.
Its quotient lowers the Krull dimension by one \cite[Tag~00KW]{part9:Stacks}, whereas the
quotient maximal ideal \(\mathfrak n\) satisfies
\[
 \mathfrak n/\mathfrak n^2
 \cong\mathfrak m/(\mathfrak m^2+(H))
 =\mathfrak m/\mathfrak m^2.
\]
The embedding dimension, defined as
\(\dim_\kappa\mathfrak n/\mathfrak n^2\), is therefore one greater
than the Krull dimension.
\end{proof}

\begin{remark}
Over a field \(k\), suppose \(c\ge0\).
Then \(N\ge\sum_iw_i>w_j\) for every \(j\), so each \(a_j\ge2\).
At a seed \(s\) with coordinates \(u_1,\ldots,u_n\), put
\(d=(\deg u_1,\ldots,\deg u_n)\).
Theorem~\ref{part9:thm:faces} gives \(d_i>0\).
Let \(\supp_s(f)\) be the set of exponents with nonzero coefficient
in the Laurent expansion of \(f\) at \(s\). Then
\[
 \supp_s(f)\subseteq
 \{\alpha\in\Z^n:\langle\alpha,d\rangle\ge0\}
 \qquad(f\in\U_k).
\]
Indeed, \(\U_k=k[x_1,\ldots,x_n,z]\), with
\(\deg x_i=w_i>0\) and \(\deg z=c\ge0\).
Every monomial in these generators has nonnegative degree.
In the seed \(s\), homogeneity forces each of its Laurent exponents
\(\alpha\) to have that same degree \(\langle\alpha,d\rangle\).
Adding Laurent polynomials can only remove exponents.
Since every \(d_i>0\), no exponent negative in all coordinates occurs.
\end{remark}

\section{Rank-three patterns}\label{part9:sec:rank-three}

\begin{proposition}\label{part9:prop:rank-three}
Let \(k\) be algebraically closed and let \(n=3\).
Under the hypotheses of Theorem~\ref{part9:thm:main},
\[
 \gcd(a_i,a_j)=1\quad(i\ne j),\qquad
 G=\gamma_1x_1^{a_1}+\gamma_2x_2^{a_2}+\gamma_3x_3^{a_3},
 \qquad \gamma_i\in k^\times.
\]
Conversely, these conditions give irreducible coordinate faces.
In particular, \(N\ne w_1+w_2+w_3\).
\end{proposition}
\begin{proof}
Fix distinct \(j,\ell\), and write
\[
 b=\gcd(a_j,a_{\ell}),\qquad a_j=bp,\qquad a_{\ell}=bq,
 \qquad \gcd(p,q)=1.
\]
Every monomial \(x_j^r x_{\ell}^s\) of the remaining coordinate face satisfies
\[
 \frac r{a_j}+\frac s{a_{\ell}}=1,\qquad qr+ps=bpq.
\]
Reduction modulo \(p\) and \(q\) gives \(p\mid r\) and \(q\mid s\).
Thus the face is \(H(x_j^p,x_{\ell}^q)\), where \(H\) is a homogeneous
binary form of ordinary degree \(b\), with nonzero pure-power
coefficients. Over \(k\), it is a product of \(b\) nonconstant
linear forms, counted with multiplicity. Each factor remains
nonconstant after substitution. Irreducibility gives \(b=1\).

Put \(L=a_1a_2a_3\). For any monomial \(x^\alpha\) of \(G\),
\[
 \sum_{i=1}^3\alpha_i\frac{L}{a_i}=L.
\]
If \(a_i>1\), reduction modulo \(a_i\) and
\(\gcd(a_i,L/a_i)=1\) give \(a_i\mid\alpha_i\).
This divisibility also holds when \(a_i=1\).
Writing \(\alpha_i=a_it_i\), we obtain nonnegative integers
\(t_i\) with \(t_1+t_2+t_3=1\). These give exactly the stated
pure powers.

Conversely, a binomial with coprime positive exponents has primitive
exponent difference. A unimodular change of Laurent monomials takes it
to a unit times \(t+\lambda\), with \(\lambda\ne0\).
Its Laurent quotient is a Laurent polynomial domain, so the binomial
is prime there. A polynomial factor becoming a Laurent unit is a
coordinate monomial times a scalar. Since no coordinate divides the
binomial, this proves irreducibility in the polynomial ring.

If \(N=w_1+w_2+w_3\), then \(\sum_i1/a_i=1\).
An exponent one makes the left side greater than one.
Otherwise multiply by \(L\) and reduce modulo \(a_i\);
the result \(a_i\mid L/a_i\) contradicts pairwise coprimality.
\end{proof}

\begin{proposition}\label{part9:prop:rank-three-strings}
Under the hypotheses of Theorem~\ref{part9:thm:main} over a field \(k\),
suppose \(n=3\), every \(a_i\ge2\), and the coefficients of the
three pure powers in \(G\) are one.
At a seed, let \(h\) be the integer vector in Theorem~\ref{part9:thm:faces}.
For \(\{i,j,\ell\}=\{1,2,3\}\), put
\[
 r_i=\gcd(a_j,a_{\ell}),\qquad
 B(h)=
 \begin{pmatrix}
 0&a_1h_3&-a_1h_2\\
 -a_2h_3&0&a_2h_1\\
 a_3h_2&-a_3h_1&0
 \end{pmatrix}.
\]
There are representatives of every reachable LP seed with the following
description. Associate to such a seed the matrix \(\varepsilon B(h)\),
where \(\varepsilon\in\{1,-1\}\). Its exchanges have coefficient strings
\[
 F_i=\sum_{s=0}^{r_i}\rho_{i,s}
       \prod_{p=1}^3
       u_p^{s[\beta_{p i}]_+
                    +(r_i-s)[-\beta_{p i}]_+},
 \qquad
 \beta_{p i}=\frac{\varepsilon B(h)_{p i}}{r_i},
 \qquad \rho_{i,0}=\rho_{i,r_i}=1,
\]
where \(\rho_{i,s}\in k\) and \([b]_+=\max(b,0)\).
Mutation at \(i\) gives
\[
 \begin{aligned}
 h_i'&=a_i h_jh_{\ell}-h_i,
 &\varepsilon'&=-\varepsilon,\\
 \rho'_{i,s}&=\rho_{i,r_i-s},
 &\rho'_{j,s}&=\rho_{j,s}\quad(j\ne i).
 \end{aligned}
\]
The matrix \(\varepsilon B(h)\) undergoes ordinary matrix mutation.
These are the coefficient-string formulas of
\cite[Definition~2.2]{part9:BCDX}.
\end{proposition}
\begin{proof}
Theorem~\ref{part9:thm:faces} supplies positive integral \(h_i\) and the
endpoint exponents \(a_jh_{\ell},a_{\ell}h_j\) of \(F_i\).
The recurrence preserves
\[
 \gcd(h_i,h_j)=1\quad(i\ne j),\qquad \gcd(h_i,a_i)=1:
\]
mutation at \(i\) negates \(h_i\) modulo \(h_j\) and modulo \(a_i\);
the other entries are fixed. These assertions hold initially.
Write \(a_j=r_ip\), \(a_{\ell}=r_iq\), with \(\gcd(p,q)=1\).
A prime dividing both \(ph_{\ell}\) and \(qh_j\) would divide one of
the pairs \((p,q),(p,h_j),(h_{\ell},q),(h_{\ell},h_j)\).
All four are coprime. Hence
\[
 \gcd(a_jh_{\ell},a_{\ell}h_j)=r_i.
\]
The integer points on the exchange segment therefore have the
exponents in the displayed coefficient-string formula. Some
intermediate coefficients may be zero.

We prove preservation of the endpoint coefficients and compute the
remaining coefficients directly. For mutation at \(i\), set \(T=F_i/u_i\);
normalization is trivial by Theorem~\ref{part9:thm:faces}.
For another slot \(j\), let \(\ell\) be the third index and put \(r=r_j\).
Choose the orientation of its string so that
\[
 F_j=\sum_{s=0}^{r}c_s
     u_i^{(a_i h_{\ell}/r)s}
     u_{\ell}^{(a_{\ell} h_i/r)(r-s)},\qquad c_0=c_r=1.
\]
The specialized exchange is \(K=u_{\ell}^{a_{\ell}h_j}\). Substitution gives
\begin{align*}
 T^{a_i h_{\ell}}F_j(u_i=K/T)
 &=\sum_{s=0}^{r}c_s
   u_{\ell}^{a_i a_{\ell}h_jh_{\ell}s/r+(a_{\ell}h_i/r)(r-s)}
   T^{(a_i h_{\ell}/r)(r-s)}\\
 &=u_{\ell}^{a_{\ell}h_i}
   \sum_{s=0}^{r}c_s
   u_{\ell}^{(a_{\ell}h_i'/r)s}T^{(a_i h_{\ell}/r)(r-s)}.
\end{align*}
The inner sum has a nonzero pure power of both variables because
\(h_i'>0\). Thus the full factor supported on \(K\) is exactly
\(u_{\ell}^{a_{\ell}h_i}\), and removing it leaves endpoint coefficients one.
The exchange in slot \(i\) stays fixed. This proves the induction
on endpoint coefficients.

The matrix \(B(h)\) is skew-symmetrized by
\(\operatorname{diag}(w_1,w_2,w_3)\), since \(w_i a_i=N\).
For a matrix \(B=(B_{pq})\), ordinary mutation \(B'=\mu_iB\) is
\[
 B'_{pq}=
 \begin{cases}
 -B_{pq},&p=i\text{ or }q=i,\\
 B_{pq}+[B_{pi}]_+[B_{iq}]_+
              -[-B_{pi}]_+[-B_{iq}]_+,&p,q\ne i.
 \end{cases}
\]
At slot \(1\), the nonincident entries of \(B(h)\) become
\[
 B_{23}'=a_2h_1-a_1a_2h_2h_3=-a_2h_1',
 \qquad B_{32}'=a_3h_1'.
\]
The incident entries change sign. Cyclic permutation proves
\(\mu_iB(h)=-B(h')\) for every \(i\); also
\(\mu_i(-B)=-\mu_i(B)\).

For an unmutated slot \(j\), this change of the column orientation
turns the inner sum in the substitution identity into the new
string with the same coefficients \(\rho_{j,s}\).
The opposite initial orientation replaces \(s\) by \(r-s\) throughout
that identity and gives the same conclusion.
In the mutated slot the column changes sign and the exchange stays
fixed, so its coefficient string reverses. This proves all formulas.
\end{proof}

\begin{corollary}\label{part9:prop:rank-three-cluster}
Over an algebraically closed field, the nonlinear rank-three family
is, after rescaling coordinates, the coefficient-free ordinary cluster
pattern with initial matrix \(B(1,1,1)\). Every reachable matrix is cyclic.
\end{corollary}
\begin{proof}
Proposition~\ref{part9:prop:rank-three} gives a diagonal \(G\) and pairwise
coprime \(a_i\). Choose an \(a_i\)-th root of each \(\gamma_i\)
and rescale \(x_i\), making all three pure-power coefficients one.
Then \(r_i=1\) in Proposition~\ref{part9:prop:rank-three-strings}, so
\[
 F_i=u_j^{a_jh_{\ell}}+u_{\ell}^{a_{\ell}h_j},
 \qquad \{i,j,\ell\}=\{1,2,3\}.
\]
These are the coefficient-free exchanges for \(\pm B(h)\).
Their matrices and the actual LP exchanges mutate by the stated
ordinary rules. Positivity of all \(h_i\) makes each matrix a
directed three-cycle.
\end{proof}

In characteristic zero this is the cyclic case of
\cite[Theorem~1.24 and Section~8]{part9:BFZ}: its coefficient-trivial
finite-ball valuations give the obstruction over the coefficient field.
Section~\ref{part9:sec:valuations} supplies the corresponding proof in
arbitrary characteristic and rank.

\section{Exchange complexes and Newton polytopes}\label{part9:sec:complex}

We use the nonlinear branch of Theorem~\ref{part9:thm:main}.
A normalized seed is considered in the fixed rational function field,
up to simultaneous reordering and multiplication of its variables
and exchanges by coefficient units, with their associations retained.
Edges record single mutations. Cluster variables are considered up
to coefficient units. The cluster complex has these classes as
vertices and the finite subsets of individual clusters as its faces.
For the statements below one may pass from \(S\) to \(K=\Frac(S)\);
the no-return argument even excludes reappearance up to \(K^\times\).

\begin{theorem}\label{part9:thm:tree}
The normalized exchange graph is the \(n\)-regular tree. Its cluster
complex is a flag complex and is isomorphic to the Coxeter complex of
\[
 W=\langle s_1,\ldots,s_n\mid s_i^2=1\rangle
   \cong C_2*\cdots*C_2.
\]
\end{theorem}
\begin{proof}
Start at any seed and give one coordinate normalized value one and
all others value zero, using its positive degree vector to define
the corresponding Gauss valuation.
Before that coordinate is removed, all new values are zero.
Once it is removed, equation \eqref{part9:eq:normalized-min} creates a
unique negative minimum. Along every reduced continuation,
\eqref{part9:eq:strict-minimum} makes the new value strictly smaller.
The removed variable retains positive valuation as an element of the
fixed field, so it cannot reappear in any slot, even up to a scalar.

For any nonempty reduced mutation word, apply this argument to its
first mutated coordinate. The final cluster contains a negative-valued
variable, while the initial cluster has only nonnegative valuations.
It cannot be the initial cluster, even after reordering or multiplication
by scalars. There is therefore no reduced closed path. Mutations are
involutive, and distinct mutation directions give distinct neighbors
by the same valuation test. The graph is the \(n\)-regular tree.

Retain the slot colors on this tree. A variable in slot \(i\) persists
along each edge of another color. On crossing an edge of color \(i\),
the no-return argument shows that it cannot reappear in the component
beyond that edge. Its carrier, the set of seeds containing it, is
therefore exactly one connected component obtained by deleting all
edges of color \(i\).

A finite family of pairwise intersecting subtrees
of a tree has nonempty total intersection. Root the tree and choose
a subtree whose nearest vertex to the root is furthest from the root.
If \(v\) is that vertex, intersection with any other subtree provides
a vertex \(p\) in both. The path from the root to \(p\) contains both
nearest vertices; the one for the other subtree occurs no later than
\(v\). That subtree contains the segment from its nearest vertex to
\(p\), hence contains \(v\). Thus \(v\) belongs to every subtree.
Applying this fact to carriers proves that every finite pairwise
compatible set of variables is contained in a cluster. The complex
is flag.

The colored tree is the Cayley graph of \(W\). Deleting the edges
of color \(i\) leaves the left cosets \(\sigma W_{I\setminus\{i\}}\),
where \(I=\{1,\ldots,n\}\) and
\(W_{I\setminus\{i\}}=\langle s_j:j\ne i\rangle\).
Here edges correspond to right multiplication by a generator.
The intersections of these cosets encode the clusters just described. This is the coset definition of the Coxeter complex of \(W\).
\end{proof}

For a current cluster variable \(u_i\), write
\(N_i=\Newt_x(u_i)\), using the original coordinates.

\begin{theorem}\label{part9:thm:newton}
Under mutation at \(i\),
\begin{equation}\label{part9:eq:newton-recursion}
 N_i+N_i'=\conv\bigcup_{j\ne i}b_{ij}N_j,\qquad
 b_{ij}=a_j\prod_{\ell\ne i,j}h_\ell.
\end{equation}
For a fixed labelled mutation word, the Newton polytope of each
cluster variable is independent of the coefficients of \(G\),
among polynomials satisfying the stated hypotheses with the same
weights and degree.
\end{theorem}
\begin{proof}
The minimum support function of \(N_i\) at \(v\) is \(\nu_v(u_i)\).
The minimum support function of a Minkowski sum is the sum of the
support functions, while that of the convex hull of a union is their
minimum. Equation \eqref{part9:eq:tropical}, valid for every real \(v\),
therefore gives \eqref{part9:eq:newton-recursion}, since support functions
determine compact convex polytopes.
Initially \(N_i=\{e_i\}\). The integers \(h_i\) and \(b_{ij}\) are
determined by the labelled word and the weights through
\eqref{part9:eq:hurwitz} and \eqref{part9:eq:bij}.
At each step \eqref{part9:eq:tropical} determines the support function
of the new polytope by subtraction of the old one.
Induction proves coefficient independence.
\end{proof}

\section{Degree-zero tori and Fano simplices}\label{part9:sec:fano}

In this section the coefficient ring is a field \(k\), and
\[
 N=\sum_iw_i.
\]
Every \(w_i<N\), so all pure-power exponents \(a_i\) are at least two.
Dividing the weights and \(N\) by their common divisor, we take
\(\gcd(w_1,\ldots,w_n)=1\). This leaves the exponents \(a_i\), the
integers \(h_i\), and all degree-zero lattices unchanged.
At a seed \(s\), Theorem~\ref{part9:thm:faces} gives
\[
 \begin{gathered}
 h=(h_1,\ldots,h_n),\qquad d_i=w_ih_i,\qquad
 D=\sum_iw_ih_i^2=N\prod_i h_i,\\
 m_i=\frac{D}{d_i},\qquad
 z=\frac{g(u)}{u^h},\qquad u^h=\prod_i u_i^{h_i}.
 \end{gathered}
\]
Define the lattice and the vertices
\begin{equation}\label{part9:eq:fano-lattice}
 \Lambda_s=\{\alpha\in\Z^n:\textstyle\sum_i d_i\alpha_i=0\},
 \qquad v_i=m_ie_i-h.
\end{equation}
The group algebra \(k[\Lambda_s]\) is the ring of Laurent polynomials
of degree zero on the seed torus. Its monomial with exponent \(\alpha\)
is denoted by \(\chi^\alpha\).
A \emph{Fano simplex} in a lattice is a full-dimensional lattice
simplex whose vertices are primitive and whose strict interior contains
the origin. Its \emph{multiplicity} is the index of the lattice generated
by its vertices in the ambient lattice.

\begin{theorem}\label{part9:thm:fano}
At every seed,
\[
 P_s=\Newt_s(z)=\conv(v_1,\ldots,v_n)
\]
is a Fano simplex in \(\Lambda_s\). The primitive functional \(\alpha\mapsto\alpha_i\) takes the value
\(-h_i\) on the facet opposite \(v_i\), whose lattice distance is \(h_i\). LP mutation induces an algebraic
mutation of \(z\) on the degree-zero tori and a combinatorial mutation
of these simplices. Their multiplicities are
\begin{equation}\label{part9:eq:fano-index}
 \mult(P_s)
 =\frac{D^{n-2}}{\prod_i d_i}
 =\frac{N^{n-2}}{\prod_i w_i}
   \left(\prod_i h_i\right)^{n-3}.
\end{equation}
Under mutation at \(i\), the ratio of the new multiplicity to the old
one is \((h_i'/h_i)^{n-3}\).
\end{theorem}

\begin{proof}
We first establish the lattice assertions. The quotient
\(\Z^n/\Lambda_s\) is the image of the homomorphism
\(\alpha\mapsto\sum_i d_i\alpha_i\) into \(\Z\). It is torsion-free,
so \(\Lambda_s\) is saturated and has rank \(n-1\).
Every exponent of \(g\) lies in the simplex with vertices \(m_ie_i\),
because its coordinates are nonnegative and its weighted degree is
\(D\). Convenience supplies each of those vertices. Subtracting \(h\)
gives the asserted Newton simplex, and
\(\sum_jd_j(v_i)_j=D-\sum_jw_jh_j^2=0\) places it in \(\Lambda_s\).
If \(\sum_i t_i=0\) and \(\sum_i t_iv_i=0\), then
\(\sum_i t_im_ie_i=0\), whence each \(t_i=0\). Thus its vertices are
affinely independent. Put \(\lambda_i=w_ih_i^2\). Directly,
\[
 \sum_i\lambda_i=D,\qquad
 \sum_i\lambda_iv_i
 =\sum_i w_ih_i^2m_ie_i-Dh=0.
\]
These positive coefficients place the origin in the strict interior.

The entries of \(h\) are pairwise coprime. Indeed, initially they are
all one, and the recurrence
\(h_i'=a_i\prod_{j\ne i}h_j-h_i\) gives
\(h_i'\equiv-h_i\pmod {h_j}\) for \(j\ne i\).
It also gives \(\gcd(h_i,a_i)=1\) at every seed: mutation at \(i\)
negates \(h_i\) modulo \(a_i\), and other mutations leave \(h_i\)
unchanged. Since
\[
 m_i=a_i\prod_{j\ne i}h_j,
\]
we obtain \(\gcd(h_i,m_i)=1\).
The coordinates of \(v_i\) away from position \(i\) are \(-h_j\).
There are at least two of these coordinates, and any two are coprime.
Hence \(v_i\) is primitive in \(\Z^n\), and therefore in \(\Lambda_s\).
Define the integral functional \(\ell_i:\Lambda_s\to\Z\) by
\(\ell_i(\alpha)=\alpha_i\). It takes the values \(-h_i\) on the
opposite facet and \(m_i-h_i=h_i'\) on \(v_i\).
The two values are coprime, so an integral combination of vertices has
\(\ell_i\)-value one. Thus \(\ell_i\) is primitive, and the facet has
lattice distance \(h_i\) from the origin.

Fix \(j\ne i\), and set
\begin{equation}\label{part9:eq:fano-factor}
 q_i=\frac{F_i}{u_j^{b_{ij}}},\qquad Q_i=\Newt(q_i).
\end{equation}
The exchange polynomial has degree \(D/h_i\), and
\(b_{ij}d_j=D/h_i\). It does not involve \(u_i\). Consequently
\(q_i\in k[\ker\ell_i]\).
Its Newton vertices are
\[
 b_{i\ell}e_\ell-b_{ij}e_j\qquad(\ell\ne i).
\]
As \(h_i b_{i\ell}=m_\ell\), the facet opposite \(v_i\) is precisely
\begin{equation}\label{part9:eq:fano-facet}
 v_j+h_iQ_i.
\end{equation}

The algebraic mutation with factor \(q_i\) is the automorphism of
\(\Frac(k[\Lambda_s])\) given by
\begin{equation}\label{part9:eq:fano-algebraic}
 \chi^\alpha\longmapsto
 \chi^\alpha q_i^{\ell_i(\alpha)}.
\end{equation}
It fixes \(q_i\), since every exponent of \(q_i\) has height zero;
changing the sign of the exponent of \(q_i\) therefore gives its
inverse. The same formula with exponent \(\alpha_i\) extends it to
\(k(u_1,\ldots,u_n)\). Let \(s'\) be the seed obtained by mutation
at \(i\), and let
\(T=u_i'\). The integral map
\begin{equation}\label{part9:eq:fano-monomial}
 J\alpha=\alpha-2\alpha_i e_i+b_{ij}\alpha_i e_j
\end{equation}
has determinant \(-1\). Regard \(d=(d_1,\ldots,d_n)\) and
\(d'=(d_1',\ldots,d_n')\) as row vectors. The identity
\(b_{ij}d_j=d_i+d_i'\) gives \(d'J=d\), so it restricts to an
isomorphism \(\Lambda_s\longrightarrow\Lambda_{s'}\).
Applying \(J\) after \eqref{part9:eq:fano-algebraic} sends the coordinate
\(u_i\) to
\[
 q_i\frac{u_j^{b_{ij}}}{T}=\frac{F_i}{T}
\]
and fixes the other coordinates. This is exactly the LP substitution.

We verify the Laurent divisibility required for algebraic mutation.
Choose \(e\in\Lambda_s\) with \(\ell_i(e)=1\), and put
\(t=\chi^e\). The decomposition
\(\alpha=(\alpha-\ell_i(\alpha)e)+\ell_i(\alpha)e\) gives
\[
 k[\Lambda_s]
 =k[\ker\ell_i][t^{\pm1}],\qquad
 z=\sum_r C_rt^r.
\]
The transformation \eqref{part9:eq:fano-algebraic} gives
\(\sum_r C_rq_i^rt^r\). Its image under \(J\) is the Laurent
expression of \(z\) in the new seed, so the transformed expression
belongs to \(k[\Lambda_s]\). Uniqueness of coefficients in the displayed
Laurent polynomial ring yields
\(C_rq_i^r\in k[\ker\ell_i]\) for each \(r\). For
\(r<0\), this means \(q_i^{-r}\mid C_r\).

We next compute the combinatorial mutation in the convention of
\cite[Definition~5]{part9:ACGK}. For an integer \(r\), write
\[
 P_{s,r}=\conv\{v\in P_s\cap\Lambda_s:\ell_i(v)=r\}.
\]
An empty set of lattice points gives an empty slice. A lattice polytope
\(Q_i\) at height zero is a mutation factor when, for each negative
integer height \(r\), there is a possibly empty lattice polytope \(G_r\)
satisfying, with \(\operatorname{vert}(P_s)\) denoting the vertex set,
\[
 \{v\in\operatorname{vert}(P_s):\ell_i(v)=r\}
 \subseteq G_r+(-r)Q_i\subseteq P_{s,r}.
\]
The vertices of
\(P_s\) have only the heights \(-h_i\) and \(h_i'\). For the negative
heights choose the residual polytope \(\{v_j\}\) at \(-h_i\), and the
empty polytope at every intermediate negative height. Equation
\eqref{part9:eq:fano-facet} verifies the factor condition: adding \(h_iQ_i\)
to the first residual polytope gives the entire lower facet, while
there are no vertices at the intermediate negative heights. With
these choices the combinatorial mutation is
\begin{equation}\label{part9:eq:fano-mut-definition}
 \conv\left(\{v_j\}\ \cup
       \bigcup_{r=0}^{h_i'}(P_{s,r}+rQ_i)\right).
\end{equation}

Since \(m_i=h_i+h_i'\), the real slice of
\(P_s=\conv(v_i,v_j+h_iQ_i)\) at height
\(-h_i\leq r\leq h_i'\) equals
\[
 \frac{r+h_i}{m_i}v_i+
 \frac{h_i'-r}{m_i}v_j+
 \frac{h_i(h_i'-r)}{m_i}Q_i.
\]
For \(r\geq0\), adding \(rQ_i\) changes the last coefficient to
\[
 \frac{h_i(h_i'-r)}{m_i}+r
 =\frac{h_i'(r+h_i)}{m_i}.
\]
The resulting set is the height-\(r\) slice of
\(\conv(v_j,v_i+h_i'Q_i)\). Each lattice slice \(P_{s,r}\) is
contained in the corresponding real slice, so
\eqref{part9:eq:fano-mut-definition} is contained in this simplex. Conversely,
\eqref{part9:eq:fano-mut-definition} contains \(v_j\); its top slice supplies
\(v_i+h_i'Q_i\). Taking convex hulls proves
\begin{equation}\label{part9:eq:fano-mut-simplex}
 \operatorname{mut}_{\ell_i}(P_s,Q_i)
 =\conv(v_j,v_i+h_i'Q_i).
\end{equation}
Here \(m_i'=m_i\), and direct substitution in
\eqref{part9:eq:fano-monomial} gives
\[
 Jv_j=m_i'e_i-h',
\]
and, for every \(\ell\ne i\),
\[
 J\bigl(v_i+h_i'(b_{i\ell}e_\ell-b_{ij}e_j)\bigr)
 =m_\ell'e_\ell-h',\qquad
 m_\ell'=h_i'b_{i\ell}.
\]
These are the vertices of \(P_{s'}\). Thus
\(P_{s'}=J\operatorname{mut}_{\ell_i}(P_s,Q_i)\), proving compatibility
with the actual seed mutation.

It remains to compute the index. Since \(d_j\mid D/h_i\) for
\(j\ne i\), the formula \(d_i'=D/h_i-d_i\) implies
\[
 \gcd(d_i',d_1,\ldots,\widehat d_i,\ldots,d_n)
 =\gcd(d_1,\ldots,d_n).
\]
The initial gcd is \(\gcd(w)=1\), so \(\gcd(d)=1\) at every seed.
A prime dividing every \(\lambda_i=w_ih_i^2\) would divide every
\(d_i=w_ih_i\). Hence \(\gcd(\lambda_1,\ldots,\lambda_n)=1\).

Let
\[
 M=\operatorname{diag}(m_1,\ldots,m_n),\qquad
 V=M-h\mathbf1^t.
\]
Here \(h\) and \(\mathbf1\) are column vectors, and every entry
of \(\mathbf1\) is one.
The columns of \(V\) are the vertices \(v_i\). Their rational span is
\(\ker(d:\Q^n\to\Q)\), and the saturation of their integral span is
therefore \(\Lambda_s\). Moreover
\(\mathbf1^tM^{-1}h=\sum_i d_ih_i/D=1\).
Let \(\tau\) be an indeterminate. Working over \(\Q(\tau)\), multilinearity of the determinant gives
\(\det(M-\tau h\mathbf1^t)=\det(M)(1-\tau)\): terms using two columns
of the rank-one matrix vanish. For \(\tau\ne1\), direct multiplication
verifies
\[
 (M-\tau h\mathbf1^t)^{-1}
 =M^{-1}+\frac{\tau}{1-\tau}M^{-1}h\mathbf1^tM^{-1}.
\]
Multiplying by the determinant and then setting \(\tau=1\) yields
\[
 \adj(V)=\det(M)(M^{-1}h)(\mathbf1^tM^{-1}).
\]
Since \(h_\ell/m_\ell=\lambda_\ell/D\) and \(1/m_r=d_r/D\), the
\((r,\ell)\)-cofactor of \(V\) is
\begin{equation}\label{part9:eq:fano-cofactor}
 \frac{\prod_i m_i}{D^2}\,d_r\lambda_\ell.
\end{equation}
The integers \(d_r\lambda_\ell\), as \(r,\ell\) vary, have gcd one.
Indeed, Bezout combinations for the \(d_r\)'s and for the
\(\lambda_\ell\)'s multiply to a Bezout combination for these products.
Thus \eqref{part9:eq:fano-cofactor} shows that
\(\prod_i m_i/D^2\) is an integer and is the gcd of the maximal
minors of \(V\).

For an integral matrix of rank \(n-1\), that gcd is the index of its
image in its saturation. To see this, use unimodular row and column
operations to put it in Smith normal form with nonzero diagonal
entries \(s_1,\ldots,s_{n-1}\). Such operations preserve both the
index and the gcd of maximal minors. In this form both are
\(\prod_{r=1}^{n-1}|s_r|\). It follows that
\[
 [\Lambda_s:\textstyle\sum_i\Z v_i]
 =\frac{\prod_i m_i}{D^2}
 =\frac{D^{n-2}}{\prod_i d_i}.
\]
Substituting \(D=N\prod_i h_i\) and \(d_i=w_ih_i\) gives
\eqref{part9:eq:fano-index}. Only \(h_i\) changes in a mutation, giving
the stated ratio, in agreement with the general simplex mutation formula
of \cite[Theorem~4.6]{part9:CGKN}.
\end{proof}

\begin{remark}
For unnormalized initial weights, retain
\(d_i=w_i h_i\), \(D=N\prod_i h_i\), and put
\(g_0=\gcd(w_1,\ldots,w_n)\).
The scaled data \(w/g_0,N/g_0,d/g_0,D/g_0\) give the same
lattice \(\Lambda_s\), integers \(h_i,m_i\), and simplex.
Applying \eqref{part9:eq:fano-index} to those scaled data gives
\[
 \mult(P_s)=g_0^2\frac{D^{n-2}}{\prod_i d_i}.
\]
\end{remark}

\begin{corollary}\label{part9:cor:period}
For a seed \(s\), let \(\CT_s\) denote the coefficient of the zero
exponent in \(k[\Lambda_s]\). The formal series
\[
 \Pi_z(q)=\sum_{r\ge0}\CT_s(z^r)q^r\in k[[q]]
\]
is independent of \(s\).
If \(G=\sum_i\gamma_i x_i^{a_i}\), then, for primitive weights,
\begin{equation}\label{part9:eq:diagonal-period}
 \Pi_z(q)=
 \sum_{b\ge0}
 \binom{Nb}{w_1b,\ldots,w_nb}
 \left(\prod_i\gamma_i^{w_ib}\right)q^{Nb}.
\end{equation}
The multinomial coefficient is an integer mapped to \(k\).
\end{corollary}
\begin{proof}
Consider mutation at \(i\). With the notation of
\eqref{part9:eq:fano-algebraic}, choose \(e\in\Lambda_s\) with
\(\ell_i(e)=1\) and write \(\tau=\chi^e\). Then
\[
 \Lambda_s=\ker\ell_i\oplus\Z e,\qquad
 z^r=\sum_m C_m\tau^m,\qquad C_m\in k[\ker\ell_i].
\]
The algebraic mutation sends this to
\(\sum_m C_m q_i^m\tau^m\).
It is Laurent, since its image under \(J\) is the \(r\)-th power of
the Laurent expression of \(z\) at the new seed.
The terms with \(m\ne0\) have nonzero height and cannot contribute
to the coefficient of the zero exponent. The height-zero coefficient
remains \(C_0\). Its own constant term is therefore unchanged.
The lattice isomorphism \(J\) preserves zero and is injective,
so it also preserves constant terms.
Iteration proves the seed independence. Multiplication of a seed
coordinate by a coefficient unit preserves the zero-exponent
coefficient as well.
This is the constant-term form of period invariance under mutation
\cite[Section~2, Lemma~1]{part9:ACGK}.

For diagonal \(G\), a choice of \(k_i\) copies of its \(i\)-th term
in \(G^r\), with \(\sum_i k_i=r\), gives exponent
\(a_i k_i-r\) in coordinate \(x_i\) of \(z^r\).
All exponents vanish precisely when
\[
 k_i=\frac{r w_i}{N}\qquad(1\le i\le n).
\]
Integrality gives \(N\mid r w_i\) for every \(i\).
A Bezout combination of the primitive \(w_i\) equals one, so
\(N\mid r\). Conversely, \(r=Nb\) gives \(k_i=w_i b\)
and \(\sum_i k_i=Nb\).
The multinomial theorem yields \eqref{part9:eq:diagonal-period}.
\end{proof}

\section{Examples}\label{part9:sec:examples}

\begin{example}\label{part9:ex:unequal}
Let \(k\) have characteristic zero, and take
\[
 G=x^2+y^3+v^3+t^6,\qquad
 (w_x,w_y,w_v,w_t)=(3,2,2,1),\qquad N=6.
\]
Every coordinate face is absolutely irreducible. Indeed, over an
algebraic closure each has the form \(a^p+b^q+c^r\). In the UFD
\(\overline{k}[b,c]\), the polynomial \(B=b^q+c^r\) is squarefree:
its derivative with respect to \(b\) is \(qb^{q-1}\), which is
coprime to \(B\). Any irreducible divisor of \(B\) therefore occurs
to order one. Eisenstein's criterion at that divisor proves
irreducibility of \(a^p+B\) as a polynomial in \(a\), and Gauss's
lemma gives irreducibility in \(\overline{k}[a,b,c]\).

Put
\[
 C=v^3+t^6,\qquad Y=\frac{x^2+C}{y}.
\]
After mutation in the \(y\)-direction,
\[
 z=\frac{g_1}{xY^2vt},\qquad
 g_1=Y^3+(x^2+C)^2,
\]
and
\[
 h=(1,2,1,1),\qquad d=(3,4,2,1),\qquad D=12.
\]
For the \(x\)-exchange, the specialized substitution is
\[
 (y^3+C)|_{y=C/Y}=\frac{C(Y^3+C^2)}{Y^3}.
\]
Removal of the factors supported on \(C\) gives
\(F_x=Y^3+C^2\). Thus, with
\[
 B=Y^3+C^2,\qquad X=\frac Bx,
\]
the next mutation gives
\[
 z=\frac{g_2}{X^3Y^2vt},\qquad
 g_2=\frac{X^4}{B}g_1(B/X,Y,v,t)
     =X^4+2CBX^2+B^3.
\]
Here
\[
 h=(3,2,1,1),\qquad d=(9,4,2,1),\qquad D=36.
\]
The \(Y\)-exchange follows from
\[
 (x^2+C)|_{x=C^2/X}=\frac{C(X^2+C^3)}{X^2},
\]
so it is \(X^2+C^3\). The corresponding face powers are
\[
 g_2|_{X=0}=B^3,
 \qquad
 g_2|_{Y=0}=(X^2+C^3)^2.
\]
In the reverse mutation at \(X\), the specialized exchange for the
\(Y\)-direction is \(K=C^2\). Clearing the coordinate denominator
in the substituted polynomial gives
\[
 x^2\bigl((C^2/x)^2+C^3\bigr)=C^3(x^2+C).
\]
The LP rule removes the full factor \(C^3\) supported on \(K\),
and recovers \(x^2+C\). This computation displays the factor
multiplicities controlled by the face-power identities.
\end{example}

\begin{example}\label{part9:ex:integral-linear}
Take
\[
 S=\Z,\qquad G=2x+y^2+v^2,
 \qquad (w_x,w_y,w_v)=(2,1,1),\qquad N=2.
\]
The face \(y^2+v^2\) is primitive and irreducible over \(\Q\),
since \(-1\) is not a square in \(\Q\). The face \(2x+v^2\)
is primitive over \(\Z[v]\) and linear over \(\Q(v)\), so Gauss's
lemma makes it irreducible over \(\Z[x,v]\). The same argument
applies to \(2x+y^2\).

The first mutation produces
\[
 T=\frac{y^2+v^2}{x}.
\]
The two other exchange updates use
\[
 2\frac{v^2}{T}+v^2=\frac{v^2(T+2)}{T},\qquad
 2\frac{y^2}{T}+y^2=\frac{y^2(T+2)}{T}.
\]
Their polynomial exchanges are both \(T+2\). Normalization divides
the \(y\)-exchange by \(v\), so the subsequent mutation at \(y\)
gives
\[
 y'=\frac{T+2}{yv}
    =\frac{2x+y^2+v^2}{xyv}=z.
\]
Consequently
\[
 \A_\Z=\U_\Z
 =\Z[x,y,v,z]
 \cong\Z[x,y,v,Z]/(Zxyv-2x-y^2-v^2).
\]
The linear coefficient in this example is the nonunit \(2\).
\end{example}

\begin{example}\label{part9:ex:fg-infinite-type}
Over \(\Q\), take
\[
 G=x+y^2+v^2,\qquad (w_x,w_y,w_v)=(2,1,1),\qquad N=2.
\]
The face \(y^2+v^2\) is irreducible because \(-1\) is not a square
in \(\Q\), and the other two faces are monic linear polynomials in
\(x\). Mutation at \(x\) gives \(T=(y^2+v^2)/x\).
The other exchanges become \(T+1\), since
\[
 (x+v^2)|_{x=v^2/T}=v^2(T+1)/T
\]
and the analogous identity holds with \(y\) in place of \(v\).
Their normalized exchanges are \((T+1)/v\) and \((T+1)/y\).
Mutation at \(y\) therefore produces
\[
 z=\frac{T+1}{yv}=\frac{x+y^2+v^2}{xyv}.
\]
Consequently
\[
 \A_\Q=\U_\Q
 =\Q[x,y,v,z]
 \cong\Q[x,y,v,Z]/(Zxyv-x-y^2-v^2).
\]

The seed \((T,z,v)\) has polynomial exchanges
\[
 (1+z^2v^4,\ T+1,\ T+1),
\]
because the update of the first exchange is
\[
 (y^2+v^2)|_{y=1/(vz)}
 =\frac{1+z^2v^4}{z^2v^2}.
\]
Their normalized exchanges are
\[
 1+z^2v^4,\qquad (T+1)/v,\qquad (T+1)/z.
\]
The normalization factors come from the two equal exchanges;
all remaining normalization tests leave a coefficient \(1\).
This form is preserved by mutation in the first or third slot.
For the first slot, the two specialized exchanges equal \(1\), so
\((T+1)|_{T=1/T'}\) becomes \(T'+1\).
For the third slot, the first exchange updates by
\[
 (1+z^2v^4)|_{v=1/(zv')}
 =\frac{1+z^2(v')^4}{z^2(v')^4},
\]
and the second exchange stays unchanged.

Set \(T_0=T\), \(v_0=v\), and alternate these two mutations:
\[
 T_{m+1}=\frac{1+z^2v_m^4}{T_m},\qquad
 v_{m+1}=\frac{T_{m+1}+1}{zv_m}\qquad(m\ge0).
\]
Let \(\nu\) be the Gauss valuation in the seed \((T,z,v)\) with
\(\nu(T)=1\) and \(\nu(z)=\nu(v)=0\).
The first numerator \(1+z^2v^4\) has value zero and nonzero
residue. Hence \(\nu(T_1)=\nu(v_1)=-1\).
For \(m\ge1\), induction gives
\begin{align*}
 \nu(T_{m+1})&=4\nu(v_m)-\nu(T_m)=-2m-1,\\
 \nu(v_{m+1})&=\nu(T_{m+1})-\nu(v_m)=-m-1.
\end{align*}
At these steps the two terms in each numerator have different
values, so cancellation cannot affect the equalities.
Thus \(\nu(v_m)=-m\) for every \(m\ge0\).
The variables \(v_m\) are pairwise distinct modulo \(\Q^\times\),
so this finitely generated LP algebra has infinite type.
\end{example}

\begin{example}\label{part9:ex:quartic}
Over a field of characteristic zero, let
\[
 G=x^4+y^4+v^4+t^4,\qquad w=(1,1,1,1),\qquad N=4.
\]
Each face is absolutely irreducible by the Eisenstein argument in
Example~\ref{part9:ex:unequal}. Put \(F=y^4+v^4+t^4\) and \(T=F/x\).
The first mutation gives
\[
 z=\frac{T^4+F^3}{T^3yvt},\qquad
 h'=(3,1,1,1),\qquad d'=(3,1,1,1),\qquad D'=12.
\]
Indeed, substitution of \(x=F/T\) in \((x^4+F)/(xyvt)\)
gives this expression after cancelling \(F\).
The simplex multiplicity changes from \(4^2=16\) to
\(12^2/3=48\). Its common period is
\[
 \Pi_z(q)=
 \sum_{b\ge0}\frac{(4b)!}{(b!)^4}q^{4b}
 =1+24q^4+2520q^8+369600q^{12}+\cdots.
\]
The mutated expression gives the same coefficients directly:
\[
 z=\frac{T}{yvt}+\frac{F^3}{T^3yvt}.
\]
For its \(r\)-th power to have zero \(T\)-exponent, the two summands
must be used \(3b\) and \(b\) times, respectively, with \(r=4b\).
The other constant-term coefficient is
\[
 \binom{4b}{b}
 [y^{4b}v^{4b}t^{4b}](y^4+v^4+t^4)^{3b}
 =\binom{4b}{b}\frac{(3b)!}{(b!)^3}
 =\frac{(4b)!}{(b!)^4},
\]
where \([y^av^bt^c]\) denotes coefficient extraction.
\end{example}

\begin{example}\label{part9:ex:repeated-data}
Over a field of characteristic zero, take
\[
 G=x^2+y^6+v^6+t^6,\qquad w=(3,1,1,1),\qquad N=6.
\]
The faces are absolutely irreducible by Example~\ref{part9:ex:unequal}.
Writing \(F=y^6+v^6+t^6\), mutation at \(x\) gives
\[
 T=\frac Fx,\qquad z=\frac{T^2+F}{Tyvt}.
\]
Both seeds have \(h=(1,1,1,1)\), degree vector \((3,1,1,1)\),
and \(D=6\). Their Newton simplices agree under the coordinate
identification of their degree-zero lattices, and both have
multiplicity \(6^2/3=12\).
The variable \(T\) is not a scalar multiple of \(x\): such an
identity would equate \(F\), which is independent of \(x\),
with a nonzero scalar multiple of \(x^2\).
Thus distinct vertices of the exchange tree can have identical
integer data and identical lattice simplices.
Their common period is
\[
 \Pi_z(q)=\sum_{b\ge0}
 \frac{(6b)!}{(3b)!(b!)^3}q^{6b}.
\]
\end{example}

\begin{example}\label{part9:ex:rational-zero}
Over \(\Q\), the degree-zero rank-three polynomial
\[
 G=x^2+y^4+v^4,\qquad w=(2,1,1),\qquad N=4
\]
has irreducible coordinate faces.
The homogeneous form \(y^4+v^4\) is irreducible because
\((X+1)^4+1=X^4+4X^3+6X^2+4X+2\) is Eisenstein at \(2\).
A factorization of the homogeneous form would dehomogenize to
one of \(X^4+1\), unless a factor were a power of \(v\);
the latter is excluded by the \(y^4\) term.
The quadratic \(x^2+v^4\) is irreducible over \(\Q(v)\):
a root would make \(-1\) a square there. If \(p(v)^2=-q(v)^2\)
with coprime \(p,q\in\Q[v]\), every irreducible divisor of \(q\)
would divide \(p\), so \(q\) and then \(p\) would be constant,
contradicting that \(-1\) is not a square in \(\Q\).
Gauss's lemma gives irreducibility over \(\Q[x,v]\);
the remaining face is identical with \(y\) replacing \(v\).
The simplex index is \(4/2=2\), and
\[
 \Pi_z(q)=\sum_{b\ge0}
 \frac{(4b)!}{(2b)!(b!)^2}q^{4b}.
\]
\end{example}

\appendix
\section{Geometric applications of coherent coordinate faces}
\label{part9:sec:geometric-applications}

For a point \(p\) of \(\Spec R\), write \(\widehat{R_p}\) for the
completion of its local ring at its maximal ideal.

\begin{corollary}\label{part9:cor:smooth-faces}
Let \(k\) be a field of characteristic zero, \(n\ge3\), and
let \(b_1,\ldots,b_n\ge2\) be integers. For
\[
 G=1+\sum_{i=1}^n x_i^{b_i},
\]
all coordinate faces are absolutely irreducible, and the upper LP
algebra is
\[
 R=k[x_1,\ldots,x_n,Z]\big/
       \left(Z\prod_i x_i-1-\sum_i x_i^{b_i}\right).
\]
The variety \(\Spec R\) is smooth, \(R\) is a UFD, and
\(R^\times=k^\times\).
After mutation at \(i\), put \(T=x_i'\) and
\[
 C_{ij}=1+\sum_{\ell\ne i,j}x_\ell^{b_\ell}\qquad(j\ne i).
\]
The polynomial exchange in slot \(j\) is
\[
 F_j'=T^{b_i}+C_{ij}^{\,b_i-1}.
\]
\end{corollary}
\begin{proof}
Work first over an algebraic closure of \(k\).
Fix \(i\ne j\) and write \(F_i=x_j^{b_j}+C_{ij}\).
Choose \(\ell\ne i,j\). Since
\[
 \frac{\partial C_{ij}}{\partial x_\ell}
       =b_\ell x_\ell^{b_\ell-1},
 \qquad
 C_{ij}|_{x_\ell=0}\ne0,
\]
the polynomial \(C_{ij}\) is relatively prime to this derivative.
A repeated irreducible factor would divide both polynomials, so
\(C_{ij}\) is squarefree. It is nonconstant, and any irreducible
factor of \(C_{ij}\) is therefore an Eisenstein prime for
\(x_j^{b_j}+C_{ij}\). Gauss's lemma proves the asserted absolute
irreducibility. The constant term \(1\) excludes coordinate factors.
Proposition~\ref{part9:prop:upper} gives the presentation, factoriality,
and unit group.

Smoothness can be checked at geometric points of the displayed
hypersurface. If \(P=\prod_i x_i\ne0\), the derivative of its
equation with respect to \(Z\) is \(P\ne0\).
If \(P=0\), its equation gives \(\sum_i x_i^{b_i}=-1\), so some
\(x_j\ne0\). A different coordinate is zero, and hence
\[
 \frac{\partial}{\partial x_j}
       \left(ZP-1-\sum_i x_i^{b_i}\right)
       =-b_jx_j^{b_j-1}\ne0.
\]
The hypersurface Jacobian criterion proves smoothness.

Every \(F_j\) with \(j\ne i\) depends on \(x_i\), so
\eqref{part9:eq:face-normalization} gives \(\widehat F_i=F_i\).
The exchange substitution for slot \(j\) is
\[
 F_j|_{x_i=C_{ij}/T}
   =\frac{C_{ij}\bigl(T^{b_i}+C_{ij}^{\,b_i-1}\bigr)}{T^{b_i}}.
\]
Modulo any irreducible factor of \(C_{ij}\), the polynomial in
parentheses becomes \(T^{b_i}\). Thus the factors supported on
\(C_{ij}\) are exactly those in the displayed prefactor.
Removing them and the denominator gives the asserted exchange.
Its term \(T^{b_i}\) and the nonzero constant term of \(C_{ij}\)
exclude all coordinate factors.
\end{proof}

\begin{proposition}\label{part9:prop:three-square-realization}
Let \(k\) be a field of characteristic different from two,
\(m\ge1\), and
\(0\ne f\in k[y_1,\ldots,y_m]\) with \(f(0)=0\). Put
\[
 G=(x_0-1)^2+f(y_1,\ldots,y_m)+s^2+t^2,\qquad
 P=x_0y_1\cdots y_mst.
\]
The coordinate faces define an LP seed in the \(m+3\) mutable
coordinates \(x_0,y_1,\ldots,y_m,s,t\). Its upper algebra
\[
 R=k[x_0,y_1,\ldots,y_m,s,t,z]/(zP-G)
\]
is a UFD with \(R^\times=k^\times\). At the point \(p\) given by
\[
 x_0=1,\qquad y_1=\cdots=y_m=s=t=z=0,
\]
its completed local ring is
\[
 \widehat{R_p}\cong
 k[[y_1,\ldots,y_m,u,S,T,z]]/
       \bigl(f(y_1,\ldots,y_m)+u^2+S^2+T^2\bigr).
\]
\end{proposition}
\begin{proof}
Over a field \(K\) of characteristic different from two, the
polynomial \(U^2+V^2+a\), with \(a\ne0\), is absolutely irreducible.
Indeed, a factorization would be into affine linear polynomials.
Its homogenization has diagonal matrix
\(\operatorname{diag}(1,1,a)\), of rank three, whereas the
symmetric matrix of a product of two linear forms has rank at
most two. The same rank argument applied to the highest quadratic
part proves irreducibility of
\(U^2+V^2+W^2+a\) for every \(a\in K\).

Deleting \(x_0\) leaves \(s^2+t^2+1+f(y)\), with \(1+f(y)\ne0\).
Deleting \(s\) or \(t\), and translating \(x_0\) by \(1\), gives
two squares plus the nonzero coefficient \(f(y)\).
Deleting a \(y_i\) leaves three independent quadratic variables.
Apply the preceding arguments over the fraction field in the
remaining \(y\)-coordinates. Each polynomial is primitive over
the polynomial coefficient ring because a quadratic coefficient
is \(1\); Gauss's lemma proves its irreducibility in the full
polynomial ring. Also \(G(0)=1\), so the faces have no coordinate
factors. Proposition~\ref{part9:prop:upper} applies.

Set \(u=x_0-1\). The completion of the defining equation at \(p\),
after multiplication by \(-1\), is
\[
 f(y)+u^2+s^2+t^2-\eta st,\qquad
 \eta=z(1+u)\prod_i y_i.
\]
In \(k[[y_1,\ldots,y_m,u,z]]\), there is a unique unit
\(\omega\) with constant term \(1\) such that
\[
 \omega^2=1-\eta^2/4.
\]
To construct it, solve successively modulo powers of the maximal
ideal, starting with \(1\). At each degree the new coefficient
occurs with coefficient \(2\), which is invertible; this gives
existence and uniqueness in the complete ring.
Define
\[
 S=s-\eta t/2,\qquad T=\omega t.
\]
The quantities \(\eta,\omega\) depend only on the fixed coordinates
\(y,u,z\), so the inverse is
\[
 t=T/\omega,\qquad s=S+\eta T/(2\omega).
\]
Finally
\[
 S^2+T^2
 =s^2-\eta st+\frac{\eta^2t^2}{4}
       +\left(1-\frac{\eta^2}{4}\right)t^2
 =s^2+t^2-\eta st.
\]
This gives the claimed isomorphism of completed local rings.
\end{proof}

\begin{proposition}\label{part9:prop:hyperbolic-realization}
Let \(k\) be any field, \(m\ge1\), and
\(0\ne f\in k[Y_1,\ldots,Y_m]\) with \(f(0)=0\). Define
\begin{align*}
 H&=f(y_1-1,\ldots,y_m-1)+(s-1)(t-1),\\
 G&=x_0+H,\qquad Q=y_1\cdots y_mst.
\end{align*}
The coordinate faces of \(G\) define an LP seed in the \(m+3\)
mutable coordinates
\[
 x_0,y_1,\ldots,y_m,s,t.
\]
Its cluster-variable algebra and upper algebra both equal
\[
 R=k[x_0,y_1,\ldots,y_m,s,t,z]/(zx_0Q-x_0-H).
\]
This ring is a UFD with \(R^\times=k^\times\).
At the point \(p\) given by \(x_0=0\) and \(y_i=s=t=z=1\),
\[
 \widehat{R_p}\cong
 k[[Y_1,\ldots,Y_m,S,T,x_0,V]]/
       \bigl(f(Y_1,\ldots,Y_m)+ST+x_0V\bigr).
\]
If \(J\) denotes the ideal generated by all partial derivatives
of a formal power series, then for \(W=f(Y)+ST+x_0V\),
\begin{align*}
 k[[Y,S,T,x_0,V]]/J(W)
   &\cong k[[Y]]/J(f),\\
 k[[Y,S,T,x_0,V]]/(W,J(W))
   &\cong k[[Y]]/(f,J(f)).
\end{align*}
Thus its displayed Jacobian and Tjurina algebras agree with those
of \(f\).
\end{proposition}
\begin{proof}
Over \(K=k(y_1,\ldots,y_m)\), translating \(s,t\) turns \(H\) into
\(ST+a\), where \(a=f(y_1-1,\ldots,y_m-1)\ne0\).
As a polynomial in \(S\) over \(K[T]\), it is primitive:
the coefficients \(T,a\) are relatively prime.
It is linear and irreducible over \(K(T)\), hence irreducible
over \(K[T]\). Its coefficient of \(st\) is \(1\), so a second
application of Gauss's lemma gives irreducibility over
\(k[y_1,\ldots,y_m]\).

The restriction \(H|_{y_i=0}\) contains \(st\) with coefficient
\(1\). The restrictions \(H|_{s=0}\) and \(H|_{t=0}\) contain,
respectively, \(-t\) and \(-s\) with nonzero coefficients.
Thus none of these restrictions is zero, and \(H\) has no
coordinate factor. Each other face of \(G\) is monic linear in
\(x_0\), with a nonzero constant coefficient as a polynomial in
\(x_0\). Such a face is irreducible and has no coordinate factor.
Proposition~\ref{part9:prop:upper} gives the upper presentation,
factoriality, and units. Lemma~\ref{part9:lem:linear}, with
\(\gamma=1\), produces \(z\) after two mutations, proving
\(\A_k=\U_k=R\).

On the open set \(Q\ne0\), set \(V=1-zQ\).
This is an invertible coordinate change, with
\(z=(1-V)/Q\), and the equation becomes \(x_0V+H=0\).
At \(p\), \(Q=1\) and \(V=0\). Therefore
\[
 Y_i=y_i-1,\qquad S=s-1,\qquad T=t-1
\]
are formal coordinates together with \(x_0,V\), and the equation
is \(f(Y)+ST+x_0V=0\).
The inverse formal expression for \(z\) uses the unit
\[
 Q=\left(\prod_i(1+Y_i)\right)(1+S)(1+T).
\]
Finally,
\[
 J(W)=
 \left(\frac{\partial f}{\partial Y_1},\ldots,
       \frac{\partial f}{\partial Y_m},T,S,V,x_0\right).
\]
Quotienting eliminates \(S,T,x_0,V\), and additionally imposing
\(W\) imposes \(f\). This proves both final isomorphisms in every
characteristic.
\end{proof}

% END SOURCE 9_weighted_lp.tex
\endgroup

\par\bigskip
\noindent Zhili College, Tsinghua University, Beijing 100084, China\par
\noindent\textit{Email address:} \href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}

\end{document}